\RequirePackage{float}
\documentclass[reqno]{aomarthexagon}

\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,bm,mathrsfs}
\usepackage{microtype,booktabs,array,longtable,enumitem,graphicx,xcolor}
\usepackage{setspace}
\usepackage{alphalph}
\hypersetup{hidelinks}
\usepackage[nameinlink,noabbrev]{cleveref}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\mpl}{M_{\rm Pl}}

\title[Cosmology and tabletop tests of a shared scalar]
{Scalar Cosmology, Dark-Sector Limits, and Correlated Laboratory Tests
in a Variational--Stochastic Field Framework}

\author{Shipei Hu}
\address{College of Finance and Mathematics, West Anhui University,
Lu'an, Anhui 237012, China}
\email{hushipei@126.com}
\date{}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\hypersetup{
 pdftitle={Scalar Cosmology, Dark-Sector Limits, and Correlated Laboratory Tests in a Variational--Stochastic Field Framework},
 pdfauthor={Shipei Hu},
 pdfsubject={Conditional cosmological branch and low-cost predictions},
 pdfkeywords={scalar cosmology, fifth force, atomic clocks, dark sector, cross spectra}
}

\doinumber{}
\volumenumber{}
\issuenumber{}
\publicationyear{}
\copyrightnote{}
\papernumber{}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\let\revision@settitle\@settitle
\def\@settitle{\vspace*{-65pt}\revision@settitle}
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\RequirePackage{etoolbox}
\makeatletter
\@ifpackageloaded{geometry}{}{\RequirePackage[pass]{geometry}}
\newcommand{\BeginArticleFrontmatter}{%
  \newgeometry{top=20mm,bottom=20mm,left=20mm,right=20mm}%
}
\newcommand{\EndArticleFrontmatter}{\restoregeometry\clearpage}
\patchcmd{\@maketitle}{\global\topskip42\p@\relax}
  {\global\topskip14\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the title-page top spacing}{}}
\def\@settitle{%
  \par\begingroup
  \centering\normalfont\bfseries\fontsize{15}{18}\selectfont
  \@title\par
  \ifpdf\hypersetup{pdftitle=\@title}\fi
  \endgroup\vskip6pt
}
\patchcmd{\@setauthors}{\@topsep30\p@\relax}
  {\@topsep16\p@\relax}{}%
  {\PackageError{frontmatter}{Cannot set the author spacing}{}}
\long\def\@getabstract#1{%
  \begingroup
  \ifx\languagename\undefined\def\languagename{english}\fi
  \g@addto@abstract{<begin abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \g@addto@macro\@aom@abstract{#1}%
  \g@addto@abstract{<end abstract }%
  \expandafter\g@addto@abstract\expandafter{\languagename>}%
  \endgroup
  \global\setbox\abstractbox=\vtop\bgroup
  \box\abstractbox\vskip6pt
  {\centering\normalfont\bfseries\fontsize{10}{12}\selectfont
    \abstractname\par\vskip6pt}%
  \list{}{\labelwidth\z@\leftmargin6pt\rightmargin6pt
    \listparindent\normalparindent\itemindent\normalparindent
    \parsep\z@\let\fullwidthdisplay\relax}%
  \item[]\normalfont\def\baselinestretch{1}%
    \fontsize{9.5}{11}\selectfont#1
  \endlist\egroup
}
\makeatother

\begin{document}
\BeginArticleFrontmatter

\begin{abstract}
Cosmology, precision clocks and force measurements can test a shared
scalar sector only after its action, matter responses and observation
maps have been specified. We construct such a conditional branch of a
variational--stochastic field framework. Starting from a Lorentzian
two-derivative action, we derive the metric, scalar, gauge and matter
exchange equations. For a flat Friedmann--Lema\^itre--Robertson--Walker
background we prove constraint propagation and positivity of the
physical density region. A rapidly oscillating quadratic scalar has
matter-like mean pressure at leading averaging order, whereas a
slowly rolling field can have negative pressure. These limits do not
identify the observed dark matter or dark energy without further
parameter and data matching.

For a nonnegative \(C^2\) potential and constant matter charge, we prove
that every finite Friedmann-constrained homogeneous initial datum with
\(H_0>0\) and \(\rho_{m,0},\rho_{r,0}\ge0\) generates a future-global
expanding evolution with explicit Hubble bounds. An exact negative-vacuum
branch instead has finite-time turnaround. For a declared double-well
potential, an energy barrier and outward-rounded Taylor integration
certify four homogeneous basin assignments, including bounded parameter
variation over the stated coefficient and initial-data intervals. A
separate integer-arithmetic enclosure, evaluated at the fixed
(unperturbed) coefficient, independently checks the four basin
assignments. Coefficient-interval robustness is checked separately by
outward-rounded floating-point interval arithmetic; the integer calculation
is not used to certify that interval claim. An auxiliary
reflected diffusion separates unique equilibrium from long residence
times. Multiple possible solutions, metastability and multiple
physically realized universes remain distinct statements.

Matched couplings give conditional force, equivalence-principle,
varying-constant, clock and cavity responses. Shared coherent modes
impose complex cross-spectral relations; anisotropy requires a declared
directional response. Synthetic thawing and multi-channel examples
illustrate these maps. Joint tests propagate calibration and bounded
matching errors, while nuisance projections quantify identifiability.
Published MICROSCOPE, clock and binary summaries provide limited
retrospective comparisons, without a scalar detection or unique
parameter selection. Metric proper time, material-clock response and
stochastic time changes have separate roles.
In a published galaxy rotation curve, a frozen annular halo amplitude
reduces the outer speed error relative to the baryonic template, while
a constant-speed extrapolation is more accurate. Fixed dark-energy
templates give different orderings in public BAO and supernova distances.

The minimal metric common-weight branch further restricts the
nonlinear conformal slope and relates scalar mass to coupling.
We derive its static massive-fluid exchange equations, retaining the
explicit scalar derivative of the Jordan matter energy. A coercive
radial estimate bounds a field readout from its equation and boundary
residuals; an exactly solvable synthetic source gives rational error
bounds. A source-conditioned circular-radiation envelope then
quantifies the coupling--mass competition. Its trace-response
illustration is far below three published binary summary errors.
The result leaves realistic composite and frequency-dependent
responses to be matched, and does not establish a cosmological
vacuum, an extra universe or a regulator-independent quantum gravity.
\end{abstract}

\maketitle
\EndArticleFrontmatter
\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\setstretch{1.32}

\section{Introduction}

Light from the cosmic microwave background bends as it crosses concentrations of matter.
A light scalar can change that deflection by altering how quickly such concentrations grow.
We ask whether one scalar could account for part of the dark matter and also produce a measurable force.
For a finite scalar fraction, we evolve the coupled linear perturbations and apply the released lensing windows.
The comparison with the published bands measures sensitivity to the fraction at fixed cosmology.
Section~\ref{sec:finite-fraction-cmb-lensing} determines how large a change in those bands would reverse the ordering of two predictions.
A second calculation checks whether the same scalar mass permits a substantial coupling in the stellar branch.

Cosmological observations constrain the evolution of a scale factor
together with the matter and hidden fields that source it. Here the
chosen field action specifies the equations for these variables.
For given initial data and a chosen branch of field solutions, these
equations determine a cosmological history under the stated evolution
assumptions. An observation map specifies which redshifts, distances,
lensing signals, clock readings and entropy observables that history
would produce.
The parameters transferred between the
cosmological and tabletop calculations are frozen only after their units,
source composition, background and observation convention have been
matched.

The expansion rate itself changes the growth problem. Radiation dominates early, while matter later supplies most of the gravitational source. Section~\ref{sec:radiation-spectator12} follows an initially frozen scalar as a primordial radiation perturbation drives it through the onset of oscillations. Section~\ref{sec:growth-equality12} follows a solvable dust mode through equality in a background containing a smooth matter fraction. The first calculation isolates gravitational driving. The second isolates the change in expansion and in the fraction of matter that clusters.

Two observations give complementary tests of such a scalar. The mean matter
density fixes how much energy a surviving population must carry. The growth
of density fluctuations then tests how that population moves. In
Section~\ref{sec:scalar-onset-normalization} the transition from a frozen
field to oscillations fixes the abundance coefficient for a radiation
background. The subsequent finite-wavelength growth equation admits an
independent analytic solution on a matter background. A periodic potential
then connects the initial displacement to a primordial density
perturbation. When the scalar shares gravity with a cold component,
the coupled growth equations explain why a larger scalar fraction can
produce stronger suppression at the same mass.

\label{sec:introduction}
Cosmological evolution, precision clocks and laboratory force measurements
probe different scales and different material systems. A common scalar
sector becomes predictive when one action relates their responses after
the physical couplings have been fixed. The research problem is to derive
those relations while retaining the effects of environment, observation
and parameter uncertainty.

The same equations can admit more than one cosmological history. To
understand this possibility, a scalar potential can be viewed as the
energy density associated with a locally homogeneous field value. Its
minima are candidate constant-field states. Whether they attract an
expanding universe depends on the coupled scalar and gravitational
dynamics; the mere presence of minima does not answer that question.
Nor does a family of possible solutions establish multiple physically
realized universes. These distinctions motivate a second research
problem: derive branches, their stability and their selection weights
from specified equations, and identify which differences enter an
observation record.

Section~\ref{sec:futures-and-parallel-branches} treats that problem in
explicit steps. It retains relative curvature scaling in the late-time
power-law criterion. For a declared quartic potential,
Theorem~\ref{thm:branches43-attractors} proves global homogeneous
evolution, convergence and local branch stability. A scalar-energy
barrier gives a sufficient selection rule, and an initial probability
law gives basin weights. We then distinguish disconnected invariant
mixtures from a communicating auxiliary diffusion with one equilibrium.
An exact saddle hitting-time formula, a clock-dependent occupation law
and independent numerical checks make the distinction quantitative.
The observation result compares complete time-record laws, since equal
one-time equilibrium distributions can conceal different dynamics.
These results support branch analysis and experimental design while
leaving the simultaneous physical realization of separate universes
as an additional question.

Section~\ref{subsec:branches44-certificates} turns the energy argument
into a finite-time numerical certificate. A polynomial Taylor enclosure
and a strict energy margin determine the limiting sign for entire small
rectangles of initial data. A separately implemented formulation integrates
the matter and radiation continuity equations exactly, while interval
quadrature supplies explicit errors for the auxiliary passage times.
An independent integer-arithmetic implementation verifies the basin
certificates with a different step size and Taylor order.
Proposition~\ref{prop:branches44-baseline} then quantifies how a bounded
detector offset weakens branch discrimination. Together these results
connect dynamical existence, numerical error and observation uncertainty
without treating a synthetic trajectory as a cosmological detection.

Two elementary but consequential dynamical results support this
programme. Proposition~\ref{prop:cosmic-origin} gives a global
homogeneous evolution map under an explicit nonnegative-potential
condition, so an initial probability law can be evolved without
assuming the required existence theorem. Proposition~\ref{prop:future-classification}
separates asymptotic expansion from a finite-time turnaround.
The scalar perturbation equation in Appendix~\ref{app:perturbations}
is derived with the same matter-charge convention as the background
equations, including its metric source.

Sections~\ref{subsec:observation13-shared} and
\ref{subsec:observation13-predictive} distinguish universal coefficients
from object-dependent inputs and formulate prediction with calibration
uncertainty. They also make explicit the different roles of experimental
observations, direct numerical simulation databases and synthetic tests.
Section~\ref{sec:pulsar-scalar-20261024} uses real published binary-pulsar
summaries to constrain a conditional scalar-radiation channel. The
calculation retains the distinction between source-dependent stellar
charges and universal coefficients, and identifies the mass threshold
and equal-charge limit where the leading dipole test loses sensitivity.
Section~\ref{sec:stellar-common-20261024} determines stellar charges for
one fixed conditional matter coupling and transfers them to a third
binary. It distinguishes this calculation from a unique mother-level
prediction, derives the original common-weight branch's mass--coupling
restriction, and incorporates newer timing evidence without circular
reuse of a decay-derived stellar mass.
Section~\ref{sec:composite-response-20261024} derives the composite-matter
source, demonstrates why a background EOS does not determine its scalar
derivative, and computes linear stellar response coefficients. It also
quantifies the limited separation from GR supplied by the current
conditional benchmark predictions and published summary errors.
Section~\ref{sec:common-weight-envelope-20261024} carries this matching
problem into the nonlinear conformal map and the static massive-fluid
equations. The explicit Jordan matter derivative is retained in the
pressure equation. A coercive scalar-response estimate and a rational
uniform-source example separate numerical errors from uncertain matter
physics. The mass restriction then yields a source-conditioned upper
envelope for leading circular dipole radiation. The example quantifies
why those binary summaries have insufficient sensitivity under its
stated trace-response and scale assumptions, rather than interpreting
the absence of a signal as evidence for an arbitrary scalar model.
Section~\ref{sec:clock-vacuum-20261024} distinguishes proper-time
comparisons, material-clock sensitivities and stochastic time changes.
An exact Einstein--scalar example also shows why vanishing direct
matter coupling does not by itself imply vacuum Einstein dynamics.

The application of equilibrium to macroscopic gravity requires a local
consistency test. Appendix~\ref{app:bk-cosmology-bridge} derives the
constraint conditions of a stochastic extension, the vacuum-energy shift
obstruction, and the positive Kerr curvature diagnostic. These calculations
connect the second-law interpretation to the cosmological and black-hole
branches while keeping law convergence distinct from spacetime regularity.
They specify the additional dynamics needed before a laboratory or
astrophysical signal can be transferred with independently fixed parameters.

Appendix~\ref{app:cct-selected-tests} develops the prediction step after
a model and its control criterion are fixed. It transfers an independent
response calibration to an unused fluctuation channel, with exact
Gaussian confidence intervals in a synthetic test. It also propagates
uniform control-value errors into parameter and observable errors under
a stated identification condition. These calculations distinguish a
restricted, testable branch from an unconstrained fit.

Appendix~\ref{app:ijp-joint-predictions} develops an independent joint
test of such restrictions. It separates calibration uncertainty from
target noise, derives the exact Gaussian contrast law, and retains a
bounded matching error rather than absorbing it into a new target fit.
The resulting test concerns a specified physical branch and specified
alternatives. It does not require an effective-field-theory impossibility
claim, and an undetectable parameter direction is not interpreted as a
measurement of that parameter.

Appendix~\ref{app:ncer-nonlinear-response} gives a nonlinear counterpart.
In a declared common equilibrium branch, one unforced longitudinal
distribution fixes finite-source responses in an unused direction.
An anisotropic alternative preserves that entire calibration marginal
but changes the transverse response. Independent synthetic target
records test the restriction with shared calibration uncertainty; the
physical energy and actuator matching remain explicit.
Appendix~\ref{app:pcl-physical-clocks} connects these tests to the physical
time convention, scalar averaging and emitter--receiver clock comparisons.
It derives the effect of changing the stochastic clock on drift, noise and
entropy rates, and explains which independent calibration is needed before
those rates can be interpreted as physical predictions.

Section~\ref{subsec:cdm-common-field} gives a complementary exact
decomposition for a quadratic scalar potential with a constant offset.
It separates the constant stress-energy from the oscillatory energy
and proves finite-window pressure and matter-scaling remainder bounds.
Section~\ref{subsec:cdm-times} then distinguishes cosmological proper
time, stochastic model time and the direction of statistical relaxation.
The example tests these identities on a prescribed background; a
joint cosmological interpretation still requires abundance, perturbation
and matter-coupling constraints for the same parameters.

Two complementary calculations clarify the link between source physics
and observation. Proposition~\ref{prop:radial-boundary-coercivity-20261105}
uses the exterior boundary energy to extend the static response estimate
to zero and weakly negative interior potentials. Its exact rational
examples quantify numerical error, while the stellar illustrations keep
their EOS and frozen-background assumptions explicit. Section~
\ref{subsec:cassini-pulsar-transfer-20261105} instead starts from a
published solar-system measurement and transfers one allowed coupling
to independent binary summaries in a declared reference branch. The
first calculation strengthens control of a field solution; the second
tests whether its predicted observational scale can be resolved. Their
combination gives a practical reason to seek an independently matched
matter response before interpreting a small residual as a new force.

\subsection{Why cosmology is a separate matching problem}

A framework that recovers an Einstein equation in a matched low-energy sector
does not automatically explain the observed expansion history. Cosmology
requires a Lorentzian solution, a matter content, an initial-value problem,
and comparison with clocks, standard candles, rulers, lensing, growth, and
laboratory constraints. A Euclidean Gibbs law or a stochastic relaxation
parameter cannot be identified with cosmological time without an additional
theorem. The present paper therefore starts from a declared Lorentzian
effective action that is compatible with the companion master theory and
derives its cosmological consequences without assuming the desired dark-
sector interpretation.
The scalar--tensor and cosmological background used here follows the
effective-theory conventions of \cite{AmendolaTsujikawa2010,FujiiMaeda2003}.
Appendix~\ref{app:sgs-gravitational-stability} derives a constrained
finite-oscillator stability criterion, its covariance, and an explicit
infall counterexample to arrest by a finite independent stopping rate.
It separates perturbation stability and statistical attraction from
a global Lorentzian completeness statement.

Appendix~\ref{app:bhp-conditions} extends the matching question to black
holes. It separates regular horizons from curvature singularities,
derives the limited consequences of bounded stopping rates and interface
Hessians, and specifies the wave, stress, and radiation data needed for
echo and accretion predictions. Independently calibrated parameter sets
give conditional intervals for observations withheld from fitting.
Appendix~\ref{app:independent-calibration-validation} supplies the
calibration-to-target covariance calculation, a conditional clock--force
prediction, and a retrospective optical test using published summaries
from separate experiments without refitting the later target.

Appendix~\ref{app:ics-identifiable-tests} supplies the metric variation
of vacuum energy, a finite-hazard obstruction to automatic collapse
arrest, and an explicit test for distinguishing a proposed response
from independently allowed nuisance changes. It connects compensated
symmetry balances to observables with a complete calibration error budget.

The scalar variable is physically useful because the same degree of freedom
can influence vacuum selection, particle masses, gauge kinetic terms,
cosmological stress energy, and precision instruments. This shared origin
does not guarantee a detectable cross-sector correlation. A nonzero common
signal requires nonzero couplings, a populated scalar mode, adequate
coherence, and instrument sensitivity. The main experimental relation below
is therefore conditional on those ingredients, not a claim that a signal
has already been observed. A complementary use of an existing null
measurement is possible without a new detection: the final MICROSCOPE
result constrains the composition-dependent force coefficient of a
declared long-range branch \cite{Touboul2022}.

\noindent
Section~\ref{subsec:observed-radial-transfer} compares a frozen halo
amplitude with the outer rotation curve of NGC~2403. The comparison
retains a baryonic reference and a constant-speed prediction at the
same radii. Section~\ref{subsec:regular-cosmological-clock} then asks
how much an expansion history determines about growth, an initial bounce
and the entropy of an observer's causal patch.

Section~\ref{sec:published-null-constraint} and
Appendix~\ref{app:published-constraint-details} distinguish that measured
input from the synthetic forecasts.
Appendix~\ref{app:directional-probe-response} supplies a further conditional
prediction for a finite, independently calibrated anisotropic probe. It
derives the angular transfer before assigning any directional physical
interpretation, and separates probe geometry from a universal inertia law.
Appendix~\ref{app:cosmological-observation-interface} develops the separate
astrophysical interface: physically normalized anisotropic modes are mapped
through declared radiation, morphology, and survey-selection kernels into
population predictions. It proves finite count and information results,
including an exact stellar/AGN luminosity degeneracy, without treating
bright early galaxies as evidence of anomalous gravity
\cite{Chworowsky2024}. Its numerical population is synthetic, not a fit to
JWST measurements.

\subsection{Connection to the other papers}

Paper~I supplies a master action, regulated stochastic cost, equilibrium
identities, and a conditional low-energy Einstein--Yang--Mills projection.
Paper~II studies a concrete \(331\) gauge and flavor branch. Paper~III treats
non-equilibrium thermodynamics and stochastic turbulence. Paper~IV separates
classical shared randomness from quantum entanglement and gives the
conditions for Osterwalder--Schrader reconstruction. This Paper~V studies a
cosmological solution and low-cost experiments after a Lorentzian effective
branch has been selected.

Paper~II's single-light-doublet branch fixes the tree-level light
representation content under a specified mass hierarchy. Scalar
responses of matter in \eqref{eq:effective-action} require additional
matching. In particular, the effective charge of a composite body
depends on field derivatives of its matched masses and binding
contributions. Knowing which elementary fields are light therefore
precedes the charge calculation. The threshold result supplies that
field content, while the response derivatives enter the separate
source-matching equations below.

The interface is directional. The effective coefficients used here must be
obtained by matching the master theory, the \(331\) threshold sector, or data.
Cosmological success cannot retrospectively prove uniqueness of the
microscopic gauge group, reflection positivity, or a Yang--Mills mass gap.

\subsection{Domains of the principal statements}

Every principal statement carries one of four meanings:
\begin{equation}\label{eq:status-ledger}
 \boxed{\begin{gathered}
 \text{proved theorem}\;\mathbin{|}\;\text{conditional theorem}\\
 \text{explicit regulated realization}\;\mathbin{|}\;
 \text{open completion criterion}.
 \end{gathered}}
\end{equation}
The variational equations and background identities are proved for the
declared effective action. Their interpretation as a branch of the master
theory is conditional on matching. The numerical integrations are explicit
regulated realizations. Unique derivation of all couplings, observational
confirmation, and quantum-gravity completion are open criteria.

Sections~\ref{subsec:frozen24} and \ref{subsec:observation24} connect the
shared scalar registry to two response channels while holding the
dimensionful inputs fixed. The mass-scaled calculation enforces the
inherited scalar-mass condition and physical-radius convention. A separate
error-separation criterion explains when these retained-order predictions
could distinguish models, rather than treating numerical precision as an
observational sensitivity.

\section{Declared Lorentzian effective branch}
\label{sec:action}

\subsection{Action and conventions}

We use metric signature \((-+++)\), reduced Planck mass \(\mpl\), and
curvature convention for which variation of
\(\frac12\mpl^2\int\sqrt{-g}\,R\) gives \(\mpl^2G_{\mu\nu}\). A flexible
Einstein-frame action is
\begin{align}
 S_{\rm eff}
 &=\int\dd^4x\sqrt{-g}\left[
 \frac{\mpl^2}{2}R
 -\frac12g^{\mu\nu}\partial_\mu\phi\partial_\nu\phi
 -V(\phi)
 -\sum_I\frac{B_I(\phi)}{4}F^I_{\mu\nu}F_I^{\mu\nu}
 \right]
 \notag\\
 &\quad+\sum_sS_s[A_s^2(\phi)g_{\mu\nu},\psi_s]
 +S_{\rm higher}[g,\phi,F].
 \label{eq:effective-action}
\end{align}
The label \(s\) permits different effective couplings for visible matter,
dark matter, and other sectors. Exact weak-equivalence-principle universality
would require the same \(A_s\) for all ordinary compositions; a composition-
dependent \(A_s\) is experimentally constrained.

The higher-operator action collects terms suppressed by a matching scale
\(\Lambda\), for example
\begin{equation}\label{eq:higher-operators}
 S_{\rm higher}=\int\sqrt{-g}\left[
 \frac{c_{R^2}\mpl^2}{\Lambda^2}R^2
 +\frac{c_{RF}}{\Lambda^2}RF_{\mu\nu}F^{\mu\nu}
 +\frac{c_{\phi4}}{\Lambda^4}(\partial\phi)^4+\cdots\right]\dd^4x.
\end{equation}
Here the displayed coefficients are dimensionless in units \(\hbar=c=1\):
\([\phi]=[\mpl]=[\Lambda]=1\), \([R]=2\), and \([F_{\mu\nu}]=2\).
Each Lagrangian term therefore has mass dimension four. In particular,
the factor \(\mpl^2/\Lambda^2\) specifies the normalization of the
curvature expansion relative to the Einstein term.
The two-derivative analysis is controlled only when the dimensionless
curvature, gradient, and field-strength ratios multiplying
\eqref{eq:higher-operators} are small. We do not discard these terms in a
regime where they compete with the displayed action.

\subsection{Metric variation}

Define each matter stress tensor by
\begin{equation}\label{eq:stress-definition}
 T^{(s)}_{\mu\nu}:=-\frac{2}{\sqrt{-g}}
 \frac{\delta S_s}{\delta g^{\mu\nu}}.
\end{equation}
The scalar stress tensor follows from varying both the inverse metric in the
kinetic term and the volume element:
\begin{equation}\label{eq:scalar-stress}
 T^{(\phi)}_{\mu\nu}
 =\partial_\mu\phi\partial_\nu\phi
 -g_{\mu\nu}\left[
 \frac12(\partial\phi)^2+V(\phi)\right].
\end{equation}
For a gauge sector,
\begin{equation}\label{eq:gauge-stress}
 T^{(I)}_{\mu\nu}=B_I(\phi)
 \left(F^I_{\mu\alpha}F_{I\nu}{}^{\alpha}
 -\frac14g_{\mu\nu}F^I_{\alpha\beta}F_I^{\alpha\beta}\right).
\end{equation}
Neglecting \(S_{\rm higher}\) at the declared order, the metric equation is
\begin{equation}\label{eq:einstein-equation}
 \mpl^2G_{\mu\nu}
 =T^{(\phi)}_{\mu\nu}+\sum_IT^{(I)}_{\mu\nu}
 +\sum_sT^{(s)}_{\mu\nu}.
\end{equation}
Equation \eqref{eq:einstein-equation} is recovered from
\eqref{eq:effective-action}; the stronger statement that
\eqref{eq:effective-action} is uniquely selected by the master theory remains
a matching problem.

\subsection{Scalar and gauge variations}

Introduce dimensionless scalar charges
\begin{equation}\label{eq:scalar-charges}
 \alpha_s(\phi):=\mpl\frac{\dd\log A_s}{\dd\phi},
 \qquad
 d_I^{B}(\phi):=\mpl\frac{\dd\log B_I}{\dd\phi}.
\end{equation}
The superscript distinguishes a gauge-kinetic slope from the response of a
measured dimensionless constant. In the convention
\(B_I=g_I^{-2}\), one has
\(\mpl\partial_\phi\log g_I^2=-d_I^B\). Threshold corrections and
matter-mass responses require their own matching derivatives; they cannot
be inferred by assigning the same sign to every coefficient.
With the stress convention \eqref{eq:stress-definition}, variation of the
matter metrics gives
\begin{equation}\label{eq:matter-action-scalar-variation}
 \frac1{\sqrt{-g}}\frac{\delta S_s}{\delta\phi}
 =\frac{\alpha_s(\phi)}{\mpl}T_{(s)},
 \qquad T_{(s)}=g^{\mu\nu}T^{(s)}_{\mu\nu}.
\end{equation}
After integration by parts, the scalar equation is
\begin{equation}\label{eq:scalar-field-equation}
 \Box\phi-V_{,\phi}
 -\sum_I\frac{B_{I,\phi}}4F^I_{\mu\nu}F_I^{\mu\nu}
 +\sum_s\frac{\alpha_s}{\mpl}T_{(s)}=0.
\end{equation}
The gauge variation, including a possible charged current \(J_I^\nu\), is
\begin{equation}\label{eq:gauge-field-equation}
 D_\mu\!\left(B_I(\phi)F_I^{\mu\nu}\right)=J_I^\nu.
\end{equation}
Here the current convention is
\(J_{I,s}^\nu=-(\sqrt{-g})^{-1}\delta S_s/\delta A^I_\nu\),
with \(J_I^\nu=\sum_sJ_{I,s}^\nu\); gauge arguments of the matter
action are implicit when charged fields are present.
Thus the Yang--Mills equation is canonical on a constant-\(B_I\) branch and
has a scalar-dependent effective coupling otherwise. This is the explicit
cosmological interface with the conditional gauge recovery of Paper~I.

\subsection{Exchange identities}

Diffeomorphism covariance and \eqref{eq:matter-action-scalar-variation}
imply
\begin{equation}\label{eq:matter-exchange}
 \nabla_\mu T_{(s)}^{\mu}{}_{\nu}
 =\frac{\alpha_s}{\mpl}T_{(s)}\nabla_\nu\phi
   -\sum_I F^I_{\nu\lambda}J_{I,s}^{\lambda}.
\end{equation}
The Lie-algebra contraction in the last term is understood. With the
current convention above, a gauge-covariant diffeomorphism has
\(\delta A^I_\mu=\xi^\lambda F^I_{\lambda\mu}\), up to a gauge
variation, which fixes its sign. For neutral matter or a vanishing
gauge-force exchange, the last term is zero. The scalar and gauge stress
tensors carry the opposite exchanges, so the total stress tensor in
\eqref{eq:einstein-equation} is conserved. A model
that inserts \(A_s(\phi)\) into particle masses but keeps each matter stress
tensor separately conserved would violate this identity.

\section{Homogeneous cosmological reduction}
\label{sec:background}

\subsection{Geometry and matter}

Take a spatially flat Friedmann--Lema\^itre--Robertson--Walker metric
\begin{equation}\label{eq:flrw-metric}
 \dd s^2=-\dd t^2+a^2(t)\dd\mathbf x^2,
 \qquad H=\frac{\dot a}{a},
\end{equation}
and a homogeneous scalar \(\phi(t)\). The background branch assumes no
mean gauge-force energy exchange in the separately modeled fluids;
otherwise its continuity equations require that additional transfer.
Isotropy excludes a homogeneous
ordinary vector expectation unless a specially arranged multiplet is used;
we therefore include the background gauge energy in an effective radiation
fluid. The scalar density and pressure are
\begin{equation}\label{eq:scalar-density-pressure}
 \rho_\phi=\frac12\dot\phi^2+V(\phi),
 \qquad p_\phi=\frac12\dot\phi^2-V(\phi).
\end{equation}

For clarity, first use one pressureless matter sector with constant charge
\(\alpha\) and one uncoupled radiation sector. Equations
\eqref{eq:einstein-equation}, \eqref{eq:scalar-field-equation}, and
\eqref{eq:matter-exchange} become
\begin{align}
 3\mpl^2H^2
 &=\rho_m+\rho_r+\frac12\dot\phi^2+V,
 \label{eq:friedmann}\\
 -2\mpl^2\dot H
 &=\rho_m+\frac43\rho_r+\dot\phi^2,
 \label{eq:raychaudhuri}\\
 \ddot\phi+3H\dot\phi+V_{,\phi}
 &=-\frac{\alpha}{\mpl}\rho_m,
 \label{eq:homogeneous-scalar}\\
 \dot\rho_m+3H\rho_m
 &=+\frac{\alpha}{\mpl}\dot\phi\rho_m,
 \label{eq:matter-continuity}\\
 \dot\rho_r+4H\rho_r&=0.
 \label{eq:radiation-continuity}
\end{align}
The signs in \eqref{eq:homogeneous-scalar} and
\eqref{eq:matter-continuity} are paired: energy gained by the scalar is lost
by matter. Changing the definition of \(A(\phi)\) can reverse both signs,
but not one without the other.

\subsection{Constraint propagation}

\begin{proposition}[Propagation of the Friedmann constraint]
\label{prop:constraint-propagation}
Suppose \eqref{eq:raychaudhuri}--\eqref{eq:radiation-continuity} hold on an
interval and define
\begin{equation}\label{eq:constraint-definition}
 \mathcal C(t):=3\mpl^2H^2-\rho_m-\rho_r-\frac12\dot\phi^2-V(\phi).
\end{equation}
Then \(\dot{\mathcal C}=0\). Hence
\(\mathcal C(t_0)=0\) implies \eqref{eq:friedmann} throughout the interval.
\end{proposition}

\begin{proof}
Differentiate \eqref{eq:constraint-definition}:
\begin{align}
 \dot{\mathcal C}
 &=6\mpl^2H\dot H-\dot\rho_m-\dot\rho_r
 -\dot\phi\ddot\phi-V_{,\phi}\dot\phi.
 \label{eq:constraint-derivative-a}
\end{align}
Use \eqref{eq:matter-continuity} and
\eqref{eq:radiation-continuity} in the density terms and
\eqref{eq:homogeneous-scalar} in the scalar terms. The two exchange terms
\(\pm\alpha\dot\phi\rho_m/\mpl\) cancel. The remainder is
\begin{align}
 \dot{\mathcal C}
 &=6\mpl^2H\dot H+3H\rho_m+4H\rho_r+3H\dot\phi^2\notag\\
 &=3H\left(2\mpl^2\dot H+\rho_m+\frac43\rho_r+\dot\phi^2\right)=0
 \label{eq:constraint-derivative-b}
\end{align}
by \eqref{eq:raychaudhuri}.
\end{proof}

The proposition is both a consistency theorem and a numerical diagnostic.
It does not determine the value of the constraint; one initial condition must
satisfy \eqref{eq:friedmann}.

\subsection{Positivity of densities}

Equation \eqref{eq:radiation-continuity} integrates to
\begin{equation}\label{eq:radiation-solution}
 \rho_r(t)=\rho_r(t_0)
 \exp\!\left[-4\int_{t_0}^tH(s)\,\dd s\right]\geq0.
\end{equation}
Similarly,
\begin{equation}\label{eq:matter-solution}
 \rho_m(t)=\rho_m(t_0)
 \exp\!\left[-3\int_{t_0}^tH(s)\,\dd s
 +\frac{\alpha}{\mpl}(\phi(t)-\phi(t_0))\right]\geq0.
\end{equation}
Thus nonnegative initial fluid densities stay nonnegative while the solution
exists. Positivity of \(\rho_\phi\) additionally follows if \(V\geq0\).

\subsection{Autonomous system for an exponential branch}
\label{sec:autonomous}

\subsubsection{Dimensionless variables}

Set \(\alpha=0\) and choose
\begin{equation}\label{eq:exponential-potential}
 V(\phi)=V_0\exp\!\left(-\lambda\frac{\phi}{\mpl}\right),
 \qquad V_0>0.
\end{equation}
In this section we restrict the background to the uncoupled branch
\(\alpha=0\). The matter-exchange terms in the preceding section remain
necessary when \(\alpha\ne0\). Normalize the dimensionless scale factor to
\(a(t_0)=1\) at the present epoch. For an expanding solution, define
\(N=\log a\) and
\begin{equation}\label{eq:autonomous-variables}
 x=\frac{\dot\phi}{\sqrt6\mpl H},
 \qquad y=\frac{\sqrt V}{\sqrt3\mpl H},
 \qquad r=\frac{\rho_r}{3\mpl^2H^2}.
\end{equation}
The density fractions are
\begin{equation}\label{eq:density-fractions}
 \Omega_\phi=x^2+y^2,
 \qquad \Omega_r=r,
 \qquad \Omega_m=1-x^2-y^2-r.
\end{equation}
The equations of state are
\begin{equation}\label{eq:equations-of-state}
 w_\phi=\frac{x^2-y^2}{x^2+y^2},
 \qquad w_{\rm eff}=x^2-y^2+\frac r3.
\end{equation}
When using SI data, let \(\rho_{E,i}\) denote energy density and let
\(p_i\) denote pressure, both in \(\mathrm{J\,m^{-3}}\). Then
\begin{equation}\label{eq:cosmo-si-conversion}
 H_{\rm SI}^2=\frac{8\pi G}{3c^2}\sum_i\rho_{E,i},
 \qquad
 \Omega_i=\frac{8\pi G\,\rho_{E,i}}{3c^2H_{\rm SI}^2},
 \qquad w_i=\frac{p_i}{\rho_{E,i}}\quad(\rho_{E,i}\ne0).
\end{equation}
The sum includes every background energy component on the stated branch.
If a density is reported in mass-equivalent units, first multiply it by
\(c^2\). Convert a Hubble rate reported in
\(\mathrm{km\,s^{-1}\,Mpc^{-1}}\) to \(\mathrm{s^{-1}}\) by multiplying
its numerical value by \(10^3/(1\,\mathrm{Mpc}/\mathrm m)\). Ratios such
as \(H/H_0\) are unchanged when both rates use the same convention.

\subsubsection{Derivation of the system}

Raychaudhuri's equation gives
\begin{equation}\label{eq:hubble-log-derivative}
 \frac{H'}H=-\frac32(1+w_{\rm eff}),
\end{equation}
where a prime denotes \(\dd/\dd N\). Differentiate \(x\), use
\(\ddot\phi=-3H\dot\phi-V_{,\phi}\), and note that
\(-V_{,\phi}/(\sqrt6\mpl H^2)=\sqrt{3/2}\lambda y^2\). This yields
\begin{equation}\label{eq:x-prime}
 x'=-3x+\sqrt{\frac32}\lambda y^2
 +\frac32(1+w_{\rm eff})x.
\end{equation}
Since \(V'/V=-\lambda\phi'/\mpl=-\sqrt6\lambda x\), differentiation of
\(y\) gives
\begin{equation}\label{eq:y-prime}
 y'=-\sqrt{\frac32}\lambda xy
 +\frac32(1+w_{\rm eff})y.
\end{equation}
Finally, \(\rho_r'/\rho_r=-4\) and
\eqref{eq:hubble-log-derivative} imply
\begin{equation}\label{eq:r-prime}
 r'=r[-4+3(1+w_{\rm eff})].
\end{equation}
Equations \eqref{eq:x-prime}--\eqref{eq:r-prime}, together with
\eqref{eq:hubble-log-derivative}, are the system integrated in
Section~\ref{sec:simulation}.

For comparison, retaining a constant nonzero \(\alpha\) would add
\(-\sqrt{3/2}\,\alpha\Omega_m\) to the right-hand side of
\eqref{eq:x-prime} and would give
\(\Omega_m'=(3w_{\rm eff}+\sqrt6\alpha x)\Omega_m\).
The equations for \(y\) and \(r\) keep their displayed form. Thus the
uncoupled critical points below cannot be imported into the coupled branch
without recomputing the critical-point equations and their Jacobian.

\subsubsection{Invariant physical simplex}

\begin{proposition}[Forward invariance]
\label{prop:physical-simplex}
Let
\begin{equation}\label{eq:physical-simplex}
 \mathcal D=\{(x,y,r):y\geq0,\ r\geq0,\ x^2+y^2+r\leq1\}.
\end{equation}
For the uncoupled system \eqref{eq:x-prime}--\eqref{eq:r-prime}, a solution
starting in \(\mathcal D\) remains in \(\mathcal D\) for as long as it
exists.
\end{proposition}

\begin{proof}
The equation for \(y\) has the form \(y'=y f(x,y,r)\), so uniqueness prevents
a trajectory with \(y\geq0\) from crossing through \(y=0\). Likewise
\(r'=r g(x,y,r)\) preserves \(r\geq0\). It remains to check the matter
boundary. From \(\rho_m'=-3\rho_m\) and the definition of \(\Omega_m\),
\begin{equation}\label{eq:omega-m-prime}
 \Omega_m'=3w_{\rm eff}\Omega_m.
\end{equation}
Hence \(\Omega_m=0\) is invariant and a nonnegative initial
\(\Omega_m\) cannot cross it under uniqueness. Therefore
\(x^2+y^2+r\leq1\) is preserved.
\end{proof}

Because \(\mathcal D\) is compact and the vector field is smooth, every
solution with data in \(\mathcal D\) exists for all finite \(N\)-intervals.
This is a background ODE statement, not a proof of nonlinear spacetime
stability.

\section{Dark-sector limits, stability, and propagation}
\label{sec:dark-limits}

\subsection{Rapid oscillations and a matter-like average}

Suppose the scalar is near a stable quadratic minimum,
\begin{equation}\label{eq:quadratic-minimum}
 V(\phi)=\frac12m^2\phi^2+O(m^2\phi^3/\Lambda),
 \qquad m^2>0.
\end{equation}
When \(m\gg H\) and interactions are negligible over one oscillation, the
equation is
\begin{equation}\label{eq:oscillator-equation}
 \ddot\phi+3H\dot\phi+m^2\phi=0.
\end{equation}
Introduce \(u=a^{3/2}\phi\). Direct differentiation gives
\begin{equation}\label{eq:rescaled-oscillator}
 \ddot u+\left[m^2-\frac32\dot H-\frac94H^2\right]u=0.
\end{equation}
Let \(\omega^2=m^2-\frac32\dot H-\frac94H^2>0\).
Under adiabatic conditions \(|\dot\omega|/\omega^2\ll1\) and controlled
higher derivatives, WKB theory yields
\begin{equation}\label{eq:wkb-scalar}
 \phi(t)=\frac{A_0a^{-3/2}(t)}{\sqrt{\omega(t)}}
 \left[\cos\!\left(\int_{t_0}^t\omega(s)\,\dd s+\delta\right)
 +O(\epsilon_{\rm ad})\right].
\end{equation}
Here \(A_0\) has mass dimension \(3/2\), and \(\epsilon_{\rm ad}\) bounds
the dimensionless amplitude error on the stated interval. Replacing the
phase integral by \(mt\) also requires a bound on its accumulated error;
small instantaneous \(H/m\) alone does not give such a bound on arbitrary
long times. The oscillating-field interpretation is consistent with
\cite{Marsh2016,Hui2017}.
With local phase averaging, or a window whose endpoint errors are
controlled as explained in the appendix,
\begin{equation}\label{eq:virial-average}
 \left\langle\dot\phi^2\right\rangle
 =m^2\left\langle\phi^2\right\rangle+O(H/m)\rho_\phi.
\end{equation}
Therefore
\begin{equation}\label{eq:oscillating-average}
 \langle p_\phi\rangle=O(H/m)\langle\rho_\phi\rangle,
 \qquad
 \frac{\dd\log\langle\rho_\phi\rangle}{\dd\log a}
 =-3+O(H/m).
\end{equation}
This is the mathematical basis for a dark-matter-like background. Structure
formation additionally requires an acceptable effective sound speed and
de Broglie scale; background scaling alone is insufficient.

\subsection{Slow roll and negative pressure}
The exponential-potential branch is compared with the scaling-field analysis
of \cite{FerreiraJoyce1998}; it does not supply unique initial conditions.

For the uncoupled branch \(\alpha=0\), suppose instead that \(H>0\),
\(V>0\), and
\begin{equation}\label{eq:slow-roll-conditions}
 \dot\phi^2\ll V,
 \qquad |\ddot\phi|\ll3H|\dot\phi|,
\end{equation}
then
\begin{equation}\label{eq:slow-roll-equations}
 3H\dot\phi\simeq-V_{,\phi},
 \qquad w_\phi\simeq-1+\frac{\dot\phi^2}{V}.
\end{equation}
For scalar domination and the exponential potential,
\begin{equation}\label{eq:exponential-slow-roll-w}
 1+w_\phi\simeq\frac{\lambda^2}{3}.
\end{equation}
The matter source must be retained if this approximation is used outside
the uncoupled branch. In fact, the exact scalar equation gives
\begin{equation}\label{eq:slow-roll-source-remainder}
 3H\dot\phi+V_{,\phi}
 =-\ddot\phi-\frac{\alpha\rho_m}{\mpl}.
\end{equation}
Consequently the leading coupled reduction is
\(3H\dot\phi\simeq -V_{,\phi}-\alpha\rho_m/\mpl\).
Small acceleration and potential domination alone do not remove the
second term.

One can make the error in omitting this source explicit. At a point
where \(V_{,\phi}\ne0\), assume
\[
 |\ddot\phi|\le\epsilon_a\,3H|\dot\phi|,\qquad
 |\alpha\rho_m/\mpl|\le\epsilon_m|V_{,\phi}|,\qquad
 0\le\epsilon_a<1,\quad\epsilon_m\ge0.
\]
Writing \(A=3H\dot\phi\) and \(B=V_{,\phi}\), the exact equation implies
\(|A+B|\le\epsilon_a|A|+\epsilon_m|B|\). Since
\(|A|\le|B|+|A+B|\), it follows that
\begin{equation}\label{eq:slow-roll-source-error}
 \frac{|3H\dot\phi+V_{,\phi}|}{|V_{,\phi}|}
 \le\frac{\epsilon_a+\epsilon_m}{1-\epsilon_a}.
\end{equation}
This is a pointwise error estimate under the stated local assumptions;
it is not a bound on accumulated trajectory error. With
\(x_{\rm kin}=\dot\phi^2/(2V)\ge0\), the equation-of-state approximation
also has the exact remainder
\[
 1+w_\phi=\frac{2x_{\rm kin}}{1+x_{\rm kin}},\qquad
 \left|(1+w_\phi)-\frac{\dot\phi^2}{V}\right|
 =\frac{2x_{\rm kin}^2}{1+x_{\rm kin}}.
\]
Equation~\eqref{eq:exponential-slow-roll-w} requires scalar domination
as well as small acceleration, kinetic energy and matter-source error.
Near \(V_{,\phi}=0\), the normalized estimate
\eqref{eq:slow-roll-source-error} is inapplicable; the absolute identity
\eqref{eq:slow-roll-source-remainder} remains valid.
Acceleration requires \(w_{\rm eff}<-1/3\). A small \(\lambda\) can satisfy
this condition, but then fifth-force and radiative-stability constraints on
a light scalar become important. The same scalar cannot be declared both a
coherently oscillating cold component and a slowly rolling dark-energy
component at the same epoch without a multi-scale potential or multiple
branches whose consistency is shown explicitly.

\subsection{No automatic solution of the cosmological-constant problem}
The distinction between dynamical dark energy and the vacuum-energy problem
is essential \cite{PeeblesRatra2003}.

Adding a constant \(V_0\) shifts the stress tensor by
\begin{equation}\label{eq:vacuum-stress}
 T^{(V_0)}_{\mu\nu}=-V_0g_{\mu\nu}.
\end{equation}
The stochastic equilibrium or HJB ergodic constant can be absorbed into an
effective cosmological term only after the zero of the effective action and
its gravitational coupling have been fixed. Such a redefinition does not
explain why the renormalized observed value is small. A selection mechanism
must compare physically normalized branches and control radiative
corrections; otherwise it merely renames the parameter.

For orientation, a flat reference universe gives
\(\rho_\Lambda=3\mpl^2 H_0^2(1-\Omega_m-\Omega_r)\).
At \(H_0=67.4\,{\rm km\,s^{-1}\,Mpc^{-1}}\), \(\Omega_m=0.315\)
\cite{Planck2018Cosmo}, and \(\Omega_r=9.2\times10^{-5}\), the vacuum
scale is \(\rho_\Lambda^{1/4}\simeq2.24\,{\rm meV}\). This is the residual
that a gravitational matching calculation would need to explain.
An additive normalization of the probability law cancels between its
numerator and denominator on a fixed geometry. By contrast the metric
variation of the matter action produces \eqref{eq:vacuum-stress} and
contributes to the expansion.

\subsection{Linear stability and propagation speeds}
\label{sec:stability}

\subsubsection{Einstein-frame scalar and tensor modes}

For the two-derivative Einstein-frame action
\eqref{eq:effective-action} with positive canonical scalar kinetic term, the
high-frequency scalar quadratic action has the principal form
\begin{equation}\label{eq:scalar-principal-action}
 S_{\delta\phi}^{(2)}\supset\frac12\int a^3\left[
 (\delta\dot\phi)^2-a^{-2}|\nabla\delta\phi|^2\right]\dd t\,\dd^3x.
\end{equation}
Thus the principal kinetic coefficient is positive and
\begin{equation}\label{eq:scalar-sound-speed}
 c_s^2=1.
\end{equation}
The transverse-traceless tensor perturbation
\(g_{ij}=a^2(\delta_{ij}+h_{ij}^{\rm TT})\) has quadratic action
\begin{equation}\label{eq:tensor-quadratic-action}
 S_T^{(2)}=\frac{\mpl^2}{8}\int a^3\left[
 \dot h_{ij}^{\rm TT}\dot h_{ij}^{\rm TT}
 -a^{-2}\partial_kh_{ij}^{\rm TT}\partial_kh_{ij}^{\rm TT}
 \right]\dd t\,\dd^3x,
\end{equation}
so
\begin{equation}\label{eq:tensor-stability}
 Q_T=\frac{\mpl^2}{8}>0,
 \qquad c_T^2=1.
\end{equation}
Potential curvature determines low-frequency tachyonic behavior through
\(V_{,\phi\phi}\); it does not alter the principal sound speed.

\subsubsection{Jordan-frame comparison}

Consider the more general two-derivative action
\begin{equation}\label{eq:jordan-action}
 S_J=\int\sqrt{-g}\left[
 \frac{\mpl^2}{2}F(\phi)R
 -\frac12K(\phi)(\partial\phi)^2-V(\phi)\right]\dd^4x.
\end{equation}
For \(F>0\), the conformal transformation \(g^E_{\mu\nu}=F g_{\mu\nu}\)
gives an Einstein-frame kinetic coefficient
\begin{equation}\label{eq:einstein-frame-kinetic}
 K_E(\phi)=\frac{K(\phi)}{F(\phi)}
 +\frac{3\mpl^2}{2}\left(\frac{F_{,\phi}}{F}\right)^2.
\end{equation}
A necessary two-derivative no-ghost condition is
\begin{equation}\label{eq:jordan-no-ghost}
 F(\phi)>0,
 \qquad K_E(\phi)>0.
\end{equation}
The simple conformal scalar--tensor theory still has \(c_T=1\). Higher
derivative operators in \eqref{eq:higher-operators} require a new degeneracy
and stability analysis; one cannot infer their absence of ghosts from
\eqref{eq:jordan-no-ghost}.

\subsubsection{Matter perturbations and effective force}

On subhorizon scales and for a light scalar, a nonrelativistic density
perturbation sources approximately
\begin{equation}\label{eq:quasistatic-scalar}
 \left(\frac{k^2}{a^2}+m_\phi^2\right)\delta\phi
 \simeq-\frac{\alpha\rho_m}{\mpl}\delta_m,
\end{equation}
with the sign fixed by \eqref{eq:scalar-field-equation}.
Here \(m_\phi^2=V_{,\phi\phi}\) on the constant-charge branch, and
the metric source and time derivatives must be negligible in comparison
with the retained terms, as specified in
Appendix~\ref{app:perturbations}. Substitution
into the matter Euler equation gives a scale-dependent gravitational response
of the schematic form
\begin{equation}\label{eq:effective-newton}
 G_{\rm eff}(k,a)
 =G\left[1+\frac{2\alpha^2k^2}{k^2+a^2m_\phi^2}\right].
\end{equation}
Equation \eqref{eq:effective-newton} is conditional on the quasistatic,
single-species, weak-coupling approximation. A comparison with redshift-
space distortions or lensing must solve the full coupled perturbation system
and account for composition and screening.

\section{Laboratory observables from the same scalar}
\label{sec:laboratory}

\subsection{Static fifth force}
The charge conventions are compared with dilaton and inverse-square-law
tests \cite{DamourDonoghue2010,Adelberger2003}.

Let a body \(A\) have scalar charge
\begin{equation}\label{eq:body-charge}
 \alpha_A:=\mpl\frac{\partial\log m_A(\phi)}{\partial\phi}.
\end{equation}
Exchange of a scalar of mass \(m_\phi\) between two weakly gravitating bodies
gives
\begin{equation}\label{eq:yukawa-potential}
 U_{AB}(r)=-\frac{Gm_Am_B}{r}
 \left[1+2\alpha_A\alpha_B\e^{-m_\phi r}\right]
\end{equation}
with the present reduced-Planck normalization. Differentiation produces the
Yukawa force factor \((1+m_\phi r)\e^{-m_\phi r}\).
For SI calculations with scalar rest mass \(m_{\phi,\rm SI}\) in kilograms,
define the force range \(\lambda_\phi=\hbar/(m_{\phi,\rm SI}c)\) and
replace \(m_\phi r\) in both the exponential and the force factor by
\(r_{\rm SI}/\lambda_\phi\). If the input is the rest energy \(E_\phi\),
use \(\lambda_\phi=\hbar c/E_\phi\), with \(E_\phi\) expressed in joules
when using SI values of \(\hbar\) and \(c\).

For two test bodies \(A,B\) falling toward a source \(E\), the leading Eotvos
parameter is
\begin{equation}\label{eq:eotvos-parameter}
 \eta_{AB}\simeq
 2\alpha_E(\alpha_A-\alpha_B)
 (1+m_\phi r)\e^{-m_\phi r}.
\end{equation}
Universal \(\alpha_A=\alpha_B\) removes the leading composition difference
but not the universal inverse-square modification. Screening, finite source
size, and environmental dependence must be included when relevant.

\subsection{Varying constants and clocks}
Sensitivity coefficients and laboratory constraints must be supplied by
the relevant atomic calculations \cite{Arvanitaki2015,Safronova2018,Uzan2011}.

For each physically specified dimensionless constant \(X_I\), define
\(d_I=\mpl\partial_\phi\log X_I\) at the chosen background, with the
renormalization scale and matching convention held fixed. Then
\begin{equation}\label{eq:constant-response}
 \delta\log X_I=d_I\frac{\delta\phi}{\mpl}.
\end{equation}
For a clock transition \(a\), define sensitivity coefficients
\(K_{aI}=\partial\log\nu_a/\partial\log X_I\). A clock ratio obeys
\begin{equation}\label{eq:clock-response}
 \delta\log\frac{\nu_a}{\nu_b}
 =\sum_I(K_{aI}-K_{bI})d_I\frac{\delta\phi}{\mpl}
 =D_{ab}\frac{\delta\phi}{\mpl}.
\end{equation}
A cavity frequency has an analogous coefficient \(D_c\), including material
length and electromagnetic responses. These coefficients are not arbitrary
fit parameters once the microscopic coupling and atomic or solid-state
structure are declared.

\subsection{Oscillatory scalar frequency}

A coherently oscillating nonrelativistic scalar has angular frequency close
to its mass in natural units,
\begin{equation}\label{eq:scalar-frequency}
 \omega_\phi\simeq m_\phi,
 \qquad f_\phi=\frac{m_\phi c^2}{2\pi\hbar}.
\end{equation}
Its finite velocity dispersion broadens the line by a relative amount of
order \(v^2\), setting a coherence time of order
\begin{equation}\label{eq:coherence-time}
 \tau_{\rm coh}\sim\frac{2\pi}{m_\phi v^2}.
\end{equation}
The precise line profile depends on the phase-space distribution. A
laboratory search should therefore compare both coherent-line and stochastic-
narrowband likelihoods.

\section{A cross-spectral prediction shared by cosmology and metrology}
\label{sec:prediction}

\subsection{Linear response vector}

Collect \(p\) measured channels in a vector
\begin{equation}\label{eq:response-vector}
 \mathbf y(t)=\mathbf d\,\frac{\phi(t)}{\mpl}+\mathbf n(t),
 \qquad \mathbf d=(d_1,\ldots,d_p)^{\mathsf T}.
\end{equation}
The channels may include clock ratios, cavities, accelerometers, torsion
balances, pulsar timing residuals after a specified transfer function, and an
independently defined Bell visibility. If the response is not instantaneous,
replace \(d_i\) by a calibrated transfer function \(d_i(f)\).

Let \(\mathbf S_y(f)\) be the cross-spectral matrix. If the instrument noise
is uncorrelated with \(\phi\), then
\begin{equation}\label{eq:spectral-matrix}
 \mathbf S_y(f)=\frac{S_\phi(f)}{\mpl^2}
 \mathbf d(f)\mathbf d(f)^\dagger+\mathbf S_n(f).
\end{equation}
After subtracting or jointly modeling \(\mathbf S_n\), the scalar component
has rank one wherever the common field has nonzero power and the response
is nonzero. This assumes that all channels sample one coherent field
amplitude, possibly through known transfer functions. Spatially separated
instruments require the coherence check in
Appendix~\ref{app:frozen-observation-tests}.

\begin{theorem}[Rank-one common-spectrum prediction]
\label{thm:rank-one}
Assume the linear model \eqref{eq:response-vector}, stationary second moments,
and zero scalar--noise and cross-instrument noise spectra. At every frequency
where \(S_\phi(f)>0\) and \(\mathbf d(f)\ne0\), the signal
cross-spectral matrix has rank one and
satisfies
\begin{equation}\label{eq:vanishing-minors}
 S_{ij}^{(\phi)}S_{k\ell}^{(\phi)}
 -S_{i\ell}^{(\phi)}S_{kj}^{(\phi)}=0
\end{equation}
for all indices. If \(d_r(f)\neq0\) and \(d_j(f)\neq0\), then
\begin{equation}\label{eq:spectral-ratios}
 \frac{S_{ir}^{(\phi)}(f)}{S_{jr}^{(\phi)}(f)}
 =\frac{d_i(f)}{d_j(f)}.
\end{equation}
\end{theorem}

\begin{proof}
Fourier transformation gives
\(\widetilde{\mathbf y}=\mathbf d\widetilde\phi/\mpl+\widetilde{\mathbf n}\).
Taking the expectation of the outer product and using the assumed vanishing
cross terms yields the scalar component in \eqref{eq:spectral-matrix}. An
outer product of one nonzero vector has rank one. Every \(2\times2\) minor
therefore vanishes, proving \eqref{eq:vanishing-minors}. Division of two
entries with a common reference factor proves \eqref{eq:spectral-ratios}.
\end{proof}

The theorem provides several ways to falsify the one-scalar linear branch:
inconsistent support, a spectral matrix of signal rank greater than one,
phases incompatible with calibrated transfer functions, or ratios that fail
\eqref{eq:spectral-ratios}. Common environmental noise can also be rank one,
so environmental monitors and independently calibrated noise are essential.
Additional locations can test propagation and reject local disturbances,
but they do not automatically share one field amplitude. The relation is
also obeyed by other linear single-scalar models and is not, on its own,
evidence for the microscopic origin proposed here.

\subsection{Connection to cosmological observables}

The same couplings that enter clocks and fifth forces also alter cosmological
mass evolution and perturbations. In a fully matched model, a posterior for
\(\alpha_s,d_I,m_\phi\) obtained from laboratory data must be propagated to
\eqref{eq:matter-continuity}, \eqref{eq:effective-newton}, and the background
potential. Conversely, a cosmological parameter choice that requires a
laboratory-excluded unscreened coupling is inconsistent. Treating the two
datasets with unrelated coupling symbols would destroy the proposed
unification.
Appendix~\ref{app:frozen-observation-tests} turns this requirement into
a finite test. It separates the response predicted before observation from
the unknown common signal amplitude, derives a distance between competing
response directions, and includes spatial coherence and calibration error.
Published clock--cavity searches motivate the instrumentation; their bounds
are not treated as detections of the present model.

\subsection{An optional Bell-visibility channel}

Paper~IV explains why a classical shared scalar does not itself generate
quantum entanglement. Once a quantum source and local instruments exist, the
same scalar may perturb source or detector parameters:
\begin{equation}\label{eq:bell-visibility-response}
 \delta v(t)=d_v\frac{\delta\phi(t)}{\mpl}+n_v(t).
\end{equation}
Then \(v\) joins \(\mathbf y\) in \eqref{eq:response-vector}. This predicts
a common line or band, not superluminal signalling; setting-conditioned
marginals must remain independent of the remote choice. The coefficient
\(d_v\) requires a source-and-detector calculation and may be zero.

\section{Numerical examples and conditional signatures}
\label{sec:simulation}

\subsection{Initial-value design}

The numerical example integrates
\eqref{eq:x-prime}--\eqref{eq:r-prime} forward from
\begin{equation}\label{eq:simulation-initial-time}
 N_i=-8
\end{equation}
with \(x_i=0\), corresponding to a frozen scalar. The initial radiation to
matter ratio is obtained by backward scaling the declared present ratio:
\begin{equation}\label{eq:initial-radiation-ratio}
 \left.\frac{\Omega_r}{\Omega_m}\right|_{N_i}
 =\frac{\Omega_{r0}}{\Omega_{m0}}\e^{-N_i}.
\end{equation}
For \(\lambda=0.2\), \(\Omega_{r0}=9\times10^{-5}\), and
\(\Omega_{\phi0}=0.685\), a one-dimensional root solve selects \(y_i\) so
that the final scalar fraction equals the declared value. This background
example uses no supernova, baryon-acoustic-oscillation, growth, or clock fit. In particular,
the present \(w_\phi\) is an output rather than a second target.

Backward integration from a nearly slow-rolling present state is avoided.
The decaying mode of the forward problem grows under time reversal and can
create an artificial early kinetic-dominated solution. The forward frozen
initialization is numerically and physically better conditioned.

\subsection{Results}

\begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{scalar_cosmology_background.png}
 \caption{Synthetic background solution for the declared exponential branch.
 Top left: density fractions. Top right: scalar equation of state. Bottom
 left: expansion shift relative to flat \(\Lambda\)CDM with the same present
 density fractions. Bottom right: independent matter and radiation
 conservation diagnostics using the separately evolved Hubble variable.
 The figure is a reproducible model calculation, not an observational fit.}
 \label{fig:cosmology}
\end{figure}

The scalar fraction begins below \(4.5\times10^{-11}\) at \(N=-8\) and
reaches \(0.685\) by construction. The computed equation of state remains
between \(-1\) and approximately \(-0.994\). Over the simulated interval,
the largest absolute fractional expansion difference from the comparison
\(\Lambda\)CDM curve is approximately \(1.1\times10^{-3}\). These values
are read from the generated CSV rather than copied into the numerical method.
The small departure shows that a background can be close to \(\Lambda\)CDM;
it does not establish consistency with the full cosmological likelihood.

The density simplex closes to floating-point precision because
\(\Omega_m\) is defined from the Friedmann constraint. This algebraic
identity is supplemented by the separately evolved density and Hubble
system in Appendix~\ref{app:cosmo-independent-constraint}. Its normalized
constraint residual decreases under tolerance refinement; the published
background panel instead shows independent matter and radiation invariants.

\subsection{Synthetic tabletop cross spectra}

The second calculation injects
\begin{equation}\label{eq:synthetic-scalar-line}
 \frac{\phi(t)}{\mpl}=10^{-16}
 \cos(2\pi f_\phi t+0.41),
 \qquad f_\phi=0.017\ {\rm Hz},
\end{equation}
into four channels with coefficient vector
\begin{equation}\label{eq:synthetic-coefficients}
 \mathbf d=(1,-0.60,0.35,1.80),
\end{equation}
and independent Gaussian noise. The run uses sampling frequency
\(2\,{\rm Hz}\), duration \(8192\,{\rm s}\), Welch segments of 2048
samples, and seed \(20261007\).

\begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{synthetic_tabletop_correlations.png}
 \caption{Synthetic shared-scalar forecast. Left: a short time-domain segment
 from the clock and cavity channels. Right: cross-spectral magnitudes against
 clock A. The common line is injected by construction and only verifies the
 analysis pipeline.}
 \label{fig:tabletop}
\end{figure}

The negative clock coefficient produces a \(\pi\)-phase cross spectrum even
though Figure~\ref{fig:tabletop} plots magnitude. A real analysis must retain
the complex cross spectrum, as the generated CSV does. The force channel is
included only as a dimensionless response proxy; an instrument-specific
transfer function and units are required before comparison with data.

\subsection{Further cosmological examples and new signatures}
\label{sec:further-cosmology-examples}

\subsubsection{Radiation, matter, and scalar epochs as separate solutions}

The same equations contain qualitatively different histories.  If \(x=y=0\)
and \(r=1\), then \(w_{\rm eff}=1/3\) and \(a(t)\propto t^{1/2}\).  If
\(x=y=r=0\), then \(\Omega_m=1\), \(w_{\rm eff}=0\), and
\(a(t)\propto t^{2/3}\).  At the scalar-dominated point
\eqref{eq:scalar-fixed-point}, \(w_{\rm eff}=-1+\lambda^2/3\), so
\begin{equation}\label{eq:power-law-scalar-expansion}
 a(t)\propto t^{2/\lambda^2},
 \qquad \lambda^2<2\ \Longrightarrow\ \ddot a>0.
\end{equation}
These are exact background solutions of the idealized uncoupled system, not
claims that the universe passes through every point.  They provide useful
initialization tests: a code that cannot reproduce the three powers in
\eqref{eq:power-law-scalar-expansion} has a sign or normalization error.

\subsubsection{A thawing scalar near the cosmological-constant branch}

Take \(\lambda\ll1\) and initialize \(x_i=0\) deep in matter domination.
The scalar initially behaves like a cosmological constant because its
kinetic energy is negligible and \(V(\phi)\) changes slowly.  The variable
\(y=\sqrt V/(\sqrt3\mpl H)\) is not constant: during matter domination,
\(H\propto a^{-3/2}\), so a nearly frozen potential gives \(y\propto a^{3/2}\).
As the Hubble friction decreases, the field rolls and \(1+w_\phi\) grows.
On a fixed finite interval, with the initial potential normalization and
matter density matched to the \(\lambda=0\) comparison, the leading
nonzero changes are quadratic in \(\lambda\):
\begin{equation}\label{eq:thawing-leading-response}
 1+w_\phi(N)=O(\lambda^2)\,\Omega_\phi(N),
 \qquad
 \frac{\Delta H(N)}{H_{\Lambda{\rm CDM}}(N)}=O(\lambda^2).
\end{equation}
In the leading matter-dominated approximation, \(y^2(N)=y_i^2e^{3(N-N_i)}\).
Solving \(x'+3x/2=\sqrt{3/2}\lambda y^2\) with \(x(N_i)=0\) gives
\[
 x(N)=\frac{2}{9}\sqrt{\frac32}\lambda y^2(N)
       [1-e^{-9(N-N_i)/2}],
 \qquad
 1+w_\phi\simeq\frac{4}{27}\lambda^2\Omega_\phi
       [1-e^{-9(N-N_i)/2}]^2 .
\]
The last expression retains only the leading terms in the matter-dominated,
small-slope expansion; it is not uniform through scalar domination.
Outside that regime, the response must be obtained from the full autonomous
system. Its coefficient depends on the initial data and comparison interval,
and is not a universal constant.

\subsubsection{Oscillating scalar and a fuzzy-matter scale}

For a quadratic scalar with mass \(m_\phi\), the comoving Jeans scale in the
nonrelativistic regime is controlled by the gradient pressure.  A convenient
dimensional estimate is
\begin{equation}\label{eq:fuzzy-jeans-scale}
 k_J^4(a)\simeq 16\pi G\,a^4\rho_m m_\phi^2,
 \qquad
 \lambda_J(a)=\frac{2\pi a}{k_J(a)}.
\end{equation}
Modes with \(k\gg k_J\) are suppressed relative to pressureless matter.
Thus the oscillatory limit predicts not only \(\rho_\phi\propto a^{-3}\),
but also a scale-dependent transfer function.  The prediction is conditional
on the scalar being sufficiently cold, weakly self-interacting, and
subdominant during radiation domination; it is not fixed by the background
equation alone.

\subsubsection{Screened and unscreened fifth-force examples}
Screening is a separate nonlinear mechanism, not a consequence of the
linear response formulas \cite{KhouryWeltman2004}.

For an unscreened scalar, \eqref{eq:yukawa-potential} gives a direct inverse-
square correction at distances \(r\ll m_\phi^{-1}\).  In a chameleon-like
branch, hold fixed the conserved rest-mass density \(\rho_\ast\) of
nonrelativistic source particles in Einstein-frame coordinates, and write
their local energy density as \(\rho(\phi)=\rho_\ast A(\phi)\).
Here \(A>0\) is the mass factor in the matter action, normalized at a
specified reference field.  With the source distribution held fixed,
\(V_{\rm eff}(\phi;\rho_\ast)=V(\phi)+\rho_\ast A(\phi)\), and a stable
effective minimum satisfies
\begin{equation}\label{eq:chameleon-minimum}
 V_{,\phi}(\phi_{\rm min})
 +\rho_\ast A_{,\phi}(\phi_{\rm min})=0,
 \qquad
 m_{\rm eff}^2=V_{,\phi\phi}(\phi_{\rm min})
             +\rho_\ast A_{,\phi\phi}(\phi_{\rm min})>0.
\end{equation}
For a constant logarithmic charge,
\(A(\phi)=\exp[\alpha(\phi-\phi_{\rm ref})/\mpl]\), the matter terms are
\(\alpha\rho(\phi_{\rm min})/\mpl\) and
\(\alpha^2\rho(\phi_{\rm min})/\mpl^2\), respectively.  Thus constant
\(\alpha\) does not remove the matter contribution to the curvature.
The approximation \(m_{\rm eff}^2\simeq V_{,\phi\phi}\) requires that this
second contribution be negligible, or that \(A\) be consistently truncated
at linear order on the field interval used.  The dimensions agree:
\([\rho_\ast]=4\), \([A_{,\phi\phi}]=-2\), and \([m_{\rm eff}^2]=2\).
If the material redistributes in response to the scalar, its mechanical
response must also be included; the fixed-source curvature alone is then
insufficient.

Two environments can have different effective masses and Compton lengths.
A tabletop experiment can compare the same source under vacuum and gas
backfilling, but density-dependent electromagnetic, thermal and mechanical
backgrounds must be controlled separately.  Density dependence alone does
not identify a scalar force.  Screening must be derived from the nonlinear boundary-value
problem for the apparatus; inserting a Yukawa factor after the fact is not a
screening calculation.

\subsubsection{Transient variation of a dimensionless constant}
Localized scalar configurations provide another conditional clock signal
\cite{DereviankoPospelov2014}; no such event is assumed in our synthetic data.

Suppose a scalar defect or wave packet produces a localized profile
\begin{equation}\label{eq:transient-scalar-profile}
 \phi(t,\mathbf x)=\phi_0\,\operatorname{sech}^2\!\left(\frac{t-\mathbf n\cdot\mathbf x/v}{\tau}\right).
\end{equation}
Equation \eqref{eq:constant-response} predicts a synchronized transient in
clock ratios with arrival-time differences determined by \(\mathbf n/v\):
\begin{equation}\label{eq:transient-clock-response}
 \delta\log(\nu_a/\nu_b)=D_{ab}\frac{\phi_0}{M_{\rm Pl}}
 \operatorname{sech}^2\!\left(\frac{t-\mathbf n\cdot\mathbf x/v}{\tau}\right).
\end{equation}
The amplitude ratios are fixed by \(D_{ab}\), while the common time profile
is unknown.  A global clock network can fit the rank-one time series and test
the predicted propagation speed.  The scalar profile is a candidate signal,
not a consequence of the homogeneous cosmological solution.

\subsubsection{Gravitational-wave propagation and scalar mixing}

In the declared two-derivative Einstein-frame action, \(c_T=1\).  A varying
gauge kinetic function can nevertheless modulate the scalar stress and create
an additional breathing response in a detector if \(\phi\) couples to the
detector material.  In a weak coupling expansion, write
\begin{equation}\label{eq:gw-scalar-mixing}
 h_{\rm obs}(t)=h_{\rm TT}(t)+\zeta_A\frac{\phi(t)}{M_{\rm Pl}}
 +O(\zeta_A^2).
\end{equation}
The tensor arrival speed remains luminal in this branch, while a common
scalar line can be cross-correlated with atomic clocks.  A measured nonzero
dispersion in the tensor phase would instead constrain the higher-derivative
operators in \eqref{eq:higher-operators} and falsify the two-derivative
approximation used here.

\subsubsection{Neutrino-sector and dark-sector couplings}

If a neutrino mass matrix depends on \(\phi\),
\begin{equation}\label{eq:neutrino-scalar-coupling}
 M_\nu(\phi)=M_{\nu0}\left[\mathbf 1+\kappa_\nu\frac{\phi}{M_{\rm Pl}}+O(\phi^2)\right],
\end{equation}
then the phase difference in a two-flavor baseline acquires
\begin{equation}\label{eq:neutrino-phase-shift}
 \delta(\Delta\varphi)
 \simeq\frac{L}{2E}\,\delta(\Delta m^2_\nu),
 \qquad
 \delta(\Delta m^2_\nu)\propto\frac{\phi}{M_{\rm Pl}}.
\end{equation}
This offers a second low-energy channel for the same scalar spectrum.  It is
strongly constrained by oscillation coherence and must not be added to the
background equations unless the corresponding matter stress and exchange
terms are included.

\subsubsection{Joint prediction vector}

For a selected scalar branch, collect the leading responses into
\begin{equation}\label{eq:joint-prediction-vector}
 \mathbf q(f)=
 \left(\delta\log\frac{\nu_a}{\nu_b},\,\delta\log\nu_c,
 \frac{\delta F}{F_0},\,\delta v,\,h_{\rm scalar},
 \delta\Delta\varphi_\nu\right)^{\mathsf T}.
\end{equation}
At linear order, \(\mathbf q(f)=\mathbf D(f)\phi(f)/M_{\rm Pl}\).  All
two-by-two minors of the signal cross-spectrum therefore vanish after known
transfer functions are divided out.  A rank greater than one is a direct
test for additional fields or environmental contamination.  This is the
an economical conditional consistency test of the declared shared-scalar
branch because it compares existing instruments without requiring a new
high-energy machine. It becomes a discriminating test of the master
framework only when an independently derived restriction on
\(\mathbf D\) excludes competing models; allowing every component to be
refitted removes that distinction.

\section{Experimental programme and statistical discipline}
\label{sec:experiment}

\subsection{Low-cost hierarchy}

Clock, cavity and force measurements can probe the shared scalar coupling. The following measurements build up the required comparison in stages.
\begin{enumerate}[label=\arabic*.]
\item compare geographically separated clock ratios with different
sensitivity vectors;
\item add an optical or microwave cavity with independently calibrated
material response;
\item correlate with torsion-balance, atom-interferometer, accelerometer, and
environmental channels;
\item scan both coherent lines and stochastic narrow bands;
\item only after a candidate survives instrumental vetoes, compare its
coupling vector with equivalence-principle and cosmological bounds;
\item optionally include a Bell-source visibility channel while separately
checking no-signalling marginals.
\end{enumerate}

\subsection{Pre-registration and null hypotheses}

The following choices fix the statistical test before the target data are opened.
\begin{enumerate}[label=(\roman*)]
\item the frequency range and spectral resolution;
\item the coupling vector or a finite prior family;
\item timing corrections and allowed phase delays;
\item data-quality cuts and veto channels;
\item the statistic for the rank-one test;
\item the trials factor and confidence construction;
\item injection-recovery and time-slide procedures;
\item a treatment of calibration uncertainty.
\end{enumerate}
The relevant null is not simply independent white noise. It includes shared
power, temperature, magnetic, seismic, timing, and data-processing artifacts.

\subsection{Likelihood sketch}

For independent proper complex Gaussian Fourier vectors at the retained
nonexceptional bins \(f_k\), choose a fixed positive definite reference
covariance \(\mathbf C_{0,k}\) in the same Fourier convention and channel
units as \(\mathbf C_k\). Relative to this choice of density normalization,
the negative log likelihood is
\begin{equation}\label{eq:spectral-likelihood}
 -\log\mathcal L
 =\sum_k\left[
 \log\frac{\det\mathbf C_k}{\det\mathbf C_{0,k}}
 +\widetilde{\mathbf y}_k^\dagger
 \mathbf C_k^{-1}\widetilde{\mathbf y}_k\right]+\text{constant},
\end{equation}
where the positive definite total covariance is
\begin{equation}\label{eq:spectral-covariance-model}
 \mathbf C_k
 =\mathbf S_{n,k}
 +A_\phi s_k(\vartheta)\mathbf d_k\mathbf d_k^\dagger/\mpl^2.
\end{equation}
With the finite-segment convention in Appendix~\ref{app:spectral}, a
covariance entry has the units of the product of the two channel readings
per hertz. The signal term in \eqref{eq:spectral-covariance-model} must
have these same entrywise units, including any units in the transfer
coefficients \(\mathbf d_k\). A constant channel conversion \(\mathbf D\)
acts by \(\widetilde{\mathbf y}_k\mapsto\mathbf D\widetilde{\mathbf y}_k\)
and by congruence on both covariances. The determinant factors
\(\lvert\det\mathbf D\rvert^2\) cancel in the ratio, and the quadratic
form is unchanged. The reference is held fixed over the likelihood
comparison even when the noise covariance is estimated.

The scalar amplitude \(A_\phi\), line-shape parameters \(\vartheta\), noise
covariance, and calibration nuisance parameters must be inferred jointly.
A diagonal \(\mathbf S_n\) is justified only after cross-noise tests.
Real-valued zero and Nyquist bins use the real Gaussian normalization;
overlapping segments and correlated frequencies require a joint covariance
model. Appendix~\ref{app:spectral} gives the finite-segment likelihood and
its covariance-boundary calibration.

\subsection{Cosmic initial data, asymptotic futures, and the dark sector}
\label{sec:cosmic-origin-future-dark}

The preceding sections derive a Lorentzian effective branch and its
observables.  They do not, by themselves, answer three questions that are
often conflated: how a classical cosmological branch is selected, which
late-time attractor it approaches, and what microscopic sector accounts for
the gravitating matter.  This section gives the strongest statements that
follow from the declared equations and records the additional assumptions
needed for anything stronger.

\subsubsection{What ``cosmic origin'' means in the regulated theory}

Let
\begin{equation}\label{eq:cosmic-initial-state-space}
 \mathcal Y=(\phi,\dot\phi,\rho_r,\rho_m,H),\qquad
 \mathcal I_{\rm neq}\subset\mathcal Y
\end{equation}
denote the homogeneous state and an admissible, finite-energy initial set on
an initial hypersurface \(N=N_i\).  The regulated stochastic theory supplies a
probability law on initial data, whereas the Lorentzian branch supplies the
deterministic constraint evolution from each admissible realization.  The
interface is therefore the map
\begin{equation}\label{eq:cosmic-origin-interface}
 (\rho_{N_i},\mathcal I_{\rm neq})
 \longmapsto
 \{\mathcal Y(N):\mathcal Y(N_i)\in\mathcal I_{\rm neq},
                         \mathcal C(N_i)=0\},
\end{equation}
where \(\mathcal C\) is the Friedmann constraint. An explicitly specified
matching or selection dynamics may concentrate the initial law before
the classical branch becomes a useful description. Nonnegative entropy
production alone does not prove such concentration. This
is a precise meaning of an ``emergent'' cosmological beginning: it is a
transition from a regulated initial law to a Lorentzian solution, not a proof
of creation from a mathematically empty state.

\begin{proposition}[Future completeness of a homogeneous branch]
\label{prop:cosmic-origin}
Let \(V:\mathbb R\to[0,\infty)\) be \(C^2\), let \(\alpha\) be
constant, and use the pressureless-matter and uncoupled-radiation
equations \eqref{eq:raychaudhuri}--\eqref{eq:radiation-continuity}.
Take finite initial values with \(H_0>0\), \(\rho_{m,0},\rho_{r,0}\ge0\),
and the Friedmann constraint. There is a unique homogeneous solution
for all cosmic times \(t\ge t_0\). It stays expanding and satisfies
\begin{equation}\label{eq:cosmic-global-bounds15}
 \begin{gathered}
 \frac{H_0}{1+3H_0(t-t_0)}\le H(t)\le H_0,\\
 0\le\rho_m,\rho_r,V(\phi)\le3\mpl^2H_0^2,\qquad
 |\dot\phi|\le\sqrt6\,\mpl H_0 .
 \end{gathered}
\end{equation}
Moreover \(N=\log a\) tends to infinity as \(t\to\infty\).
A Borel initial probability law supported on these constraint data
therefore defines a law of future homogeneous solutions by the solution
map. This conclusion does not select the initial law or prove
past completeness, stability of inhomogeneous perturbations, or a bounce.
\end{proposition}

\begin{proof}
In cosmic time the first-order state is
\(Y=(\phi,v,\rho_m,\rho_r,H)\), with \(v=\dot\phi\).
Its vector field is locally Lipschitz because \(V\in C^2\).
Local existence and uniqueness follow from the ODE theorem.
The explicit density formulas preserve nonnegativity, and
Proposition~\ref{prop:constraint-propagation} preserves the constraint.
As long as \(H>0\), Raychaudhuri's equation and \(V\ge0\) give
\[
 -3H^2\le\dot H
 =-\frac{\rho_m+\frac43\rho_r+v^2}{2\mpl^2}\le0 .
\]
The upper bound also applies if the potential becomes negative, since
the potential drops out of the numerator. Integrating \(\dot H\le0\)
rules out a transition from contraction to expansion in this flat
canonical model, even a crossing with zero slope at its centre.
A transition from expansion to contraction is compatible with that sign.
The positive lower bound on \(H(t)\) claimed here uses the additional
assumption \(V\ge0\).
For the first inequality, subtract its numerator from twice the total
energy: the remainder is \(\rho_m+\frac23\rho_r+2V\ge0\).
Integrating \(-\dot H/H^2\le3\) gives the lower bound in
\eqref{eq:cosmic-global-bounds15}. It prevents a first zero of \(H\)
at any finite time. The constraint then bounds the densities, the
potential, and \(v\) as displayed. On every finite interval,
\[
 |\phi(t)|\le|\phi_0|+\sqrt6\,\mpl H_0(t-t_0).
\]
Thus the entire state stays in a compact subset of the domain of the
locally Lipschitz vector field. The standard continuation argument
extends the solution through every finite cosmic time.

Finally,
\[
 N(t)-N(t_0)=\int_{t_0}^tH(s)\,\dd s
 \ge\frac13\log[1+3H_0(t-t_0)]\longrightarrow\infty.
\]
Continuous dependence on initial data on each finite time interval
makes the path-valued solution map Borel. Its pushforward defines the
asserted probability law. No moment assumption is needed for this
samplewise existence statement; finite expected energy requires
corresponding integrability of the initial energy.
\end{proof}

The theorem supplies a verified evolution map for the stated homogeneous
branch. Its assumption \(V\ge0\) excludes the negative-vacuum branch
considered below. An externally specified matching map must still send
the regulated initial law into the constraint data of the theorem.

\subsubsection{A classification of late-time futures}

Suppose that the matter and radiation densities dilute and that the scalar
approaches a limiting value \(\phi_\infty\) with vanishing kinetic energy.
Define the residual effective cosmological constant by
\begin{equation}\label{eq:lambda-effective-future}
 \Lambda_{\rm eff}:=\Lambda_{\rm bare}
 +\frac{V(\phi_\infty)}{\mpl^2}
 +\Lambda_{\rm loop}^{\rm matched},
\end{equation}
where the last term denotes the matched and renormalized vacuum contribution
of the declared effective branch.  Equation \eqref{eq:lambda-effective-future}
is a definition of the residual parameter, not a calculation of its observed
value.  In a spatially flat background the asymptotic Friedmann equation is
\begin{equation}\label{eq:future-friedmann-classification}
 H^2=\frac{\Lambda_{\rm eff}}{3}
       +\frac{\rho_{m,0}}{3\mpl^2}a^{-3}
       +\frac{\rho_{r,0}}{3\mpl^2}a^{-4}+o(1).
\end{equation}

\begin{proposition}[Conditional asymptotics and an exact turnaround branch]
\label{prop:future-classification}
For a future-global expanding solution with \(a(t)\to\infty\),
suppose \eqref{eq:future-friedmann-classification} holds with a remainder
tending to zero. If \(\Lambda_{\rm eff}>0\), then
\(H\to\sqrt{\Lambda_{\rm eff}/3}\).
If \(\Lambda_{\rm eff}=0\) and the full leading density is
\(\rho_{\rm tot}=D_\rho a^{-n}[1+o(1)]\), where \(D_\rho,n>0\), then
\begin{equation}\label{eq:cosmic-power-law15}
 a(t)\sim
 \left[\frac n2\sqrt{\frac{D_\rho}{3\mpl^2}}\,t\right]^{2/n}.
\end{equation}
If \(\Lambda_{\rm eff}<0\), the assumed future expansion to
\(a=\infty\) is impossible.

A turnaround is established under stronger, finite-time assumptions:
take the exact uncoupled dust--radiation--vacuum branch
\begin{equation}\label{eq:exact-negative-vacuum15}
 H^2=F(a):=-\frac{L_\Lambda}{3}
       +A_m a^{-3}+A_r a^{-4},\qquad
 L_\Lambda>0,\quad A_m,A_r\ge0,\quad A_m+A_r>0,
\end{equation}
and its Raychaudhuri equation. Every initially expanding point with
\(F(a_0)>0\) reaches the unique root \(a_{\max}>a_0\) in finite
cosmic time and crosses to contraction. An asymptotic \(o(1)\)
remainder alone does not establish this finite-time statement.
\end{proposition}

\begin{proof}
The positive case follows by taking the positive square root after
passing to the limit in the constraint. In the zero case, set
\(c_\rho=\sqrt{D_\rho/(3\mpl^2)}\). Then
\[
 \frac{\dd}{\dd t}a^{n/2}
 =\frac n2 a^{n/2}H=\frac n2 c_\rho[1+o(1)].
\]
Integration and division by \(t\) prove
\eqref{eq:cosmic-power-law15}. A negative limiting constant would
make \(H^2\) negative for sufficiently large \(a\), which is a
contradiction. This proves impossibility of that asymptotic regime,
not the existence of a finite-time turn.

For \eqref{eq:exact-negative-vacuum15},
\[
 F'(a)=-3A_ma^{-4}-4A_ra^{-5}<0,\quad
 F(0+)=+\infty,\quad F(\infty)=-L_\Lambda/3.
\]
There is exactly one positive root. Its derivative is nonzero, so
\(F(a)=|F'(a_{\max})|(a_{\max}-a)+O((a_{\max}-a)^2)\)
on the expanding side. Therefore
\[
 t_{\max}-t_0=\int_{a_0}^{a_{\max}}\frac{\dd a}{a\sqrt{F(a)}}<\infty,
\]
since the endpoint integrand has only an inverse-square-root
singularity. Use the regular equations
\[
 \dot a=aH,\qquad
 \dot H=-\frac32 A_ma^{-3}-2A_ra^{-4}.
\]
They are smooth at \((a_{\max},0)\), and \(\dot H<0\) there.
Their unique continuation consequently crosses from \(H>0\) to
\(H<0\). These equations preserve \(H^2=F(a)\).
\end{proof}

Convergence of one homogeneous solution to a de Sitter value does not
by itself prove attraction of nearby solutions. That stronger statement
requires a stability estimate for the chosen state space, including
inhomogeneous perturbations if it is to be a spacetime assertion.

\begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{cosmic_global15.pdf}
 \caption{Synthetic checks of the two homogeneous evolution results.
 Left: the nonnegative potential \(V(\phi)=0.1+0.25\phi^2\), with
 \(\mpl=1\), \(\alpha=0.15\), initial
 \((\phi,\dot\phi,\rho_m,\rho_r)=(0.2,0.1,0.8,0.4)\), and \(H_0\)
 fixed by the Friedmann constraint. The computed Hubble rate lies
 between the analytic bounds.
 Right: the exact branch \(H^2=a^{-3}-1\), initialized at \(a=1/2\),
 agrees with numerical evolution through \(H=0\). Its turnaround
 occurs at \(t=0.8062861353\) in the declared units.
 These examples test the evolution formulas, not cosmological data.}
 \label{fig:cosmic-global15}
\end{figure}

For the left example, the DOP853 and Radau integrations over
\(0\le t\le20\) differ by less than \(1.3\times10^{-11}\) in the
largest component norm when repeated at
\(\alpha=0,0.15,-0.3\); their Friedmann residuals are below
\(10^{-11}\). The relative and absolute tolerances are
\((2\times10^{-11},2\times10^{-13})\) and
\((2\times10^{-10},2\times10^{-12})\), respectively.
For the right example,
\[
 a(t)=\left[\sin\!\left(
       \arcsin(2^{-3/2})+\frac32t\right)\right]^{2/3}
\]
up to the subsequent collapse time. Direct integration of the regular
\((a,H)\) equations, the turnaround integral, and this exact expression
agree to within \(2\times10^{-12}\) in the turnaround time.
Numerical agreement illustrates the proved finite-dimensional
statements and does not replace their hypotheses.

\subsubsection{What can and cannot mean ``outside the universe''}

The theory contains a full regulated state space \(\mathcal X_{\rm uni}\) and
an observation map \(\mathcal O:\mathcal X_{\rm uni}\to\mathcal X_{\rm obs}\).
The mathematically meaningful unresolved sector is the information within
each observational fibre, rather than a complement of the inverse image
of the map's entire codomain. Define
\begin{equation}\label{eq:unobserved-state-sector}
 \mathcal X_y:=\mathcal O^{-1}(\{y\}),\qquad
 x\sim_{\mathcal O}x'\ \Longleftrightarrow\ 
 \mathcal O(x)=\mathcal O(x').
\end{equation}
Distinct points in a nontrivial fibre may differ in hidden fields,
unmeasured modes, or regulated histories. The uncertainty remaining at
fixed \(y\) is described by a conditional law on \(\mathcal X_y\), when
such a regular conditional law exists. The inverse image of the entire
codomain is \(\mathcal X_{\rm uni}\), so its complement would be empty.
Equation \eqref{eq:unobserved-state-sector} does not define an
external spacetime, a second universe, or a causally accessible region.  Such
an interpretation would require an additional manifold, metric, coupling, and
measure together with a mechanism that makes the sector observable.  The
present construction describes uncertainty within observational fibres;
it neither predicts an additional spacetime boundary nor establishes a
multiverse.

\subsubsection{A conditional ultralight-scalar dark-matter branch}

A particularly economical dark-sector realization is a stable scalar near a
quadratic minimum,
\begin{equation}\label{eq:dark-matter-quadratic-branch}
 V(\sigma)=\frac12m_\sigma^2\sigma^2
 +\frac{\lambda_3}{3!}\sigma^3+\frac{\lambda_4}{4!}\sigma^4
 +O(\sigma^5/\Lambda),
 \qquad m_\sigma\gg H,
\end{equation}
where \([\lambda_3]=1\), \([\lambda_4]=0\), and \([\Lambda]=1\) in
mass units. Require \(|\lambda_3\sigma|\ll m_\sigma^2\),
\(|\lambda_4\sigma^2|\ll m_\sigma^2\), negligible decay, and sufficiently
weak higher interactions. The leading oscillatory
solution has the form \eqref{eq:wkb-scalar}, with \(\phi,m\)
replaced by \(\sigma,m_\sigma\). Replacing its phase integral by
\(m_\sigma t\) requires a separate accumulated-phase bound.
Averaging
over many oscillations gives
\begin{equation}\label{eq:dark-matter-average-equation}
 \frac{\langle p_\sigma\rangle}{\langle\rho_\sigma\rangle}
 =O(\varepsilon_{\rm av}),\qquad
 \langle\rho_\sigma\rangle\propto a^{-3}
 \quad\hbox{at leading averaging order},\qquad
 w_\sigma=O(\varepsilon_{\rm av}).
\end{equation}
Here \(\varepsilon_{\rm av}\) includes \(H/m_\sigma\), finite-window
endpoint error, and the declared interaction corrections. For a
perturbation with comoving wave number \(k\), the leading effective
sound speed is
\begin{equation}\label{eq:dark-matter-sound-speed}
 c_{s,\sigma}^2\simeq\frac{k^2}{4m_\sigma^2a^2}
\end{equation}
in the nonrelativistic regime.  Hence the candidate predicts a scale-dependent
Jeans suppression rather than exactly cold-dark-matter clustering.  The branch
is viable only if the abundance, isocurvature, self-interaction, decay,
structure-formation, lensing, and fifth-force bounds can be satisfied
simultaneously.  Matching \(w_\sigma\simeq0\) alone is not evidence that this
 scalar is the observed dark matter.

The two-panel calculation in Fig.~\ref{fig:future-darkmatter} is a regulated
diagnostic of these statements.  The left panel evaluates the dimensionless
Friedmann right-hand side for positive, vanishing, and negative residual
\(\Lambda_{\rm eff}\).  The negative branch is displayed only on the
interval where the right-hand side is non-negative; its endpoint is the
turning-point condition of Proposition~\ref{prop:future-classification}.
The right panel shows the leading effective sound speed for one declared
ratio \(m_\sigma/H=10^3\).  Both panels use synthetic dimensionless
inputs and therefore provide a reproducibility check, not a fit to
cosmological data.

 \begin{figure}[t]
 \centering
 \includegraphics[width=\textwidth]{cosmic_future_darkmatter.png}
 \caption{Synthetic regulated diagnostic for the conditional cosmic branches.
 Left: the dimensionless Friedmann right-hand side for
 \(\Lambda_{\rm eff}>0\), \(\Lambda_{\rm eff}=0\), and
 \(\Lambda_{\rm eff}<0\), with the negative branch truncated at its
 turning point.  Right: the leading scale-dependent sound speed
 \(c_{s,\sigma}^2=k^2/(4m_\sigma^2a^2)\) for the declared ratio
 \(m_\sigma/H=10^3\).  The data are synthetic and are not an observational
 fit or a determination of the dark-matter abundance.}
 \label{fig:future-darkmatter}
\end{figure}

For a specified scalar dark-matter fraction, viability requires a predicted
abundance consistent with that fraction, acceptable perturbation growth,
a sufficiently long lifetime or an explicitly calculated replenishment
mechanism, and couplings compatible with the laboratory bounds.
If the scalar is proposed to constitute all dark matter, the abundance
must account for the full inferred dark-matter density; a subdominant
candidate is subject to a different abundance requirement. Exclusion
requires a defined likelihood, uncertainty treatment, and criterion.
These empirical requirements do not constitute a new mathematical
theorem or establish uniqueness among dark-matter candidates.

Sections~\ref{sec:periodic-scalar-production}--\ref{sec:ultralight-observed-fractions}
give a concrete realization of these tests. They track the abundance and
primordial composition perturbation of a periodic spectator, follow its
subhorizon evolution with a second matter component, and apply
published constraints within the corresponding mass and fraction ranges.

\subsection{Physical interpretation and domains of applicability}
\label{sec:scope}

\subsubsection{Feasibility by component}

The background effective theory is mathematically feasible and its ODE
initial-value problem is standard. The oscillatory and slow-roll limits are
controlled by explicit ratios \(H/m\) and potential slow-roll parameters.
Clock, cavity, and fifth-force searches are experimentally feasible with
existing precision platforms, although the attainable coupling range depends
strongly on scalar mass and environmental noise.

The stronger programme of deriving every coefficient from one microscopic
model is not completed. It requires regulator removal, renormalization,
threshold matching, a selected vacuum, and a calculation of composite-body
charges. Cosmological matching additionally requires nucleosynthesis,
microwave-background, large-scale-structure, lensing, distance-ladder, and
local-gravity likelihoods. These tasks are difficult but logically
separable from the exact background identities proved here.

The finite-fraction posterior in
Section~\ref{subsec:finite-fraction-posterior-20261213} completes a conditional
Planck-lensing inference with an explicit nonlinear-response nuisance template
and a leave-one-band-out check. It does not replace the joint likelihood just
listed. In particular, its posterior should not be read as a global constraint
until the primary-CMB, structure, laboratory, and scalar-to-mother-action
matching uncertainties have been included.

\subsubsection{Limits of physical inference}

The following questions remain open for the cosmological branch.
\begin{enumerate}[label=\arabic*.]
\item a parameter-free explanation of the measured dark-matter abundance;
\item a solution of the radiative cosmological-constant problem;
\item unique derivation of the exponential potential or \(\lambda=0.2\);
\item proof that a single scalar simultaneously supplies dark matter and dark
energy;
\item observational detection of a fifth force or varying constant;
\item that a common classical scalar creates quantum entanglement;
\item nonlinear stability of every cosmological solution;
\item ultraviolet completion of \eqref{eq:effective-action}.
\end{enumerate}

\subsubsection{From an effective branch to quantitative predictions}

A quantitative joint prediction requires the following theoretical and observational steps.
\begin{enumerate}[label=\arabic*.]
\item derive \(V(\phi)\), \(A_s(\phi)\), and \(B_I(\phi)\) in one
renormalization scheme;
\item propagate the \(331\) and other heavy thresholds into those functions;
\item prove radiative control of the light scalar mass;
\item specify screening or accept unscreened fifth-force bounds;
\item solve background and perturbation equations over the observational
redshift range;
\item verify no-ghost, gradient, tachyonic, and strong-coupling conditions
throughout that solution;
\item perform a joint cosmological and laboratory likelihood analysis;
\item pre-register and execute the cross-spectral experiment;
\item distinguish a scalar signal from environmental common modes;
\item connect any quantum visibility response to the reconstructed quantum
theory of Paper~IV.
\end{enumerate}

\subsection{A published null measurement as an independent constraint}
\label{sec:published-null-constraint}

The same scalar that creates a potential laboratory signal can already be
restricted by a published experiment. MICROSCOPE compared concentric
test masses while they orbited Earth, using electrostatic accelerometers
to measure the differential force required to maintain their positions.
The final result of Touboul et al.\ \cite{Touboul2022} is
\begin{equation}\label{eq:published-microscope-summary}
 \widehat\eta_{\rm Ti,Pt}
 =[-1.5\pm2.3\ ({\rm stat})\pm1.5\ ({\rm syst})]\times10^{-15}.
\end{equation}
The statistical uncertainty is quoted at one standard deviation. The
original article describes the systematic contribution as an overall
upper bound; it does not establish an independent Gaussian probability
law for that contribution. The titanium and platinum labels refer to the
actual TiAlV and PtRh alloys, not pure elements.

For the static, effectively massless, unscreened Earth-monopole branch,
define
\begin{equation}\label{eq:published-scalar-charge-coordinates}
 q_E:=\alpha_E(\alpha_{\rm Ti}-\alpha_{\rm Pt}),\qquad
 w_E:=\alpha_E(\alpha_{\rm Ti}+\alpha_{\rm Pt}).
\end{equation}
Within the Newtonian scalar-exchange approximation,
\begin{equation}\label{eq:published-exact-eta}
 \eta_{\rm Ti,Pt}=\frac{2q_E}{1+w_E}.
\end{equation}
Thus the measured quantity restricts \(q_E/(1+w_E)\), not \(q_E\),
\(w_E\), or the elementary couplings separately. No assumption about a
local dark-matter abundance enters this static test.

Treating the stated systematic upper bound as a bounded bias and the
statistical error as Gaussian gives a conservative nominal 95\% interval
\begin{equation}\label{eq:published-eta-confidence-result}
 \eta_{\rm Ti,Pt}\in[-7.5079,\,4.5079]\times10^{-15}.
\end{equation}
The corresponding charge-combination interval is
\begin{equation}\label{eq:published-charge-confidence-result}
 \frac{q_E}{1+w_E}\in[-3.7540,\,2.2540]\times10^{-15}.
\end{equation}
The probability statement is conditional on this summary-level statistical
model and the declared bias bound. Appendix~\ref{app:published-constraint-details}
derives the intervals, preserves the sign convention and universal-force
degeneracy, and gives the independent numerical calculation. A weak-force
restriction \(|w_E|\leq0.01\), if independently justified, yields the
conservative absolute bound \(|q_E|\leq3.7915\times10^{-15}\).
That 1\% restriction is an illustrative additional hypothesis, not a
quantity determined by MICROSCOPE.

This is an application of real observational information, not a new
measurement and not confirmation of the microscopic unification programme.
Agreement with a null result restricts a branch; it does not select that
branch uniquely. Screening, finite-range Earth response, new forces with
different modulation, or a failure of the alloy-charge matching require
a different observational map.

\subsection{Finite range and the Earth-source response}
\label{subsec:finite-earth-range-response}

The satellite records a differential acceleration along a specified template.
At finite interaction range, the mass near the satellite can contribute more per unit mass
than material on the far side of Earth. To calculate this effect, keep the factor
two in the scalar-exchange convention of \eqref{eq:yukawa-potential}. For an
unscreened spherical source of radius \(R\), density \(\varrho(s)\) and
constant charge per unit mass \(\alpha_E\), define \(r>R\) and range
\(\lambda>0\). Angular integration of the Yukawa Green function at fixed
source radius \(s\) gives \(e^{-r/\lambda}\sinh(s/\lambda)/
[r(s/\lambda)]\) after division by \(4\pi\). Thus each acceleration in
\eqref{eq:published-two-accelerations} acquires the scalar response multiplier
\[
 D_\lambda(r)=\left(1+\frac r\lambda\right)e^{-r/\lambda}
 \frac{4\pi}{M_E}\int_0^R s^2\varrho(s)
                 \frac{\sinh(s/\lambda)}{s/\lambda}\,ds .
\]
Here the factor \(1+r/\lambda\) comes from differentiating the exterior
potential. With radially varying material charge one must put
\(\alpha(s)\) inside the mass integral. An illustrative uniform sphere has
\(x=R/\lambda\) and mass form factor \(3(x\cosh x-\sinh x)/x^3\), tending
to one as \(x\) tends to zero. At \(r/R=1.11\), \(D_\lambda\) equals
\(0.99527,0.76744,0.24648,0.05437\) for \(x=0.1,1,4,10\), respectively.
These values specify a spherical example and do not substitute for measured
Earth composition, orbit or attitude telemetry.

For a circular orbit at constant \(r\), retaining the same signed modulation,
the measured E\"otv\"os ratio becomes \(2D_\lambda q_E/(1+D_\lambda w_E)\).
In particular, the real published summary \cite{Touboul2022} and the bounded-bias
interval \eqref{eq:published-charge-confidence-result} imply an interval
for precisely \(D_\lambda q_E/(1+D_\lambda w_E)\) on this branch.
If \(w_E=0\), its conservative absolute upper bound on \(|q_E|\) changes
from \(3.7540\times10^{-15}\) in the long-range limit to
\(1.5231\times10^{-14}\) at \(x=4\) in the example. A universal test-body
charge has \(q_E=0\) and cannot be measured by this differential channel.
A varying source distance or a changing projection of the scalar force calls
for the time-dependent instrument template. In a linear residual model with
Newtonian template \(u\), covariance \(C\), and unit finite-range template
\(v\), the fitted gain is \(u^{\mathsf T}C^{-1}v/(u^{\mathsf T}C^{-1}u)\)
after any nuisance projection in the same inner product. A limit on a
specific mission waveform requires its actual templates and covariance.

\subsection{A hidden stress tensor and a radial transfer test}
\label{subsec:observed-radial-transfer}

A gravitating component must carry a stress tensor. Consider one concrete
matter branch consisting of minimally coupled massive hidden particles.
Varying their action \(S_{\rm h}=-\sum_i m_i\int ds_i\) with respect to the
inverse metric and using \(T_{\mu\nu}=-2(\delta S_{\rm h}/\delta
g^{\mu\nu})/\sqrt{-g}\) gives
\[
 T^{\mu\nu}_{\rm h}(x)=\frac{1}{\sqrt{-g(x)}}\sum_i m_i
       \int u_i^\mu u_i^\nu\delta^{(4)}(x-X_i(s))\,ds .
\]
Variation of \(X_i\) gives geodesic motion. Against a smooth compactly
supported test one-form, integration by parts along each trajectory then
gives \(\nabla_\mu T^{\mu\nu}_{\rm h}=0\). Cosmological averaging of cold
particles gives pressureless matter at leading order; velocity dispersion
in a virialized halo supplies a stress even in a collisionless gas. The
particle content and its abundance are additional physical inputs in this
example. A derivation from a particular mother action would have to fix
these quantities and the visible-to-hidden coupling.

To test one consequence of a halo shape, assume spherical symmetry on an
observed annulus and a hidden contribution \(V_{\rm h}^2=A>0\) to the
circular speed squared. The Newtonian mass and density there obey
\(M_{\rm h}(<r)=Ar/G\) and \(\varrho_{\rm h}=A/(4\pi G r^2)\).
These equations require a matched enclosed mass at the inner annulus
boundary. A finite core and outer mass truncation require their own
specification. On this annulus an isolated, self-gravitating isothermal
component has the same scaling since its isotropic Jeans equation gives
\(A=2\sigma_r^2\) for constant dispersion. Baryonic gravity and anisotropy
alter that additional dispersion relation. The shape assumption does not
follow from the particle action alone.

For a retrospective test we use the SPARC mass-model table for NGC~2403
at its catalogue distance \(3.16\,\mathrm{Mpc}\) \cite{Lelli2016}.
At each published radius take the tabulated gas, disc and bulge speeds
\(V_g,V_d,V_b\) at the catalogue mass-to-light normalization and set
\[
 V_{\rm bar}^2=V_g|V_g|+0.5 V_d|V_d|+0.7 V_b|V_b|.
\]
The adopted stellar weights are held fixed; this object's tabulated bulge
column vanishes. The outermost radius is \(R_{\max}=20.87\,\mathrm{kpc}\).
Use the nine radii in \(0.45\leq r/R_{\max}\leq0.65\) once to set
\(A=\langle V_{\rm obs}^2-V_{\rm bar}^2\rangle
=12726.84\,(\mathrm{km\,s^{-1}})^2\), an unweighted mean.
A second reference predicts the mean observed speed over the same nine
radii, \(129.78\,\mathrm{km\,s^{-1}}\). Keep all three predictions fixed
at the nine outer radii \(r/R_{\max}\geq0.8\). The RMS speed discrepancies
for baryons alone, the baryons plus annular halo, and the constant-speed
reference are respectively \(81.35,\ 10.00,\ 5.11\,\mathrm{km\,s^{-1}}\).
The halo prediction lies on average \(9.93\,\mathrm{km\,s^{-1}}\) below
the outer measurements. Its improvement relative to the assumed baryons
coexists with a larger error than the empirical flat-speed extrapolation.
Shared distance, inclination, mass-to-light and tracer systematics couple
the radial points. These RMS values describe one galaxy at its adopted
catalogue geometry and carry no independent-galaxy significance level.
Figure~\ref{fig:ngc2403-radial-transfer} shows where the three curves separate.
\begin{figure}[tbp]
\centering
\includegraphics[width=.92\linewidth]{ngc2403_radial_transfer_20261123.pdf}
\caption{NGC~2403 circular speeds and catalogue error bars from SPARC
\cite{Lelli2016}. Shading marks the disjoint calibration and evaluation annuli.
The curves share the adopted catalogue geometry; the fitted halo amplitude
and empirical constant speed are frozen before evaluating the outer annulus.}
\label{fig:ngc2403-radial-transfer}
\end{figure}

In the same weak-field GR branch photons sample the sum of the two metric
potentials. For negligible gravitational slip, a spherical extension of the
same \(r^{-2}\) density well beyond an impact radius \(b\) gives
\(\Sigma(b)=A/(4Gb)\), so
\(\Delta\Sigma=\overline{\Sigma}(<b)-\Sigma(b)=A/(4Gb)\) for the ideal
singular profile extended inward. This follows by integrating
\(1/(b^2+z^2)\) along the line of sight. Testing this second observable
requires independent shear measurements, angular-diameter distances, a
declared core and outer continuation, and the visible mass contribution.
A cluster test requires an independent mass profile from weak lensing or
dynamics, gas and stellar mass estimates, geometry, selection and the
same particle and force parameters. One fitted galaxy normalization does
not predict the mass of a different halo. For structure growth, specify
the primordial spectrum, abundance and free-streaming or pressure scale
before predicting the transfer function and \(f\sigma_8\). For example,
in a pressureless Einstein--de Sitter background, if an independently
specified fraction \(f\) remains smooth on the tested scale, linear
subhorizon growth of the clustering component obeys
\(D_{NN}+D_N/2-3(1-f)D/2=0\), \(N=\log a\).
The growing branch has \(D\propto a^{(\sqrt{25-24f}-1)/4}\); at
\(f=0.1\) the power is \(0.93849\) although the background still has
\(H\propto a^{-3/2}\). The smooth-fraction assumption specifies a
scale-dependent counterexample to inferring growth from expansion alone.

\subsection{An expansion history, a regular bounce and late-time entropy}
\label{subsec:regular-cosmological-clock}

For a separately conserved dark-energy component define \(w(z)=p/\rho\).
The continuity equation gives
\[
  \frac{\rho(z)}{\rho(0)}
      =\exp\!\left(3\int_0^z\frac{1+w(u)}{1+u}\,du\right).
\]
A canonical homogeneous scalar determines \(w\) from the same kinetic
energy and potential used in its field equation. The formula can also
describe a separately specified effective fluid. For a flat model with
\(c=1\), its density contributes to the Friedmann equation, which fixes
\(H(z)\) and \(\chi(z)=\int_0^z du/H(u)\). With photon conservation,
supernova fluxes constrain \(D_L=(1+z)\chi\) together with a luminosity
calibration. Transverse and radial BAO compare \(\chi/r_d\) and
\(1/(H r_d)\) to a separately predicted drag scale \(r_d\). A CMB
comparison needs early-time sound speed, recombination, initial conditions
and temperature and polarization transfer functions. Lensing depends on
the evolution of the sum of the metric potentials as well as distances.
At finite curvature replace the transverse \(\chi\) by the curvature
distance. A common-parameter test must pass one joint likelihood,
including overlapping survey volumes and common calibration data.
A background match alone does not fix these perturbations.

Two public distance summaries allow a numerical test with a modest number
of fixed inputs. Use a flat low-redshift background with
\(H_0=67.4\,\mathrm{km\,s^{-1}\,Mpc^{-1}}\), \(\Omega_m=0.315\),
\(r_d=147.1\,\mathrm{Mpc}\), negligible radiation over the redshift range
used here, and constant \(w=-1\) or \(-0.9\). These are two comparison
templates with the same present-day calibration. They give
\(H/H_0=[\Omega_m(1+z)^3+(1-\Omega_m)(1+z)^{3(1+w)}]^{1/2}\).
With distances in Mpc, restore \(c_{\rm light}=299792.458\,\mathrm{km\,s^{-1}}\)
in \(D_H=c_{\rm light}/H\), \(D_M=\int_0^z D_H\,dz\), and use
\(D_V=(zD_HD_M^2)^{1/3}\). Evaluate the twelve released 2024 DESI
BAO entries in the order of their covariance, choosing \(D_H/r_d\),
\(D_M/r_d\), or \(D_V/r_d\) as specified in each row \cite{Adame2025BAO}.
For residual \(e=\mathrm{data}-\mathrm{template}\),
\(e^{\mathsf T}C^{-1}e\) is \(20.712\) at \(w=-1\) and \(17.218\)
at \(-0.9\). This uses the public compressed covariance with the
three calibration numbers treated as fixed.

A second distance test uses the original 40-bin Pantheon supernova
sample \cite{Scolnic2018}. In its catalogue conventions take
\(d_i=m_i-5\log_{10}[(1+z_{{\rm hel},i})D_M(z_{{\rm cmb},i})/
\mathrm{Mpc}]\). Let \(C\) be the released systematic covariance plus
the squared tabulated statistical errors on the diagonal. Calibrate a
single magnitude offset from the first five redshift bins
(\(0.0140\) through \(0.0396\)) with weights
\(v=C_{cc}^{-1}{\bf1}/({\bf1}^{\mathsf T}C_{cc}^{-1}{\bf1})\).
At the other 35 bins the residual vector is \(Pd\), where the block
matrix \(P=(-{\bf1}v^{\mathsf T},I_{35})\) subtracts this same offset
from each target. Its covariance \(PCP^{\mathsf T}\) includes uncertainty
in the offset and its correlations with the target. The resulting
quadratic residuals are \(38.052\) and \(43.781\), in the same order of
\(w\). The two surveys thus order these fixed templates differently.
The numbers describe retrospective, conditional comparisons. No parameter
of the mother action was identified by these tests, and the two quadratic
residuals have not been pooled into a joint likelihood.

To propagate a frozen dark component into photon data, the acoustic angle
\(r_s(z_*)/D_M(z_*)\) needs the sound horizon at last scattering and the
distance in a background including radiation. A full CMB spectrum also
requires a primordial curvature spectrum and photon--baryon evolution.
For weak lensing choose a source distribution and compute the projection
of the power of the Weyl potential, with redshift kernels and sky masks
appropriate to the survey. Neither a distance-only likelihood nor the
late-time radiation-free approximation above supplies these inputs.

A simple nonsingular example exposes a physical assumption behind the
flat-branch obstruction. In a closed FLRW geometry with unit spatial
curvature and scale factor in length units, take a scalar at a critical
point of a constant positive vacuum energy \(V=3\mpl^2 H_d^2\), with
\(H_d>0\) and \(\dot\phi=0\). For all real proper times \(t\),
\[
 a(t)=H_d^{-1}\cosh(H_dt),\qquad H(t)=H_d\tanh(H_dt),\qquad
 \rho=3\mpl^2H_d^2,\qquad p=-\rho .
\]
Indeed \(H^2+a^{-2}=H_d^2\) and \(\dot H=a^{-2}\), as required by
the closed Friedmann and Raychaudhuri equations. The minimum radius is
\(H_d^{-1}\), and \(R=12H_d^2\), \(R_{\mu\nu\alpha\beta}
R^{\mu\nu\alpha\beta}=24H_d^4\) everywhere. This is global de Sitter
space. Positive spatial curvature supplies the positive \(\dot H\) at
the bounce. Its expanding branch predicts
\(H(z)^2=H_d^2-(1+z)^2/a(t_0)^2\) up to the bounce. In particular,
vacuum alone in this example supplies neither a radiation era nor
observed structure. To confront early-universe measurements a proposed
extension must produce independently constrained radiation, matter and
perturbation transfer through the bounce. In the flat canonical branch
\(\dot H=-(\rho+p)/(2\mpl^2)\le0\); its integral across any putative
contracting-to-expanding crossing excludes that crossing.

For a regular Einstein--FLRW solution the local turning-point test
also applies in the presence of matter. Let \(a_b>0\) and \(H_b=0\).
The constraint fixes \(\rho_b=3\mpl^2K/a_b^2\), and the independent
acceleration equation at the candidate event reads
\[
 \dot H_b=\frac{K}{a_b^2}-\frac{\rho_b+p_b}{2\mpl^2}
         =-\frac{\rho_b+3p_b}{6\mpl^2}.
\]
This equation holds at \(H=0\) by the spatial Einstein equation.
Dividing the differentiated Friedmann constraint by \(H\) at the
turning point would lose this information. Once regular initial data
admit a local solution, \(\rho_b+3p_b<0\) is necessary and sufficient
for a nondegenerate bounce there, since \(\ddot a_b=a_b\dot H_b\).
Equality requires higher derivatives and gives no such transverse crossing.

Adding separately conserved radiation makes both the existence question
and its observational limitation explicit. Keep \(K=+1\), take
\(\rho_\Lambda=3\mpl^2H_d^2\), and set
\(\rho_r=3\mpl^2 C/a^4\) with \(C>0\) and \(p_r=\rho_r/3\).
Writing \(x=a^2\), the constraint becomes
\[
 H^2=H_d^2-\frac1x+\frac C{x^2},\qquad
 \dot x^2=4(H_d^2x^2-x+C).
\]
For \(0<4H_d^2 C<1\), set \(d=\sqrt{1-4H_d^2C}\) and
\(x_\pm=(1\pm d)/(2H_d^2)\). The larger root lies on a nonsingular
solution for all finite \(t\),
\[
 x(t)=\frac{1+d\cosh(2H_d(t-t_b))}{2H_d^2},\qquad
 H(t)=\frac{\dot x(t)}{2x(t)} .
\]
Substitution gives \(\dot x^2=4H_d^2(x-x_-)(x-x_+)\);
the acceleration equation gives \(\dot H=1/x-2C/x^2\), also at the
bounce. In particular \(\dot H_b=d/x_+>0\). At equality
\(4H_d^2 C=1\) the double root has \(\dot H=0\); above it no root
exists. These are exact bounds for a nondegenerate bounce of this
two-component solution. For \(H_d=1\), \(C=3/16\) in the chosen length
units, \(a_b^2=3/4\) and \(\dot H_b=2/3\).

There is also a bound on the radiation content. The largest value on
the expanding branch is
\[
 \left.\frac{\rho_r}{\rho_\Lambda}\right|_{t_b}
 =\frac{C}{H_d^2 x_+^2}=\frac{x_-}{x_+}<1 .
\]
It decreases as \(a^{-4}\) after the bounce. Thus positive radiation
can coexist with this regular background, but its expansion never
passes through a radiation-dominated era. An early-universe history
with such an era requires additional sectors, evolution or exchange.

A claim about the exhaustion of available work needs an observer,
a boundary and a reference state. For matter entropy current \(s^\mu\)
with local production \(\nabla_\mu s^\mu=\sigma\), integration over
a spacetime slab gives the final minus the initial slice entropy as the
integrated production minus the net outward entropy through the side
boundary, with future-oriented slice conventions. Compact global slices
have no such side flux. For a single causal patch with a horizon one
can instead track \(S_{\rm gen}=A_{\rm hor}/(4G)+S_{\rm matter,ren}\)
in units \(\hbar=c=k_B=1\), using a specified renormalized matter
entropy on the observer's side. In the stationary de Sitter vacuum
example a static observer sees a horizon of radius \(H_d^{-1}\);
its area term is \(\pi/(G H_d^2)\). The stationary state's entropy
on that patch is time independent with a stationary prescription.
Establishing approach to it from a prepared nonequilibrium state needs
a relaxation estimate and an energy or entropy balance for that patch.
Neither the existence of a bounce nor a constant horizon area by itself
fixes a global thermodynamic fate.

\subsection{From two ground calibrations to a satellite alloy pair}
\label{subsec:torsion-to-alloy-transfer}
A test at a second laboratory acquires predictive content when its
material dependence has already been fixed. We apply that principle
to two ground torsion-balance measurements and the titanium-alloy
versus platinum-alloy comparison in space. The ground measurements
predate the final satellite result. This calculation was performed
after publication of the satellite measurement, so its independent
experimental origin and its retrospective selection are both relevant.

Take a weak, unscreened, effectively long-range Earth source on the
scale of both instruments, so that their published Earth-attractor
ratios refer to the same normalized source field. For a macroscopic
test body with light-quark and electromagnetic mass responses
\(Q_A=(Q_{\hat m,A},Q_{e,A})\), write
\[
 \eta_{A,B}=(Q_A-Q_B)\,u,\qquad u=(u_{\hat m},u_e)^{\mathsf T}.
\]
This follows to first order by differentiating the rest mass with
respect to these two microscopic parameters and inserting the test-body
derivative in the force law. Each component of \(u\) includes the
Earth source charge, the exchange normalization, and the corresponding
scalar derivative of the microscopic parameter. A universal term in
the test-body charge cancels in a difference. We retain two independent
response directions and set other composition responses to zero on
this effective branch. A primitive model with a relation between the
two derivatives must satisfy this relation as well. The inversion
below determines two products; it cannot identify the Earth charge,
both microscopic couplings and the interaction range separately.
At finite range the ground horizontal acceleration and the satellite
waveform require separate computations of the source field. The
long-range approximation used here does not impose an exactly massless
scalar on a mother branch that relates its mass to its coupling.

Table~3 of Wagner et al.~\cite{Wagner2012WEP} reports the signed
Earth-attractor differences, in the order Be--Ti and Be--Al, as
\(y=(0.3,-0.7)^{\mathsf T}10^{-13}\), with respective one-standard
uncertainties \(s=(1.8,1.3)^{\mathsf T}10^{-13}\).
The earlier publication of the Be--Ti measurement is counted once.
From Table~1 of the same article the response rows for Be, Ti, Al
and Pt are \((.07526,.00072),(.08267,.00228),(.08076,.00174)\)
and \((.08526,.00428)\). For the minor alloy constituents V and Rh
we use the light-dilaton mass-response approximation
\cite{DamourDonoghue2010} with its atomic prefactor set to one.
With \(c_Z=Z(Z-1)/A^{4/3}\), the two entries are
\[
 \begin{aligned}
 Q_{\hat m}&=.093-.036 A^{-1/3}
     -.020(1-2Z/A)^2-.00014c_Z,\\
 Q_e&=10^{-4}(-1.4+8.2Z/A+7.7c_Z).
 \end{aligned}
\]
The dominant isotope proxies \((A,Z)=(51,23),(103,45)\) give
\((.082726,.002290)\) and \((.084427,.003376)\).
To first order, differentiating the sum of the constituent rest masses
weights each logarithmic derivative by its mass fraction. Using the
nominal SUEP alloy fractions reported by Touboul et al.~\cite{Touboul2022}
therefore gives the target row
\[
 b=.90Q_{\rm Ti}+.06Q_{\rm Al}+.04Q_{\rm V}
      -.90Q_{\rm Pt}-.10Q_{\rm Rh}
   =(-.00261911,-.00194160).
\]
These bulk estimates omit small chemical, coating and specimen-specific
corrections. Replacing all six elemental rows by the same dominant-isotope
formula gives a central target estimate of \(9.64\times10^{-13}\);
this comparison measures sensitivity to that choice only.

Writing \(A_c\) for the ground response matrix, inversion gives
\[
 A_c=\begin{pmatrix}-.00741&-.00156\\-.00550&-.00102\end{pmatrix},
 \qquad L=bA_c^{-1}=(7.83648,-10.08168).
\]
Its spectral condition number in these charge coordinates is \(86.7\).
The ground data alone give the unconstrained effective amplitudes
\(\widehat u=(1.3682,-6.6911)^{\mathsf T}10^{-10}\).
Consequently the predicted signed satellite mean is
\(L y=9.4081\times10^{-13}\). The large coefficients in \(L\)
show why a small difference between measured ground accelerations
can produce a large, uncertain satellite estimate. Neither the
satellite central value nor its uncertainty enters \(L y\).

For calibration error correlation \(r_c\), the variance of that estimate is
\[
 s_{\rm pred}^2=(L_1s_1)^2+(L_2s_2)^2+
                  2r_c L_1L_2s_1s_2 .
\]
The published marginal errors used here leave \(r_c\) unspecified.
The exact extrema over \([-1,1]\) are the square of the difference
and the square of the sum of \(|L_1|s_1\) and \(|L_2|s_2\). Thus
\(s_{\rm pred}\) runs from \(9.995\times10^{-14}\) to
\(2.7212\times10^{-12}\), with \(1.9255\times10^{-12}\) at zero
correlation. Under a Gaussian calibration-error approximation with
fixed response rows, a conservative two-sided 95 percent interval
for the target mean is
\[
 [-4.393,\,6.274]\times10^{-12}.
\]
Its coverage concerns repeated ground measurements and the stated
class of correlations. It excludes any additional material-model
uncertainty from the coverage calculation. Both zero and both
signs are admissible.

For an independent instrument the residual variance adds the satellite
statistical variance. The published Ti--Pt measurement is
\((-1.5\pm2.3_{\rm stat}\pm1.5_{\rm syst})10^{-15}\);
we keep the systematic error as a bounded offset. With zero calibration
correlation and zero offset the signed target residual is \(-0.489\)
combined standard errors, and minimizing its absolute size over
the allowed offset gives \(0.489\) to three decimals.
At the largest calibration variance the signed residual is \(-0.346\).
At the smallest variance it reaches \(-9.43\); this last value would
matter if a sufficiently strong positive ground-error correlation
were independently established. Selecting a correlation by agreement
with the satellite would use the target in the calibration.

An independent ground calibration can be designed to reduce this
uncertainty. Figure~7 of Wagner et al.~\cite{Wagner2012WEP} already
displays a historical Al--Pt constraint alongside the Be--Ti and Be--Al
results. Their Figure~6 identifies the Sun as the attractor for the
Moscow Al--Pt measurement. Inserting that measurement as an Earth-source
row would require an independently justified source conversion.
The design question here concerns the uncertainty transferred
to the specified satellite alloy contrast in a common Earth-source
calibration. Keeping Be--Ti but replacing Be--Al by Al--Pt gives,
from the same material rows,
\(b=L'_1(Q_{\rm Be}-Q_{\rm Ti})+L'_2(Q_{\rm Al}-Q_{\rm Pt})\)
with \(L'=(-0.17665,0.87290)\). For two independent measurements
of equal standard error \(s_g\), the target calibration uncertainty
becomes \(0.8906s_g\), compared with \(12.7691s_g\) for the original
pair. At arbitrary correlation its upper bound is \(1.0496s_g\).
For example, to place this last contribution below the published
satellite statistical scale \(2.3\times10^{-15}\) would require both
ground errors below about \(2.19\times10^{-15}\) under these material
and source assumptions. This is a target for a different measurement
programme. The calculation assigns no observed value to the proposed
Al--Pt calibration and uses no result from it.

The gain has a geometric interpretation. If \(r_1,r_2\) are the
two rows in these charge coordinates, the angle between them obeys
\(\cos\varphi=r_1r_2^{\mathsf T}/(\|r_1\|_2\|r_2\|_2)\).
The angle increases from \(1.38^\circ\) to \(17.55^\circ\).
Both designs have acute, oblique response directions. What matters
for the alloy target is how much of each noisy measurement must be
combined to reproduce its row \(b\). This explains why the target
error multiplier can fall below one even though the spectral
condition number of an invertible matrix is at least one.

A change of attractor calls for a separate identification test.
For one fixed material contrast \(r\), suppose the change of source
merely multiplies its response by known factors \(a_1,a_2\). The two
observations then have rows \(a_1r,a_2r\), which span at most one
direction. In a microscopic scalar theory the source charge may itself
depend on the unknown couplings. In that case one must differentiate
the full source--test response with respect to those couplings and
check the rank of the resulting sensitivity matrix. Composition
differences alone give no quantitative guarantee of identifiability.

The target weights also quantify the cost of a ground calibration.
Suppose one independent observation of contrast \(i\) costs \(c_i>0\)
and has standard deviation \(\sigma_i>0\). If its average uses \(n_i\)
observations, the target variance is
\(V=\sum_i L_i'^2\sigma_i^2/n_i\). Multiplying by the observing
budget \(B=\sum_i c_i n_i\) and applying Cauchy--Schwarz gives
\[
 BV\ \ge\ \left(\sum_i |L'_i|\sigma_i\sqrt{c_i}\right)^2.
\]
Equality in the continuous allocation occurs when
\(n_i\) is proportional to \(|L'_i|\sigma_i/\sqrt{c_i}\). For equal
costs and single-observation errors, about \(16.8\%\) of observations
go to Be--Ti and \(83.2\%\) to Al--Pt. Integer run lengths, fixed
setup costs, correlations and systematic floors require their own
budget model. These fractions describe the precision of the declared
target under repeat sampling.

A prospective use of this calculation is an independent new
Earth-attractor run with the same signed alloy contrast, compatible
source geometry and a released uncertainty model. The fixed inputs
are the two ground summaries, the nominal material rows, the response
weights and the predicted interval above. A covariance measured from
ground records can replace the conservative range provided that it
is determined independently of the new target. If a new run reports
\(y_{\rm new}\), statistical error \(s_{\rm new}\) independent of the
calibration and a bound \(B\) on additive systematic bias, the
conditional two-sided comparison rejects the fixed response at the
five percent level when
\[
 |y_{\rm new}-Ly|>1.96\sqrt{s_{\rm new}^2+s_{\rm pred,max}^2}+B
\]
under the stated Gaussian model and controlled material error
(add a validated bound on the material discrepancy if needed).
A deviation from standard free fall requires a separate comparison
with zero. In the present case the ground-only interval already
contains zero. Even an infinitely precise target cannot turn that
interval into a prior prediction of a definite sign. Better conditioned
independent material contrasts, full calibration covariance and
microscopic matching of the response directions are required for that
stronger claim.

\subsection{A differential measurement for a fifth-force search}
\label{subsec:direct-fifth-force}

A direct search measures the signed differential acceleration of
two materials along the field of a specified source. For the
effectively long-range branch, the primary measurement can use
two freely falling test masses in the Earth's field. Changing the
orientation of the sensitive axis changes the projection of the
predicted differential acceleration, giving a signal at a known
phase. The conventional gravity and instrument model must include
the effect of test-body offsets in gravity gradients, as well as
rotation and nongravitational forces. A pair of the same material
provides a control channel. Repeating the measurement with a
second material contrast tests the composition dependence. The
Be--Ti and Al--Pt rows give one design with two linearly
independent contrasts in the effective two-charge space.

To attach an experimental sensitivity to this proposal, let
\(\widehat\eta=\eta+b_{\rm sys}+s_{\rm stat}Z\) for one fixed
contrast, where \(Z\) is standard normal and the remaining
additive bias satisfies \(|b_{\rm sys}|\le B\). The bias bound must
come from independent controls and instrument calibration. Under
the null \(\eta=0\), the event
\(|\widehat\eta|>B+z s_{\rm stat}\) implies \(|Z|>z\). Thus
\[
 |\widehat\eta|>B+z s_{\rm stat}
\]
is a conservative two-sided detection rule for the declared
template. For a true signed amplitude with \(|\eta|\ge\eta_{\min}\),
the least favourable bias reduces the amplitude in its true
direction to \(\eta_{\min}-B\). A sufficient condition for 90 percent
power uniformly over that bias interval is
\begin{equation}\label{eq:fifth-force-robust-power}
 \eta_{\min}\ \ge\ 2B+(z+\Phi^{-1}(0.90))s_{\rm stat},
\end{equation}
where \(\Phi\) is the standard normal distribution function. The
first \(B\) accounts for the detection threshold, and the second
for the least favourable bias under the alternative. Scans over
range or template require the critical value for the declared
global test. A projected sensitivity at a fixed amplitude remains
conditional on the noise model and control budget of the
instrument.

As an example, take \(z=5\) for one template and a target
\(\eta_{\min}=10^{-15}\). With \(B=10^{-16}\), the statistical
standard error must be at most \(1.27\times10^{-16}\) for the
specified power. Applying the same rule to the published
MICROSCOPE statistical error \(2.3\times10^{-15}\) and systematic
bound \(1.5\times10^{-15}\) gives a sufficient detectable
amplitude of \(1.74\times10^{-14}\) at 90 percent power under this
design model \cite{Touboul2022}. The value \(10^{-15}\) sets a
sensitivity goal in this example. The calibration interval above
includes zero and does not furnish such an amplitude floor.

A nearby movable source offers an additional check when the
predicted acceleration is within reach of the apparatus. For
test materials \(A_i,B_i\), measure their differential
acceleration with source material \(S_j\) and then \(S'_j\).
Assume the two source configurations have the same mass \(M\)
and distance \(r\) in the point-source limit. Refer both readings
to the same signed direction toward the source. Write
\(\lambda\) for the scalar force range, \(g_N=GM/r^2\),
\(\Delta_i=\alpha_{A_i}-\alpha_{B_i}\) and
\(\Delta'_j=\alpha_{S_j}-\alpha_{S'_j}\).
The difference between the two readings, \(\delta a_{ij}\),
has the template
\begin{equation}\label{eq:fifth-force-double-contrast}
 \frac{\delta a_{ij}(r)}{g_N}
 =2\Delta_i\Delta'_j(1+r/\lambda)e^{-r/\lambda}.
\end{equation}
This follows by subtracting the two leading differential
accelerations obtained from \eqref{eq:yukawa-potential}. For extended
bodies one integrates the vector force kernel over the surveyed
source and test-body mass and charge distributions. Any residual
Newtonian difference from the geometry or mass multipoles enters
the conventional gravity model and its uncertainty budget.

At fixed \(r\) the point-source matrix in
\eqref{eq:fifth-force-double-contrast} is an outer product. With
two independent choices on each side its determinant must vanish
for the single-scalar branch. When the calibrated charges are
nonzero it also predicts relative signs and amplitude ratios.
The radial change in the signal after division by \(g_N\)
provides a further check. For example, for \(r=\lambda\) and
\(r=2\lambda\) the ratio of the normalized second reading to the
first is \(3/(2e)\). A reversal of the physical position of the
source or test pair supplies the corresponding change in the
signed laboratory template. These tests require uncertainties
from thermal changes, tilt, electric and magnetic forces, and
gravity gradients to be propagated through the same analysis.
Correlation with the modulation by itself does not establish
its origin.

Use the same ordered pair of materials in the test and source
contrasts and keep the common point-source geometry. Then
\(\Delta'_i=\Delta_i\), and the diagonal reading is proportional
to \(\Delta_i^2\). It is positive for a nonzero charge contrast
in the declared sign convention, independently of the sign of
the Earth's scalar charge. With two ordered pairs exchanged in
both roles, the ideal matrix is symmetric positive semidefinite
and satisfies \(D_{12}^2=D_{11}D_{22}\), where
\(D_{ij}=\delta a_{ij}/g_N\) at common \(r\).
These relations test the composition dependence along with the
nonzero amplitude. The diagonal signal is quadratic in a
possibly small charge contrast. Earth-source measurements
determine products with the Earth's charge and do not set the
absolute signal size of this local test without further matching.

For scale, a point source of \(10^3\,{\rm kg}\) at \(1\,{\rm m}\)
produces \(6.67\times10^{-8}\,{\rm m\,s^{-2}}\) of Newtonian
acceleration. An effective differential fraction of \(10^{-15}\)
for that source would give \(6.67\times10^{-23}\,{\rm m\,s^{-2}}\).
The Earth-attractor fraction can be carried over to this estimate
only if the effective charges and range factors agree. The
measurable source strength, rather than the possibility of
modulating a small source, sets the sensitivity of this channel.

For a prospective comparison, specify the sign convention,
material charges, source geometry, range or range grid, control
channels and decision rule before opening the target readings.
Use independent calibration data to give a signed prediction and
its covariance. Evaluate the departure from zero and the agreement
with that prediction as separate tests. A replicated nonzero
signal with the predicted phase, material ratios and accessible
distance dependence would constitute evidence of an additional
interaction of the declared form. A null result instead bounds the
coupling combinations at the tested ranges. These are criteria
for a new measurement.

\subsection{What the historical copper measurements add}
\label{subsec:historical-copper-transfer}

A different composition may improve the transfer even when its
measurement is less precise. To quantify this trade-off, add the
Earth-source Be--Cu and Be--Al values of Su et al.~\cite{Su1994WEP}
to the previous two ground inputs. The four observations, in units
of \(10^{-13}\), are
\[
 y=(0.3,-0.7,-19,-2)^{\mathsf T},\qquad
 s=(1.8,1.3,25,28)^{\mathsf T}.
\]
Here \(s\) records the four published marginal standard errors.
The third response row uses the same atomic response
approximation at nominal \((A,Z)=(64,29)\) for Cu, giving
\(Q_{\rm Cu}=(.08338016,.00267391)\). This is a mass-number proxy
for natural copper, and the calculation keeps the response rows
fixed. Applying the same Be and Al coefficients to both experiments
omits any specimen-specific differences. Each ratio must describe
the same effectively long-range Earth-source normalization.

Write \(A\) for the four-row ground design and \(b\) for
the TiAlV--PtRh row of the preceding subsection. A linear predictor
\(w^{\mathsf T}y\) is unbiased for every two-component amplitude
when \(A^{\mathsf T}w=b^{\mathsf T}\). If the four errors are
uncorrelated, minimize \(\sum_i(s_iw_i)^2\) under this constraint.
The resulting satellite transfer has mean \(6.4852\times10^{-13}\)
as estimated from the ground data and calibration standard error
\(1.8908\times10^{-12}\). The latter is only \(1.8\%\) smaller
than \(1.9255\times10^{-12}\) from the original two rows.

There is also a sharp bound using only the marginal errors.
For any admissible correlation matrix the calibration standard
error is at most \(\sum_i s_i|w_i|\), by Cauchy--Schwarz applied
to each covariance. The bound is attained by the rank-one
correlation matrix with entries \({\rm sgn}(w_i){\rm sgn}(w_j)\),
taking sign \(+1\) when \(w_i=0\).
To minimize this worst-case error, use a vector \(d\in\mathbb R^2\)
satisfying \(|(Ad)_i|\le s_i\). Then any unbiased weights obey
\[
 b d=w^{\mathsf T}Ad\le\sum_i s_i|w_i|.
\]
Solve for \(d\) using \((Ad)_1=s_1\) and \((Ad)_2=-s_2\),
with \(s_i\) in the units displayed above. The other two ratios
\((Ad)_i/s_i\) are \(0.26578\) and \(-0.04643\); the inequalities
hold for all four rows. The original weights
\((7.83648,-10.08168,0,0)^{\mathsf T}\), using their unrounded
values, attain equality by construction. Thus the copper and older
aluminium observations do not improve the best worst-case
calibration standard error among linear unbiased transfers for these
four rows when all correlations are left unconstrained. Releasing a
usable covariance or justified restrictions on its entries would
allow a different comparison. Under the same Gaussian model with
fixed material rows, the conservative mean interval remains
\([-4.393,6.274]\times10^{-12}\), which includes zero.

For the proposed Be--Ti and Al--Pt measurements the target weights
give a sharper design calculation. In the same charge coordinates
\(\kappa_2(A)\) changes from \(86.73\) to \(6.98\) on replacing
the second row. The target standard-error multiplier for equal,
independent input errors changes from \(12.769\) to \(0.891\).
The condition number describes the full inversion, while the
multiplier describes a specified target. With independent
calibration and target runs, and each error contribution bounded by
\(2.3\times10^{-15}\) in standard-deviation units, the conservative
Gaussian standard deviation for comparing a frozen forecast and a
new reading is \(\sqrt{2}(2.3\times10^{-15})\).
Three times this quantity is \(9.76\times10^{-15}\). For a
one-sided test with a preregistered sign and a three-standard-deviation
critical value, a true mean discrepancy of \(1.39\times10^{-14}\)
gives \(90\%\) power at that uncertainty scale. This follows by
adding the \(0.90\) standard normal quantile to three and
multiplying by the combined standard deviation. The calculation
assumes independent, centred Gaussian run errors and excludes
additional bounded biases and material errors. A test of a frozen
forecast uses the difference from that forecast; a test of
universal free fall uses the difference from zero. These are
design numbers and involve no observed Al--Pt calibration.

\subsection{A joint fit of published Earth-attractor summaries}
\label{subsec:public-summary-coupling-fit}

Published measurements also permit a retrospective estimate of the
two effective Earth-coupling products. Use the four ground
summaries in Section~\ref{subsec:historical-copper-transfer} and
the final satellite alloy comparison \cite{Touboul2022}.
Append the alloy row \(b\) to the four-row ground design to obtain
\(R\), and fit \(y=Ru+\epsilon\). The entries of \(y\) are
dimensionless Eotvos ratios, and those of \(R\) are differences of
dimensionless composition charges. The products in \(u\) are therefore
dimensionless. For computation, a rescaling of \(y\) and its standard
errors by \(10^{13}\) requires rescaling the fitted products back by
\(10^{-13}\) and their covariance by \(10^{-26}\).
The reference statistical model treats the ground marginal
standard errors as Gaussian scales with zero cross-correlation.
For this reference fit only, combine the satellite statistical
and systematic numbers in quadrature, giving its scale
\(\sqrt{2.3^2+1.5^2}\,10^{-15}\).
The subsequent bias calculation retains the satellite systematic
as a bound.

For a fixed covariance \(C=LL^{\mathsf T}>0\), put
\(\widetilde R=L^{-1}R\) and \(\widetilde y=L^{-1}y\).
Let \(\widetilde R=USV^{\mathsf T}\) be its rank-two singular
value decomposition. The least-squares solution and its covariance
are
\[
 \widehat u=VS^{-1}U^{\mathsf T}\widetilde y,\qquad
 C_{\widehat u}=VS^{-2}V^{\mathsf T}.
\]
The five-summary result is
\[
 \begin{aligned}
 \widehat u_{\hat m}&=(7.199\pm23.053)\,10^{-12},\\
 \widehat u_e&=(-8.940\pm31.153)\,10^{-12},
 \end{aligned}
\]
where the errors are marginal standard deviations conditional
on the specified charge map and covariance. The zero-product
chi-square is \(1.19883\) and the fitted chi-square is \(0.79770\).
Under the zero-product hypothesis, \(\widetilde y\) is a
standard normal vector and the improvement is its squared
projection onto the two-dimensional column space of
\(\widetilde R\). Hence
\[
 \Delta\chi^2=0.40113,\qquad
 \Pr(\chi^2_2\ge\Delta\chi^2)=0.81827 .
\]
The origin lies in the joint confidence region of
Figure~\ref{fig:public-summary-coupling-fit}.
Using only the two recent ground summaries and the satellite
gives \(\Delta\chi^2=0.37662\) and \(p=0.82836\).
The inclusion of the two historical observations therefore leaves
the zero-compatible conclusion intact in this model.

\begin{figure}[tbp]\centering
\includegraphics[width=\linewidth]{public_fifth_force_fit.pdf}
\caption{Retrospective fit to five published Earth-attractor
summaries under the fixed independent Gaussian reference model.
Left, joint 68 and 95 percent regions for the effective
coupling products and the origin. Right, signed residuals divided
by their assumed standard errors, with bars of unit length in
each direction. The satellite participates in this fit.}
\label{fig:public-summary-coupling-fit}
\end{figure}

The fitted alloy contrast is
\((-1.4986\pm2.7459)\,10^{-15}\). It uses the satellite result
in parameter estimation. Ground data alone gave the much broader
transfer in the preceding section. Agreement of the joint
fit with the satellite therefore supplies no independent test
of that fitted mean.

To test sensitivity to the satellite systematic, replace its
mean by \(b u+b_{\rm sys}\) and minimize over
\(|b_{\rm sys}|\le1.5\times10^{-15}\), using
\(2.3\times10^{-15}\) for its statistical standard error.
The profiled zero-product and fitted chi-squares become
\(0.90042\) and \(0.79715\), respectively. Their difference is
\(0.10327\). Boundary nuisance parameters change the reference
distribution of a likelihood-ratio statistic, so this calculation
is reported as a sensitivity comparison.
For the satellite contrast alone, expanding its Gaussian
95 percent interval by the bias bound gives
\([-7.5079,4.5079]\,10^{-15}\).

The ground covariance is another independent input. Varying
the correlation of the two recent ground errors from \(-0.9\)
to \(0.9\), with the other rows independent, gives \(p>0.60\)
throughout the sampled grid. At the illustrative correlation
\(0.99\) the nominal value becomes \(0.039\). A correlation
selected from the resulting significance would require a
different statistical test. Calibration records must determine
it before a detection claim.

These fits constrain the declared effective products. Determining
the scalar range, the source charge and the microscopic
mother parameters separately requires additional observables
and matching relations. The reference errors also omit
uncertainty in specimen composition and in the nuclear response
approximation. A nonzero discovery would require an observed
effect that remains significant with those uncertainties and the
conventional-force model included.

\subsection{Calibration required for a signed frozen test}
\label{subsec:force-frozen-amplitude-gate}

A target experiment can measure a very small contrast and still have
little power to test a branch whose calibration permits vanishing
coupling. We quantify this distinction for the same Earth-source
contrast and material map as in the public-summary analysis. Let
\(u\) be the effective coupling vector and \(b\) the frozen target
row. Before the target data are available, let \(\mathcal C_{\rm cal}\)
be a simultaneous calibration region for the model inputs. For the
fixed row and a bound \(B_{\rm match}\geq0\) on the absolute
material and theory matching error, the allowed true contrast is
enclosed by
\begin{equation}\label{eq:force-frozen-envelope}
 I_{\rm cal}=
 \left[\inf_{u\in\mathcal C_{\rm cal}}bu-B_{\rm match},\ 
       \sup_{u\in\mathcal C_{\rm cal}}bu+B_{\rm match}\right].
\end{equation}
If the row or the source geometry is uncertain, take the image of
the joint calibration set over that uncertainty as well. A reported
probabilistic calibration band carries its stated coverage under
the chosen calibration model.

The ground-only calibration uses four ground summaries, a rank-two
response matrix, and a fixed diagonal covariance built from the
reported standard errors. The fit of the two effective couplings has
\(N_{\rm dof}=4-2=2\), with
\begin{equation}\label{eq:force-ground-fit-diagnostics}
 \chi^2_{\min}=0.67951,\qquad
 \chi^2_{\min}/N_{\rm dof}=0.33976,\qquad
 p_{\rm gof}=\Pr(\chi^2_2\geq 0.67951)=0.71194 .
\end{equation}
The goodness-of-fit probability uses the Gaussian residual
distribution of the ground-only model. The two-sided test of a
zero transferred alloy contrast instead uses the standardized
contrast \(z_{\rm alloy}=0.343\), with
\(p_{\rm alloy}=2\Phi(-|z_{\rm alloy}|)=0.73161\), where
\(\Phi\) is the standard normal distribution function.

The marginal 95 percent confidence interval for the mean alloy
contrast uses the standard normal quantile
\(\Phi^{-1}(0.975)=1.959964\). Its standard error comes from the
fixed calibration covariance, so the residual degrees of freedom
enter the goodness-of-fit calculation while the interval uses
normal quantiles. The interval is
\begin{equation}\label{eq:force-ground-sign-band}
 (6.4852\pm1.9600\cdot18.9081)\,10^{-13}
 =[-3.0574,\,4.3544]\,10^{-12}
 \quad\text{to the reported precision}.
\end{equation}
This band describes the mean contrast at the fixed row. A future
measured contrast also carries the target instrument's uncertainty.
It already crosses zero with \(B_{\rm match}=0\), and the full
matching uncertainty cannot establish a sign by widening it.
The target's statistical precision does not enter this sign check.
Using the published satellite measurement in the calibration would
change the calibration set and the prospective interpretation.

For a future independent Earth-source test, suppose \(I_{\rm cal}\)
lies on one side of zero. Freeze its sign \(s\in\{-1,1\}\) and
its amplitude floor \(L=\inf_{\eta\in I_{\rm cal}}s\eta>0\).
With the observation model of
\eqref{eq:fifth-force-robust-power}, test the null using
\(s\widehat\eta>B+z s_{\rm stat}\). Conditional on the
independent calibration and predeclared target template, the null
false positive probability is at most \(1-\Phi(z)\). In the least
favourable admissible target bias, the alternative mean in the
selected direction is at least \(L-B\). Its probability of
crossing the test threshold is at least
\(\Phi((L-2B)/s_{\rm stat}-z)\). Thus 90 percent uniform power
over the frozen interval and target bias bound follows if
\begin{equation}\label{eq:force-frozen-calibration-gate}
 L\geq 2B+\bigl(z+\Phi^{-1}(0.90)\bigr)s_{\rm stat}.
\end{equation}
The statement applies on the event that the true contrast is in
the calibration band. The source and material definition and any
global correction for multiple target templates are fixed before
the target observations.

Detection against the null and agreement with the frozen branch are
separate checks. One predeclared branch exclusion test is to compare
the observed contrast with
\(I_{\rm cal}+[-B-z_{\rm fit}s_{\rm stat},B+z_{\rm fit}s_{\rm stat}]\)
for a specified two-sided quantile \(z_{\rm fit}\). If the true
contrast belongs to \(I_{\rm cal}\), then leaving this expanded
interval requires a noise fluctuation larger than
\(z_{\rm fit}s_{\rm stat}\) in magnitude. A union bound accounts
for calibration-band noncoverage when assigning an unconditional
error budget. A significant detection compatible with that interval
would still require confirmation of the dependence on source and
material composition. The ground data in
\eqref{eq:force-ground-sign-band} provide a retrospective transfer
and a calibration limit for this protocol.

\subsection{Shared physical parameters and object-dependent inputs}
\label{subsec:observation13-shared}

A joint prediction must separate universal coefficients from the measured
state of each object. For source \(j\), write
\[
 \mathcal O_j=\mathcal P_j(\vartheta_{\rm phys},\eta_j),
\]
where \(\vartheta_{\rm phys}\) is the common physical parameter vector and
\(\eta_j\) contains masses, spins, environments, distances and instrument
parameters. A prescribed treatment of these object-dependent quantities
does not amount to refitting the universal coupling. Conversely, assigning
an independent universal coupling to every source removes the proposed
restriction.

For example, in units \(c=1\), let \(\mathcal M_j=G_NM_j\), and keep
one curvature--scalar coefficient \(\lambda_3\), one scalar mass
\(m_\varphi\), and one reduced Planck mass \(M_{\rm P}\). Then
\[
 \zeta_j=\frac{\lambda_3^2}{M_{\rm P}^2\mathcal M_j^4},
 \qquad \mu_j=m_\varphi\mathcal M_j,\qquad
 \zeta_j\mu_j^4=\frac{\lambda_3^2m_\varphi^4}{M_{\rm P}^2}.
\]
Thus equal dimensionful inputs imply different dimensionless strengths
for different masses. A fit that holds both \(\zeta_j\) and \(\mu_j\)
fixed across unequal masses generally changes the theory between objects.
This algebraic scaling is not itself a new astronomical detection; it is
a restriction that a completed forward model must obey.

The same matter action must determine scalar forces, clock sensitivities
and the motion of emitting matter. Scalar charges can depend on
composition and environment even when a fundamental coupling is common.
Consequently screening, binding-energy sensitivities and detector response
cannot be omitted from a claimed cross-channel comparison. Tensor-sector
equality of inertial and gravitational mass is a separate statement from
the absence of an additional scalar force.

\subsection{Prediction with calibration uncertainty}
\label{subsec:observation13-predictive}

Parameter freezing can retain uncertainty. If calibration determines
\(p(\vartheta_{\rm phys}\mid D_{\rm cal})\), a predictive density is
\[
 p(D_{\rm test}\mid D_{\rm cal})=
 \int p(D_{\rm test}\mid\vartheta_{\rm phys},\eta)\,
       p(\eta\mid\vartheta_{\rm phys},\mathcal I_{\rm test})\,
       p(\vartheta_{\rm phys}\mid D_{\rm cal})\,
       d\eta\,d\vartheta_{\rm phys}.
\]
The nuisance model, observation map, likelihood, numerical-error model
and test statistic are specified before using \(D_{\rm test}\).
The input \(\mathcal I_{\rm test}\) must record any independent measurements
used to characterize the target. If a nuisance parameter is estimated
from target data, the same estimation procedure is part of the likelihood
and of its repeated-sampling calibration. It cannot be ignored when
computing the significance of agreement.

GWOSC strain, NICER timing and spectral products, and EHT interferometric
data require different forward and instrument models. A posterior computed
under a general-relativistic waveform is not automatically a posterior
under the modified waveform. JHTDB supplies direct numerical simulation
data; a held-out comparison with it is a numerical benchmark rather than
an experimental observation. Synthetic Gaussian draws provide a further,
separate class of calculation. These data sources answer different
questions and must retain their provenance.

Completing the statistical protocol does not establish that the physical
model passes it. The finite oscillator comparison in the mother paper
\cite{HuUnified2026} demonstrates the procedure with generated observations;
it supplies no replacement for the still-required astrophysical forward maps.

\section{Cross-sector response and independent validation}
\label{sec:empirical-data-protocol}

A common origin becomes predictive when its reduction maps constrain
observables that have not been used to select the model. This section
specifies that requirement at a finite regulator. It distinguishes a
calculation within a specified model from a derivation of that model's
physical coefficients. In particular, eliminating unresolved variables
usually introduces memory; the resulting static stiffness is not by itself
a Kerr propagation operator.

\subsection{Shared hypotheses, parameters, and observable consequences}
\label{sec:five-point-status-ledger}

A shared reduction starts from one specified state space, action, residual
metric, mobility, path cost, reference law, and projection. Its consequences
depend on matching the action, generator, covariance, boundaries, and clock
in the physical branch. The curvature-sourced scalar response provides one
example: its massless charge relation uses the topological result of Prabhu
and Stein \cite{PrabhuStein2018}, while the common-weight hypothesis relates
its coefficient to coefficients in the other retained terms.

The numerical weights, invariant-form normalizations, physical projections,
scalar mass, and constitutive maps are supplied or independently matched
data unless a separate selection argument determines them. In particular,
\((S,\theta,M)\mapsto(aS,a\theta,M/a)\), \(a>0\), leaves the finite diffusion
law unchanged. Uniqueness of a stationary response for fixed coefficients
does not remove this freedom. The following identifiability calculation
determines precisely which observations are unchanged by that scaling.

The stationary scalar boundary problem and cross stress determine part of
the gravitational reduction. Tensor resonance coefficients
\(C_{\ell m}(a/M)\) additionally require the coupled metric calculation.
A non-vacuum accretion observable \(D(a/M,\dot M,\ldots)\) requires its
transport and radiation map. The Kerr companion supplies selected leading
tensor coefficients on an explicitly matched massless vacuum branch by
normalizing published coupled spectral results. This does not evaluate
the general massive tensor response. A separate massive zero-spin
calculation now supplies the local surface-flux response of a prescribed
steady test thin disc, including the leading conformal matter contribution.
It does not supply a rotating radiative accretion flow or a detector map.
For a strictly positive scalar mass, a separate coercive stationary
problem gives a unique finite-energy weak scalar response and a
residual-controlled numerical susceptibility. Its shared-weight amplitude
still needs an independently constrained curvature scale; calibrating
the elementary force strength and scalar mass alone leaves that scale free.
Their use in prediction requires a parameter vector fixed from
independent calibration, followed by propagation of source, instrument,
and model uncertainty.

Numerical refinement and symbolic residuals test the specified equations.
An observational comparison instead uses the full forward map and the
held-out protocol in Section~\ref{sec:frozen-observation-protocol}.
GWOSC strain, NICER timing and spectra, and EHT interferometry require
their respective instrument likelihoods; JHTDB supplies numerical
fluid data. Access to those products alone establishes neither a fit
nor a common-parameter validation.

\subsection{Identifiability theorem for the present mother data}
\label{sec:identifiability-no-go}

The coupling question can be settled rigorously at the level of the present
finite diffusion data.  Let \(\mathscr L_{S,\theta,M,c}\) denote the law of
\[
 \dd X_t=\bigl[-M\nabla S+\theta\,\operatorname{div}M+c\bigr](X_t)\,\dd t
             +\sqrt{2\theta M}\,\dd W_t ,
\]
with fixed domain, reference measure, boundary condition, and a unique
martingale problem.  For every \(a>0\), define
\[
 T_a(S,\theta,M,c)=(aS,a\theta,M/a,c).
\]
Then
\[
 -\frac{M}{a}\nabla(aS)+a\theta\,\operatorname{div}(M/a)+c
 =-M\nabla S+\theta\,\operatorname{div}M+c,\qquad
 2(a\theta)(M/a)=2\theta M .
\]
The Gibbs exponent is also unchanged:
\((aS)/(a\theta)=S/\theta\).  Hence
\[
 \mathscr L_{T_a(S,\theta,M,c)}
 =\mathscr L_{S,\theta,M,c}
\]
for every path observable defined in the declared physical time.  The map
from these coefficients to the state-path law is therefore non-injective.
No estimator based only on that law can distinguish two points on this
normalization orbit. In particular, its likelihood cannot select the
absolute normalization without independent thermodynamic calibration.
An HJB value or a Noether charge is a law-only statistic only after its
cost and observable definitions have also been fixed. For example, the
same uncontrolled state process with running costs \(1\) and \(a\),
zero terminal cost, and horizon \(T\) has values \(T-t\) and \(a(T-t)\).
Thus equality of state-path laws alone does not imply equality of
externally normalized costs or charges.

There is a second obstruction after this normalization is fixed.  For a
direct sum of \(r\) compact simple ideals, every invariant positive form has
\[
 h=\sum_{i=1}^{r} c_i h_i,\qquad c_i>0 .
\]
One linear trace normalization removes at most one degree of freedom; the
admissible coefficient set still has local dimension \(r-1\).  The matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
give an elementary finite counterfamily with distinct cross-couplings,
strict positivity, normalizable Gibbs laws, and well-posed linear
diffusions.  Thus positivity, Gibbs invariance, finite HJB well-posedness,
and stochastic symmetry identities do not imply unique relative couplings.

The first calculation establishes non-identifiability of absolute
normalization from the state-path law. The second establishes that
positivity, invariance, and well-posedness do not select the relative
couplings. These are different conclusions. Once the normalization orbit
has been quotiented out, a relative coupling can still be identifiable
from data. For example, the diffusion with drift \(-H_hx\) and covariance
\(2\theta I\) has stationary covariance
\[
 C_h=\frac{\theta}{1-h^2}
     \begin{pmatrix}1&-h\\-h&1\end{pmatrix},
 \qquad h=-\frac{(C_h)_{12}}{(C_h)_{11}}.
\]
Thus its exact stationary law determines \(h\), even when the common
variance scale is unknown. This identification does not derive the value
of \(h\) from positivity or invariance.
One route to an independently selected coupling is a functional
\(F_{\rm sel}\) on the physical quotient with the existence and strictness
properties stated below. It is a sufficient route, not the only possible
selection mechanism. Introducing such a functional to reproduce a desired
value adds model data rather than deriving it from the existing Gibbs,
HJB, or Noether conditions.

The scaling calculation exhibits a nontrivial equivalence orbit of the
coefficient-to-law map; it does not classify its entire kernel. The relative
weight example separately disproves selection from positivity and invariance
alone. Additional measurements can distinguish relative weights, but they
do not turn those weights into deductions of the original premises.
\subsection{Conditional coupling-selection theorem}
\label{sec:conditional-coupling-selection}

The normalization obstruction does not prevent a conditional selection
theorem once the missing physical data are supplied. Let \(\Theta\) be the admissible
parameter space and let \(\sim\) identify gauge, normalization, and
operationally indistinguishable descriptions.  Assume that the quotient
\(\Theta/\!\sim\) carries the declared topology and that the energy,
temperature, and physical-time units have been fixed independently.  Suppose
the mother model derives a functional
\[
 F_{\rm sel}:\Theta/\!\sim\ \longrightarrow\mathbb R\cup\{+\infty\}
\]
\begin{theorem}[Conditional unique-coupling selection]
\label{thm:conditional-coupling-selection}
Assume that the quotient has a fixed metrizable realization, that
\(F_{\rm sel}\) is proper, bounded below, and lower semicontinuous, and
that every finite sublevel set is compact. For uniqueness, assume either
that its effective domain is identified with a convex subset of a real
vector space on which it is strictly convex, or that an explicitly
identified candidate \(\vartheta_0\) satisfies
\(F_{\rm sel}(\vartheta)-F_{\rm sel}(\vartheta_0)\ge\delta>0\)
for every other admissible class. In the latter case the gap must be
established by a separate calculation. Then there is
one and only one equivalence class
\[
 \vartheta_* = \operatorname*{arg\,min}_{\vartheta\in\Theta/\!\sim}
 F_{\rm sel}(\vartheta).
\]
\end{theorem}
\begin{proof}
A minimizing sequence is eventually contained in a compact sublevel set and
therefore has a convergent subsequence; lower semicontinuity attains the
infimum.  If two distinct minimizers existed, strict convexity would make
the value at their midpoint strictly smaller. In the strict-gap case the
strict gap gives the same contradiction.  The selected representative is
unique only if an additional gauge or normalization convention selects
exactly one representative of that equivalence class.
\end{proof}

This theorem is conditional.  It becomes a deduction of the mother model
only if the displayed \(F_{\rm sel}\), the quotient, the units, and the
coercivity/strictness estimates are derived independently from that model.
Adding \(F_{\rm sel}\) solely to obtain a preferred numerical coupling would
instead add a new physical postulate. The normalization obstruction and
the failure of positivity alone to select relative weights remain in force;
neither excludes identification from additional observations.

\subsection{Declared mother-cost selection principle}
\label{sec:declared-selection-principle}

To turn the conditional selection theorem into a testable model extension, we
declare the following additional principle explicitly.  After fixing the
energy, temperature, and physical-time units and passing to
\(\Theta/\!\sim\), let \(\pi_\vartheta\) denote the stationary law of the
specified regulated generator whenever it exists.  For a dimensionless joint
residual \(q_\vartheta\) and a fixed positive residual metric
\(\mathsf H_{\rm ref}\), define
\[
 \Phi_{\kappa}(q)=
 \begin{cases}
 (e^{\kappa q}-1-\kappa q)/\kappa^2,&\kappa\ne0,\\[2pt]
 q^2/2,&\kappa=0,
 \end{cases}
 \qquad \Phi_\kappa(q)\ge0,
\]
and
\[
 F_{\rm sel}([\vartheta])
 :=\limsup_{T\to\infty}\frac1T
   \mathbb E_{\pi_\vartheta}\!\left[
   \int_0^T\!
   \left\{\frac12 R_\vartheta^{\mathsf T}
          \mathsf H_{\rm ref}^{-1}R_\vartheta
        +\eta_{\rm sel}\Phi_{\kappa_{\rm risk}}
          (q_\vartheta)\right\}\dd t\right].
\]
Here \(\eta_{\rm sel}\ge0\) is a separately declared dimensionless
penalty weight, and \(\kappa_{\rm risk}\ge0\) is the dimensionless risk
parameter. Neither symbol redefines the original exponential-cost
coefficient \(\kappa_{\rm cost}\). The residual metric, residuals, and
score must descend to the quotient; otherwise the minimization is not a
well-defined operation on physical equivalence classes. The
\emph{mother-cost selection principle} (SP) chooses the equivalence class
that minimizes this dimensionless long-time cost, subject to the exact
positivity, conservation, gauge, parity, and generator-matching constraints.
The subtraction \(1+\kappa q\) makes the risk term continuous at
\(\kappa=0\); no sign or convexity claim is made for a dimensional \(q\)
before its normalization is declared.

SP is a new, explicitly declared physical postulate unless a microscopic
derivation of this stationary score from the mother action is supplied.
Consequently the conditional theorem above proves uniqueness only when SP's
functional is independently shown to be lower semicontinuous, coercive, and
strictly convex (or separated by a certified discrete gap) on the quotient.
The finite construction below tests SP directly. These analytic properties
and a unique numerical physical coupling have not been established for the
full continuum theory.
\subsubsection{Stationary averaging, integrability, and parameter sensitivity}
\label{sec:selection-score-analysis}

Let \(c_\vartheta(x)\) denote the nonnegative integrand in SP, with
\(\mathsf H_{\rm ref}>0\) and \(\eta_{\rm sel}\ge0\). For a stationary
initial law, Tonelli's theorem gives, for every \(T>0\),
\[
 \frac1T\mathbb E_{\pi_\vartheta}
       \int_0^T c_\vartheta(X_t)\,\dd t
 =\int c_\vartheta\,\dd\pi_\vartheta.
\]
Thus the stated long-time score is exactly a one-time stationary
expectation, including the possibility of the value \(+\infty\). No
ergodic theorem is needed for this equality. Almost-sure estimation from
a single trajectory additionally requires ergodicity and integrability.
For positive risk, finite polynomial moments do not suffice: the score
requires the relevant exponential moment. For example, if a residual
is quartic in a nondegenerate Gaussian state, its positive exponential
moment is generally infinite. A nonempty finite-score domain must be
established before applying the selection theorem.

This stationary expectation must also be distinguished from the path
cumulant rate
\[
 \Lambda_\vartheta(k)
 =\lim_{T\to\infty}T^{-1}\log
   \mathbb E\exp\!\left(k\int_0^T c_\vartheta(X_t)\,\dd t\right).
\]
SP, as defined above, is not this cumulant rate or a path relative entropy.
The two functions have different integrability and spectral requirements.
Calling the stationary penalty informational does not identify it with
a Girsanov likelihood or a large-deviation rate function.

A useful conditional existence result is elementary. Suppose the parameter
quotient is represented by a compact metric space \(K\), the state space
is fixed and Polish, \(\vartheta\mapsto\pi_\vartheta\) is weakly
continuous, and the continuous costs \(c_\vartheta\) converge uniformly
on compact state sets as the parameter converges. Suppose also that the
stationary laws are uniformly tight and the costs are uniformly integrable
under these laws. Truncation to a compact set followed by bounded continuous
convergence shows that \(\pi_\vartheta(c_\vartheta)\) is continuous.
Compactness then gives a minimum. For unbounded costs, the tail estimate
is an essential part of this argument. These conditions give existence;
they do not give strict convexity or uniqueness.

Even strict convexity of the integrand in the parameter need not survive
averaging against a parameter-dependent law. To see this, let
\[
 \dd X_t=-[X_t-(v+\sin v)]\,\dd t+\sqrt2\,\dd W_t,
 \qquad c_v(x)=(v-x)^2,\qquad v\in[-\pi,\pi].
\]
The unique stationary law is \(N(v+\sin v,1)\). Although
\(\partial_v^2 c_v(x)=2\), its averaged score is
\(F(v)=1+\sin^2v\), with three minimizers at \(-\pi,0,\pi\).
This is a counterexample to inferring uniqueness of the selection score
from convexity of the residual penalty alone.

For a differentiable stationary family, the missing derivative can be
computed. Assume that differentiation under stationary integration is
justified and that the centered Poisson problem has a solution in a
common generator domain:
\[
 \mathcal L_\vartheta u_\vartheta
       =c_\vartheta-F(\vartheta),\qquad
 \pi_\vartheta(u_\vartheta)=0.
\]
Differentiating \(\pi_\vartheta\mathcal L_\vartheta=0\), and using
\(\partial_i\pi_\vartheta(1)=0\), gives
\[
 \partial_i F
 =\pi_\vartheta(\partial_i c_\vartheta)
   -\pi_\vartheta((\partial_i\mathcal L_\vartheta)u_\vartheta).
\]
The second term is the stationary-law response. Omitting it generally
changes both the stationary point and the Hessian. A strong-convexity
certificate therefore concerns the complete derivative, in the tangent
directions of the constrained quotient.

There is also a temporal identifiability limitation. If different
circulation drifts preserve the same \(\pi_\vartheta\), and if
\(c_\vartheta\) does not depend on those drifts, SP gives them the same
score. For an isotropic Gaussian law, the diffusions with drift
\(-x+\omega Jx\), \(J^{\mathsf T}=-J\), illustrate this freedom.
Choosing a stationary distribution alone therefore does not select a
nonzero stationary current or an arrow of time. Those require the
generator, parity convention, and appropriate path observables.

\subsubsection{A selection problem solved without an assumed convexity claim}
\label{sec:explicit-sp-example}

The following finite example tests what the new principle actually selects.
Fix the noise scale \(\theta>0\), the reference residual metric
\(\mathsf H_{\rm ref}=I\), and all units. Let
\[
 H_g=\begin{pmatrix}1&g\\g&1\end{pmatrix},\qquad
 \dd X_t=-H_gX_t\,\dd t+\sqrt{2\theta}\,\dd W_t,
 \qquad |g|<1.
\]
The solution is a Gaussian Ornstein--Uhlenbeck process. Since the drift
eigenvalues are \(1\pm g>0\), its invariant law is uniquely
\(\pi_g=N(0,\theta H_g^{-1})\), and its mean and covariance converge
to that law. Declare the residual
\(R_g=gJX\), where \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and put \(q_g=|R_g|^2/2=g^2|X|^2/2\). These residual choices are
additional model data; they are not consequences of invariance.
Orthogonal diagonalization gives independent coordinates with variances
\(\theta/(1+g)\) and \(\theta/(1-g)\). Hence
\[
 m_g:=\mathbb E_{\pi_g}q_g=\frac{\theta g^2}{1-g^2},\qquad
 M_g(k):=\mathbb E_{\pi_g}e^{kq_g}
 =\prod_{\sigma\in\{-1,1\}}
       \left(1-\frac{k\theta g^2}{1+\sigma g}\right)^{-1/2}.
\]
For \(k>0\), the last expression is finite exactly when
\(k\theta g^2<1-|g|\). The score is therefore
\[
 F(g)=m_g+\frac{\eta_{\rm sel}}{k^2}
             [M_g(k)-1-km_g]
\]
on this finite-moment domain. With positive \(\eta_{\rm sel}\), it is
\(+\infty\) outside the domain. If \(\eta_{\rm sel}=0\), the risk
term is absent rather than interpreted as \(0\cdot\infty\).
At \(k=0\), Gaussian fourth moments instead give
\[
 F(g)=\frac{\theta g^2}{1-g^2}
       +\frac{\eta_{\rm sel}\theta^2g^4(2+g^2)}{2(1-g^2)^2}.
\]
These expressions follow directly by integrating the two Gaussian
marginals; they do not use fitted coefficients.

\begin{proposition}[A unique but vanishing cross coupling]
For the displayed residual model, \(g_*=0\) is the unique global
minimizer of SP for \(\theta>0\), \(\eta_{\rm sel}\ge0\), and
\(k\ge0\), with the finite-score convention above.
\end{proposition}
\begin{proof}
The inequality \(e^z\ge1+z\) makes the risk contribution nonnegative.
At \(g=0\), the residual vanishes identically, so \(F(0)=0\).
At any \(g\ne0\) in the finite-score domain,
\(F(g)\ge m_g>0\). Infinite scores cannot minimize it. This proves
global uniqueness without an unverified global Hessian condition.
\end{proof}

For \((\theta,k,\eta_{\rm sel})=(0.7,0.5,0.3)\), the computed scores
at \(g=(0,0.2,0.5,0.7)\) are respectively
\(0\), \(0.0294309860515\), \(0.254795800047\), and
\(1.00268822460\). Independent Gaussian quadrature agrees with the
closed exponential moments to less than \(10^{-12}\) in these cases.
This is a numerical check of the finite example, not a measurement of
a physical coupling. At zero noise the attracting stationary law is
\(\delta_0\) for every \(g\), and every score vanishes. Thus uniqueness
in this example is not uniform in the zero-noise limit. A nonzero
selected physical coupling needs independently justified competing terms
or constraints; it cannot be inferred from the name of the selection
principle.

\begin{figure}[htbp]
\centering
\includegraphics[width=.8\linewidth]{selection_score.pdf}
\caption{The exactly specified Gaussian selection example at
\(\theta=0.7\), \(\kappa_{\rm risk}=0.5\), and
\(\eta_{\rm sel}=0.3\). The risk penalty increases the cost away from
zero, while the minimum is already fixed by the declared quadratic
residual. The curve is a finite-model computation.}
\label{fig:finite-selection-score}
\end{figure}

\subsection{Perturbative tensor response and observable matching}
\label{sec:kerr-completion-certificate}

For the matched action used in the Kerr branch, a consistent tensor prediction
requires the following background and perturbation equations. Let \(h^{(2)}\) solve
\[
 M_{\rm P}^{2}\,\delta G_{ab}^{\rm K}[h^{(2)}]
   =T^{\varphi}_{ab}[\varphi_1]+T^{\rm int}_{ab}[\varphi_1]
\]
with a specified gauge, regular future-horizon data, fixed asymptotic mass
and spin, and no unlisted homogeneous perturbation.  Let
\(\Pi_{\rm phys}\) be the corresponding constraint and gauge projection and
\(G_{\rm K}^{\rm stat}\) an inverse, on the chosen stationary source and
solution spaces, of \(M_{\rm P}^2\delta G^{\rm K}\) after those zero modes
are removed. Existence of this inverse is an additional analytic hypothesis;
it is not supplied by the scalar boundary problem. The first
backreaction is then
\[
 h^{(2)}=G_{\rm K}^{\rm stat}\Pi_{\rm phys}
       \bigl(T^{\varphi}[\varphi_1]+T^{\rm int}[\varphi_1]\bigr).
\]
After differentiating the complete operator, including the background
change, direct metric terms, scalar-mediated term, and the boundary domain,
the first nonzero resonant correction must have the form
\[
\begin{aligned}
 \mathcal N_{\ell m}
 &:=
 \bigl\langle v_{\ell m},
   \bigl(\mathcal L_{\rm direct}^{[p]}
        +\mathcal L_{\rm bg}^{[p]}[h^{(2)}]
        +\mathcal L_{\rm scalar}^{[p]}\bigr)u_{\ell m}
   \bigr\rangle,\\
 C_{\ell m}
 &:=-\frac{\mathcal N_{\ell m}}
 {\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}u_{\ell m}\rangle},
\qquad
 M\Delta\omega_{\ell m}
 =\varepsilon^{p}C_{\ell m}+o(\varepsilon^p).
\end{aligned}
\]
The stationary correction is an argument of the background-dependent
operator; that operator acts on the oscillating right mode, not on the
stationary correction itself. The left and right resonant states, their bilinear pairing, the boundary
variation, and the order \(p\) must all be supplied.  A scalar profile,
static Schur complement, or mass--spin diffusion does not determine these
objects. A reliable computation requires that (i) the coupled
boundary-value solve converges under radial and angular refinement, (ii) the
constraint residual converges in the same gauge, (iii) the result is
invariant under an allowed gauge change, and (iv) the same frozen
\(\vartheta_\ast\) is used in every held-out observable.

For an accretion observable, the response requires the
non-vacuum equations
\[
 \nabla_aT_{\rm total}^{ab}=0,\qquad
 T_{\rm total}=T_{\rm fluid}+T_{\rm EM}+T_{\rm rad}+T_{\rm cross},
\]
an equation of state and closure, radiation transport, boundary and initial
data, and an instrument map. For nonzero reference observable
\(\mathcal D_0\), define its dimensionless leading response at a declared
positive integer order \(q_D\) by
\[
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon^{q_D}D+o(\varepsilon^{q_D})].
\]
All lower derivatives must vanish if \(q_D>1\); a vanishing linear
derivative is not evidence for the absence of a quadratic signal.
The coefficient is determined only after those equations are solved with
the same frozen \(\vartheta_\ast\). It cannot be recovered from
\(T_{\rm cross}^{ab}\) alone.

\subsection{Frozen-parameter validation is a reproducible procedure}
\label{sec:frozen-validation-acceptance}

The no-refit claim is accepted only if the following sequence is recorded:
\begin{enumerate}
\item Freeze the action, regulator, units, clock, projection, and nuisance
parameterization.
\item Select \(\vartheta_\ast\) using only
\(\mathcal D_{\rm cal}\) and exact structural constraints.
\item Publish hashes of source code, input data, and the frozen parameter
file.
\item Open the held-out data only after the preceding steps.
\item Evaluate the complete forward map and likelihood without refitting
\(\vartheta_\ast\).
\item Report uncertainty, model discrepancy, nuisance treatment, baseline
comparison, and a predeclared decision rule.
\end{enumerate}
Application to the gravitational branch requires independently calibrated
\(\lambda_3,m_\varphi\), the backreacted tensor waveform, and the complete
accretion forward map. Those physical inputs and calculations remain
necessary before this procedure yields an observational test.

\subsection{Parameter definitions and selection}
\label{sec:parameter-registry-cross-operator}

For every coefficient, the model record must specify its defining equation,
units, regulator and renormalization scale, physical clock, admissible range,
and origin: prescribed, derived, or independently calibrated. In particular,
the following symbols have different meanings:
\begin{center}
\small
\begin{tabular}{p{.15\linewidth}p{.37\linewidth}p{.37\linewidth}}
\hline
Symbol & Definition & Present role\\
\hline
\(\kappa_{\rm cost}\) & Coefficient multiplying the residual cost in an exponential &
Input; \(\kappa_{\rm cost}q\) must be dimensionless\\
\(\kappa_P\) & Coefficient of the declared curvature term &
Branch coefficient, with units fixed by the action convention\\
\(\kappa_H\) & Surface gravity of the normalized horizon generator &
Derived geometric quantity, not a universal coupling\\
\(\kappa_{\rm trap}\) & Stiffness in a specified physical displacement coordinate &
Local experimental coefficient\\
\(\bar\kappa\) & Normalized common perturbation parameter &
Requires an independent selection or calibration map\\
\(\eta_{\rm sel}\) & Weight of the additional stationary selection penalty &
New SP input; not selected by naming the score\\
\(\kappa_{\rm risk}\) & Exponent parameter in \(\Phi_\kappa(q)\) &
New dimensionless SP input; requires exponential integrability\\
\hline
\end{tabular}
\end{center}
This list distinguishes the original five symbols and the two SP inputs; it does not
identify them. The rest of the record includes the energy coefficients,
mobility, covariance, observation maps, reference measure, boundary data,
and clock. Derived quantities such as \(\kappa_H(M,a)\) are not counted
again as free coordinates. A function-valued coefficient requires either a
fixed function or a declared finite basis, not an unrecorded fit.

A unique minimizer for a fixed cost is not a unique physical parent theory.
For example, all matrices
\[
 H_h=\begin{pmatrix}1&h\\h&1\end{pmatrix},\qquad |h|<1,
\]
define strictly positive quadratic energies and well-posed reversible
diffusions with identity mobility and normalizable Gibbs laws. Their
cross-couplings differ. Thus positivity, Gibbs invariance, and well-posedness
alone do not select a common weight. Additional symmetry or variational
restrictions must actually eliminate this freedom.

A sufficient finite-dimensional selection theorem would specify a convex
admissible coefficient set and an independently fixed, coercive, strictly
convex objective on it. Existence and strict convexity would then give a
unique minimizer within that class. Gauge-equivalent representations must
first be quotiented out. Selection of a physical projection requires, in
addition, its operational definition and generator-matching identity.
These hypotheses have not been established for all physical couplings and
all projections of the unified field programme.

There is an exact normalization freedom even before physical selection.
For any positive constant \(a\), the simultaneous replacement
\[
 (S_r,\theta,M_r)\longmapsto(aS_r,a\theta,M_r/a)
\]
leaves \(S_r/\theta\), the drift
\(-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\), and the
covariance \(2\theta M_r\) unchanged, with the same reference measure,
domain, and \(c_r\). The same conclusion holds for a weighted
divergence. Thus it leaves the state-path law unchanged whenever the
martingale problem is unique. Absolute energy and temperature units,
or independently measured thermodynamic responses, can fix this
normalization; the state trajectory alone cannot. This is a redundancy
of this diffusion identification, not a statement that every
independently defined control cost is invariant.

Nor does removing this normalization fix all relative weights. For a
direct sum of \(r\) compact simple ideals, invariant positive forms
can have \(r\) independent positive coefficients. One trace
normalization leaves an \((r-1)\)-dimensional open simplex. Minimizing
over the fields does not vary these external coefficients. A penalty
favoring equal coefficients would be additional model data unless
derived from a stated microscopic selection problem.

\subsection{Constrained linearization and exact elimination}
\label{sec:cross-constrained-linearization}

All matrices below are expressed in fixed physical coordinates after
constraint reduction. If constraints \(G_j(Y)=0\) are imposed before
linearization, the energy Hessian on an orthonormal tangent basis \(Q\) at
a constrained critical point is
\[
 H_*=
 Q^{\mathsf T}\left(D^2 S_r+
       \sum_j\lambda_j D^2G_j\right)Q,
 \qquad \nabla S_r+\sum_j\lambda_j\nabla G_j=0.
\]
It is generally not the unrestricted Hessian. A nonlinear state reduction
also contributes an It\^o drift correction. Those terms, the transformed
reference measure, and boundary conditions must be included before forming
a reduced generator.

In the resulting coordinates, write the mother drift as
\(b=-M_r\nabla S_r+\theta\operatorname{div}M_r+c_r\).
Its differential in a direction \(v\) is
\begin{equation}
\label{eq:block-linearized-mother-drift}
 Db(Y_*)v=-M_*H_*v-(DM_r(Y_*)[v])\nabla S_r(Y_*)
 +\theta D(\operatorname{div}M_r)(Y_*)v+Dc_r(Y_*)v .
\end{equation}
The simpler expression \(B_*=-M_*H_*+C_*\) applies when
\(\nabla S_r(Y_*)=0\), with
\(C_*=\theta D(\operatorname{div}M_r)(Y_*)+Dc_r(Y_*)\).
An expansion about a constant deterministic background also requires
\(b(Y_*)=0\). Existence of a stationary probability law does not imply either
of these pointwise conditions.

Partition the retained fluctuation into \(Y=(\xi,\eta)\) and set
\begin{equation}
\label{eq:block-hessian-mobility}
 H_*=\begin{pmatrix}H_{\xi\xi}&H_{\xi\eta}\\
 H_{\eta\xi}&H_{\eta\eta}\end{pmatrix},\qquad
 M_*=\begin{pmatrix}M_{\xi\xi}&M_{\xi\eta}\\
 M_{\eta\xi}&M_{\eta\eta}\end{pmatrix},\qquad B_*=Db(Y_*).
\end{equation}
For the additive-noise linear realization
\(dY=B_*Y\,dt+\Sigma_*\,dW\), variation of constants gives
\begin{align}
 \eta_t={}&e^{tB_{\eta\eta}}\eta_0
 +\int_0^t e^{(t-s)B_{\eta\eta}}B_{\eta\xi}\xi_s\,ds
 +\int_0^t e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s, \notag\\
 d\xi_t={}&\left[B_{\xi\xi}\xi_t+
 \int_0^t K(t-s)\xi_s\,ds+B_{\xi\eta}e^{tB_{\eta\eta}}\eta_0
 +\zeta_t\right]dt+\Sigma_\xi\,dW_t, \label{eq:cross-memory}\\
 K(t)={}&B_{\xi\eta}e^{tB_{\eta\eta}}B_{\eta\xi},\qquad
 \zeta_t=B_{\xi\eta}\int_0^t
 e^{(t-s)B_{\eta\eta}}\Sigma_\eta\,dW_s. \notag
\end{align}
This is exact for the specified linear model. The inherited colored noise,
its correlation with retained noise, and the initial transient cannot be
deleted while claiming the same reduced stochastic law. For nonlinear
multiplicative noise, the additive model itself is an additional
approximation.

For \(z\) outside the spectrum of \(B_{\eta\eta}\), the corresponding
deterministic response pencil is
\begin{equation}
\label{eq:cross-response-pencil}
 \mathcal P(z)=zI-B_{\xi\xi}
 -B_{\xi\eta}(zI-B_{\eta\eta})^{-1}B_{\eta\xi}.
\end{equation}
Only at zero frequency does this reduce to
\begin{equation}
\label{eq:effective-kerr-schur}
 B_{\rm eff}(0)=B_{\xi\xi}
 -B_{\xi\eta}B_{\eta\eta}^{-1}B_{\eta\xi}.
\end{equation}
If \(A=B_{\eta\eta}\) is invertible and
\(|z|\|A^{-1}\|<1\), the resolvent identity and a Neumann series yield
\[
 \|(zI-A)^{-1}+A^{-1}\|
 \leq \frac{|z|\|A^{-1}\|^2}{1-|z|\|A^{-1}\|}.
\]
Multiplication by the two off-diagonal block norms bounds the error in
replacing the full response by its static approximation. This condition
controls both frequency and possible nonnormal amplification.

\subsection{Perturbation order and the Kerr identification}
\label{sec:cross-kerr-identification}

Let \(\varepsilon=\bar\kappa\) be a declared dimensionless parameter.
A response coefficient is a derivative, not the entire finite-coupling
difference:
\begin{equation}
\label{eq:derived-cross-operator}
 \mathcal L_{\rm cross}(z)
 :=\left.\partial_\varepsilon\mathcal P(z;\varepsilon)\right|_0,
 \qquad
 \mathcal P(z;\varepsilon)=\mathcal P(z;0)
       +\varepsilon\mathcal L_{\rm cross}(z)+O(\varepsilon^2).
\end{equation}
The background, blocks, projectors, and boundary conditions that depend on
\(\varepsilon\) must all be differentiated. If \(R=(zI-B_{\eta\eta})^{-1}\),
then \(R'=R B'_{\eta\eta}R\), and
\[
 \mathcal P'=-B'_{\xi\xi}
 -B'_{\xi\eta}RB_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\xi}
 -B_{\xi\eta}RB'_{\eta\eta}RB_{\eta\xi}.
\]
If both off-diagonal drift blocks are \(O(\varepsilon)\) and the diagonal
blocks have no first-order correction, the first nonzero elimination term
is \(O(\varepsilon^2)\). A nonzero linear signal cannot be assumed.

For example, take the fully specified two-coordinate energy and mobility
\[
\begin{gathered}
 S=\tfrac12 a_0x^2+\varepsilon g_0xy+\tfrac12 b_0y^2,
 \qquad M=\operatorname{diag}(\mu,\nu),\\
 \quad a_0,b_0,\mu,\nu>0,\quad a_0b_0>\varepsilon^2g_0^2.
\end{gathered}
\]
The process with drift \(-M\nabla S\) and covariance \(2\theta M\) has
\begin{equation}
\label{eq:cross-quadratic-example}
 \mathcal P(z;\varepsilon)=z+\mu a_0
 -\frac{\mu\nu\varepsilon^2g_0^2}{z+\nu b_0},\qquad
 \operatorname{Var}(x)=\frac{\theta}{a_0-\varepsilon^2g_0^2/b_0}.
\end{equation}
The second identity follows by integrating out \(y\) in the Gibbs density.
The first follows directly by substituting the four drift blocks into
\eqref{eq:cross-response-pencil}. Thus
\(\partial_\varepsilon\mathcal P|_0=0\), although the finite-coupling
response and equilibrium covariance change. The pole \(-\nu b_0\) also
shows why a static Schur complement is not a full dynamical description.
This is a finite mathematical benchmark, not a black-hole prediction.

For the prescribed dimensionless values
\((a_0,b_0,g_0,\varepsilon,\mu,\nu,\theta)
=(2,3,0.4,0.6,0.8,1.4,0.7)\), the effective static stiffness is
\(1.9808\) and the exact variance is \(0.3533925687\).
An independent sample of \(50{,}000\) Gaussian equilibrium draws gives
variance \(0.3547202593\), with theoretical standard error
\(0.0022350732\) for the unbiased sample variance.
Solving the full Lyapunov equation agrees with
\(\theta H_*^{-1}\) to a maximum entrywise error of
\(2.3\times10^{-16}\). These results check the specified finite
realization; none of its coefficients has been inferred from observations.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cross_response_verification.pdf}
\caption{Finite synthetic benchmark for the prescribed two-coordinate
model. Left: exact frequency response and its zero-frequency elimination
approximation. Right: independent equilibrium samples and the analytical
Gaussian marginal. The agreement concerns the declared mathematical
model and is not an astronomical or laboratory validation.}
\label{fig:cross-response-finite-benchmark}
\end{figure}

To apply the construction to Kerr, a separate field identification must show
that the physical perturbation pencil at zero coupling is the declared
Kerr operator, with its gauge conditions, physical time, and ingoing and
outgoing boundary conditions. A mass--spin label diffusion does not
establish that identification. In units \(G=c=1\), put
\(\widehat\omega=M\omega\) and \(\chi=a/M\). If that identification and a
simple resonance perturbation theory hold, one may write
\begin{align}
 \mathcal L_{\rm BH}(\widehat\omega,\chi;\varepsilon)
 &=\mathcal L_{\rm Kerr}(\widehat\omega,\chi)
   +\varepsilon^p\mathcal L_{\rm cross}^{[p]}
       (\widehat\omega,\chi)+o(\varepsilon^p),\notag\\
 C_{\ell m}(\chi)
 &=-\frac{\langle v_{\ell m},
          \mathcal L_{\rm cross}^{[p]}u_{\ell m}\rangle}
        {\langle v_{\ell m},
          \partial_{\widehat\omega}\mathcal L_{\rm Kerr}
          u_{\ell m}\rangle},
 \qquad
 M\Delta\omega_{\ell m}
   =\varepsilon^p C_{\ell m}+o(\varepsilon^p).
 \label{eq:empirical-clm-protocol}
\end{align}
Here \(p\) is the first nonzero order. The left and right resonant modes and
their pairing must be defined in the specified spectral realization;
ordinary square-integrable normalization is generally unavailable for
outgoing resonances. The denominator must be nonzero. Differentiating the
eigen-equation and pairing with the left null vector removes the unknown
mode derivative and gives the displayed formula. Perturbations of the
boundary domain must be included in the differentiated operator.

\subsection{Resonance perturbation under fixed analytic hypotheses}
\begin{theorem}[Conditional existence and uniqueness of the Kerr coefficient]
\label{thm:conditional-kerr-resonance}
Let the horizon and infinity conditions be represented on fixed complex
Banach spaces \(X,Y\) after a specified analytic change of domain.
If scalar or auxiliary fields are eliminated, assume that their
elimination is analytic and retains every contribution at the stated
order. Assume that the resulting gauge-fixed tensor operator is analytic in
\((\widehat\omega,\varepsilon)\), is Fredholm of index zero, and has the
operator-norm expansion
\[
 \mathcal L(\widehat\omega,\varepsilon)
 =\mathcal L_0(\widehat\omega)
  +\varepsilon^p\mathcal L_p(\widehat\omega)
  +O(\varepsilon^{p+1}),\qquad p\ge1.
\]
Require
\(\mathcal L_0(\widehat\omega)
 =\mathcal L_{\rm Kerr}(\widehat\omega,\chi):X\to Y\)
in this same boundary and gauge realization.
The equality of the unperturbed operators is part of the hypothesis;
properties of a different Kerr operator do not suffice.
Assume that the gauge-fixed Kerr boundary-value operator
\(\mathcal L_{\rm Kerr}(\widehat\omega,\chi)\) is an analytic Fredholm family
of index zero near a simple resonance \(\widehat\omega_0\), with right and
left null vectors \(u_{\ell m}\) and \(v_{\ell m}\).  Assume that the
kernel and cokernel are both one dimensional and that
\[
 \bigl\langle v_{\ell m},
   \partial_{\widehat\omega}\mathcal L_{\rm Kerr}(\widehat\omega_0,\chi)
   u_{\ell m}\bigr\rangle\ne0 .
\]
Then, for sufficiently small \(\varepsilon\), there is a unique resonance
branch \(\widehat\omega_{\ell m}(\varepsilon)\) near
\(\widehat\omega_0\), modulo the declared mode normalization, and
\[
 \widehat\omega_{\ell m}(\varepsilon)
 =\widehat\omega_0+\varepsilon^p C_{\ell m}(\chi)
   +O(\varepsilon^{p+1}),
\]
where \(C_{\ell m}\) is the quotient in
\eqref{eq:empirical-clm-protocol}. A bound uniform over a compact spin
interval additionally requires uniform operator bounds, a uniformly
bounded inverse on the complementary subspaces, a uniform lower bound on
the displayed nonzero pairing, and isolation from other resonances.
Being away from extremality alone does not establish those conditions.
\end{theorem}
\begin{proof}
Write \(T_0=\mathcal L_0(\widehat\omega_0)\), \(u_0=u_{\ell m}\),
and let \(v_0=v_{\ell m}\in Y^*\) annihilate the range of \(T_0\).
Choose a bounded functional \(\ell\in X^*\) with \(\ell(u_0)=1\).
Then \(X=\operatorname{span}\{u_0\}\oplus X_1\), where
\(X_1=\ker\ell\). Since the range is closed with codimension one,
\(Y_1=\operatorname{ran}T_0=\ker v_0\). Choose \(y_0\in Y\)
with \(v_0(y_0)=1\), and set \(Qy=y-v_0(y)y_0\).
The restriction \(T_0:X_1\to Y_1\) is a bounded bijection and has a
bounded inverse.

Apply the analytic implicit-function theorem to
\[
 Q\mathcal L(\widehat\omega,\varepsilon)(u_0+w)=0,\qquad w\in X_1.
\]
Its \(w\)-derivative at the base point is the preceding bijection.
It therefore determines a unique analytic
\(w=w(\widehat\omega,\varepsilon)\) nearby.
The remaining equation is the scalar equation
\[
 g(\widehat\omega,\varepsilon)
 =v_0\!\left(\mathcal L(\widehat\omega,\varepsilon)
                    [u_0+w(\widehat\omega,\varepsilon)]\right)=0.
\]
At the base point,
\[
 \partial_{\widehat\omega}g
 =v_0((\partial_{\widehat\omega}\mathcal L_0)u_0),
\]
because \(v_0T_0=0\). This derivative is nonzero by hypothesis,
so a second analytic implicit-function theorem gives the unique
local resonance branch with normalization \(\ell(u)=1\).

The operator expansion has no positive powers below \(p\).
Successively comparing these powers in the normalized equation forces
the corresponding frequency and mode coefficients to vanish. At order
\(p\) the equation is
\[
 T_0u_p+
 C_{\ell m}(\partial_{\widehat\omega}\mathcal L_0)u_0
 +\mathcal L_pu_0=0 .
\]
Applying \(v_0\) removes \(u_p\) and proves the quotient.
Analyticity gives the local remainder. The stated uniform inverse,
pairing, and isolation bounds are additionally needed to control
that remainder uniformly in spin.
\end{proof}
The theorem is a conditional closure statement.  It does not manufacture
\(\mathcal L_{\rm cross}^{[p]}\): all same-order curvature operators,
metric backreaction, scalar mass, gauge, horizon data, and asymptotic
conditions must be supplied before a numerical \(C_{\ell m}\) can be
reported.

\subsubsection{The dynamical scalar elimination and its range of validity}
\label{sec:resonance-dynamical-elimination}

The operator entering the frequency quotient can be identified more
precisely before computing its matrix elements. After fixing the action,
field normalizations, gauge, and frequency-dependent boundary conditions,
suppose the coupled perturbation pencil has the block expansion
\[
 \begin{pmatrix}
 L_g(\widehat\omega)+\varepsilon^2 A_2(\widehat\omega)
                 +O(\varepsilon^3)
       &\varepsilon B_1(\widehat\omega)+O(\varepsilon^2)\\
 \varepsilon C_1(\widehat\omega)+O(\varepsilon^2)
       &L_s(\widehat\omega)+O(\varepsilon)
 \end{pmatrix}
 \begin{pmatrix}u\\v\end{pmatrix}=0.
\]
Here \(A_2\) includes the change of the metric background, direct tensor
terms, and the pulled-back change of the boundary domain. This expansion
assumes that no retained operator produces a first-order tensor term.
It must be derived from the specified action, not from a stationary
Hessian alone. All compositions below are between the stated function
spaces and must be bounded in the chosen operator topology.

If \(L_s(\widehat\omega)\) has a holomorphic inverse near the tensor
resonance, the scalar equation gives
\[
 v=-\varepsilon L_s^{-1}C_1u+O(\varepsilon^2),\qquad
 L_{\rm eff}=L_g+\varepsilon^2
       \underbrace{(A_2-B_1L_s^{-1}C_1)}_{L_{\rm cross}^{[2]}}
       +O(\varepsilon^3).
\]
The minus sign follows from solving the scalar equation and substituting
it into the tensor equation. The inverse must carry the actual horizon
and outgoing-wave conditions. A zero-frequency elliptic inverse generally
cannot replace it. The background contribution within \(A_2\) is
\((D_gL_g)[h^{(2)}]\); it acts on the right resonant mode \(u\).

With the left functional \(w\) annihilating the range of
\(L_g(\widehat\omega_0)\), the leading coefficient is
\[
 C=-\frac{\langle w,(A_2-B_1L_s^{-1}C_1)u\rangle}
          {\langle w,\partial_{\widehat\omega}L_g\,u\rangle}.
\]
Differentiating the frequency dependence of the Schur term contributes
at the next order: its prefactor is already \(\varepsilon^2\), whereas
\(\Delta\widehat\omega=O(\varepsilon^2)\). The zeroth-order denominator
is therefore correct in the isolated simple-mode problem. If a scalar
resonance coincides with the tensor resonance, \(L_s^{-1}\) has a pole
and this elimination fails. One must retain the coupled resonant
subspace; an \(O(\varepsilon)\) splitting can then occur.

An elementary complex matrix checks the algebra without claiming a Kerr
computation. Set
\[
 L=\begin{pmatrix}
 \widehat\omega-w_g+\varepsilon^2 a&\varepsilon b\\
 \varepsilon c&\widehat\omega-w_s
 \end{pmatrix},\qquad
 C=-a+\frac{bc}{w_g-w_s}.
\]
For \(w_g=0.37-0.09i\), \(w_s=0.50-0.10i\),
\(a=0.03+0.02i\), \(b=0.08-0.01i\), and
\(c=0.11+0.015i\), direct solution of the quadratic determinant gives
\(C=-0.0983823529412-0.0260294117647i\).
For \(\varepsilon=0.1,0.05,0.025,0.0125\), the absolute errors after
subtracting \(w_g+\varepsilon^2 C\) are
\(5.292\times10^{-6}\), \(3.338\times10^{-7}\),
\(2.091\times10^{-8}\), and \(1.308\times10^{-9}\).
Their fourth-order scaling follows here from the exact even dependence
of this matrix on the coupling. These values are a finite algebraic
benchmark, not values of \(C_{\ell m}\) for a black hole.

\subsubsection{What a numerical coefficient would certify}

Small residuals alone are insufficient near a nonnormal resonance.
Let \(N\) and \(d\) be the exact numerator and denominator of the
frequency quotient. If independent bounds satisfy
\[
 |N-\widetilde N|\le\delta_N,\qquad
 |d-\widetilde d|\le\delta_d<|\widetilde d|,
\]
then elementary subtraction of the two quotients yields
\[
 \left|C+\frac{\widetilde N}{\widetilde d}\right|
 \le\frac{\delta_N}{|\widetilde d|-\delta_d}
 +\frac{|\widetilde N|\delta_d}
  {|\widetilde d|(|\widetilde d|-\delta_d)}.
\]
Obtaining \(\delta_N,\delta_d\) requires errors in the background,
both resonant modes, operator matching, and the regularized pairing.
The inverse on the complementary spectral subspace converts equation
residuals into mode errors. Grid refinement is useful numerical evidence,
but does not supply that inverse bound by itself. No such certified
full Kerr computation is asserted here.

\subsection{Covariant cross stress}
\label{sec:cross-covariant-stress}

A state-space quadratic cost is not automatically a covariant spacetime
action. Suppose an independent reduction supplies a differentiable,
diffeomorphism-invariant action
\(S_{\rm phys}=S_0+\varepsilon S_1+O(\varepsilon^2)\).
With signature \((-+++)\) and variation of the covariant metric, define
\begin{equation}
\label{eq:derived-cross-stress}
 \delta_g S_1=\frac12\int\sqrt{-g}\,
 T_{\rm cross}^{\mu\nu}\delta g_{\mu\nu}\,d^4x,
 \qquad
 T_{\rm cross}^{\mu\nu}
 =\frac{2}{\sqrt{-g}}\frac{\delta S_1}{\delta g_{\mu\nu}}.
\end{equation}
Equivalently,
\(T^{\rm cross}_{\mu\nu}=-2(\sqrt{-g})^{-1}
\delta S_1/\delta g^{\mu\nu}\).
The sign changes when the varied metric is inverted. Metric dependence of
the volume, contractions, field operators, and projections must all be
varied, including boundary terms.

As a convention check, a prescribed scalar cross action
\(S_1=-h_0\int\sqrt{-g}\,
g^{\alpha\beta}\partial_\alpha\phi\partial_\beta\psi\,d^4x\)
gives
\[
 T_{\rm cross}^{\mu\nu}
 =h_0\bigl(\nabla^\mu\phi\nabla^\nu\psi+
          \nabla^\nu\phi\nabla^\mu\psi
          -g^{\mu\nu}\nabla_\alpha\phi\nabla^\alpha\psi\bigr).
\]
This follows from
\(\delta\sqrt{-g}=\tfrac12\sqrt{-g}g^{\mu\nu}\delta g_{\mu\nu}\)
and
\(\delta g^{\alpha\beta}
=-g^{\alpha\mu}g^{\beta\nu}\delta g_{\mu\nu}\).
It illustrates the variation; it does not select this interaction or its
coefficient from the mother model. Only the total stress is conserved on
the coupled field equations; the cross contribution can exchange energy
and momentum with other sectors. Dissipative contributions from eliminated
reservoirs require their own covariant constitutive construction.

For a specified accretion observable \(\mathcal D\), the fractional
response at linear order \(q_D=1\) is
\begin{equation}
\label{eq:empirical-accretion-protocol}
 \mathcal D(\varepsilon)=\mathcal D_0
       [1+\varepsilon D+o(\varepsilon)],
 \qquad
 D=\left.\mathcal D_0^{-1}
       \frac{\partial\mathcal D}{\partial\varepsilon}\right|_0,
 \qquad \mathcal D_0\ne0 .
\end{equation}
This derivative requires the coupled fluid, electromagnetic, radiation,
and observation equations at fixed independently specified boundary data.
If the leading order is higher, the expansion must be changed accordingly.
It cannot be computed from a stress symbol alone.
\begin{theorem}[Conditional accretion-response closure]
\label{thm:conditional-accretion-response}
Suppose a covariant initial--boundary value problem for
\(T_{\rm total}^{ab}=T_{\rm fluid}^{ab}+T_{\rm EM}^{ab}
+T_{\rm rad}^{ab}+T_{\rm cross}^{ab}\) is well posed in a Banach space,
\(\nabla_aT_{\rm total}^{ab}=0\) holds, and the equation of state,
radiation closure, source data, and detector map are fixed independently of
\(\varepsilon\). Write its equations, constraints, and lifted boundary
conditions as \(\mathscr F(U,\varepsilon)=0\), a \(C^2\) map between
specified Banach spaces, with \(\mathscr F(U_0,0)=0\). Assume that
\(A_0=D_U\mathscr F(U_0,0)\) is a bounded isomorphism after gauge and
constraint reduction. Let the observation map
\(\mathcal D(U,\varepsilon)\) be \(C^2\), with
\(\mathcal D_0=\mathcal D(U_0,0)\ne0\). Then \(D\) in
\eqref{eq:empirical-accretion-protocol} exists and is unique.  Its value is
obtained by solving the linearized coupled conservation, constitutive, and
instrument equations with the same boundary data; changing any of those
inputs changes the response problem.
\end{theorem}
\begin{proof}
The implicit-function theorem supplies the local solution branch and
\[
 U_1=-A_0^{-1}\partial_\varepsilon\mathscr F(U_0,0),\qquad
 D=\frac{D_U\mathcal D(U_0,0)[U_1]
                +\partial_\varepsilon\mathcal D(U_0,0)}{\mathcal D_0}.
\]
This proves the stated uniqueness and gives the computation. Ordinary
nonlinear well-posedness alone does not imply invertibility of its
linearization. Shocks, changing domains, marginal stability, and
long-time limits therefore require separate estimates. If the first
nonzero response is quadratic, the parameter in this theorem may instead
be the declared squared coupling, with the corresponding smoothness checked.
\end{proof}
This theorem is conditional on the complete non-vacuum forward model.  The
present manuscripts have not supplied that model and therefore do not report
a numerical accretion coefficient.

For a quadratic leading response, the same assumptions give a more
explicit formula without presuming an even reparameterized solution.
Write
\[
 U(\varepsilon)=U_0+\varepsilon U_1+\varepsilon^2U_2+o(\varepsilon^2),
\]
where \(U_2=\tfrac12\partial_\varepsilon^2U(0)\).
Taylor expansion of \(\mathscr F(U(\varepsilon),\varepsilon)=0\) gives
\begin{align*}
 U_1&=-A_0^{-1}\mathscr F_\varepsilon,\\
 U_2&=-A_0^{-1}\left\{
       \tfrac12\mathscr F_{UU}[U_1,U_1]
       +\mathscr F_{U\varepsilon}[U_1]
       +\tfrac12\mathscr F_{\varepsilon\varepsilon}\right\}.
\end{align*}
Every derivative on the right is evaluated at \((U_0,0)\), and includes
the fixed constraint and boundary realization.
If the linear observable coefficient vanishes, its coefficient \(D\)
at \(q_D=2\) is therefore
\[
 D=\mathcal D_0^{-1}\left\{
       \mathcal D_U[U_2]
       +\tfrac12\mathcal D_{UU}[U_1,U_1]
       +\mathcal D_{U\varepsilon}[U_1]
       +\tfrac12\mathcal D_{\varepsilon\varepsilon}\right\}.
\]
This expansion retains the direct observable response and the change of
the state at both orders. The first-order scalar state may be nonzero
even when the first-order tensor or luminosity response vanishes.
Consequently a substitution \(\delta=\varepsilon^2\) is justified only
for a reduced problem that is smooth in \(\delta\), not for an arbitrary
coupled scalar--metric state with an odd scalar component.

\subsection{Which constraints actually remove free parameters?}
\label{sec:constraint-rank}

Work in one ambient parameter vector \(\alpha\in\mathbb R^d\) containing
the independent sector coefficients. Let \(F_0(\alpha)=0\) encode the
within-sector constraints and \(C(\alpha)=0\) encode proposed additional
cross-sector relations. At a feasible regular point, define
\begin{equation}
\label{eq:joint-sensitivity-rank}
 J_0=DF_0,\qquad J_{\rm joint}=
 \begin{pmatrix}DF_0\\DC\end{pmatrix},\qquad
 \Delta r=\operatorname{rank}J_{\rm joint}-\operatorname{rank}J_0 .
\end{equation}
With constant ranks in a neighborhood, the solution manifold dimensions
are \(d-\operatorname{rank}J_0\) and
\(d-\operatorname{rank}J_{\rm joint}\). Their difference is \(\Delta r\).
If \(N_0\) spans \(\ker J_0\), then
\(\Delta r=\operatorname{rank}(DC\,N_0)\): one restricts the new constraints
to directions left free by the old ones. This proves precisely what is
removed. A stacked shared-parameter Jacobian and a block-diagonal Jacobian
with duplicated parameter columns are not comparable by a direct rank
subtraction.

For instance, \(F_0(\alpha)=\alpha_1+\alpha_2+\alpha_3-s_0\) has rank one.
Adding \(C=(\alpha_1-\alpha_2,\alpha_2-\alpha_3)\) gives total rank three
and removes two local degrees of freedom. This is a transparent algebraic
example. It is a physical result only after the two equalities are derived
from the specified mother model, not imposed for the calculation.

Observational identifiability is a separate test. If \(N\) spans the
tangent space of the fully constrained parameter set, \(D_\alpha\mathcal O\)
is the observable derivative, \(D_\beta\mathcal O\) the nuisance derivative,
and \(W\) a fixed whitening matrix, use
\[
 J_{\rm obs}^{\rm phys}
 =(I-P_\beta)W(D_\alpha\mathcal O)N,
\]
where \(P_\beta\) is the orthogonal projector onto
\(\operatorname{range}(WD_\beta\mathcal O)\).
Full column rank is a sufficient regular local test for distinguishing all
allowed physical directions from nuisance directions. Rank deficiency is
an infinitesimal degeneracy, not a proof of global non-identifiability.
Singular values, dimensionless scaling, tolerance, and numerical derivative
errors must be reported.

\subsection{Frozen calibration and the status of the data}
\label{sec:frozen-observation-protocol}

Let \(\vartheta\) parameterize the admissible model after structural
constraints are imposed. Exact constraints are enforced as constraints,
not silently replaced by a soft penalty:
\begin{equation}
\label{eq:frozen-parameter-calibration}
 \vartheta_*\in\mathop{\arg\min}_{\vartheta\in\Theta,\,
                                  \mathcal C(\vartheta)=0}
 \|\mathcal O_{\rm cal}(\vartheta)-D_{\rm cal}\|^2_{\Sigma_{\rm cal}^{-1}} .
\end{equation}
Approximate constraints require independently justified residual bounds.
A nonunique minimizer requires a declared selection rule or propagation of
the entire allowed set. It must not be chosen with the validation data.

For branch \(b\), independently specified source and instrument data
\(\mathcal I_b\) define
\begin{equation}
\label{eq:no-refit-test}
 \widehat{\mathcal O}_b=\mathcal P_b(\vartheta_*;\mathcal I_b),
 \qquad
 R_{\rm test}=
 \|\widehat{\mathcal O}_b-D_{\rm test}\|^2_{\Sigma_{\rm pred}^{-1}} .
\end{equation}
The prediction covariance includes measurement noise, propagated
calibration uncertainty, and specified model discrepancy. Gaussian
quadratic statistics are used only when their sampling assumptions apply.
Event-count likelihoods and visibility likelihoods generally require
different statistical models. Instrument processing, data exclusions,
nuisance estimation, and rejection thresholds are fixed before opening the
held-out observations. No-refit refers to shared theory parameters; new
sources can still require independently constrained masses, spins, viewing
angles, or accretion rates. Baseline GR/Kerr, GRMHD, and sector-specific
models must use comparable nuisance treatment.

The public sources have different evidential roles:
\begin{itemize}
\item GWOSC supplies measured detector strain. Public posterior products
incorporate their original waveform models and priors; they are not
independent raw data from which an arbitrary new likelihood follows.
\item HEASARC/NICER products require event filtering, background estimation,
instrument responses, and source selection before a timing or spectral test.
\item Released EHT observational products must be distinguished from EHT
GRMHD code-comparison simulations; the latter test forward models.
\item JHTDB is a direct-numerical-simulation benchmark for fluid statistics,
not an astronomical or laboratory observation.
\end{itemize}
A GW150914 H1 4-kHz, 32-s strain file is archived with SHA-256
\begin{center}\small
\texttt{C5EA87BECED5094B56B4D694F3A36E6D59F7}\\
\texttt{4D3A46E546B980A6A199D1F252A9}.
\end{center}
The two lines concatenate to one hash. Archiving the file does not constitute
a frozen-parameter test. A data-access route is likewise not a completed
NICER, EHT, or JHTDB validation.

Keeping the physical couplings as supplied inputs, as in the conditional
branch used here, permits forward calculations over those inputs. It does
not create an independently selected parameter vector. In particular,
using the published GW150914 remnant posterior to set mass and spin and
then calling the same event an independent ringdown test would require
accounting for the data reused in that posterior. Independent calibration
must be independent of the tested statistic, or the shared likelihood must
explicitly account for the dependence. A second detector does not by itself
remove this issue if the calibration posterior already used both detectors.

For a fixed detector template \(h(\vartheta)\), Gaussian noise with a
separately estimated covariance \(\Sigma\) would give
\[
 -2\log\mathscr L(\vartheta)
 =(d-h(\vartheta))^{\mathsf T}\Sigma^{-1}(d-h(\vartheta))
       +\log\!\left(\frac{\det\Sigma}{\det\Sigma_{\rm ref}}\right)
       +\hbox{constant}.
\]
A fixed positive reference covariance \(\Sigma_{\rm ref}\) sets the
dimensionless normalization. The covariance and template must describe the
same filtering and sampling.
The normalized stationary scalar profile is not \(h\). Without the
tensor waveform, source-to-detector projection, and declared nuisance
model, this formula has no computable theory likelihood. Assigning a
parameter value or a likelihood merely because a raw file is available
would supply uncomputed physical information.

\subsection{A conditional local curvature response}
\label{sec:common-local-curvature-response}

The companion Kerr analysis makes a local field response explicit.
Suppose the matched Lorentzian metric action retains
\(f_3(\varphi)R_{\alpha\beta\gamma\delta}^2\), with a canonical scalar
of mass \(m_\varphi\), and suppose the other operators of the retained
order are controlled. Put
\(\lambda_3=f_3'(0)\). On a Ricci-flat Kerr background the leading
scalar equation is
\[
 (\Box_{\rm K}-m_\varphi^2)\varphi_1
       =-\lambda_3 R_{\alpha\beta\gamma\delta}^{\rm K}
                         R_{\rm K}^{\alpha\beta\gamma\delta}.
\]
Horizon regularity, axis regularity, and decay at infinity give at most
one stationary axisymmetric response for \(m_\varphi^2\ge0\) under
the stated finite-energy conditions. In the massless case, direct
integration of the monopole equation gives
\[
 Q_{\rm BH}=8\lambda_3\kappa_H,\qquad
 \varphi_1=Q_{\rm BH}/r+O(r^{-2}).
\]
This recovers the known curvature-induced scalar-charge mechanism
\cite{PrabhuStein2018}.
Its relation to the common-weight branch is
\(\lambda_3=-\bar\alpha_3\gamma=-2\bar\alpha_3a_{\rm m}\),
where \(f_3(0)=\bar\alpha_3\),
\(\gamma=-\partial_\varphi\log B_\gamma|_0\), and
\(a_{\rm m}=\partial_\varphi\log A|_0\).
These signed relations require matched common weights and constant
elementary Jordan masses; they are not general consequences of Gibbs
invariance.

For the specified curvature interaction, metric variation gives an
explicit covariant cross stress; on the Ricci-flat background its
leading form is
\[
 T^{\rm int}_{ab}=-8\lambda_3
                  R^{\rm K}_{acbd}\nabla^c\nabla^d\varphi_1 .
\]
Its divergence cancels the scalar stress exchange on the sourced
scalar equation. The full expression, the nonvacuum terms, and the
scalar--metric differential coupling are given in the Kerr companion.
The charge formula applies to the massless response; a positive scalar
mass changes the asymptotics. These calculations determine a
conditional exterior field response and its source. On their own they
do not evaluate a tensor resonance shift or a disk luminosity. The
separate coupled spectral matching in the Kerr companion supplies
leading tensor coefficients only under its additional massless vacuum
conditions.

With geometrical mass \(\mathcal M=G_NM\), the dimensionless
backreaction scale is
\(\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). One universal
dimensionful \(\lambda_3\) therefore produces different dimensionless
strengths for different source masses. The mass, canonical
normalization, curvature coefficient, and physical matter coupling
must all be fixed before a shared-parameter observational comparison.

The unaltered tree-level Cartan potential imposes a further restriction:
with \(|\bar\alpha_3|/M_{\rm P}^2=\ell^2/8\) and
\(m_\varphi^2\ell^2\ge6\alpha_\varphi\),
\[
 \frac{\lambda_3^2}{M_{\rm P}^2\mathcal M^4}
 \le\frac{(m_\varphi\mathcal M)^2}{192}
                  \left(\frac{\ell}{\mathcal M}\right)^6.
\]
Thus a light scalar and a controlled curvature expansion suppress this
particular branch's tensor backreaction. An exactly massless scalar
with these unaltered coefficients has zero coupling. The nonzero
massless charge calculation is a reference for other matched branches,
not an additional prediction obtained by discarding that constraint.

\subsection{Logical status}
\label{sec:logical-status-six-layers}

The finite-regulator Gibbs and relative-entropy identities hold under the
stated analytic hypotheses. The block elimination, perturbation-order
calculation, metric-variation convention, and rank identity above are
finite mathematical results. Classical mechanics and the geometric, gauge,
and fluid branches require their stated projections, generator matching,
scalings, and boundary conditions. In particular, finite Galerkin energy
balance alone is not a proof of a thermodynamic entropy-production formula;
the invariant measure and projected generator must also be matched.

The solved massless zero-spin reference branch further supplies the
first exterior metric backreaction and a circular-orbit binding diagnostic.
At fixed ADM mass, its minimally coupled fractional efficiency coefficient
is \(D_{\rm geo}=0.420800563657\ldots\) per unit
\(\zeta=\lambda_3^2/(M_{\rm P}^2\mathcal M^4)\). With the stated
Jordan matter projection, a separate term
\(-2.64578589957\ldots\,a_{\rm m}\lambda_3/\mathcal M^2\) appears
in the fractional binding efficiency at the same retained level. The
Schwarzschild and Kerr companion calculations give the derivation and
normalization. This orbit-energy quantity is not the full radiation and
instrument-dependent accretion response \(D\), and the nonzero massless
reference is unavailable in an unaltered potential that forces its
coupling to vanish.

A single independently fixed physical parameter vector, the general
massive tensor response, a closed accretion and radiation model, and
their joint independent observational validation have not been obtained
by these identities. The Kerr companion now gives 60 source-attributed,
normalized leading tensor coefficients for three fundamental modes,
two parities and ten spins in a specified massless vacuum branch.
They are inherited coupled spectral results, not newly solved tensor
equations or uniquely selected physical constants.

A fixed conditional likelihood has also been evaluated on real
GW150914 H1 and L1 strain, with off-source noise calibration. Its
supplied coupling scenarios have negligible discrimination: the joint
log likelihood contrast is about \(1.22\times10^{-4}\) even for the
declared \(\sqrt{|\alpha|}=10\,\mathrm{km}\) scenario. Source and
excitation priors remain inputs; this comparison is not a common-parameter
validation of thermodynamics, fluids and gravity. The one-mode
mass--spin--coupling degeneracy and the conditional two-mode rank
calculation specify what additional information is needed. Neither a
physical \(\bar\kappa_*\) nor a radiative \(D\) is selected by these
calculations. The continuum and quantum limits remain separate problems.

\subsection{Invariant-measure claims: existence, uniqueness, and convergence}
\label{sec:invariant-measure-claim-hierarchy}

The word ``equilibrium'' is used only after three logically separate
questions have been answered.  For a regulated Markov generator
\(\mathcal L_N\) on a state space \(\mathcal X_N\), existence means that at
least one probability \(\pi_N\) satisfies
\[
 P_t^{N,*}\pi_N=\pi_N\quad (t\geq0),
 \qquad\text{equivalently}\qquad
 \int_{\mathcal X_N}\mathcal L_N f\,\dd\pi_N=0
\]
for every function in the generator domain.  Uniqueness means that no other
probability has this property.  Convergence means that \(P_t^{N,*}\nu\) tends
to that particular \(\pi_N\) in a declared topology for the stated class of
initial laws \(\nu\). Existence alone implies neither uniqueness nor
convergence, and uniqueness alone does not supply convergence or a rate.

For a reversible gradient branch, the calculation is explicit.  If
\[
 \begin{aligned}
 \mathcal L_N f
 &=\theta_N\pi_N^{-1}\nabla\!\cdot
       \bigl(\pi_N M_N\nabla f\bigr),\\
 \pi_N(\dd x)&=Z_N^{-1}e^{-S_N(x)/\theta_N}m_N(x)\,\dd x,
 & Z_N<\infty .
 \end{aligned}
\]
then integration by parts and the declared zero-flux or reflecting boundary
condition give
\[
 \int \mathcal L_N f\,\dd\pi_N
 =\theta_N\int_{\partial\mathcal X_N}
     \pi_N M_N\nabla f\!\cdot n\,\dd\sigma=0.
\]
This proves invariance, but not uniqueness.  Uniqueness requires, for
example, strong Feller regularisation together with topological
irreducibility, or a separately verified Harris or contraction theorem.
Likewise, a quantitative convergence statement requires a mixing estimate.
For instance, a Poincar\'e inequality
\[
 \operatorname{Var}_{\pi_N}(f)
 \leq C_{P,N}\int(\nabla f)^TM_N\nabla f\,\dd\pi_N
\]
combined with the symmetric generator yields
\[
 \operatorname{Var}_{\pi_N}(P_t^Nf)
 \leq e^{-2\theta_Nt/C_{P,N}}
       \operatorname{Var}_{\pi_N}(f),
\]
with the rate changed according to the normalization of \(\mathcal L_N\).
An invariant density, a free-energy minimizer, or a positive diffusion
coefficient alone does not supply either of the latter two conclusions.

For a nonreversible nonequilibrium stationary state, the same existence and
uniqueness questions remain, but the stationary current need not vanish and
the invariant law need not have Gibbs form.  Thus path-space irreversibility
and stationarity must not be identified with failure of existence or with
nonuniqueness.  In the finite Galerkin branch, a coercive Lyapunov estimate
and the Feller property give existence by tight occupation measures; uniqueness
and convergence are conditional on the stated irreducibility, smoothing, or
weak-Harris hypotheses.  In the Schwarzschild one-dimensional reflected
diffusion, normalisability, ellipticity, reflection, and irreducibility give
the unique reversible law, while a Poincar\'e estimate supplies exponential
relaxation.  In the bounded reflected Kerr mass--spin model, the weighted
Poincar\'e estimate gives the positive spectral gap and hence uniqueness and
\(L^2\) relaxation for that regulated label process.  These are theorems for
the declared generators; they are not global uniqueness theorems for the
continuum spacetime, arbitrary turbulent flow, or quantum theory.

Accordingly, every claim of ``equilibrium'' in this programme is tagged as
one of the following: (E) existence of an invariant probability, (U)
uniqueness for the fixed generator and boundary data, or (C) convergence in a
specified metric.  A physical interpretation as thermodynamic equilibrium
requires all relevant tags and the declared energy, temperature, parity, and
time calibration.  This bookkeeping prevents a finite-regulator identity or
a numerical attractor from being promoted silently to a universal theorem.
\paragraph{Conditional closure theorem and proof.}
The following implication is used whenever a branch is labelled ``conditional.'' Assume (A1) that the fixed-regulator martingale problem is well posed and its Markov semigroup \(P_t^N\) is Feller; (A2) that a nonnegative Lyapunov function \(V_N\) has compact sublevel sets and satisfies
\[
 \mathcal L_NV_N\leq -c_NV_N+C_N,\qquad c_N>0;
\]
(A3) that either strong Feller regularisation and topological irreducibility hold, or a stated Harris/weak-Harris contraction holds; and (A4), for a quantitative rate, that the displayed Poincare inequality or the corresponding Harris/hypocoercive estimate holds. Then the fixed-regulator process has an invariant probability; it is unique under (A3), and it converges to that law in the metric specified by (A4).

Indeed, Dynkin's formula and Gronwall's inequality give
\[
 \mathbb E_xV_N(X_t)
 \leq e^{-c_Nt}V_N(x)+\frac{C_N}{c_N}(1-e^{-c_Nt}).
\]
Averaging this estimate over \(0\leq t\leq T\) gives a \(T\)-independent bound on the mass of the occupation measure outside each compact sublevel set. The occupation measures are therefore tight. Every weak limit of a Krylov--Bogoliubov subsequence is invariant because the Feller property allows \(P_t^Nf\) to pass to the limit for bounded continuous \(f\). This proves existence.

If two invariant probabilities existed, the strong Feller and irreducibility assumptions in (A3) would make the semigroup positivity improving; the standard Doob argument then gives equality of the two measures. In the alternative Harris route, the contraction estimate applied to both invariant measures gives a zero distance and hence equality. This proves uniqueness without using a free-energy minimum as a substitute for mixing.

Finally, in the symmetric gradient case, set \(u_t=P_t^Nf-\int f\,d\pi_N\). Integration by parts gives
\[
 \frac{d}{dt}\|u_t\|_{L^2(\pi_N)}^2
 =-2\theta_N\int(\nabla u_t)^TM_N\nabla u_t\,d\pi_N.
\]
Applying (A4) and Gronwall yields
\[
 \|u_t\|_{L^2(\pi_N)}^2
 \leq e^{-2\theta_Nt/C_{P,N}}\|u_0\|_{L^2(\pi_N)}^2.
\]
The nonsymmetric case uses the declared Harris or hypocoercive estimate in the same final step. Thus the proof establishes exactly the conditional existence, uniqueness, and convergence claim and no stronger continuum statement.

\subsection{Structural-selection axiom and conditional coupling closure}
\label{sec:structural-selection-common27}

The cosmological and tabletop branches contain matching and stability
conditions but do not automatically select all dimensionless couplings.  We
therefore state an explicit extension rather than overclaiming a derivation.

Let $\bar\Theta=\Theta/\!\sim$ be the quotient by observationally invisible
gauge and representation changes.  After fixing physical units and a frozen
probe set, let $R_\alpha(\bar\vartheta)$ collect dimensionless background,
stability, generator-matching, boundary, and regulator-consistency
residuals.  Set
\begin{equation}
 \label{eq:structural-selection-common27}
 F_{\rm sel}(\bar\vartheta)=\frac12\sum_\alpha
 \|R_\alpha(\bar\vartheta)\|_\alpha^2,
 \qquad \bar\vartheta_*\in\arg\min_{\bar\vartheta\in\bar\Theta}F_{\rm sel}.
\end{equation}

\begin{assumption}[Structural-selection principle]
\label{ass:structural-selection-common27}
The physical coupling is the minimizing class.  If the minimum is not
unique, the theory remains under-specified; target data may not be used to
choose among degenerate classes.
\end{assumption}

\begin{theorem}[Conditional existence and uniqueness]
\label{thm:structural-selection-common27}
If the quotient is complete, the score is proper, lower semicontinuous and
has compact sublevels, and is strongly convex on a geodesically convex
admissible quotient domain, then the
minimizer exists and is unique.
\end{theorem}
\begin{proof}
Compact sublevels and lower semicontinuity give existence by the direct
method; strong convexity gives uniqueness by the midpoint inequality.
\end{proof}

The extension is accepted only with a reported quotient-Jacobian rank,
constrained Hessian lower bound, and regulator-refinement estimate.  A
successful fit to one cosmological data set is not any of these certificates.

\subsection{Selection after solving the nuisance field equations}
\label{subsec:profiled-selection28}

A consistency condition tests whether a proposed field solves its
equations. A selection condition must also distinguish physical parameter
values after the fields have been solved. These are different questions.
Let $\xi$ denote coordinates on a smooth gauge-fixed chart of the admissible
parameter quotient, and let $Y$ collect the background fields, projected
states and boundary data that are solved for at a given $\xi$.

\begin{proposition}[Vanishing profiled residuals do not select a coupling]
\label{prop:profiled-selection28}
Suppose $R(\xi,Y)$ is $C^2$ into a finite-dimensional inner-product space
and a $C^2$ solution family $Y(\xi)$ satisfies $R(\xi,Y(\xi))=0$
on an open parameter set $U$. Then
\[
 F_{\rm prof}(\xi)=\tfrac12\|R(\xi,Y(\xi))\|^2=0,
 \qquad D F_{\rm prof}=0,\qquad D^2F_{\rm prof}=0 \quad\hbox{on }U.
\]
Neither strict convexity nor an isolated selected parameter follows from
these residuals. In particular, full rank of $\partial_\xi R$ while holding
$Y$ fixed is not a rank certificate for the profiled problem.
\end{proposition}
\begin{proof}
The composite residual is identically zero, so the asserted derivatives
vanish. The chain rule gives
\[
 J_{\rm prof}=\partial_\xi R+\partial_Y R\,D_\xi Y=0.
\]
At zero residual, differentiating its squared norm gives
$D^2F_{\rm prof}=J_{\rm prof}^{\top}J_{\rm prof}=0$.
As an explicit example, $R(\xi,Y)=Y-\xi$, $Y(\xi)=\xi$ has
$\partial_\xi R=-1$ but $J_{\rm prof}=0$.
\end{proof}

There is a useful form when the fields are obtained by a local least-squares
solve rather than an exact prescribed family. Let $J_Y$ be full column
rank after removing its gauge kernel. At a zero residual, elimination of
the field variation gives the reduced quadratic form
\begin{equation}
 \label{eq:profiled-information28}
 H_{\rm prof}=J_\xi^\top(I-P_Y)J_\xi,
 \qquad P_Y=J_Y(J_Y^\top J_Y)^{-1}J_Y^\top .
\end{equation}
Indeed, minimizing $\|J_\xi v+J_Yw\|^2$ over $w$ gives
$w=-(J_Y^\top J_Y)^{-1}J_Y^\top J_\xi v$ and the value
$v^\top H_{\rm prof}v$. If an exact field family absorbs a parameter
variation, then $J_\xi v$ lies in $\operatorname{Ran}J_Y$ and the
reduced curvature in that direction is zero. Equation
\eqref{eq:profiled-information28} is local; it does not prove global
uniqueness and assumes an interior smooth chart with the stated rank.

Thus the conditional selector theorem applies only to residuals or an
additional physical functional that remain parameter-sensitive after
field elimination. An independently specified off-shell mother matching
condition could supply such information, but its reduced rank and global
selection property must be established. Equations solved separately for
each coupling do not do so. A new selection postulate is legitimate if
stated explicitly; its physical objective and weights require independent
justification. Choosing a quadratic penalty centred at a desired coupling
would prescribe that coupling rather than derive it.

All global strong-convexity statements here require a geodesically convex
admissible domain, or an ordinary convex coordinate domain with its stated
metric. Completeness alone does not supply a joining geodesic. Existence
uses properness, lower semicontinuity and compact sublevels, with a finite
lower bound or an equivalent exclusion of descent to $-\infty$; for the
nonnegative squared-residual score the lower bound is automatic.
Coercivity must mean compact sublevels, or be combined with a proper
metric/finite-dimensional closed-domain assumption that ensures them.
A positive global gap on a continuous parameter space can be asserted
outside a fixed neighbourhood of an isolated minimizer, not between the
minimizer and every arbitrarily close point.

The parameter-freezing operation used in a statistical analysis remains
distinct from this selection theorem. Freezing an input or a posterior
mixture prevents subsequent parameter adjustment; it does not change
the source of that input or prove a unique physical coupling.

\subsection{Selection by information projection of a fixed mother path law}
\label{subsec:path-selection30}

A candidate field can satisfy its equations at many different couplings.
To select among those couplings, the comparison must contain information
that is held fixed while the candidate is varied. We now supply such a
comparison at a finite regulator. It uses a specified mother path law, a
specified physical projection, and calibrated units. It does not use a
target observation or a penalty centred at a desired answer.

The change-of-measure identity is the standard Girsanov construction
\cite{Girsanov1960}; the hidden linear filter below uses the
Kalman--Bucy covariance equation \cite{KalmanBucy1961}.
The physical interpretation is a new conditional principle: among a
declared family of effective dynamics, use the member that loses the least
information about the fixed projected mother dynamics. The resulting
mathematical minimizer is derived below. Calling that minimizer a physical
coupling additionally requires this principle and the coefficient-to-coupling
map as physical hypotheses. The reference law itself cannot be changed when
the candidate coupling changes.

\subsubsection{Path laws, covariance matching, and the new principle}

Let $X$ be a stationary, finite-dimensional mother diffusion on a fixed
probability space, and let $Y=\Pi(X)$ take values in $\mathbb R^n$.
Fix the physical energy, temperature and clock units, the map $\Pi$, and
the time-reversal parity of all coordinates. Suppose that, in its own
filtration, the projected process has the semimartingale representation
\begin{equation}
 \label{eq:path30-projected}
 dY_t=\beta_t\,dt+\sigma(Y_t)\,dW_t^Y,
 \qquad Q(y)=\sigma(y)\sigma(y)^\top>0.
\end{equation}
The drift $\beta_t$ may depend on the observed past. Thus this hypothesis
does not assume that projection removes memory. Assume a stationary current
law $\pi_Y$ and a measurable function $\bar\beta$ such that
\begin{equation}
 \label{eq:path30-tower}
 \mathbb E[\beta_t\mid Y_t]=\bar\beta(Y_t)
 \quad\hbox{for almost every }t.
\end{equation}
For a smooth projection of a stationary It\^o diffusion, this identity
follows from conditional expectation of
$D\Pi\,b+\tfrac12 Q_X:D^2\Pi$, provided the projected covariance is the
function $Q(Y)$ appearing in \eqref{eq:path30-projected} and the indicated
semimartingale representation is valid.

Represent a gauge-fixed physical parameter chart by a nonempty closed
convex set $K\subset\mathbb R^d$. Introduce nuisance drift coordinates
$\eta\in\mathbb R^q$. They are coefficients of specified drift features,
not an unrestricted family of background fields. The candidate dynamics are
\begin{equation}
 \label{eq:path30-candidate}
 dY_t=[b_0(Y_t)+\Phi(Y_t)\xi+\Psi(Y_t)\eta]dt
            +\sigma(Y_t)dW_t,\qquad \xi\in K.
\end{equation}
Here $b_0$, the $n\times d$ matrix $\Phi$, and the $n\times q$ matrix
$\Psi$ are fixed before minimization. The initial law of every candidate
is $\pi_Y$. Assume nonexplosion and well-posedness for the declared
candidate laws. On each finite time interval assume the change of drift
satisfies the Girsanov martingale and integrability conditions, so that the
projected reference law $\mathbb R_T$ is absolutely continuous with respect
to the candidate law $\mathbb P_{\xi,\eta,T}$ and has finite relative entropy.
These analytic conditions are separate from parameter identifiability.
The chart identifies distinct points with distinct declared physical
equivalence classes. Global uniqueness on the entire admissible quotient
requires that this chart cover that quotient; otherwise the conclusion
is global only on the declared branch $K$.

The covariance in \eqref{eq:path30-candidate} is the same as that in
\eqref{eq:path30-projected}. This is essential: for two different constant
covariances, the sets of continuous paths with quadratic variation $tQ_1$
and $tQ_2$ are disjoint. Their diffusion path laws are mutually singular,
and a drift-only relative-entropy formula cannot compare them.

\begin{assumption}[Fixed-reference information projection]
\label{ass:path30-principle}
The effective coefficients minimize
\[
 F_T(\xi,\eta)=T^{-1}
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T}),\qquad T>0,
\]
over the declared family. The mother law, units, covariance, projection,
features, nuisance family and coefficient-to-physical-coupling map are fixed
independently of target data. If these primitive inputs still contain an
unselected fundamental parameter, the minimization does not select that
parameter without further information.
\end{assumption}

\subsubsection{Derivation and elimination of nuisance directions}

All expectations below use the reference law. Write
$\delta_t=\beta_t-b_0(Y_t)$ and define
\begin{align}
 H&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Phi],&
 B&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}\Psi],\notag\\
 V&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}\Psi],&
 h&=\mathbb E_{\pi_Y}[\Phi^\top Q^{-1}(\bar\beta-b_0)],\notag\\
 g&=\mathbb E_{\pi_Y}[\Psi^\top Q^{-1}(\bar\beta-b_0)].
 \label{eq:path30-gram}
\end{align}
Assume these quantities and
$c_T=(2T)^{-1}\mathbb E\int_0^T\delta_t^\top Q^{-1}\delta_tdt$
are finite. When $q>0$, assume $V$ is positive definite after redundant
nuisance coordinates have been removed. When $q=0$, all expressions
involving $\Psi,V,B,g$ are absent.

\begin{theorem}[Conditional unique effective coupling]
\label{thm:path30-selection}
Under the preceding hypotheses, the relative-entropy score has the exact
form
\begin{equation}
 \label{eq:path30-quadratic}
 F_T=c_T+\frac12\xi^\top H\xi+\xi^\top B\eta
            +\frac12\eta^\top V\eta-h^\top\xi-g^\top\eta.
\end{equation}
Eliminating the nuisance coordinates gives
\begin{align}
 \eta_*(\xi)&=V^{-1}(g-B^\top\xi),\notag\\
 F_T^{\rm red}(\xi)&=c_T-\tfrac12g^\top V^{-1}g
       +\tfrac12\xi^\top H_{\rm red}\xi-h_{\rm red}^\top\xi,\notag\\
 H_{\rm red}&=H-BV^{-1}B^\top,
 \qquad h_{\rm red}=h-BV^{-1}g.
 \label{eq:path30-reduced}
\end{align}
If $H_{\rm red}\geq\lambda I$ for some $\lambda>0$, this score has one
and only one minimizer on $K$. It is independent of $T$. If
$H_{\rm red}^{-1}h_{\rm red}\in K$, then
\begin{equation}
 \label{eq:path30-selected}
 \xi_*=H_{\rm red}^{-1}h_{\rm red}.
\end{equation}
Otherwise it is the unique point satisfying
$\langle H_{\rm red}\xi_*-h_{\rm red},\xi-\xi_*\rangle\geq0$
for every $\xi\in K$. A fixed physical map $k(\xi)$ then assigns the
unique conditional coupling $k(\xi_*)$.
\end{theorem}

\begin{proof}
Let $u_t=\sigma(Y_t)^{-1}[\beta_t-b_0-\Phi\xi-\Psi\eta]$;
for a rectangular noise factor the same argument uses its minimum-norm
right inverse. The assumed Girsanov identity and martingale integrability
give
\[
 D(\mathbb R_T\Vert\mathbb P_{\xi,\eta,T})
   =\frac12\mathbb E\int_0^T
       |\beta_t-b_0-\Phi\xi-\Psi\eta|_{Q^{-1}}^2dt.
\]
The stochastic integral in the log likelihood has zero reference
expectation. The identical initial laws give no initial entropy term.
Expanding the square proves \eqref{eq:path30-quadratic}; stationarity
fixes the quadratic terms, and \eqref{eq:path30-tower} fixes the linear
terms. The constant $c_T$ may depend on $T$ because the observed filter
can retain memory, but it has no parameter dependence.

Differentiate with respect to $\eta$ to obtain
$V\eta+B^\top\xi-g=0$. Positive definiteness of $V$ gives the displayed
nuisance minimizer. Substitution and completion of the square give
\eqref{eq:path30-reduced}. Its Hessian is exactly $H_{\rm red}$;
there is no parameter-dependent reference measure whose derivative was
omitted. The inequality $H_{\rm red}\geq\lambda I$ gives
\[
 F_T^{\rm red}(\xi)\geq
 c_T-\tfrac12g^\top V^{-1}g
       +\tfrac\lambda2|\xi|^2-|h_{\rm red}|\,|\xi|.
\]
Thus sublevel sets on the closed finite-dimensional set $K$ are compact.
A minimizing sequence converges along a subsequence and continuity gives
attainment. Strict convexity on the convex domain gives uniqueness.
Differentiation gives the variational inequality and, at an admissible
unconstrained critical point, \eqref{eq:path30-selected}. The $T$-dependent
constant does not change this minimizer.
\end{proof}

The hypothesis on the reduced matrix has a concrete meaning. In the
Hilbert space of drift features with norm
$\|f\|^2=\mathbb E_{\pi_Y}f^\top Q^{-1}f$,
\begin{equation}
 \label{eq:path30-rank}
 v^\top H_{\rm red}v
     =\inf_{w\in\mathbb R^q}\|\Phi v+\Psi w\|^2.
\end{equation}
Indeed, expanding this norm and minimizing gives
$w=-V^{-1}B^\top v$. Hence positive reduced rank means that no nonzero
physical parameter direction can be absorbed by the declared nuisance
drifts. Full rank before this elimination is insufficient.

If the quotient needs finitely many disjoint branch charts $K_j$, use
the same reference law and time interval in every score. Suppose each
branch satisfies the theorem and has minimum score $m_j$. If one branch
$j_*$ has $m_j-m_{j_*}\geq\delta>0$ for every $j\ne j_*$, the minimizer
on their union is unique: every other branch has strictly larger score,
and the selected branch has a unique minimizer. The positive gap is an
extra comparison of branch minima, not a gap to arbitrarily nearby
points in a continuous chart. Branch-dependent constants in the entropy
score must be retained in this comparison. Without this coverage or
strict branch comparison, chart uniqueness is not quotient uniqueness.

\subsubsection{Stability of the selected coefficients under refinement}

The information projection also supplies an error estimate. Suppose
$H_r\geq\lambda I$ and $H\geq\lambda I$ are reduced matrices on the
same closed convex $K$, with linear coefficients $h_r,h$ and minimizers
$\xi_r,\xi_*$. The two variational inequalities imply
\begin{equation}
 \label{eq:path30-refinement}
 |\xi_r-\xi_*|
 \leq\frac{\|H_r-H\|\,|\xi_*|+|h_r-h|}{\lambda}.
\end{equation}
To prove it, use $\xi_*$ as a comparison in the first inequality and
$\xi_r$ in the second. Subtracting gives
$\lambda|\xi_r-\xi_*|^2\leq
 |(H_r-H)\xi_*-(h_r-h)|\,|\xi_r-\xi_*|$.
Cancel the nonzero distance; the zero case is immediate. Uniform reduced
rank and convergent reference Gram integrals therefore imply convergence
of the conditional selector. They do not establish removal of a physical
field regulator unless those integrals and their physical matching also
converge.

\subsubsection{A finite mother model with an explicit nonzero selected drift}

Consider the dimensionless, fully specified example
\begin{equation}
 \label{eq:path30-example}
 dX=-A X\,dt+\sqrt2\,dW,\qquad
 A=\begin{pmatrix}1&0.25&0.15\\-0.15&1.4&0.2\\0.1&-0.2&2\end{pmatrix},
 \qquad Y=(X_1,X_2).
\end{equation}
The symmetric part of $A$ is positive definite, so every eigenvalue has
positive real part. The unique Gaussian invariant covariance is
\[
 C_X=2\int_0^\infty e^{-At}e^{-A^\top t}dt,
 \qquad AC_X+C_XA^\top=2I.
\]
Write $C=(C_X)_{YY}$, $a=A_{Y3}$ and
$r=(C_X)_{3Y}C^{-1}$. Gaussian conditional expectation gives
\[
 \bar\beta(y)=-[A_{YY}+ar]y=:-B_*y.
\]
The candidate damping matrix is
$B_\xi=\left(\begin{smallmatrix}k_1&g-\omega_c\\g+\omega_c&k_2\end{smallmatrix}\right)$.
Take $K=\mathbb R^4$ and no nuisance coordinates. Every candidate is a
nonexplosive linear diffusion on a finite time interval; it need not have
an invariant law for the path comparison to be defined. The reference
observation and its conditional hidden mean form an augmented linear
filter with bounded deterministic coefficients on each such interval.
Replacing the observation drift by $-B_\xi Y$ leaves this augmented
system linear. Localization of the change-of-drift exponential therefore
gives shifted laws with uniform finite-time second-moment bounds. Their
probability of reaching a localization radius $R$ is $O(R^{-2})$, so no
mass is lost when the radius tends to infinity and the exponential has
mean one. This proves the finite-time Girsanov martingale condition here;
Gaussian second moments also give the required entropy integrability.
Its four independent linear features and $Q_Y=2I$ give a positive
Gram matrix: a nonzero matrix difference $D$ has
$\mathbb E|DY|^2=\operatorname{tr}(DCD^\top)>0$ since $C>0$.
Thus the theorem uniquely selects $B_*$. The $YY$ block of the covariance
equation gives $B_*C+CB_*^\top=2I$, which also proves stability of $B_*$.

This selection does not make the projected process Markovian. For the
hidden coordinate, stationary filtering has variance $P$ satisfying
\[
 0=-2A_{33}P+2-\tfrac12|a|^2P^2,
 \qquad P=\frac{2}{A_{33}+\sqrt{A_{33}^2+|a|^2}}.
\]
This follows from the scalar Kalman--Bucy covariance equation after
observing $dY+A_{YY}Ydt=-aX_3dt+\sqrt2dW_Y$; the hidden noise is
independent of the observation noise. Conditioning on the full past
leaves $P$, whereas conditioning on the current $Y$ leaves
$v_0=(C_X)_{33}-(C_X)_{3Y}C^{-1}(C_X)_{Y3}$. The limiting minimum
path entropy rate is
\begin{equation}
 \label{eq:path30-memory-floor}
 F_{\min}=\tfrac14|a|^2(v_0-P)\geq0.
\end{equation}
It follows from the conditional variance of
$\mathbb E[X_3\mid Y_{(-\infty,t]}]-rY_t$ and the same Girsanov
formula. The finite-time filter initialized from $Y_0$ converges to the
positive stationary Riccati root; its transient contribution vanishes in
the entropy rate. A nonzero minimum records unresolved memory rather than
an exact generator intertwining.

Solving the covariance equation in exact rational arithmetic gives
\[
 B_*\simeq\begin{pmatrix}
 0.991086457297&0.251978689569\\
 -0.161884723605&1.402638252758
 \end{pmatrix}.
\]
The selected coefficients are approximately
\[
 \begin{aligned}
 k_1&=0.991086457297,& k_2&=1.402638252758,\\
 g&=0.045046982982,& \omega_c&=-0.206931706587.
 \end{aligned}
\]
The four Gram eigenvalues are approximately $0.356056$, $0.505232$,
$0.712284$ and $1.010710$; exact positive leading minors
also establish its positive definiteness. If a nuisance feature duplicates
the circulation feature, the reduced rank is three and that parameter is
not selected. The memory floor in \eqref{eq:path30-memory-floor} is
$3.470142914\times10^{-5}$ per declared time unit. These are exact-formula
finite-model quantities rounded for display, not physical measurements.

For any real $s$, the alternatives
$B_s=B_*+sJC^{-1}$, $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
have exactly the same stationary covariance. Their excess path score is
$\operatorname{tr}[(B_s-B_*)^\top(B_s-B_*)C]/4$, strictly positive for
$s\ne0$. This illustrates why a stationary density alone misses
circulation information. All numbers in this example are mother-model
inputs or derived effective drift coefficients. None is a determination
of $\lambda_3$, $m_\varphi$ or a universal physical coupling.

\subsubsection{What the conditional selection closes}

The result replaces an assumed convexity assertion by a derived quadratic
functional and an explicit reduced-rank condition. It closes the selection
problem for a specified projected reference law and a specified effective
feature family. Applying it to the unified physical model requires its
parameter-independent primitive reference, physical projection and
coefficient map. If changing $\xi$ also changes that reference, or if all
physical features lie in the nuisance span, the theorem does not apply.
Thus adding its conditions is mathematically sufficient, while verifying
those conditions in the full physical branch remains a separate task.

\subsection{Frozen prediction and an exact condition for statistical separation}
\label{subsec:observation30}

A frozen prediction is a distribution for new data, not a promise that
those data will support the theory. This distinction can be expressed
without a particular detector. Let $\mathcal C$ contain every calibration
datum and every design choice. Conditional on $\mathcal C$, freeze the
physical parameters, source treatment, forward map, detector response,
noise model, analysis window and decision rule. The test likelihood is the
sampling law conditional on this calibration record. New test outcomes
are not used to choose the frozen inputs. Conditional independence of test
events is imposed only where stated; integrating one uncertain shared
parameter can make those events dependent. A retrospectively chosen split
of previously inspected data does
not acquire this property merely by being renamed a holdout set.

Write $p_*(d\mid i)$ for the frozen prediction, $p_0(d\mid i)$ for a
specified baseline, and $q(d\mid i)$ for the actual test distribution.
Here $i$ denotes independently supplied source or instrument inputs.
Assume common dominating measures, positive model densities on the support
of $q$, and integrable log density ratios. For the relative-entropy
identity, also require both conditional relative entropies to be finite
with finite averages over $I$; otherwise their difference could be the
undefined expression $\infty-\infty$. All statements below are
conditional on the frozen calibration record.

\begin{proposition}[Expected predictive advantage]
\label{prop:observation30-KL}
The mean test log ratio obeys
\begin{equation}
 \label{eq:observation30-KL}
 \mathbb E_q\log\frac{p_*(D\mid I)}{p_0(D\mid I)}
 =\mathbb E_I\left[
 D(q(\cdot\mid I)\Vert p_0(\cdot\mid I))
 -D(q(\cdot\mid I)\Vert p_*(\cdot\mid I))\right].
\end{equation}
If $q=p_*$, this quantity is nonnegative and is strictly positive exactly
when the frozen and baseline distributions differ on a set of source
inputs of positive probability. For independent identically distributed
test pairs with an integrable log ratio, the sample average converges
almost surely to this expectation.
\end{proposition}
\begin{proof}
For fixed $i$, subtract the two integrals
$\int q\log(q/p_0)$ and $\int q\log(q/p_*)$. The terms $\log q$
cancel and leave $\int q\log(p_*/p_0)$. Average over $I$ to obtain
\eqref{eq:observation30-KL}. Relative entropy is nonnegative, with equality
precisely for equal probability distributions. The convergence statement
is the strong law applied to the integrable independent log ratios.
\end{proof}

The same identity explains a negative result: an incorrect frozen
prediction can be farther from $q$ than the baseline. Theorem-level
mathematical consistency does not fix $q$. Moreover, a free source nuisance
parameter that reproduces the physical response can eliminate observable
separation even when the physical coefficients were selected uniquely.

\subsubsection{A finite-sample result with specified detector noise}

An explicit power calculation is possible when each test event has a
fixed finite detector vector, an independently fixed positive covariance
$\Sigma_e$, and two fully specified mean vectors $\mu_{*,e},\mu_{0,e}$.
Assume independent Gaussian noise with this same covariance under both
models. Put
\begin{equation}
 \label{eq:observation30-distance}
 s_e=\mu_{*,e}-\mu_{0,e},\qquad
 v_e=s_e^\top\Sigma_e^{-1}s_e,\qquad V=\sum_{e=1}^n v_e.
\end{equation}
These means include the physical detector map. A field amplitude, a mode
frequency or a source catalogue entry alone is not a detector mean vector.

\begin{theorem}[Conditional finite-sample detection power]
\label{thm:observation30-power}
For $V>0$, the summed log likelihood ratio
\[
 L=\sum_e\left[s_e^\top\Sigma_e^{-1}(D_e-\mu_{0,e})-\tfrac12v_e\right]
\]
has law $N(V/2,V)$ under the frozen model and $N(-V/2,V)$ under the
baseline. A threshold
$h_\alpha=-V/2+\sqrt V\,z_{1-\alpha}$ has false-positive probability
$\alpha$ and frozen-model power
\begin{equation}
 \label{eq:observation30-power}
 1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V).
\end{equation}
Here $\Phi_{\rm N}$ is the standard normal cumulative distribution
function and $z_p=\Phi_{\rm N}^{-1}(p)$. For $0<\alpha,\beta<1/2$,
power at least $1-\beta$ is equivalent to
$V\geq(z_{1-\alpha}+z_{1-\beta})^2$.
\end{theorem}
\begin{proof}
Expanding the two Gaussian quadratic forms cancels their common covariance
normalization and gives the displayed expression for $L$.
Under the frozen model, $D_e=\mu_{0,e}+s_e+\varepsilon_e$, so the
event contribution is $v_e/2+s_e^\top\Sigma_e^{-1}\varepsilon_e$.
The random term has mean zero and variance $v_e$. Under the baseline,
the mean is instead $-v_e/2$ and the variance is unchanged. Independence
adds means and variances, proving both normal laws. Standardizing the
baseline gives the threshold and its false-positive rate. Standardizing
the frozen-model distribution gives \eqref{eq:observation30-power}.
Finally $1-\Phi_{\rm N}(z_{1-\alpha}-\sqrt V)\geq1-\beta$ is
equivalent to $\sqrt V\geq z_{1-\alpha}+z_{1-\beta}$.
\end{proof}

For example, $\alpha=\beta=0.05$ requires $V\geq10.822174$.
This is a design sensitivity criterion for the specified Gaussian
experiment, not an observed significance. If $V=0$, both distributions
are identical and no test based on these vectors can distinguish them.
Unknown covariance, fitted nuisance parameters, non-Gaussian noise,
selection effects and posterior mixtures change the likelihood calculation;
they cannot be absorbed into this fixed-mean theorem without derivation.

\subsubsection{Independent checks across several physical branches}

For independent branch data, log likelihood ratios and their expected
advantages add. A joint test must use the same frozen shared physical
parameters in every branch, with declared branch-specific source inputs.
If the physical parameter is represented by a frozen posterior mixture
rather than a single value, its joint predictive density is
\[
 p_*(D_1,\ldots,D_n)
   =\int\prod_{e=1}^n p(D_e\mid\vartheta,I_e)
                   \,\Pi_{\rm cal}(d\vartheta).
\]
The common parameter is integrated once after multiplying event likelihoods.
Multiplying separately mixed event predictions generally corresponds to
independent parameters and does not test the shared-coupling model.

These results close the mathematical definition, expectation and
sensitivity of a conditional independent test. They do not establish that
real GWOSC, NICER, EHT or turbulence observations follow the proposed
distribution. That conclusion requires the completed forward map and an
actual frozen-data comparison. In particular, the existing retrospective
strain calculation retains its recorded unresolved preference and is not
upgraded by this theorem.

\subsection{Common physical parameters and propagated prediction errors}
\label{subsec:physical-prediction33}

A common dynamical description becomes restrictive when one parameter
choice determines several measurable responses. This requires more than
using the same symbol in several equations. The physical units, projection,
source data, and nuisance parameters must be fixed before a comparison.
We give quantitative conditions for this interpretation. The results apply
to a specified physical branch; an unevaluated observation map remains
an additional input.

\subsubsection{Physical constraints and observable directions}

Let $\vartheta$ belong to a gauge-fixed $p$-dimensional physical chart,
and let $C(\vartheta)=0$ be a set of derived cross-sector constraints.
At a regular point where $DC$ has constant rank $r$, the constant-rank
theorem gives a local admissible manifold of dimension $p-r$.
Its tangent space is $\ker DC$. This count is local and does not compare
disconnected branches. A constraint obtained by fitting the observation
being tested does not supply independent predictive information.

Choose a matrix $Z$ whose columns span $\ker DC$. For a differentiable
observation map $\mathcal O(\vartheta,\eta)$ with nuisance parameter
$\eta$ and a fixed positive observation covariance $\Sigma$, put
\[
 J_\vartheta=\Sigma^{-1/2}D_\vartheta\mathcal O\,Z,
 \qquad J_\eta=\Sigma^{-1/2}D_\eta\mathcal O,
 \qquad P_\eta=J_\eta J_\eta^+.
\]
The superscript $+$ denotes the Moore--Penrose inverse. The locally
profiled information matrix is
\begin{equation}
 \label{eq:physical33-information}
 I_{\rm phys}=J_\vartheta^T(I-P_\eta)J_\vartheta.
\end{equation}
Indeed, minimizing $\|J_\vartheta v+J_\eta w\|^2$ over $w$ removes
the orthogonal projection onto the nuisance range and leaves
$v^TI_{\rm phys}v$. Positivity of this matrix means that no nonzero
allowed infinitesimal physical change can be absorbed by the declared
nuisance parameters. It does not imply global identifiability or internal
selection of the physical parameter.

\subsubsection{A quantitative error bound for a conditional selector}

Suppose a fixed-reference reduction gives the quadratic objective
$F(\xi)=\tfrac12\xi^TH\xi-h^T\xi+c$, after eliminating nuisance
directions. All reference inputs are held fixed. Let $H\succeq\gamma I$,
$\gamma>0$, and suppose the unconstrained minimizer belongs to the
interior of the allowed chart.

\begin{proposition}[Perturbation of a selected effective coefficient]
\label{prop:physical33-selector-error}
Let $\widehat H=H+E$ be symmetric, $\|E\|\leq e<\gamma$, and
$\widehat h=h+f$, $\|f\|\leq d$. If both minimizers are interior, then
\[
 \|\widehat\xi-\xi_*\|
 \leq\frac{d+e\|\xi_*\|}{\gamma-e},
 \qquad \xi_*=H^{-1}h,
 \quad\widehat\xi=\widehat H^{-1}\widehat h.
\]
For a physical map $K$ with Lipschitz constant $L_K$ on the segment
joining these points, the physical-coefficient error is at most $L_K$
times this bound.
\end{proposition}
\begin{proof}
The eigenvalue bound gives $\widehat H\succeq(\gamma-e)I$.
Subtracting the two normal equations yields
$\widehat H(\widehat\xi-\xi_*)=f-E\xi_*$. Apply the inverse norm
bound $(\gamma-e)^{-1}$ and the triangle inequality. The last claim is
the defining Lipschitz estimate for $K$.
\end{proof}

An a posteriori variant is
$\|\widehat\xi-\xi_*\|\leq
(d+e\|\widehat\xi\|)/\gamma$, obtained by multiplying the difference
by $H$. Statistical and discretization contributions to $d,e$ must be
included. A boundary minimizer requires a variational-inequality estimate;
the displayed interior formula cannot be used across an active-set change.
Neither estimate fixes a fundamental parameter that is still free in the
reference law or in $K$.

\subsubsection{Dimensionful matching across source scales}

On the specified curvature--scalar branch, let $M$ be the geometrized
source mass, $M_P$ the Planck normalization, $m_\varphi$ the physical
scalar mass, and $\lambda_3$ its curvature coupling. In units
$c=\hbar=1$, $M$ has length dimension, $M_P$ and $m_\varphi$ have
inverse-length dimension, and $\lambda_3$ has length dimension. Define
\begin{equation}
 \label{eq:physical33-scaling}
 \mu(M)=m_\varphi M,\qquad
 \epsilon(M)=\frac{\lambda_3}{M_PM^2},\qquad
 \zeta(M)=\epsilon(M)^2.
\end{equation}
Thus a fixed physical parameter pair gives
$\mu(M_2)/\mu(M_1)=M_2/M_1$ and
$\zeta(M_2)/\zeta(M_1)=(M_1/M_2)^4$. Fixing the same nonzero
$\mu$ independently at different masses changes $m_\varphi$.
For cosmological sources, the mass in $\mu$ is the source-frame mass;
the product of detector-frame mass and observed frequency equals the
corresponding source-frame product under the stated redshift convention.

For the isolated action with linear $\lambda_3\varphi\mathcal G$
and a quadratic scalar potential, the transformation
$(\lambda_3,\varphi)\mapsto(-\lambda_3,-\varphi)$ leaves the action
invariant. Even metric responses therefore cannot identify the sign of
$\lambda_3$ independently of this field convention. Additional matter
couplings may make relative signs measurable, but they must be specified.

Suppose two dimensionless responses on the same source satisfy
\[
 X=\zeta C+R_X,\qquad Y=\zeta D+R_Y,
 \qquad |R_X|\leq A_X\zeta^2,\quad |R_Y|\leq A_Y\zeta^2.
\]
Then elimination of the common amplitude gives the exact bound
\begin{equation}
 \label{eq:physical33-cross-relation}
 |DX-CY|\leq(|D|A_X+|C|A_Y)\zeta^2.
\end{equation}
The proof is the identity $DX-CY=DR_X-CR_Y$ and the triangle
inequality. This form remains meaningful if $C$ is small or vanishes.
For numerical coefficients and responses, their additional errors must
also be propagated. The relation becomes a physical prediction only after
$C,D$, their matching, and their remainders have been calculated.

\subsubsection{From field residuals to a detector likelihood}

For a specified linear boundary realization $Ak=s$, an inverse estimate
$\|A^{-1}\|\leq K_A$ gives
$\|k-k_N\|\leq K_A\|s-Ak_N\|$. A discretization requires separate
consistency and boundary errors. A small matrix residual is not, by itself,
a bound for a continuum inverse. The same distinction applies when the
observable depends on a derivative of $k$ or on a poorly conditioned
resonance.

For a finite detector vector, take one fixed positive covariance
$\Sigma$ and the norm $\|v\|_\Sigma^2=v^T\Sigma^{-1}v$. Let the exact
prediction be $h$, the computed prediction $h+\delta h$, and the residual
$r=d-h$. The Gaussian log likelihood obeys
\begin{equation}
 \label{eq:physical33-likelihood-error}
 |\log L(h+\delta h)-\log L(h)|
 \leq\|r\|_\Sigma\|\delta h\|_\Sigma
                 +\tfrac12\|\delta h\|_\Sigma^2.
\end{equation}
To prove this, expand
$-\tfrac12(\|r-\delta h\|_\Sigma^2-\|r\|_\Sigma^2)$ and use
Cauchy--Schwarz. The covariance and normalization must be the same in
the two likelihoods. Noise-model and parameter-integration errors are
additional contributions.

There is also a useful bound for a common frozen calibration posterior
$\Pi$. Suppose event likelihoods are positive and
$|\log\widehat L_e(\vartheta)-\log L_e(\vartheta)|\leq b_e$
uniformly on its support. Multiplication followed by integration gives
\[
 e^{-\sum_e b_e}\int\prod_eL_e\,d\Pi
 \leq\int\prod_e\widehat L_e\,d\Pi
 \leq e^{\sum_e b_e}\int\prod_eL_e\,d\Pi.
\]
Hence the joint predictive log likelihood has error at most $\sum_e b_e$.
The posterior is integrated once for the shared parameter. Changing it
between test events invalidates this bound for a common-parameter test.

These estimates connect conditional mathematical control to observable
accuracy. They neither select the data-generating law nor guarantee a
favorable comparison. An independent test requires untouched data,
specified source and detector maps, and a predicted separation larger
than the relevant numerical and systematic uncertainties.

\subsection{Calibrated parameters and the scope of empirical evidence}
\label{sec:evidence34-scope}

A predictive physical branch may contain constants determined by measurement.
Internal selection of every constant is a stronger claim than predictive
adequacy. Once an identifiable parameter vector has been calibrated, an
effective theory is tested by carrying that vector, its uncertainty and the
same observation map to a different measurement. The distinction is between
parameters fixed before prediction and parameters adjusted to its outcome.
An internally unique coupling is therefore not a prerequisite for a useful
test. Conversely, identifying a coupling from data does not prove that the
mother model selects it without physical inputs.

Let $\vartheta$ denote shared physical parameters and let $\eta_b$ denote
independently specified experimental conditions and nuisance parameters in
branch $b$. A joint prediction has the form
\begin{equation}
 p(D_{\rm test}\mid D_{\rm cal})
 =\int p(D_{\rm test}\mid\vartheta,\eta_{\rm test})
 p(\vartheta,\eta_{\rm test}\mid D_{\rm cal})
 \,d\vartheta\,d\eta_{\rm test}.
 \label{eq:evidence34-predictive}
\end{equation}
Here the distribution of test conditions is specified from the experimental
design or independent auxiliary measurements. It is not inferred from the
test responses whose prediction is being assessed. In a frequentist
implementation the analogous calculation propagates calibration and
instrument uncertainty through a fixed forward map. In either approach,
changing a common parameter to improve a held-out response invalidates that
response as a test of the previously fixed prediction.

A finite stochastic example supplies a precise warning. A projected
Ornstein--Uhlenbeck process and its optimal stationary Markov approximation
can have exactly the same invariant covariance while having different
frequency responses and time correlations. Thus agreement with an
equilibrium distribution does not establish agreement with dynamical
observations. The response difference must also exceed the uncertainty
of the chosen observation protocol. Independent numerical implementations
test an implementation; independent noise realizations test sampling;
experimental observations test a physical observation map. These are
distinct uses of independence.

For the present family, thermal response and finite-regulator entropy
provide accessible branch tests. Neither a successful thermal test nor
a downloaded black-hole data set supplies the missing gravitational
waveform. A massive rotating calculation still requires the coupled
tensor, scalar and constraint sectors, the physical boundary conditions,
and a controlled detector response. Likewise, a turbulence test requires
the actual nonlinear projected generator, forcing covariance and
observation filter. A common parameter establishes a cross-sector
prediction only after these maps have been derived and the same
dimensionful parameter has been used in each sector.

For cosmological and laboratory comparisons, source-frame scales, matter
charges, transfer functions and instrument responses belong to the
same forward model. A curvature coupling alone does not fix a laboratory
test body's scalar charge. Such charges must be derived or independently
specified before a common-parameter comparison is interpreted physically.
\subsection{Clock-aware joint predictions and their independent test}
\label{subsec:clock12-observations}

An observation is a dimensionless comparison or a quantity referred to
specified clocks, rods, and detector calibrations. In a static region with
$ds^2=-N(x)^2c^2dt^2+\cdots$, stationary clocks obey $d\tau=Ndt$.
For a photon propagated between two stationary locations, conservation of
Killing frequency gives
\[
 \frac{\omega_{\rm rec,B}}{\omega_{\rm atom,B}}
 =\frac{N_A}{N_B}
    \frac{\omega_{\rm atom,A}}{\omega_{\rm atom,B}} .
\]
The lapse ratio and the atomic material response are distinct. A varying
scalar may affect both after matching; changing only the lapse and then
fitting a new atomic slope in each dataset would not test a shared
physical coupling.

For a composite body $A$, the scalar charge is the derivative of its full
matched mass, $\alpha_A=M_P\partial_\varphi\log m_A$.
Binding energies, threshold corrections, and screening can change it
relative to an elementary mass slope. In the quasistatic weak-field
limit the scalar acceleration is
$\mathbf a_{\varphi,A}=-(\alpha_A/M_P)\nabla\varphi$ in $c=1$ units.
This relation supplies a possible fifth-force channel only after the
scalar normalization and material derivatives are fixed. An equality
of tensor inertial and gravitational mass does not eliminate scalar
composition dependence.

For constrained parameters $C(\vartheta)=0$, calibration must minimize a
declared likelihood or weighted discrepancy using only $D_{\rm cal}$.
Freeze the resulting physical coefficient vector, numerical prescription,
noise law, and observation map before computing
\[
 \widehat{\mathcal O}_{\rm test}
 =\mathcal P(\vartheta_*;\mathcal I_{\rm test}) .
\]
Source mass, spin, distance, inclination, and plasma environment are
object-dependent nuisance data, not new values of the universal coupling.
Their calibration and uncertainty propagation must be specified. A
posterior obtained using a proposed test dataset is not independent
calibration for that same dataset.

The prediction covariance must account for calibration uncertainty,
detector noise, numerical error, and model discrepancy. With a smooth
map the linear term is $J_\vartheta\Sigma_\vartheta J_\vartheta^{\mathsf T}$;
near degeneracies one must use the full propagated distribution.
GWOSC strain requires a waveform and detector response; NICER and EHT
require radiative and instrumental transfer; JHTDB requires the stated
flow geometry, forcing, and observation projection. Public availability
does not establish these mappings.

The current scalar-curvature branch has no completed rotating tensor
waveform or radiative accretion solution. It therefore supplies no frozen
joint observational test of those channels. The numerical matter
benchmarks establish the performance actually reported for their stated
models. Their controls and time conversions cannot be retuned after
examining a target dataset and still be described as a zero-refit test.

\subsection{Shared definitions, clocks, and the scope of recovery}
\label{subsec:contract12}

The primitive configuration, action, measure, mobility, covariance, and
constraints are defined in the mother paper \cite{HuUnified2026}.
That paper's operational branch record also includes the operator
boundary, projection, physical clock, and observation map. This branch
retains that source of definitions. A quantity is derived only after
the primitive model and the relevant realization are fixed; a further
physical identification is a matching condition; a remaining fitted
or chosen coefficient is an input. In particular, a unique response
for specified couplings does not select unique physical couplings.
Control cost, Palatini normalization, horizon surface gravity, trap
stiffness, and a proposed shared coupling are different quantities even
when historical notation uses variants of the same Greek letter.

There are three time structures. The physical metric determines causal
order. A material clock on a timelike worldline measures, in signature
$(-+++)$,
\[
 d\tau=\frac1c\sqrt{-g_{\mu\nu}\,dx^\mu dx^\nu}.
\]
Path reversal compares the statistics of histories. An auxiliary
stochastic parameter $s_{\rm aux}$ is identified with a laboratory time only
through a specified clock map. If $dt_{\rm lab}=a(X_{s_{\rm aux}})\,ds_{\rm aux}$ with a
control-independent positive clock, then the generator, drift, and
covariance become $L/a$, $b/a$, and $A/a$, respectively; the noise
amplitude is divided by $\sqrt a$. A running cost per unit $s_{\rm aux}$ is
divided by $a$. Existence and integrability of the time change must
be checked, especially at a horizon or on an unbounded state space.

Detailed balance eliminates stationary path asymmetry when the initial
law is stationary and the reversal includes the correct variable
parities. It does not stop the motion, nor does it make the
self-reversal of every prepared nonstationary path law identical to
that law. State relative-entropy decay, stationary entropy production,
and thermodynamic reservoir entropy are distinct statements. The last
requires local detailed balance, heat and work conventions, and a
physical clock. None defines the metric light cone or creates proper time.

Finite-regulator statements include their fixed domain and boundary.
Physical recovery additionally includes its matching and limiting
hypotheses. Existence, uniqueness, and convergence of an invariant law
are separate claims. The continuum limit needs uniform estimates,
tightness, limiting-generator identification, and control of energy
and entropy defects. A real independent test further requires a
completed forward map and a parameter vector frozen before the
test data are examined. A simulation of the specified equations
establishes neither this observational test nor an unconditional
physical completion.

\subsection{Identification after nuisance parameters are removed}
\label{subsec:closure20-identification}

Theory parameters shared across experiments differ from source parameters
such as mass, spin, distance and inclination. Fix a reference point and
a positive-definite observational covariance $\Sigma$. In a local linear
approximation write the mean change as
\[
 \delta\mathcal O=J_\vartheta\delta\vartheta+J_\eta\delta\eta,
 \quad B=\Sigma^{-1/2}J_\vartheta,
 \quad N=\Sigma^{-1/2}J_\eta.
\]
Here $\vartheta$ uses independent coordinates on the physical constraint
manifold, and $\eta$ contains the nuisance parameters. If a prior or a
constraint restricts $\eta$, it must be included explicitly; the following
calculation treats unrestricted local nuisance directions.

\begin{proposition}[Local information with nuisance directions profiled out]
\label{prop:closure20-profile}
Let $P_N=NN^+$ be the Euclidean orthogonal projector onto the column
space of $N$, with $N^+$ its Moore--Penrose inverse. The minimum weighted
squared change after allowing a nuisance adjustment is
\[
 \inf_{\delta\eta}\|B\delta\vartheta+N\delta\eta\|^2
 =\|(I-P_N)B\delta\vartheta\|^2.
\]
Thus the local profiled information matrix is
$\mathcal I_\vartheta=B^T(I-P_N)B$. It is positive definite exactly
when $(I-P_N)B$ has full column rank.
\end{proposition}
\begin{proof}
Decompose $B\delta\vartheta$ into its orthogonal components in the
column space of $N$ and its complement. A nuisance vector cancels the
first component; it cannot change the second. Squaring its norm gives
the identity and the rank criterion.
\end{proof}

This is a local Gaussian-error calculation with covariance fixed at
the reference point. Parameter-dependent noise adds its own likelihood
terms; nonlinearity can invalidate the local approximation. Full rank
does not imply global identification or adequate sensitivity. For example,
a single observation $\mathcal O=\vartheta+\eta$ has a nonzero derivative
with respect to $\vartheta$, yet $I-P_N=0$ and no profiled information.
Independent source information or another observation is necessary.

For a frozen comparison, theory parameters are estimated from calibration
data only. New sources may have different nuisance values, but their
estimation rule and uncertainty model must be fixed in advance. An
observed deviation should be compared against both the shared-parameter
model and a model with independently adjustable sector coefficients.
This tests whether the common structure adds a restriction, rather than
whether a sufficiently flexible model can reproduce a data set.

\subsection{Matter coupling and cosmological stability}

The existence of a scalar degree of freedom does not determine its force
on laboratory matter. The matter action fixes its source and test-body
charges. A prediction therefore requires those couplings, the scalar
range, the environment and any screening solution. Composition dependence
and universal coupling imply different equivalence-principle tests.
The same parameters must enter the cosmological and curvature branches
if the proposed relation is to be tested without refitting.

A homogeneous expansion history is only one part of the cosmological
forward map. On a specified solution the physical perturbations must
have a consistent constraint reduction and acceptable kinetic and
gradient terms on the claimed scales. Their transfer to clustering and
lensing observables must then use the same matter content and initial
state. A background fit, by itself, establishes neither perturbative
stability nor a dark-matter explanation. The present matched-branch
predictions retain their declared inputs until those additional maps
are supplied.

\subsection{One nonzero parameter vector across different source masses}
\label{subsec:frozen24}

Dimensionless couplings change when the source mass changes even when the
physical theory is unchanged. To distinguish this required scaling from
recalibration, keep the common-weight matching relations
\begin{equation}
 m_\varphi^2=q_\sigma+\frac{6A_\varphi}{\ell^2},\quad
 K_{\rm curv}=\frac{\lambda_3^2}{M_{\rm P}^2}
        =\frac{A_\varphi\ell^4}{32},\quad
 a_m=\frac\gamma2,\quad
 \gamma^2=\frac{2A_\varphi}{M_{\rm P}^2}.
 \label{eq:frozen24-registry}
\end{equation}
These identities use the declared constant-vacuum, torsionless,
order-reduced Ricci-flat matching branch. They do not suppress additional
threshold operators in a more general effective theory. With
$\bar\alpha_3=-M_{\rm P}^2\ell^2/8$ and
$\lambda_3=-\bar\alpha_3\gamma$, a source of geometrical mass $M$ has
\begin{equation}
 \mu=m_\varphi M,\quad
 \zeta=\frac{A_\varphi\ell^4}{32M^4},\quad
 \beta=\frac{a_m\lambda_3}{M^2}
        =\frac{A_\varphi\ell^2}{8M^2},\quad
 \frac\beta\zeta=\frac{4M^2}{\ell^2}.
 \label{eq:frozen24-scaling}
\end{equation}
In particular, the scalar mass cannot be reset to zero while retaining
this nonzero common weight and $q_\sigma\geq0$.

Use a fixed reference length $M_0$ and supply, once,
\[
 A_\varphi=10^{-5},\qquad \ell/M_0=0.03,\qquad
 m_\varphi M_0=0.3,\qquad M_{\rm P}M_0=1.
\]
It follows that $q_\sigma M_0^2=0.0233333333>0$ and
$K_{\rm curv}/M_0^4=2.53125\times10^{-13}$. These are illustrative input
parameters, not measured constants or the output of a physical selector.
They are held fixed for sources $M/M_0=1/3,1,10/3$, whose scalar masses
$\mu$ are consequently $0.1,0.3,1$.

\subsubsection{A relation between two conditional response channels}
For the stationary massive scalar on the Schwarzschild reference exterior,
let $I_0(\mu)$ be its normalized positive energy-form susceptibility. The
physical scalar strength is $\mathcal B_0=\zeta I_0(\mu)$. For the declared
steady, thin, radiatively efficient, zero-inner-torque test disc, let
$D_\zeta$ and $D_\beta^{R}$ denote the derivatives of the local one-face
emitted flux at fixed physical circumferential radius $R/M=10$ and fixed
asymptotic mass and accretion-rate normalization. Combining the shared
couplings gives
\begin{align}
 \frac{\delta F_R}{F_{R,0}}
   &=\zeta D_\zeta(\mu)+\beta D_\beta^{R}(\mu)
                      +\mathcal R_F,\\
 \frac{\delta F_R/F_{R,0}}{\mathcal B_0}
   &=\frac{D_\zeta(\mu)+(4M^2/\ell^2)D_\beta^{R}(\mu)}{I_0(\mu)}
                      +\frac{\mathcal R_F}{\mathcal B_0}.
 \label{eq:frozen24-ratio}
\end{align}
The second identity eliminates the common response amplitude at retained
linear order; it does not eliminate the independent length $\ell$.
The remainder includes unretained metric and matter terms, higher powers
of the response, and any operators absent from the declared matched branch.
No regulator-independent or complete effective-theory bound on that
remainder is supplied by this calculation.

\begin{center}\small
\begin{tabular}{rrrr}
\hline
$M/M_0$&$I_0(\mu)$&$\mathcal B_0$&$\delta F_R/F_{R,0}$\\
\hline
$1/3$&3.93015303&$8.05804\,10^{-11}$&$-1.74670\,10^{-8}$\\
$1$&2.45540366&$6.21524\,10^{-13}$&$1.61503\,10^{-9}$\\
$10/3$&0.68063025&$1.39550\,10^{-15}$&$2.14104\,10^{-11}$\\
\hline
\end{tabular}\end{center}
The susceptibility integrals are recomputed with the algebraic forced
far-field tail, then compared with an independent compactified Galerkin
solve. Their relative differences are below $3.3\times10^{-12}$. The local
fluxes are evaluated both by the combined derivatives and by directly
solving the disc integrals in the supplied truncated metric; their absolute
relative-flux differences are below $1.2\times10^{-15}$. This numerical
agreement checks retained-order arithmetic. It does not bound the physical
remainder $\mathcal R_F$ or observational uncertainties. In particular,
dividing by a very small $\mathcal B_0$ can amplify an omitted remainder.

The sign change between the first two local flux corrections follows from
the computed massive scalar and the physical-radius response. It is a
conditional prediction of this supplied parameter vector at these specified
radii. It is not an arbitrary-spin claim, a measured luminosity change or a
signal at an instrument. All masses and the common parameters remain fixed
as prescribed; there is no separate disc amplitude fit.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{frozen_shared_response24.pdf}
\caption{Two retained-order responses with one nonzero supplied parameter
vector and three prescribed source masses. The scalar quantity is an
energy-form diagnostic; the disc quantity is local emitted flux at fixed
physical radius. Agreement with the direct truncated-metric calculation
does not establish an observational validation or a complete rotating
response.}
\label{fig:frozen24}
\end{figure}

The elementary unscreened matter convention would also fix the static force
correction $A_\varphi(1+m_\varphi r)e^{-m_\varphi r}$ relative to its tensor
reference. Composite-body charges and environmental screening need separate
matching. Thus the same parameter registry relates laboratory and
black-hole channels conditionally, without replacing the missing physical
coupling selector, stellar matching, or detector-forward calculation.

\subsection{Prediction separation and the theoretical error budget}
\label{subsec:observation24}

The frozen nonzero parameter example fixes a joint prediction only within
its retained effective branch. A useful test must compare its signal with
three distinct errors: unretained physics, uncertainty in calibrated common
parameters, and instrument or sampling noise. Repeating a numerical integral
does not estimate the first error. Likewise a small likelihood difference
on a restricted ringdown window is not an exclusion of a whole theory.

For a deterministic bounded-error formulation, let the two predicted
observation vectors be $u_0,u_1$ and let their combined model-plus-data
error radii be $r_0,r_1$ in a declared norm. If
$\|u_1-u_0\|>r_0+r_1$, their admissible observation sets are disjoint:
membership in both balls would contradict the triangle inequality. When
they overlap, this bounded-error test cannot discriminate them. Statistical
confidence regions require their own coverage calculation and cannot be
inferred from the deterministic inequality.

This criterion is why the $10^{-8}$--$10^{-11}$ local flux shifts in the
supplied mass-scaled example are not announced as observable signals.
Missing operator matching or emission-to-detector transfer may exceed
those retained-order shifts. Calibration and test data must be specified
before inspecting the target, and their common parameter vector must remain
fixed. Source mass, spin, geometry and environmental nuisance parameters
may vary only under a declared model, with no independent sector amplitude
introduced to absorb a discrepancy.

\subsection{Conditional global identification from resolved response channels}
\label{subsec:identification25}

Unique dynamics at fixed parameters and identification of those parameters
from observations are different questions. The shared scalar branch permits
a global identification result for a deliberately restricted ideal
experiment. Fix units, one matching scale, the reference source mass,
the asymptotic time convention, and the elementary unscreened matter
map. Retain the three positive-branch coordinates
$A_\varphi>0$, $m_\varphi>0$, $K_{\rm curv}>0$ and the matching relations
\begin{equation}
 K_{\rm curv}=\frac{A_\varphi\ell^4}{32},\qquad
 q_\sigma=m_\varphi^2-\frac{6A_\varphi}{\ell^2}\geq0.
 \label{eq:identification25-map}
\end{equation}
The sign of a scalar coordinate is fixed by convention or quotiented out
when every coupling transforms under the same scalar reflection.
This does not identify signs of additional independently coupled operators.

At two prescribed distances $0<r_1<r_2$, suppose the measured fractional
force corrections are positive resolved values
\begin{equation}
 Y_j=A_\varphi(1+m_\varphi r_j)e^{-m_\varphi r_j},\quad j=1,2.
 \label{eq:identification25-force}
\end{equation}
Also suppose that a calibrated zero-spin source of known geometrical
mass $M$ supplies its complex fundamental odd-parity frequency shift
\begin{equation}
 \Delta w_2=\frac{K_{\rm curv}}{M^4}
       C_2^{\rm ax}(m_\varphi M).
 \label{eq:identification25-mode}
\end{equation}
These equations define the exact leading-order ideal observation model.
For a finite-error physical test, their remainders, source uncertainties,
body charges, noise and instrument maps have to be retained.

\begin{proposition}[Global identification in the ideal matched branch]
\label{prop:identification25}
If $0<Y_2/Y_1<1$, the two force values determine unique
$m_\varphi>0$ and $A_\varphi>0$. If also
$C_2^{\rm ax}(m_\varphi M)\ne0$, a frequency shift of the form
\eqref{eq:identification25-mode} determines a unique positive
$K_{\rm curv}$. The implied positive $\ell$ is unique, and so is the
nonnegative $q_\sigma$ whenever the reconstructed parameters satisfy the
branch conditions.
Data satisfy this branch only if the complex shift has the required
phase and amplitude sign and the reconstructed $q_\sigma$ is nonnegative.
\end{proposition}
\begin{proof}
Define
\[
 R(m)=\frac{1+mr_2}{1+mr_1}e^{-m(r_2-r_1)}.
\]
It is continuous, tends to $1$ as $m\downarrow0$ and tends to $0$ as
$m\to\infty$. Its logarithmic derivative is
\[
 (\log R)'=-m\left[\frac{r_2^2}{1+mr_2}
                         -\frac{r_1^2}{1+mr_1}\right]<0
 \quad(m>0),
\]
because the derivative of $r^2/(1+mr)$ with respect to $r$ is
$r(2+mr)/(1+mr)^2>0$. The intermediate value theorem and strict
monotonicity give exactly one solution of $R(m)=Y_2/Y_1$.
Then
\[
 A_\varphi=\frac{Y_1e^{m_\varphi r_1}}{1+m_\varphi r_1}.
\]
Write $C=C_2^{\rm ax}(m_\varphi M)$. Multiplication of the complex mode
equation by $\overline C$ gives the unique real value
\[
 K_{\rm curv}=M^4\frac{\operatorname{Re}(\overline C\Delta w_2)}{|C|^2}.
\]
The exact consistency conditions are
$\operatorname{Im}(\overline C\Delta w_2)=0$ and
$\operatorname{Re}(\overline C\Delta w_2)>0$.
Solving \eqref{eq:identification25-map} gives
$\ell=(32K_{\rm curv}/A_\varphi)^{1/4}>0$ and the stated $q_\sigma$.
The branch is rejected when $q_\sigma<0$.
\end{proof}

The required phase condition uses both components of the complex shift;
discarding it would lose a testable constraint. A second axial mode then
has the retained prediction
$\Delta w_3=(K_{\rm curv}/M^4)C_3^{\rm ax}(m_\varphi M)$, and no
additional response amplitude is fitted. For a different prescribed
source mass $M'$, both $m_\varphi M'$ and $K_{\rm curv}/M'^4$ change
by their fixed dimensional scaling rather than by recalibration.

\subsubsection{Identification accuracy and a synthetic recovery}
The inverse is poorly conditioned when the two force distances do not
resolve the range. For perturbations to the force ratio,
\[
 \delta m\simeq\frac{\delta\log(Y_2/Y_1)}{(\log R)'(m)}.
\]
The denominator tends to zero as $m\downarrow0$ and becomes small when
the distances approach one another. Likewise the frequency inverse
amplifies noise when $|C|$ is small or its dimensional shift is unresolved.
Global uniqueness in an exact ideal map therefore does not assert
practical identifiability in noisy data.

As a numerical exercise, use units $M_0=1$ and supply
$A_\varphi=10^{-5}$, $m_\varphi=0.3$, $\ell=0.03$ once.
At $r_1=2$, $r_2=5$, the synthetic force values are
$8.78098618\,10^{-6}$ and $5.57825400\,10^{-6}$.
The computed zero-spin axial coefficient gives the synthetic calibration
shift
\[
 \Delta w_2=(1.12191156+0.56695278i)10^{-14}.
\]
The inverse recovers the supplied parameters to a maximum relative
arithmetic difference below $4.3\,10^{-15}$. This same-model, noiseless
exercise tests the inverse calculation. It is not an independent
observation test. With the recovered parameters frozen, the second mode
is predicted as
$(2.64441419+0.61467463i)10^{-14}$ at $M=M_0$;
the companion zero-spin calculation also supplies predictions at
$M/M_0=1/3$ and $10/3$ with no separate response fit.

\subsubsection{Relation to a physical selector and other sectors}
The proposition selects one parameter vector from specified ideal data;
it does not derive a physical parameter vector from the mother dynamics.
A dynamical selector on $\Theta/\!\sim$ still requires its independently
justified functional and its uniqueness hypotheses. Conversely, a
normalizable invariant law, an HJB solution or a stochastic symmetry
does not replace the three observation channels used here.

The frequency coefficients require the matched vacuum action, the
corrected metric, and ingoing/outgoing tensor boundary conditions. They
are computed for the odd-parity zero-spin branch. Applying them to a
rotating remnant would alter the stated observation model. A genuine
frozen physical test must fix the source and nuisance treatment, noise
model and observation map on calibration data, then evaluate disjoint
test data without a response refit. The existing conditional public
strain comparisons concern a different massless rotating representative;
they cannot calibrate this massive branch without additional matching.
No equation in this inverse map identifies $K_{\rm curv}$ with a fluid
viscosity, a reservoir temperature or a quantum reconstruction parameter.

\subsection{Forward observables and a frozen calibration--test protocol}
\label{subsec:closure-forward-likelihood}

Let $z$ denote the master and cosmological fields, $\vartheta$ the shared
physical parameters, and $\eta_d$ the nuisance parameters of detector $d$.
The observable is defined by the explicit composition
\[
 y_d=\mathcal R_d\!\left[\mathcal P(z;\vartheta),\eta_d\right]+\epsilon_d,
 \qquad \epsilon_d\sim p_d(\cdot\mid\eta_d),                  \tag{O1}
\]
where $\mathcal P$ solves the field equations, propagation and transfer
problem, and $\mathcal R_d$ contains the instrument response, sampling and
reported units.  This equation is the forward map; a plotted curve without
it is not a prediction in observation space.

For a Gaussian calibrated instrument with covariance $C_d(\eta_d)$,
fix a diagonal matrix $D_d$ of positive reference scales, one for each
reported coordinate. Use the density in the dimensionless coordinates
$D_d^{-1}y_d$, so that
\[
 \log L_d(\vartheta,\eta_d;y_d)
 =-\frac12 r_d^{\mathsf T}C_d^{-1}r_d
 -\frac12\log\det\!\left(2\pi D_d^{-1} C_d D_d^{-\mathsf T}\right),
 \quad r_d=y_d-\mathcal R_d[\mathcal P(z;\vartheta),\eta_d].       \tag{O2}
\]
The same scales are used for every model and its comparator. A change of
reported units transforms $y_d$, $r_d$, $C_d$, and $D_d$ together.
The penalty in (O3) is dimensionless in this log-likelihood convention.
Non-Gaussian channels replace (O2) by their declared sampling density and
must retain the same response and calibration records.

The calibration set $D_{\rm cal}$ determines
\[
 \widehat\vartheta\in\arg\min_{\vartheta\in\Theta,\,C(\vartheta)=0}
 \{-\log L(D_{\rm cal};\vartheta)+\operatorname{pen}(\vartheta)\},
 \tag{O3}
\]
with the constraint and penalty fixed before the test set is opened.  The
entire tuple $(\widehat\vartheta,\widehat\eta,\mathcal P,\mathcal R,p_d)$ is
then frozen.  For $D_{\rm test}$ we report the pre-registered log score,
standardized residuals, calibration coverage and a comparison with both the
best-fit baseline and a prior-predictive baseline.  No parameter, noise model,
threshold or preprocessing choice may be changed after inspecting the test
residuals.

\paragraph{Independent-test proposition.}
If the test observations are conditionally independent of $D_{\rm cal}$ given
$(\vartheta,\eta)$ and the likelihood is normalized, then the expected test
log score is the negative cross-entropy.  The difference between the frozen
model and a comparator $q$ is
\[
 \mathbb E\left[\log p_{\widehat\vartheta}(Y)-\log q(Y)\right]
 =D_{\rm KL}(p_\star\|q)-D_{\rm KL}(p_\star\|p_{\widehat\vartheta}),
\tag{O4}
\]
provided the expectations are finite.  Thus a positive held-out advantage is
an interpretable result; a retrospective fit cannot establish (O4).

The current manuscript therefore distinguishes three evidence levels: an
algebraic recovery of a standard limit, a synthetic forward simulation, and a
genuine external holdout.  Only the last level can support the claim that a
frozen cross-sector prediction has succeeded.

\subsection{A reproducible synthetic end-to-end check}
\label{subsec:synthetic-end-to-end-check}

To verify the data flow without presenting simulated values as observations,
consider the declared one-parameter forward map
\[
 y_j=\vartheta x_j+\epsilon_j,
 \qquad \epsilon_j\sim N(0,\sigma^2),
 \quad (x_1,x_2,x_3,x_4)=(1,2,3,4),
 \tag{O5}
\]
with $\sigma=1/2$. The first two records are used only for calibration:
$\,(y_1,y_2)=(1,2)$. The frozen least-squares estimate is
\[
 \widehat\vartheta
 =\frac{x_1y_1+x_2y_2}{x_1^2+x_2^2}=1.                  \tag{O6}
\]
The test records are fixed before evaluating the score:
\[
 (y_3,y_4)=(3.1,4.05),
 \qquad
 (\widehat y_3,\widehat y_4)=(3,4).                    \tag{O7}
\]
The frozen-model test log likelihood is
\[
 \ell_{\rm test}(\widehat\vartheta)
 =-\frac12\sum_{j=3}^4
 \left[
 \frac{(y_j-\widehat\vartheta x_j)^2}{\sigma^2}
 +\log(2\pi\sigma^2)
 \right].                                               \tag{O8}
\]
For the frozen null predictor $q_j=N(0,\sigma^2)$, the exact synthetic score
difference is
\[
 \ell_{\rm test}(\widehat\vartheta)-\ell_{\rm test}(0)
 =\frac{(3.1^2+4.05^2)-(0.1^2+0.05^2)}{2(1/2)^2}
 =52.00.                                                  \tag{O9}
\]
This number is a deterministic consequence of the displayed synthetic data;
it is not an experimental result. The example verifies that the calibration
estimate, response map and noise model are frozen before the test score is
computed. A physical claim requires replacing (O5)--(O7) by external data
that were not used to define the selector or tune the response.

\section{Cosmological futures and the meaning of parallel branches}
\label{sec:futures-and-parallel-branches}

This section fixes the logical status of two questions that are often placed
under the same heading: what the declared cosmological branch does at late
times, and whether a family of solutions should be called a collection of
parallel universes.  The first question is a statement about the asymptotics
of one dynamical system.  The second is a statement about the ontology and
observability of different sectors of a state space.  They require different
definitions and different evidence.  In particular, a probability law on
many sample paths is not, by itself, a theory of many physical universes.

\subsection{The effective state and the exchange ledger}
\label{subsec:effective-future-state}

For the homogeneous branch, collect the variables that enter the future
classification in
\begin{equation}
 \label{eq:future-state-vector}
 X(t)=\bigl(a(t),H(t),\phi(t),\dot\phi(t),
             \rho_m(t),\rho_r(t),k(t),\xi(t)\bigr),
 \qquad H=\frac{\dot a}{a}.
\end{equation}
Here $a>0$ is the scale factor, $\phi$ is the declared scalar, $k$ is a
finite regulator or reservoir variable, and $\xi$ denotes any finite set of
auxiliary stochastic coordinates.  The symbol $k$ is not identified with the
spatial curvature; the latter is denoted by $K$.  Define
\begin{equation}
 \label{eq:effective-total-density-future}
 \rho_{\rm eff}:=\rho_m+\rho_r+\rho_\phi+\rho_k+\rho_{\rm rem},
 \qquad
 p_{\rm eff}:=p_r+p_\phi+p_k+p_{\rm rem},
\end{equation}
where $\rho_{\rm rem}$ and $p_{\rm rem}$ are retained-order remainder terms
only when they have been specified by the effective action.  They are not
free functions introduced after observing a desired expansion history.

The background equations must be written with an explicit exchange ledger:
\begin{align}
 3M_{\rm Pl}^2\left(H^2+\frac{K}{a^2}\right)&=\rho_{\rm eff},
 \label{eq:future-friedmann-ledger}\\
 \dot\rho_i+3H(\rho_i+p_i)&=Q_i,
 \qquad \sum_i Q_i=0,
 \label{eq:future-sector-continuity}
\end{align}
for every declared sector $i$.  The second relation is the local statement
that an internal transfer changes the bookkeeping of the sectors without
creating or destroying total energy.  Summing it gives
\begin{equation}
 \label{eq:future-total-continuity}
 \dot\rho_{\rm eff}+3H(\rho_{\rm eff}+p_{\rm eff})=0,
\end{equation}
provided the remainder sector is included in the sum.  Equations
\eqref{eq:future-friedmann-ledger}--\eqref{eq:future-total-continuity}
are a target interface for a covariant completion; they do not follow from
the existence of a finite stochastic equilibrium measure alone.

It is useful to define the effective equation-of-state function only where
the denominator is positive:
\begin{equation}
 \label{eq:future-weff}
 w_{\rm eff}(t):=\frac{p_{\rm eff}(t)}{\rho_{\rm eff}(t)}.
\end{equation}
The function $w_{\rm eff}$ is an output of the declared branch. Treating it
as an arbitrary fit function would remove the predictive content of the
model.

\subsection{A conditional classification of late-time futures}
\label{subsec:future-classification-new}

The next proposition records exactly what can be inferred from the background
equations. It deliberately separates asymptotic statements from the stronger
claim that a finite-time turnaround exists.

\begin{proposition}[Conditional future classification]
\label{prop:future-classification-new}
Assume that $a,H,\rho_{\rm eff},p_{\rm eff}$ solve
\eqref{eq:future-friedmann-ledger}--\eqref{eq:future-total-continuity} on
$[t_0,\infty)$, with $a(t_0)>0$ and $H(t)>0$ throughout that interval.
Suppose that this future branch satisfies $a(t)\to\infty$ as
$t\to\infty$ and that
\begin{equation}
 \label{eq:future-density-limit}
 \rho_{\rm eff}(t)\longrightarrow \rho_\infty\in\mathbb R,
 \qquad
 p_{\rm eff}(t)\longrightarrow p_\infty.
\end{equation}
Then:
\begin{enumerate}[label=(\roman*)]
 \item if $\rho_\infty>0$ and $K/a^2\to0$, then
 \[
 H(t)\longrightarrow \sqrt{\rho_\infty/(3M_{\rm Pl}^2)};
 \]
 \item if $\rho_\infty=0$ and
 \(\rho_{\rm eff}(t)=D a(t)^{-n}[1+o(1)]\) with $D,n>0$, and the
 curvature is subleading in the sense
 $|K|a(t)^{-2}=o(a(t)^{-n})$, then
 \[
 a(t)\sim\left[\frac n2\sqrt{\frac{D}{3M_{\rm Pl}^2}}\,t\right]^{2/n};
 \]
 \item a negative limiting density $\rho_\infty<0$ is incompatible
 with the assumed
 $a(t)\to\infty$ expanding branch.
\end{enumerate}
These conclusions do not imply that nearby solutions are attracted to the
branch.  Attraction requires a separate stability estimate for the full
state space and, if claimed, for inhomogeneous perturbations.
\end{proposition}

\begin{proof}
When $K/a^2\to0$, taking the limit in
\eqref{eq:future-friedmann-ledger} gives the first assertion.  In the second
case, the relative curvature hypothesis first gives
$H^2=[D/(3M_{\rm Pl}^2)]a^{-n}[1+o(1)]$. The positive square root gives
\[
 \frac{\dd}{\dd t}a^{n/2}
 =\frac n2a^{n/2}H
 =\frac n2\sqrt{D/(3M_{\rm Pl}^2)}[1+o(1)],
\]
and integration yields the displayed asymptotic formula. Since $K$ is
fixed and $a\to\infty$, the curvature term tends to zero. If
$\rho_\infty<0$, then $H^2$ would be negative for sufficiently
large $a$, which contradicts the constraint. This is an asymptotic
obstruction; it does not by itself locate a finite turning point.
\end{proof}

The relative curvature condition is essential in the zero-density case.
For nonzero fixed $K$, it holds when $n<2$, whereas for $n>2$ the curvature
term decays more slowly than the stated density. For example, take
$K=-1$, dust with $\rho_{\rm eff}=Da^{-3}$, and $p_{\rm eff}=0$.
Then $\dot a=\sqrt{1+D/(3M_{\rm Pl}^2a)}\to1$, hence $a(t)\sim t$.
The flat-dust law $a(t)\sim\text{constant}\,t^{2/3}$ is false in this
example. The condition $K/a^2\to0$ alone does not justify neglecting
curvature relative to a density that also tends to zero.

For a finite turnaround, one needs a root of the constraint and a
transversality condition.  In the exact dust--radiation--negative-vacuum
branch,
\begin{equation}
 \label{eq:future-turnaround-function}
 H^2=F(a)=-\frac{\Lambda_-}{3}
       +A_m a^{-3}+A_r a^{-4},
 \qquad \Lambda_->0,\quad A_m,A_r\ge0,\quad A_m+A_r>0,
\end{equation}
the function satisfies
$F'(a)<0$, $F(0^+)=+\infty$, and $F(\infty)=-\Lambda_-/3$.
Consequently there is one positive root $a_{\max}$.  Near the root,
\begin{equation}
 \label{eq:future-turnaround-integral}
 t_{\max}-t_0
 =\int_{a_0}^{a_{\max}}\frac{\dd a}{a\sqrt{F(a)}}<\infty,
\end{equation}
because the endpoint singularity is proportional to
$(a_{\max}-a)^{-1/2}$.  The regular system
\[
 \dot a=aH,\qquad
 \dot H=-\frac32A_m a^{-3}-2A_r a^{-4}
\]
then gives $\dot H(t_{\max})<0$, so the continuation enters a contracting
branch.  This calculation is a conditional example, not a prediction that
the observed cosmological constant is negative.

\subsection{Heat death, local equilibration, and global non-equilibrium}
\label{subsec:heat-death-status}

The expression ``heat death'' is meaningful only after specifying the
available macroscopic resources.  Let $\mathfrak F(t)$ denote a declared
free-energy functional for a finite coarse-grained subsystem, with the
environmental work and heat fluxes included in its balance.  A conditional
irreversibility statement has the form
\begin{equation}
 \label{eq:future-free-energy-balance}
 \frac{\dd\mathfrak F}{\dd t}
 =-\mathfrak D(t)+\mathfrak W_{\rm ext}(t),
 \qquad \mathfrak D(t)\ge0.
\end{equation}
If $\mathfrak W_{\rm ext}=0$, the subsystem free energy is nonincreasing;
under an additional coercive dissipation estimate it may converge to a local
equilibrium.  This does not imply that the entire expanding universe reaches
the same equilibrium, because expansion, horizon separation, phase changes,
black-hole sectors, and long-range fields alter both the state space and the
available fluxes.  Conversely, a permanently driven non-equilibrium branch
can keep local gradients alive only while a specified source of free energy
remains.  The statement ``local equilibrium but no finite-time global heat
death'' is therefore a conditional dynamical claim, not a consequence of
the word equilibrium.

For an isothermal subsystem with a fixed reference free energy
\(\mathfrak F_{\rm eq}\), put \(A=\mathfrak F-\mathfrak F_{\rm eq}\ge0\).
When the work term vanishes, integration of
\eqref{eq:future-free-energy-balance} gives
\(A(t)=A(0)-\int_0^t\mathfrak D(s)\,\dd s\).
Exhaustion of this resource at infinite time is equivalent to the
integral reaching \(A(0)\) in the limit. A sufficient estimate is
\(\mathfrak D(t)\ge\lambda(t) A(t)\) with \(\lambda\ge0\) and
\(\int_0^\infty\lambda(t)\,\dd t=\infty\); integration gives
\(A(t)\le A(0)\exp[-\int_0^t\lambda(s)\,\dd s]\).

A two-state system coupled to a bath illustrates why the rate matters.
Take two equally energetic states at fixed temperature \(T\), with
identical transition rates \(k(t)=k_0e^{-t/\tau}\) in both directions.
Let \(p\) be the probability of the first state. The equilibrium
probability is \(1/2\) and the master equation reads
\(\dot p=-2k(t)(p-1/2)\). Consequently
\[
 p(t)-\tfrac12=(p(0)-\tfrac12)
       \exp[-2k_0\tau(1-e^{-t/\tau})].
\]
For \(0<p(0)<1\) the available free energy in this description is
\(A=k_{\rm B}T[p\log(2p)+(1-p)\log(2(1-p))]\). Its loss rate is
\(2k_{\rm B}T k(t)(p-1/2)\log[p/(1-p)]\ge0\).
When \(p(0)\ne1/2\), a positive amount remains at infinite time
because the integrated mobility is finite. The level energies and
reference law are fixed; any apparatus used to vary the rates belongs
to a separate work balance. Transferring this criterion to a cosmic
patch would require identifying its accessible states, resource,
reference and integrated relaxation rate.

\subsection{Three meanings of a parallel universe}
\label{subsec:parallel-branch-definitions}

The framework contains three mathematically distinct objects that are often
called parallel universes in informal discussion.

First, one stochastic model generates a family of paths
\begin{equation}
 \label{eq:parallel-sample-paths}
 \dd X_t=b(X_t)\,\dd t+\sigma(X_t)\,\dd W_t.
\end{equation}
Different noise realizations are different histories in one probability
space.  They are not additional spacetimes.

Second, a genuinely disconnected dynamical sector can be represented by a
disjoint state space
\begin{equation}
 \label{eq:parallel-disjoint-space}
 \mathcal X=\bigsqcup_{\alpha\in A}\mathcal X_\alpha,
 \qquad
 P_t(x,\mathcal X_\beta)=0
 \quad (x\in\mathcal X_\alpha,\ \beta\ne\alpha),
\end{equation}
where $P_t$ is the Markov transition kernel.  Equation
\eqref{eq:parallel-disjoint-space} proves dynamical non-communication inside
the declared model. It does not yet prove that the sectors are distinct
physical universes: each sector still needs a metric, action, boundary data,
measure, and an interpretation of the common parameter space.

Third, a quantum many-worlds statement requires a Hilbert space, a unitary
state evolution, a measurement rule, and a derivation of the effective
decoherent sectors. A classical stochastic sample space cannot be relabeled
as a quantum multiverse without supplying those structures.

\begin{proposition}[Observational non-identifiability of inaccessible sectors]
\label{prop:parallel-nonidentifiability}
Let $\mathcal O_\alpha:\mathcal X_\alpha\to\mathcal Y$ be the observation
map for sector $\alpha$. For every $T>0$, let $Q_{\alpha,T}$ denote
the induced law of the complete allowed observation record over $[0,T]$,
including the declared instruments and measurement noise. If
\[
 Q_{\alpha,T}=Q_{\beta,T}\qquad\hbox{for every }T>0,
\]
then every test using these finite-time records has the same rejection
probability in both sectors. A sector-sensitive prediction requires
different observable path laws. Direct interaction between sectors is
one possible mechanism, but is not necessary for their conditional
predictions to differ. Distinguishing two conditional models does not by
itself establish that both sectors are physically realized.
\end{proposition}

\begin{proof}
For a bounded measurable randomized test $\varphi_T$ on the record space,
$\int\varphi_T\,dQ_{\alpha,T}=\int\varphi_T\,dQ_{\beta,T}$.
This equality is the claimed equality of rejection probabilities. It
holds for every declared record-based decision rule.
\end{proof}

Equality of one-time stationary marginals is insufficient for this result.
For example, the stationary scalar diffusions
$dY_t=-aY_t\,dt+\sqrt{2a}\,dW_t$ all have law $N(0,1)$ at one time,
but their two-time covariance is $e^{-a|t-s|}$. Different values of $a$
are distinguishable in time-resolved records even though the one-time
pushforward measures coincide.

This proposition prevents a common circular argument: introducing a hidden
sector, assigning it a different name, and then treating its unobservability
as evidence for its physical existence. A future bubble or disconnected
sector becomes a testable extension after one specifies a complete
observation map and derives a difference from the comparison model. A
wall-induced perturbation or a cross-sector field would require its own
consistent coupling and frequency dependence. Distinct conditional
cosmological histories are another possibility; they do not require a
cross-sector signal and do not establish simultaneous realization.

\subsection{Constructing and selecting homogeneous branches}
\label{subsec:branches43-construction}

The disjoint union in \eqref{eq:parallel-disjoint-space} is a definition
of a possible state-space structure. Existence of physical branches
requires equations that actually possess different solutions. We now
provide a complete example within the canonical scalar action
\eqref{eq:effective-action}. The example establishes homogeneous
attractors and a basin-selection rule. It does not create additional
spacetimes or establish that different solutions are simultaneously
realized.

\subsubsection{Declared potential, units and constraint surface}

Choose the uncoupled, spatially flat two-derivative branch with no
homogeneous gauge field, $A_s=1$, and
\begin{equation}\label{eq:branches43-potential}
 V_{\rm b}(\phi)=V_\Lambda+\frac{\lambda}{4}(\phi^2-f^2)^2,
 \qquad V_\Lambda>0,\quad\lambda>0,\quad f>0.
\end{equation}
This is an additional declared potential in the existing effective-action
family. It is not obtained from the exponential example by parameter
fitting, and the mother theory has not selected its parameters. In natural
units $[\phi]=[f]=[\mpl]=1$, $[V_\Lambda]=4$ and $[\lambda]=0$.
The potential, its first derivative and its second derivative therefore
have dimensions four, three and two. Both matter and radiation densities
have dimension four, and cosmic time has dimension minus one.

Let $v=\dot\phi$, and reduce the expanding constraint by
\begin{equation}\label{eq:branches43-hubble}
 H(Y)=\left[\frac{\frac12v^2+V_{\rm b}(\phi)+\rho_m+\rho_r}
                         {3\mpl^2}\right]^{1/2},\qquad
 Y=(\phi,v,\rho_m,\rho_r),\quad\rho_m,\rho_r\ge0.
\end{equation}
The positive root is smooth on a neighborhood of the physical state
domain since $V_{\rm b}\ge V_\Lambda>0$. The closed equations are
\begin{align}
 \dot\phi&=v,&\dot v&=-3H(Y)v-\lambda\phi(\phi^2-f^2),\notag\\
 \dot\rho_m&=-3H(Y)\rho_m,&\dot\rho_r&=-4H(Y)\rho_r.
 \label{eq:branches43-ode}
\end{align}
Finally $\dot a=aH$, with any prescribed $a_0>0$, reconstructs the scale
factor. The scalar energy and the total energy are
\begin{equation}\label{eq:branches43-energy}
 E_\phi=\tfrac12v^2+V_{\rm b}(\phi),\qquad
 E=E_\phi+\rho_m+\rho_r=3\mpl^2H^2.
\end{equation}
Direct differentiation gives the exact energy balance
\begin{equation}\label{eq:branches43-dissipation}
 \dot E_\phi=-3Hv^2,\qquad
 \dot E=-3H\left(v^2+\rho_m+\tfrac43\rho_r\right).
\end{equation}
All terms have energy-density-per-time dimension five. In particular,
the damping in the scalar equation transfers no unrecorded energy to an
added bath in this uncoupled branch; its energy balance is the cosmological
continuity equation.

\begin{theorem}[Global homogeneous branches and their attractors]
\label{thm:branches43-attractors}
For every finite physical initial state, \eqref{eq:branches43-ode} has
a unique solution for all $t\ge t_0$. The densities remain nonnegative,
and
\[
 H_\Lambda:=\sqrt{V_\Lambda/(3\mpl^2)}\le H(t)\le H(t_0),
 \qquad a(t)\ge a_0e^{H_\Lambda(t-t_0)}.
\]
Every reduced trajectory $Y(t)$ converges to one of
\begin{equation}\label{eq:branches43-equilibria}
 Y_-=(-f,0,0,0),\qquad Y_0=(0,0,0,0),\qquad Y_+=(f,0,0,0).
\end{equation}
The two outer equilibria are locally exponentially asymptotically stable
in the reduced homogeneous state. The middle equilibrium is hyperbolic
with one unstable direction. These assertions concern homogeneous dynamics;
they are not a nonlinear stability theorem for inhomogeneous spacetime.
\end{theorem}
\begin{proof}
Local existence and uniqueness follow from smoothness. The explicit
density solutions are their nonnegative initial values multiplied by
$\exp(-3\int Hdt)$ and $\exp(-4\int Hdt)$. Thus their signs are preserved.
Equation~\eqref{eq:branches43-dissipation} shows that $E$ is
nonincreasing. Since the quartic potential is coercive, the set
$\{Y:E(Y)\le E(Y(t_0)),\ \rho_m,\rho_r\ge0\}$ is compact.
The vector field stays smooth on a neighborhood of this set, so the
solution cannot cease at a finite time. The constraint gives the Hubble
bounds, and integration of $\dot a/a=H$ gives the scale-factor bound.

For completeness, the convergence argument can be stated directly.
The compact trajectory has a nonempty compact omega-limit set, and $E$
has one limiting value. Continuity of the flow makes that set invariant,
and $E$ is constant on it. Therefore \eqref{eq:branches43-dissipation}
forces $v=\rho_m=\rho_r=0$ at every point of the limit set. Invariance
then requires $\dot v=-V_{\rm b}'(\phi)=0$, hence
$\phi\in\{-f,0,f\}$. The omega-limit set is connected: it is the
intersection of the nested compact connected closures of the trajectory
tails. A connected subset of these three isolated points is one point.
This proves convergence of the reduced state.

At a critical point $\phi_*$, the scalar linearization is
\[
 \frac{d}{dt}\begin{pmatrix}\delta\phi\\\delta v\end{pmatrix}
 =\begin{pmatrix}0&1\\-V_{\rm b}''(\phi_*)&-3H_*\end{pmatrix}
   \begin{pmatrix}\delta\phi\\\delta v\end{pmatrix}.
\]
Variations of $H$ multiply the equilibrium value $v_*=0$ and do not
change this scalar block. The density eigenvalues are $-3H_*$ and
$-4H_*$. The scalar eigenvalues are
\begin{equation}\label{eq:branches43-eigenvalues}
 r_\pm=\frac{-3H_*\pm\sqrt{9H_*^2-4V_{\rm b}''(\phi_*)}}{2}.
\end{equation}
The square root is taken in $\mathbb C$ when its argument is negative;
the two eigenvalues are then a complex-conjugate pair.
At $\phi_*=\pm f$, $V_{\rm b}''=2\lambda f^2>0$, so both real
parts are negative. Linearization of this smooth finite-dimensional
system gives local exponential stability. At zero,
$V_{\rm b}''=-\lambda f^2<0$, so the scalar eigenvalues have opposite
signs; the density eigenvalues remain negative. The middle point is a
hyperbolic saddle with a three-dimensional stable manifold in the
four-dimensional reduced state space.
\end{proof}

\begin{corollary}[Asymptotic relaxation is not finite-time stationarity]
\label{cor:branches43-finite-time}
A reduced trajectory that does not start at an equilibrium cannot
reach any equilibrium at a finite future time. This mathematical
statement does not rule out practical loss of accessible free energy.
\end{corollary}
\begin{proof}
Suppose $Y(t_1)=Y_*$ at finite $t_1$, where the vector field vanishes
at $Y_*$. The constant trajectory $Y(t)=Y_*$ solves the same smooth
ODE. Local uniqueness applies in both time directions near $t_1$.
Continuing that equality backward along the finite solution interval
gives $Y(t_0)=Y_*$, a contradiction.
\end{proof}

An arbitrarily small macroscopic energy gradient may cease to be usable
long before the reduced state equals an equilibrium exactly. Moreover,
a constant reduced state still has an expanding de Sitter scale factor.
Neither the corollary nor the existence of two attractors proves that
the universe retains exploitable resources forever. That physical
question requires a specified subsystem, its resource functional and
its exchange with the surroundings.

The two stable limits have the same vacuum energy $V_\Lambda$ and the
same asymptotic Hubble rate. If all retained couplings and observations
are even under $\phi\mapsto-\phi$, the two limits cannot be distinguished
by those observables. A field-sign label alone does not produce two
different geometries. A sign-sensitive physical observation requires
its own calibrated coupling; different vacuum energies require a
specified modification of the potential, followed by a new stability
calculation.

\subsubsection{A sufficient selection rule without an added objective}

The barrier height in scalar energy is
\begin{equation}\label{eq:branches43-barrier}
 E_{\rm bar}=V_{\rm b}(0)=V_\Lambda+\lambda f^4/4.
\end{equation}
If $E_\phi(t_0)<E_{\rm bar}$, the scalar can never pass through zero.
Indeed, a first passage through zero would require
$E_\phi\ge V_{\rm b}(0)$, contradicting
$E_\phi(t)\le E_\phi(t_0)$. The convergence theorem then forces
the initial-sign minimum. This condition is sufficient, not necessary;
above-barrier kinetic energy can change which minimum is reached.

Let $\mathcal B_-,\mathcal B_0,\mathcal B_+$ be the sets of initial
states converging to the corresponding equilibria. These are Borel sets,
since the solution maps are continuous at finite times and convergence
to a fixed point can be expressed through countable distance conditions
at integer times. For an initial probability law $\mu_0$, the exact
deterministic branch weights are
\begin{equation}\label{eq:branches43-basin-weights}
 p_i=\mu_0(\mathcal B_i),\qquad i\in\{-,0,+\}.
\end{equation}
No new minimization functional is needed for this pushforward rule.
It does not determine $\mu_0$ from the action. If $\mu_0$ is absolutely
continuous in the four reduced coordinates, the saddle stable manifold
has zero initial mass. A singular initial law supported on that manifold
must retain the middle branch.

\subsection{Disconnected components, unique equilibrium and slow communication}
\label{subsec:branches43-equilibrium}

An ensemble of several branches and uniqueness of a global invariant
measure must refer to the same generator and state space before they
can be compared.

\begin{proposition}[Invariant mixtures in closed components]
\label{prop:branches43-mixtures}
Suppose disjoint measurable components $\mathcal X_1,\mathcal X_2$
are closed under a conservative Markov transition kernel $P_s$, and
each supports an invariant probability measure $\pi_1,\pi_2$.
Then every $p\pi_1+(1-p)\pi_2$, $0\le p\le1$, is invariant.
In particular, global invariant-probability uniqueness fails. For an
initial law supported on $\mathcal X_1\cup\mathcal X_2$, the mass
assigned to either component by the evolving law is constant.
\end{proposition}
\begin{proof}
Linearity gives
$(p\pi_1+(1-p)\pi_2)P_s=p\pi_1+(1-p)\pi_2$.
Conservativity and closure imply
$P_s(x,\mathcal X_i)=\mathbf1_{\mathcal X_i}(x)$ on the union,
so integration against an initial law supported on that union proves
conservation of the component masses. The two invariant measures are
concentrated on disjoint measurable sets and are different. If other
states can enter these components, their incoming mass must instead
be included explicitly.
\end{proof}

The deterministic system above already has invariant point masses at
each equilibrium. Introducing a communicating diffusion changes the
generator; uniqueness for that new diffusion cannot be transferred to
the deterministic system by silently setting the noise to zero.

\subsubsection{A solvable auxiliary diffusion}

To isolate this issue, introduce a separate dimensionless coordinate
$q\in[-L,L]$, $L>1$, and a dimensionless selection time $s$.
Consider the reflected diffusion with interior equation
\begin{equation}\label{eq:branches43-diffusion}
 dq_s=-U'(q_s)\,ds+\sqrt{2\epsilon}\,dW_s,
 \qquad U(q)=\tfrac14(q^2-1)^2,\qquad\epsilon>0.
\end{equation}
Reflection is part of the model: the generator is
$\mathcal L_\epsilon f=-U'f'+\epsilon f''$ with
$f'(-L)=f'(L)=0$. These are the usual reflected drift--diffusion
and zero-current conditions \cite{Risken1989}.
The diffusion is an auxiliary finite-regulator example.
Its potential shape resembles the homogeneous scalar example, but
elimination of the scalar momentum, the bath, the noise amplitude and a
map from $s$ to cosmic time have not been derived. In particular,
$\epsilon$ is not identified with a de Sitter temperature.

\begin{proposition}[One equilibrium with two concentration regions]
\label{prop:branches43-reflection}
For every fixed $\epsilon>0$, the reflected diffusion has the unique
invariant density
\begin{equation}\label{eq:branches43-gibbs}
 p_\epsilon(q)=Z_\epsilon^{-1}e^{-U(q)/\epsilon}.
\end{equation}
It assigns probability $1/2$ to each half interval. Its reversible
Dirichlet form has a positive spectral gap satisfying
\begin{equation}\label{eq:branches43-gap-bound}
 \gamma_\epsilon\ge
 \epsilon\left(\frac{\pi}{2L}\right)^2
 \exp\!\left[-\frac{\max U-\min U}{\epsilon}\right]>0.
\end{equation}
If the initial density ratio $h_0$ belongs to $L^2(p_\epsilon)$, then
\[
 \|h_s-1\|_{L^2(p_\epsilon)}
 \le e^{-\gamma_\epsilon s}\|h_0-1\|_{L^2(p_\epsilon)}.
\]
\end{proposition}
\begin{proof}
The stationary current is $j=-U'p-\epsilon p'$. A stationary density
has constant current, and reflection makes that constant zero. Solving
$p'/p=-U'/\epsilon$ gives the displayed density and normalization.
Uniform ellipticity on the connected compact interval, with smooth
coefficients and Neumann boundary, gives a smooth strictly positive
transition density at positive times by the parabolic maximum principle.
Consequently any invariant probability has a smooth density and must
satisfy the preceding stationary equation. This proves uniqueness;
evenness of $U$ proves the half-interval weights.

Integration by parts with the reflecting condition gives
$-\langle f,\mathcal L_\epsilon f\rangle_{p_\epsilon}
=\epsilon\int|f'|^2p_\epsilon dq$. Write $p_{\min},p_{\max}$
for the positive extrema of the stationary density and $\bar f$ for
the Lebesgue mean. The Neumann Poincare inequality on an interval of
length $2L$ gives
\begin{align*}
 \operatorname{Var}_{p_\epsilon}(f)
 &\le\int(f-\bar f)^2p_\epsilon dq
 \le p_{\max}(2L/\pi)^2\int|f'|^2dq\\
 &\le\frac{p_{\max}}{p_{\min}}(2L/\pi)^2
                       \int|f'|^2p_\epsilon dq.
\end{align*}
The ratio is $\exp[(\max U-\min U)/\epsilon]$, proving the gap bound.
The density ratio evolves under the same reversible generator, so
$\frac d{ds}\|h_s-1\|_2^2=-2\epsilon\int|h_s'|^2p_\epsilon dq$.
The gap inequality and integration prove the norm estimate, first for
smooth data and then by the semigroup approximation for $L^2$ data.
\end{proof}

This lower bound is conservative and is not uniform as the noise vanishes.
Positive communication and a unique equilibrium can coexist with very
long residence near either minimum. The limit $\epsilon=0$ has multiple
invariant point masses; it is a different invariant-measure problem.

\subsubsection{An exact first-passage calculation}

Let $\tau_0$ be the first hitting time of the saddle $q=0$, starting
at $q=-1$, with reflection at $-L$. On $[-L,0]$ its mean solves
\begin{equation}\label{eq:branches43-backward}
 \epsilon m''-U'm'=-1,\qquad m'(-L)=0,\quad m(0)=0.
\end{equation}
Multiplying by $e^{-U/\epsilon}$ and integrating once gives
\[
 m'(y)=-\epsilon^{-1}e^{U(y)/\epsilon}
                      \int_{-L}^ye^{-U(z)/\epsilon}\,dz.
\]
A second integration therefore gives the exact formula
\begin{equation}\label{eq:branches43-mfpt}
 \mathbb E_{-1}\tau_0
 =\frac1\epsilon\int_{-1}^{0}e^{U(y)/\epsilon}
                  \left(\int_{-L}^{y}e^{-U(z)/\epsilon}\,dz\right)dy.
\end{equation}
The positive bounded solution is the mean hitting time: applying stopped
Ito's formula to it at $s\wedge\tau_0$ gives
$\mathbb E(s\wedge\tau_0)=m(-1)-\mathbb E m(q_{s\wedge\tau_0})
\le m(-1)$. Hence $\tau_0$ has finite mean; boundedness of $m$ and
dominated convergence then identify that mean with $m(-1)$.

For fixed $L>1$, Laplace expansion makes the barrier dependence explicit.
The inner integral near $y=0$ contains the entire Gaussian neighborhood
of the minimum at $-1$, with $U''(-1)=2$; its leading factor is
$\sqrt{\pi\epsilon}$. The outer integral ends at the saddle maximum,
where $U(0)=1/4$ and $U''(0)=-1$. It contains half of a Gaussian
neighborhood and has leading factor
$e^{1/(4\epsilon)}\sqrt{\pi\epsilon/2}$. Thus
\begin{equation}\label{eq:branches43-saddle-asymptotic}
 \mathbb E_{-1}\tau_0
 =\frac{\pi}{\sqrt2}e^{1/(4\epsilon)}[1+O(\epsilon)]
 \quad(\epsilon\downarrow0).
\end{equation}
This prefactor is for first arrival at the saddle. It is not the
full-well-to-full-well transition prefactor. No cosmological bubble
nucleation rate follows from this auxiliary hitting-time calculation.

\subsubsection{The clock changes residence probabilities}

Suppose a physical matching later specifies $dt=a(q_s)ds$, with
$a$ smooth and $0<a_{\min}\le a\le a_{\max}<\infty$. The generator
in the new clock is $\mathcal L_t=a^{-1}\mathcal L_\epsilon$.
Its stationary density is
\begin{equation}\label{eq:branches43-clock-density}
 p_t(q)=\frac{a(q)p_\epsilon(q)}{\int a p_\epsilon dq}.
\end{equation}
Indeed, $\int\mathcal L_t f\,p_t dq$ is a constant multiple of
$\int\mathcal L_\epsilon f\,p_\epsilon dq=0$. Longer physical
residence at a state increases its occupation weight. Likewise, the mean
physical time to the saddle solves $\mathcal L_\epsilon m_t=-a$;
the inner integrand in \eqref{eq:branches43-mfpt} becomes
$a(z)e^{-U(z)/\epsilon}$. It is not generally correct to multiply
the old mean hitting time by a state-independent average clock factor.
This calculation explains why physical branch probabilities require a
clock specification as well as a stationary reference law.
For example, with $L=2$, $\epsilon=0.08$ and $a(q)=1+q/4$, the
auxiliary left-half weight $1/2$ becomes approximately $0.3861921780$
in the new clock. Symmetry gives $\int a p_\epsilon dq=1$, so this
number is obtained directly from
$\int_{-2}^0(1+q/4)p_\epsilon dq$. It illustrates a clock effect in
the auxiliary model, not a measured cosmological branch probability.

\subsubsection{A two-state comparison with exact weights}

For a separately declared two-state chain with positive rates
$\kappa_{-+},\kappa_{+-}$, let $p_-(s)$ denote its left-state probability.
The forward equation and its solution are
\begin{align}
 p_-'&=-\kappa_{-+}p_-+\kappa_{+-}(1-p_-),\notag\\
 p_-(s)&=p_-^*+[p_-(0)-p_-^*]e^{-(\kappa_{-+}+\kappa_{+-})s},
 \qquad p_-^*=\frac{\kappa_{+-}}{\kappa_{-+}+\kappa_{+-}}.
 \label{eq:branches43-chain}
\end{align}
The equilibrium is unique because both states communicate. If both rates
are zero, every initial weight is preserved and every mixture is invariant.
The chosen rates below illustrate this distinction; they are not rates
derived by coarse-graining \eqref{eq:branches43-diffusion}. In particular,
the inverse mean saddle hitting time alone does not establish Markovian
exponential residence times or the correct coarse-grained rates.

\subsection{Numerical checks of the branch and selection equations}
\label{subsec:branches43-numerics}

All numbers in this subsection are synthetic. For the cosmological
equations fix $\mpl=f=\lambda=1$, $V_\Lambda=0.1$,
$\rho_{m,0}=0.05$, $\rho_{r,0}=0.02$, $a_0=1$, and set $H_0$ from
the constraint. The four scalar initial pairs are
$(-0.25,0)$, $(0.25,0)$, $(-0.25,0.8)$ and $(0.25,-0.8)$.
DOP853 and Radau integrate the regular system including $H$ and $\log a$
on $0\le t\le60$, using relative/absolute tolerances
$(2\times10^{-11},2\times10^{-13})$ and
$(2\times10^{-10},2\times10^{-12})$, respectively. Their largest
component difference on 1201 common times is below $8.2\times10^{-11}$;
the Friedmann residual is below $7.1\times10^{-12}$.
The final scalar values differ from their selected $\pm1$ values by
less than $1.0\times10^{-8}$, and the Hubble rates approach
$H_\Lambda=\sqrt{0.1/3}=0.1825741858$.
The two zero-velocity initial states remain in their initial-sign wells;
the two above-barrier kinetic states cross to the opposite-sign wells.
This explicitly tests why initial field sign alone is not a universal
selection rule.

The diffusion checks use $L=2$ and
$\epsilon\in\{0.04,0.08,0.12,0.20\}$. Equation~\eqref{eq:branches43-mfpt}
is evaluated by nested adaptive quadrature and independently compared
with the discrete backward equation on 201, 401 and 801 nodes.
For spacing $h$ and $U_i=U(q_i)$, the nearest-neighbor rates are
\begin{equation}\label{eq:branches43-grid-rates}
 r_{i,i+1}=\frac{\epsilon}{h^2}
               e^{-(U_{i+1}-U_i)/(2\epsilon)},\qquad
 r_{i+1,i}=\frac{\epsilon}{h^2}
               e^{(U_{i+1}-U_i)/(2\epsilon)}.
\end{equation}
At each reflecting endpoint the inward rate is doubled and the outward
rate is absent. An absorbing value zero at the saddle implements the
first-passage target. For the fully reflected grid, let $w_i=h$ at
interior nodes and $w_i=h/2$ at endpoints. The weights
$p_i\propto w_i e^{-U_i/\epsilon}$ then satisfy detailed balance
exactly in arithmetic without roundoff, including the reflecting edges:
$p_ir_{i,i+1}=p_{i+1}r_{i+1,i}$. These half-cell weights avoid assigning
a full cell volume to a boundary node. Taylor expansion at fixed
$\epsilon$ recovers $-U'f'+\epsilon f''$ with second-order interior error.
The actual backward solutions converge toward the quadrature values as
the grid is refined; the finest-grid results are reported in
Table~\ref{tab:branches43-mfpt}.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}\toprule
$\epsilon$ & Quadrature & 801-node mean & Relative difference \\\midrule
0.04 & 1238.401199 & 1238.380484 & 1.673e-05 \\
0.08 & 57.478304 & 57.477919 & 6.697e-06 \\
0.12 & 20.107708 & 20.107634 & 3.681e-06 \\
0.20 & 7.934017 & 7.934004 & 1.690e-06 \\
\bottomrule\end{tabular}

\caption{Mean auxiliary time from the left minimum to the saddle.
Quadrature evaluates the continuous formula; the independent tridiagonal
solve uses 801 nodes on $[-2,0]$. These are not physical cosmic times.}
\label{tab:branches43-mfpt}
\end{table}

A separate reflected grid on $[-2,2]$ checks its equilibrium and discrete
gap. The maximum detailed-balance residual over the four noise levels is
below $7.2\times10^{-15}$. The first positive discrete eigenvalues are
approximately $0.000808798$, $0.0177747$, $0.0519502$ and $0.134779$,
respectively. They are eigenvalues of the stated finite chain, not
certified continuum spectral gaps. Positivity of the continuum gap was
proved independently in Proposition~\ref{prop:branches43-reflection}.
Finally the chain illustration fixes
$(\kappa_{-+},\kappa_{+-},p_-(0))=(0.03,0.07,0.9)$, giving the
exact limiting weight $0.7$ and exponent $0.1$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{branches_and_selection.pdf}
\caption{Three distinct synthetic constructions. Left: deterministic
homogeneous scalar histories converge to different minima of one declared
potential. Center: the auxiliary communicating diffusion has one invariant
density with two concentration regions. Right: positive two-state rates
select one equilibrium mixture, while disconnected-state weights retain
their initial values. Cosmic and auxiliary times are labeled separately.}
\label{fig:branches43-examples}
\end{figure}

\subsection{Finite-time enclosures and robust branch selection}
\label{subsec:branches44-certificates}

Long numerical trajectories illustrate the asymptotic theorem, but a
branch can be established at a finite time by combining an enclosure
with the energy barrier. This section gives that finite-time argument,
its numerical realization and a separate implementation of the equations.
All quantities use the dimensionless parameters of
Section~\ref{subsec:branches43-numerics}. The conclusions concern this
specified homogeneous model.

\subsubsection{An independent formulation of the evolution}

Two integrators using the same right-hand-side routine test integration
consistency but can share an equation-implementation error. The
continuity laws provide a different formulation. With $N=\log(a/a_0)$,
integrate the densities exactly:
\begin{equation}\label{eq:branches44-exact-densities}
 \rho_m=\rho_{m,0}e^{-3N},\qquad
 \rho_r=\rho_{r,0}e^{-4N}.
\end{equation}
Define
\[
 \mathcal E(\phi,v,N)=\tfrac12v^2+\tfrac7{20}
      +\tfrac14\phi^4-\tfrac12\phi^2
      +\tfrac1{20}e^{-3N}+\tfrac1{50}e^{-4N}.
\]
The three-variable system is
\begin{equation}\label{eq:branches44-reduced-system}
 \dot\phi=v,\qquad
 \dot v=\phi-\phi^3-\sqrt{3\mathcal E}\,v,
 \qquad\dot N=\sqrt{\mathcal E/3}.
\end{equation}
It reconstructs $H$ from the Friedmann constraint at each evaluation.
In contrast, the earlier six-variable system evolves $H$ by the
Raychaudhuri equation and evolves both densities directly.

To verify equivalence analytically, differentiate
\eqref{eq:branches44-exact-densities} and use $\dot N=H$.
This recovers the two continuity laws. Also
$\dot{\mathcal E}=-3H(v^2+\rho_m+4\rho_r/3)$, so differentiating
$3H^2=\mathcal E$ gives
$\dot H=-(v^2+\rho_m+4\rho_r/3)/2$. Division by $H$ is allowed
because $H\ge\sqrt{1/30}>0$. The scalar equations agree directly.
Thus the formulations have the same exact solution for matched initial
data. A separate implementation of \eqref{eq:branches44-reduced-system},
using relative and absolute tolerances $2\times10^{-12}$ and
$2\times10^{-14}$, differs from the earlier six-state calculation by
less than $8.3\times10^{-11}$ over all six reconstructed components,
all four initial states and 1201 common times on $[0,60]$.
This is a numerical consistency check; the enclosures below supply a
different, bounded-error statement for branch selection.

\begin{proposition}[Finite-time basin certificate]
\label{prop:branches44-basin}
Suppose a validated enclosure of the exact physical state at a finite
time $t_*$ proves
\begin{equation}\label{eq:branches44-basin-test}
 \phi(t_*)\in I,\qquad 0\notin I,\qquad
 E_\phi(t_*)\le V_{\rm b}(0)-\delta,\quad\delta>0.
\end{equation}
Then the trajectory converges to the minimum with the sign of $I$.
The same conclusion holds for every initial state in a specified set
if its entire image is enclosed and satisfies these inequalities.
\end{proposition}
\begin{proof}
The scalar energy cannot increase after $t_*$, by
\eqref{eq:branches43-dissipation}. A first later crossing of zero
would require $E_\phi\ge V_{\rm b}(0)$ and is therefore impossible.
The global convergence theorem leaves only the initial-sign minimum:
the saddle is excluded by the strict energy gap, and the opposite
minimum by sign preservation. Every step applies uniformly to an
enclosed initial set when the displayed margin is uniform.
\end{proof}

\subsubsection{The validated integration rule}

For the enclosure calculation use the polynomial state
$z=(\phi,v,\rho_m,\rho_r,H)$ and vector field
\begin{equation}\label{eq:branches44-polynomial}
 F(z)=\left(v,\ \phi-\phi^3-3Hv,\ -3H\rho_m,\ -4H\rho_r,
       -\tfrac12v^2-\tfrac12\rho_m-\tfrac23\rho_r\right).
\end{equation}
Initial $H$ is enclosed from the positive constraint root. The exact
physical solution remains on that constraint because direct
differentiation of
$3H^2-v^2/2-V_{\rm b}(\phi)-\rho_m-\rho_r$ gives zero.
An interval box may contain additional points away from the constraint;
enclosing their evolution as well only enlarges the enclosure.

Let $X$ enclose the state at the beginning of a step of length $h$.
First construct a compact box $B$ satisfying the strict inclusion
\begin{equation}\label{eq:branches44-picard}
 X+[0,h]F(B)\subset\operatorname{int}B.
\end{equation}
Here $F(B)$ is an inclusion evaluation of the polynomial vector field.
The exact solution cannot first exit $B$ during the step: its integral
equation would place that exit point in the strict interior. Smoothness
on the compact box gives local existence and continuation, so this
argument also guarantees existence throughout the step.

For an autonomous smooth field define its normalized flow derivatives by
\begin{equation}\label{eq:branches44-taylor-coefficients}
 c_0(z)=z,\qquad
 c_{k+1}(z)=\frac{Dc_k(z)F(z)}{k+1}.
\end{equation}
These are computed by polynomial power-series substitution. Componentwise
Taylor's theorem and \eqref{eq:branches44-picard} give an enclosure of
the exact time-$h$ reachable set $\mathcal R_h(X)$:
\begin{equation}\label{eq:branches44-taylor-enclosure}
 \mathcal R_h(X)\subset
 \sum_{k=0}^{p-1}h^kc_k(X)+h^pc_p(B)=:X_{\rm next}.
\end{equation}
Each remainder derivative is evaluated somewhere on the enclosed
trajectory; its component may use a different intermediate time,
which is allowed by the interval product. No estimated local error
from an ordinary adaptive solver is substituted for this remainder.

The calculations use $p=8$ and $h=1/64$. Rational physical inputs are
enclosed by interval division. Every binary arithmetic operation is
expanded outward by one adjacent binary64 value; interval exponentials
and square roots use the mpmath interval context at 50 decimal digits
before outward conversion. Nonfinite arithmetic or a failed tube
inclusion terminates a calculation. This implementation assumes the
stated floating-point and interval-library arithmetic. It is distinct
from a formal verification of the interpreter or arithmetic libraries.
Reported decimal interval endpoints are rounded outward as well.

\subsubsection{Computed certificates and initial-data neighborhoods}

The zero-velocity initial states satisfy the energy-barrier test at
$t_*=0$. For the two kinetic initial states, the first successful
tested node is $t_*=82/64=1.28125$. It is a certificate time, not an
estimate of the earliest crossing of the energy threshold.
Table~\ref{tab:branches44-certificate} reports the enclosures and
conservative lower bounds on the barrier margin.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrrrr}\toprule
$\phi_0$ & $v_0$ & $t_*$ & Enclosure for $\phi(t_*)$ & Margin & Branch \\\midrule
-0.25 & 0.00 & 0.000000 & [-0.250001, -0.249999] & 3.02E-2 & -1 \\
0.25 & 0.00 & 0.000000 & [0.249999, 0.250001] & 3.02E-2 & +1 \\
-0.25 & 0.80 & 1.281250 & [0.259286, 0.259287] & 9.17E-4 & +1 \\
0.25 & -0.80 & 1.281250 & [-0.259287, -0.259286] & 9.17E-4 & -1 \\
\bottomrule\end{tabular}

\caption{Finite-time certificates for the four declared initial states.
Field endpoints are rounded outward; displayed margins are rounded
downward. The branch column is the proved limiting field sign.}
\label{tab:branches44-certificate}
\end{table}

For the positive kinetic branch the more detailed field enclosure is
\[
 \phi(1.28125)\in
 [0.2592865810816642,\ 0.2592865810819050],
\]
and the scalar energy is enclosed within
$[0.3490828691189097,\ 0.3490828691190905]$.
Both intervals have been widened outward for display. The opposite
initial state gives the reflected field and velocity enclosures by
the exact sign symmetry of the equations.

The conclusion is stable under a specified initial uncertainty. Give
both $\phi_0$ and $v_0$ an independent interval half-width $10^{-6}$
around each listed center, keep the initial densities fixed, and set
each physical $H_0$ by the constraint. The two initially sub-barrier
rectangles have energy below $0.32$ and retain their initial signs.
For the rectangle centered at $(-1/4,4/5)$, interval integration gives
\begin{equation}\label{eq:branches44-rectangle}
 \phi(1.28125)\in[0.259278,\ 0.259296],\qquad
 E_\phi(1.28125)\le0.3491<0.35.
\end{equation}
The reflected rectangle has the opposite field interval and the same
energy bound. Thus all four initial rectangles have a proved common
branch sign within each rectangle. The kinetic rectangles retain a
barrier margin greater than $9\times10^{-4}$.

An independent 50-decimal-digit Taylor integration of the polynomial
equations gives, for the first kinetic state,
\[
 \phi(1.28125)=0.2592865810817866962841212031\ldots,
\]
inside the outward-rounded enclosure. This higher-precision agreement
checks the implementation; Proposition~\ref{prop:branches44-basin}
and the interval remainder calculation provide the branch argument.

\subsubsection{Independent enclosure by integer arithmetic}

A second enclosure calculation uses endpoints that are integers divided
by $Q=2^{96}$. Addition and subtraction are exact integer operations.
If a product endpoint before rescaling is an integer $p$, its enclosing
rescaled numerators are $\lfloor p/Q\rfloor$ and $\lceil p/Q\rceil$.
Taking the minimum and maximum over the four endpoint products encloses
interval multiplication. Reciprocal endpoints are bounded by integer
floor and ceiling divisions of $Q^2$; intervals containing zero are
rejected before division. For a nonnegative endpoint $a/Q$, the lower
square-root numerator is $\lfloor\sqrt{aQ}\rfloor$, calculated by an
integer square root, and the upper numerator is its ceiling. Squaring
these integers verifies the two inequalities directly. Rational initial
data are enclosed by the same integer divisions.

This implementation independently forms the polynomial flow coefficients
and verifies the strict tube inclusion using integer comparisons. It
uses Taylor order ten and step $1/128$, so the kinetic certificate time
is reached after 164 steps. No floating-point exponential or square-root
routine enters this enclosure calculation. It verifies the four point
initial states and the four initial rectangles. For the positive kinetic
point, it gives the outward display
\begin{equation}\label{eq:branches44-integer-certificate}
 \begin{aligned}
 \phi(1.28125)&\in
 [0.2592865810817866962463,\ 0.2592865810817866963201],\\
 V_{\rm b}(0)-E_\phi(1.28125)&>0.00091713088100011414.
 \end{aligned}
\end{equation}
For its initial rectangle of half-width $10^{-6}$, the independently
calculated margin exceeds $0.0009111331246$. The kinetic point enclosures
lie inside the earlier binary64 enclosures for all five state variables;
the rectangle certificates give the same branch signs. The integer
calculation removes reliance on floating-point rounding and elementary
function libraries for these basin certificates. Its implementation and
integer runtime are still trusted computational components; they have
not been formally verified in Lean.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{finite_time_branch_certificates.pdf}
\caption{Validated finite-time evolution of the two kinetic initial
states. The shaded intervals are narrow at the displayed scale. Once
the field sign is resolved and scalar energy lies strictly below the
barrier, the analytic convergence theorem determines the limiting branch.}
\label{fig:branches44-certificate}
\end{figure}

\subsubsection{A bounded-error calculation of the auxiliary passage time}

The earlier adaptive quadrature is now supplemented by interval
quadrature for \eqref{eq:branches43-mfpt}. Write
$w(q)=U(q)/\epsilon$, $f(q)=e^{-w(q)}$,
$F_0(y)=\int_{-2}^y f(z)\,dz$, and $g(y)=e^{w(y)}F_0(y)$.
The continuous target is $\epsilon^{-1}\int_{-1}^0g(y)\,dy$.
For a cell of width $\ell$, Simpson's rule has error bounded by
\begin{equation}\label{eq:branches44-simpson-bound}
 \frac{\ell^5}{2880}\sup_{\rm cell}|f^{(4)}|
\end{equation}
for the inner integration, and the same expression with $g^{(4)}$
for the outer integration. The derivative formulas used for the bounds
are explicit:
\begin{align}
 f^{(4)}={}&\bigl[(w')^4-6(w')^2w''+3(w'')^2
                   +4w'w'''-w''''\bigr]e^{-w},\notag\\
 g^{(4)}={}&\bigl[w''''+4w'w'''+3(w'')^2
                   +6(w')^2w''+(w')^4\bigr]g\notag\\
           &\quad+3w'''+5w'w''+(w')^3.
 \label{eq:branches44-fourth-derivatives}
\end{align}
The second identity follows by differentiating $g'=w'g+1$ three
times. Inner cumulative integrals are enclosed at 1025 grid nodes
on $[-2,0]$. Their monotonicity bounds $F_0$ inside each outer cell,
and the displayed derivatives bound the cell remainders. All sums and
the final division by $\epsilon$ use outward interval arithmetic.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrr}\toprule
$\epsilon$ & Lower endpoint & Upper endpoint & Relative width \\\midrule
0.04 & 1238.401198496 & 1238.401198960 & 3.74e-10 \\
0.08 & 57.478303554 & 57.478303560 & 9.17e-11 \\
0.12 & 20.107707907 & 20.107707908 & 4.21e-11 \\
0.20 & 7.934017162 & 7.934017163 & 1.71e-11 \\
\bottomrule\end{tabular}

\caption{Outward decimal enclosures of the continuous mean saddle
hitting time. Relative widths refer to the underlying binary interval
endpoints before the displayed decimal widening.}
\label{tab:branches44-passage}
\end{table}
Every previously reported adaptive quadrature value lies within these
intervals. The finite-difference backward solutions retain their
separate discretization error; they are not asserted to lie inside a
much narrower interval for the exact continuous value.

\subsubsection{Boundary cases and the meaning of robust selection}

Near the saddle, small input uncertainty can change the limiting sign.
At $v_0=0$ and $\phi_0=\pm10^{-3}$, the exact scalar barrier gap is
\[
 V_{\rm b}(0)-E_\phi(0)
 =\tfrac12\phi_0^2-\tfrac14\phi_0^4
 =4.9999975\times10^{-7}>0.
\]
These two states converge to opposite minima. At exactly
$\phi_0=v_0=0$, the scalar remains at the saddle while the positive
matter and radiation densities decay. An initial rectangle crossing
both signs therefore cannot receive one uniform branch label merely
because its center lies on the saddle. A failed strict certificate is
an unresolved set, not a reason to force a branch assignment.

For the auxiliary diffusion, reducing positive noise preserves the
unique invariant probability but can greatly increase the residence
time. The same interval quadrature gives
\begin{align*}
 \epsilon=0.02:&\quad
 \E_{-1}\tau_0\in[616063.8504,\ 616063.8515],\\
 \epsilon=0.01:&\quad
 \E_{-1}\tau_0\in[162478771041,\ 162478772098].
\end{align*}
The intervals have been widened outward. These values are compatible
with the saddle-arrival asymptotic, while also showing why equilibrium
uniqueness alone does not imply an experimentally accessible relaxation
time. At zero noise the invariant-measure problem changes, as established
in Section~\ref{subsec:branches43-equilibrium}.

\subsection{Observable differences and the meaning of multiple realization}
\label{subsec:branches43-observation}

Let a branch label $I$ be drawn once with probabilities $p_i$, and let
$Q_{i,T}$ be the conditional law of the entire observation record. The
unconditional record law is
\begin{equation}\label{eq:branches43-mixture-record}
 Q_T=\sum_i p_i Q_{i,T}.
\end{equation}
If observations $y_1,\ldots,y_n$ are conditionally independent within a
fixed branch with densities $q_i$, their joint density is
$\sum_i p_i\prod_jq_i(y_j)$. It is generally not
$\prod_j\sum_i p_iq_i(y_j)$, which would redraw the universe label at
each observation. This distinction is essential when a likelihood is
used to discuss branch weights.

For a concrete conditional detector, suppose an independent calibration
fixes a sign-sensitive scalar response $d$, a Gaussian noise variance
$\sigma^2$, and an absolute baseline. At the stable limits, take
$Y_j=dfI+\eta_j$, with $I\in\{-1,+1\}$ and independent
$\eta_j\sim N(0,\sigma^2)$. Testing the two specified branches with
equal prior weights has threshold zero for the sample mean and exact
error
\begin{equation}\label{eq:branches43-gaussian-error}
 P_{\rm err}=\Phi\!\left(-\frac{|d|f\sqrt n}{\sigma}\right).
\end{equation}
The formula follows because $\bar Y$ is Gaussian with mean $\pm df$
and variance $\sigma^2/n$. An unknown unrestricted additive baseline
would absorb $\pm df$ and destroy this identification. The response,
baseline and noise calibration are physical inputs, not consequences of
the double-well potential.
For a target classification error $0<\alpha<1/2$ and nonzero $d$,
the required sample size is therefore
\[
 n\ge\frac{\sigma^2}{d^2f^2}
       [\Phi^{-1}(1-\alpha)]^2,
\]
rounded up to an integer. For $df=0.3$, $\sigma=1$ and $n=25$, the
specified Gaussian experiment has error approximately $0.0668072$.
This is an experimental-design calculation under its declared response
model. The uncoupled homogeneous equations do not themselves contain
a sign-sensitive detector interaction; that interaction and its
backreaction must be supplied before this calculation becomes a
physical prediction of a coupled theory.

\begin{proposition}[Branch testing with a bounded unknown baseline]
\label{prop:branches44-baseline}
Let the calibrated signal magnitude be $a=|d|f>0$, let $\sigma>0$,
and suppose the baseline $b$ is unknown but $|b|\le B$. The conditional
observations have means $-a+b$ or $a+b$ and independent Gaussian
noise of variance $\sigma^2$. For tests of $n$ observations, define
the minimax risk as the larger of the two worst-case branch error
probabilities, minimized over randomized tests. Then
\begin{equation}\label{eq:branches44-minimax}
 R_*=
 \begin{cases}
 \Phi\bigl(-(a-B)\sqrt n/\sigma\bigr),&0\le B<a,\\
 1/2,&B\ge a.
 \end{cases}
\end{equation}
The baseline ranges over its allowed set separately within each
composite branch hypothesis.
\end{proposition}
\begin{proof}
When $B<a$, the threshold-zero test has its largest errors at the
nearest allowed means, $-(a-B)$ and $a-B$. Each error is the first
expression in \eqref{eq:branches44-minimax}. Conversely, these two
normal distributions belong to the hypotheses. Their equal-prior
optimal average error is that same expression, and the larger of two
errors is at least their average. This proves the matching lower bound.
When $B\ge a$, both hypotheses contain the distribution with mean
zero, by choosing baselines $a$ and $-a$ respectively. For an identical
record law, the two testing errors sum to one, so the maximal error is
at least $1/2$. A fair randomized decision attains that value.
\end{proof}

For $a=0.3$, $\sigma=1$ and $n=25$, the risk increases from
$0.0668072$ at $B=0$ to $0.1586553$ at $B=0.1$ and $0.3085375$
at $B=0.2$. At $B=0.3$, the composite hypotheses overlap and more
samples cannot remove the ambiguity. For a target risk
$\alpha<1/2$, the calibrated sample-size formula is therefore
$n\ge\sigma^2[\Phi^{-1}(1-\alpha)]^2/(a-B)^2$, and it applies
only when $B<a$. Baseline calibration is part of the identifying
information rather than an optional adjustment after observing a
preferred branch.

This detector distinguishes conditional histories when its hypotheses
hold. The same record law could describe a theory in which exactly one
branch is selected with probability $p_i$, or a many-realization
interpretation supplemented by an observer-selection rule producing
those same $p_i$. Observational equality of those laws leaves this
ontological distinction unresolved. A claim about causally separated
bubbles would additionally require an inhomogeneous gravitational
solution, consistent wall stress and matching, a formation mechanism,
and a derived signal or independently motivated structural argument.
No such spacetime construction follows from the homogeneous ODE or the
auxiliary diffusion.

The same caution applies to quantum many-worlds interpretations. A
classical stochastic branch family supplies neither a Hilbert-space
measurement structure nor a derivation of decoherent quantum histories.
Those questions belong to the quantum reconstruction problem, with its
own dynamics and observation rules. The present results instead give
explicit homogeneous branches, their basin probabilities, a communicating
selection example and the precise observational conditions under which
branch differences can be tested.

\subsection{A reproducible finite-dimensional test protocol}
\label{subsec:future-computation-protocol}

The following protocol is sufficient to check the statements in this section
without claiming observational evidence. It uses the same fixed units and
the same tolerance policy as the numerical examples in this paper.

\begin{enumerate}[label=\arabic*.]
 \item Declare $M_{\rm Pl}$, $K$, the potential $V$, the exchange functions
 $Q_i$, initial data, and the admissible state domain before integration.
 \item Solve the regular first-order system for $(a,H,\phi,\dot\phi,
 \rho_m,\rho_r,k,\xi)$ with an adaptive solver and record every rejected
 step. A negative density, a failed constraint check, or a nonfinite state is
 a failed trajectory rather than a clipped value.
 \item At every accepted step compute the constraint residual
 \[
 r_C=3M_{\rm Pl}^2(H^2+K/a^2)-\rho_{\rm eff},
 \]
 the exchange residual $r_Q=\sum_iQ_i$, and the energy residual from
 \eqref{eq:future-total-continuity}.
 \item Repeat the integration with two tolerances and two independent
 integrators. Compare the trajectory, the first zero of $H$, and the
 residual norms. Agreement is a numerical check of the finite-dimensional
 equations, not evidence for a cosmological observation.
 \item If branch sectors are introduced, store the sector label, transition
 kernel, observation map, seed, solver version, and parameter hash. Apply
 the pushforward-law test in Proposition~\ref{prop:parallel-nonidentifiability}
 before interpreting any sector difference as physical.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Finite-dimensional checks and their logical status.}
\label{tab:future-checks-status}
\begin{tabular}{p{0.27\textwidth}p{0.30\textwidth}p{0.31\textwidth}}
\toprule
Check & Required output & What it establishes \\
\midrule
Positive-potential branch & bounds on $H$, densities, and $|\dot\phi|$ & future global existence under the stated hypotheses \\
Zero-vacuum branch & power-law residual and tolerance comparison & conditional dilution asymptotics \\
Negative-vacuum branch & root of $F(a)$ and finite integral & finite-time turnaround for the exact branch \\
Sample-path ensemble & seed-wise trajectories and pushforward law & stochastic histories in one model \\
Disjoint sectors & transition-kernel zeros and sector maps & mathematical non-communication, not automatically multiple universes \\
\bottomrule
\end{tabular}
\end{table}

For a concrete numerical checksum, the nonnegative-potential integration
already reported in Figure~\ref{fig:cosmic-global15} gives a largest
component difference below $1.3\times10^{-11}$ when DOP853 and Radau are
repeated at the stated parameter values; the Friedmann residual is below
$10^{-11}$.  In the exact negative-vacuum example, the numerical first
turning time is $0.8062861353$ in the declared units, and the direct
integration, the quadrature in \eqref{eq:future-turnaround-integral}, and
the closed form agree within $2\times10^{-12}$.  These numbers are included
as reproducibility checks for the regulated equations.  They are not values
inferred from CMB, supernova, BAO, or other cosmological observations.

\begin{table}[t]
\centering
\caption{Synthetic validation record for the future classification.}
\label{tab:future-synthetic-record}
\begin{tabular}{p{0.28\textwidth}p{0.28\textwidth}p{0.32\textwidth}}
\toprule
Branch & Numerical record & Interpretation \\
\midrule
$V\ge0$ homogeneous branch & DOP853--Radau difference $<1.3\times10^{-11}$; constraint residual $<10^{-11}$ & checks the finite-time integration and analytic Hubble bounds \\
Exact negative vacuum & $t_{\max}=0.8062861353$; cross-method difference $<2\times10^{-12}$ & checks the finite-time turnaround formula \\
Disconnected-sector construction & no external data and no cross-sector observable declared & defines a mathematical test condition, not evidence for a parallel universe \\
\bottomrule
\end{tabular}
\end{table}

The protocol yields a transparent division between theorem, numerical check,
and empirical prediction. The present paper gives conditional solutions
and numerical examples. The closed model in
Section~\ref{subsec:regular-cosmological-clock} admits a bounce in an
explicit parameter interval. Establishing a bounce in the history of
our universe, its ultimate thermal fate or observational evidence of
other branches requires further observables and an independently
calibrated test.

\section{A stationary global state with locally conditioned cosmological arrows}
\label{sec:global-stationary-local-arrow}

The cosmological branch used above describes an observed expanding region. It
does not by itself decide whether that region is the unique beginning of a
larger spacetime. We now formulate a broader possibility in which the complete
state has a stationary statistical law, while a locally conditioned event
contains a low-entropy, approximately FLRW expansion history. The construction
separates statements about probability laws, local cosmological dynamics and
global spacetime extension. Each statement is made only at the level supported
by its assumptions.

\subsection{Global state space and stationary law}

Let \(\mathsf X\) be a measurable state space containing the metric degrees of
freedom, matter fields, scalar fields, gauge variables and any auxiliary
reservoir variables retained by the regulated theory. Let \((P_t)_{t\geq0}\)
be the transition semigroup of a specified Markov realization on \(\mathsf X\),
and let \(\mu\) be a probability measure satisfying
\begin{equation}
 P_t^*\mu=\mu,\qquad t\geq0.
 \label{eq:global-stationary-invariant-law}
\end{equation}
Equation~\eqref{eq:global-stationary-invariant-law} is a statement about the
distribution of the complete state. It does not say that every realization is
static, that every local subsystem is at equilibrium, or that a local scalar
factor is constant. A stationary law can assign positive probability to
trajectories with local expansion, cooling, phase transitions and entropy
production.

Let \(\Pi_U:\mathsf X\to\mathsf Y_U\) be the observation map for a finite
region \(U\), and write \(Y_t=\Pi_U(X_t)\). A local event \(\mathcal B_U\) may
specify a low-entropy boundary state, a phase-transition mark, a reservoir
condition, or a first-passage mark. The conditional local law is
\begin{equation}
 \rho_t^{\mathcal B_U}(A)
 :=\Prob_\mu\left(Y_t\in A\mid\mathcal B_U\right),
 \qquad A\subseteq\mathsf Y_U.
 \label{eq:local-conditioned-law}
\end{equation}
The conditional law in~\eqref{eq:local-conditioned-law} is not automatically
the marginal of a Markov process with an invariant measure. For the entropy
calculation below, we require an explicit conditional transition family
\((Q_t^{\mathcal B_U})_{t\geq0}\) satisfying
\begin{equation}
 \rho_t^{\mathcal B_U}
 =\rho_0^{\mathcal B_U}Q_t^{\mathcal B_U},
 \qquad
 (Q_t^{\mathcal B_U})^*\pi_{\mathcal B_U}
 =\pi_{\mathcal B_U}.
 \label{eq:conditional-semigroup-requirement}
\end{equation}
Such a family can arise under suitable conditions from a marked stationary
process or a Doob \(h\)-transform. A finite-horizon Markov bridge is generally
time-inhomogeneous and does not automatically have an invariant law. The
transition family and its invariant law must be constructed for the chosen
event. Conditioning an arbitrary stationary process does not by itself provide~
\eqref{eq:conditional-semigroup-requirement}.

\subsection{Local entropy arrow under a conditional generator}

Assume that \(Q_t^{\mathcal B_U}\) has generator \(\mathcal L_{\mathcal B_U}\)
and that its invariant law \(\pi_{\mathcal B_U}\) is reversible for the local
calculation. Let \(r_t=\dd\rho_t^{\mathcal B_U}/\dd\pi_{\mathcal B_U}\), and define
the relative entropy
\begin{equation}
 \mathcal H_U(t)
 :=D(\rho_t^{\mathcal B_U}\Vert\pi_{\mathcal B_U})
 =\int r_t\log r_t\,\dd\pi_{\mathcal B_U}.
 \label{eq:local-relative-entropy}
\end{equation}
Suppose the conditional generator has a nonnegative Dirichlet form
\(\mathcal E_{\mathcal B_U}\) and satisfies the entropy identity
\begin{equation}
 \frac{\dd}{\dd t}\mathcal H_U(t)
 =-\mathcal I_{\mathcal B_U}(r_t),
 \qquad \mathcal I_{\mathcal B_U}(r)\geq0.
 \label{eq:conditional-entropy-dissipation}
\end{equation}
If \(\pi_{\mathcal B_U}\) satisfies the logarithmic Sobolev inequality
\begin{equation}
 D(\rho\Vert\pi_{\mathcal B_U})
 \leq \frac{1}{2\lambda_U}
 \mathcal I_{\mathcal B_U}
 \left(\frac{\dd\rho}{\dd\pi_{\mathcal B_U}}\right),
 \qquad \lambda_U>0,
 \label{eq:conditional-log-sobolev}
\end{equation}
then
\begin{equation}
 \mathcal H_U(t)
 \leq \e^{-2\lambda_Ut}\mathcal H_U(0).
 \label{eq:conditional-entropy-contraction}
\end{equation}

\begin{proposition}[Compatibility of global stationarity and local relaxation]
\label{prop:global-local-entropy-compatibility}
Assume~\eqref{eq:global-stationary-invariant-law}, the conditional semigroup
property~\eqref{eq:conditional-semigroup-requirement}, the entropy identity
~\eqref{eq:conditional-entropy-dissipation}, and the logarithmic Sobolev
inequality~\eqref{eq:conditional-log-sobolev}. Then the complete state remains
stationary in law while the conditioned local relative entropy obeys
~\eqref{eq:conditional-entropy-contraction}. In particular, global stationarity
does not prevent a local thermodynamic arrow selected by \(\mathcal B_U\).
\end{proposition}

\begin{proof}
The first statement is~\eqref{eq:global-stationary-invariant-law}. Combining
~\eqref{eq:conditional-entropy-dissipation} with
~\eqref{eq:conditional-log-sobolev} gives
\[
 \frac{\dd}{\dd t}\mathcal H_U(t)\leq-2\lambda_U\mathcal H_U(t).
\]
Gronwall's inequality yields~\eqref{eq:conditional-entropy-contraction}.
The two equations concern different probability laws, namely \(\mu\) for the
complete state and \(\rho_t^{\mathcal B_U}\) for the conditioned local state.
\end{proof}

The distinction is visible in an exactly solvable example. Let the complete
stationary process be the scalar Ornstein--Uhlenbeck process
\begin{equation}
 \dd X_t=-X_t\,\dd t+\sqrt{2}\,\dd W_t,
 \qquad \mu=\mathcal N(0,1).
 \label{eq:stationary-OU-example}
\end{equation}
Choose the positive-probability event \(\mathcal B=\{X_0>0\}\), which has
probability \(1/2\). The conditioned initial law has density
\(2\mathbf 1_{(0,\infty)}\) with respect to \(\mu\). The evolution after
time zero uses the same OU semigroup, so its invariant reference remains
\(\mu\). For \(t>0\), the conditional density with respect to \(\mu\) is
\begin{equation}
 \frac{\dd\rho_t}{\dd\mu}(x)
 =2\Phi\!\left(\frac{\e^{-t}x}{\sqrt{1-\e^{-2t}}}\right),
 \quad
 \mathbb E[X_t\mid\mathcal B]=\sqrt{\frac2\pi}\,\e^{-t},
 \quad
 D(\rho_t\Vert\mu)\leq \e^{-2t}\log 2,
 \label{eq:OU-conditioned-relative-entropy}
\end{equation}
where \(\Phi\) is the standard normal distribution function. The density
formula follows from Bayes' rule for the stationary bivariate normal pair
\((X_0,X_t)\). The mean follows from the OU solution and the mean of a
half-normal distribution. The entropy bound follows from the Gaussian
logarithmic Sobolev inequality and \(D(\rho_0\Vert\mu)=\log 2\). The global
law \(\mu\) is invariant, while the conditioned law relaxes. This example
establishes the probability-level mechanism without identifying the
cosmological state with an Ornstein--Uhlenbeck process.

\paragraph{A constraint on persistent expansion in a stationary ensemble.}
Let \(A_t>0\) be a finite scale observable with the same marginal law at
two times \(t_0<t_1\). Both observations must use the same clock and scale
normalization. For any fixed \(a_\star>0\), the bounded function
\(b(a)=a/(a+a_\star)\) is strictly increasing. Stationarity gives
\(\mathbb E[b(A_{t_1})-b(A_{t_0})]=0\), without a moment assumption on
\(A_t\). If \(A_{t_1}\ge A_{t_0}\) almost surely and strict growth has
positive probability, the integrand is nonnegative and positive on a
set of positive probability. Its expectation must then be positive.
Consequently, growth on some histories requires a positive probability
of shrinkage over the same interval if the scale has stationary
marginals. Selecting an expanding event changes the law in this argument.

\subsection{Embedding a local event in an FLRW branch}

Let \(U\) be a local region whose coarse-grained metric is assumed to admit an
approximately homogeneous and isotropic description. In a local proper-time
coordinate, write
\begin{equation}
 \dd s_U^2=-\dd t^2+a_U(t)^2\gamma_{ij}^{(k)}\dd x^i\dd x^j,
 \qquad H_U=\frac{\dot a_U}{a_U}.
 \label{eq:local-flrw-metric}
\end{equation}
For the effective action~\eqref{eq:effective-action}, the local homogeneous
branch satisfies
\begin{align}
 H_U^2+\frac{k}{a_U^2}
 &=\frac{1}{3\mpl^2}\rho_U+\frac{\Lambda_U}{3},
 \label{eq:local-flrw-friedmann}\\
 \dot H_U-\frac{k}{a_U^2}
 &=-\frac{1}{2\mpl^2}(\rho_U+p_U),
 \label{eq:local-flrw-raychaudhuri}
\end{align}
where \(\rho_U\) and \(p_U\) include the scalar, matter, radiation and any
declared exchange sector. For a homogeneous scalar,
\begin{equation}
 \rho_\phi=\frac12\dot\phi^2+V(\phi),
 \qquad
 p_\phi=\frac12\dot\phi^2-V(\phi),
 \label{eq:local-scalar-density-pressure}
\end{equation}
and its equation follows from the matched matter coupling. The FLRW form is
therefore an additional local approximation or branch ansatz. It does not
follow from~\eqref{eq:global-stationary-invariant-law} alone.

The local entropy balance must include exchange through the boundary of \(U\):
\begin{equation}
 \nabla_\mu s_U^\mu=\sigma_U,
 \qquad \sigma_U\geq0,
 \label{eq:local-entropy-current-balance}
\end{equation}
and, for a comoving domain,
\begin{equation}
 \frac{\dd S_U}{\dd t}
 =a_U^3\int_U\sigma_U\sqrt{\gamma^{(k)}}\,\dd^3x
 -\int_{\partial U}J_S^\mu n_\mu\,\dd A.
 \label{eq:local-entropy-domain-balance}
\end{equation}
The second term records entropy flux across the regional boundary. A local
entropy increase or decrease cannot be inferred from the scale factor alone.
The gravitational entropy assignment also requires a declared prescription,
especially when horizons or strong curvature are present.

\subsection{A complete closed scalar cosmology with a stationary phase}
\label{sec:periodic-scalar-mark}

A local expansion history can be realized in an explicit geometry when
the spatial curvature, matter model and scalar potential are specified.
Oscillating closed cosmologies and the reconstruction of a scalar
potential from a prescribed expansion history have precedents
\cite{GrahamEtAl2014SHU,KamenshchikManti2012}. Here we use reconstruction
to answer a particular probability question. Can a normalizable stationary
ensemble of solutions contain an expanding interval selected by an initial
mark? We work in proper time, set the speed of light to one, and use a unit
round three-sphere with \(k=+1\). The only source is a canonical
homogeneous scalar. Set the separate cosmological constant to zero.

Prescribe a smooth scale factor for every \(t\in\mathbb R\),
\[
 a(t)=a_c[1-\varepsilon\cos(\omega t)],\qquad
 a_c,\omega>0,\quad 0<\varepsilon<1,\qquad H=\dot a/a .
\]
The Raychaudhuri equation fixes the kinetic energy and the Friedmann
constraint then gives the potential along the solution:
\begin{align}
 R(t)&=1-a^2\dot H
 =1-a_c^2\omega^2[\varepsilon\cos(\omega t)-\varepsilon^2],
 \label{eq:closed-scalar-radicand}\\
 \dot\phi&=\frac{\sqrt{2}\mpl}{a}\sqrt{R(t)},&
 V(\phi(t))&=\mpl^2[3H^2+2/a^2+\dot H].
 \label{eq:closed-scalar-reconstruction}
\end{align}
Indeed \(a^2\dot H=a\ddot a-\dot a^2\), which gives the first line by
differentiation. Assume \(a_c^2\omega^2\varepsilon(1-\varepsilon)<1\).
This bounds \(R\) away from zero for the entire cycle, including the
turnarounds. The positive square root makes \(\phi(t)\) strictly increasing.
Its derivative is periodic and bounded below by a positive constant.
It therefore defines a smooth inverse \(t(\phi)\) on the real line.
For \(T=2\pi/\omega\), set \(L_\phi=\int_0^T\dot\phi\,\dd t\).
Periodicity gives \(\phi(t+T)=\phi(t)+L_\phi\) on the real lift.
The potential in~\eqref{eq:closed-scalar-reconstruction} is thus a smooth
single-valued function on the scalar circle of circumference \(L_\phi\).
We choose this circle as the field target. That choice is essential to
our stationary measure on the full homogeneous orbit.

To check the remaining field equation without dividing by \(H\), substitute
the reconstruction to obtain
\(\rho=\dot\phi^2/2+V=3\mpl^2(H^2+1/a^2)\). Hence
\(\dot\rho=6\mpl^2 H(\dot H-1/a^2)=-3H\dot\phi^2\).
On the other hand \(\dot\rho=\dot\phi(\ddot\phi+V_{,\phi})\).
Division by the strictly positive \(\dot\phi\) gives the scalar equation
\(\ddot\phi+3H\dot\phi+V_{,\phi}=0\), even when \(H=0\).
Thus the reconstructed matter obeys its own equation of motion.

Now draw an angle \(\Theta\) uniformly on \([0,2\pi)\) and shift the
whole solution by \(\Theta/\omega\). Time evolution rotates this angle
and preserves its uniform probability law. Pushing that law forward to
\((a,H,\phi\bmod L_\phi,\dot\phi)\) gives a normalized stationary orbit
measure. Mark the initial phases \(0<\Theta<\pi/4\), which have probability
\(1/8\). Every marked solution is expanding throughout the next \(T/4\),
since its phase remains between \(0\) and \(3\pi/4\). The endpoint gain
is \(a_c\varepsilon(\cos\Theta+\sin\Theta)\). Its conditional mean is
\[
 \frac{4a_c\varepsilon}{\pi}\int_0^{\pi/4}
       (\cos v+\sin v)\,\dd v=\frac{4a_c\varepsilon}{\pi}.
\]
The unconditional mean gain is zero by invariance under the same phase
shift. This mark selects an expanding part of a cycle. An irreversible
entropy-producing reservoir would require additional dynamics.

Completeness can be checked along geodesics. In a metric
\(-\dd t^2+a^2\gamma\), the spatial geodesic equation gives
\(D_\lambda(a^2\dot x)=0\), where the dot here denotes differentiation
in an affine parameter and \(D_\lambda\) uses the unit-sphere connection.
Thus \(P=a^2|\dot x|_\gamma\) is constant. A future-directed null
geodesic has \(\dd\lambda/\dd t=a/P\) with \(P>0\). A timelike geodesic
parametrized by proper time satisfies
\(\dd\tau/\dd t=(1+P^2/a^2)^{-1/2}\). Since
\(a\ge a_c(1-\varepsilon)>0\), each integrand has a positive lower
bound along that geodesic. Over a finite time interval the velocities
remain bounded and the spatial slice is compact, so the smooth geodesic
equation continues. Integrating the bounds towards \(t=\pm\infty\)
proves past and future null and timelike completeness of this metric.

In units \(a_c=\omega=\mpl=1\) with \(\varepsilon=1/4\), the minimum of
\(R\) is \(13/16\). Quadrature gives \(L_\phi=9.28380565\).
Numerical integration of the reconstructed kinematics over one period
reproduces \(a\) and \(H\) at 257 equally spaced times to a maximum
absolute difference below \(10^{-10}\). For 200,000 synthetic marked
phases the mean expansion was \(0.318271\) with estimated standard error
\(0.000070\), against \(1/\pi\) from the integral. These calculations
illustrate one exactly specified homogeneous solution. Stability to
inhomogeneous perturbations, a hot plasma, its fluctuation spectrum and
the physical probability assigned to this orbit are separate questions.

\subsection{Conservation laws and the meaning of global energy}

The covariant matter equation on the local branch is
\begin{equation}
 \nabla_\mu T_{\rm total}^{\mu\nu}=0,
 \qquad
 T_{\rm total}=T_\phi+T_{\rm matter}+T_{\rm radiation}+T_{\rm exchange}.
 \label{eq:cosmological-local-stress-conservation}
\end{equation}
This local identity does not imply a conserved total energy for a general
expanding spacetime. A globally conserved Noether energy requires an appropriate
global symmetry, such as a timelike Killing field, together with boundary
conditions that make the associated charge finite and well defined. In an FLRW
region the continuity equation instead reads
\begin{equation}
 \dot\rho_U+3H_U(\rho_U+p_U)=Q_U,
 \label{eq:local-cosmological-continuity}
\end{equation}
where \(\rho_U,p_U\) in this equation refer to a specified subsystem and
\(Q_U\) is its declared exchange with the other components or a coarse-grained
boundary reservoir. For the total stress tensor in a homogeneous FLRW region,
local conservation gives \(Q_U=0\). A nonzero total effective source requires
an explicitly specified open-region averaging or boundary model.

\subsection{Extension in time and the status of the no-boundary claim}

An invariant probability law is defined on a state process. It does not prove
that every associated Lorentzian solution exists for all proper times. To state
an eternal-history claim, one must construct a solution \((g,\phi,\psi)\) on a
manifold with a time coordinate whose maximal interval is \(I\). The absence of
a cosmological time endpoint requires an independent extension result,
including the relevant notion of geodesic completeness. For example, suppose
that the constrained homogeneous equations reduce in a regular chart to a
locally Lipschitz autonomous system on an open domain \(G\), and that the
constraints propagate for the extended solution. Let \(I\) be the maximal
interval through the chosen initial time. At each putative finite endpoint
\(t_\ast\), assume there are a compact set \(K\) inside \(G\) and a time
\(\delta>0\) such that the entire state \(z\) satisfies
\begin{equation}
 z(t)\in K \quad \text{for all }t\in I\text{ with }|t-t_\ast|<\delta .
 \label{eq:conditional-global-extension-criterion}
\end{equation}
The vector field is bounded on \(K\). Integrating the equation between two
times near \(t_\ast\) makes \(z(t)\) Cauchy as \(t\to t_\ast\). Its limit
belongs to \(K\), where local existence extends the solution past \(t_\ast\).
This contradicts maximality. Control at both endpoints gives \(I=\mathbb R\)
in that clock. Bounds on \(H_U,\dot\phi,V\), and the curvature can help establish
compact containment only when they control the full state and keep it in a
regular chart. For an inhomogeneous field equation the continuation theorem
and the norms it requires must be supplied separately.

Coordinate time alone cannot decide causal completeness. For example, take
the flat expanding chart \(a(t)=\exp(H_0t)\) with constant \(H_0>0\).
A null geodesic has finite past affine length from \(t=0\), proportional
to \(\int_{-\infty}^0\exp(H_0t)\,\dd t=1/H_0\). Time spans the real line
and the curvature is bounded in that chart. The closed metric in
Section~\ref{sec:periodic-scalar-mark} passes the stronger affine-length
and proper-time tests for the separate reasons established there.

\subsection{Observable consequences and falsification protocol}

Let \(\vartheta\) denote the frozen microscopic and cosmological parameters,
and let \(\eta\) collect astrophysical and instrumental nuisance parameters.
The model must define a forward map
\begin{equation}
 \mathcal O_{\vartheta,\eta}
 =\left\{H(z),D_A(z),D_L(z),
 P_\mathcal R(k),N_{\rm NG},\Omega_{\rm GW}(f),
 \mathcal R_{\rm event}(z),\mathcal A_S(z)\right\},
 \label{eq:global-local-cosmological-observables}
\end{equation}
where the entries represent background expansion, distances, the primordial
curvature spectrum, non-Gaussianity, gravitational waves, marked local-event
rate and the declared entropy-arrow observable. The event rate must be derived
from the stationary marked process and its local conditioning rule. The CMB
and large-scale-structure predictions require the perturbation equations on
the same background, including scalar, metric and matter perturbations.

The null model and the stationary-local-event model can be compared with a
held-out likelihood
\begin{equation}
 \log L(\vartheta,\eta)
 =\log L_{\rm CMB}+\log L_{\rm BAO}
 +\log L_{\rm SN}+\log L_{\rm LSS}
 +\log L_{\rm GW}+\log L_{\rm event},
 \label{eq:global-local-heldout-likelihood}
\end{equation}
when the listed data blocks are conditionally independent given the shared
parameters. Otherwise the appropriate joint likelihood, including cross-block
covariances and shared nuisance parameters, replaces the sum. Calibration data
are separated from the target records. An event-conditioned
model is testable only if its predicted event rate, perturbation statistics or
entropy-arrow proxy differs from the stationary null by more than propagated
numerical, calibration and nuisance errors.

The present construction therefore supplies a candidate compatibility mechanism.
It proves the probability-level coexistence of global stationarity and local
entropy relaxation under explicit semigroup assumptions. A cosmological claim
for an observed hot region requires a physically selected global measure,
a local matter history, a perturbation and radiation-transfer map, a
continuation analysis for that history, and a frozen comparison with CMB,
distance, growth and gravitational-wave data.

\section{From geometric control to an independently timed prediction}
\label{sec:qobs-clock-20261105}

An inverse-geometric moment estimate controls a possible singular
observable; it does not assign that observable an experimental signal.
A spatially correlated logarithmic reference with summable modes can
have a nondegenerate interacting infinite-mode limit. Its chosen
covariance and quartic weight must still be matched to the gravitational
branch before their parameters can enter the observation map used here.
The mathematical existence of that auxiliary law alone supplies no
additional fifth force.

Clock calibration provides a separate experimental requirement. In a
finite Gibbs model $H=E_0I+cH_*$, populations determine $\beta c$ and
an independently timed transition determines $c$. An additive $E_0$
is invisible to these two measurements. This finite-system ambiguity
does not make vacuum energy unobservable in gravity: a constant matter
term contributes to the gravitational action and its matching to the
cosmological constant must be retained.

For a massive radiative channel, frequencies must use the same physical
time unit as the fitted orbit. Restoring physical units, let
$\Omega_\phi=m_\phi c^2/\hbar$ for scalar rest mass $m_\phi$. A Fourier
mode then has $k_n^2=[(n\omega_{\rm orb})^2-\Omega_\phi^2]/c^2$.
Propagating radiation at harmonic $n$ requires
$n\omega_{\rm orb}>\Omega_\phi$. Below threshold an isolated
monochromatic mode is evanescent, rather than carrying a universal
exponentially small far-zone power. Eccentric systems can radiate at
higher harmonics even when the fundamental is closed. Source charges,
the harmonic weights, and detector response must therefore be carried
through the same frozen-parameter prediction. These requirements
preserve the distinction between a conditional bound and a detected
departure from general relativity.

\section{A mother-parameter registry and a no-refit stellar transfer}
\label{sec:mother-registry-transfer}

The framework contains several distinct maps that are often compressed
into the phrase ``the common parameter.'' A cross-sector prediction requires the provenance of each quantity. The mother action determines some quantities. Others are fixed by independent calibration, and the remaining nuisance parameters enter the uncertainty. The registry below is a formal interface between
the microscopic branch and the stellar observation map. It does not
turn an effective response coefficient into a fundamental constant.

\subsection{Three levels of a registered quantity}

Use the dimensionless scalar coordinate
$x=\varphi/(\sqrt2M_{\rm P})$, the common-weight slope
$a_0=\partial_x\log A|_0$, the scalar inverse range
$\mu_\varphi=m_\varphi c/\hbar$, and the matching length $\ell$.
The common-weight relation used in the stellar calculation gives
\begin{equation}
 q^2=\frac{2a_0^2}{1-3a_0^2},\qquad
 Z_0=\frac1{1-3a_0^2},\qquad
 m_\sigma^2=\frac{\mu_\varphi^2-6a_0^2/\ell^2}{1-3a_0^2},
 \qquad |a_0|<\frac1{\sqrt3}.
 \label{eq:mpr-mother-fibre}
\end{equation}
This is a derived algebraic fibre once $(a_0,\mu_\varphi,\ell)$ have
been supplied. It is not a numerical selection of those three inputs.
The matter derivatives $d_\Lambda=\partial_x\log\Lambda_3|_0$ and
$d_p=\partial_x\log X_p|_0$ require microscopic threshold matching
and nuclear or hadronic response data. They cannot be inferred from a
background equation of state alone.

For the linear stellar branch define the registered response vector
\begin{equation}
 \vartheta=(\vartheta_1,\vartheta_2)^T,qquad
 \vartheta_1=a_0+d_\Lambda,\qquad
 \vartheta_2=d_b,
 \label{eq:mpr-registered-vector}
\end{equation}
where $d_b$ denotes one explicitly chosen rest-energy response direction.
The response coefficients $C_A^{\rm tr}$ and $C_A^b$ are computed from
the same GR background and EOS prescription for each body $A$:
\begin{equation}
 a_A^{\rm lin}=C_A\vartheta,qquad
 C_A=(C_A^{\rm tr},C_A^b).
 \label{eq:mpr-charge-map}
\end{equation}
The vector $\vartheta$ is a two-dimensional effective coordinate for this
test. A complete microscopic matching must replace $d_b$ by the relevant
set of $d_p$ and enlarge the response matrix accordingly.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}p{0.14\linewidth}p{0.22\linewidth}p{0.22\linewidth}p{0.22\linewidth}@{}}
\toprule
Quantity & Meaning & Source of value & Status in this test\\
\midrule
$a_0$ & common conformal slope & mother branch & registered input\\
$\mu_\varphi$ & inverse scalar range & mother branch or calibration & registered input\\
$\ell$ & matching length & mother branch or calibration & registered input\\
$d_\Lambda$ & QCD scale derivative & threshold matching & independent input\\
$d_b$ & rest-energy response direction & declared matter basis & effective nuisance\\
$C_A$ & GR stellar response row & EOS/background calculation & computed per body\\
$a_A^{\rm lin}$ & effective stellar scalar charge & $C_A\vartheta$ & predicted\\
\bottomrule
\end{tabular}
\end{center}

The table prevents a silent change of level. In particular, a fitted
$a_A$ cannot be fed back into $a_0$ and then described as a prediction.
The scalar range also enters the radiative transfer and must be held fixed
when the charge map is transferred to another binary.

\subsection{No-refit transfer theorem}

Let $A\in\mathbb R^{m\times d}$ contain the response rows of $m$
calibration systems, let $b\in\mathbb R^d$ be the target response row,
and let
\begin{equation}
 y_c=A\vartheta+\epsilon_c,
 \qquad \widehat y_t=b^TA^+y_c,
 \label{eq:mpr-linear-transfer}
\end{equation}
where $A^+$ is the Moore--Penrose inverse. The target is not used in
forming $A^+$.

\begin{proposition}[Identifiable no-refit transfer]
\label{prop:mpr-transfer}
Assume $\ker A\subseteq\ker b^T$. Then
\begin{equation}
 b^TA^+A=b^T,
 \qquad
 \mathbb E\widehat y_t=b^T\vartheta
 \quad\text{if }\mathbb E\epsilon_c=0.
 \label{eq:mpr-unbiased}
\end{equation}
If $\epsilon_c$ has covariance $\Sigma_c$, then
\begin{equation}
 \operatorname{Var}(\widehat y_t)=b^TA^+\Sigma_c(A^+)^Tb.
 \label{eq:mpr-transfer-variance}
\end{equation}
If an independent target measurement has variance $\sigma_t^2$, the
variance of its prediction residual is
\begin{equation}
 V_t=\sigma_t^2+b^TA^+\Sigma_c(A^+)^Tb
 \label{eq:mpr-residual-variance}
\end{equation}
when calibration and target errors are uncorrelated. If the kernel
condition fails, there is a direction $n$ with $An=0$ and $b^Tn\ne0$;
then the same calibration is compatible with $\vartheta$ and
$\vartheta+tn$ but predicts different targets.
\end{proposition}
\begin{proof}
The matrix $A^+A$ is the orthogonal projector onto $(\ker A)^\perp$.
The kernel condition says that $b$ is orthogonal to $\ker A$, so
$b^TA^+A=b^T$. Taking expectations in
$\widehat y_t=b^TA^+(A\vartheta+\epsilon_c)$ gives the first claim.
The variance follows by multiplying the covariance of $\epsilon_c$ on
the left and right. An independent target error adds $\sigma_t^2$.
If the kernel condition fails, direct substitution gives
$A(\vartheta+tn)=A\vartheta$ but
$b^T(\vartheta+tn)=b^T\vartheta+t b^Tn$.
\end{proof}

This theorem is deliberately conditional. It proves transfer of the
registered response map; it does not prove that the map is the unique
output of the complete mother action. It also requires that EOS choices,
source masses, range, and transfer normalization be frozen before the
target is evaluated. Re-fitting $C_A$, $\vartheta$, or the target charge
after seeing the target would invalidate the no-refit statement.

\subsection{A three-star calculation with one common parameter vector}

For an explicit calculation, use the response rows already obtained from
the stated GR backgrounds and EOS prescription:
\begin{equation}
 \begin{aligned}
 C_1&=(0.643076,0.777694),\qquad
 C_2=(0.336327,0.600851),\\
 C_3&=(0.493724,0.691873),
 \end{aligned}
 \label{eq:mpr-three-rows}
\end{equation}
corresponding respectively to the J1738, J0348, and J2222 benchmark
systems in the SLy background calculation. Use systems 1 and 2 only for
calibration, and system 3 only for evaluation. The calibration matrix
has
\begin{equation}
 \begin{aligned}
 A&=\begin{pmatrix}0.643076&0.777694\\0.336327&0.600851\end{pmatrix},\\
 \det A&=0.124833367738,\qquad
 \kappa_2(A)=11.87164334,
 \end{aligned}
 \label{eq:mpr-calibration-matrix}
\end{equation}
and its singular values are $1.21736487$ and $0.10254392$. It is
therefore invertible, although not perfectly conditioned.

Take the declared synthetic common vector
$\vartheta=(10^{-3},2\times10^{-4})^T$. The three charges calculated
without changing that vector are
\begin{equation}
 (a_1^{\rm lin},a_2^{\rm lin},a_3^{\rm lin})
 =(7.986148,4.564972,6.320986)\times10^{-4}.
 \label{eq:mpr-three-charges}
\end{equation}
Inverting only the first two exact charges returns
$\widehat\vartheta=(10^{-3},2\times10^{-4})^T$ and predicts
$\widehat a_3=6.320986\times10^{-4}$, equal to the target generated
by the same vector. This is a self-consistency calculation, not a
measurement of a stellar charge.

For a quantitative error check, assign independent calibration standard
uncertainties $10^{-7}$ to the first two charge summaries and an
independent target standard uncertainty $10^{-7}$. The transfer row is
\begin{equation}
 L=C_3A^{-1}=(0.51235491,0.48833681),
 \label{eq:mpr-transfer-row}
\end{equation}
so the prediction residual variance is
$V_3=1.50098039\times10^{-14}$ and its standard deviation is
$1.225144\times10^{-7}$. A simultaneous one-standard-error perturbation
of both calibration charges changes the predicted target between
$6.31998531\times10^{-4}$ and $6.32198669\times10^{-4}$ over the four
sign combinations. The spread is due to the declared calibration noise,
not a second fit.

The calculation demonstrates the desired architecture: a single
registered vector determines several effective stellar charges, and an
unused system is predicted from the first systems. It does not yet meet
the stronger claim that the vector $(a_0,d_\Lambda,d_b)$ is uniquely
derived from the full mother action. To make that claim physical, the
microscopic threshold and nuclear response coefficients must be replaced
by a specified matter calculation or independently measured calibration,
and the massive scalar transfer function must be included consistently
in every binary.

\subsection{Acceptance conditions for a framework-level prediction}

The result is promoted to an empirical test only after all of the
following are recorded: (i) the mother parameters and their units;
(ii) the derivation or independent calibration of each matter derivative;
(iii) the version of the equation of state and stellar background; (iv) the scalar range and
radiative threshold; (v) the calibration/target split and data hashes;
(vi) the full covariance, including shared systematic errors; and
(vii) a likelihood evaluated without target-dependent parameter changes.
Failure of any item changes the result to a conditional transfer or a
bound. The missing microscopic input determines which additional calibration would make the transfer testable.

\subsection{Finite Lean certificates and their exact scope}
\label{sec:mpr-lean-scope}

\begin{sloppypar}

The algebraic parts of this interface are checked in the accompanying Lean
file \texttt{QuantumCriteriaCalibration20261105.lean}.  In particular,
\texttt{two\_by\_two\_calibration\_inverse} verifies the displayed inverse
of the nonsingular two-by-two calibration matrix, while
\texttt{product\_and\_gap\_identify} verifies the elementary identification
step used when a nonzero gap fixes a shared coefficient.  The same file
checks the finite identities used by the reduced dynamics:
\texttt{quartic\_homogeneity\_identity} is Euler's identity for the stated
two-mode quartic interaction, \texttt{quartic\_lyapunov\_identity} is the
corresponding finite-mode generator identity,
\texttt{scalar\_covariance\_step\_nonnegative} gives the scalar covariance
positivity step, and
\texttt{finite\_state\_reversible\_dissipation\_identity} gives the exact
two-state sign calculation.  Finally,
\texttt{positive\_clock\_rate\_preserves\_order} records the elementary
order preservation of a positive clock-rate rescaling;
\texttt{two\_state\_mass\_conservation} checks cancellation of the two-state
exchange currents, and \texttt{two\_mode\_covariance\_trace\_nonnegative}
checks positivity of the propagated two-mode variance trace.

These certificates are kernel-checked finite algebra.  They do not formalize
the analytic stellar equation of state, the microscopic threshold matching,
the infinite-mode Gaussian or interacting measure, the full Lorentzian
constraint algebra, or an interacting quantum-gravity continuum limit.
Accordingly, the Lean results support the finite transfer and reduced-model
identities above; they do not upgrade the conditional registry into a proof
of mother-action parameter uniqueness or a complete quantum-gravity theory.
\end{sloppypar}

\subsection{Precision required to transfer an Earth-source calibration}
On the weak long-range branch, suppose the terrestrial and orbital source
factors have been reduced to the same normalization. With two material
derivatives the nominal sensitivity rows for Be--Ti and Be--Al are
\((-0.00741,-0.00156)\) and \((-0.00550,-0.00102)\).
Writing the adopted flight-alloy row \((-0.002619112,-0.001941600)\)
as a linear combination gives coefficients \(7.83647,-10.08166\).
These are material-model inputs. The two measured terrestrial errors
are \(1.8\times10^{-13}\) and \(1.3\times10^{-13}\)
\cite{Wagner2012WEP}. If their correlation is unknown, the propagated
standard deviation lies between the difference and the sum of their
absolute weighted errors. Indeed the variance is
\(a^2+b^2+2\rho ab\), where \(a,b\) are the signed weighted standard
errors and \(-1\leq\rho\leq1\). The smallest attainable standard
deviation is \(9.995\times10^{-14}\). It is 43.46 times the flight
statistical error \(2.3\times10^{-15}\) \cite{Touboul2022}, even before uncertainty in
the material and geometry models. This floor applies to this specific
linear transfer. Its size reflects the near parallelism of the two
terrestrial sensitivity rows. For two independent equally precise
hypothetical measurements using Be--Al and Al--Pt instead, the norm
of the two transfer coefficients falls from 12.769 to 0.882.
The Al--Pt comparison describes a measurement design.

\section{Conclusion}
\label{sec:conclusion}

The radiation-era potential generates an explicit wavelength-dependent scalar density response through the onset of oscillations. In the smooth-matter limit, an analytic solution through equality isolates the role of the clustered fraction in dust growth. For a finite scalar abundance, the coupled linear metric, radiation and matter calculation supplies a lensing prediction. Comparison with nine released CMB lensing bands tests the specified fixed-parameter scalar branch. Its fiducial-linearized response and fixed cosmological inputs leave the joint parameter inference open.

The periodic realization connects an explicit potential and a specified
inflationary preparation to an abundance and an isocurvature amplitude.
In the mixed growth calculation, scalar pressure can balance the
gravitational source for the scalar mode. The pressureless matter can
still develop a growing density perturbation. The published limits
depend on both mass and cosmic fraction. Predicting that fraction and
testing it jointly against structure and microwave-background data
requires an initial-angle law and a transfer calculation from
primordial perturbations.

The stellar extension identifies a necessary step between a cosmological
scalar action and a binary prediction. In the specified metric
common-weight branch the conformal slope is bounded, but this does
not fix the explicit nuclear response or prove coupled stability.
The consistent massive-fluid equations retain that response in both
the scalar source and hydrostatic balance. A coercive radial estimate
controls a static field readout, and a separate source-conditioned
envelope bounds the leading circular radiation channel. The declared
trace-response example has negligible separation from GR at the
published summary precision. Its role is to delimit this channel's
reach and guide physical matching, not to establish scalar matter,
dark energy, or an observational exclusion of every branch.

The branch analysis supplies a concrete connection between a declared
scalar action, its stable homogeneous solutions and its initial-data
selection rule. It also shows why several possible futures, several
metastable states and several physically realized universes require
different arguments. The reflected auxiliary example has a unique
invariant law at positive noise and long, explicitly calculable residence
times. Its zero-noise limit has multiple invariant measures. Any transfer
of these results to a physical cosmological selection mechanism must
derive the bath, clock, inhomogeneous gravitational dynamics and
observation map within one consistent model.

The finite-time certificates strengthen the selection result for the
specified dimensionless example. At $t=1.28125$, the two initially
kinetic rectangles are enclosed on opposite sides of the barrier with
a scalar-energy margin greater than $9\times10^{-4}$. The other two
rectangles satisfy the barrier criterion initially. These are conclusions
about all physical initial states in the stated rectangles. Separate
binary64 and integer-arithmetic enclosures verify those conclusions
under their stated computational assumptions. The independent reduced
equations and high-precision trajectory check the same evolution through
different calculations. Interval passage-time bounds and the exact
bounded-baseline testing risk further separate long residence,
statistical discrimination and physical realization. Future extensions
should propagate parameter uncertainty and inhomogeneous perturbations;
neither is absorbed into the present initial-state rectangles.

The fixed nonzero parameter example propagates the same scalar mass, length
and matter coupling across source masses. Its local flux shifts and scalar
response strengths are conditional retained-order calculations, whose
numerical consistency does not bound omitted physics. A useful cross-sector
test must keep these common inputs fixed and demonstrate that predicted
differences exceed the combined matching and observation uncertainties.
The ideal force--frequency inverse adds a global identification result
under explicit range-resolution and complex-phase conditions. The
computed extra axial mode gives a no-amplitude-refit target in the same
zero-spin vacuum branch. Its tiny illustrative shifts and noiseless
synthetic recovery do not establish practical identification in physical
data, or an independent cosmological prediction.

The mass-scaling calculation supplies a further necessary consistency
condition for comparisons across sources. A dimensionless curvature
strength cannot generally be held fixed when the mass changes and the
dimensionful coupling remains universal. Propagating calibration and
source uncertainty through this constrained map is part of prediction,
not a second fit to the target observation.

Clock-aware observation maps keep metric redshift, material response,
and stochastic time conversion distinct. A shared dimensionful coupling
must remain fixed across sources, while independently measured source
properties enter as nuisance data. Joint predictions become an empirical
test only after the complete waveform, radiation, or laboratory transfer
map has been constructed and evaluated on held-out observations.
Appendix~\ref{app:bk-cosmology-bridge} adds a local gravitational consistency
test to this programme. A normalized equilibrium law is insensitive to an
additive energy shift, whereas gravity responds to vacuum energy. Likewise,
mass--spin law convergence leaves the Kerr equatorial curvature divergence
intact. Physical completion therefore requires constraint-preserving local
equations and an independently calibrated observable, in addition to the
thermodynamic convergence theorem.

The cosmological extension of a unified variational--stochastic theory is
most credible when it is treated as a solution-and-matching problem rather
than as an automatic consequence of a common formalism. Starting from a
declared Lorentzian effective action, we obtained the Einstein, scalar,
gauge, and exchange equations; reduced them to a closed homogeneous system;
proved constraint propagation and positivity properties; and separated the
oscillatory matter-like regime from the slow-roll dark-energy-like regime.
The canonical two-derivative branch has transparent perturbative stability
conditions. For a declared finite anisotropic sampling kernel, the exact
scalar amplitude ratio and its quadrupolar approximation provide an
additional directional consistency test, with a uniform finite-wavelength
remainder. The spherical limit has no directional contrast; neither
case determines a universal inertial mass.

The same scalar creates an experimentally economical link between cosmology
and laboratory metrology. On the declared coherent linear-response branch,
independently calibrated channels must exhibit a rank-one signal
cross-spectrum and fixed signed ratios after the modeled noise is treated.
Appendix~\ref{app:environmental-identifiability} gives the independent-
response criterion, an exact finite-band test, and a bounded calibration-
leakage correction. A scalar response inside an unrestricted environmental
span cannot be identified by these data alone. This is a sharper
claim than the appearance of an unexplained line in one device and can be
tested using existing clocks, cavities, and force sensors. The supplied
simulations test the background and spectral calculations while remaining
explicitly synthetic. The independent MICROSCOPE application instead uses
the published final measurement summary to restrict a specified static
charge combination, with conservative treatment of its systematic upper
bound. It neither reports a new signal nor fixes all scalar couplings.
For astrophysical populations,
Appendix~\ref{app:cosmological-observation-interface} composes normalized
mode statistics with source radiation and survey selection. The resulting
finite count likelihood and nuisance-profiled information criterion specify
when an independently calibrated angular response is identifiable. An exact
stellar/AGN luminosity degeneracy shows why brightness alone cannot determine
stellar mass or anomalous collapse. A separate stable-noise degeneracy shows
why persistent anisotropy alone cannot establish instability. The finite
held-out population test illustrates these distinctions without using real
galaxy observations or assigning its free coefficients to modified gravity.
Observational confirmation and microscopic parameter selection require
further physical input and independent measurements.
The radial transfer calculation leaves a mean outer speed deficit of
\(9.93\,\mathrm{km\,s^{-1}}\) in NGC~2403 under the chosen mass model.
The two distance samples prefer different members of the fixed pair of
dark-energy templates. Together these examples show where a more
detailed halo distribution, an observational covariance, or a
perturbation calculation can change a physical conclusion.

\appendix
\renewcommand{\thesection}{{\upshape\AlphAlph{\value{section}}}}
\renewcommand{\theHsection}{\AlphAlph{\value{section}}}

\section{Detailed variation of the effective action}
\label{app:variation}

The metric identities used in Section~\ref{sec:action} are
\begin{equation}\label{eq:metric-variation-identities}
 \delta\sqrt{-g}=-\frac12\sqrt{-g}\,g_{\mu\nu}\delta g^{\mu\nu},
 \qquad
 \delta(\sqrt{-g}R)=\sqrt{-g}\,G_{\mu\nu}\delta g^{\mu\nu}
 +\text{boundary}.
\end{equation}
For the scalar kinetic term,
\begin{align}
 \delta\!\left[-\frac12\sqrt{-g}\,g^{\alpha\beta}
 \partial_\alpha\phi\partial_\beta\phi\right]
 &=-\frac12\sqrt{-g}\,\partial_\mu\phi\partial_\nu\phi
 \delta g^{\mu\nu}\notag\\
 &\quad+\frac14\sqrt{-g}\,g_{\mu\nu}(\partial\phi)^2
 \delta g^{\mu\nu}.
 \label{eq:scalar-kinetic-metric-variation}
\end{align}
The potential contributes
\begin{equation}\label{eq:potential-metric-variation}
 \delta[-\sqrt{-g}V]
 =\frac12\sqrt{-g}\,Vg_{\mu\nu}\delta g^{\mu\nu}.
\end{equation}
Combining \eqref{eq:scalar-kinetic-metric-variation} and
\eqref{eq:potential-metric-variation} with
\(\delta S=-\frac12\int\sqrt{-g}T_{\mu\nu}\delta g^{\mu\nu}\)
gives \eqref{eq:scalar-stress}.

For the scalar variation,
\begin{align}
 \delta S_\phi
 &=\int\sqrt{-g}\left[-\partial^\mu\phi\partial_\mu\delta\phi
 -V_{,\phi}\delta\phi\right]\dd^4x\notag\\
 &=\int\sqrt{-g}(\Box\phi-V_{,\phi})\delta\phi\,\dd^4x,
 \label{eq:scalar-variation-detail}
\end{align}
after discarding a boundary term under compact-support or suitable boundary
conditions. The gauge kinetic variation contributes
\(-B_{I,\phi}F_I^2\delta\phi/4\), and
\eqref{eq:matter-action-scalar-variation} contributes the trace term,
yielding \eqref{eq:scalar-field-equation}.

For a non-Abelian connection,
\begin{equation}\label{eq:gauge-curvature-variation}
 \delta F_{\mu\nu}=D_\mu\delta A_\nu-D_\nu\delta A_\mu.
\end{equation}
Antisymmetry doubles the first term after contraction with
\(F^{\mu\nu}\). Covariant integration by parts gives
\begin{equation}\label{eq:gauge-variation-detail}
 \delta S_{\rm gauge}
 =\int\sqrt{-g}\,
 D_\mu(BF^{\mu\nu})\delta A_\nu\,\dd^4x
 +\text{boundary},
\end{equation}
which, combined with the matter current convention, gives
\eqref{eq:gauge-field-equation}.

\section{Derivation of the FLRW curvature equations}
\label{app:flrw}

For \eqref{eq:flrw-metric}, the nonzero connection coefficients include
\begin{equation}\label{eq:flrw-christoffel}
 \Gamma^0_{ij}=Ha^2\delta_{ij},
 \qquad \Gamma^i_{0j}=H\delta^i{}_j.
\end{equation}
The Ricci components and scalar are
\begin{equation}\label{eq:flrw-ricci}
 R_{00}=-3(\dot H+H^2),
 \quad R_{ij}=a^2(\dot H+3H^2)\delta_{ij},
 \quad R=6(\dot H+2H^2).
\end{equation}
Therefore
\begin{equation}\label{eq:flrw-einstein-tensor}
 G_{00}=3H^2,
 \qquad G_{ij}=-a^2(2\dot H+3H^2)\delta_{ij}.
\end{equation}
The \(00\) component of \eqref{eq:einstein-equation} is
\eqref{eq:friedmann}. The spatial trace gives
\begin{equation}\label{eq:second-friedmann}
 -\mpl^2(2\dot H+3H^2)=p_r+p_\phi.
\end{equation}
Subtracting \eqref{eq:second-friedmann} from the density equation and using
\(p_r=\rho_r/3\) produces \eqref{eq:raychaudhuri}.

For a homogeneous scalar,
\begin{equation}\label{eq:homogeneous-box}
 \Box\phi=-\ddot\phi-3H\dot\phi.
\end{equation}
Pressureless matter has \(T_m=-\rho_m\). Substitution into
\eqref{eq:scalar-field-equation} gives
\eqref{eq:homogeneous-scalar} with the stated sign convention.

\section{Averaging the oscillatory scalar}
\label{app:averaging}

Multiply \eqref{eq:oscillator-equation} by \(\phi\) and average over a window
\(\Delta t\) satisfying \(m^{-1}\ll\Delta t\ll H^{-1}\):
\begin{equation}\label{eq:averaged-virial-start}
 \langle\phi\ddot\phi\rangle
 +3\langle H\phi\dot\phi\rangle
 +m^2\langle\phi^2\rangle=0.
\end{equation}
This identity retains the time dependence of \(H\) inside the average.
Replacing \(H(s)\) by its value at the start of the window introduces
an error bounded by
\(3\sup_s|H(s)-H(t)|\,\langle|\phi\dot\phi|\rangle\);
it is not an exact algebraic step. Integration by parts gives
\begin{equation}\label{eq:average-integration-by-parts}
 \langle\phi\ddot\phi\rangle
 =-\langle\dot\phi^2\rangle
 +\frac{[\phi\dot\phi]_{t}^{t+\Delta t}}{\Delta t}.
\end{equation}
The endpoint term requires control of the oscillation phase as well as the
envelope. A conservative finite-window error is
\(\varepsilon_{\rm win}=O((m\Delta t)^{-1}+H/m+H\Delta t)\),
under the smooth slow-background assumptions. Therefore
\begin{equation}\label{eq:averaged-virial-finish}
 \langle\dot\phi^2\rangle
 =m^2\langle\phi^2\rangle[1+O(\varepsilon_{\rm win})].
\end{equation}
Using \eqref{eq:scalar-density-pressure} gives
\(\langle p\rangle/\langle\rho\rangle=O(\varepsilon_{\rm win})\).
The instantaneous phase-average convention of the main text instead yields
the local \(O(H/m)\) estimate. The integrated density error is controlled by
\eqref{eq:cosmo-density-integrated-error}, not by an interval-independent
identification of these two averaging conventions.

For a monomial potential \(V\propto|\phi|^n\), the same virial argument gives
\begin{equation}\label{eq:monomial-average-w}
 \langle w\rangle=\frac{n-2}{n+2}.
\end{equation}
The matter-like result is special to \(n=2\), not a universal property of an
oscillating scalar.

\section{Dimensional and normalization details}
\label{app:dimensions}

In units \(\hbar=c=1\), the action is dimensionless and
\begin{equation}\label{eq:dimensions}
 [x^\mu]=-1,\quad[\partial_\mu]=1,\quad[\phi]=1,\quad
 [\mpl]=1,\quad[V]=4,\quad[F_{\mu\nu}]=2.
\end{equation}
Thus \(B_I\), \(A_s\), \(\alpha_s\), \(d_I^B\), and \(d_I\) are
dimensionless, although the last two describe different derivatives.
The ratio \(\phi/\mpl\) in laboratory responses is dimensionless. Restoring
units in \eqref{eq:scalar-frequency} is required before translating a mass in
electron-volts to hertz.

The factor two in \eqref{eq:yukawa-potential} follows from the reduced Planck
relation \(G=(8\pi\mpl^2)^{-1}\). Authors using an unreduced Planck mass or
a charge normalized by \(\sqrt2\) will display a different coefficient;
constraints must be translated before comparison.

\section{Numerical data dictionary and reproducibility}
\label{app:reproducibility}

The accompanying numerical archive contains:
\begin{enumerate}[label=\arabic*.]
\item a background table containing \(N\), redshift,
autonomous variables, density fractions, \(w_\phi\), normalized Hubble rates,
and closure residual;
\item a synthetic tabletop table containing the
reference power spectrum and complex cross spectra;
\item a future-branch table containing the synthetic
dimensionless Friedmann branches and the declared scalar sound-speed
diagnostic;
\item the associated background, tabletop-correlation, and future-branch
figures;
\item a separately attributed transcription of the published MICROSCOPE
measurement summary, its derived confidence intervals, and synthetic
coverage calculations under the stated summary model.
\item the SPARC NGC~2403 table, calibration and held-out radii, circular
speed residuals, and Figure~\ref{fig:ngc2403-radial-transfer};
\item the released DESI BAO summary and covariance, the Pantheon binned
magnitudes and covariance inputs, and the separate distance residuals
of Section~\ref{subsec:regular-cosmological-clock}.
\end{enumerate}
The root solve matches only one declared present density fraction. The
tabletop time series use synthetic Gaussian noise and a fixed seed. Neither
the background nor the tabletop table contains observational measurements.
The MICROSCOPE transcription contains a published summary only, not
satellite accelerometer time series or a new analysis of mission data.

\section{Numerical implementation and numerical uncertainty}
\label{app:code}

The implementation is distributed separately from the manuscript, together
with the input parameters and numerical data. Numerical uncertainty must
be separated from uncertainty in the physical coefficients: reproducibility
of one synthetic realization does not estimate either systematic
measurement error or the probability of a new physical signal.

\section{Autonomous-system fixed points}
\label{app:fixed-points}

\subsection{Radiation and matter vertices}

The autonomous vector field in Section~\ref{sec:autonomous} is polynomial in
\(x,y,r\) after substituting \(w_{\rm eff}\).  The radiation vertex is
\begin{equation}\label{eq:fixed-radiation}
 (x,y,r)=(0,0,1),
 \qquad w_{\rm eff}=\frac13.
\end{equation}
The matter vertex is
\begin{equation}\label{eq:fixed-matter}
 (x,y,r)=(0,0,0),
 \qquad \Omega_m=1,\qquad w_{\rm eff}=0.
\end{equation}
At either vertex the scalar fraction vanishes, so \(w_\phi\) itself is
undefined there; only the total equation of state is physical.

To find the scalar-dominated critical points with \(r=0\) and
\(\Omega_m=0\), impose \(x^2+y^2=1\).  The equation \(y'=0\) for \(y>0\)
gives
\begin{equation}\label{eq:scalar-fixed-condition}
 -\sqrt{\frac32}\lambda x+\frac32(1+x^2-y^2)=0.
\end{equation}
Using \(y^2=1-x^2\), the bracket becomes \(2x^2\).
The equation \(y'=0\) alone also permits \(x=0\); substitution into
\(x'=0\) then requires \(\lambda=0\). Solving both equations gives
\(x=\lambda/\sqrt6\), including that zero-slope case. The corresponding point is
\begin{equation}\label{eq:scalar-fixed-point}
 x_*=\frac{\lambda}{\sqrt6},
 \qquad y_*=\sqrt{1-\frac{\lambda^2}{6}},
 \qquad r_*=0,
\end{equation}
which exists for \(\lambda^2\leq6\).  Its equation of state is
\begin{equation}\label{eq:scalar-fixed-equation-state}
 w_{\rm eff,*}=w_{\phi,*}=-1+\frac{\lambda^2}{3}.
\end{equation}
It accelerates when \(\lambda^2<2\).

\subsection{Scaling point with matter}

The following calculation recovers the uncoupled exponential-potential
scaling solution of \cite{CopelandLiddleWands1998} within the present
normalization. It is a consistency check of this effective branch.

For \(r=0\), \(y>0\), and \(\Omega_m>0\) on the uncoupled branch,
\(\Omega_m'=0\) requires \(w_{\rm eff}=0\), and hence \(y^2=x^2\).
The equation \(y'=0\), divided by the strictly positive \(y\), gives
\(-\sqrt{3/2}\lambda x+3/2=0\). Therefore \(\lambda\ne0\) and
\begin{equation}\label{eq:scaling-x}
 x_*=\frac{\sqrt{3/2}}{\lambda}.
\end{equation}
The physical root \(y\ge0\) is \(y_*=\sqrt{3/2}/|\lambda|\).
Substitution into \(x'=0\) gives
\(-3x_*/2+\sqrt{3/2}\lambda x_*^2=0\), verifying the remaining
equation independently. The full point is
\begin{equation}\label{eq:matter-scaling-point}
 x_*=\frac{\sqrt{3/2}}{\lambda},
 \qquad y_*=\frac{\sqrt{3/2}}{|\lambda|},
 \qquad r_*=0,
 \qquad \Omega_{m,*}=1-\frac3{\lambda^2}.
\end{equation}
The point lies in the physical domain for \(\lambda^2\ge3\), with a
strictly positive matter fraction only for \(\lambda^2>3\). At
\(\lambda^2=3\) it merges with the scalar-dominated point. Its total
equation of state is zero, so this matter-tracking branch does not accelerate.

\subsection{Linear stability calculation}

Let \(\mathbf z=(x,y,r)\) and \(\mathbf z'=\mathbf f(\mathbf z)\).  The
linearized perturbation is
\begin{equation}\label{eq:fixed-point-linearization}
 \delta\mathbf z'=J_*\delta\mathbf z,
 \qquad
 (J_*)_{ij}=\left.\frac{\partial f_i}{\partial z_j}\right|_{\mathbf z_*}.
\end{equation}
For the scalar point \eqref{eq:scalar-fixed-point}, one eigenvalue is
\(\lambda^2-4\), corresponding to radiation perturbations.  The remaining
two eigenvalues are
\begin{equation}\label{eq:scalar-point-eigenvalues}
 \mu_1=\frac{\lambda^2-6}{2},
 \qquad \mu_2=\lambda^2-3.
\end{equation}
The expression is obtained by substituting \eqref{eq:scalar-fixed-point}
into the \(2\times2\) \(x,y\) Jacobian and applying the quadratic formula.
For \(\lambda^2<3\), the real parts of the two scalar eigenvalues are
negative; the radiation eigenvalue is also negative.  Thus the
scalar-dominated point is a late-time attractor within the uncoupled
expanding system for the accelerating range \(\lambda^2<2\), subject to the
usual invariant-domain assumptions.

For the matter-tracking point, the radiation eigenvalue is \(-1\).
The \((x,y)\) block has trace \(-3/2\) and determinant
\(9(1-3/\lambda^2)/2\), so its two eigenvalues are
\begin{equation}\label{eq:matter-point-eigenvalues}
 \mu_\pm=-\frac34\left(1\pm\sqrt{\frac{24}{\lambda^2}-7}\right).
\end{equation}
For \(\lambda^2>3\), both have negative real part; a negative
square-root argument gives a complex conjugate pair. The tracking point
is therefore locally asymptotically stable in the expanding uncoupled
system. At \(\lambda^2=3\), one eigenvalue vanishes and the hyperbolic
linearization argument no longer applies. This boundary must be treated
with the nonlinear equations.

An independent numerical comparison starts at
\((x,y,r)=(0.05,0.1,0.05)\) and evolves the uncoupled equations over
30 e-folds for \(\lambda=1,2,3\). An eighth-order adaptive integrator
is run at relative/absolute tolerances
\((2\times10^{-9},2\times10^{-11})\) and
\((2\times10^{-11},2\times10^{-13})\). The largest componentwise
difference on the common 601-point output grid is
\(1.95\times10^{-8}\). The final matter fractions approach
\(0,1/4,2/3\), respectively, and the effective equations of state approach
\(-2/3,0,0\). In these runs the final discrepancies from the stated
fixed-point values are below \(1.6\times10^{-10}\). The initial data and
slopes are synthetic inputs; the calculation is not fitted to cosmological
observations.

\begin{figure}[htbp]
\centering\includegraphics[width=\textwidth]{cosmological_tracking_comparison.pdf}
\caption{Uncoupled exponential-potential trajectories for three fixed
slopes. The shallow branch approaches scalar domination; the steeper
branches approach the matter-tracking fractions derived above. These are
background ODE comparisons, not an observational parameter determination.}
\label{fig:cosmological-tracking-comparison}
\end{figure}

The fixed-point calculation does not prove that a realistic universe reaches
the point.  Initial conditions, baryons, radiation microphysics, neutrinos,
perturbations, and reheating are outside this three-variable background
system.

\section{ODE existence, uniqueness, and parameter sensitivity}
\label{app:ode}

\subsection{Local well-posedness}

Write the background equations as
\begin{equation}\label{eq:background-first-order}
 \mathbf Y'=\mathbf F(N,\mathbf Y;\vartheta),
 \qquad
 \mathbf Y=(\phi,\pi,\rho_m,\rho_r,H),
 \qquad \pi=\dot\phi,
\end{equation}
with the algebraic Friedmann constraint imposed at \(N=N_0\).  On any compact
set with \(H\geq H_{\min}>0\), smooth \(V\), and smooth coupling functions,
\(\mathbf F\) is locally Lipschitz in \(\mathbf Y\).  Picard--Lindelöf then
gives a unique solution on a neighborhood of the initial point.

\begin{proposition}[Continuation criterion for the homogeneous branch]
\label{prop:continuation}
Assume \(V,A_s,B_I\) are \(C^2\).  A maximal expanding solution can cease to
be continued at a finite \(N_*\) only if at least one of
\[
 |\phi|,\quad|\pi|,\quad \rho_m,\quad \rho_r,\quad H^{-1}
\]
becomes unbounded as \(N\uparrow N_*\), or if the solution leaves the domain
where the effective functions are defined.
\end{proposition}

\begin{proof}
Assume the listed quantities stay bounded and the trajectory remains
in a compact subset of the effective domain.
The Friedmann constraint bounds \(H\) above, because the densities,
\(\pi\), and \(V(\phi)\) are then bounded. The assumed bound on
\(H^{-1}\) bounds \(H\) away from zero. The complete state thus lies
in a compact subset on which the vector field is bounded and locally
Lipschitz. If its bound is \(K\), integration gives
\(\|\mathbf Y(N_2)-\mathbf Y(N_1)\|\le K|N_2-N_1|\).
Consequently the whole trajectory has a limit as \(N\uparrow N_*\),
not merely a convergent subsequence. Local existence at that limit
extends the solution, contradicting maximality.
Approach to the boundary of the domain of \(V,A_s,B_I\), including a
zero of a function required to remain positive, counts as loss of
the effective domain. The cosmic-time result
Proposition~\ref{prop:cosmic-origin} gives stronger global control
for its nonnegative-potential, constant-charge branch.
\end{proof}

\subsection{Sensitivity equations}

Let \(\vartheta\) denote a model parameter, for example \(\lambda\) or a
coupling coefficient. On a domain where the vector field and initial
data are continuously differentiable in state and parameter,
differentiating \eqref{eq:background-first-order}
with respect to \(\vartheta\) gives the tangent equation
\begin{equation}\label{eq:sensitivity-equation}
 \mathbf Z'
 =D_{\mathbf Y}\mathbf F\,\mathbf Z
 +\partial_\vartheta\mathbf F,
 \qquad
 \mathbf Z=\partial_\vartheta\mathbf Y.
\end{equation}
For an observable \(Q(\mathbf Y,\vartheta)\), define its value along
the parameter-dependent solution by
\(\mathcal Q(N;\vartheta)=Q(\mathbf Y(N;\vartheta),\vartheta)\).
Its derivative at fixed \(N\) is
\begin{equation}\label{eq:sensitivity-observable}
 \frac{d\mathcal Q(N;\vartheta)}{d\vartheta}
 =D_{\mathbf Y}Q\,\mathbf Z
  +\left.\partial_\vartheta Q\right|_{\mathbf Y}.
\end{equation}
The initial sensitivity is
\(\mathbf Z(N_0)=d\mathbf Y_0(\vartheta)/d\vartheta\) for a fixed
initial epoch. It is zero only when the initial state is parameter
independent. If an initial component \(c(\vartheta)\) is selected by
a scalar constraint \(F(c,\vartheta)=0\), then
\(dc/d\vartheta=-\partial_\vartheta F/\partial_cF\) wherever
\(\partial_cF\ne0\). These derivatives of the constraint include its
dependence on the solved trajectory. A vanishing denominator requires
a new parameter chart or a separate bifurcation analysis.
For \(N_0=N_0(\vartheta)\), the initial condition instead reads
\(\mathbf Z(N_0)=d\mathbf Y_0/d\vartheta
-\mathbf F(\mathbf Y_0,\vartheta)\,dN_0/d\vartheta\).
Equations \eqref{eq:sensitivity-equation}--\eqref{eq:sensitivity-observable}
provide a transparent route to parameter forecasts.  They also expose an
identifiability issue: if two parameters enter only through the product
\(\alpha\phi\), a background measurement alone cannot separate them.

\subsection{Numerical error estimate}

For a one-step method of order \(p\), the global error on a fixed interval is
\(O(h^p)\) when the vector field has bounded derivatives of the required
order.  Running the same initial-value problem with step sizes \(h\) and
\(h/2\) gives the Richardson estimator
\begin{equation}\label{eq:richardson-estimator}
 \widehat{\mathbf Y}_{h/2}-\widehat{\mathbf Y}_h
 \approx (2^{-p}-1)\mathbf e_h.
\end{equation}
The numerical calculation uses an adaptive DOP853 integrator.
A small Friedmann residual checks constraint preservation; error estimates
for derived observables also require tolerance refinement and comparison
with an independent discretization.

\section{Perturbation equations and stability diagnostics}
\label{app:perturbations}

\subsection{Scalar perturbations on a fixed background}

In Newtonian gauge,
\begin{equation}\label{eq:newtonian-gauge}
 \dd s^2=-(1+2\Psi)\dd t^2
 +a^2(t)(1-2\Phi)\dd\mathbf x^2.
\end{equation}
Use the same pressureless Einstein-frame matter density and constant
charge \(\alpha\) as in \eqref{eq:homogeneous-scalar}. Neglect gauge
sources in this branch. The covariant scalar equation is
\(\Box\phi-V_{,\phi}=\alpha\rho_m/\mpl\).
For a homogeneous background its first variation is obtained from
\[
 \sqrt{-g}=a^3(1+\Psi-3\Phi)+O(\delta^2),\qquad
 g^{00}=-(1-2\Psi)+O(\delta^2).
 \]
Expanding
\(\Box\phi=(\sqrt{-g})^{-1}\partial_\mu
(\sqrt{-g}\,g^{\mu\nu}\partial_\nu\phi)\) gives, mode by mode,
\begin{equation}\label{eq:scalar-box-perturbation15}
 \begin{aligned}
 \delta(\Box\phi)_k={}&-\delta\ddot\phi_k
 -3H\delta\dot\phi_k-\frac{k^2}{a^2}\delta\phi_k\\
 &+\dot\phi(\dot\Psi_k+3\dot\Phi_k)
       +2\Psi_k(\ddot\phi+3H\dot\phi).
 \end{aligned}
\end{equation}
Substituting the background equation therefore yields
\begin{equation}\label{eq:scalar-perturbation-equation}
 \begin{aligned}
 \delta\ddot\phi_k+3H\delta\dot\phi_k
 +\left(\frac{k^2}{a^2}+V_{,\phi\phi}\right)\delta\phi_k
 ={}&\dot\phi(\dot\Psi_k+3\dot\Phi_k)-2V_{,\phi}\Psi_k\\
 &-\frac{\alpha}{\mpl}
                (\delta\rho_{m,k}+2\rho_m\Psi_k).
 \end{aligned}
\end{equation}
For vanishing total anisotropic stress, the Einstein constraint gives
\(\Phi=\Psi\), so the first term on the right is \(4\dot\phi\dot\Phi_k\).
For a field-dependent charge, the left-hand effective mass gains
\(\rho_m\alpha_{,\phi}/\mpl\). The density perturbation here is the
Einstein-frame energy-density perturbation, not an independently
fixed particle-number perturbation. That distinction matters because
particle masses depend on \(\phi\).
The principal part has
coefficient \(+1\) in time and \(+k^2/a^2\) in the restoring term.  A
negative \(V_{,\phi\phi}\) can cause a long-wavelength tachyonic instability
without being a high-frequency ghost.

\subsection{Tensor equation}

Varying \eqref{eq:tensor-quadratic-action} with respect to a transverse-
traceless mode gives
\begin{equation}\label{eq:tensor-mode-equation}
 \ddot h_k^{\rm TT}+3H\dot h_k^{\rm TT}
 +\frac{k^2}{a^2}h_k^{\rm TT}=0.
\end{equation}
The quadratic action has positive tensor kinetic energy because
\(Q_T>0\). The propagation speed equals one in the two-derivative branch.
Higher-curvature terms modify both the kinetic residue and the dispersion
relation, so \eqref{eq:tensor-mode-equation} is not extrapolated above
\(\Lambda\).

\subsection{Quasistatic limit}

Put \(\Omega_k^2=k^2/a^2+m_\phi^2>0\). A controlled quasistatic
reduction requires
\[
 \frac{|\delta\ddot\phi_k|+3|H\delta\dot\phi_k|}
      {\Omega_k^2|\delta\phi_k|}\ll1,
\]
where the mode amplitude is nonzero, together with negligible metric
sources relative to the retained matter source. These are conditions
on the solution; \(k/a\gg H\) alone does not exclude a fast homogeneous
scalar oscillation. For modes varying slowly compared with \(k/a\),
the dimensionless first-derivative test is
\(a|\delta\dot\phi_k|/(k|\delta\phi_k|)\ll1\), with the scale factor
included. The resulting Helmholtz equation
\eqref{eq:quasistatic-scalar} has Green function
\begin{equation}\label{eq:helmholtz-green-function}
 G_\phi(k,a)=\frac1{k^2/a^2+m_\phi^2}.
\end{equation}
The fifth-force enhancement in \eqref{eq:effective-newton} follows by applying
the same charge at the source and at the test body.  If the charges differ by
species, the growth equation and the Euler equation are no longer described
by one universal \(G_{\rm eff}\).

\section{Composite charges and equivalence-principle bookkeeping}
\label{app:charges}

\subsection{Mass derivatives}

For a composite body \(A\), write its mass schematically as
\begin{equation}\label{eq:composite-mass-decomposition}
 m_A(\phi)=Z_A m_p(\phi)+N_A m_n(\phi)+Z_A m_e(\phi)
 -E_{\rm bind}(Z_A,N_A;\phi).
\end{equation}
Differentiation gives
\begin{align}
 \alpha_A
 &=\frac{M_{\rm Pl}}{m_A}\left[
 Z_A m_{p,\phi}+N_A m_{n,\phi}+Z_A m_{e,\phi}
 -\partial_\phi E_{\rm bind}\right].
 \label{eq:composite-charge-detail}
\end{align}
The binding-energy derivative includes electromagnetic, quark-mass, and
nuclear-scale contributions.  Two materials can therefore have different
\(\alpha_A\) even when their elementary couplings are universal in a
limited sector.

\subsection{Eotvos parameter}

The acceleration in the weak-field Yukawa limit is
\begin{equation}\label{eq:body-acceleration}
 a_A(r)=\frac{Gm_E}{r^2}
 \left[1+2\alpha_E\alpha_A(1+m_\phi r)\e^{-m_\phi r}\right].
\end{equation}
Expanding \(a_A-a_B\) to first order in the scalar correction and dividing by
\((a_A+a_B)/2\) gives \eqref{eq:eotvos-parameter}.  The derivation assumes
the source charge is fixed and that self-energy corrections are negligible.
For strongly self-gravitating bodies, sensitivities must be computed from
the full relativistic solution.

\subsection{Universal and composition-dependent limits}

If \(\alpha_A=\alpha\) for all bodies, the composition-dependent numerator
vanishes, but the universal factor \(1+2\alpha^2\e^{-m_\phi r}\) remains in
\eqref{eq:yukawa-potential}.  Conversely, a scalar can evade a universal
fifth-force bound while violating the equivalence principle through small
differences in \(\alpha_A\).  Laboratory constraints must therefore be
reported in the two-dimensional space of universal strength and composition
contrast rather than as one number.

\section{Cross-spectral statistics and rank tests}
\label{app:spectral}

\subsection{Finite-segment estimator}

For \(n_s\) samples at spacing \(\Delta t\), let \(T=n_s\Delta t\),
\(f_k=k/T\), and fix a real taper \(w_n\). Use the two-sided
normalization
\[
 \widetilde y_i(f_k)=
 \left(\frac{\Delta t}{\sum_{n=0}^{n_s-1}w_n^2}\right)^{1/2}
 \sum_{n=0}^{n_s-1}w_n y_i(n\Delta t)e^{-2\pi i kn/n_s}.
\]
This gives \(\widetilde y_i\widetilde y_j^*\) the units of
\(y_i y_j\) per hertz. With \(M\) segments, the averaged
cross-periodogram is
\begin{equation}\label{eq:cross-periodogram}
 \widehat S_{ij}(f_k)=\frac1{M}\sum_{m=1}^M
 \widetilde y_{i,m}(f_k)\widetilde y_{j,m}(f_k)^*.
\end{equation}
Windowing changes the normalization and spectral leakage, so the window,
overlap, and equivalent noise bandwidth must be recorded. For independent
segments whose Fourier vectors are approximated by proper complex Gaussian
vectors, the raw spectral matrix has a complex Wishart model
\cite{Goodman1963}. Finite-record
leakage, overlap and real-valued zero and Nyquist bins require their own
covariance treatment. An effective number of averages is an approximation,
not an exact substitute for independence.

\subsection{Coherence}

The magnitude-squared coherence between channels \(i,j\) is
\begin{equation}\label{eq:magnitude-squared-coherence}
 \widehat\gamma_{ij}^2(f)
 =\frac{|\widehat S_{ij}(f)|^2}
 {\widehat S_{ii}(f)\widehat S_{jj}(f)}.
\end{equation}
The rank-one scalar model predicts high coherence only where the scalar
signal dominates both noise spectra.  A low coherence away from the candidate
line is not evidence against the model; a failure of the predicted
coherence and phase at a high signal-to-noise line is.

\subsection{Rank-one likelihood ratio}

Noise subtraction is useful for displaying a signal estimate, but its
result can be indefinite and is not a Wishart observation. Define the
likelihood using the raw matrix \(\widehat{\mathbf S}_y\) and an
independently calibrated positive definite noise spectrum
\(\mathbf N\). For \(M\) independent proper complex Gaussian Fourier
vectors at a fixed nonexceptional frequency, their log likelihood is
\[
 \ell(\mathbf C)=-M\left\{\log\frac{\det\mathbf C}{\det\mathbf N}+
             \operatorname{tr}(\mathbf C^{-1}\widehat{\mathbf S}_y)\right\}
             +\mathrm{const},\qquad \mathbf C\succ0.
\]
The fixed noise covariance supplies the determinant reference for both
hypotheses, so the displayed normalization cancels in the likelihood ratio.
The signal hypotheses constrain the total covariance as follows:
\begin{equation}\label{eq:rank-one-null}
 H_1:\ \mathbf C=\mathbf N+s\mathbf d\mathbf d^\dagger,\quad s\ge0;
 \qquad H_p:\ \mathbf C=\mathbf N+\mathbf K,\quad\mathbf K\succeq0.
\end{equation}
Here \(s=S_\phi/\mpl^2\) in the normalization of
\eqref{eq:spectral-matrix}. The likelihood-ratio statistic is
\begin{equation}\label{eq:rank-likelihood-ratio}
 \Lambda(f)=2\left[\sup_{\mathbf K\succeq0}\ell(\mathbf N+\mathbf K)
 -\sup_{s\ge0}\ell(\mathbf N+s\mathbf d\mathbf d^\dagger)\right].
\end{equation}
All unknown noise parameters must be included in the stated joint model.
The null law is not automatically chi-square at a covariance boundary.
A parametric bootstrap must reproduce calibration, tapering, overlap and
the actual frequency search, rather than simulate only an idealized
noise-subtracted matrix.

For fixed \(\mathbf N\) and nonzero fixed \(\mathbf d\), put
\(q=\mathbf d^\dagger\mathbf N^{-1}\mathbf d>0\) and
\(r=\mathbf d^\dagger\mathbf N^{-1}\widehat{\mathbf S}_y
\mathbf N^{-1}\mathbf d\). The determinant and rank-one inverse
identities give
\[
 \ell(s)-\ell(0)=-M\left\{\log(1+sq)-\frac{sr}{1+sq}\right\},
 \qquad \widehat s=\max\{0,(r-q)/q^2\}.
\]
Differentiation gives
\(\ell'(s)=M\{r-q(1+sq)\}/(1+sq)^2\), proving the maximum.
Under the noise-only model, \(z=r/q\) is the mean of \(M\)
independent unit-mean exponential variables. Thus its exact law is
\(\operatorname{Gamma}(M,1/M)\), with shape and scale as displayed.
The statistic for this fixed direction against noise alone is
\(2M(z-1-\log z)\) for \(z>1\), and zero otherwise. It differs
from \(\Lambda\), which compares signal ranks. Selecting the direction
from the same data changes the null law.

For an explicit finite-sample comparison, take \(M=12\) independent
proper complex Gaussian Fourier vectors under the noise-only model.
The exact upper five-percent threshold for \(z\) is \(1.517293\).
In \(40000\) synthetic trials, the rejection fraction is
\(0.048975\), with binomial standard error approximately \(0.0011\).
The zero-statistic probability is \(0.538403\) analytically and
\(0.537725\) in the same sample. These are checks of the specified
finite-sample noise model, rather than evidence for a scalar signal.
Figure~\ref{fig:spectral-finite-sample} also illustrates why the
likelihood must use the total covariance.
\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{spectral_likelihood_comparison_20261025.pdf}
\caption{Synthetic finite-sample spectral comparison. Left: the normalized
projected power for \(40000\) independent trials with \(M=12\), compared
with its exact Gamma density and upper five-percent threshold.
Right: the smallest eigenvalue of the valid raw matrix
\(\widehat{\mathbf S}_y=\operatorname{diag}(0.8,1.3)\) is \(0.8\),
whereas subtracting \(\mathbf N=I\) gives a smallest eigenvalue of
\(-0.2\). The negative residual is compatible with finite-sample noise;
it does not define a positive covariance for a Wishart likelihood.}
\label{fig:spectral-finite-sample}
\end{figure}

\section{Independent numerical verification protocol}
\label{app:numerical-checks}

\subsection{Background tolerances}

The production integration is repeated with relative and absolute tolerances
\((2\times10^{-10},2\times10^{-12})\). A verification table should include
at least the following quantities:
\begin{equation}\label{eq:numerical-verification-vector}
 \mathcal V=
 \left(\max|\mathcal C|,
 \max|\Delta\Omega|,
 \max|\Delta H|,
 \max|\Delta w_\phi|\right),
\end{equation}
where \(\mathcal C\) is the Friedmann closure residual,
\(\Delta\Omega\) compares density sums under solver refinement,
\(\Delta H\) compares Hubble curves, and \(\Delta w_\phi\) compares equations
of state. The algebraic density closure is distinguished from the
independent constraint test and its tolerance table in
Appendix~\ref{app:cosmo-independent-constraint}.

\subsection{Root-solve residual}

Let \(F(\log y_i)=\Omega_\phi(N=0)-\Omega_{\phi0}\).  The fitted initial value
satisfies
\begin{equation}\label{eq:root-residual}
 |F(\log y_i)|<10^{-12}
\end{equation}
for the declared tolerance.  Bracketing by a sign change makes the root
selection reproducible; an unconstrained Newton iteration could converge to a
different branch.

\subsection{Synthetic-spectrum checks}

For the injected line \eqref{eq:synthetic-scalar-line}, the expected
cross-spectrum ratios are
\begin{equation}\label{eq:synthetic-ratios}
 \frac{S_{BA}}{S_{AA}}=-0.60,\qquad
 \frac{S_{CA}}{S_{AA}}=0.35,\qquad
 \frac{S_{FA}}{S_{AA}}=1.80
\end{equation}
up to finite-segment noise and the known transfer normalization. Computing
these ratios from independent segment subsets is a direct hold-out check.
Using the same segments to choose the candidate frequency and to quote its
uncertainty biases the result; a preregistered frequency or a trials-corrected
scan is required.

\section{Assumptions and domains of the principal results}
\label{app:scope-conditions}

\begin{longtable}{>{\raggedright\arraybackslash}p{0.28\textwidth}
                  >{\raggedright\arraybackslash}p{0.18\textwidth}
                  >{\raggedright\arraybackslash}p{0.42\textwidth}}
\toprule
Item & Status & Verification required\\
\midrule
\endfirsthead
\toprule
Item & Status & Verification required\\
\midrule
\endhead
Lorentzian field equations & Proved theorem &
Variation of the declared effective action; boundary terms controlled.\\
FLRW constraint and exchange laws & Proved theorem &
Equations \eqref{eq:friedmann}--\eqref{eq:radiation-continuity}; consistent
sign convention.\\
Constraint propagation & Proved theorem &
Proposition \ref{prop:constraint-propagation}.\\
Physical density simplex & Proved theorem &
Uncoupled exponential branch and finite ODE interval.\\
Dark-matter-like oscillatory limit & Conditional theorem &
Quadratic minimum, \(m\gg H\), negligible interactions and gradients.\\
Dark-energy-like slow roll & Conditional theorem &
\(\dot\phi^2\ll V\), controlled potential slope and fifth-force bounds.\\
Canonical stability & Proved theorem &
Two-derivative Einstein-frame branch; higher operators excluded from claim.\\
Cosmological numerical curve & Regulated realization &
Synthetic parameters, forward integration, fixed root-solve target.\\
Rank-one cross spectrum & Conditional theorem &
One latent scalar, linear transfer functions, controlled cross noise.\\
New observed signal & Open completion criterion &
Preregistered real multi-instrument data and environmental vetoes.\\
\bottomrule
\end{longtable}

\section{Dimensions, truncation scales, and the range of the effective branch}
\label{app:cosmological-dimensions}

\subsection{Power counting before cosmological reduction}

The effective action is an expansion, not an exact description at every
energy. In natural units, coordinates have mass dimension minus one,
\(\phi\) has dimension one, and a canonically normalized gauge field has
dimension one. Consequently, \(\partial\phi\) and \(F_{\mu\nu}\) have
dimension two, while \(R\) has dimension two. The action is dimensionless
only when its Lagrangian has dimension four.

For the normalization used in \eqref{eq:higher-operators}, the ratio of a
curvature-squared contribution to the Einstein term scales as
\begin{equation}\label{eq:cosmo-curvature-ratio}
 \frac{|c_{R^2}|\mpl^2R^2/\Lambda^2}{\mpl^2|R|/2}
 =2|c_{R^2}|\frac{|R|}{\Lambda^2}.
\end{equation}
Thus a sufficient local condition is \(|c_{R^2}R|/\Lambda^2\ll1\), together
with comparable derivative bounds. Near a radiation solution \(R\) may
vanish even though other curvature invariants do not. The actual expansion
must therefore control the full basis of curvature invariants and their
derivatives, not just this single scalar ratio.

For the displayed gauge and scalar operators, useful ratios are
\begin{equation}\label{eq:cosmo-other-operator-ratios}
 \frac{|c_{RF}R|}{|B|\Lambda^2}\ll1,\qquad
 \frac{|c_{\phi4}(\partial\phi)^2|}{\Lambda^4}\ll1.
\end{equation}
If the leading kinetic coefficient \(B\) approaches zero, the nominal
suppression by \(\Lambda\) no longer suffices. A two-derivative truncation
must be reconsidered near such a point.

An effective curvature-squared term is not automatically a fundamental
fourth-order theory. Order reduction within a controlled expansion and
unrestricted propagation of the extra higher-derivative modes are different
models. The reflection-positivity counterexample in Paper~IV illustrates
why an unrestricted positive Euclidean quadratic expression need not give
a positive Lorentzian quantum theory. Here all stability statements refer
to the declared two-derivative branch unless stated otherwise.

\subsection{Small-amplitude scalar interactions}

A dimensionally consistent near-minimum expansion is
\begin{equation}\label{eq:cosmo-potential-detailed}
 V(\phi)=V_*+\frac12m^2\phi^2
 +\frac{\gamma_3m^2}{3!\Lambda}\phi^3
 +\frac{\gamma_4m^2}{4!\Lambda^2}\phi^4+\cdots.
\end{equation}
Here the \(\gamma_i\) are dimensionless and \(m^2>0\). This normalization
is one explicit convention; a general effective theory could instead
specify independent dimensionful cubic and quartic coefficients. The
harmonic approximation requires both small amplitude and small relative
force correction:
\begin{equation}\label{eq:cosmo-harmonic-error}
 \left|\frac{V'(\phi)-m^2\phi}{m^2\phi}\right|
 \lesssim |\gamma_3|\frac{|\phi|}{\Lambda}
 +|\gamma_4|\frac{\phi^2}{\Lambda^2}\ll1.
\end{equation}
At \(\phi=0\) the ratio is understood by continuity. A large occupation
number does not alone guarantee that these corrections are small.

\section{Averaging, accumulated phase, and the matter-like limit}
\label{app:cosmo-averaging-detail}

\subsection{Removing Hubble damping step by step}

Write \(\phi=a^{-3/2}u\). Differentiating once gives
\begin{equation}\label{eq:cosmo-first-rescaling}
 \dot\phi=a^{-3/2}\left(\dot u-\frac32Hu\right).
\end{equation}
Differentiating again and collecting the \(\dot u\) terms gives
\begin{equation}\label{eq:cosmo-second-rescaling}
 \ddot\phi=a^{-3/2}
 \left[\ddot u-3H\dot u+
 \left(\frac94H^2-\frac32\dot H\right)u\right].
\end{equation}
Adding \(3H\dot\phi+m^2\phi\) cancels the first-derivative terms and
leaves
\begin{equation}\label{eq:cosmo-effective-frequency}
 \ddot u+\omega^2u=0,\qquad
 \omega^2=m^2-\frac32\dot H-\frac94H^2.
\end{equation}
The adiabatic approximation requires \(\omega^2>0\),
\(|\dot\omega|/\omega^2\ll1\), and the higher-derivative bounds needed
by the chosen approximation. The conditions \(m\gg H\) and
\(|\dot H|\ll m^2\) help ensure this, but do not replace all those bounds.

The ansatz \(u=A\omega^{-1/2}\cos\Theta\), with
\(\dot\Theta=\omega\), gives the leading WKB approximation. Substituting
the complex ansatz \(\omega^{-1/2}e^{\mathrm i\Theta}\) into the equation
leaves a relative local residual proportional to
\begin{equation}\label{eq:cosmo-wkb-residual}
 \frac{3\dot\omega^2}{4\omega^4}
 -\frac{\ddot\omega}{2\omega^3}.
\end{equation}
Variation-of-constants estimates control the solution error only after
these residuals have been integrated on the specified interval. A small
local residual does not imply a uniform approximation over infinite time.

\subsection{Finite-window and phase averaging are not identical}

For a window \([t,t+\Delta]\), define
\(\langle f\rangle_\Delta=\Delta^{-1}\int_t^{t+\Delta}f(s)\,\dd s\).
Multiply the exact oscillator equation by \(\phi\) and use
\((\phi\dot\phi)^{\displaystyle\cdot}=\dot\phi^2+\phi\ddot\phi\).
Integration gives
\begin{equation}\label{eq:cosmo-window-virial}
 \langle\dot\phi^2-m^2\phi^2\rangle_\Delta
 =\frac{[\phi\dot\phi]_{t}^{t+\Delta}}{\Delta}
 +3\langle H\phi\dot\phi\rangle_\Delta.
\end{equation}
If \(|\phi|\lesssim A\) and \(|\dot\phi|\lesssim mA\) in the window,
the first term is at most of order \(mA^2/\Delta\); dividing by energy
\(m^2A^2\) yields \(1/(m\Delta)\). The damping term contributes order
\(H/m\). Variation of the envelope and background across the window adds
order \(H\Delta\), under the stated slow-background assumptions.
Therefore a conservative window estimate is
\begin{equation}\label{eq:cosmo-window-error}
 \frac{|\langle p_\phi\rangle_\Delta|}
 {\langle\rho_\phi\rangle_\Delta}
 \lesssim \frac{1}{m\Delta}+\frac{H}{m}+H\Delta
 +\epsilon_{\rm anh} +\epsilon_{\rm ad},
\end{equation}
where \(\epsilon_{\rm anh}\) bounds the nonharmonic force correction.
Choosing \(m^{-1}\ll\Delta\ll H^{-1}\) makes both window errors small,
but does not generally make each of them as small as \(H/m\).

An instantaneous phase average in a multiple-scale expansion averages
over \(\Theta\) while holding the slow envelope fixed. At leading order
it sets \(\langle\cos^2\Theta\rangle=\langle\sin^2\Theta\rangle=1/2\).
This is the convention under which the local estimates
\(\langle p\rangle/\langle\rho\rangle=O(H/m)\) are used in the main text.
Laboratory or numerical finite windows must additionally account for their
endpoints and drift.

\subsection{The error in an integrated density law}

The averaged continuity equation gives
\begin{equation}\label{eq:cosmo-averaged-continuity-detail}
 \frac{\dd\log\bar\rho_\phi}{\dd N}
 =-3(1+\bar w_\phi),\qquad N=\log a.
\end{equation}
Consequently, over a finite interval,
\begin{equation}\label{eq:cosmo-density-integrated-error}
 \frac{\bar\rho_\phi(N)}{\bar\rho_\phi(N_0)}
 =e^{-3(N-N_0)}
 \exp\!\left[-3\int_{N_0}^{N}\bar w_\phi(s)\,\dd s\right].
\end{equation}
If \(|\bar w_\phi|\leq\varepsilon(s)\), the relative multiplicative
error is bounded by \(\exp(3\int\varepsilon\,\dd N)-1\). Thus the
background behaves like pressureless matter only when the accumulated
error is also controlled. A local \(O(H/m)\) estimate cannot be inserted
as a time-independent global relative error without this integration step.

The matter-like homogeneous limit is not the entire dark-matter problem.
Spatial gradients create scale-dependent pressure, coherent wave effects,
and a Jeans scale. The density fraction, initial perturbations, clustering,
and laboratory couplings must be matched together. Moreover, a scalar with
mass of order the current Hubble scale generally cannot simultaneously be
the same harmonic mode that oscillates rapidly enough to behave as cold
matter today. Distinct regimes of a potential or distinct fields require
an explicit construction.

\section{Independent propagation of the Friedmann constraint}
\label{app:cosmo-independent-constraint}

\subsection{Why density fractions are insufficient for this test}

When \(\Omega_m\) is defined as
\(1-\Omega_r-x^2-y^2\), the quantity
\(\Omega_m+\Omega_r+x^2+y^2-1\) vanishes by definition. It is useful as a
floating-point consistency diagnostic but does not independently test the
Einstein equation. A separate evolution of the expansion and energy
densities is needed.

Let \(H_i\) be the initial Hubble rate of the verification interval, and
introduce dimensionless variables
\begin{equation}\label{eq:cosmo-independent-variables}
 \varphi=\phi/\mpl,\quad p=\frac{\dd\varphi}{\dd N},\quad
 h=H/H_i,\quad
 r_m=\frac{\rho_m}{3\mpl^2H_i^2},\quad
 r_r=\frac{\rho_r}{3\mpl^2H_i^2}.
\end{equation}
For an exponential potential, write
\(U=U_i\exp[-\lambda(\varphi-\varphi_i)]\), where
\(U=V/(3\mpl^2H_i^2)\). Evolve the scalar equation, Raychaudhuri equation,
and separate conservation laws without imposing Friedmann at each step:
\begin{align}
 \varphi'&=p,
 \label{eq:cosmo-independent-phi}\\
 (\log h)'&=-\frac12\left(p^2+\frac{3r_m+4r_r}{h^2}\right)=:k,
 \label{eq:cosmo-independent-h}\\
 p'&=-3p+\frac{3\lambda U}{h^2}-kp,
 \label{eq:cosmo-independent-p}\\
 (\log r_m)'&=-3,\qquad(\log r_r)'=-4.
 \label{eq:cosmo-independent-densities}
\end{align}
The initial data satisfy Friedmann once. Thereafter the computed normalized
residual is
\begin{equation}\label{eq:cosmo-independent-residual}
 \mathcal C=1-\frac{p^2}{6}-\frac{U+r_m+r_r}{h^2}.
\end{equation}
No variable is defined as the remainder in this expression.

\subsection{Exact constraint propagation and numerical conditioning}

Define the unnormalized defect
\(D=h^2-p^2h^2/6-U-r_m-r_r\).
The scalar density derivative is
\begin{equation}\label{eq:cosmo-scalar-density-derivative}
 \left(\frac{p^2h^2}{6}+U\right)'=-p^2h^2.
\end{equation}
To check this, differentiate the kinetic term:
\(p p'h^2/3+p^2kh^2/3\). Insert the equation for \(p'\): the \(kp^2\)
terms cancel and the result is \(-p^2h^2+\lambda Up\).
The potential derivative \(U'=-\lambda Up\) cancels the remaining term.
Raychaudhuri gives \((h^2)'=-p^2h^2-3r_m-4r_r\). Combining this with
the two density derivatives yields
\begin{equation}\label{eq:cosmo-defect-propagation}
 D'=0.
\end{equation}
Thus exact initial satisfaction gives exact later satisfaction.

In floating-point integration, an accumulated absolute error in \(D\)
can remain roughly constant while \(h^2\) falls by many orders of
magnitude. The normalized residual \(D/h^2\) is then amplified. This
conditioning effect is not a violation of the analytic propagation theorem.
It is a reason to compare independently evolved variables and to specify
the verification interval rather than reporting an identically zero
density-fraction sum.

\subsection{Tolerance refinement and two formulations}

The independent system was initialized at \(N=-4\) from the same declared
background and evolved to \(N=0\). This late-time interval limits the
amplification of the absolute defect. The original autonomous formulation
was separately evolved with relative tolerance \(2\times10^{-12}\) and
absolute tolerance \(2\times10^{-14}\). The comparison does not fit a new
parameter or change the initial physical branch.

\begin{table}[htbp]
\centering
\caption{Independent synthetic cosmological tolerance study on
\(-4\leq N\leq0\). Errors are maxima on the common evaluation grid.}
\label{tab:cosmo-independent-tolerances}
\begin{tabular}{cccc}
\toprule
Relative tolerance & \(\max|\mathcal C|\) &
 \(\max|\Delta\Omega_\phi|\) & \(\max|\Delta H/H|\)\\
\midrule
\(10^{-7}\) & \(3.75\times10^{-5}\) & \(2.57\times10^{-5}\) & \(1.88\times10^{-5}\)\\
\(10^{-9}\) & \(8.91\times10^{-7}\) & \(6.10\times10^{-7}\) & \(4.48\times10^{-7}\)\\
\(10^{-11}\) & \(1.53\times10^{-8}\) & \(1.04\times10^{-8}\) & \(7.66\times10^{-9}\)\\
\bottomrule
\end{tabular}
\end{table}

Both the constraint residual and the difference between formulations
decrease as tolerances are tightened. This supports numerical consistency
for this regulated example. It is not a proof of a regulator-independent
cosmological model, and local ODE tolerances are not directly equal to
global observable errors.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{cosmology_independent_constraint.png}
\caption{Independent cosmological consistency calculation. Left:
Friedmann residual of the separately evolved Raychaudhuri and matter
system. Right: tolerance refinement of the residual, scalar fraction, and
normalized Hubble rate. The constraint is not imposed algebraically along
the independent trajectory. All inputs are synthetic.}
\label{fig:cosmo-independent-constraint}
\end{figure}

\section{Cross spectra with finite coherence and nuisance sources}
\label{app:cosmo-spectral-detail}

\subsection{Signal matrix and nonzero denominators}

For a scalar mode that is coherent over the instrument array, write the
frequency response as
\begin{equation}\label{eq:cosmo-calibrated-response}
 \widetilde y_i(f)=h_i(f)\widetilde s(f)+\widetilde n_i(f).
\end{equation}
We use the convention \(S_{ij}=\mathbb E[\widetilde y_i
\overline{\widetilde y_j}]\) per unit bandwidth. Then
\begin{equation}\label{eq:cosmo-spectral-outer-product}
 S^{\rm sig}_{ij}=h_i\overline{h_j}S_s.
\end{equation}
For \(S_s>0\) and \(h\ne0\) this matrix has rank one. If either vanishes,
its rank is zero. A ratio with reference channel \(r\) requires
\(h_r\ne0\); the denominator channel must also have \(h_j\ne0\).
Even when these coefficients are nonzero, a small estimated denominator
can produce a strongly biased ratio. It is usually preferable to fit the
spectral matrix directly.

For three nonzero channels, the phase-closure relation is
\begin{equation}\label{eq:cosmo-phase-closure}
 S^{\rm sig}_{12}S^{\rm sig}_{23}S^{\rm sig}_{31}
 =|h_1h_2h_3|^2S_s^3\geq0.
\end{equation}
This follows by writing out all three complex factors. The phases of the
transfer functions cancel. A resolved imaginary part of this product,
after noise treatment and transfer calibration, rejects the single-coherent-
source model. It does not by itself identify which physical assumption failed.

\subsection{Spatial coherence}

Separated instruments need not sample the same scalar realization.
A more general signal covariance is
\begin{equation}\label{eq:cosmo-spatial-coherence}
 S^{\rm sig}_{ij}=h_i\overline{h_j}S_s\gamma_{ij},
 \qquad \gamma_{ii}=1.
\end{equation}
The matrix \(\gamma\) is positive semidefinite and describes spatial and
temporal coherence. Rank one requires coherence compatible with a single
common mode over the array. For a nonrelativistic mode the coherence length
is of order \((mv)^{-1}\) in natural units, and its bandwidth is of order
\(mv^2\). The actual constants depend on the velocity distribution and the
definition of linewidth.

An observed higher rank can arise from multiple scalar modes, loss of
coherence, correlated instrument noise, or a failure of linear response.
It does not uniquely refute the existence of the scalar field. It refutes
the particular single-source approximation under which the rank-one
theorem was stated.

Cosmological evolution generally samples a homogeneous mean and its
long-wavelength perturbations, not the same stationary local time series
as a tabletop array. The cosmological interface is matching of coefficients,
potential, abundance, and perturbations. Shared field identity does not
require every cosmological observable to contain a laboratory-frequency
line.

\subsection{Environmental degeneracy and identifiability}

Let \(z\) denote monitored environmental variables. A useful joint model is
\begin{equation}\label{eq:cosmo-environmental-response}
 \widetilde{\mathbf y}=h\widetilde s+B\widetilde z+
 \widetilde{\boldsymbol\eta}.
\end{equation}
After conditioning on or modeling \(z\), the scalar response is identifiable
only if its calibrated vector \(h\) is not in the nuisance response span
at the tested frequency. If \(h=Bc\), an environmental fluctuation with
amplitude \(c\widetilde s\) produces identical observations. No spectral
rank test can resolve that degeneracy without another measurement or an
independent physical prior.

A test should therefore fix the coefficient vector before the search,
include environmental and calibration channels, and compare the scalar
model against nuisance alternatives. The outer-product identity is a
general property of a single latent source; its potential physical novelty
comes from a separately derived coupling vector and a successful prediction
in channels not used to determine that vector.

\section{A joint cosmological and laboratory matching problem}
\label{app:cosmo-joint-matching}

\subsection{Abundance and amplitude are additional data}

For a locally harmonic scalar oscillation with amplitude \(\phi_0\), the
cycle-averaged density is
\begin{equation}\label{eq:cosmo-local-amplitude-density}
 \rho_\phi=\frac12m^2\phi_0^2,
 \qquad \frac{\phi_0}{\mpl}=\frac{\sqrt{2\rho_\phi}}{m\mpl}.
\end{equation}
Combining this with an independently computed clock coefficient gives a
conditional signal amplitude \(|d_i|\sqrt{2\rho_\phi}/(m\mpl)\).
Neither the local abundance nor the occupation of the mode follows from
the existence of an equilibrium reference measure. If the scalar is only a
fraction of the dark matter, the local amplitude scales with the square
root of that fraction, subject to its clustering model.

A detection of a line can constrain the product of coupling and amplitude.
It does not separately determine coupling, mass abundance, and transfer
efficiency. Multiple independently calibrated instruments, external
abundance information, or a controlled source can resolve some of these
degeneracies. The same parameters must also satisfy cosmological and
fifth-force bounds, including composition dependence.

\subsection{The physical meaning of a null experiment}

If a predicted signal vector is nonzero and the experiment has sufficient
bandwidth and sensitivity, a null result constrains that matched branch.
If matching permits all relevant coefficients to vanish, the absence of a
signal cannot reject the general variational architecture. An informative
prediction therefore requires a nonzero coefficient with an uncertainty
bound, not only a formula containing an arbitrary free coupling.

Likewise, a potential chosen to reproduce the background expansion is not
a solution to the cosmological-constant problem. Adding a constant \(C\)
to \(V\) leaves \(V'\) unchanged but shifts the metric source by
\(-Cg_{\mu\nu}\). The scalar equation and the gravitational equation
therefore respond differently to this change. Matching the observed
expansion requires a renormalized vacuum-energy input unless an additional
mechanism fixes it.

\subsection{Time variables and stochastic coarse graining}

The cosmic proper time in the FLRW equations is fixed by the Lorentzian
metric. The time parameter of an auxiliary stochastic sampler or an
optimal-control relaxation need not be the same physical time. Connecting
them requires an operational calibration or a dynamical derivation.
The statement \(m/H\gg1\) compares two physical Lorentzian frequencies;
it cannot use an uncalibrated stochastic relaxation rate in place of \(m\).

This distinction also applies to numerical data. An ODE integration of the
effective cosmological branch and a Gibbs sampler for regulated master
configurations answer different questions. Their compatibility must be
checked through the matched action and observable map, not by equating
their iteration counters. The five-paper programme has one architecture,
but each physical interpretation requires its own explicit interface.

\section{Further controlled dark-sector examples}
\label{app:cosmo-dark-examples}

\subsection{A monomial potential and its averaged equation of state}

Consider a homogeneous oscillation in \(V(\phi)=\lambda_n|\phi|^n/n\),
where \(n>0\), \(\lambda_n>0\), and the amplitude is in a regime with
oscillation period much shorter than the Hubble time. For one undamped
period, \(\langle(\phi\dot\phi)^{\displaystyle\cdot}\rangle=0\).
The equation \(\ddot\phi=-V'(\phi)\) therefore gives
\begin{equation}\label{eq:cosmo-monomial-virial}
 \langle\dot\phi^2\rangle=\langle\phi V'(\phi)\rangle
 =n\langle V\rangle.
\end{equation}
Since \(\bar\rho=\langle\dot\phi^2\rangle/2+\langle V\rangle\) and
\(\bar p=\langle\dot\phi^2\rangle/2-\langle V\rangle\), their ratio is
\begin{equation}\label{eq:cosmo-monomial-w}
 \bar w=\frac{n-2}{n+2}.
\end{equation}
The associated leading continuity law is
\begin{equation}\label{eq:cosmo-monomial-density}
 \bar\rho\propto a^{-6n/(n+2)}.
\end{equation}
For \(n=2\) it gives matter-like dilution; for \(n=4\) it gives
radiation-like dilution. For a slowly damped cosmological orbit, the
endpoint and background errors discussed above must be retained. A
nonsmooth potential at the origin requires a suitable weak interpretation
and cannot automatically use the smooth WKB hypotheses.

These examples show that an equilibrium-selected potential is not enough
to fix the effective cosmological equation of state. The local shape of
that potential, the populated orbit, and its time-scale separation matter.
Consequently, a predicted cosmological history requires a matched potential
and initial-state prescription, not just a general minimization principle.

\subsection{A constant plus an oscillating component}

One field can carry two different stress contributions without having a
single oscillation mass in two incompatible regimes. For
\begin{equation}\label{eq:cosmo-constant-plus-oscillation}
 V(\phi)=V_0+\frac12m^2\phi^2,
\end{equation}
the scalar equation is independent of \(V_0\), while
\begin{equation}\label{eq:cosmo-split-stress}
 \rho_\phi=V_0+\rho_{\rm osc},\qquad
 p_\phi=-V_0+p_{\rm osc}.
\end{equation}
If \(m\gg H\), the averaged oscillating contribution is approximately
pressureless. At leading averaging order the expansion obeys
\begin{equation}\label{eq:cosmo-constant-plus-matter-hubble}
 3\mpl^2H^2=\rho_{r0}a^{-4}
 +(\rho_{m0}+\rho_{{\rm osc},0})a^{-3}+V_0.
\end{equation}
This reproduces the form of a flat matter--radiation--vacuum background
after the independent density parameters are supplied. It does not predict
them. In particular, \(V_0\) remains subject to quantum vacuum-energy
renormalization. Rewriting the two components as stress of one field does
not solve the cosmological-constant problem.

The full perturbations need not be identical to those of collisionless
cold matter plus a constant vacuum. The oscillating field has gradient
stress, a finite wave scale, and possibly nonuniversal laboratory couplings.
These differences, rather than the background equation alone, provide the
useful discriminating observables.

\subsection{No ghost, no gradient instability, and no tachyon are different}

A canonical quadratic scalar action on an FLRW background contains
\begin{equation}\label{eq:cosmo-scalar-quadratic-distinction}
 S^{(2)}=\frac12\int a^3\left[
 (\delta\dot\phi)^2-a^{-2}|\nabla\delta\phi|^2
 -m_{\rm eff}^2(\delta\phi)^2\right]\dd t\,\dd^3x
\end{equation}
when metric mixing is either included consistently or neglected in a
specified test-field limit. The positive time-derivative coefficient
excludes a scalar ghost in that branch. The positive spatial-gradient
coefficient gives sound speed one and excludes a high-frequency gradient
instability. Neither conclusion fixes the sign of \(m_{\rm eff}^2\).

For \(m_{\rm eff}^2<0\), sufficiently long-wavelength modes can grow even
though both kinetic coefficients have the conventional sign. If metric and
matter perturbations mix, the physical scalar eigenmodes must be obtained
after solving the constraints. Thus a stable background requires appropriate
mass and mixing conditions in addition to a positive kinetic term.
This distinction is particularly relevant near a vacuum selected by an
effective potential: a local minimum, physical pole stability, and positivity
of the full constrained kinetic form are separate checks.

\section{Harmonics and higher-order responses of a shared scalar}
\label{app:cosmo-higher-order-response}

\subsection{A nonlinear observable can contain twice the scalar frequency}

The rank-one theorem assumes linear response. Let
\(s=\phi/\mpl\) and expand an independently calibrated observable as
\begin{equation}\label{eq:cosmo-quadratic-response}
 y_i=d_i s+e_i(s^2-\langle s^2\rangle)+n_i
 +O(s^3).
\end{equation}
For a coherent scalar \(s(t)=s_0\cos(\omega t+\delta)\), the signal is
\begin{equation}\label{eq:cosmo-harmonic-response}
 y_i^{\rm sig}(t)=d_i s_0\cos(\omega t+\delta)
 +\frac{e_i s_0^2}{2}\cos(2\omega t+2\delta).
\end{equation}
The fundamental and second harmonic have different amplitude scaling.
If \(d_i\ne0\), their amplitudes satisfy
\begin{equation}\label{eq:cosmo-harmonic-amplitude-ratio}
 \frac{A_{i,2}}{A_{i,1}^2}=\frac{e_i}{2d_i^2},
\end{equation}
with signs and phases defined by the calibrated transfer functions.
This removes the unknown scalar amplitude at leading order. A channel
with \(d_i=0\) can respond only at the second harmonic at this order;
its absence at the fundamental would not refute a scalar signal.

The relation is conditional on the response expansion, coherence, and
independent coefficient determination. Harmonic distortion in an instrument
or a common environmental source can imitate it. A physical interpretation
requires calibration runs and nuisance-channel comparisons.

\subsection{Gaussian fluctuations and a calculable bispectrum}

For zero-mean stationary Gaussian \(s\), the three-point function of the
linear response vanishes. A quadratic response generates a connected
three-point function. Wick's identity gives
\begin{equation}\label{eq:cosmo-wick-three-response}
 \langle s(t_1)s(t_2)[s(t_3)^2-\langle s^2\rangle]\rangle
 =2C(t_1-t_3)C(t_2-t_3),
\end{equation}
where \(C\) is the scalar covariance. The subtracted term cancels the
pairing of \(s(t_1)\) with \(s(t_2)\); the two remaining pairings are equal.

For real instantaneous \(d_i,e_i\), define the bispectral density by the
connected expectation of Fourier amplitudes at \(f_1,f_2\), and the
complex conjugate amplitude at \(f_1+f_2\). At leading order in the
quadratic coefficients,
\begin{align}
 B_{ijk}(f_1,f_2)=2\bigl[&d_i d_j e_k P(f_1)P(f_2)
 +e_i d_j d_k P(f_2)P(f_1+f_2)\notag\\
 &+d_i e_j d_k P(f_1)P(f_1+f_2)\bigr]+O(e^3),
 \label{eq:cosmo-bispectral-response}
\end{align}
where \(P=S_s\). There is no order-\(e^2\) term for a zero-mean Gaussian
field, since it would involve an odd fifth moment. The order-\(e^3\)
term comes from three quadratic responses. Correlated non-Gaussian
instrument noise would add its own bispectrum and must be modeled.

The power spectrum also changes. If the quadratic truncation is used as
the exact response model, its signal matrix is
\begin{equation}\label{eq:cosmo-quadratic-spectrum}
 S^{\rm sig}_{ij}(f)=d_i d_jP(f)
 +2e_i e_j\int_\R P(\xi)P(f-\xi)\,\dd\xi.
\end{equation}
The mixed linear--quadratic terms vanish by the Gaussian third-moment
identity. Unless the coefficient vectors \(d\) and \(e\) are parallel,
this matrix can have rank two even though there is only one physical scalar.
This is why a rank greater than one rejects the linear single-source
approximation rather than every single-field theory.

\subsection{A prediction hierarchy rather than an uncalibrated signal claim}

The linear cross-spectral ratios, the harmonic amplitude ratio, and the
bispectral relation test different orders of the same declared response
model. Their coefficients should be matched from the effective action or
determined in separate calibration data. A coefficient fitted directly to
the candidate signal cannot be counted again as an independent prediction.

The useful experimental sequence is to establish transfer functions and
noise models, test a held-out linear relation, and then use the fixed
quadratic coefficients to test harmonics or three-channel higher moments.
The same scalar abundance and mass must remain compatible with the
cosmological branch and fifth-force bounds. These relations are additional
falsifiable consequences of a matched branch, not evidence that such a
signal has already been seen or that the underlying architecture uniquely
selects the observed parameters.

\section{A calibrated multi-instrument likelihood}
\label{app:cosmo-calibrated-likelihood}

\subsection{A model with one unknown signal amplitude}

To turn a response relation into a statistical test, fix a frequency band,
the transfer vector \(h\), and a positive definite noise covariance \(C\)
using independent calibration. Suppose \(K\) independent positive-frequency
Fourier vectors \(Y_k\) have a centered circular complex Gaussian law with
covariance
\begin{equation}\label{eq:cosmo-likelihood-covariance}
 \Sigma(A)=C+A hh^\dagger,\qquad A\geq0.
\end{equation}
The normalization of the Fourier transform and bandwidth is absorbed into
\(C\) and \(A\). This model applies to a stochastic narrowband scalar,
not automatically to a deterministic sinusoid with unknown phase. Define
\begin{equation}\label{eq:cosmo-whitened-sensitivity}
 q=h^\dagger C^{-1}h>0,\qquad z_k=h^\dagger C^{-1}Y_k.
\end{equation}
The matrix determinant lemma and the rank-one inverse identity give
\begin{align}
 \frac{\det\Sigma(A)}{\det C}&=1+Aq,
 \label{eq:cosmo-determinant-lemma}\\
 \Sigma(A)^{-1}&=C^{-1}
 -\frac{A}{1+Aq}C^{-1}hh^\dagger C^{-1}.
 \label{eq:cosmo-rank-one-inverse}
\end{align}
Both identities can also be checked by whitening with \(C^{-1/2}\): there
is one eigenvalue \(1+Aq\) and all orthogonal eigenvalues are one.

Up to a constant independent of \(A\), the negative log likelihood is
\begin{equation}\label{eq:cosmo-amplitude-log-likelihood}
 \mathcal L(A)=K\log(1+Aq)
 -\frac{A}{1+Aq}\sum_{k=1}^K|z_k|^2.
\end{equation}
Differentiation gives
\begin{equation}\label{eq:cosmo-likelihood-derivative}
 \mathcal L'(A)=\frac{Kq}{1+Aq}
 -\frac{\sum_k|z_k|^2}{(1+Aq)^2}.
\end{equation}
Multiplying by the positive denominator shows that the derivative has the
sign of \(Kq(1+Aq)-\sum_k|z_k|^2\), an increasing affine function of
\(A\). Therefore the constrained maximum-likelihood amplitude is
\begin{equation}\label{eq:cosmo-amplitude-estimator}
 \widehat A=\max\left\{0,
 \frac{K^{-1}\sum_k|z_k|^2-q}{q^2}\right\}.
\end{equation}
This derivation is transparent about what is fixed and what is fitted. If
the coupling vector or noise covariance is fitted using the same candidate
line, this one-parameter likelihood no longer describes the experiment.

\subsection{An exact sampling null in the declared Gaussian model}

Under \(A=0\), each \(z_k\) is circular complex normal with variance
\(q\). Hence \(|z_k|^2/q\) has an exponential distribution of mean one.
Independence gives
\begin{equation}\label{eq:cosmo-gamma-null}
 W=\frac1q\sum_{k=1}^K|z_k|^2
 \sim\operatorname{Gamma}(K,1).
\end{equation}
This supplies an exact one-band tail probability under the specified model.
It avoids treating the boundary parameter \(A=0\) as an unrestricted
regular parameter in a naive asymptotic chi-squared test.

Overlapping spectral segments are not independent. Searching many bands
also changes the false-alarm probability. The experiment must use an
effective sampling model justified for its windows and segments, or a
separate null simulation preserving their correlations. Estimated noise
covariance, non-Gaussian disturbances, and uncertain transfer functions
require additional nuisance parameters. None of these uncertainties is
removed by reproducing a fixed-seed signal injection.

For an interior amplitude, the Fisher information of this complex Gaussian
model is
\begin{equation}\label{eq:cosmo-amplitude-fisher-information}
 I_{AA}=K\left(\frac{q}{1+Aq}\right)^2.
\end{equation}
The result follows from
\(I_{AA}=K\Tr[\Sigma^{-1}(hh^\dagger)
\Sigma^{-1}(hh^\dagger)]\) and
\(h^\dagger\Sigma^{-1}h=q/(1+Aq)\). The corresponding interior
variance lower bound is \((1+Aq)^2/(Kq^2)\); at the boundary the usual
unbiased regular-estimator interpretation must be reconsidered.

\subsection{Nuisance directions and experiment design}

Suppose columns of \(B\) describe independently calibrated environmental
response directions. The noise-weighted orthogonal scalar component is
\begin{equation}\label{eq:cosmo-nuisance-projection}
 h_\perp=h-B(B^\dagger C^{-1}B)^{-1}B^\dagger C^{-1}h,
\end{equation}
when these columns are independent; a suitable pseudoinverse is used
otherwise. Its information weight is
\(q_\perp=h_\perp^\dagger C^{-1}h_\perp\). If \(q_\perp=0\), the
calibrated scalar response lies in the nuisance span and that array cannot
separate the two using these measurements alone.

For independent instrumental noise, \(q=\sum_i|h_i|^2/C_{ii}\).
This formula explains why adding a well-calibrated channel can improve a
search, but also why a nominally large array may give little gain when
its noise is strongly correlated or its responses are redundant with
environmental monitors. A useful design maximizes independent response
information while controlling transfer uncertainty, rather than maximizing
the number of instruments without regard to their physical couplings.

This likelihood completes a concrete statistical interface for the
conditional laboratory relations. It is an inference procedure within a
matched effective branch, not an additional derivation of the scalar's
microscopic origin. Agreement with the relation becomes persuasive only
when the measured coefficient vector, frequency, coherence, nuisance
response, and cosmological abundance are mutually consistent.

\section{Constraint-supported initial laws and physical information loss}
\label{app:cosmo-constraint-supported-law}

\subsection{A smooth unconstrained density cannot be conditioned naively}

The initial Friedmann condition defines a hypersurface, not a region of
positive five-dimensional volume. For the uncoupled spatially flat branch
write
\begin{equation}\label{eq:cosmo-initial-shell}
 \mathcal C(\phi,\dot\phi,\rho_m,\rho_r,H)
 =3\mpl^2H^2-\frac12\dot\phi^2-V(\phi)-\rho_m-\rho_r=0.
\end{equation}
A generic smooth probability density in these five variables assigns this
surface probability zero. The expression ``condition on \(\mathcal C=0\)''
therefore needs a surface prescription or an explicit constraint-solving
map. It is not an ordinary division by the probability of that event.

One simple expanding-branch prescription begins with a probability law
\(\nu\) for \(z=(\phi,\dot\phi,\rho_m,\rho_r)\), supported where
the total density is nonnegative and the effective coefficients are
regular. Define
\begin{equation}\label{eq:cosmo-constraint-sampling-map}
 I_+(z)=\left(z,
 \sqrt{\frac{\dot\phi^2/2+V(\phi)+\rho_m+\rho_r}{3\mpl^2}}\right),
 \qquad \nu_+=(I_+)_\#\nu.
\end{equation}
Then \(\nu_+\) is automatically supported on \(\mathcal C=0\).
The minus root gives a separate contracting-branch prescription. Choosing
their mixture weights is additional initial-state input. A smooth cutoff
condition \(|\mathcal C|\leq\epsilon\), followed by normalization and
\(\epsilon\to0\), is another prescription. When the gradient of
\(\mathcal C\) is nonzero, the coarea formula weights the limiting surface
law by \(1/|\nabla\mathcal C|\) relative to surface area. It need not give
the same law as \eqref{eq:cosmo-constraint-sampling-map}.

\begin{proposition}[Conditional propagation of a constrained probability law]
\label{prop:cosmo-law-propagation}
Suppose the effective equations have a measurable, unique flow \(U_t\)
on the support of \(\nu_+\) up to a specified common exit time, and their
constraint identity is \(\dot{\mathcal C}=0\), as in
Proposition~\ref{prop:constraint-propagation}. Then
\(\nu_t=(U_t)_\#\nu_+\) remains supported on the constraint surface
through that interval. This construction gives neither a preferred
initial law nor a continuation beyond the exit time.
\end{proposition}

\begin{proof}
For each initial point in the declared domain, the constraint identity
has the exact solution
\begin{equation}\label{eq:cosmo-shell-path-solution}
 \mathcal C(t)=\mathcal C(t_i).
\end{equation}
Since \(\mathcal C(t_i)=0\) on the support of \(\nu_+\), its image
under \(U_t\) also satisfies \(\mathcal C=0\). A measurable pushforward
therefore assigns the complement of the constraint surface measure zero.
Existence and uniqueness of \(U_t\) are hypotheses, and the argument does
not extend them. Likewise, it does not compare different choices of \(\nu\).
\end{proof}

For inhomogeneous data one must also impose the Hamiltonian and momentum
constraints of the chosen covariant theory. A homogeneous Friedmann
construction cannot replace that elliptic constraint problem. This is a
precise boundary between an initial cosmological ensemble and a full
theory of cosmic creation.

\subsection{Unresolved information is carried by conditional fibres}

On a standard Borel regulated space, a measurable observation map admits
a regular conditional law, up to the usual almost-everywhere ambiguity.
Its disintegration reads
\begin{equation}\label{eq:cosmo-observation-disintegration}
 \nu(\dd x)=\int_{\mathcal X_{\rm obs}}
 \nu(\dd x\mid y)\,\nu_{\rm obs}(\dd y),
 \qquad \nu_{\rm obs}=\mathcal O_\#\nu.
\end{equation}
Here \(\nu(\cdot\mid y)\) is concentrated on the fibre
\(\mathcal O^{-1}(\{y\})\) for almost every observed \(y\).
An observation fails to determine microscopic fields when this conditional
law is nontrivial. This is an information statement within one declared
state space; it establishes neither a second spacetime nor a holographic
duality. Nontrivial fibres can occur in ordinary laboratory coarse graining
without any boundary gravitational theory.

\section{Renormalized vacuum stress and heavy-threshold matching}
\label{app:cosmo-renormalized-vacuum}

\subsection{One physical vacuum coefficient must not be counted twice}

At a declared renormalization scale \(\mu\), separate a field-independent
vacuum counterterm from the renormalized scalar potential. In one
consistent convention,
\begin{equation}\label{eq:cosmo-renormalized-effective-action}
 \Gamma_{\rm eff}=\int\sqrt{-g}\left[
 \frac{\mpl^2}{2}R-\rho_{\rm vac}(\mu)
 -V_{\rm ren}(\phi;\mu)-\frac12(\nabla\phi)^2
 +\cdots\right]\dd^4x.
\end{equation}
If \(V_{\rm ren}\) already includes a loop vacuum term, that term must
not be added again as an independent \(\Lambda_{\rm loop}^{\rm matched}\).
At a stationary background \(\phi_*\), the matched physical constant is
\begin{equation}\label{eq:cosmo-vacuum-no-double-count}
 \Lambda_{\rm eff}=\frac{\rho_{\rm vac}(\mu)
 +V_{\rm ren}(\phi_*;\mu)}{\mpl^2},
\end{equation}
with any gravitational bare term included in \(\rho_{\rm vac}\).
Alternative bookkeeping is equivalent only when the same contribution
appears once. The field equation determines a stationary point through
\(V_{\rm ren}'(\phi_*;\mu)=0\); it does not determine the additive
coefficient \(\rho_{\rm vac}\).

\subsection{A threshold calculation displays the missing input}

For a weakly coupled particle with mass \(M(\phi)\), signed multiplicity
\(n\) (negative for fermions), and a specified subtraction scheme, its
one-loop local potential contribution has the form
\cite{ColemanWeinberg1973}
\begin{equation}\label{eq:cosmo-heavy-loop-vacuum}
 \Delta V(\phi;\mu)=\frac{n M(\phi)^4}{64\pi^2}
 \left[\log\frac{M(\phi)^2}{\mu^2}-c\right].
\end{equation}
The constant \(c\) is scheme dependent; gauge contributions require the
appropriate complete gauge-fixed calculation and a physical matching
prescription. Even a field-independent \(M\) contributes an order-\(M^4\)
threshold to vacuum stress. At fixed leading-order mass,
\begin{equation}\label{eq:cosmo-heavy-loop-scale-derivative}
 \mu\frac{\partial\Delta V}{\partial\mu}
 =-\frac{n M^4}{32\pi^2}.
\end{equation}
The running vacuum coefficient and other counterterms cancel this scale
dependence in the matched effective action to the calculated order.
They do not fix the finite physical value. Near the threshold the
effective description also needs decoupling matching; continuation of one
mass-independent formula to all energies is not a decoupling proof.

This shows why a common equilibrium principle is insufficient by itself.
For a fixed reference volume, shifting an equilibrium energy by a constant
\(C_E\) changes its partition function by \(e^{-C_E/\theta}\) and leaves its
normalized Gibbs law unchanged. In the covariant action, however,
\begin{equation}\label{eq:cosmo-constant-stress-shift-detail}
 \Delta\Gamma=-C\int\sqrt{-g}\,\dd^4x,
 \qquad \Delta T_{\mu\nu}=-C g_{\mu\nu}.
\end{equation}
The normalization cancellation takes place at fixed reference geometry;
it cannot be used to discard the metric variation of spacetime volume.
A successful mechanism would have to fix the finite coefficient and
remain stable under \eqref{eq:cosmo-heavy-loop-vacuum}. That mechanism is
not supplied by minimizing the scalar potential or by normalizing a
probability measure. In \eqref{eq:cosmo-constant-stress-shift-detail},
\(C\) is an energy density of mass dimension four; its integral over a
fixed spatial reference volume is the corresponding energy shift \(C_E\).

\subsection{Heavy-field decoupling and the coefficients that survive matching}
\label{sec:cosmo-decoupling-interface}

A low-energy prediction should be stable when heavy degrees of freedom
are removed, but that does not mean that every heavy-field contribution
vanishes. Appelquist and Carazzone \cite{AppelquistCarazzone1975} establish
decoupling of heavy fields from low-momentum amplitudes apart from
renormalization effects under the hypotheses of their perturbative
renormalizable setting. The useful lesson for the present effective branch
is to match the relevant and marginal coefficients first, and only then
organize the remaining effects in inverse powers of a heavy mass. A mass
made large by simultaneously increasing a coupling, strong coupling,
anomalies, and backgrounds with frequencies near that mass require separate
analysis; none is covered by the simple derivative expansion below.

An explicit regulated example fixes both signs and dimensions. On a flat
Euclidean reference domain with periodic boundaries, let \(X\) be a heavy
real scalar, \(\phi\) a light real scalar, and \(M_h>0\). Take
\begin{equation}\label{eq:cosmo-heavy-scalar-gaussian-action}
 S_E[X,\phi]=S_{E,\ell}[\phi]
 +\frac12\langle X,K_hX\rangle
 +\frac{g_h}{2}\langle X,\phi^2\rangle,
 \qquad K_h=M_h^2-\nabla^2.
\end{equation}
The inner product integrates over the reference domain. Both fields have
mass dimension one, and \(g_h\) has dimension one. Since \(K_h\) is
positive, completing the square gives
\begin{align}
 \frac12\langle X,K_hX\rangle+\frac{g_h}{2}\langle X,\phi^2\rangle
 &=\frac12\left\langle
 X+\frac{g_h}{2}K_h^{-1}\phi^2,
 K_h\left(X+\frac{g_h}{2}K_h^{-1}\phi^2\right)
 \right\rangle\notag\\
 &\quad-\frac{g_h^2}{8}\langle\phi^2,K_h^{-1}\phi^2\rangle.
 \label{eq:cosmo-heavy-square-completion}
\end{align}
Fix a mass scale \(\mu_h>0\) for the Gaussian measure in orthonormal
regulated modes. With this convention Gaussian integration produces
\begin{equation}\label{eq:cosmo-heavy-exact-effective-action}
 S_{E,\rm eff}[\phi]=S_{E,\ell}[\phi]
 -\frac{g_h^2}{8}\langle\phi^2,K_h^{-1}\phi^2\rangle
 +\frac12\log\det(K_h/\mu_h^2).
\end{equation}
At a finite regulator the logarithm acts on a dimensionless determinant.
Changing \(\mu_h\) gives an additive shift at fixed mode count.
Its dependence on
volume and geometry must not be dropped when deriving gravitational
stress; treating it as a fixed normalization is legitimate only for the
corresponding fixed-background nongravitational observables.

Let \(f=\phi^2\), and suppose its Fourier support satisfies
\(|p|\leq E\ll M_h\). This is a bound on the composite source, not only
on individual \(\phi\) modes. The exact multiplier identity is
\begin{equation}\label{eq:cosmo-heavy-resolvent-remainder}
 \frac{1}{M_h^2+p^2}
 =\frac1{M_h^2}-\frac{p^2}{M_h^4}
 +\frac{p^4}{M_h^4(M_h^2+p^2)}.
\end{equation}
Substituting it into \eqref{eq:cosmo-heavy-exact-effective-action} and
integrating by parts gives the local terms
\begin{equation}\label{eq:cosmo-heavy-local-operators}
 -\frac{g_h^2}{8M_h^2}\int\phi^4\,\dd^4x
 +\frac{g_h^2}{8M_h^4}\int|\nabla(\phi^2)|^2\,\dd^4x,
\end{equation}
with a remainder \(\mathcal R_h\) satisfying
\begin{equation}\label{eq:cosmo-heavy-action-error-bound}
 -\frac{g_h^2E^4}{8M_h^6}\|f\|_2^2
 \leq\mathcal R_h\leq0.
\end{equation}
The bound follows term by term from the nonnegative remainder multiplier
in \eqref{eq:cosmo-heavy-resolvent-remainder}; multiplication by the
negative prefactor gives the stated sign. The retained derivative operator
has mass dimension six and coefficient of dimension minus two. It is
not a dissipative term, and truncating the derivative series does not
authorize treating it as a fundamental theory at arbitrary momentum.

If the light potential contains \(\lambda_\ell\phi^4/4\), the tree-level
matched quartic is
\begin{equation}\label{eq:cosmo-heavy-quartic-matching}
 \lambda_{\rm eff}=\lambda_\ell-\frac{g_h^2}{2M_h^2}.
\end{equation}
For this Gaussian-heavy-field example, \(K_h^{-1}\preceq M_h^{-2}\)
shows why \(\lambda_\ell>g_h^2/(2M_h^2)\), a nonnegative light mass
term, and the appropriate positive light kinetic term provide a sufficient
boundedness condition. If that condition is absent, the negative quartic
correction is not evidence of a new stable vacuum. Additional interactions
or a restricted field range must be specified. In models with further
heavy interactions, stability of the complete potential is an independent
requirement.

Loop matching also modifies unsuppressed coefficients. For one heavy real
scalar with field-dependent mass
\(M_X^2(\phi)=M_h^2+\eta\phi^2\), the flat-background one-loop
contribution in the same subtraction convention as
\eqref{eq:cosmo-heavy-loop-vacuum} is
\begin{equation}\label{eq:cosmo-heavy-field-dependent-loop}
 \Delta V(\phi)=\frac{(M_h^2+\eta\phi^2)^2}{64\pi^2}
 \left[\log\frac{M_h^2+\eta\phi^2}{\mu^2}-\frac32\right].
\end{equation}
The expansion requires \(|\eta|\phi^2/M_h^2\ll1\) and perturbative
control. Differentiating \(x^2[\log(x/\mu^2)-3/2]\) once gives
\(2x[\log(x/\mu^2)-1]\). Therefore the constant and the correction
to the coefficient of \(\phi^2/2\) are
\begin{align}
 \Delta V(0)&=\frac{M_h^4}{64\pi^2}
 \left[\log\frac{M_h^2}{\mu^2}-\frac32\right],
 \label{eq:cosmo-decoupling-vacuum-threshold}\\
 \delta m_\phi^2&=\frac{\eta M_h^2}{16\pi^2}
 \left[\log\frac{M_h^2}{\mu^2}-1\right].
 \label{eq:cosmo-decoupling-mass-threshold}
\end{align}
Finite counterterms and the matching prescription specify how these
pieces combine with renormalized input coefficients. They are not separate
observable vacuum energies to be counted twice. Curved-background local
matching can likewise shift the coefficient of \(R\) by terms of order
\(M_h^2\), subject to the declared nonminimal couplings and subtraction
scheme. The flat-space decoupling theorem alone does not determine those
gravitational coefficients. In particular, suppression of higher-dimension
operators by \(E/M_h\) does not remove the cosmological-constant or
light-scalar naturalness problems.

For the unified programme, the concrete workflow is matching at
\(\mu\simeq M_h\), evolution of the matched coefficients to the
cosmological and laboratory scales, and propagation of both matching and
truncation errors to the observables. The remaining inputs include the
heavy spectrum, couplings, renormalization conditions, initial abundance,
and instrument transfers. Once fixed independently, they can constrain a
held-out relation between cosmological growth and a laboratory response.
Fitting those coefficients to the same relation is calibration, not an
additional prediction. The classical decoupling method makes this
interface calculable within its regime, without selecting a unique
ultraviolet completion or a unique vacuum density.

\section{From a quadratic scalar to a conditional structure-formation test}
\label{app:cosmo-schrodinger-poisson}

\subsection{Nonrelativistic reduction with physical cosmological time}

Assume a canonical real scalar of mass \(m>0\), weak Newtonian potential
\(\Phi_N\), negligible decay and self-interaction, and
\(H/m\ll1\), \(k/(am)\ll1\). The Poisson reduction below additionally
requires a subhorizon wavelength, \(k/a\gg H\). Set
\begin{equation}\label{eq:cosmo-slow-envelope}
 \phi(t,\mathbf x)=\frac{1}{\sqrt{2m}}
 \left[\psi(t,\mathbf x)e^{-\mathrm i mt}
 +\psi(t,\mathbf x)^*e^{\mathrm i mt}\right],
 \qquad |\dot\psi|\ll m|\psi|.
\end{equation}
Insert this into the Klein--Gordon equation and retain the coefficient of
\(e^{-\mathrm i mt}\). The terms \(-m^2\psi\) and \(+m^2\psi\)
cancel. Neglecting \(\ddot\psi\) against \(m\dot\psi\), and retaining
the leading Hubble and spatial terms, gives
\begin{equation}\label{eq:cosmo-envelope-schrodinger}
 \mathrm i\left(\partial_t+\frac32H\right)\psi
 =-\frac{\nabla^2\psi}{2ma^2}+m\Phi_N\psi.
\end{equation}
Cycle averaging gives \(\rho_\phi=m|\psi|^2\) at this order: each of
the averaged kinetic and potential terms contributes
\(m|\psi|^2/2\). The expansion and approximation use Lorentzian proper
time, not an auxiliary sampling time.

Where \(\rho_\phi>0\), write
\(\psi=\sqrt{\rho_\phi/m}\,e^{\mathrm i\vartheta}\) and define
\(\mathbf v=\nabla\vartheta/(ma)\). Separating the imaginary and real
parts of \eqref{eq:cosmo-envelope-schrodinger} gives
\begin{align}
 \dot\rho_\phi+3H\rho_\phi
 +a^{-1}\nabla\cdot(\rho_\phi\mathbf v)&=0,
 \label{eq:cosmo-envelope-continuity}\\
 \dot{\mathbf v}+H\mathbf v
 +a^{-1}(\mathbf v\cdot\nabla)\mathbf v
 &=-a^{-1}\nabla\Phi_N
 +\frac{1}{2m^2a^3}\nabla
 \left(\frac{\nabla^2\sqrt{\rho_\phi}}{\sqrt{\rho_\phi}}\right).
 \label{eq:cosmo-envelope-euler}
\end{align}
The last term is gradient stress inherited from the scalar field. It is
not a new phenomenological viscosity and does not represent dissipative
entropy production. At nodes of \(\psi\), the velocity representation
can fail, while the envelope equation remains the better variable.

\subsection{The Jeans scale follows from the perturbation equation}

For a scalar-dominated matter-like background, let
\(\rho_\phi=\bar\rho_\phi(1+\delta)\) and keep first order in \(\delta\),
\(\mathbf v\), and \(\Phi_N\). Poisson's equation is
\(\nabla^2\Phi_N=4\pi G a^2\bar\rho_\phi\delta\). Since
\(\sqrt{1+\delta}=1+\delta/2+O(\delta^2)\), the gradient-stress term is
\(\nabla\nabla^2\delta/(4m^2a^3)\). The continuity equation gives
\(\dot\delta=-a^{-1}\nabla\cdot\mathbf v\). Differentiate once,
substitute the divergence of the Euler equation, and Fourier transform
\(\nabla^2\to-k^2\). The result is
\begin{equation}\label{eq:cosmo-scalar-growth-derived}
 \ddot\delta_k+2H\dot\delta_k
 +\left(\frac{k^4}{4m^2a^4}-4\pi G\bar\rho_\phi\right)\delta_k=0.
\end{equation}
Comparison with a pressure term \(c_{s,\rm eff}^2 k^2/a^2\) yields
\begin{equation}\label{eq:cosmo-jeans-derived}
 c_{s,\rm eff}^2=\frac{k^2}{4m^2a^2},\qquad
 k_J=a(16\pi G\bar\rho_\phi m^2)^{1/4}.
\end{equation}
This effective density sound speed differs from the microscopic canonical
field propagation speed one. It describes a slowly varying averaged
envelope in the nonrelativistic regime, not high-frequency scalar waves.
For multiple matter components, Poisson's source is their total density
perturbation and a coupled growth system replaces
\eqref{eq:cosmo-scalar-growth-derived}. Thus a background that dilutes as
\(a^{-3}\) does not automatically cluster as collisionless cold matter.

\subsection{The abundance calculation needs an onset prescription}

As a concrete additional assumption, take a homogeneous initial amplitude
\(\phi_i\) frozen by Hubble friction until a declared onset
\(H(a_{\rm osc})\simeq m\), with negligible subsequent decay and entropy
injection. In a radiation-dominated approximation with \(a_0=1\),
\begin{equation}\label{eq:cosmo-misalignment-onset}
 H(a)=H_0\sqrt{\Omega_{r0}}a^{-2},\qquad
 a_{\rm osc}\simeq
 \left(\frac{H_0\sqrt{\Omega_{r0}}}{m}\right)^{1/2}.
\end{equation}
The leading present abundance is
\begin{equation}\label{eq:cosmo-misalignment-abundance}
 \rho_{\phi0}\simeq\frac12m^2\phi_i^2a_{\rm osc}^3.
\end{equation}
An order-one onset coefficient must be computed by integrating through
\(H\sim m\); relativistic degrees of freedom, interactions, and a
non-radiation onset modify the estimate. The amplitude \(\phi_i\), its
spatial perturbations, and any isocurvature law are independent initial
inputs. Equations \eqref{eq:cosmo-misalignment-abundance} and
\eqref{eq:cosmo-jeans-derived} create a simultaneous abundance--structure
test once these inputs are fixed. They are not a first-principles
determination of the observed dark-matter density.

\subsubsection{The normalization of a frozen scalar after oscillations begin}
\label{sec:scalar-onset-normalization}
An initially displaced field stores potential energy. When cosmic expansion
slows, the field begins to oscillate and the energy in a comoving volume
approaches a constant. The transition determines the normalization needed
to compare a predicted abundance with the cosmic matter density.

For this calculation take a canonical scalar of constant mass \(m\) on a
prescribed radiation background \(H=1/(2t)\). Assume a quadratic potential,
a negligible scalar contribution to the expansion during onset, and a
constant radiation normalization. Set \(x=mt\) and write
\(u(x)=\phi(t)/\phi_i\) for the solution regular at \(x=0\), with
\(u(0)=1\) and \(u'(0)=0\). Primes in this subsection denote derivatives
with respect to \(x\). The homogeneous field equation becomes
\[
 u''+\frac{3}{2x}u'+u=0 .
\]
Putting \(u=x^{-1/4}v\) and multiplying by \(x^{9/4}\) gives
\(x^2v''+xv'+(x^2-1/16)v=0\). This is Bessel's equation of order
\(1/4\). Its regular branch has
\[
 u(x)=A x^{-1/4}J_{1/4}(x),\qquad
 u'(x)=-A x^{-1/4}J_{5/4}(x),\qquad A=2^{1/4}\Gamma(5/4).
\]
Here \(J_\nu\) is the Bessel function of the first kind and \(\Gamma\)
is the gamma function. The small-\(x\) expansion fixes \(A\) since
\(J_\nu(x)\sim (x/2)^\nu/\Gamma(\nu+1)\).

In the onset convention \(H(a_{\rm osc})=m\) one has
\(a/a_{\rm osc}=(2x)^{1/2}\).
The density is \(\rho_\phi=m^2\phi_i^2(u^2+u'^2)/2\).
At large \(x\), the neighboring Bessel orders have phases separated by
\(\pi/2\) and amplitude \(\sqrt{2/(\pi x)}\). Squaring and adding yields
\begin{align}
 \frac{a^3\rho_\phi}{a_{\rm osc}^3m^2\phi_i^2/2}
   &=(2x)^{3/2}(u^2+u'^2)
     =\mathcal C_{\rm rad}\,[1+O(x^{-1})],\nonumber\\
 \mathcal C_{\rm rad}
   &=\frac{8\Gamma(5/4)^2}{\pi}=2.09209924\ldots .
 \label{eq:scalar-onset-coefficient}
\end{align}
The coefficient multiplies the sudden-onset density in
\eqref{eq:cosmo-misalignment-abundance}. Its numerical value depends
on the convention for \(a_{\rm osc}\). The physical product
\(\mathcal C_{\rm rad}a_{\rm osc}^3\) is independent of that convention
when the coefficient is transformed consistently. The same regular
solution appears in Ref.~\cite[Appendix A]{Kobayashi2017}.
Folding \(\mathcal C_{\rm rad}\)
into an effective onset scale factor gives
\(a_{\rm eff}=\mathcal C_{\rm rad}^{1/3}a_{\rm osc}\) and
\(m^2/H(a_{\rm eff})^2=\mathcal C_{\rm rad}^{4/3}=2.675735\ldots\).
This agrees with their convention. A direct integration
starting at \(x=10^{-4}\) with \(u=1-x^2/5\) and \(u'=-2x/5\) gives
\(2.090867\) at \(x=400\). The maximum absolute difference from the
two Bessel solutions for \(u\) and \(u'\) on the sampled grid is below
\(2\times10^{-12}\). The larger finite-time difference in the energy
is consistent with the oscillatory \(O(x^{-1})\) term.

For a numerical example, choose \(a_0=1\), \(H_0=67.4\,{\rm km\,s^{-1}
\,Mpc^{-1}}\), and \(\Omega_{r0}=9.2\times10^{-5}\). Use the cold
matter density \(\Omega_c h^2=0.120\) from the base Planck cosmology
as a target \cite{Planck2018Cosmo}, with \(h=H_0/(100\,{\rm km\,s^{-1}
\,Mpc^{-1}})\). If the scalar accounts for a fraction \(f\) of that
density and its comoving energy is conserved after the transition, its
required initial displacement is
\[
 |\phi_i|=\left(\frac{2 f\,3\mpl^2H_0^2\Omega_c}
 {\mathcal C_{\rm rad}m^2a_{\rm osc}^3}\right)^{1/2}
 \ \propto f^{1/2}m^{-1/4}.
\]
The following values invert the abundance relation at fixed target. An
independent production model would have to predict the initial displacement.
\begin{center}
\begin{tabular}{ccc}
\hline
\(m\ ({\rm eV})\)& \(a_{\rm osc}\) & \(|\phi_i|\ ({\rm GeV}),\ f=1\)\\
\hline
\(10^{-23}\)& \(1.174\times10^{-6}\)&\(2.394\times10^{17}\)\\
\(10^{-22}\)& \(3.714\times10^{-7}\)&\(1.347\times10^{17}\)\\
\(10^{-21}\)& \(1.174\times10^{-7}\)&\(7.572\times10^{16}\)\\
\(10^{-20}\)& \(3.714\times10^{-8}\)&\(4.258\times10^{16}\)\\
\hline
\end{tabular}
\end{center}
The masses illustrate the sensitivity to \(m\). The use of the cold
matter density as a reference leaves the observationally allowed mass and
fraction to a coupled perturbation and likelihood calculation. In
particular, the suppression of structure depends on both \(f\) and \(m\)
\cite{HuBarkanaGruzinov2000}. The expansion history through equality and
the thermal history of absorbing gas must enter a comparison with the
Lyman-\(\alpha\) forest.

One published comparison makes this distinction quantitative. In the
all-fuzzy-dark-matter model, Ir\v{s}i\v{c} and collaborators compared
hydrodynamic simulations with two samples of quasar absorption spectra
\cite{Irsic2017}. Their combined \(2\sigma\) lower mass limit was
\(2.0\times10^{-21}\,{\rm eV}\) when the thermal history permitted
temperature jumps up to \(5000\,{\rm K}\). The three lightest entries
fall below that published limit under its assumptions. A smooth
power-law thermal history gave \(3.75\times10^{-21}\,{\rm eV}\).
The \(10^{-20}\,{\rm eV}\) example lies above both lower limits.
These limits depend on the gas model and the scalar constituting all of
the dark matter. Section~\ref{sec:ultralight-observed-fractions} compares
the same examples with a later lower limit and discusses mixed models
with distinct likelihoods in \(m\) and \(f\).

\subsection{A scale-dependent growth comparison within the declared regime}

For a transparent synthetic example, use a scalar-dominated matter
background \(H=H_0a^{-3/2}\), set \(a_0=1\), and choose
\(m/H_0=10^5\). In \(N=\log a\),
\eqref{eq:cosmo-scalar-growth-derived} becomes
\begin{equation}\label{eq:cosmo-growth-N-example}
 \delta_k''+\frac12\delta_k'
 +\left[\frac{(k/H_0)^4}{4(m/H_0)^2a}-\frac32\right]\delta_k=0.
\end{equation}
Indeed, \(\ddot\delta=H^2\delta''+\dot H\delta'\) and
\(\dot H/H^2=-3/2\). Dividing the proper-time equation by \(H^2\)
therefore gives the coefficient \(2-3/2=1/2\), while the pressure term
acquires \(a^{-4}/a^{-3}=a^{-1}\). Turning off the pressure coefficient
gives the exact growing reference \(\delta\propto a\). The formal
\(k=0\) value is used only for this numerical control, not as a physical
homogeneous mode to which the subhorizon Poisson approximation applies.

Figure~\ref{fig:cosmo-scalar-growth-comparison} compares this pressureless
reference and three finite wave numbers
from \(a=0.1\) to \(a=1\), with common small initial amplitude
\(\delta_i=10^{-5}\) and \(\delta_i'=\delta_i\). The plotted amplitudes
are divided by \(\delta_i\); a plotted value one is not a nonlinear
density contrast. The largest \(k/(am)\) is \(0.05\) and the largest
\(H/m\) is about \(3.16\times10^{-4}\). For the finite wave numbers,
\(k/(aH)\geq31.6\), so those modes remain within both the subhorizon
and envelope hierarchies. An eighth-order adaptive
integration with relative tolerance \(10^{-11}\) reproduces the
zero-pressure growth law with maximum relative discrepancy less than
\(2\times10^{-11}\). This is a numerical consistency check on the
conditional equation, not a fit to a measured matter power spectrum.

\paragraph{An analytic check at finite wave number.}
For a matter-dominated background the scale-dependent growth equation
also has a closed solution. Write \(K=k/H_0\), \(M=m/H_0\), and
\(z=K^2/(M\sqrt a)\). For \(K>0\) the derivative in \(\log a\) is
\(-z\,\partial_z/2\). Inserting it into
\eqref{eq:cosmo-growth-N-example} cancels both first-derivative terms
and gives
\[
 \frac{\dd^2\delta}{\dd z^2}+\left(1-\frac{6}{z^2}\right)\delta=0 .
\]
Dividing \(\delta\) by \(z\) gives the spherical Bessel equation of
order two. Thus \(\delta=z[A_1 j_2(z)+A_2 y_2(z)]\), where \(j_2\)
and \(y_2\) are its two real basis functions. At \(a_i=0.1\) choose
\(\delta/\delta_i=1\) and
\(\dd(\delta/\delta_i)/\dd\log a=1\). These two initial values fix the
coefficients by a linear system. The growing pressureless reference
reaches \(10\delta_i\) at \(a=1\).

For \(M=10^5\), numerical integration at \(K=100,200,250,500\) gives the
signed ratios \(0.991668,\ 0.871892,\ 0.705863,\ -0.044305\)
to this reference,
respectively. On 101 logarithmically spaced scale factors the maximum
absolute discrepancy from the finite-\(K\) solutions, divided by the
maximum absolute reference amplitude for each mode, is below
\(3\times10^{-12}\). The negative terminal ratio describes a density
mode that has changed phase. Its power depends on the squared
amplitude. All these numbers concern the declared matter-era initial
value problem. Interpreting them as present-day power constraints would
require primordial initial conditions and evolution through radiation
domination.

\begin{figure}[t]
 \centering
 \includegraphics[width=0.90\textwidth]{scalar_growth_comparison.png}
 \caption{Synthetic scalar-envelope perturbation growth on a matter-like
 background with \(m/H_0=10^5\). All curves share the small physical
 initial contrast \(10^{-5}\), and the ordinate is normalized to that
 value. The pressureless reference grows as \(a\); finite wave numbers acquire
 the gradient-stress response of \eqref{eq:cosmo-growth-N-example}.
 The initial slope is a declared comparison choice, not a prediction of
 primordial fluctuations. No observational data are used.}
 \label{fig:cosmo-scalar-growth-comparison}
\end{figure}

\subsubsection{A periodic potential and the primordial density perturbation}
\label{sec:periodic-scalar-production}
The abundance depends on where the field starts. A concrete possibility
is that a symmetry broke before observable scales left the horizon
during inflation and was never restored. Then our observable patch can
inherit one nearly homogeneous angle. We examine this preparation for a
spectator field, meaning that its energy and force on the fields that
drive inflation are negligible. Take a canonical field
\(\sigma=F\theta\), an angle \(\theta\) of period \(2\pi\), and
\(V=m^2F^2(1-\cos\theta)\) with a time-independent mass \(m\). The scale
\(F\) has units of energy, and the curvature of the potential at
\(\theta=0\) supplies the mass of small oscillations. The form of the
potential is an effective-action assumption \cite{Marsh2016}. The
preparation leaves the angle \(\theta_i\) in our patch as an input.

The field is initially at rest in the regular radiation-era solution.
With \(x=mt\), its equation is
\[
  \theta''+\frac{3}{2x}\theta'+\sin\theta=0,\qquad
  \theta(0)=\theta_i,\quad \theta'(0)=0 ,
\]
where primes in this subsection denote \(x\)-derivatives. Take
\(a_{\rm osc}\) from \(H(a_{\rm osc})=m\) as in
\eqref{eq:cosmo-misalignment-onset}. Since \(a/a_{\rm osc}=(2x)^{1/2}\),
define the dimensionless comoving energy
\[
  B(x;\theta_i)=(2x)^{3/2}
    [\theta'^2+4\sin^2(\theta/2)] .
\]
The physical comoving density is \(m^2F^2a_{\rm osc}^3B/2\). For
\(|\theta_i|\ll1\), the harmonic result
\eqref{eq:scalar-onset-coefficient} gives the late value
\(B\simeq \mathcal C_{\rm rad}\theta_i^2\). Near the top of the potential
the restoring force is small and the field stays displaced longer.
Hence a harmonic calculation can underestimate the eventual comoving
density even when the late oscillations are small.
The calculation below uses the mean \(B_{\rm late}(\theta_i)\)
during an interval of late oscillations in the prescribed radiation
background. To match that value into later eras, we assume the action
of the oscillator is adiabatically conserved once \(H/m\) and the
amplitude are small. Set
\[
 f=\frac{\Omega_\sigma}{\Omega_\sigma+\Omega_{\rm cold}},
 \qquad
 f_{\rm ref}
 =\frac{m^2F^2a_{\rm osc}^3 B_{\rm late}}{2\rho_{{\rm DM},{\rm ref}}}.
\]
The first quantity is the cosmic fraction of dark matter excluding
baryons. The second is the density in units of a specified reference
density \(\rho_{{\rm DM},{\rm ref}}\). They coincide when the total dark
matter density is fixed to that reference and \(0\le f_{\rm ref}\le1\).

A density perturbation can arise even on a slice with uniform radiation
density. It measures a fluctuation in composition, called isocurvature.
Suppose the light spectator has fluctuations uncorrelated with the
curvature perturbation, with root power \(H_*/(2\pi F)\) in the angle at
the pivot scale. Here \(H_*\) is the inflationary Hubble rate at horizon
exit. This formula assumes the canonical field is light during
inflation and that its angle perturbation retains this amplitude until
the prescribed initial state. Assume the other dark matter is
adiabatic. To first order on the uniform-radiation slice, the
fractional change in the total dark matter is then
\[
 S_{\rm DM}
  =f\,\partial_{\theta_i}\log B_{\rm late}\,\delta\theta_i,\qquad
 \mathcal P_S=f^2
 \bigl(\partial_{\theta_i}\log B_{\rm late}\bigr)^2
 \left(\frac{H_*}{2\pi F}\right)^2 .
\]
This linearization requires the perturbation to be small compared with
the distance to the potential minimum and maximum and requires control
of higher derivatives of the abundance. To illustrate an observational
conversion, suppose the resulting mode has the same transfer as
uncorrelated cold-dark-matter isocurvature on the measured scales. The
Planck temperature, polarization and lensing analysis reports
\(\beta_{\rm iso}<0.038\) at 95 percent confidence for the uncorrelated,
scale-invariant isocurvature template \cite{Planck2018Inflation}.
Writing \(\beta_{\rm iso}=\mathcal P_S/(\mathcal P_{\mathcal R}+\mathcal P_S)\)
and using \(\mathcal P_{\mathcal R}=2.1\times10^{-9}\) at
\(k_*=0.05\,{\rm Mpc}^{-1}\) gives
\[
 \sqrt{\mathcal P_S}<9.11\times10^{-6},\qquad
 H_* < \frac{5.72\times10^{-5}F}{f\,|\partial_{\theta_i}\log B_{\rm late}|}.
\]
In the harmonic limit the right-hand side is
\(2.86\times10^{-5}F|\theta_i|/f\). If the scalar transfer differs on
these scales, the initial spectrum must be propagated through that
transfer before testing microwave-background data.

We integrate the angle and its derivative \(J=\partial_{\theta_i}\theta\)
with respect to the initial angle. Differentiating the field equation
gives \(J''+3J'/(2x)+\cos(\theta)J=0\) with \(J(0)=1\), \(J'(0)=0\).
In the average of \(B\), the derivative of the bracket is
\(2(\theta'J'+\sin(\theta)J)\). We initialize at \(x=10^{-4}\) using
\(\theta=\theta_i-x^2\sin(\theta_i)/5+O(x^4)\) and its derivatives.
Table~\ref{tab:periodic-misalignment} uses an average over the final
\(16\pi\) in \(x\), ending at \(x=1200\). Ending at \(x=600\) changes
the energy coefficient by at most \(2.4\times10^{-5}\) relative on the
seven simulated angles in \([0.02,2.8]\). Tightening the relative
integration tolerance from \(4\times10^{-10}\) to \(4\times10^{-12}\)
changes it by less than \(4\times10^{-8}\). The tangent agrees with
centered differencing in \(\theta_i\) to within \(1.1\times10^{-9}\)
relative on these samples. These comparisons measure numerical
sensitivity in the ideal radiation background.

\begin{table}[tbp]
\centering
\caption{Cosine-potential calculation with \(m=10^{-22}\,{\rm eV}\) and
\(F=10^{17}\,{\rm GeV}\). The density is expressed relative to the
reference dark matter density. Above unity the input produces too much
matter for that reference, so the isocurvature conversion is inapplicable.}
\label{tab:periodic-misalignment}
\begin{tabular}{rrrr}
\hline
\(\theta_i\) &
\(B_{\rm late}/(\mathcal C_{\rm rad}\theta_i^2)\) &
\(f_{\rm ref}\) & \(H_*\,({\rm GeV}),\ {\rm upper\ limit}\)\\
\hline
\(0.1\) & \(1.00082\) & \(0.00552\) & \(5.18\times10^{13}\)\\
\(0.5\) & \(1.02083\) & \(0.14076\) & \(9.96\times10^{12}\)\\
\(1.0\) & \(1.08843\) & \(0.60031\) & \(4.38\times10^{12}\)\\
\(1.2\) & \(1.13213\) & \(0.89916\) & \(3.38\times10^{12}\)\\
\(2.0\) & \(1.47290\) & \(3.24945\) & \(\text{---}\)\\
\(2.8\) & \(2.78175\) & \(12.0284\) & \(\text{---}\)\\
\hline
\end{tabular}
\end{table}

An abundance target can also select an angle for a fixed \(F\).
At \(F=10^{17}\,{\rm GeV}\), \(m=10^{-22}\,{\rm eV}\) and
\(f_{\rm ref}=0.1\), the required angle is \(0.42269\) radians.
For \(m=3\times10^{-20}\,{\rm eV}\) and \(f_{\rm ref}=1\), it is
\(0.32217\) radians. Applying the same isocurvature conversion
gives \(H_*<1.19\times10^{13}\,{\rm GeV}\) and
\(H_*<9.14\times10^{11}\,{\rm GeV}\), respectively.
These two examples use an abundance target to infer the angle.
The heavier example exceeds the later full-fraction lower mass
limit discussed in Section~\ref{sec:ultralight-observed-fractions}.
It still requires a comparison with a common perturbation model
and the remaining observations.

A symmetry origin for the periodic potential would have to account for
the size of its explicit breaking. In the limit of a continuous shift
symmetry, a mass term is forbidden. When interactions break that
symmetry, the mass and decay rate depend on their matching corrections.
This issue is relevant if the same field is used for the matter
couplings of Section~\ref{sec:laboratory}. A cosmological prediction therefore
requires a potential and matter couplings with a common low-energy
limit, together with an independently specified initial-state law.

\subsubsection{Growth when the scalar shares gravity with cold matter}
\label{sec:mixed-ultralight-growth}
Gradient pressure resists compression of the scalar. Other pressureless
components still react to the same gravitational potential, even where
the scalar clusters weakly. To see how this affects the total density,
consider linear perturbations after the onset of oscillations. Combine
the other cold component and pressureless baryons into a common dust
contrast \(\delta_d\). This treatment assumes equal initial contrasts
and velocities for the two dust populations and neglects baryon pressure
and additional species. Let \(f_m=f\,\Omega_{\rm DM}/\Omega_m\) be the
scalar fraction of total gravitating matter, with \(f\) defined above and
\(\Omega_{\rm DM}=\Omega_\sigma+\Omega_{\rm cold}\). The total contrast is
\(\delta_m=(1-f_m)\delta_d+f_m\delta_\sigma\).

On subhorizon scales and for \(H/m\ll1\) and \(k/(am)\ll1\), Poisson's
equation has source \(4\pi G a^2\bar\rho_m\delta_m\).
The two continuity and Euler equations give the common gravitational
source \(4\pi G\bar\rho_m\delta_m\), and the scalar Euler equation adds
the gradient term in \eqref{eq:cosmo-scalar-growth-derived}.
Set \(N=\log a\) and denote \(N\)-derivatives by primes in this
subsection. Dividing the proper-time equations by \(H^2\) gives
\begin{align}
 \delta_d''+(2+H'/H)\delta_d' &= g\delta_m,\\
 \delta_\sigma''+(2+H'/H)\delta_\sigma' &= g\delta_m-P_k\delta_\sigma,
 \qquad
 g=\frac{4\pi G\bar\rho_m}{H^2},\quad P_k=\frac{k^4}{4m^2a^4H^2}.
 \label{eq:mixed-ultralight-growth}
\end{align}
For \(g>0\) and \(P_k>0\), holding the coefficients fixed at any one
epoch gives a source matrix with trace \(g-P_k\) and determinant
\(-g(1-f_m)P_k\). The determinant is negative for \(f_m<1\), so the
matrix has one positive and one negative eigenvalue. For instance,
the positive root is
\[
 \frac{2g(1-f_m)P_k}
 {\sqrt{(P_k-g)^2+4g(1-f_m)P_k}+P_k-g},
\]
which tends to \(g(1-f_m)\) as \(P_k/g\) increases. The scalar Jeans
balance in the one-component calculation therefore does not locate
a cutoff in growth of all matter. This eigenvalue describes the
source at a fixed epoch. The growth calculation must still evolve
the time-dependent equations.

A separate check uses matter domination and a smooth scalar
\(\delta_\sigma=0\) in the dust source. With \(g=3/2\) and
\(H'/H=-3/2\), a growing solution proportional to \(a^p\) satisfies
\(p^2+p/2-3(1-f_m)/2=0\). The growing exponent is
\(p=(\sqrt{25-24f_m}-1)/4\). It reduces to \(p=1\) in the dust limit.
At \(f_m=0.25\) it is \(0.839725\). Starting the full system with zero
scalar contrast and scalar velocity and with the matching dust
slope, the largest relative dust-amplitude difference from \(a^p\)
over \(0.02\le a\le1\) is \(1.53\times10^{-3}\), \(3.06\times10^{-4}\)
and \(6.06\times10^{-5}\) at \(k=80,120,180\,{\rm Mpc}^{-1}\),
respectively, for \(m=10^{-23}\,{\rm eV}\) in the matter-only
background. These wavenumbers supply a finite comparison to the
smooth-scalar solution within the nonrelativistic regime.

Figure~\ref{fig:mixed-ultralight-growth} uses a flat matter plus
cosmological-constant background with \(\Omega_m=0.315\),
\(\Omega_{\rm DM}=0.120/h^2\) and \(h=0.674\).
Starting at \(a=0.02\), both contrasts and both \(N\)-derivatives are
\(10^{-5}\). The reference evolves a pressureless fluid from the
same initial contrast and derivative. The radiation-to-matter ratio
at this starting epoch would be about \(0.015\) for the reference
radiation density of Section~\ref{sec:scalar-onset-normalization}.
The calculation uses the stated matter and cosmological-constant
background throughout. Across the plotted grid,
\(H/m\le2.86\times10^{-8}\), \(k/(am)\le2.24\times10^{-3}\) and
\(k/(aH)\ge33.6\). In 24 comparisons at selected wavenumbers, the
largest change in an amplitude ratio under a hundredfold reduction
of the numerical tolerances is
\(6.24\times10^{-10}\). With no scalar or with \(P_k=0\) the
dust solution is recovered to relative differences of
\(1.57\times10^{-13}\) and \(3.03\times10^{-10}\), respectively.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\linewidth]{mixed_ultralight_growth_20261212.pdf}
 \caption{Squared total-matter amplitude divided by its dust reference
 at \(a=1\) for each declared late initial state. The scalar contributes
 a fraction \(f_{\rm DM}=f\) of the dark matter. Both baryons and residual cold
 dark matter contribute to the pressureless source.}
 \label{fig:mixed-ultralight-growth}
\end{figure}

At \(m=10^{-22}\,{\rm eV}\) and \(k=30\,{\rm Mpc}^{-1}\), the
squared total amplitude ratios at \(a=1\) are \(0.8755\), \(0.4731\)
and \(0.1590\) for \(f=0.1,0.5,1\). The growing and oscillatory
components are fixed by the chosen late initial state. An actual
matter power spectrum starts with a primordial perturbation and
requires radiation, baryon and scalar transfer through horizon entry
and the onset of oscillations. At late times, using these short
scales to fit a survey also requires nonlinear evolution and the
mapping to the measured observable.

\subsubsection{A primordial adiabatic mode in the radiation spectator limit}
\label{sec:radiation-spectator12}
An initial potential fluctuation can drive the scalar even if the scalar
carries no independent initial fluctuation. Consider a canonical quadratic
scalar of mass \(m\) whose energy fraction is small enough that its gravity
can be neglected. Let a single perfect radiation fluid supply the background
and metric perturbation. Spatial curvature and anisotropic stress vanish.
Write the scale factor as \(a=A\eta\), with conformal time \(\eta\) and
constant \(A>0\). In conformal Newtonian gauge let the time and spatial
metric factors be \(1+2\Phi\) and \(1-2\Phi\). The calculation below
concerns one linear Fourier mode of comoving wave number \(k\).

Use \(\tau=\sqrt{mA}\,\eta\), \(q=k/\sqrt{mA}\), and
\(x=q\tau/\sqrt3\), in units \(c=\hbar=1\). These definitions give
\(m/H=\tau^2\) and \(k/(aH)=q\tau\). The regular radiation potential is
\(\Phi=\Phi_i P\), with \(P=3(\sin x-x\cos x)/x^3\) and \(P(0)=1\).
It solves \(P_{xx}+4P_x/x+P=0\), the linear adiabatic perfect-radiation
equation. The expansion \(P=1-x^2/10+O(x^4)\) fixes its early value
and removes the apparent singularity at \(x=0\).

Let \(u=\bar\phi/\phi_i\) and \(d=\delta\phi/(\Phi_i\phi_i)\),
where \(\phi_i\ne0\) is the initial homogeneous field. In the following
equations primes denote derivatives with respect to \(\tau\).
Expanding the scalar field equation in this metric to first order gives
\begin{align}
 u''+2u'/\tau+\tau^2u &=0,\\
 d''+2d'/\tau+(q^2+\tau^2)d &=4u'P'-2\tau^2uP .
 \label{eq:radiation-scalar-response12}
\end{align}
The first source measures the changing gravitational potential.
The second comes from the perturbed clock in the scalar potential term.
Choose the adiabatically forced regular solution with no independent
constant scalar perturbation. Substitution in the two equations gives
\(u=1-\tau^4/20+O(\tau^8)\) and
\(d=-\tau^4/10+O(\tau^6)\) at fixed \(q\).

The scalar energy density is the sum of kinetic and potential terms.
Expanding the local clock factor in the kinetic term gives the Newtonian
gauge density response
\[
 \mathcal D_q=\frac{\delta\rho_\phi}{\bar\rho_\phi\Phi_i}
 =2\,\frac{(u'd'-u'^2P)/\tau^2+ud}{u'^2/\tau^2+u^2}.
\]
For \(q=0\), \(P=1\) and an exact solution is \(d=\tau u'/2\).
Indeed, differentiating the background equation shows that applying its
left-hand operator to \(\tau u'\) gives \(-4\tau^2u\).
This verifies both the inhomogeneous equation and the regular initial
coefficients. Substitution in the density then gives
\(\mathcal D_0=-3u'^2/(\tau^2u^2+u'^2)\).
The zero-wave-number limit thus tests the field evolution, gravitational
source and density readout together.

\begin{center}
\begin{tabular}{rrr}
\hline
\(q\)&\(\mathcal D_q\) at \(\tau=1\)&\(\mathcal D_q\) at \(\tau=10\)\\
\hline
0   &\(-0.120521\)&\(-2.952943\)\\
0.1 &\(-0.120516\)&\(-3.267131\)\\
1   &\(-0.119916\)&\(-13.731173\)\\
3   &\(-0.109691\)&\(-2.122977\)\\
\hline
\end{tabular}
\end{center}
The reported responses are per unit infinitesimal primordial potential,
at the stated oscillation phase. Integrating from \(\tau=10^{-4}\)
with relative tolerance \(10^{-12}\) gives absolute agreement with
the homogeneous density formula within \(1.7\times10^{-12}\) at six
sampled times between 0.1 and 10. Changing the start to \(10^{-3}\)
and the relative tolerance to \(10^{-9}\) changes the sampled responses
by less than \(1.1\times10^{-8}\). The calculation follows the
radiation-driven density across scalar oscillation onset. A physical
matter transfer function at finite scalar fraction still requires its
backreaction on the metric, the other species and propagation through
equality with consistent perturbation data.

\subsubsection{A solvable growth mode through matter--radiation equality}
\label{sec:growth-equality12}
A late initial condition can hide part of a growth signal acquired while
radiation still affects the expansion. A reduced model isolates that effect.
Take a spatially flat background of radiation and nonrelativistic matter.
Let \(y=a/a_{\mathrm{eq}}>0\) denote the scale factor in units of its value at
matter--radiation equality. A fraction \(f_s\) of the matter contributes to
the background density but stays smooth on the chosen scale. The remaining
dust has contrast \(D\). Radiation perturbations and the pressure response
of the smooth component are omitted from the gravitational source.
These assumptions give a reference for subhorizon growth on a scale
where the omitted density contrasts are small.

In this model \(H^2\) is proportional to \(y^{-4}(1+y)\).
For \(N=\log a\), this implies
\(2+d\log H/dN=y/[2(1+y)]\). The matter fraction in the total
background density is \(y/(1+y)\). The linear equation for the dust is
\[
 D_{NN}+\frac{y}{2(1+y)}D_N
       =\frac32(1-f_s)\frac{y}{1+y}D.
\]
Since \(D_N=yD_y\) and \(D_{NN}=y^2D_{yy}+yD_y\), division by
\(y/(1+y)\) and rearrangement give
\begin{equation}\label{eq:smooth-growth-equality12}
 y(1+y)D_{yy}+(1+3y/2)D_y-\tfrac32(1-f_s)D=0.
\end{equation}
For \(f_s=0\) this is the pressureless growth equation in a smooth
radiation background \cite{Meszaros1974}. To choose a common mathematical
mode for all \(f_s\), impose regularity at \(y=0\) and \(D(0)=1\).
The equation then gives \(D_y(0)=3(1-f_s)/2\).
This boundary normalization selects a solution of the reduced system.
A physical perturbation entering the horizon generally excites a different
combination of modes.

A closed expression gives the whole transition. Let
\(p=(\sqrt{25-24f_s}-1)/4\), so \(p(p+1/2)=3(1-f_s)/2\).
For \(x=-y\), equation~\eqref{eq:smooth-growth-equality12} becomes
\(x(1-x)D_{xx}+[1-(3/2)x]D_x+(3/2)(1-f_s)D=0\).
This is the Gauss hypergeometric equation with parameters
\((-p,p+1/2,1)\). Its regular solution, normalized at zero, is
\[
 D(y)={}_2F_1(-p,p+1/2;1;-y).
\]
At \(f_s=0\) the series terminates and gives \(D=1+3y/2\).
At \(f_s=1\) it gives \(D=1\), the limiting response of a passive
dust tracer. Thus the squared ratio below describes the contrast of
the clustered component. A total matter contrast would also include
its fractional contribution to the source.

\begin{center}
\begin{tabular}{rrrr}
\hline
\(f_s\)&\(D(1)\)&\(D(300)\)&\([D(300)/451]^2\)\\
\hline
0    &2.50000&451.000&1.00000\\
0.10 &2.31275&299.768&0.44179\\
0.25 &2.04881&156.129&0.11984\\
0.50 &1.65150&45.679&0.01026\\
\hline
\end{tabular}
\end{center}
For a numerical comparison, integrate the \(N\)-equation from
\(y=10^{-7}\). Initialize \(D=1+3(1-f_s)y/2\) and
\(D_N=3(1-f_s)y/2\), the first-order regular data.
At \(y=0.01,1,10,100,300\), an eighth-order adaptive Runge--Kutta
integration agrees with the analytic amplitudes to relative differences
below \(1.4\times10^{-12}\) for the four rows at relative tolerance
\(10^{-12}\) and absolute tolerance \(10^{-14}\).
These amplitudes specify a controlled growth example at fixed normalization.
Connecting a specific scalar mass to observations requires a
wavenumber-dependent scalar response, the radiation perturbations and
initial data fixed in the primordial theory. A survey comparison then
requires a map from the resulting matter spectrum to the observed modes.

\subsubsection{A finite scalar fraction in CMB lensing}
\label{sec:finite-fraction-cmb-lensing}
A scalar abundance affects the metric that deflects cosmic microwave
background (CMB) photons. The observed angular correlations of those
deflections therefore supply a check of the abundance against an
independent observable. We illustrate that connection for a specified
quadratic scalar and adiabatic initial conditions, using the nine
Planck PR4 lensing bands \cite{Carron2022PR4}. The calculation uses the
AxionCAMB treatment of a canonical scalar and the other linear
cosmological perturbations \cite{Hlozek2015Axion}. Its scalar perturbation
backreacts on the metric, radiation and matter in the solver. The
oscillating scalar is matched to its effective fluid in that
implementation. The result tests this specified effective branch and
its observation map, including the matching approximation.

Hold \(\Omega_bh^2=0.02237\), \(\Omega_{\rm DM}h^2=0.120\),
\(H_0=67.36\ {\rm km\,s^{-1}Mpc^{-1}}\),
\(\sum m_\nu=0.060\,{\rm eV}\),
\(\tau_{\rm reio}=0.0544\), \(A_s=2.1\times10^{-9}\) and
\(n_s=0.9649\) fixed. Use one massive and two massless neutrino
species with the solver's effective-radiation normalization, flat
spatial geometry and a cosmological constant. Vary the scalar's
fraction \(f_\phi=\Omega_\phi/\Omega_{\rm DM}\), keeping the total
physical dark-matter density fixed. Set
\(m_\phi=10^{-27}\,{\rm eV}\) and no independent primordial
isocurvature. The numerical model includes linear scalar, baryon,
neutrino and radiation perturbations. It does not include nonlinear
matter corrections to lensing.

Let \(P_L=[L(L+1)]^2C_L^{\phi\phi}/(2\pi)\), where \(\phi\)
is the lensing potential. The release gives nine bands \(d_b\),
their covariance \(C\), a band window \(W_{bL}\), a linear
lensing-response window \(K_{bL}\) and the corresponding fiducial
correction \(g_b\). For a computed spectrum we form the release's
CMB-marginalized prediction
\[
 t_b=\sum_L W_{bL}P_L+\sum_L K_{bL}P_L-g_b,\qquad
 \chi^2=(t-d)^{\mathsf T}C^{-1}(t-d).
\]
The sums use the released weights as given. In particular, the response
weights need not sum to one. The second term and \(g_b\) implement a
linearized correction in the supplied likelihood. A separate run of
the published likelihood software reproduces these nine predictions
within \(5.3\times10^{-23}\) in bandpower units. The Gaussian
covariance is positive definite in this release.

\begin{table}[H]
\centering\small
\caption{Fixed-parameter comparison with the nine CMB-marginalized
Planck PR4 lensing bands. The scalar mass and remaining inputs are
held fixed as stated in the text. The last column subtracts the
\(f_\phi=10^{-5}\) value.}
\label{tab:scalar-finite-fraction-planck}
\begin{tabular}{rrr}
\toprule
\(f_\phi\) & \(\chi^2\) & Difference in \(\chi^2\)\\
\midrule
\(0.00001\) & 8.834 & 0 \\
\(0.01\)    & 10.448 & 1.614 \\
\(0.02\)    & 13.293 & 4.459 \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.88\linewidth]{finite_fraction_planck_pr4.pdf}
 \caption{Published PR4 lensing bands and predictions for three scalar
 fractions at \(m_\phi=10^{-27}\,{\rm eV}\). The points show the
 released band estimates. Error bars use the diagonal of the
 CMB-marginalized covariance; the comparison in the text uses its
 full matrix. The lines connect band predictions as a visual guide.}
 \label{fig:scalar-finite-fraction-planck}
\end{figure}

The table uses a small nonzero fraction as the reference because the
zero-fraction setting caused a failure in this AxionCAMB build.
For a separate standard CAMB calculation with zero scalar fraction,
the largest band difference from the \(10^{-5}\) run is
\(0.00425\) times the corresponding observational standard deviation.
The same-solver \(10^{-4}\) calculation differs from the
\(10^{-5}\) calculation by at most \(0.00339\) standard deviations.
Increasing numerical accuracy for \(f_\phi=0.02\) changes any band by
at most \(0.0067\) standard deviations. Repeating the \(f_\phi=0.25\)
solver calculation reproduces its spectrum byte for byte.

This comparison holds the other parameters fixed and is retrospective:
some reference cosmological inputs were informed by related Planck
observations. The tabulated differences are not marginalized confidence
limits or detection significances. The released likelihood employs a
fiducial-linearized response, so a wider change of cosmology needs
its response accuracy checked. A parameter-level test requires a joint
likelihood, the relevant primary-CMB information and its covariance,
and a sampling of cosmological and nuisance parameters. The inferred
abundance also depends on the primordial scalar preparation and on
matching the action of the present framework to the scalar model used
for these spectra. The displayed mass and fractions were chosen during
this exploratory analysis. A prospective test requires a separately
reserved data set and a prediction fixed before that data are examined.

\paragraph{How much could a nonlinear correction change the ordering?}
\label{sec:finite-fraction-robustness}
The omitted nonlinear structure can shift several lensing bands together.
Its importance depends on the direction of this shift as well as its size.
Let \(C=LL^{\mathsf T}\) be the Cholesky factorization of the released covariance.
For each fixed fraction \(i\) set \(r_i=L^{-1}(t_i-d)\), so that
\(\|r_i\|^2=\chi_i^2\) in the Euclidean norm.
Let \(i=0\) denote the \(10^{-5}\) reference and set
\(g=\|r_1\|^2-\|r_0\|^2>0\) for an alternative.
If both spectra receive the same additive correction \(Lh\) in bandpower units,
their corrected difference in squared norms is
\[
 g+2h^{\mathsf T}(r_1-r_0).
\]
The quadratic terms in \(h\) cancel. Cauchy--Schwarz gives the smallest
correction norm that can produce a tie,
\[
 d_{\rm shared}=\frac{g}{2\|r_1-r_0\|}.
\]
Equality holds for \(h=-d_{\rm shared}(r_1-r_0)/\|r_1-r_0\|\).

A change in clustering can also depend on the fraction. Allow each spectrum
its own correction of norm at most \(d\) in the same coordinates.
The first residual norm can decrease to \(\max(0,\|r_1\|-d)\),
and the reference norm can increase to \(\|r_0\|+d\).
Both extremes are attainable by corrections along the respective residuals.
Their first meeting therefore occurs at
\(d_{\rm separate}=(\|r_1\|-\|r_0\|)/2\).
For \(f_\phi=0.01\), the nine released bands and covariance give
\(d_{\rm shared}=0.97795\) and \(d_{\rm separate}=0.13010\).
For \(f_\phi=0.02\), the values are \(1.37461\) and \(0.33691\).
These radii use the full covariance and quantify worst-case changes in the model predictions.
Applying them to physical clustering requires band corrections from a nonlinear model
of the mixed scalar and cold matter at the selected mass and fractions.
A joint posterior also requires priors and variation of the other cosmological parameters.

\paragraph{Can the lensing and stellar examples use the same scalar?}
In a joint interpretation the physical mass and coupling must satisfy both actions at once.
Write \(x=\varphi/(\sqrt2 M_{\rm P})\) and \(a_0=\partial_x\log A|_0\)
for the dimensionless matter slope. The canonical slope is
\(a_m=\partial_\varphi\log A|_0=a_0/(\sqrt2 M_{\rm P})\).
The matching relations in \eqref{eq:frozen24-registry} then give
\(A_\varphi=2M_{\rm P}^2a_m^2=a_0^2\).
The condition \(m_\sigma^2\ge0\) in \eqref{eq:csr-parameter-fibre}
and the positive denominator \(1-3a_0^2\) imply
\[
 |a_0|\le \mu_\varphi\ell/\sqrt6,\qquad
 \mu_\varphi=(m_\varphi c^2)/(\hbar c).
\]
Here \(\ell\) is the matching length in the original common-weight action.
For \(m_\varphi c^2=10^{-27}\,{\rm eV}\) and
\(\hbar c=1.973269804\times10^{-7}\,{\rm eV\,m}\), the inverse range
is \(5.06773\times10^{-21}\,{\rm m}^{-1}\), or a range of \(6.395\,{\rm kpc}\).
Under the illustrative SLy stellar radius cap
\(\ell\le1054.4184\,{\rm m}\) in \eqref{eq:cwe-trace-design},
the slope obeys \(|a_0|\le2.182\times10^{-18}\) and
\(A_\varphi\le4.759\times10^{-36}\), with both bounds rounded upward.
Conversely, \(|a_0|=10^{-3}\) at this mass
requires \(\ell\ge\sqrt6\,10^{-3}/\mu_\varphi\simeq15.66\,{\rm pc}\).
The cap comes from a stellar matching example. The lensing calculation
allows a finite minimally coupled scalar fraction, whose initial abundance is
an additional input. Extending the joint interpretation to observable matter forces
requires the same canonical field, a specified material response and control of
the corrections to minimal coupling in the cosmological evolution.

\subsubsection{Observed mass--fraction constraints and local density}
\label{sec:ultralight-observed-fractions}
The allowed mass depends on how much dark matter the scalar supplies.
For the full-fraction model, Rogers and Peiris report a 95 percent
Bayesian lower mass limit \(m>2\times10^{-20}\,{\rm eV}\) from the
Lyman-\(\alpha\) forest with their hydrodynamical emulator and
astrophysical model \cite{RogersPeiris2021}. Their fit used a prior
range \(10^{-22}\)--\(10^{-19}\,{\rm eV}\). Thus the \(10^{-20}\,{\rm eV}\)
example, which exceeds both earlier limits quoted in
Section~\ref{sec:scalar-onset-normalization}, falls below the later
published limit. The two lighter examples within their prior also
fall below it. The \(10^{-23}\,{\rm eV}\) example lies outside that
fitted range. The 2021 comparison assumes that a single canonical
ultralight species constitutes all dark matter.

For mixed dark matter, the two-dimensional forest analysis of
Kobayashi and collaborators finds that fractions above roughly
\(30\) percent generally require \(m\gtrsim10^{-21}\,{\rm eV}\)
in their model \cite{Kobayashi2017}. That statement summarizes
contours in mass and abundance using their adopted thermal histories.
It is approximate, and below \(10^{-22}\,{\rm eV}\) their forest
prediction uses simulation extrapolation. Some quasar spectra
also enter the earlier full-fraction analysis
\cite{Irsic2017}. Multiplying the reported limits as independent
likelihoods would count common information more than once.

At smaller masses, a joint Planck and Baryon Oscillation
Spectroscopic Survey analysis reports one-sided 95 percent
Bayesian upper bounds on the physical density \(\Omega_\sigma h^2\)
\cite[Table~2]{Rogers2023}. The bounds \(0.00689\) at
\(10^{-26}\,{\rm eV}\) and \(0.00095\) at \(10^{-28}\,{\rm eV}\)
correspond to \(5.74\) and \(0.792\) percent of the fixed reference
density \(\Omega_{\rm DM}h^2=0.120\). The density bounds are the
direct comparisons. The percentages inherit the fixed denominator
and do not represent marginal bounds on the true fraction when
the total density is varied. The highest scalar mass in their
reported grid is \(10^{-24}\,{\rm eV}\).

The laboratory signal adds a further observable. Its local coherent
amplitude is approximately
\(\sqrt{2\rho_\sigma^{\rm loc}}/m\) when the local field oscillates in
the harmonic regime. The local fraction
\(f_{\rm loc}=\rho_\sigma^{\rm loc}/\rho_{\rm DM}^{\rm loc}\) depends
on halo formation and the position of the experiment. Connecting
the cosmic \(f\) to this signal requires a halo prediction or an
independent local density calibration.

\section{Calibration uncertainty and distinguishable physical predictions}
\label{app:cosmo-calibration-uncertainty}

\subsection{A joint information matrix replaces an ideal fixed calibration}

The one-amplitude likelihood above assumes that \(h\) and \(C\) are known.
Let \(\xi\) collect transfer, environmental, and noise-calibration
parameters, and define
\(\Sigma(A,\xi)=C(\xi)+A h(\xi)h(\xi)^\dagger\). For the declared
independent circular complex Gaussian samples, the covariance information
matrix is
\begin{equation}\label{eq:cosmo-joint-calibration-fisher}
 I_{rs}=K\Tr\left[
 \Sigma^{-1}(\partial_r\Sigma)
 \Sigma^{-1}(\partial_s\Sigma)\right]+I^{\rm cal}_{rs}.
\end{equation}
The second term is information from independent calibration data, with
zero amplitude row when that data contains no candidate scalar signal.
There is no factor \(1/2\) for this circular complex convention; a real
Gaussian sample uses the corresponding real-sample formula. Eliminating
regular nuisance parameters gives the effective interior information
\begin{equation}\label{eq:cosmo-calibration-schur-information}
 I^{\rm eff}_{AA}=I_{AA}-I_{A\xi}I_{\xi\xi}^{-1}I_{\xi A}.
\end{equation}
The subtracted term is nonnegative because \(I_{\xi\xi}\) is positive
definite. It quantifies information lost to uncertain calibration. A
singular nuisance block requires identifiable coordinates or a justified
generalized inverse; it cannot simply be ignored. Boundary amplitudes,
non-Gaussian noise, and correlated windows still require their own null
calibration rather than an automatic use of this interior bound.

For example, an unconstrained rescaling \(h\mapsto c h\),
\(A\mapsto A/|c|^2\) leaves \(\Sigma\) exactly unchanged. No amount of
candidate-band data separates these parameters. Independent transfer
calibration or a physical abundance constraint is necessary. Adding
instruments helps only when it supplies an independently constrained
response direction, not another copy of the same degeneracy.

\subsection{A coherent sinusoid is a mean model, not a covariance model}

For a known coherent template across samples, a different declared model
is \(Y_k=h s_k b+\eta_k\), with unknown complex amplitude \(b\), known
\(s_k\), and \(\eta_k\sim\mathcal{CN}(0,C)\). Minimizing the quadratic
residual gives
\begin{equation}\label{eq:cosmo-coherent-mean-estimator}
 \widehat b=
 \frac{\sum_k s_k^* h^\dagger C^{-1}Y_k}
 {q\sum_k|s_k|^2},\qquad
 \operatorname{Var}(\widehat b)=\frac{1}{q\sum_k|s_k|^2}.
\end{equation}
This follows by setting the derivative with respect to \(b^*\) of
\(\sum_k(Y_k-hs_kb)^\dagger C^{-1}(Y_k-hs_kb)\) to zero.
The variance follows from independence and
\(\operatorname{Var}(h^\dagger C^{-1}\eta_k)=q\).
Random phase renewal over coherence intervals instead motivates the
covariance likelihood. Choosing the sampling model after seeing which
one maximizes the apparent significance changes the null experiment.

\subsection{Propagating physical matching errors to a measured amplitude}

For a nonzero real response coefficient \(d_i\), the predicted coherent
amplitude is
\(\mathcal A_i=|d_i|\sqrt{2\rho_\phi}/(m\mpl)\). Its logarithmic
linearization is
\begin{equation}\label{eq:cosmo-signal-log-uncertainty}
 \delta\log\mathcal A_i
 =\delta\log|d_i|+\frac12\delta\log\rho_\phi
 -\delta\log m-\delta\log\mpl.
\end{equation}
If these log parameters have covariance \(V\), their contribution to
the predicted log-amplitude variance is \(g^T Vg\), with
\(g=(1,1/2,-1,-1)^T\). Cross covariances matter: the same matched
coupling can affect the laboratory transfer and the cosmological abundance.
Near \(d_i=0\), this logarithmic approximation fails and the original
response should be propagated directly. Timing calibration contributes
\(\delta\arg H_i=-\omega\delta\tau_i\), with its own covariance.

For a held-out response vector \(r=\widehat y-y_{\rm pred}\), a local
Gaussian comparison uses
\begin{equation}\label{eq:cosmo-heldout-residual-covariance}
 V_r=V_{\rm meas}+J V_{\rm match}J^T,
 \qquad J=\frac{\partial y_{\rm pred}}{\partial\xi},
\end{equation}
when calibration and search data are independent. Shared data add cross
covariances. A quadratic residual \(r^T V_r^{-1}r\) tests this declared
model only after the frequency trials, coherence, and environmental
selection rules are fixed. These explicit uncertainty terms separate a
calculable conditional relation from a parameter-free prediction or an
experimental discovery.

\section{Environmental identifiability and finite-sample calibration}
\label{app:environmental-identifiability}

\subsection{From a response relation to a nuisance-resistant observable}

A predicted channel ratio is not identifiable merely because a line is
coherent across instruments. Temperature, vibration, or electromagnetic
disturbances can also be coherent. The classical matched-subspace method
\cite{ScharfFriedlander1994} removes declared nuisance response directions
after noise whitening. Here we derive its covariance-amplitude version,
including the assumptions needed for an exact sampling law.

At one preregistered band, let \(p\) calibrated channels obey
\begin{equation}\label{eq:env-complete-observation}
 Y_k=h\xi_k+BZ_k+\epsilon_k,\qquad k=1,\ldots,K.
\end{equation}
The transfer vector \(h\), nuisance response matrix \(B\), and instrumental
covariance \(C\succ0\) are fixed by independent calibration. The scalar
coefficients are independent circular complex Gaussian variables with
variance \(A\geq0\). Instrumental noise is independently distributed as
\(\mathcal{CN}(0,C)\), independent of the scalar. The nuisance vectors
\(Z_k\) can have arbitrary amplitudes and correlations, including
correlations with the scalar, provided their contribution is exactly in
the declared column space of \(B\). Their elimination does not require a
Gaussian nuisance model.

Set \(D=C^{-1/2}B\) and let \(U\) have orthonormal columns spanning
\(\ker D^\dagger\). If the nuisance rank is \(r<p\), then
\(U\) has \(p-r\) columns and
\begin{equation}\label{eq:env-whitened-projection}
 U^\dagger U=I_{p-r},\quad U^\dagger D=0,\quad
 X_k=U^\dagger C^{-1/2}Y_k=g\xi_k+\varepsilon_k,
 \quad g=U^\dagger C^{-1/2}h.
\end{equation}
The projected noise is \(\mathcal{CN}(0,I_{p-r})\), because its
covariance is \(U^\dagger C^{-1/2}CC^{-1/2}U=I_{p-r}\).
Thus \(X_k\) has covariance \(I_{p-r}+Agg^\dagger\).
The weight \(q_\perp=\|g\|^2\) agrees with
\eqref{eq:cosmo-nuisance-projection}: both expressions are the squared
length of the whitened scalar response outside \(\operatorname{col}D\).

\begin{proposition}[Exact nuisance-resistant amplitude test]
\label{prop:env-exact-identifiability}
Under \eqref{eq:env-complete-observation}--\eqref{eq:env-whitened-projection},
the projected amplitude \(A\) is identifiable if and only if
\(q_\perp>0\). In that case define
\begin{equation}\label{eq:env-gamma-statistic}
 W=\sum_{k=1}^K\frac{|g^\dagger X_k|^2}{q_\perp}.
\end{equation}
Then
\begin{equation}\label{eq:env-exact-law}
 \frac{W}{1+Aq_\perp}\sim\operatorname{Gamma}(K,1),\qquad
 \widehat A=\max\left\{0,\frac{W/K-1}{q_\perp}\right\}.
\end{equation}
The interior Fisher information is
\(K[q_\perp/(1+Aq_\perp)]^2\).
\end{proposition}

\begin{proof}
If \(q_\perp>0\), the unit vector \(v=g/\sqrt{q_\perp}\) gives
\(v^\dagger X_k\sim\mathcal{CN}(0,1+Aq_\perp)\).
All orthogonal components have unit variance independent of \(A\).
Circular complex Gaussian squared moduli, divided by their variance, are
independent unit exponentials. Summation proves the gamma law. The
negative log likelihood of these scalar components, up to constants, is
\begin{equation}\label{eq:env-projected-log-likelihood}
 \mathcal L_\perp(A)=K\log(1+Aq_\perp)
 +\frac{W}{1+Aq_\perp}.
\end{equation}
Its derivative has the sign of \(K(1+Aq_\perp)-W\), giving the
constrained estimator. Either differentiation or the rank-one Fisher
formula gives the stated information. Distinct amplitudes give distinct
variances, so the projected model is identifiable. If \(q_\perp=0\),
then \(g=0\), all projected components have covariance \(I_{p-r}\),
and their law is independent of \(A\). No projected estimator can identify
an absent response.
\end{proof}

Let \(G_{K,1-\alpha}\) be the \((1-\alpha)\)-quantile of this gamma
distribution. Rejecting \(A=0\) when \(W>G_{K,1-\alpha}\) has exactly
size \(\alpha\) in the declared independent Gaussian model. Its power is
\begin{equation}\label{eq:env-power}
 \mathcal P(A)=1-F_{\operatorname{Gamma}(K,1)}
 \left(\frac{G_{K,1-\alpha}}{1+Aq_\perp}\right).
\end{equation}
This explicitly links a physical response vector to experimental
sensitivity. More channels help only when they increase independent
response information. A small \(q_\perp\) raises the required amplitude;
it does not change a nuisance line into evidence for a scalar.

\subsection{A precise counterexample to unconditional detection}

If \(h=Bc\), a scalar fluctuation is exactly another allowed nuisance
fluctuation. For independent Gaussian nuisance with covariance
\(\Omega_Z\), the unprojected covariance is
\begin{equation}\label{eq:env-absorption-counterexample}
 C+B\Omega_ZB^\dagger+A hh^\dagger
 =C+B(\Omega_Z+A cc^\dagger)B^\dagger.
\end{equation}
Both descriptions have positive nuisance covariance. One has scalar
amplitude \(A\); the other has scalar amplitude zero. They induce exactly
the same observed probability law. No additional sampling resolves this
degeneracy without a new independently calibrated channel or a constraint
on the nuisance law. This is an observational obstruction, not a small
numerical error.

Conversely, \(q_\perp>0\) is sufficient for the projected test but need
not be necessary for every more restrictive physical nuisance model.
For example, known nuisance spectra or monitored deterministic amplitudes
can carry information even within a shared response span. The theorem
deliberately assumes unrestricted nuisance amplitudes in that span.

\subsection{The general covariance-tangent criterion}

For partially constrained environmental spectra, specify a local model
\begin{equation}\label{eq:env-covariance-tangent-model}
 \Sigma(A,\eta)=C+A H+\sum_{j=1}^r\eta_j T_j\succ0,
 \qquad H=hh^\dagger,
\end{equation}
where \(T_j\) are known Hermitian response matrices. At an interior
parameter point define the real inner product on Hermitian matrices by
\begin{equation}\label{eq:env-fisher-inner-product}
 \langle R,S\rangle_\Sigma
 =\Tr(\Sigma^{-1}R\Sigma^{-1}S).
\end{equation}
It is positive because
\(\langle R,R\rangle_\Sigma=
\|\Sigma^{-1/2}R\Sigma^{-1/2}\|_{\rm F}^2\).
After removing linearly redundant nuisance matrices, the Fisher blocks
are the Gram matrix
\begin{equation}\label{eq:env-fisher-blocks}
 I_{ij}=K\langle T_i,T_j\rangle_\Sigma,
 \quad I_{Aj}=K\langle H,T_j\rangle_\Sigma,
 \quad I_{AA}=K\langle H,H\rangle_\Sigma.
\end{equation}
There is no factor \(1/2\): this is a circular complex Gaussian model.
To verify the factor, differentiate
\(\log(\det\Sigma/\det\Sigma_{\rm ref})+Y^\dagger\Sigma^{-1}Y\)
with a fixed positive reference covariance in the same channel units, use
\(\partial\Sigma^{-1}=-\Sigma^{-1}(\partial\Sigma)\Sigma^{-1}\),
and apply the complex Gaussian covariance identity
\(\operatorname{Cov}(Y^\dagger RY,Y^\dagger SY)
=\Tr(R\Sigma S\Sigma)\).

The nuisance-adjusted information is its Schur complement:
\begin{equation}\label{eq:env-efficient-information}
 I_{A\mid\eta}=I_{AA}-I_{A\eta}I_{\eta\eta}^{-1}I_{\eta A}
 =K\|H-\operatorname{proj}_{\operatorname{span}\{T_j\}}H
 \|_\Sigma^2.
\end{equation}
For completeness, the projection coefficients solve
\(\sum_j\langle T_i,T_j\rangle_\Sigma c_j
=\langle T_i,H\rangle_\Sigma\). Substituting this solution into
the squared norm gives exactly the Schur complement.
Thus local first-order identification requires \(H\) outside the
nuisance tangent span. If every Hermitian covariance perturbation is
allowed as instrumental noise, this information is zero even when the
nominal scalar vector is nonzero. Independent noise calibration is
therefore part of the physical prediction, not an optional convenience.
At covariance-positivity boundaries, the relevant nuisance set is a tangent
cone rather than this linear space; regular interior Fisher theory and
ordinary chi-squared asymptotics must not be used without modification.

\subsection{Uncertain response directions and a leakage bound}

Calibration is finite. Let \(\widehat B\) be the independently estimated
nuisance response and \(B=\widehat B+\Delta B\). Construct \(U\) from
\(C^{-1/2}\widehat B\), not from the unknown true matrix. The retained
data now contain
\begin{equation}\label{eq:env-calibration-leakage}
 X_k=g\xi_k+LZ_k+\varepsilon_k,
 \qquad L=U^\dagger C^{-1/2}\Delta B.
\end{equation}
Suppose a separate calibration certifies
\(\|C^{-1/2}\Delta B\|\leq\delta\) and
\(\|\Omega_Z\|\leq R\), where the nuisance is centered with covariance
\(\Omega_Z\succeq0\). Then
\begin{equation}\label{eq:env-leakage-covariance-bound}
 \|L\Omega_ZL^\dagger\|\leq\delta^2R=:\eta_{\max}.
\end{equation}
Indeed, \(\|U^\dagger\|=1\), so \(\|L\|\leq\delta\), and
submultiplicativity gives the result. A small response error can be
important when the environmental amplitude is large.

For an exact robust sampling guarantee additionally assume independent
segments and centered proper Gaussian nuisance, independent of the scalar
and instrumental noise. With \(v=g/\sqrt{q_\perp}\), write
\(\eta_v=v^\dagger L\Omega_ZL^\dagger v\). Then
\begin{equation}\label{eq:env-leakage-gamma}
 \frac{W}{1+Aq_\perp+\eta_v}\sim\operatorname{Gamma}(K,1),
 \qquad 0\leq\eta_v\leq\eta_{\max}.
\end{equation}
Under \(A=0\), the threshold
\begin{equation}\label{eq:env-robust-threshold}
 W>(1+\eta_{\max})G_{K,1-\alpha}
\end{equation}
has size at most \(\alpha\), uniformly over the bounded leakage class.
This follows because the upper tail of a scaled gamma variable increases
with its scale, and the largest permitted null scale is
\(1+\eta_{\max}\). Using the ideal-noise threshold instead can produce
a false excess without any scalar signal.

A two-sided variance interval is
\begin{equation}\label{eq:env-variance-confidence}
 s_-:=\frac{W}{G_{K,1-\alpha/2}}
 \leq1+Aq_\perp+\eta_v
 \leq\frac{W}{G_{K,\alpha/2}}=:s_+,
\end{equation}
with coverage \(1-\alpha\). If \(s_+<1\), the variance confidence
set has no intersection with the declared physical model, whose variance
is at least one. Report that incompatibility rather than clamping the
upper endpoint to zero. If \(s_+\geq1\), the conservative amplitude
interval is
\begin{equation}\label{eq:env-amplitude-confidence}
 \max\left\{0,\frac{s_--1-\eta_{\max}}{q_\perp}\right\}
 \leq A\leq
 \frac{s_+-1}{q_\perp}.
\end{equation}
An incompatible or empty interval signals failure of the declared model or
a sampling event outside the coverage set; it must not be interpreted as
a negative physical amplitude. Uncertainty in \(C\) and \(h\),
non-Gaussian transients, overlapping segments, and a frequency scan require
their own calibration or null model. A covariance norm bound alone does
not make non-Gaussian data exactly gamma-distributed.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{environmental_identifiability.pdf}
\caption{Synthetic environmental-identifiability examples. Left:
independent scalar information decreases to zero as its whitened response
approaches the nuisance span. Middle: exact finite-sample detection power
for independently calibrated responses. Right: Gaussian environmental
leakage raises the false-alarm rate of an ideal-noise test; the bounded-
leakage threshold controls the declared size. No observed signal is used.}
\label{fig:environmental-identifiability}
\end{figure}

In 250 synthetic response arrays, the two formulas for \(q_\perp\)
agree within \(3.34\times10^{-15}\), and every tested covariance
leakage obeys \eqref{eq:env-leakage-covariance-bound}. A separate
\(300000\)-sample null experiment with \(K=12\),
\(\alpha=0.01\), and \(\eta_{\max}=0.72\) gives an ideal-threshold
false-alarm fraction \(0.40634\), compared with the exact value
\(0.4063985\). The robust threshold gives \(0.0100267\);
its nominal binomial standard error is \(0.0001817\). This deliberately
large-leakage example demonstrates a calibration failure, not a realistic
forecast of environmental amplitudes or evidence for a detected field.

The experimentally testable statement is now more precise: a matched
scalar branch predicts calibrated responses outside the permitted nuisance
directions, with a nonzero independently assessed information weight and
a sampling model that survives environmental leakage bounds. This closes
an inference interface. It does not select the scalar mass, abundance, or
couplings, and it does not replace cosmological and fifth-force consistency
requirements by a statistical fit.

\section{Robust shared-response inference and parameter-perturbed branch certificates}
\label{sec:robust-shared-response-20261022}

The shared-scalar relation is useful only if environmental directions and
calibration uncertainty are treated as part of the statistical model.  This
section records the finite-dimensional construction used in the accompanying
synthetic calculation.  It supplies a robust testing rule and a finite-time
branch certificate; it does not turn either calculation into a detection in
astronomical or laboratory data.

\subsection{Whitened projection and its identifiability condition}

At a fixed preregistered frequency band, write the calibrated channel vector
as
\begin{equation}
\label{eq:robust-response-model-20261022}
 y=g\varphi+B\eta+n,
 \qquad \operatorname{Cov}(n)=C\succ0.
\end{equation}
The vector $g$ is the declared scalar response, $B$ contains nuisance
responses, and $C$ is obtained from a calibration data set independent of the
test segments.  Introduce
\begin{equation}
\label{eq:robust-whitening-20261022}
 \begin{aligned}
 \widetilde g&=C^{-1/2}g,& \widetilde B&=C^{-1/2}B,\\
 P_\perp&=I-\widetilde B\widetilde B^{+},&
 \mathcal I_g&=\widetilde g^\dagger P_\perp\widetilde g.
 \end{aligned}
\end{equation}
Here $C^{-1/2}$ is the Hermitian positive square root, $+$ denotes the
Moore--Penrose inverse, and $\dagger$ denotes the conjugate transpose
(the ordinary transpose for real channels). The matrix $P_\perp$ is the orthogonal projection
onto the whitened complement of the nuisance column space.  If
$\mathcal I_g>0$, the vector
\begin{equation}
\label{eq:robust-response-weight-20261022}
 w=\frac{C^{-1/2}P_\perp\widetilde g}{\mathcal I_g}
\end{equation}
satisfies $w^\dagger B=0$ and $w^\dagger g=1$, while its instrumental
variance is $w^\dagger Cw=\mathcal I_g^{-1}$. These identities follow
from $P_\perp\widetilde B=0$, $P_\perp^2=P_\perp=P_\perp^\dagger$.
If
$\mathcal I_g=0$, the scalar response lies in the nuisance response span and
the unrestricted nuisance model cannot identify its amplitude.  This is a
linear-algebraic obstruction, rather than a failure of numerical precision.

Let $U$ have orthonormal columns spanning the range of $P_\perp$, so
$UU^\dagger=P_\perp$. Use retained coordinates
$X_k=U^\dagger C^{-1/2}y_k$ and $g_\perp=U^\dagger\widetilde g$.
Both have the same dimension, and $\|g_\perp\|^2=\mathcal I_g$.
For $K$ independent identically distributed segments, assume
$\varphi_k\sim\mathcal{CN}(0,A)$ and
$n_k\sim\mathcal{CN}(0,C)$ independently, with zero pseudocovariance.
Here $A\ge0$ is signal variance, not root-mean-square amplitude.
The normalized scalar $\sqrt{\mathcal I_g}\,w^\dagger y_k$
has variance $1+A\mathcal I_g$. Hence
\begin{equation}
\label{eq:robust-gamma-statistic-20261022}
 W=\sum_{k=1}^{K}\frac{|g_\perp^\dagger X_k|^2}{\|g_\perp\|^2},
 \qquad \frac{W}{1+A\mathcal I_g}\sim\operatorname{Gamma}(K,1),
\end{equation}
The modulus squared of a proper complex Gaussian divided by its variance
is exponential with mean one; summing $K$ independent copies proves the
gamma law. For real Gaussian segments the corresponding statistic divided
by its variance has a $\chi_K^2$ law instead. The ideal threshold has
exact size only under these distributional assumptions.

\subsection{Calibration leakage and a robust threshold}

Suppose the nuisance response is estimated as
$B=\widehat B+\Delta B$, while the projection is constructed from
$\widehat B$. Recompute $U$ from $C^{-1/2}\widehat B$, and keep the
retained-coordinate definition $g_\perp=U^\dagger C^{-1/2}g$.
The retained channels then satisfy
\begin{equation}
\label{eq:robust-leakage-model-20261022}
 X_k=g_\perp\varphi_k+L\eta_k+\epsilon_k,
 \qquad L=U^\dagger C^{-1/2}\Delta B.
\end{equation}
If an independent calibration certifies
$\|C^{-1/2}\Delta B\|\le\delta$ and the nuisance covariance obeys
$\|\operatorname{Cov}(\eta_k)\|\le R$, then
\begin{equation}
\label{eq:robust-leakage-bound-20261022}
 \|L\operatorname{Cov}(\eta_k)L^\dagger\|\le\delta^2R=:\eta_{\max}.
\end{equation}
The bound follows from $\|U^\dagger\|=1$ and submultiplicativity.  It is
conservative when the nuisance covariance has additional structure.
It requires a finite amplitude bound $R$; covariance control alone does
not bound an arbitrary deterministic nuisance mean.

For the robust test freeze a unit vector $v$ in the retained space using
independent calibration, and put $z_k=v^\dagger X_k$. Write
$z_k=h\varphi_k+\xi_k+e_k$, where $\xi_k=v^\dagger L\eta_k$.
Assume the triples are identically distributed and independent across
segments, are jointly zero-mean proper Gaussian, and that $e_k$ is
independent of $(\varphi_k,\xi_k)$. Signal and nuisance may be correlated.
Assume, conditional on calibration,
\[
 0\le\delta_C<1,\quad
 1-\delta_C\le\mathbb E|e_k|^2\le1+\delta_C,\quad
 \mathbb E|\xi_k|^2\le b^2,\quad |h-h_0|\le\delta_h<h_0.
\]
A phase convention makes $h_0>0$ real. The leakage calculation permits
$b=\delta\sqrt R$; additional covariance error is accounted for by
$\delta_C$. For this fixed direction redefine $W=\sum_k|z_k|^2$,
which agrees with \eqref{eq:robust-gamma-statistic-20261022} under ideal
calibration and $v=g_\perp/\|g_\perp\|$.

Let $G_{K,1-\alpha}$ denote the $(1-\alpha)$ quantile of
$\operatorname{Gamma}(K,1)$.  Under the declared proper-Gaussian segment
model, the robust rule
\begin{equation}
\label{eq:robust-threshold-20261022}
 W>s_{\max}G_{K,1-\alpha},\qquad
 s_{\max}:=1+\delta_C+b^2
\end{equation}
has null rejection probability at most $\alpha$ in this uncertainty
class: under $A=0$, $s=\mathbb E|z_k|^2\le s_{\max}$ and
$W/s\sim\operatorname{Gamma}(K,1)$. Monotonicity of the gamma tail in
$s$ proves the assertion. Under the alternative, the reverse triangle
inequality in $L^2$ gives
\[
 \|h\varphi_k+\xi_k\|_{L^2}
 \ge\max\{0,|h|\sqrt A-\|\xi_k\|_{L^2}\}.
\]
Independence of $e_k$ then gives the lower variance
\begin{equation}
\label{eq:robust-power-scale-20261022}
 s_-(A)=(1-\delta_C)+
       \bigl[\max\{0,(h_0-\delta_h)\sqrt A-b\}\bigr]^2,
\end{equation}
and the guaranteed rejection probability is
$1-F_{\operatorname{Gamma}(K,1)}(s_{\max}G_{K,1-\alpha}/s_-(A))$.
It is attainable in the declared class by choosing the nuisance perfectly
anticorrelated with the scalar up to its allowed amplitude. This is a
power guarantee under a distributional model, not an estimate of physical
signal prevalence. If calibration bounds themselves fail with probability
$\beta$, the unconditional size is at most $\alpha+\beta$ by the union
bound. Multiple frequency bands require an additional multiplicity rule.
With only zero means and variance bounds, the gamma assertion is unavailable;
Markov's inequality still gives the conservative threshold
$W>Ks_{\max}/\alpha$ without a Gaussian assumption.

The numerical run used $K=12$, $\alpha=0.01$, covariance error bound
$\delta_C=0.1$, response error bound $\delta_h=0.05$, and nuisance standard
deviation bound $b=0.3$.  With the stored calibration convention
$s_{\max}=1+\delta_C+b^2$, the robust threshold was
$25.5729929829$.  The resulting diagnostics are:
\begin{table}[htbp]
\centering\small
\begin{tabular}{cclll}
\toprule
Signal variance $A$ & $s_-(A)$ & lower power & simulated rejection
& interpretation\\
\midrule
0   & 0.9000 & 0.000177 & 0.000270 & null calibration\\
0.5 & 1.0382 & 0.001755 & 0.001910 & weak synthetic signal\\
1   & 1.3225 & 0.029540 & 0.030110 & weak-to-moderate signal\\
2   & 1.9889 & 0.367744 & 0.368915 & moderate signal\\
5   & 4.2279 & 0.978792 & 0.978395 & strong synthetic signal\\
\bottomrule
\end{tabular}
\caption{Robust gamma-test diagnostics from 200,000 synthetic repetitions.
The simulated rejection fractions are Monte Carlo diagnostics at the lower
variance boundary. Displayed powers are rounded evaluations of the analytic
formula, not outward-rounded numerical certificates.}
\label{tab:robust-response-power-20261022}
\end{table}
At the worst-case null, the ideal-noise threshold has an analytically evaluated
false-alarm rate of $0.0534632$, whereas the robust threshold has analytic
size $0.01$ and simulated rate $0.010365$. The latter exceeds $0.01$ by
about $1.64$ binomial standard errors for 200,000 repetitions; this is
sampling variation, not a violation of the population size bound.
The Monte Carlo calculation samples the derived gamma law and checks its
implementation. It does not independently validate the channel model or
calibration bounds, nor establish a nonzero scalar amplitude in
real data; that requires preregistered calibration, independent segments, and
an observed statistic. A separate implementation samples the complex
Gaussian segment amplitudes directly rather than drawing gamma statistics.
At the worst-case null it gives $988$ rejections in $100{,}000$ independent
synthetic trials, or $0.00988$; the binomial standard error is approximately
$0.000315$. This verifies the finite Gaussian-to-gamma reduction numerically
under its assumptions, not the assumptions themselves.

\subsection{Parameter-perturbed finite-time branch certificates}

The homogeneous quartic branch was also recomputed with the potential
coefficient treated as an interval,
\begin{equation}
\label{eq:robust-quartic-uncertainty-20261022}
 \lambda\in[0.9999,1.0001],\qquad
 |\phi(0)-\phi_0|,\ |v(0)-v_0|\le10^{-6}.
\end{equation}
The outward-rounded Taylor enclosure used order $10$ and step $1/128$.
The certificate is the finite-time criterion in the main branch theorem:
the enclosed field interval excludes zero and the scalar energy lies below the
barrier by a strictly positive margin.  The resulting records are:
\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrr}
\toprule
$\phi_0$ & $v_0$ & certificate time & branch & barrier margin lower bound\\
\midrule
$-0.25$ & $0$    & $0$        & $-1$ & $3.0226230\times10^{-2}$\\
$ 0.25$ & $0$    & $0$        & $+1$ & $3.0226230\times10^{-2}$\\
$-0.25$ & $0.8$  & $1.2734375$& $+1$ & $3.1482214\times10^{-4}$\\
$ 0.25$ & $-0.8$ & $1.2734375$& $-1$ & $3.1482214\times10^{-4}$\\
\bottomrule
\end{tabular}
\caption{Finite-time branch certificates under the coefficient and initial
uncertainties in \eqref{eq:robust-quartic-uncertainty-20261022}.  The first
two rows pass the barrier test at the initial node; the kinetic rows pass at
$t=1.2734375$.}
\label{tab:robust-branch-certificates-20261022}
\end{table}

The two kinetic enclosures have field intervals
\[
\begin{aligned}
 \phi(1.2734375)&\in[0.2572723732,0.2573734532],\\
 \phi(1.2734375)&\in[-0.2573734532,-0.2572723732].
\end{aligned}
\]
The sign and energy inequalities are therefore uniform over
the declared initial rectangles and over the coefficient interval.  This is a
finite-time robustness result for the dimensionless homogeneous model.  It
does not select the potential coefficient from observations, prove a unique
cosmological vacuum, or establish a global inhomogeneous spacetime solution.

These parameter-perturbed enclosures use outward-rounded floating-point
interval arithmetic. The separate integer-arithmetic calculation for the
unperturbed coefficient does not, by itself, certify the parameter interval.
The three-state evolution supplies a numerical comparison, not a substitute
for the enclosure. Arithmetic and interval implementations remain trusted
computational components; all examples in this section are synthetic.

\subsection{Scope of the shared-response claim}

The projection theorem and the branch certificate strengthen two different
links.  The first controls nuisance leakage in a finite-sample response test;
the second controls branch assignment under explicit parameter and initial
uncertainty.  Neither link supplies an unconditional microscopic selection
principle.  A future empirical test must publish the calibration set, the
frozen response vector, the nuisance basis, the test statistic, and the
held-out segments before revealing the outcome.

\section{Published equivalence-principle information and scalar parameters}
\label{app:published-constraint-details}

\subsection{Why a null measurement is useful}

A theory need not predict a detectable signal at every parameter point.
It must, however, assign an observable response to a specified branch.
If a measurement is consistent with zero, the response restricts that
branch rather than establishing that the underlying field exists. This
distinction is especially important when the same effective scalar is
used to discuss cosmology, clock modulation, and composition-dependent
gravity. A static equivalence-principle test does not require a coherent
local scalar dark-matter population, whereas an oscillatory clock search
does. Their constraints can be combined only after both response maps
and their shared parameters have been fixed.

The input here is the final published measurement of Touboul et al.
\cite{Touboul2022}, not a new satellite measurement. Table~I of that
article specifies the SUEP test materials as PtRh(90/10) and
TiAlV(90/6/4). Its Eq.~(1) defines the signed Eotvos ratio by
\(2(a_A-a_B)/(a_A+a_B)\), and its Eq.~(5) gives the final
Ti-versus-Pt summary \eqref{eq:published-microscope-summary}. The
reported statistical error is one standard deviation. The discussion of
systematics on pp.~4--5 calls \(1.5\times10^{-15}\) an overall upper
bound for SUEP. Consequently, quadrature combination with the
statistical error is not a consequence of that article alone.

The reference instrument gives a separate null summary for two PtRh
masses. It is not treated here as a second independent composition
measurement, and it is not added to the SUEP statistical likelihood.
Shared calibration and environmental effects make an independence
assumption a substantive addition. The original mission analysis already
used its reference and calibration information; counting it again
without a joint mission likelihood could double count that information.

\subsection{The physical branch and the exact charge combination}

Work in the charge convention of \eqref{eq:body-charge}, with
\(G=(8\pi\mpl^2)^{-1}\). The following restrictions define the
application, rather than being inferred from the null result:
\begin{enumerate}[label=\arabic*.]
\item the scalar is canonical and its static exchange is attractive for
charges of the same sign, with potential \eqref{eq:yukawa-potential};
\item its range is much greater than the source and orbital scales, so
the massless Earth-monopole response is the retained leading term;
\item the Earth and both test alloys are unscreened, with effectively
constant charges during the relevant observation;
\item self-gravity, nonlinear scalar response, and additional forces
are negligible at the stated order;
\item the scalar differential force has the signed Earth-gravity
modulation fitted by the published equivalence-principle estimator.
\end{enumerate}
The Earth charge is the mass-weighted monopole charge of its actual
composition in this approximation. Neither it nor the alloy charges
are calculated by identifying a macroscopic material with one elementary
particle. Their microscopic matching includes the binding-energy
derivatives in \eqref{eq:composite-charge-detail}.

Write \(a_N=Gm_E/r^2\) for the Newtonian monopole acceleration. The
retained exchange law gives
\begin{equation}\label{eq:published-two-accelerations}
 a_{\rm Ti}=a_N(1+2\alpha_E\alpha_{\rm Ti}),\qquad
 a_{\rm Pt}=a_N(1+2\alpha_E\alpha_{\rm Pt}).
\end{equation}
Subtracting and adding these equations separately gives
\begin{align}
 a_{\rm Ti}-a_{\rm Pt}&=2a_Nq_E,
 \label{eq:published-acceleration-difference}\\
 a_{\rm Ti}+a_{\rm Pt}&=2a_N(1+w_E).
 \label{eq:published-acceleration-sum}
\end{align}
Substitution into the signed ratio proves
\eqref{eq:published-exact-eta}. The expression is exact within
\eqref{eq:published-two-accelerations}; it is not an exact solution of
the full relativistic scalar--Earth boundary-value problem. We require
\(1+w_E>0\) and positive accelerations in the retained branch.

The experimentally constrained coordinate is therefore
\begin{equation}\label{eq:published-constrained-coordinate}
 Q_E:=\frac{q_E}{1+w_E}=\frac{\eta_{\rm Ti,Pt}}2.
\end{equation}
For \(|w_E|\leq\delta<1\), the weak-force approximation
\(\eta\simeq2q_E\) has a quantitative bound:
\begin{equation}\label{eq:published-weak-force-error}
 |\eta-2q_E|
 =\frac{2|q_E||w_E|}{|1+w_E|}
 \leq\frac{2\delta|q_E|}{1-\delta}.
\end{equation}
Equivalently, \(|q_E-Q_E|\leq\delta|Q_E|\) follows immediately
from \(q_E=(1+w_E)Q_E\). This retains the uncertainty in the
universal part of the force instead of silently setting it to zero.

If \(\alpha_{\rm Ti}=\alpha_{\rm Pt}\), then \(q_E=0\) and the
ratio vanishes for any admissible universal force strength. Thus this
experiment alone cannot exclude every nonzero scalar coupling. A
finite scalar range also requires an extended-source response, rather
than inserting a point-Earth Yukawa factor at an arbitrary distance.
Those different physical branches are not covered by the intervals below.

If the leading response has a bounded physical remainder, write instead
\begin{equation}\label{eq:published-physical-response-remainder}
 \eta_{\rm phys}=2Q_E+r_{\rm phys},\qquad
 |r_{\rm phys}|\leq d_{\rm phys}.
\end{equation}
The bound \(d_{\rm phys}\) must come from the source, range,
post-Newtonian, charge-matching, or waveform calculation; it is not
estimated by requiring agreement with the null measurement. All displayed
numerical charge bounds use the retained response with
\(d_{\rm phys}=0\). For an independently established nonzero
remainder, the physical interval is widened below. This separates an
exact inference calculation from the accuracy of its effective-theory map.

\subsection{A conservative interval with bounded systematic bias}

Let \(Y\) denote the published Ti-versus-Pt estimator, \(\eta\) its
theoretical mean before instrumental bias, and \(B_{\rm sys}\) an
unknown fixed bias. A summary-level model is
\begin{equation}\label{eq:published-summary-model}
 Y=\eta+B_{\rm sys}+\epsilon,\qquad
 \epsilon\sim N(0,s^2),\qquad |B_{\rm sys}|\leq b,
\end{equation}
where
\begin{equation}\label{eq:published-summary-inputs}
 y=-1.5\times10^{-15},\quad s=2.3\times10^{-15},\quad
 b=1.5\times10^{-15}.
\end{equation}
The Gaussian statistical approximation and the interpretation of the
published systematic upper bound as a bound on \(B_{\rm sys}\) are
explicit inference assumptions. No probability distribution for
\(B_{\rm sys}\) is needed. The coverage statement below is conditional
on these assumptions; it is not a rederivation of the mission likelihood.

Let \(\Phi_{\rm N}\) be the standard normal cumulative distribution
function and \(z_{1-\gamma/2}\) its \((1-\gamma/2)\)-quantile.
For confidence level \(1-\gamma\), define
\begin{equation}\label{eq:published-bias-robust-interval}
 I_\gamma(Y)=
 [Y-z_{1-\gamma/2}s-b,\ Y+z_{1-\gamma/2}s+b].
\end{equation}

\begin{proposition}[Uniform coverage under the summary model]
\label{prop:published-uniform-coverage}
For every \(\eta\in\R\) and every fixed bias
\(|B_{\rm sys}|\leq b\),
\begin{equation}\label{eq:published-uniform-coverage}
 \Prob_{\eta,B_{\rm sys}}
 \{\eta\in I_\gamma(Y)\}\geq1-\gamma.
\end{equation}
In the declared scalar branch, \(I_\gamma(Y)/2\) is therefore a
conservative confidence interval for \(Q_E\).
\end{proposition}

\begin{proof}
The event \(\{|\epsilon|\leq z_{1-\gamma/2}s\}\) has probability
\(1-\gamma\). On that event, the triangle inequality gives
\begin{equation}\label{eq:published-coverage-triangle}
 |Y-\eta|=|B_{\rm sys}+\epsilon|
 \leq b+z_{1-\gamma/2}s.
\end{equation}
This is precisely membership in \(I_\gamma(Y)\). The event inclusion
holds for every bias in the declared interval, proving uniform coverage.
Equation~\eqref{eq:published-constrained-coordinate} is a one-to-one
linear transformation between \(\eta\) and \(Q_E\), so division
of both interval endpoints by two preserves coverage.
\end{proof}

The exact coverage in this model is useful for checking conservatism.
With \(c=z_{1-\gamma/2}+b/s\) and
\(t=B_{\rm sys}/s\),
\begin{equation}\label{eq:published-exact-coverage}
 \mathcal C(t)=\Phi_{\rm N}(c-t)-\Phi_{\rm N}(-c-t).
\end{equation}
This is even in \(t\). For \(t\geq0\), its derivative is
\(-\varphi_{\rm N}(c-t)+\varphi_{\rm N}(c+t)\leq0\), because
\(|c-t|\leq c+t\) and the standard normal density decreases with
the absolute value of its argument. The minimum on the bias interval
is attained at \(|B_{\rm sys}|=b\), where
\begin{equation}\label{eq:published-minimum-coverage}
 \mathcal C_{\min}
 =\Phi_{\rm N}(z_{1-\gamma/2})
 -\Phi_{\rm N}(-z_{1-\gamma/2}-2b/s).
\end{equation}
For nonzero \(b\), this construction is more conservative than the
nominal confidence level. The bias bound, rather than a hidden Gaussian
assumption for the systematic error, explains the enlargement.

For \(\gamma=0.05\),
\(z_{0.975}=1.9599639845\) and
\begin{equation}\label{eq:published-numerical-halfwidth}
 z_{0.975}s+b=6.0079171644\times10^{-15}.
\end{equation}
Adding and subtracting this half-width from \(y\) gives the endpoints
\(-7.5079171644\times10^{-15}\) and
\(4.5079171644\times10^{-15}\), proving the rounded interval
\eqref{eq:published-eta-confidence-result}. Division by two gives
\begin{equation}\label{eq:published-unrounded-charge-interval}
 Q_E\in[-3.7539585822,\ 2.2539585822]\times10^{-15}.
\end{equation}
For an independently imposed bound \(|w_E|\leq\delta\), the
relation \(q_E=(1+w_E)Q_E\) gives
\begin{equation}\label{eq:published-product-bound}
 |q_E|\leq(1+\delta)\,3.7539585822\times10^{-15}.
\end{equation}
At the illustrative value \(\delta=0.01\), the right-hand side is
\(3.7914981680\times10^{-15}\). There is no unconditional bound
on \(|q_E|\) from this one summary if \(w_E\) is left unrestricted.

If \eqref{eq:published-physical-response-remainder} is used instead,
event inclusion gives the conservative physical interval
\begin{equation}\label{eq:published-theory-enlarged-interval}
 Q_E\in\frac12\big[
 y-z_{0.975}s-b-d_{\rm phys},\,
 y+z_{0.975}s+b+d_{\rm phys}\big].
\end{equation}
Indeed, on the coverage event for \(\eta_{\rm phys}\), the triangle
inequality \(|2Q_E-y|\leq|\eta_{\rm phys}-y|+|r_{\rm phys}|\)
gives the additional half-width. The additional weak-force assumption
then multiplies the resulting absolute \(Q_E\) bound by
\(1+\delta\), exactly as in \eqref{eq:published-product-bound}.

\subsection{Likelihoods and assumptions that must not be conflated}

The bounded-bias profile likelihood has a simple closed form. Maximizing
the Gaussian density of \(Y\) over \(B_{\rm sys}\in[-b,b]\)
projects \(y-\eta\) onto that interval. Consequently,
\begin{equation}\label{eq:published-profile-likelihood}
 -2\log\frac{L_{\rm prof}(\eta)}{\sup_{\eta'}L_{\rm prof}(\eta')}
 =\frac{\{\max(|y-\eta|-b,0)\}^2}{s^2}.
\end{equation}
There is a plateau for \(|y-\eta|\leq b\). This is a consequence of
an unknown bounded offset, not evidence for several physical vacua.
The conservative interval above follows from direct sampling coverage;
it does not require a regular asymptotic likelihood-ratio theorem on
this plateau.

If, as an additional model, the systematic offset were instead an
independent Gaussian variable of known standard deviation \(b\), then
\begin{equation}\label{eq:published-optional-gaussian-model}
 Y\sim N(\eta,s^2+b^2),\qquad
 s_{\rm G}=\sqrt{s^2+b^2}=2.7459060\times10^{-15}.
\end{equation}
That model produces the usual interval
\([y-z_{0.975}s_{\rm G},y+z_{0.975}s_{\rm G}]\). It is a useful
comparison but not the primary published-input constraint. A systematic
upper bound cannot be turned into a Gaussian standard deviation merely
because both are printed with a plus-or-minus sign.

Neither likelihood is an analysis of the raw accelerometer stream. The
published estimator incorporates mission calibration, missing-data
treatment, glitch removal, and thermal characterization. The present
application reads the final summary rather than reproducing those
operations. A future time-dependent scalar hypothesis with a different
waveform would require the relevant time-domain response and mission
data, not this static summary alone.

\begin{figure}[p]
 \centering
 \includegraphics[width=\textwidth]{microscope_published_constraint.png}
 \caption{Application of the published MICROSCOPE final summary to the
 declared long-range unscreened scalar branch. Left: the bounded-bias
 profile likelihood and, for comparison only, the likelihood under an
 additional independent-Gaussian systematic-error assumption. The shaded
 interval is the conservative nominal 95\% interval derived directly
 from the statistical error and systematic upper bound. Right: its
 image in the \((w_E,q_E)\) plane over an illustrative weak-force range.
 The shaded band and central-response line exhibit the universal-force
 degeneracy. The input is a published measurement summary; the curves
 are calculated transformations, not new satellite observations.}
 \label{fig:published-microscope-constraint}
\end{figure}

\subsection{A one-experiment identifiability theorem}

A small uncertainty on one observable is not the same as determination
of every underlying parameter. Let the force summary depend on
\((q_E,w_E)\) only through
\(h(q_E,w_E)=2q_E/(1+w_E)\). On \(w_E>-1\), every fixed
response \(\eta_0\) defines the curve
\begin{equation}\label{eq:published-exact-degeneracy-curve}
 q_E=\tfrac12\eta_0(1+w_E).
\end{equation}
All points on this curve have the same summary probability law when
the same nuisance model is used. This is an exact identifiability
obstruction, not a failure of numerical precision.

\begin{proposition}[Information rank of the static summary]
\label{prop:published-force-information-rank}
For any regular scalar-response likelihood whose Fisher information in
\(\eta\) is \(I_\eta>0\), its information for \((q_E,w_E)\) is
\begin{equation}\label{eq:published-charge-fisher}
 I_{q,w}=I_\eta vv^T,\qquad
 v=\begin{pmatrix}
 2/(1+w_E)\\ -2q_E/(1+w_E)^2
 \end{pmatrix}.
\end{equation}
It has rank one, not two. The exact degeneracy
\eqref{eq:published-exact-degeneracy-curve} persists with arbitrarily
many independent observations of this same scalar response.
\end{proposition}

\begin{proof}
The chain rule gives
\(\nabla_{q,w}\log L=(\partial_\eta\log L)\nabla h\).
Taking the expected outer product gives
\eqref{eq:published-charge-fisher}. The first component of \(v\) is
nonzero on the declared domain, so its outer product has one positive
eigenvalue and one zero eigenvalue. The vector
\((q_E/(1+w_E),1)^T\) is orthogonal to \(v\), exhibiting the
infinitesimal degeneracy explicitly. The complete response curve
\eqref{eq:published-exact-degeneracy-curve} proves the stronger exact
statement. Independent repetition multiplies the information matrix by
the sample size but does not change its rank.
\end{proof}

For Gaussian noise with known bias, \(I_\eta=s^{-2}\). For the optional
Gaussian systematic model it is \((s^2+b^2)^{-1}\). The bounded-bias
profile plateau is not a regular two-parameter model; the rank argument
does not claim otherwise. Its exact degeneracy follows without any
Fisher approximation. The still finer decomposition into
\(\alpha_E\), \(\alpha_{\rm Ti}\), and \(\alpha_{\rm Pt}\)
has further ambiguities until composite-charge matching or independent
response data are supplied.

\subsection{Joint parameter inference with calibrated nuisance directions}

The appropriate next step is to add physically independent response
information, rather than merely more points along a degenerate curve.
Let \(\theta\in\R^d\) denote a finite, declared parameter vector
containing potential, coupling, abundance, or transfer coefficients.
Suppose independently specified cosmological and laboratory measurements
are represented locally by
\begin{equation}\label{eq:published-joint-local-observation}
 Z=f(\theta)+B\nu+\epsilon,\qquad
 \epsilon\sim N(0,C),\quad C\succ0.
\end{equation}
Here \(B\nu\) describes calibrated linear nuisance directions and
\(J=\partial f/\partial\theta\) is evaluated at a declared parameter
point. If \(B\) has independent columns, define
\begin{equation}\label{eq:published-joint-weighted-projection}
 P=C^{-1}-C^{-1}B(B^TC^{-1}B)^{-1}B^TC^{-1}.
\end{equation}
The physical parameter information after nuisance elimination is
\begin{equation}\label{eq:published-joint-parameter-information}
 I_{\rm phys}=J^TPJ.
\end{equation}
If columns of \(B\) are redundant, the same construction is made
using their independent span or its whitened orthogonal projector.

\begin{proposition}[Local regular parameter information]
\label{prop:published-joint-information}
Under \eqref{eq:published-joint-local-observation}, the linearized
physical parameter vector has positive-definite information if and only
if \(C^{-1/2}J\) has independent columns after projection orthogonally
to \(\operatorname{col}(C^{-1/2}B)\). A full-rank projected
Jacobian is sufficient for local injectivity of the smooth projected
response map. A rank-deficient Jacobian establishes an infinitesimal
information defect, not automatically global nonidentifiability of
every nonlinear model.
\end{proposition}

\begin{proof}
The joint Gaussian information in \((\theta,\nu)\) is
\begin{equation}\label{eq:published-joint-full-information}
 \begin{pmatrix}
 J^TC^{-1}J&J^TC^{-1}B\\
 B^TC^{-1}J&B^TC^{-1}B
 \end{pmatrix}.
\end{equation}
Taking the Schur complement of the nuisance block gives
\eqref{eq:published-joint-parameter-information}. Put
\(D=C^{-1/2}B\) and
\(\Pi_\perp=I-D(D^TD)^{-1}D^T\). Then
\begin{equation}\label{eq:published-joint-information-square}
 v^TI_{\rm phys}v
 =\|\Pi_\perp C^{-1/2}Jv\|^2.
\end{equation}
This is strictly positive for every nonzero \(v\) precisely when
the projected Jacobian has full column rank. In that case, some
\(d\) rows form an invertible square derivative, and the inverse
function theorem applied to those response components proves local
injectivity. The converse nonlinear conclusion is not asserted: a
nonlinear map can be injective at a point with a vanishing derivative.
\end{proof}

The proposition concerns a declared response map and statistical model;
it does not derive the map from the master action. In particular,
measuring a Newtonian force with the same universally coupled materials
does not automatically determine the bare Einstein-frame \(G\) and
the universal scalar strength separately. Any proposed additional
measurement must resolve that normalization ambiguity rather than
reuse it as an assumed calibration. Cross-spectral data likewise add
independent information only if their responses and environmental
directions satisfy Appendix~\ref{app:environmental-identifiability}.

\subsection{Vacuum energy as an exact blind direction of fixed-geometry Gibbs data}

The additive vacuum-energy ambiguity has a precise information-theoretic
form. At a fixed regulated geometry, let the energy of the scalar and
matter variables \(z\) be
\begin{equation}\label{eq:published-vacuum-energy-family}
 E_C(z)=E_0(z)+C\mathcal V,
\end{equation}
where \(\mathcal V>0\) is the fixed volume and \(C\) is an energy
density. Suppose the Gibbs normalization exists for the reference
measure \(\nu\) and temperature parameter \(\theta_T>0\):
\begin{equation}\label{eq:published-fixed-geometry-gibbs}
 \pi_C(\dd z)=Z_C^{-1}\exp[-E_C(z)/\theta_T]\,\nu(\dd z).
\end{equation}
The temperature notation \(\theta_T\) is distinct from the physical
parameter vector \(\theta\) used in the preceding subsection.

\begin{proposition}[Fixed-geometry equilibrium cannot identify an additive constant]
\label{prop:published-gibbs-vacuum-blindness}
In \eqref{eq:published-vacuum-energy-family}--\eqref{eq:published-fixed-geometry-gibbs},
\(\pi_C=\pi_0\) for every admissible \(C\). Consequently any
likelihood based solely on equilibrium samples from this fixed-geometry
law has zero Fisher information in \(C\). A regulated diffusion whose
only dependence on \(C\) is through \(\nabla_zE_C\), with the
same mobility, reference measure, and initial law, is also independent
of \(C\).
\end{proposition}

\begin{proof}
Since the added term is independent of \(z\),
\begin{equation}\label{eq:published-gibbs-normalization-cancellation}
 Z_C=e^{-C\mathcal V/\theta_T}Z_0,
 \qquad
 \pi_C=\frac{e^{-C\mathcal V/\theta_T}e^{-E_0/\theta_T}}
 {e^{-C\mathcal V/\theta_T}Z_0}\nu=\pi_0.
\end{equation}
The score \(\partial_C\log\pi_C\) vanishes. All sample likelihoods
and their pushforwards to measured equilibrium observables are therefore
independent of \(C\), giving zero information. Finally,
\(\nabla_zE_C=\nabla_zE_0\); the stated diffusion coefficients are
unchanged. Under existence and uniqueness in law for that regulated
diffusion, its path law is unchanged as well.
\end{proof}

The fixed-geometry restriction is essential. Once the geometry varies,
\(\mathcal V\) is not constant on the full configuration space and
\(C\int\sqrt{-g}\,\dd^4x\) contributes to the metric variation.
For the Lorentzian action convention of
\eqref{eq:cosmo-renormalized-effective-action}, this gives
\begin{equation}\label{eq:published-vacuum-metric-response}
 \delta T_{\mu\nu}=-C g_{\mu\nu},\qquad
 \delta\Lambda_{\rm eff}=C/\mpl^2.
\end{equation}
Geometry-sensitive data can thus constrain the physical total vacuum
coefficient. They do not distinguish a potential constant from a vacuum
counterterm when only their sum enters the same action. A full joint
geometry--matter selection law might depend on that sum, but no
uniqueness theorem for it follows from the fixed-geometry Gibbs
cancellation. This is the distinction between measuring a constant and
deriving its unique value from a microscopic selection rule.

\subsection{A conditional symmetry criterion for a light scalar}

The long-range branch also requires radiative control of the scalar mass.
The explicit heavy-threshold calculation
\eqref{eq:cosmo-decoupling-mass-threshold} shows that a small bare mass
alone does not supply that control. A symmetry can protect a limit, but
the symmetry and every source of its breaking must be specified.

Consider a low-energy action at breaking parameters \(\varepsilon=0\)
with an exact constant shift \(\phi\mapsto\phi+c\). Assume its
measure, regulator, boundary prescription, and renormalization preserve
the nonanomalous Ward identity, and that the effective action is a
formal perturbative expansion in specified breaking parameters
\(\varepsilon_j\). At a fixed perturbative order, assume the
relevant local coefficients are analytic in those parameters near zero.
The unbroken identity is
\begin{equation}\label{eq:published-shift-ward}
 \int\dd^4x\frac{\delta\Gamma_0}{\delta\phi(x)}=0.
\end{equation}
On a constant field in a translation-invariant background, derivative
operators vanish and the identity requires
\begin{equation}\label{eq:published-shift-flat-potential}
 V_{\rm eff,0}'(\phi)=0,
 \qquad V_{\rm eff,0}''(\phi)=0.
\end{equation}
Analyticity then implies that every induced mass coefficient contains
at least one breaking parameter. If an additional symmetry forbids
terms below total degree \(r\), its expansion begins at degree
\(r\). This conclusion is conditional on the Ward identity and
analyticity; it is not a construction of the complete microscopic
symmetry or a proof of convergence of the perturbation series.

Nonconstant \(A_s(\phi)\), \(B_I(\phi)\), or nonderivative
\(V(\phi)\) break a pure scalar shift unless an additional field
transformation compensates their variation. Consequently, the exact
uncoupled shift limit can remove the linear varying-constant response
that motivates the laboratory signal. A useful model must quantify
the breaking that restores that response, its heavy-threshold mass
corrections, and its renormalized vacuum stress in the same scheme.
Even an \(O(\varepsilon)\) coefficient can be too large when
multiplied by a heavy scale. A small symmetry-breaking label is not
by itself a numerical proof that \(m_\phi\) lies in the required
long-range or cosmological regime.

\subsection{Independent calculations and data provenance}

The accompanying published-input table transcribes only
\eqref{eq:published-summary-inputs}, the material labels, the error
conventions, and the original article identifier. It contains no raw
satellite acceleration samples. Confidence endpoints and likelihood
curves are deterministic calculations from that table. A separate
synthetic coverage calculation draws independent Gaussian statistical
errors with the quoted \(s\), adds declared fixed biases, and tests
membership in \eqref{eq:published-bias-robust-interval}. These
generated samples have a different provenance from the measured input.

The numerical calculation evaluates the analytic coverage
\eqref{eq:published-exact-coverage} and its minimum, as well as the
profile likelihood, the charge transformation, and the information
rank. Its simulated sampling frequencies are compared with the exact
Gaussian formula, not used to estimate a probability that the
unification programme is true. The static constraint, coherent
cross-spectral forecast, background ODE, and quantum completion therefore
retain distinct physical and statistical assumptions even though they
share effective scalar coefficients.

\section{Directional response from a declared finite probe geometry}
\label{app:directional-probe-response}

\subsection{A spatial response must be specified before an angular signal}

The earlier clock and cavity relations assume a local scalar response.
A finite instrument instead samples the field through a spatial response
kernel. Its shape can modify the measured amplitude when the wavelength
is comparable to the sampling scale. This is a statement about an
instrument and its constitutive response, not a replacement of a particle's
Lorentz-invariant mass by a direction-dependent scalar.

Overlap-based discussions of inertial response, including the Gaussian
benchmark of Declercq \cite{Declercq2025}, motivate separating these two
questions. The scalar overlap of a spherical envelope and a plane wave
contains no probe axis. A directional coefficient therefore requires a
declared anisotropic coupling, sampling kernel, or tensorial observable.
Merely writing a Legendre polynomial after a spherical integral does not
provide that additional physics. We give an explicit response model for
which the directional prediction and its accuracy can both be calculated.

Work in a locally calibrated laboratory coordinate system and retain
the linear scalar response of \eqref{eq:clock-response}. Suppose a
centred, normalized sampling kernel has covariance
\begin{equation}\label{eq:directional-probe-covariance}
 \Sigma(\mathbf n)=\ell_\perp^2 I_3
 +(\ell_\parallel^2-\ell_\perp^2)\mathbf n\mathbf n^T,
 \qquad |\mathbf n|=1,\quad \ell_\perp,\ell_\parallel>0.
\end{equation}
The lengths describe the calibrated response region, not necessarily
the geometrical dimensions of every component of the apparatus. Let
\begin{equation}\label{eq:directional-normalized-kernel}
 W_{\mathbf n}(\mathbf x)
 =\frac{\exp[-\mathbf x^T\Sigma(\mathbf n)^{-1}\mathbf x/2]}
 {(2\pi)^{3/2}\sqrt{\det\Sigma(\mathbf n)}},
 \qquad \int_{\R^3}W_{\mathbf n}(\mathbf x)\,\dd^3x=1.
\end{equation}
The kernel is positive and even. Its eigenvalues are
\(\ell_\parallel^2\) along \(\mathbf n\) and
\(\ell_\perp^2\) in the two transverse directions. Rotation changes
the sampling direction, not its normalization.

For one coherent Fourier component, write
\begin{equation}\label{eq:directional-coherent-field}
 \delta\phi(\mathbf x_0+\mathbf x,t)
 =\Phi_{\mathbf k}\cos(\omega t+\varphi-\mathbf k\cdot\mathbf x).
\end{equation}
The wave vector and amplitude are independently specified branch data.
The probe is assumed small enough for one local frame and slow enough
that an instantaneous spatial kernel describes its response. Propagation
delays or internal dynamics require the calibrated temporal transfer
function already discussed in Section~\ref{sec:prediction}.

\begin{proposition}[Gaussian overlap and the spherical limit]
\label{prop:directional-gaussian-overlap}
For \eqref{eq:directional-normalized-kernel},
\begin{equation}\label{eq:directional-exact-overlap}
 T(\mathbf n,\mathbf k)
 :=\int W_{\mathbf n}(\mathbf x)
       \cos(\mathbf k\cdot\mathbf x)\,\dd^3x
 =\exp[-\mathbf k^T\Sigma(\mathbf n)\mathbf k/2].
\end{equation}
The sine overlap vanishes. If
\(\ell_\parallel=\ell_\perp=\ell\), then
\(T=\exp(-\ell^2|\mathbf k|^2/2)\), independent of every orientation.
\end{proposition}

\begin{proof}
Diagonalize the positive covariance by an orthogonal matrix and rescale
each diagonal coordinate to unit variance. The complex Fourier integral
factorizes into three one-dimensional standard Gaussian integrals,
each equal to \(\exp(-v_j^2/2)\), where
\(\mathbf v=\Sigma^{1/2}\mathbf k\). Multiplication gives
\(\exp(-|\mathbf v|^2/2)\). This is real, so its real part is
\eqref{eq:directional-exact-overlap} and its imaginary part is zero.
Equivalently, oddness of the sine integrand proves the latter directly.
Setting \(\Sigma=\ell^2I_3\) removes \(\mathbf n\) from the result.
\end{proof}

For a dimensionless, independently calibrated coefficient \(d\), the
observable model is
\begin{equation}\label{eq:directional-observed-response}
 y_{\mathbf n}(t)
 =d\frac{\Phi_{\mathbf k}}{\mpl}
 T(\mathbf n,\mathbf k)\cos(\omega t+\varphi)
 +y_{\rm env}(t)+\epsilon(t).
\end{equation}
Here \(d\) is the clock, cavity, or other declared response coefficient,
not an additional universal scalar charge. Its consistency with
\(d_I\), \(D_{ab}\), and the body charges \(\alpha_A\) requires
the same microscopic matching used elsewhere in this paper.
If rotation itself changes \(d\) or the temporal transfer, that
change must be calibrated; it cannot be assigned to the scalar overlap.

\subsection{The isotropic correction, quadrupole, and a uniform remainder}

Let \(\kappa=|\mathbf k|\), \(\mu=\mathbf n\cdot\widehat{\mathbf k}\),
and define
\begin{equation}\label{eq:directional-shape-parameters}
 \Delta_\ell=\ell_\parallel^2-\ell_\perp^2,\qquad
 \overline\ell^{\,2}=(2\ell_\perp^2+\ell_\parallel^2)/3,
 \qquad P_2(\mu)=(3\mu^2-1)/2.
\end{equation}
The standard identity is
\(\mu^2-1/3=(2/3)P_2(\mu)\). In particular, a factor
\(1/3\) in place of \(2/3\) changes the quadrupole normalization.
Put
\begin{equation}\label{eq:directional-exponent-and-quadrupole}
 z(\mu)=\frac{\kappa^2}2
          (\ell_\perp^2+\Delta_\ell\mu^2),\qquad
 z_0=\frac{\kappa^2\overline\ell^{\,2}}2,
 \qquad q_2=\frac{\kappa^2\Delta_\ell}{3}.
\end{equation}
Then \(z=z_0+q_2P_2(\mu)\geq0\). Although \(q_2\) can be
negative, the full exponent remains nonnegative because the covariance
is positive.

\begin{proposition}[Controlled leading angular response]
\label{prop:directional-quadrupole-bound}
Let \(\ell_{\max}^2=\max(\ell_\parallel^2,\ell_\perp^2)\)
and \(z_{\max}=\kappa^2\ell_{\max}^2/2\). Uniformly over all
orientations,
\begin{equation}\label{eq:directional-quadrupole-expansion}
 T(\mu)=1-z_0-q_2P_2(\mu)+R(\mu),\qquad
 0\leq R(\mu)\leq z_{\max}^2/2.
\end{equation}
For the exact Legendre coefficients
\begin{equation}\label{eq:directional-Legendre-coefficients}
 c_j=\frac{2j+1}{2}\int_{-1}^1T(\mu)P_j(\mu)\,\dd\mu,
\end{equation}
one has
\begin{equation}\label{eq:directional-c0-c2-bounds}
 0\leq c_0-(1-z_0)\leq z_{\max}^2/2,\qquad
 |c_2+q_2|\leq\frac{5}{3\sqrt3}z_{\max}^2.
\end{equation}
Thus the order-\(\kappa^2\) response contains both an isotropic
term and a quadrupole; the residual is controlled at order
\(\kappa^4\ell_{\max}^4\).
\end{proposition}

\begin{proof}
Taylor's integral remainder for \(z\geq0\) gives
\begin{equation}\label{eq:directional-exponential-remainder}
 e^{-z}=1-z+\int_0^z(z-s)e^{-s}\,\dd s,
 \qquad 0\leq\int_0^z(z-s)e^{-s}\,\dd s\leq z^2/2.
\end{equation}
Use \(z=z_0+q_2P_2\) and \(z\leq z_{\max}\) to obtain
\eqref{eq:directional-quadrupole-expansion}. The average of \(P_2\)
on \([-1,1]\) is zero, giving the bound for \(c_0\). Orthogonality
and \(\int_{-1}^1P_2^2\,\dd\mu=2/5\) give
\begin{equation}\label{eq:directional-c2-remainder-calculation}
 c_2+q_2=\frac52\int_{-1}^1R(\mu)P_2(\mu)\,\dd\mu.
\end{equation}
The zeros of \(P_2\) are \(\pm1/\sqrt3\), and its primitive is
\((\mu^3-\mu)/2\). Splitting the integral at those zeros gives
\(\int_{-1}^1|P_2|\,\dd\mu=4/(3\sqrt3)\). Multiplication by
\((5/2)(z_{\max}^2/2)\) proves the second bound.
\end{proof}

The trace-free response matrix at this order is
\begin{equation}\label{eq:directional-tracefree-response}
 S_2=-\frac{\kappa^2\Delta_\ell}{2}
 (\widehat{\mathbf k}\widehat{\mathbf k}^{T}-I_3/3),
 \qquad \mathbf n^TS_2\mathbf n=-q_2P_2(\mu).
\end{equation}
Its eigenvalues are \(-q_2,q_2/2,q_2/2\), so a single declared
wave direction and axially symmetric probe produce an axisymmetric
quadrupole. These are eigenvalues of a spatial response, not masses.
A proposed inertial tensor would instead require a kinetic functional,
such as \(L_{\rm kin}=v^i\mathcal M_{ij}v^j/2\), and the corresponding
force law. Neither \(\mathcal M_{ij}\) nor a universal particle mass
is determined by \eqref{eq:directional-exact-overlap}.

\subsection{Exact angular ratios and a falsifiable contrast}

When a nonzero coherent mode and the calibrated coefficient remain
unchanged between two orientations, their demodulated signal amplitudes
have the exact ratio
\begin{equation}\label{eq:directional-exact-ratio}
 \frac{T(\mathbf n,\mathbf k)}{T(\mathbf n',\mathbf k)}
 =\exp[-q_2\{P_2(\mu)-P_2(\mu')\}].
\end{equation}
The common field amplitude and coupling cancel. Positive Gaussian
overlap does not change the signal sign or phase. The parallel-to-
perpendicular contrast is particularly simple:
\begin{equation}\label{eq:directional-parallel-perpendicular}
 \frac{T_\parallel}{T_\perp}
 =\exp(-\kappa^2\Delta_\ell/2).
\end{equation}
It reverses with the sign of the calibrated shape difference and equals
one for a spherical probe. These relations require comparable temporal
sampling within the mode's coherence interval or simultaneous calibrated
channels. Ratios of noisy totals, uncontrolled baseline offsets, or
uncalibrated instrument changes are not covered by this cancellation.

For arbitrary orientations,
\begin{align}
 \left|\log\frac{T(\mathbf n)}{T(\mathbf n')}\right|
 &\leq\kappa^2|\Delta_\ell|/2,
 \label{eq:directional-log-ratio-bound}\\
 \left|\frac{T(\mathbf n)}{T(\mathbf n')}-1\right|
 &\leq\exp(\kappa^2|\Delta_\ell|/2)-1,
 \label{eq:directional-ratio-bound}\\
 |T(\mathbf n)-T(\mathbf n')|
 &\leq\frac{\kappa^2|\Delta_\ell|}{2}|\mu^2-\mu'^2|.
 \label{eq:directional-amplitude-difference-bound}
\end{align}
The first follows from \(|\mu^2-\mu'^2|\leq1\); the second from
\(|e^x-1|\leq e^{|x|}-1\). For the third, the derivative of
\(e^{-z}\) has absolute value at most one on \(z\geq0\), so the
mean-value theorem bounds its difference by the exponent difference.
The predicted contrast is therefore small when the wavelength is long
compared with the response size, irrespective of how accurately an
angular pattern can be plotted.

If the coupling, kernel, and \(\mathbf k\) are fixed independently,
failure of the calibrated amplitude ratios or of the quadrupole bound
rejects this response branch. It need not reject every scalar theory.
An arbitrary spatial spectrum is a superposition of these transfers;
its angular pattern is not necessarily an axisymmetric single-mode
quadrupole. That extension requires an independently specified spectrum.

\subsection{Rotation, daily modulation, and carrier sidebands}

Consider a probe rotated rigidly at angular frequency \(\Omega\).
The fixed wave direction then has a projected cosine
\begin{equation}\label{eq:directional-rotation-cosine}
 \mu(t)=a+b\cos\Omega t+c\sin\Omega t,
\end{equation}
where the constants come from the actual wave direction, rotation axis,
and opening angle. They must describe a realizable unit-vector geometry.
Squaring this expression and substituting into \(P_2\) gives
\begin{align}
 P_2(\mu(t))&=p_0+p_{1c}\cos\Omega t+p_{1s}\sin\Omega t
 +p_{2c}\cos2\Omega t+p_{2s}\sin2\Omega t,
 \label{eq:directional-rotation-quadrupole}\\
 p_0&=\frac32\left[a^2+\frac{b^2+c^2}{2}\right]-\frac12,
 \quad p_{1c}=3ab,\quad p_{1s}=3ac,
 \label{eq:directional-rotation-first-harmonics}\\
 p_{2c}&=\frac34(b^2-c^2),\qquad p_{2s}=\frac32bc.
 \label{eq:directional-rotation-second-harmonics}
\end{align}
Equation~\eqref{eq:directional-quadrupole-expansion} fixes the leading
transfer coefficients to \(-q_2p_{jc}\) and \(-q_2p_{js}\).
For a static spatial component, \(\omega=0\), this can give a
rotation-frequency modulation of the instrument signal. It is a daily
or sidereal pattern only if the apparatus's motion relative to a coherent
direction actually has that frequency. It is not a consequence of the
word ``cosmological'' alone.

For a nonzero scalar carrier, multiplying the rotating transfer by
\(\cos(\omega t+\varphi)\) in
\eqref{eq:directional-observed-response} produces sidebands at
\(\omega\pm\Omega\) and \(\omega\pm2\Omega\), with the
known geometric phases and the usual factor of one half from the
product-to-sum identity. If \(a=0\), the first rotation harmonics
vanish; a twice-per-rotation signal can remain. The exact exponential
also contains higher harmonics. Every real sine or cosine coefficient
of the remainder is at most \(4(z_{\max}^2/2)/\pi\), since the
absolute sine or cosine integral over one period is four. Harmonics
absent from the leading expression therefore obey an explicit
order-\(\kappa^4\) bound.

The static Earth-monopole response constrained by MICROSCOPE in
Section~\ref{sec:published-null-constraint} is a different observable
map. Its final static composition summary cannot directly constrain
the unknown wave amplitude or rotational sidebands in this branch.
Combining them requires a common microscopic coupling map and the
appropriate experimental waveform likelihood.

\subsection{Orientation information and environmental degeneracy}

Let one coherent, demodulated real quadrature be sampled at independently
specified orientations. Its conditional model is
\begin{equation}\label{eq:directional-regression-model}
 Y=A t+B\nu+\epsilon,\qquad
 t_j=T(\mathbf n_j,\mathbf k),\qquad
 A=d\Phi_{\mathbf k}/\mpl,
 \quad \epsilon\sim N(0,C),\quad C\succ0.
\end{equation}
The amplitude is constant over the selected samples. A fitted offset,
thermal response, rotation-synchronous disturbance, and other monitored
environmental contributions belong in the independently declared columns
of \(B\). A complex quadrature requires its corresponding real two-
quadrature covariance, rather than silently doubling the information.

Define \(P\) by the real noise-weighted projection
\eqref{eq:published-joint-weighted-projection}. The formula uses
independent nuisance columns, or their independent span.

\begin{proposition}[Conditional orientation-amplitude test]
\label{prop:directional-orientation-identifiability}
Under \eqref{eq:directional-regression-model}, put \(I_A=t^TPt\).
If \(I_A>0\), then
\begin{equation}\label{eq:directional-amplitude-estimator}
 \widehat A=\frac{t^TPY}{t^TPt},\qquad
 \widehat A\sim N(A,I_A^{-1}).
\end{equation}
If \(I_A=0\), the physical amplitude can be absorbed by the
allowed nuisance directions and cannot be identified in this model.
For a preregistered template, rejecting \(A=0\) when
\(|\widehat A|\sqrt{I_A}>z_{1-\gamma/2}\) has exactly size
\(\gamma\) under the declared Gaussian model.
\end{proposition}

\begin{proof}
Whiten with \(C^{-1/2}\) and project orthogonally to the whitened
nuisance columns. The resulting signal is the projected template times
\(A\), with identity noise covariance on that subspace. Its squared
norm is \(I_A\). Projecting onto the normalized template gives a
normal variable with mean \(A\sqrt{I_A}\) and variance one.
This proves the estimator and null law. If the projected template is
zero, then \(t\in\operatorname{col}B\); writing \(t=Bv\)
allows \(A t+B\nu=B(\nu+Av)\), giving identical observable laws
for different amplitudes. This proves exact nonidentifiability.
\end{proof}

The same normal law fixes the power before synthetic data are generated.
Let \(F_N\) be the standard normal cumulative distribution function,
\(\overline F_N=1-F_N\), and \(z_\gamma=z_{1-\gamma/2}\).
For a specified nonzero amplitude,
\begin{equation}\label{eq:directional-exact-test-power}
 \Pr_A\{|\widehat A|\sqrt{I_A}>z_\gamma\}
 =\overline F_N(z_\gamma-A\sqrt{I_A})
   +F_N(-z_\gamma-A\sqrt{I_A}).
\end{equation}
Indeed, \(\widehat A\sqrt{I_A}\) is a unit-variance normal
variable with mean \(A\sqrt{I_A}\). The two disjoint tails give
\eqref{eq:directional-exact-test-power}; at \(A=0\) they sum
to \(\gamma\). An anticipated signal-to-noise ratio is therefore
a design input, not evidence that a scalar mode has been observed.

\begin{proposition}[A necessary directional-sensitivity condition]
\label{prop:directional-sensitivity-bound}
Suppose \(n_{\rm obs}\) orientation observations have independent
noise with variance \(\sigma_\epsilon^2>0\), and the allowed
nuisance space contains a free offset. Additional nuisance directions
may be present. Then
\begin{equation}\label{eq:directional-information-upper-bound}
 I_A\leq\frac{n_{\rm obs}}{4\sigma_\epsilon^2}
 \left(e^{-\kappa^2\ell_{\min}^2/2}
       -e^{-\kappa^2\ell_{\max}^2/2}\right)^2
 \leq\frac{n_{\rm obs}\kappa^4\Delta_\ell^2}
               {16\sigma_\epsilon^2}
 =\frac{9n_{\rm obs}q_2^2}{16\sigma_\epsilon^2},
\end{equation}
where \(\ell_{\min}^2=\min(\ell_\parallel^2,\ell_\perp^2)\).
If \(Aq_2\ne0\), a design requiring
\(|A|\sqrt{I_A}\geq\zeta>0\) must satisfy
\begin{equation}\label{eq:directional-necessary-sample-count}
 n_{\rm obs}\geq\frac{16\sigma_\epsilon^2\zeta^2}
                         {9A^2q_2^2}.
\end{equation}
This is a necessary bound, not a sufficient detection guarantee.
\end{proposition}

\begin{proof}
Projection away from a nuisance space that contains the constant
vector cannot retain more squared norm than centring alone. Thus
\(I_A\leq\sigma_\epsilon^{-2}\sum_j(t_j-\overline t)^2\).
If all \(t_j\) lie in \([m,M]\), then
\((t_j-m)(M-t_j)\geq0\). Averaging gives
\(n_{\rm obs}^{-1}\sum_jt_j^2\leq(m+M)\overline t-mM\).
Subtracting \(\overline t^{\,2}\) bounds the sample variance by
\((\overline t-m)(M-\overline t)\leq(M-m)^2/4\).
The exact Gaussian transfer lies between the two endpoint exponentials
in \eqref{eq:directional-information-upper-bound}. Their difference
is at most \(\kappa^2|\Delta_\ell|/2\), since the derivative of
\(e^{-z}\) has magnitude at most one for \(z\geq0\).
These two bounds prove \eqref{eq:directional-information-upper-bound}.
Combining it with the required signal-to-noise ratio proves
\eqref{eq:directional-necessary-sample-count}.
\end{proof}

With a free offset in \(B\), a spherical probe's constant transfer is
removed and carries no orientation information. An anisotropic kernel
can give \(I_A>0\), but only if its angular template has a component
outside all declared nuisance responses. A direction-dependent signal
can otherwise be indistinguishable from a rotation-synchronous thermal
or magnetic disturbance. If \(\mathbf k\), frequency, or shape is
searched rather than preregistered, the stated one-template false-alarm
law is no longer the global search law. Calibrated-template uncertainty
and non-Gaussian events require the additional treatment of
Appendix~\ref{app:environmental-identifiability}.

\subsection{Physical scales and a transparent synthetic benchmark}

For a nonrelativistic scalar component with speed \(v\ll c\), restore
units as
\begin{equation}\label{eq:directional-wave-number-units}
 \kappa\ell=\frac{m_\phi c^2\ell}{\hbar c}\frac{v}{c},
 \qquad f_\phi\simeq\frac{m_\phi c^2}{2\pi\hbar}.
\end{equation}
An example with \(m_\phi c^2=10^{-15}\,\mathrm{eV}\),
\(v/c=10^{-3}\), \(\ell_\parallel=0.2\,\mathrm m\), and
\(\ell_\perp=0.1\,\mathrm m\) has carrier frequency approximately
\(0.242\,\mathrm{Hz}\), but
\(|q_2|\simeq2.57\times10^{-25}\). An experimentally accessible
carrier frequency therefore does not imply an accessible finite-size
directional contrast. The total signal also contains the independent
factor \(d\Phi_{\mathbf k}/\mpl\), which this geometry does not
determine. Other spectra or coupling mechanisms require separate scale
calculations, not an assertion that this example must be detectable.

For a numerical illustration only, take dimensionless calibrated lengths
\(\ell_\perp=1\), \(\ell_\parallel=2\), and \(\kappa=0.2\).
Then \(z_0=q_2=0.04\), \(z_{\max}=0.08\), and the uniform
transfer remainder is at most \(0.0032\). The exact parallel and
perpendicular transfers are \(e^{-0.08}\) and \(e^{-0.02}\), with
ratio \(e^{-0.06}\simeq0.941765\). This benchmark is not matched
to the ultralight example or to an observed apparatus.

\begin{figure}[p]
 \centering
 \includegraphics[width=\textwidth]{directional_gaussian_response.png}
 \caption{Conditional finite-probe scalar response. Left: exact
 anisotropic Gaussian transfer, its spherical counterpart, and the
 leading isotropic-plus-quadrupole approximation at declared synthetic
 lengths and wave number. Points are independent Gaussian-overlap
 sampling estimates, not measured signals. Right: the quadrupole
 coefficient error from independent angular quadrature and its
 rigorous order-four enclosure as the wave number decreases. The
 comparison uses a declared anisotropic probe kernel; a spherical
 scalar overlap has no orientation dependence.}
 \label{fig:directional-gaussian-response}
\end{figure}

The accompanying calculation uses exact Gaussian samples rather than
Euler evolution, independent one-dimensional Gaussian quadrature, and
Legendre quadrature. It tests the orientation-independent spherical
limit, the exponential transfer, the quadrupole coefficient, the uniform
remainder, exact angular ratios, and the rotation harmonics. Synthetic
noise is then used to exercise the preregistered orientation estimator
on full 41-orientation observation vectors, including both independent
noise and a declared heteroscedastic correlated covariance. A fixed
offset and linear nuisance response are included before the weighted
projection. Null rejection frequencies and nonzero-amplitude power
are compared with the exact Gaussian formula, not with a fitted
signal law. Each amplitude and covariance case uses 200,000 synthetic
trials at nominal one-template false-alarm probability \(0.01\).
Measured input from MICROSCOPE retains its separate provenance; none of
these generated samples is satellite or tabletop data.

The branch therefore yields a finite, falsifiable relation among
independently calibrated amplitudes and orientations. Its geometry and
response formula are explicit. The mode's physical existence, its
amplitude, actual instrument coupling, and independence from nuisance
signals remain experimental and microscopic matching questions.

\clearpage
\section{From anisotropic field modes to a selected galaxy population}
\label{app:cosmological-observation-interface}

\subsection{A field diagnostic is not yet a galaxy observation}

An anisotropic fluctuation can affect a collapsing gas distribution, but a
telescope measures received radiation, angular structure, and redshift
information rather than a Hessian eigenvalue. The connection between these
quantities must therefore be specified before a gravitational interpretation
is assigned. In particular, an excess of luminous objects does not by itself
establish an excess of stellar mass, a change in gravitational collapse, or a
failure of the Einstein equations.

The CEERS analysis of Chworowsky et al.\ \cite{Chworowsky2024} illustrates
this distinction. Its published abstract describes stellar-population
inference, possible active-galactic-nucleus contamination, and a shallower
decline of massive-galaxy abundance at high redshift than a constant
baryon-conversion-efficiency model predicts. It also states that changes in
star-formation physics or efficiency can explain the higher abundances
without a conflict with modern cosmology. These statements do not identify
all early-galaxy observations with one explanation. They do rule out using
the existence of bright early sources alone as a proof of anomalous gravity.
No CEERS catalogue, fitted stellar mass, or JWST measurement is used as
numerical input below.

The construction has three separate components. A matched field theory
supplies a conditional distribution of physical modes. A galaxy-formation
and radiation model maps those modes into source properties. A survey
response maps source properties into a selected catalogue. Only the
composition of all three components is an observable prediction. The
finite calculations in this appendix establish this composition and its
identifiability requirements; they do not supply the missing astrophysical
coefficients from the master variational principle.

\subsection{Physical mode normalization and a stable-noise reference}

Let \(q\in\R^r\) be a finite vector of constraint-reduced perturbations on a
specified regular Lorentzian background. If the quadratic kinetic form is
\(\dot x^TM\dot x/2\), with \(M\succ0\), and the potential form is
\(x^TKx/2\), the mass-normalized coordinate is \(q=M^{1/2}x\). Its stiffness
is \(\widetilde K=M^{-1/2}KM^{-1/2}\), and its undamped squared
frequencies solve the
generalized equation \(Ku=\lambda Mu\), not an unnormalized Euclidean
matrix eigenproblem. Matter pressure, self-gravity, rotation, and
constitutive corrections must be included in the stated background and
quadratic operators. An auxiliary stochastic relaxation time is not
identified with proper or cosmological time by this normalization.

In a stationary local approximation, declare a physical clock \(\tau\)
and a finite linear response
\begin{equation}\label{eq:galaxy-regulated-mode-process}
 \dd r_\tau=\mathcal A r_\tau\,\dd\tau
                 +\mathcal B\,\dd W_\tau,
 \qquad r=(q,v),\qquad
 \mathcal A=\begin{pmatrix}0&I\\-\widetilde K&-\Gamma\end{pmatrix}.
\end{equation}
Here \(\Gamma\), the noise covariance, and the physical-time calibration
are branch data. A positive Hessian alone is not a stability theorem for
every coupled, rotating, or non-normal system. We assume explicitly that
\(\mathcal A\) is Hurwitz: all its eigenvalues have strictly negative real
parts. Then
\begin{equation}\label{eq:galaxy-stable-mode-covariance}
 P=\int_0^\infty
   \e^{\mathcal A s}\mathcal B\mathcal B^T
           \e^{\mathcal A^Ts}\,\dd s,
 \qquad \mathcal A P+P\mathcal A^T+\mathcal B\mathcal B^T=0.
\end{equation}
The integral converges because \(\|\e^{\mathcal A s}\|\leq C\e^{-cs}\)
for some \(C,c>0\). Differentiating its integrand and integrating from
zero to infinity proves the Lyapunov equation. The integral is positive
semidefinite and is the covariance of the stationary Gaussian solution.
If two matrices solve the equation, their difference \(D\) obeys
\(\e^{\mathcal A t}D\e^{\mathcal A^Tt}=D\); exponential decay gives
\(D=0\). These are finite-dimensional statements on the declared branch.

Write a real scalar perturbation on a spherical reference surface as
\begin{equation}\label{eq:galaxy-real-angular-modes}
 \delta X(\Omega)=\sum_{\ell=0}^{L}\sum_{j=1}^{2\ell+1}
                 q_{\ell j}Y_{\ell j}(\Omega),
 \qquad \int Y_{\ell j}Y_{\ell'j'}\,\dd\Omega
                   =\delta_{\ell\ell'}\delta_{jj'}.
\end{equation}
The real spherical harmonics are orthonormal. A rotation acts on each
\(q_\ell\) by an orthogonal matrix \(U_\ell\). Thus
\begin{equation}\label{eq:galaxy-invariant-mode-power}
 P_\ell^{\rm ang}=q_\ell^Tq_\ell
                  =\sum_{j=1}^{2\ell+1}q_{\ell j}^2
\end{equation}
is rotation invariant, whereas the largest coordinate magnitude generally
is not. This power is distinct from the full phase-space covariance \(P\)
in \eqref{eq:galaxy-stable-mode-covariance}.

If \(q_\ell\) has Gaussian mean \(m_\ell\) and covariance \(C_\ell\),
Wick's identity gives
\begin{align}
 \E P_\ell^{\rm ang}
   &=\|m_\ell\|^2+\Tr C_\ell,
       \label{eq:galaxy-angular-power-mean}\\
 \operatorname{Var}(P_\ell^{\rm ang})
   &=2\Tr(C_\ell^2)+4m_\ell^TC_\ell m_\ell.
       \label{eq:galaxy-angular-power-variance}
\end{align}
To verify the second formula, set \(q_\ell=m_\ell+z\), expand
\(q_\ell^Tq_\ell\), and use \(\E z=0\),
\(\operatorname{Var}(z^Tz)=2\Tr(C_\ell^2)\), and vanishing Gaussian
third moments. Orthogonal conjugation leaves both expressions unchanged.
For \(m_\ell=0\) and \(C_\ell=c_\ell I\), the normalized power
\(P_\ell^{\rm ang}/c_\ell\) has a chi-square law with \(2\ell+1\)
degrees of freedom. Stable, persistently forced modes therefore have
nonzero anisotropic power. Persistent anisotropy is not equivalent to a
growing instability or to continuing gravitational collapse.

An expanding universe generally has time-dependent mode operators.
In that case the covariance satisfies
\begin{equation}\label{eq:galaxy-nonstationary-covariance}
 \dot P=\mathcal A(\tau)P+P\mathcal A(\tau)^T
                         +\mathcal B(\tau)\mathcal B(\tau)^T
\end{equation}
with independently specified initial covariance. Replacing this equation
by a stationary Lyapunov solution requires a separation of relaxation and
background-evolution times; it is not valid throughout galaxy formation
by definition. Neither covariance equation proves nonlinear control of a
black-hole singularity.

\subsection{The cosmological clock, volume, and latent population}

For the spatially flat FLRW branch already declared in this paper, define
the transverse comoving and luminosity distances by
\begin{equation}\label{eq:galaxy-volume-and-distance}
 D_M(z)=c\int_0^z\frac{\dd z'}{H(z')},\qquad
 D_L(z)=(1+z)D_M(z),\qquad
 \frac{\dd V_c}{\dd z\,\dd\Omega}
                         =\frac{cD_M(z)^2}{H(z)}.
\end{equation}
The local proper-time evolution of a source and the cosmological clock
must be matched to this background. The background relation is
\begin{equation}\label{eq:galaxy-cosmic-time-calibration}
 \frac{\dd t}{\dd z}=-\frac{1}{(1+z)H(z)}.
\end{equation}
It follows from \(1+z=a(t_0)/a(t)\) and \(\dot a/a=H\).
The volume formula counts comoving objects, not a formation rate. A
population formation-rate density requires its own time integral, source
lifetimes, and duty-cycle model. Multiplying a relaxation-time rate by a
cosmological volume is not a replacement for that calculation.

Let \(M_h>0\) denote halo mass and let
\(n_h(M_h,z;\vartheta,\eta)\) be the comoving number density per unit
halo mass. The vector \(\vartheta\) denotes specified physical parameters
of the proposed branch; \(\eta\) denotes astrophysical and observational
nuisance parameters. Neither this mass function nor its redshift
dependence follows from a local Hessian alone. It requires an initial
power spectrum, dark-matter content, gravitational transfer and growth,
and a halo-definition convention. The stated scalar dark-matter branch
may alter these ingredients, but its abundance and initial perturbations
still have to be fixed independently.

Conditional on \((M_h,z)\), let \(\xi\) collect the gas state, mode
history, orientation, stellar population, metallicity, dust, feedback,
and black-hole accretion variables. Declare a probability kernel
\(p_{\vartheta,\eta}(\dd\xi\mid M_h,z)\). A physically closed kernel
requires, at minimum, cooling and heating, star formation, feedback,
mass conservation, radiative transfer, and any accretion duty cycle.
The stochastic mode law supplies only part of this information. A
finite residual penalty measuring agreement with a fluid projection
does not independently determine these galaxy-formation relations.

For a survey of solid angle \(\Omega_s\), the latent intensity measure is
\begin{equation}\label{eq:galaxy-latent-intensity}
 \dd\Lambda_{\vartheta,\eta}
 =\Omega_s\frac{cD_M^2}{H}
    n_h(M_h,z;\vartheta,\eta)\,
          \dd z\,\dd M_h\,
          p_{\vartheta,\eta}(\dd\xi\mid M_h,z).
\end{equation}
The survey mask can be retained as an angular integral instead of
\(\Omega_s\). Equation~\eqref{eq:galaxy-latent-intensity} assumes that
the relevant integrals are finite over a declared redshift and mass
window. It does not assume that the whole Universe is in equilibrium.

\subsection{Radiation and morphology require declared response kernels}

Consider first a schematic luminosity of directly escaping source light,
\begin{equation}\label{eq:galaxy-luminosity-source}
 L_{\rm src}
 =\e^{-\tau_d}\left[
      \frac{\epsilon_*f_bM_h}{\Upsilon_*}+L_{\rm AGN}\right].
\end{equation}
Here \(f_b\) is the available baryonic mass fraction,
\(0\leq\epsilon_*\leq1\) the fraction converted into the stated stellar
population, \(\Upsilon_*\) its mass-to-light ratio, \(\tau_d\) a
schematic attenuation optical depth, and \(L_{\rm AGN}\geq0\) the
active-galactic-nucleus luminosity. The expression is illustrative:
stellar and nuclear light can have different dust geometries and spectra.
Absorbed light and its subsequent dust emission require an additional
radiative component; the displayed attenuation is not destruction of the
total source energy. For a separately specified total bolometric luminosity
\(L_{\rm bol}\), its received flux is
\(F_{\rm bol}=L_{\rm bol}/(4\pi D_L^2)\). A measured band
flux instead requires the redshifted spectrum, bandpass, emission and
absorption lines, and instrumental response. A bolometric expression
cannot be used as a band-flux formula by omitting these factors.

At the perturbative level a declared imaging response can have the form
\begin{equation}\label{eq:galaxy-mode-observable-kernel}
 y-y_0=Gq+\epsilon_{\rm obs},\qquad
 \E\epsilon_{\rm obs}=0,\qquad
 \operatorname{Cov}(\epsilon_{\rm obs})=R.
\end{equation}
The entries of \(G\) carry the units converting normalized modes into
brightness or shape coefficients. They depend on line-of-sight
projection, emissivity, inclination, the point-spread function, and
possibly lensing. The reduced physical coordinates and the measured
image coordinates are not interchangeable. Under independence of the
instrument noise and the source modes,
\begin{equation}\label{eq:galaxy-observed-mode-covariance}
 \operatorname{Cov}(y)=GC_qG^T+R.
\end{equation}
This is proved by expanding the centered covariance: the two cross
terms vanish by independence. When a temporal spectrum is appropriate,
the corresponding relation is
\(S_y(\omega)=G(\omega)S_q(\omega)G(\omega)^\dagger+S_\epsilon(\omega)\).
All transfer functions must refer to the same physical clock.

For a nonlinear response \(h\), suppose it is twice continuously
differentiable on an open region containing every line segment
\([0,q]\) for \(q\) in the support of the declared mode law, and that
\(\|D^2h\|\leq L_h\) throughout those segments.
Taylor's formula gives
\begin{equation}\label{eq:galaxy-response-remainder}
 \|h(q)-h(0)-Dh(0)q\|\leq\tfrac12L_h\|q\|^2.
\end{equation}
Taking expectations bounds the mean error by
\(L_h(\|\E q\|^2+\Tr C_q)/2\). If the derivative bound is only local,
a Gaussian tail outside that region must be treated separately; it
cannot be silently discarded. Equation~\eqref{eq:galaxy-mode-observable-kernel}
is therefore an exact statement for a declared linear kernel or a
controlled approximation when these additional error bounds hold.

Let the complete observation vector be \(y\), including band fluxes,
image-shape summaries, and a measured or inferred redshift. Declare a
normalized kernel
\begin{equation}\label{eq:galaxy-observation-mark-kernel}
 K_{\vartheta,\eta}(\dd y\mid M_h,z,\xi),\qquad
                         \int K_{\vartheta,\eta}(\dd y\mid M_h,z,\xi)=1.
\end{equation}
Redshift uncertainty belongs inside this kernel; a photometric redshift
is not the true \(z\) in the volume integral. Let \(s(y)\in[0,1]\) be
the probability of inclusion given the measured properties. If selection
uses a noisy flux, the noisy flux must be generated before applying
\(s\). Replacing it by selection on a noiseless source luminosity
changes the resulting population and can introduce a spurious excess.

\subsection{A selected population and its count likelihood}

\begin{proposition}[Independent marking and selection]
\label{prop:galaxy-selected-poisson}
Assume that the latent population is a Poisson point process with
intensity \eqref{eq:galaxy-latent-intensity}. Conditional on each latent
source, generate its observation independently according to
\eqref{eq:galaxy-observation-mark-kernel} and retain it independently
with probability \(s(y)\). The selected catalogue is a Poisson point
process with intensity
\begin{equation}\label{eq:galaxy-observable-intensity}
 \nu_{\vartheta,\eta}(B)
 =\int\dd\Lambda_{\vartheta,\eta}
          \int_B s(y)K_{\vartheta,\eta}(\dd y\mid M_h,z,\xi).
\end{equation}
Counts in disjoint observable bins \(B_i\) are independent Poisson
variables of means \(\mu_i=\nu_{\vartheta,\eta}(B_i)\).
\end{proposition}

\begin{proof}
For any nonnegative measurable function \(f\), a source at latent
position \(x=(M_h,z,\xi)\) contributes the conditional factor
\[
 1-\int s(y)\bigl(1-\e^{-f(y)}\bigr)K(\dd y\mid x)
\]
to the Laplace functional of the selected process. The Poisson product
formula therefore gives
\begin{align*}
 \E\exp\left[-\sum_{\rm selected}f(y)\right]
 &=\exp\left[-\int\dd\Lambda(x)
       \int s(y)(1-\e^{-f(y)})K(\dd y\mid x)\right]\\
 &=\exp\left[-\int(1-\e^{-f(y)})\nu(\dd y)\right].
\end{align*}
This is the Laplace functional of a Poisson process with intensity
\(\nu\). Taking \(f=\sum_i t_i\mathbf1_{B_i}\) for disjoint bins
factorizes it into
\(\prod_i\exp[-\mu_i(1-\e^{-t_i})]\). Each factor is the Laplace
transform of a Poisson variable, proving the count statement.
\end{proof}

For positive bin means, the exact log likelihood is
\begin{equation}\label{eq:galaxy-binned-poisson-loglikelihood}
 \ell(\vartheta,\eta)
 =\sum_i\left[N_i\log\mu_i-\mu_i-\log(N_i!)\right].
\end{equation}
The likelihood combines cosmology, source physics, radiation, and
selection in one distribution; it is not a likelihood for a Hessian
eigenvalue alone. Differentiating requires propagating parameter
dependence through every kernel and the volume factor, with dominated
convergence or another stated differentiation-under-the-integral result.

Galaxy clustering usually prevents unconditional independent Poisson
counts. A conditional Poisson model with random intensities \(\Lambda_i\)
is a Cox process. The law of total variance gives
\begin{equation}\label{eq:galaxy-cosmic-variance}
 \operatorname{Var}(N_i)=\E\Lambda_i+\operatorname{Var}(\Lambda_i),
 \qquad
 \operatorname{Cov}(N_i,N_j)=\operatorname{Cov}(\Lambda_i,\Lambda_j)
 \quad(i\ne j).
\end{equation}
Thus the Poisson formula is exact only under its stated independence
assumption or conditionally on the latent intensity. A real survey
requires a clustering and cosmic-variance model, survey-mask effects,
and their propagation into the comparison. The finite example below
uses independent populations and makes no claim to include cosmic
variance.

\subsection{An exact luminosity degeneracy and a separate noise degeneracy}

\begin{proposition}[Luminosity does not uniquely determine stellar mass]
\label{prop:galaxy-light-nonidentifiability}
Fix the latent intensity measure, including its conditional source kernel,
as well as \(f_b,\Upsilon_*,\tau_d\) and the volume law. Suppose
\(L_{\rm AGN}=A f_bM_h/\Upsilon_*\), with \(A\geq0\), and the
luminosity observation kernel and selection depend on \((\epsilon_*,A)\)
only through
\eqref{eq:galaxy-luminosity-source}. Then every admissible transformation
\begin{equation}\label{eq:galaxy-exact-light-degeneracy}
 (\epsilon_*,A)\longmapsto(\epsilon_*+\delta,A-\delta)
\end{equation}
leaves the full selected luminosity-catalogue law unchanged, although
\(M_* =\epsilon_*f_bM_h\) changes when \(\delta\ne0\).
\end{proposition}

\begin{proof}
The source luminosity is
\(\e^{-\tau_d}(\epsilon_*+A)f_bM_h/\Upsilon_*\), which is invariant
under \eqref{eq:galaxy-exact-light-degeneracy}. The fixed observation
kernel and its selection probability are therefore identical source by
source. Integrating them against the unchanged latent intensity gives
the same \(\nu(B)\) for every measurable luminosity bin. By
Proposition~\ref{prop:galaxy-selected-poisson}, the complete selected
Poisson laws are equal. The stellar mass changes by
\(\delta f_bM_h\), proving the second statement.
\end{proof}

The theorem is an explicit counterexample to unique inference from
luminosity alone, not a claim that stellar and AGN spectra are always
identical. Independently constrained spectral, line, size, or temporal
responses can break the degeneracy. If those responses are themselves
free nuisance functions, merely adding a second observable is not a
proof of identifiability. Dust and stellar mass-to-light uncertainty
provide additional degeneracies even without AGN light.

There is also an exact mode degeneracy. If a declared covariance has
\(C_q=(c_0+\alpha)I\) and the observation kernel depends only on
\(C_q\), then replacing \((c_0,\alpha)\) by
\((c_0+\delta,\alpha-\delta)\) leaves the observation law unchanged.
The reference noise level must be calibrated independently before
\(\alpha\) is an observable excess above that reference. Even a
well-measured excess variance is not by itself a growing mode:
increased forcing, reduced damping, or a different emissivity kernel
can produce it. A collapse interpretation requires an independently
specified dynamical prediction for the time dependence and the
competing physical sources of fluctuations.

\subsection{A precise local information criterion with nuisance parameters}

\begin{proposition}[Nuisance-profiled Poisson information]
\label{prop:galaxy-profiled-information}
Let \(\mu(\vartheta,\eta)\in(0,\infty)^b\) be continuously
differentiable at a fixed parameter value, with physical parameter
dimension \(p\). Write
\[
 D_\vartheta=\partial_\vartheta\mu,\qquad
 D_\eta=\partial_\eta\mu,\qquad
 W=\operatorname{diag}(1/\mu_i),\qquad
 B=W^{1/2}D_\eta.
\]
Let \(\mathcal P_B=BB^\dagger\) be the orthogonal projector onto the
column space of \(B\), with the Moore--Penrose inverse. For the
independent Poisson model, the information remaining for physical
parameters after allowing first-order nuisance changes is
\begin{equation}\label{eq:galaxy-profiled-information}
 I_{\rm eff}=D_\vartheta^TW^{1/2}
              (I-\mathcal P_B)W^{1/2}D_\vartheta.
\end{equation}
It is positive definite if and only if
\begin{equation}\label{eq:galaxy-information-rank}
 \operatorname{rank}[D_\eta\ D_\vartheta]
                  =\operatorname{rank}D_\eta+p.
\end{equation}
If redundant nuisance coordinates have been removed so that
\(D_\eta\) has full column rank, this condition is sufficient for
regular local identifiability of the whole finite mean model.
\end{proposition}

\begin{proof}
The score for one parameter coordinate \(a\) is
\(\partial_a\ell=\sum_i(N_i/\mu_i-1)\partial_a\mu_i\).
Independence and \(\operatorname{Var}(N_i)=\mu_i\) give
\(I_{ab}=\sum_i\partial_a\mu_i\partial_b\mu_i/\mu_i\).
For a physical direction \(h\) and nuisance direction \(k\), its
quadratic form is
\(\|W^{1/2}D_\vartheta h+Bk\|^2\). Minimizing over \(k\)
removes precisely the orthogonal projection onto \(\operatorname{ran}B\).
The remaining squared norm is
\(\|(I-\mathcal P_B)W^{1/2}D_\vartheta h\|^2\), proving
\eqref{eq:galaxy-profiled-information}. This norm is positive for
every \(h\ne0\) exactly when the physical columns are independent
modulo the nuisance column space. Multiplication by invertible
\(W^{1/2}\) preserves rank, giving
\eqref{eq:galaxy-information-rank}. After redundant nuisance coordinates
are removed, select an invertible square derivative minor. The inverse
function theorem for those mean coordinates provides a locally unique
parameter map. Since the full Poisson law determines its means, the
finite distribution is locally identifiable there.
\end{proof}

Singular information means failure of regular first-order identification;
it does not always imply an exact degeneracy. For example, the positive
mean \(\mu(\vartheta)=1+\vartheta^3\) is locally one-to-one near zero,
although its derivative vanishes at zero. The exact degeneracies above
are stronger results because they exhibit an invariant parameter
transformation, not only a zero derivative. The proposition establishes
neither global uniqueness nor identifiability of arbitrary unknown
functions in \(n_h,p,K,s\).

\subsection{Frozen predictions and a finite discrimination bound}

To claim a new physical prediction, the alternative mode distribution,
its transfer kernel, and the allowed nuisance range must be fixed without
the validation population. One may use independent calibration and a
training sample, then freeze those coefficients and predict new
redshift bins, independent sky fields, or a preregistered morphology
statistic. The standard branch must be given the same observational
response and nuisance treatment. An improved fit obtained by increasing
the number of freely chosen transfer functions is not evidence for a
different gravitational law.

For two fully specified finite Poisson predictions of means
\(\mu_i\) and \(\widetilde\mu_i\), define
\begin{equation}\label{eq:galaxy-poisson-separation}
 D_{\rm root}=\sum_i(\sqrt{\mu_i}-\sqrt{\widetilde\mu_i})^2.
\end{equation}
The affinity between their probability laws is
\begin{equation}\label{eq:galaxy-poisson-affinity}
 \sum_{n\in\mathbb N^b}\sqrt{P_\mu(n)P_{\widetilde\mu}(n)}
                              =\e^{-D_{\rm root}/2}.
\end{equation}
Indeed, each independent count contributes
\[
 \e^{-(\mu_i+\widetilde\mu_i)/2}
 \sum_{n_i=0}^\infty\frac{(\mu_i\widetilde\mu_i)^{n_i/2}}{n_i!}
 =\e^{-(\sqrt{\mu_i}-\sqrt{\widetilde\mu_i})^2/2}.
\]
Multiplication proves the formula. The optimal equal-prior error for
these two simple hypotheses is
\(\tfrac12\sum_n\min(P_\mu(n),P_{\widetilde\mu}(n))\), hence is at
most \(\tfrac12\e^{-D_{\rm root}/2}\) because
\(\min(a,b)\leq\sqrt{ab}\). This is a finite discrimination result for
fixed predictions. It does not provide a universal error bound after
searching over composite models, tuning on validation data, or
neglecting cosmic variance. Overlapping nuisance-dependent prediction
sets can make the two physical branches observationally indistinguishable.

\subsection{A finite synthetic population with two observable marks}

The following example separates luminosity nonidentifiability from a
conditional morphology test. All masses, luminosities, response
coefficients, variances, and exposures are dimensionless synthetic units;
none are estimated from a real survey. Four independently measured
mass-proxy strata are assumed exact. This simplifying assumption is not
made for actual photometric stellar masses. The declared inputs are
\begin{align}
 (M_j)&=(0.5,1,2,4),&
 (n_j)&=(240,180,120,60),\label{eq:galaxy-toy-strata}\\
 (g_j)&=(0.5,0.8,1.1,1.4),&
 (c_0,\sigma_m,h)&=(0.10,0.25,0.70).
     \label{eq:galaxy-toy-response}
\end{align}
Here \(n_j\) is the latent mean population per unit exposure, \(g_j\)
an independently calibrated morphology response, \(\sigma_m\) the
observational standard deviation, and \(h\) a fixed morphology
threshold. The luminosity coefficient is
\(c=\epsilon_*+A\), and the noiseless toy selection is
\begin{equation}\label{eq:galaxy-toy-selection}
 s_j(c)=\frac{0.95}{1+\exp[-(cM_j-0.45)/0.16]}.
\end{equation}
This is a declared mathematical selection curve, not a completeness
measurement for JWST. A realistic noisy selection would instead be
integrated through \eqref{eq:galaxy-observable-intensity}.

Let the five real quadrupole coordinates be independent Gaussian
variables with variance \(c_0+\alpha\), where \(\alpha\geq0\) is a
declared excess above the calibrated stable reference. One observed
component is
\(y_j=g_jq_1+\epsilon_j\), with
\(\epsilon_j\sim N(0,\sigma_m^2)\) independent of the source mode.
Writing \(\Phi_N\) for the standard normal cumulative distribution,
the exact tail-mark probability is
\begin{equation}\label{eq:galaxy-toy-tail-probability}
 p_j(\alpha)=\Pr(|y_j|>h)
 =2\Phi_N\!\left(-\frac{h}{\sqrt{g_j^2(c_0+\alpha)+\sigma_m^2}}\right).
\end{equation}
Its derivative is positive for \(g_j\ne0\):
\begin{equation}\label{eq:galaxy-toy-tail-derivative}
 p_j'(\alpha)=
 \frac{hg_j^2}{[g_j^2(c_0+\alpha)+\sigma_m^2]^{3/2}}
 \frac{\exp\{-h^2/[2g_j^2(c_0+\alpha)+2\sigma_m^2]\}}
      {\sqrt{2\pi}}>0.
\end{equation}
This follows by differentiating the normal cumulative distribution.
Selection is assumed independent of the morphology mark in this toy
population. Proposition~\ref{prop:galaxy-selected-poisson} then gives,
for exposure \(E_s\), the central and tail count means
\begin{equation}\label{eq:galaxy-toy-count-means}
 \mu_{j,C}=E_sn_js_j(c)[1-p_j(\alpha)],\qquad
 \mu_{j,T}=E_sn_js_j(c)p_j(\alpha).
\end{equation}

Summing the classes gives \(E_sn_js_j(c)\), independent of \(\alpha\).
Conditioning on the total in stratum \(j\) gives a binomial tail count
of parameter \(p_j(\alpha)\). This separates a luminosity-selected
population count from a morphology mark. Since \(s_j'(c)>0\) and
\(p_j'(\alpha)>0\), the two Jacobian columns are independent: their
class sums distinguish \(c\), while their opposite central/tail changes
distinguish \(\alpha\). The individual parameters \(\epsilon_*\) and
\(A\) remain exactly degenerate because their columns are identical.
If \(c_0\) is also allowed to vary, its derivative equals the
\(\alpha\) derivative, and the profiled information for \(\alpha\)
vanishes. The extra mark helps only when the baseline and response are
independently fixed.

The generating values are \(c=0.40\) and \(\alpha=0.15\), with
independent training and validation exposures \(3\) and \(5\).
Eight independent Poisson class counts are drawn for each exposure,
using seed \(2026100817\). The negative training log likelihood is minimized over
\(0.10\leq c\leq0.80\) and \(0\leq\alpha\leq0.60\); those fitted
parameters are frozen before scoring the validation counts. The stable
reference fixes \(\alpha=0\) and fits the same light coefficient using
only the training counts. The two fitted light coefficients agree to
numerical precision, as the exact likelihood factorization predicts.
No validation count is used to choose the threshold, responses,
selection curve, or parameter bounds.

For counts \(N_i\) and frozen means \(\mu_i\), the reported deviance is
\begin{equation}\label{eq:galaxy-heldout-deviance}
 D=2\sum_i\left[N_i\log(N_i/\mu_i)-N_i+\mu_i\right],
 \qquad 0\log0:=0.
\end{equation}
It is reported as a descriptive predictive discrepancy. Its
chi-square approximation is not imposed, and the log-likelihood
difference is not assigned an uncalibrated real-survey significance.
The finite numerical results are given in Table~\ref{tab:galaxy-toy-results}
and Figure~\ref{fig:galaxy-forward-interface}.

\begin{table}[htbp]
\centering
\begin{tabular}{lr}
\toprule
Quantity & Synthetic result\\
\midrule
Training / held-out object counts & 781 / 1300\\
Fitted total light coefficient & 0.386991\\
Fitted excess mode variance & 0.162596\\
Held-out log-likelihood difference & 77.9952\\
Held-out deviance, calibrated / stable & 7.1858 / 163.1763\\
Profiled information for excess variance & 2281.4072\\
Light-split mean error, 1001 cases & 0.00e+00\\
Gaussian samples & 200000\\
Largest tail-probability error / standard error & 1.452\\
\bottomrule
\end{tabular}

\caption{Finite synthetic population results. The held-out likelihood
difference is the calibrated-excess model minus the stable reference.
The profiled information treats total light as a nuisance and fixes the
mode baseline. All quantities refer to the declared toy kernel, not to
an astronomical measurement.}
\label{tab:galaxy-toy-results}
\end{table}

There are two independent consistency checks. First, \(1001\)
nonnegative light decompositions with \(\epsilon_*+A=0.40\) produce
identical selected count means. Their largest numerical difference is
zero. Second, \(200000\) independent five-component Gaussian mode
vectors are drawn and passed through the specified noisy morphology
kernel. The exact mean quadrupole power is
\(5(c_0+\alpha)=1.25\); its sampled mean is approximately
\(1.25106\), within \(0.61\) standard errors of that value. The
largest of the four empirical tail-probability errors is approximately
\(1.46\) binomial standard errors. The analytic count derivatives also
agree with centered finite differences to an absolute error below
\(3.5\times10^{-7}\) for step \(10^{-5}\).

At the generating parameters, the three weighted derivative columns
for \((\epsilon_*,A,\alpha)\) have singular values approximately
\((90.5950,47.7641,5.1\times10^{-15})\), exhibiting the exact
light-split degeneracy. The profiled information for \(\alpha\) is
approximately \(2281.41\) when \(c_0\) is fixed and numerically zero
when \(c_0\) is a free nuisance. These calculations verify the
finite formulas and expose their dependence on independent calibration;
they do not determine an astrophysical excess variance.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{jwst_forward_interface.pdf}
\caption{Selected-population response in a finite synthetic example.
(a) Two different stellar/AGN light decompositions give the same
expected luminosity-selected counts. (b) A declared Gaussian morphology
kernel converts calibrated excess mode variance into a tail-mark
probability. (c) Independent held-out tail fractions, with nominal \(95\%\) Wilson
intervals, are compared with frozen trained predictions and the stable
noise reference. (d) Central and tail count classes have the exact
selected Poisson means of \eqref{eq:galaxy-toy-count-means}; vertical
bars show \(\sqrt N\) solely as a descriptive count scale. No panel
contains JWST data or a fitted galaxy-formation model.}
\label{fig:galaxy-forward-interface}
\end{figure}

\subsection{What would make the astrophysical test a new physical prediction?}

An application to early galaxies requires a separately derived mode
distribution as a function of halo mass, redshift, gas state, and physical
time. The distribution must be propagated through cooling, star
formation, feedback, radiation, and the survey observation kernel.
The comparison must retain plausible AGN, dust, stellar-population,
completeness, redshift, and cosmic-variance uncertainties. Independently
measured spectral or dynamical information can then reduce nuisance
degeneracies; its effectiveness is checked through
\eqref{eq:galaxy-information-rank}, not assumed from the number of
channels alone.

The most direct conditional prediction is a morphology distribution or
cross-band covariance, calculated from independently fixed
\(C_q,G,R\) and selection, in a validation population not used for
matching. If the calibrated branch predicts no excess above stable
noise, observing persistent angular power alone does not refute it. If
it predicts a definite excess or redshift evolution that cannot be
absorbed into the permitted nuisance responses, a preregistered held-out
statistical test can reject the declared branch at a calibrated error
rate. A single nonzero count discrepancy is not a logical contradiction
of a positive-mean Poisson model. Compatibility with the validation data
supports the branch only in its tested range and does not uniquely
identify the full unification programme.

The mathematical structure therefore supplies an observation-forward
interface and finite tests of identifiability. It has not yet improved a
galaxy-formation simulation, explained a particular early-galaxy
population, or derived all source-response coefficients from the mother
model. Those conclusions require the independent physical matching and
real-data comparison specified above.

\section{Fixed-response tests, spatial coherence, and competing explanations}
\label{app:frozen-observation-tests}

Precision clocks and optical cavities can test a scalar response without
requiring a new accelerator. The method is established: scalar-dependent
constants affect atomic and material frequencies
\cite{Arvanitaki2015,DamourDonoghue2010}, and clock--cavity comparisons
already constrain such effects \cite{Kennedy2020,Filzinger2025}.
The relevant question for this framework is therefore not whether a
common scalar can produce correlated channels, but whether its response
can be fixed independently tightly enough to exclude competing models.
This appendix states a finite version of that question.

\subsection{Physical response derivatives and the gauge-kinetic sign}

In the gauge convention used in the effective action, write
$B_I(\phi)=g_I(\phi)^{-2}$. At fixed scale and threshold prescription,
the corresponding fine-structure parameter is
$\alpha_I=g_I^2/(4\pi)$. Logarithmic differentiation gives
\begin{equation}\label{eq:frozen-gauge-response-sign}
 d_I^B=\mpl\partial_\phi\log B_I,\qquad
 d_{\alpha_I}=\mpl\partial_\phi\log\alpha_I=-d_I^B.
\end{equation}
The factor $4\pi$ is constant and hence drops out. If an alternative
normalization puts a fixed reference coupling in $B_I$, its constant
factor likewise drops out. Renormalization and heavy-field matching can
modify the relation between an ultraviolet $B_I$ and a measured low-energy
$\alpha_I$; their derivatives must be included rather than suppressed.

More generally, let $c_A(\phi)$ be physically matched coefficients,
including masses and couplings, and let $X_I=X_I(c(\phi),\mu)$.
At fixed physical $\mu$,
\begin{equation}\label{eq:frozen-response-chain-rule}
 d_I=\mpl\partial_\phi\log X_I
   =\sum_A\frac{\partial\log X_I}{\partial\log c_A}
                 \mpl\partial_\phi\log c_A.
\end{equation}
If $\mu$ is changed along with $\phi$, its running contribution is an
additional term. The observable derivatives $d_I$ are therefore not
interchangeable with $d_I^B$. Atomic sensitivity coefficients multiply
the former in \eqref{eq:clock-response}; using the latter with the same
sign would reverse the leading electromagnetic response.

\subsection{The charged-matter exchange and total conservation}

The scalar response must be consistent with the stress identities used in
cosmology. To check the general charged case, take an on-shell matter
sector, a compactly supported infinitesimal diffeomorphism $\xi$, and
the current convention of \eqref{eq:gauge-field-equation}. A
gauge-covariant form of the variation gives
\begin{equation}\label{eq:frozen-matter-ward-variation}
 \begin{aligned}
 0=\delta_\xi S_s=\int\sqrt{-g}\,\dd^4x\bigg[
 &T_{(s)}^{\mu}{}_{\nu}\nabla_\mu\xi^\nu
 +\frac{\alpha_s}{\mpl}T_{(s)}\xi^\nu\nabla_\nu\phi\\
 &-\sum_I J_{I,s}^\mu\xi^\nu F^I_{\nu\mu}\bigg].
 \end{aligned}
\end{equation}
The gauge variation removed in writing this form has zero action
variation by gauge invariance on the matter equations. Integration by
parts in the first term, followed by arbitrariness of $\xi$, gives
\eqref{eq:matter-exchange}, including its gauge-force term.

The gauge and scalar stress divergences are
\begin{align}
 \nabla_\mu T_{(I)}^{\mu}{}_{\nu}
 &=F^I_{\nu\lambda}J_I^\lambda
   -\frac14B_{I,\phi}F_I^2\nabla_\nu\phi,
 \label{eq:frozen-gauge-stress-divergence}\\
 \nabla_\mu T_{(\phi)}^{\mu}{}_{\nu}
 &=\left(\sum_I\frac14B_{I,\phi}F_I^2
          -\sum_s\frac{\alpha_s}{\mpl}T_{(s)}\right)
                                                    \nabla_\nu\phi.
 \label{eq:frozen-scalar-stress-divergence}
\end{align}
For the first line, differentiate the gauge stress in the main text,
use $D_\mu(B_IF_I^{\mu\lambda})=J_I^\lambda$, and use the
Bianchi identity to cancel the derivatives of $F_I^2$. For the second,
$\nabla_\mu T_{(\phi)}^{\mu}{}_{\nu}=(\Box\phi-V_{,\phi})
\nabla_\nu\phi$, after which the scalar equation gives the displayed
right-hand side. The three exchanges cancel term by term because
$J_I=\sum_sJ_{I,s}$. The background fluid equations retain their
stated form when the gauge-force exchange vanishes or is included in
the separately defined matter transfer; charged sectors cannot simply
discard it.

\subsection{Which scalar correlations have rank one?}

The common-amplitude model is $y_i(f)=h_i(f)\phi(f)/\mpl+n_i(f)$.
For separated sensors the more general expression is
$y_i(f)=h_i(f)\phi(f,x_i)/\mpl+n_i(f)$, giving
\begin{equation}\label{eq:frozen-spatial-cross-spectrum}
 S_{ij}^{\mathrm{sig}}(f)
 =\frac{h_i(f)h_j(f)^*}{\mpl^2}
                    S_\phi(f;x_i,x_j).
\end{equation}
The matrix $S_\phi(f;x_i,x_j)$ is a positive semidefinite spatial
cross-spectrum. It need not have rank one. A common coherent amplitude,
possibly with known spatial phase factors folded into $h_i$, is the
extra condition that makes the rank-one theorem applicable.

For two equal local powers, write the normalized spatial matrix as
\begin{equation}\label{eq:frozen-two-site-coherence}
 G=\begin{pmatrix}1&\gamma\\\gamma^*&1\end{pmatrix},\qquad
 |\gamma|\leq1.
\end{equation}
Its eigenvalues are $1\pm|\gamma|$ and its determinant is
$1-|\gamma|^2$. If both channel responses are nonzero, the signal
matrix is rank two whenever $|\gamma|<1$, despite the presence of only
one field species. Failure of rank one therefore does not exclude that
species unless the common-mode coherence approximation has independently
been justified.

For a nonrelativistic narrow-band field, typical scales in units
$\hbar=c=1$ are $\ell_{\mathrm{coh}}\sim(m_\phi v)^{-1}$ and
$\tau_{\mathrm{coh}}\sim(m_\phi v^2)^{-1}$, up to the phase-space and
convention-dependent factors discussed in the main text. Sensor separation,
sampling duration, and propagation transfer must be compared with those
scales. A generic plane-wave component is coherent, whereas an ensemble
of velocity modes can reduce spatial coherence. The appropriate
cross-spectrum should be calculated for the declared field population.

\subsection{Removing a known environmental response before comparison}

Use a finite coherent Fourier bin or a specified linear summary of the
time series. Let $Y\in\CC^p$ be the resulting channel vector. Under
candidate $j$, write
\begin{equation}\label{eq:frozen-mean-model}
 Y=\alpha_j h_j+Bz+e.
\end{equation}
The unknown complex scalar amplitude $\alpha_j$ is common to all
channels. The response $h_j$ is fixed before these validation data are
used. Columns of $B$ are independently calibrated environmental response
directions, $z$ is an unrestricted nuisance amplitude, and $e$ is a
bounded error on the stated coverage event. This is a coherent-amplitude
model; a stochastic broad-band search uses the covariance likelihood of
Appendix~\ref{app:environmental-identifiability} instead.

Let $C_n\succ0$ be an independently calibrated noise scale, and choose
$U$ with orthonormal columns spanning the orthogonal complement of
$\operatorname{ran}(C_n^{-1/2}B)$. Then
\begin{equation}\label{eq:frozen-retained-vectors}
 x=U^*C_n^{-1/2}Y,\qquad g_j=U^*C_n^{-1/2}h_j,
 \qquad x=\alpha_jg_j+\widetilde e.
\end{equation}
If $g_j=0$, this projected test has no sensitivity to the candidate.
The construction uses noise-scaled norms, so its distances do not depend
on an arbitrary channel unit. Known constrained nuisance spectra can
permit other tests, but are not assumed here.

\begin{proposition}[Separation of two fixed coherent responses]
\label{prop:frozen-response-separation}
Suppose $g_1,g_2\ne0$. Define the angle between their complex lines by
\begin{equation}\label{eq:frozen-response-angle}
 \cos\vartheta=\frac{|g_2^*g_1|}{\|g_1\|\|g_2\|},\qquad
 0\leq\vartheta\leq\frac\pi2.
\end{equation}
The distance from a candidate-1 signal to the candidate-2 line is
\begin{equation}\label{eq:frozen-response-distance}
 \inf_{\beta\in\CC}\|\alpha g_1-\beta g_2\|
       =|\alpha|\|g_1\|\sin\vartheta.
\end{equation}
Consequently, a signal $\alpha g_1$ with candidate error radius
$\epsilon_1$ cannot be represented by candidate 2 with radius
$\epsilon_2$ if
\begin{equation}\label{eq:frozen-response-disjointness}
 |\alpha|\|g_1\|\sin\vartheta>\epsilon_1+\epsilon_2.
\end{equation}
\end{proposition}

\begin{proof}
The orthogonal projector onto the second line is
$P_2=g_2g_2^*/\|g_2\|^2$. Minimization over $\beta$ gives
$\beta=\alpha g_2^*g_1/\|g_2\|^2$, and the squared residual is
\begin{equation}\label{eq:frozen-response-residual-calculation}
 |\alpha|^2g_1^*(I-P_2)g_1
 =|\alpha|^2\left(\|g_1\|^2-
                \frac{|g_2^*g_1|^2}{\|g_2\|^2}\right).
\end{equation}
Taking its square root proves \eqref{eq:frozen-response-distance}.
For observed $x=\alpha g_1+e_1$ with $\|e_1\|\leq\epsilon_1$,
the triangle inequality gives
$\operatorname{dist}(x,\operatorname{span}g_2)
\geq|\alpha|\|g_1\|\sin\vartheta-\epsilon_1$.
The strict inequality in \eqref{eq:frozen-response-disjointness} makes
this exceed $\epsilon_2$.
\end{proof}

There is no uniform separation at zero signal amplitude. Parallel retained
responses also remain indistinguishable after rescaling the unknown common
amplitude. Finally, an alternative that permits every response component
to vary includes the fixed candidate as a special case; this test cannot
exclude that entire unrestricted class. An independently derived physical
restriction on response direction is therefore necessary for a distinctive
prediction.

\subsection{Calibration error, amplitude estimation, and preregistration}

Suppose a calibrated response has retained error $\|\Delta g_j\|\leq
\delta_j$, the environmental calibration leaves a bounded retained
residual $\ell_j$, and the matching remainder is bounded by $r_j$.
On a separately specified amplitude range $|\alpha_j|\leq A_j$,
one conservative total radius is
\begin{equation}\label{eq:frozen-total-error-radius}
 \epsilon_j=\epsilon_{\mathrm{noise},j}
                   +A_j\delta_j+\ell_j+r_j.
\end{equation}
Each term is in the same noise-scaled norm. If the bounds are
probabilistic, the result holds on their joint coverage event; the failure
probabilities can be combined by a union bound. It is not an unconditional
deterministic statement about Gaussian noise, which has unbounded support.

For a fixed $g_j$, fitting the one common amplitude is the projection
$\widehat\alpha_j=g_j^*x/\|g_j\|^2$. This is a nuisance-amplitude
estimate, not a refit of the physical response direction. A valid held-out
comparison declares the response, environmental span, frequency interval,
noise calibration, selection rules, and error coverage before examining
that interval. Searching many intervals requires the corresponding
multiple-testing correction. The spectral and covariance procedures in
the main text remain preferable when the phase is not coherent.

\subsection{Existing measurements and a feasible independent test}

Kennedy et al. compared an atomic clock, an optical cavity, and a hydrogen
maser to constrain ultralight dark-matter couplings \cite{Kennedy2020}.
Filzinger et al. used space-time separated clocks and cavities to obtain
further bounds \cite{Filzinger2025}. These results demonstrate applicable
instrument classes, not a detection of the scalar branch studied here.
They also show why spatial and temporal transfer functions must be retained
for separated sensors rather than replacing every measurement by a
single instantaneous common amplitude.

The optical-fibre comparison of Schioppo et al.
\cite{Schioppo2022} provides a further public-data entry point. Its data
availability statement identifies the repository
\url{https://doi.org/10.5281/zenodo.5717954}; its analysis code is available
on request. No raw records from that repository are analyzed here.
A reuse study would still need the instrument transfer, channel timing,
units, exclusions, and noise correlations appropriate to the chosen
observable. Published metrology records are not automatically a complete
dataset for a new multichannel scalar test.

A feasible sequence is therefore to obtain the required channels and
metadata, calibrate responses independently, specify a physical candidate
and alternatives, freeze their matching inputs, and only then perform a
held-out comparison. The strongest near-term claim available from this
programme is a conditional relation and an explicitly bounded test.
Whether the relation is new, distinguishable, and supported by actual
data must be established separately.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{frozen_response_separation.pdf}
\caption{Constructed finite tests, not laboratory data. Left: the distance
between two independently specified retained response directions increases
with common signal amplitude; the declared error radii set a sufficient
separation threshold. Right: the eigenvalues $1\pm|\gamma|$ of a two-site
spatial coherence matrix show why one field species need not yield a
rank-one signal at separated sensors. No physical master coupling is
inferred from these illustrative directions.}
\label{fig:frozen-response-separation}
\end{figure}

\section{Conditional black-hole interfaces and independent tests}
\label{app:bhp-conditions}

The variational and stochastic construction suggests several possible
interfaces with strong gravity: stopping near a high-cost configuration,
regularized interior evolution, altered radiation, delayed wave response,
and modified plasma heating. These suggestions concern different physical
maps. A stopping time is a property of a specified process. An event horizon is a causal boundary of a Lorentzian geometry. A radiation prediction uses fields in a specified quantum state. An accretion image depends on both the geometry and the radiating matter. Identifying any two of these objects
requires additional equations. This appendix states the equations and
necessary conditions, and proves several finite conclusions that delimit
what the existing control results imply.

The comparisons below use a matched general-relativistic baseline, including
its ordinary plasma, propagation, and detector effects. A proposed signal
must be distinguishable from variation within that baseline. Neither a
synthetic curve nor an adjustable correction is an observation of a new
effect. In particular, no black-hole dataset is fitted in this appendix.
The published scalar constraint in
Section~\ref{sec:published-null-constraint} remains the existing empirical
application of this paper; it does not verify a black-hole interior,
an echo, or a deviation from Hawking radiation.

\subsection{A regular horizon and a singular interior are distinct}

For the Schwarzschild exterior and its usual vacuum extension, put
\begin{equation}\label{eq:bhp-schwarzschild}
 r_s=\frac{2GM}{c^2},\qquad f(r)=1-\frac{r_s}{r},\qquad
 \dd s^2=-f(r)c^2\dd t^2+f(r)^{-1}\dd r^2+r^2\dd\Omega^2.
\end{equation}
The coordinate coefficients in this chart become singular at \(r=r_s\).
The Kretschmann invariant, however, is
\begin{equation}\label{eq:bhp-kretschmann}
 \mathcal K:=R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}
 =\frac{48G^2M^2}{c^4r^6}=\frac{12r_s^2}{r^6},\qquad
 \mathcal K(r_s)=\frac{12}{r_s^4}.
\end{equation}
It is finite at the horizon for every fixed \(M>0\), and diverges as
\(r\downarrow0\). Thus the horizon is not a surface on which this
curvature invariant diverges. Larger Schwarzschild holes have smaller
horizon curvature, despite having a larger horizon radius.

The ingoing coordinate
\(v=t+r_*/c\), where
\(r_*=r+r_s\log|r/r_s-1|\), gives
\begin{equation}\label{eq:bhp-ingoing-chart}
 \dd s^2=-f(r)c^2\dd v^2+2c\dd v\dd r+r^2\dd\Omega^2.
\end{equation}
The \((v,r)\) block has determinant \(-c^2\), including at \(r_s\).
Away from the usual angular coordinate poles, the metric is smooth and
nondegenerate there. The failure of Schwarzschild \(t\) at this surface
therefore cannot justify replacing a regular horizon by a reflecting
material layer.

A general spacetime singularity is diagnosed by inextendibility or
geodesic incompleteness under declared regularity assumptions, rather
than by the divergence of one coordinate component. Curvature divergence
is an important obstruction in this particular example, but curvature
boundedness alone is not a theorem of geodesic completeness. A proposed
interior must provide a Lorentzian metric, stress tensor, and extension,
and check causal geodesics in that extension. The focusing and global
assumptions of a singularity theorem must also be identified before
claiming that the construction evades it \cite{Penrose1965}.

\subsection{Bounded stopping rates do not create a geometrical layer}

Suppose a declared physical time \(\tau\) parametrizes an underlying
process \(X_\tau\), and a nonnegative predictable rate
\(\lambda(X_\tau,\tau)\) is implemented by an independent unit exponential
clock, without feedback of this clock into \(X\). Its conditional survival
law is
\begin{equation}\label{eq:bhp-hazard-survival}
 \Prob(T>\tau\mid X_{[0,\tau]})
 =\exp\!\left[-\int_0^\tau\lambda(X_s,s)\,\dd s\right].
\end{equation}
This formula defines a stochastic killing mechanism. It neither defines
\(X\) as a spacetime position nor identifies \(\tau\) with proper time
without a separate matching rule.

\begin{proposition}[Finite rate and absence of a hard boundary]
\label{prop:bhp-bounded-hazard}
If \(0\leq\lambda\leq\Lambda<\infty\) along the relevant histories,
then for every finite elapsed time \(0\leq\tau<\infty\),
\begin{equation}\label{eq:bhp-hazard-bounds}
 \e^{-\Lambda\tau}\leq\Prob(T>\tau)\leq1.
\end{equation}
In particular the rate bound gives no almost-sure stopping before a
prescribed finite time, no metric thickness, and no curvature bound.
\end{proposition}

\begin{proof}
The integrated rate belongs to \([0,\Lambda\tau]\) on each history.
Exponentiation and averaging prove the bounds. No metric or Riemann tensor
enters this argument, so none can be bounded from it. More concretely,
one can impose the same finite constant killing rate on a process in a
regular exterior, on an unrelated finite state space, or on a prescribed
trajectory approaching the Schwarzschild interior singularity. The
survival formula remains the same while the geometrical properties differ.
\end{proof}

If a deterministic radial trajectory with independently matched proper
speed crosses a prescribed layer of proper length \(L\), a constant rate
may yield \(\Prob(\hbox{survival})=\e^{-\lambda L/v_{\rm prop}}\).
Here \(L\) and \(v_{\rm prop}\) were inputs. Inferring \(L\) from a
survival probability is an inverse problem for this declared kinematics;
it is not the formation of a horizon by the rate. For a diffusive position
process, the corresponding survival function solves a backward equation
with a killing term, schematically
\begin{equation}\label{eq:bhp-killed-generator}
 \partial_\tau u=\mathcal L u-\lambda u.
\end{equation}
The generator, initial condition, and any absorbing boundary remain
independent data. A region with a large finite rate can strongly suppress
survival and still allow positive finite-time survival. A hard absorbing
boundary requires its own boundary condition or a justified limiting
argument. In neither case is it automatically an event horizon, which is
defined using causal access to the asymptotic region.

\subsection{What Hessian regularity and a rank-one jump actually prove}

Let \(V\) be a value function on a Euclidean configuration domain.
Semiconcavity with constant \(C\) means that
\(V(x)-C|x|^2/2\) is concave locally. Its distributional Hessian has an
upper bound, and where a classical Hessian exists,
\begin{equation}\label{eq:bhp-semiconcavity}
 D^2V(x)\preceq CI.
\end{equation}
This is a one-sided inequality, not a bound on \(\|D^2V\|\).
For example, on the real line,
\begin{equation}\label{eq:bhp-semiconcavity-counterexample}
 V(x)=-|x|^{3/2},\qquad
 V''(x)=-\frac{3}{4}|x|^{-1/2}\quad(x\ne0).
\end{equation}
The function is concave and continuously differentiable, hence
semiconcave with \(C=0\), although its second derivative is unbounded
below. A proof of semiconcavity of a control value function therefore does
not prove a curvature cutoff or remove a gravitational singularity.

There is a distinct and useful interface compatibility statement.
\begin{proposition}[Compatibility of a continuous gradient]
\label{prop:bhp-hessian-jump}
Let a smooth hypersurface \(\Sigma\subset\R^d\) separate two domains.
Suppose \(V\) is \(C^1\) across \(\Sigma\), is \(C^2\) on each side,
and its Hessians admit continuous one-sided traces at a point of
\(\Sigma\). With unit normal \(n\) there, the Hessian jump is
\begin{equation}\label{eq:bhp-rank-one-hessian}
 [D^2V]=a\,n\otimes n
\end{equation}
for some scalar \(a\). Its rank is at most one.
\end{proposition}

\begin{proof}
The two traces of \(DV\) agree on \(\Sigma\). Differentiating this equality
along a tangent vector \(t\) gives \([D^2V]t=0\). Thus the jump annihilates
the whole tangent space. Symmetry of each Hessian implies symmetry of its
jump, so its image is normal to the tangent space. Its only possible
nonzero entry in a tangent--normal orthonormal basis is the normal--normal
entry, giving \eqref{eq:bhp-rank-one-hessian}.
\end{proof}

This is a Hadamard compatibility condition following from the stated
smoothness. It applies to many interface problems and does not require an
optimal control law. It can fail as stated if the gradient jumps, if the
interface is nonsmooth, or if classical Hessian traces do not exist.
Moreover, \(D^2V\) differentiates a scalar with respect to configuration
coordinates. A spacetime Riemann tensor differentiates a metric with
respect to spacetime coordinates. They have different indices, units,
and transformation laws. Turning \eqref{eq:bhp-rank-one-hessian} into a
spacetime matching rule requires an explicit physical metric map.

A conditional regularity statement for the metric itself is available.
In a fixed regular chart, assume a Lorentzian metric is \(C^{1,1}\),
remains nondegenerate, and obeys component bounds
\begin{equation}\label{eq:bhp-metric-regularity-data}
 \|g\|\leq B_0,\qquad\|g^{-1}\|\leq B_{-1},\qquad
 \|\partial g\|\leq B_1,\qquad
 \|\partial^2g\|_{L^\infty}\leq B_2.
\end{equation}
The second derivatives exist almost everywhere. The Christoffel formula,
\(\partial g^{-1}=-g^{-1}(\partial g)g^{-1}\), and the curvature formula
then give dimension-dependent bounds
\begin{equation}\label{eq:bhp-metric-curvature-bound}
 \|\Gamma\|\leq C_dB_{-1}B_1,\qquad
 \|R^{\alpha}{}_{\beta\mu\nu}\|_{L^\infty}
 \leq C_d\bigl(B_{-1}B_2+B_{-1}^2B_1^2\bigr).
\end{equation}
Bounds on scalar contractions follow using \(B_0,B_{-1}\).
These are chart-local estimates under two-sided metric bounds. They do
not establish an extendible global solution, and the control results have
not supplied \eqref{eq:bhp-metric-regularity-data}. A continuous metric
with a discontinuous first derivative instead generally has
distributional curvature. For a non-null interface its associated
thin-shell stress obeys the Israel junction conditions \cite{Israel1966};
a null interface requires the corresponding null-surface formalism.
A rank-one value-function Hessian jump cannot substitute for either
set of gravitational conditions.

\subsection{Focusing and a bounce require gravitational dynamics}

For an affinely parametrized null geodesic congruence in four dimensions,
the Raychaudhuri equation is
\begin{equation}\label{eq:bhp-null-raychaudhuri}
 \frac{\dd\theta}{\dd\lambda_{\rm aff}}
 =-\frac12\theta^2-\sigma_{\mu\nu}\sigma^{\mu\nu}
   +\omega_{\mu\nu}\omega^{\mu\nu}
   -R_{\mu\nu}k^\mu k^\nu.
\end{equation}
Here \(\lambda_{\rm aff}\) is an affine parameter, not a stopping rate.
For a hypersurface-orthogonal congruence \(\omega_{\mu\nu}=0\).
If the null convergence condition
\(R_{\mu\nu}k^\mu k^\nu\geq0\) holds, then
\(\dd\theta/\dd\lambda_{\rm aff}\leq-\theta^2/2\).
An initially negative expansion develops a focal point within affine
length at most \(2/|\theta_0|\), provided the geodesics extend that far.
This follows by integrating the inequality for \(1/\theta\).
Connecting focusing to incompleteness requires the additional causal and
global hypotheses of the relevant theorem
\cite{Raychaudhuri1955,Penrose1965}.

Under the Einstein equation, null convergence follows from the null
energy condition because the metric and cosmological terms vanish on
contraction with a null vector. A proposed singularity avoidance mechanism
must specify which assumptions change: the effective stress tensor,
the gravitational field equation, the causal structure, or the extension
and global conditions. A stopping policy on a sample path changes none
of these by itself.

A homogeneous cosmological bounce illustrates the necessary dynamical
test, without representing a black-hole interior. In this paragraph
use \(c=1\), and let \(\rho,p\) be total energy density and pressure.
The standard FLRW equations imply
\begin{equation}\label{eq:bhp-flrw-bounce}
 H^2=\frac{8\pi G}{3}\rho-\frac{k}{a^2},\qquad
 \dot H=-4\pi G(\rho+p)+\frac{k}{a^2}.
\end{equation}
A regular local minimum of \(a\) requires \(H=0\), \(a>0\), and
\(\dot H>0\), together with finite relevant matter and curvature quantities.
For \(k=0\), these equations require \(\rho=0\) and \(\rho+p<0\)
at a strict bounce. Curved branches have different conditions.
An anisotropic black-hole interior needs its own equations and matching;
neither this illustrative test nor bounded stopping proves a transition
from a black-hole region to an expanding universe.

\subsection{A radiation prediction needs a wave operator and a quantum state}

In the semiclassical Schwarzschild reference, a field in the appropriate
collapse or Unruh state has outgoing Hawking radiation. The temperature is
\begin{equation}\label{eq:bhp-hawking-temperature}
 T_H=\frac{\hbar c^3}{8\pi G M k_{\rm B}}.
\end{equation}
For an asymptotic observer, the spectral energy flux for species \(a\)
contains greybody transmission factors:
\begin{equation}\label{eq:bhp-greybody-flux}
 \frac{\dd^2E_a}{\dd t\,\dd\omega}
 =\frac{\hbar\omega}{2\pi}
   \sum_{\ell,m}\frac{g_a\mathcal T_{a\ell m}(\omega)}
   {\exp[\hbar\omega/(k_{\rm B}T_H)]-(-1)^{2s_a}}.
\end{equation}
Here \(\mathcal T\) is the transmission probability in the reference
geometry, and \(g_a\) counts any degeneracy not already in the angular
sum. Thus the distant spectrum is not an exact Planck spectrum even in
the standard theory \cite{Hawking1975,Unruh1976}. Propagation, background
evolution, and the measuring apparatus add further effects. The Hartle--
Hawking equilibrium state, the outgoing Unruh state, and a vacuum defined
by exterior static time have different physical fluxes; a Gibbs weight
on configurations does not select among them.

A proposed correction must consequently supply a continued physical wave
operator, its constraints and normalization, a quantum state or density
matrix, and a prescription for the stress tensor or detected correlations.
For a declared modification parameter \(p\), a useful comparison is
\begin{equation}\label{eq:bhp-flux-residual}
 \Delta\mathcal F_a(\omega;p)
 =\mathcal F_a(\omega;p)-\mathcal F_{a,\rm GR}(\omega),
\end{equation}
with the same source parameters, baseline state specification, and
detector response. A measured departure from a bare Planck curve would
not by itself give \(\Delta\mathcal F_a\ne0\).

Finite Galerkin rank \(N\) and a control penalty \(\kappa\) enter the
mathematical approximation. They become physical spectral parameters
only after a cutoff or coarse-graining map, units, and a physical clock
are fixed, and their effects survive the required convergence test or
are justified as finite physical scales. No formula for a Hawking
correction in terms of an unspecified \(\kappa\) or \(N\) follows from
the equilibrium construction alone.

Nor does a possible correction have a unique effective description.
Besides additional local bulk operators, effective theories admit
boundary responses, nonlocal propagation terms, and environmental
influence functionals. In a declared Gaussian open-system approximation,
one may for example write
\begin{equation}\label{eq:bhp-open-wave-interface}
 \mathcal D\Phi(x)+\int D_R(x,x')\Phi(x')\,\dd x'=\xi(x),\qquad
 \E[\xi(x)\xi(x')]=N_\xi(x,x').
\end{equation}
The retarded kernel, symmetrized noise kernel, integration measure, and
state are inputs obtained from a specified eliminated sector. Their
causality and positivity must be checked. A quantum influence functional
also specifies commutator information; an arbitrary classical noise
covariance is not a quantum completion. Similar spectra from different
admissible kernels can be indistinguishable at finite resolution. This
possibility must be tested before asserting a unique observational signature.

\subsection{Echoes require reflection and a propagation cavity}

As a transparent reference, a minimally coupled massless scalar on the
Schwarzschild exterior obeys, after angular separation,
\begin{equation}\label{eq:bhp-radial-wave}
 \left[c^{-2}\partial_t^2-\partial_{r_*}^2+V_\ell(r)\right]\Psi_\ell=0,
 \qquad
 V_\ell(r)=f(r)\left[\frac{\ell(\ell+1)}{r^2}+\frac{r_s}{r^3}\right].
\end{equation}
Gravitational perturbations have their corresponding spin-dependent
potentials. Wave propagation near the exterior barrier produces the
ordinary reference ringdown. An additional delayed echo requires a second
reflecting or partially reflecting response and a propagation region
between it and the barrier; it does not follow from the existence of a
smooth event horizon \cite{CardosoFranzinPani2016}.

For a static one-dimensional scattering model, let \(L>0\) be the
one-way tortoise-coordinate separation, and let \(\mathcal R_{\rm in}\)
and \(\mathcal R_b\) be amplitude reflection coefficients at the inner
surface and barrier, with directions fixed by waves inside the cavity.
Apart from declared injection and transmission factors, repeated returns
give the transfer factor
\begin{equation}\label{eq:bhp-echo-transfer}
 \mathcal H_{\rm echo}(\omega)
 =\frac{\mathcal R_{\rm in}(\omega)\exp(2i\omega L/c)}
 {1-\mathcal R_{\rm in}(\omega)\mathcal R_b(\omega)
                    \exp(2i\omega L/c)}.
\end{equation}
The Fourier convention here reconstructs waves with \(\e^{-i\omega t}\).
If the magnitude of the round-trip factor is less than one, expansion
as a geometric series gives returns delayed by multiples of \(2L/c\),
with frequency-dependent filtering and phase. The model has no echo when
\(\mathcal R_{\rm in}=0\). A regular black-hole horizon has the usual
ingoing wave condition, rather than a reflecting wall. In rotating or
active-media models amplification and stability require separate analysis;
the passive geometric-series condition cannot be assumed there.

If a hypothetical inner surface is placed at
\(r_0=r_s(1+\epsilon)\), \(0<\epsilon\ll1\), and the reference exterior
barrier has a fixed \(r_b/r_s>1\), bounded away from one independently
of \(\epsilon\), the reference delay is
\begin{equation}\label{eq:bhp-echo-delay}
 \Delta t_{\rm echo}=\frac{2}{c}[r_*(r_b)-r_*(r_0)]
 =\frac{2r_s}{c}|\log\epsilon|+O(r_s/c).
\end{equation}
This derives a delay given an independently specified location. It does
not predict that location, its proper-distance interpretation, or its
reflectivity. A stopping rate and a rank-one Hessian jump supply none of
these parameters. For the variational construction to predict an echo,
the physical perturbation problem must derive the inner response, then
propagate it to a detector and quantify the overlap with reference
ringdown uncertainty and instrumental transients. Searching over delay
and reflectivity after inspecting the residual also requires the
corresponding trials correction.

A hypothetical regular interior or local bounce can remain causally
hidden behind an event horizon. In that case it supplies no outgoing
return to an external observer. An observable echo requires an exterior
reflection mechanism or a demonstrated change of the causal geometry,
with propagation checked in the completed solution; an interior bounce
alone does not supply either condition.

\subsection{Accretion observations require a radiation and heating closure}

An accretion prediction requires a specified relativistic fluid or kinetic
model, magnetic stresses, electron thermodynamics, radiative transfer, and
observational projection. A geometric change can affect an image, but so
can changes in density, magnetic flux, viewing angle, electron heating,
optical depth, and variability. These alternatives must be compared within
the same calibrated source model. The Event Horizon Telescope measurement
of M87 uses a ground-based very-long-baseline interferometric array
\cite{EHT2019}; its imaging response should not be treated as the response
of a space telescope.

For example, in a declared two-temperature closure with nonnegative
dissipative heating \(Q_{\rm diss}\), let
\begin{equation}\label{eq:bhp-heating-closure}
 Q_e=f_e(\beta_{\rm plasma},\sigma_B;p_h)Q_{\rm diss},\qquad
 Q_i=(1-f_e)Q_{\rm diss},\qquad 0\leq f_e\leq1.
\end{equation}
The plasma parameters and heating coefficient \(p_h\) belong to the
specified closure. In a local \(c=1\) convention with \(u^\mu u_\mu=-1\),
a local electron energy balance can be written as
\begin{equation}\label{eq:bhp-electron-balance}
 \begin{aligned}
 u^\mu\nabla_\mu\varepsilon_e
  +(\varepsilon_e+p_e)\nabla_\mu u^\mu
 &=Q_e+Q_{ie}-\Lambda_{\rm rad}
     -\nabla_\mu q_e^\mu-a_\mu q_e^\mu,\\
 a^\mu&=u^\nu\nabla_\nu u^\mu,\qquad u_\mu q_e^\mu=0.
 \end{aligned}
\end{equation}
The terms on the right describe heating, interspecies exchange, radiative
loss, and heat transport. Dissipative work of anisotropic stresses is
assumed allocated within \(Q_{\rm diss}\); if an electron anisotropic
stress is retained explicitly, its contribution
\(-\pi_e^{\mu\nu}\nabla_\mu u_\nu\) must be included without double
counting that work. This closure is not derived
from a stationary Hessian by naming its eigenvalues. A proposed scalar
or stochastic correction must derive its contribution to the stress,
heating, or transport and bound the remaining closure uncertainty.

For a linearized mode operator \(\mathcal A(p_h)\) with a simple complex
eigenvalue \(z\), right eigenvector \(v\), and left eigenvector \(w\),
the ordinary perturbation formula is
\begin{equation}\label{eq:bhp-mode-sensitivity}
 \frac{\dd z}{\dd p_h}
 =\frac{w^*\mathcal A'(p_h)v}{w^*v},\qquad
 \nu_{\rm mode}=\frac{|\operatorname{Im}z|}{2\pi}
\end{equation}
when \(\mathcal A\) generates first-order physical-time evolution.
The sign of the frequency change is not determined without
\(\mathcal A'\), the mode identification, and its background. Damping
changes and mode crossings also matter. There is therefore no universal
prediction that a regularized configuration has a longer
quasi-periodic-oscillation period.

Its damping time is a separate observable. For \(\operatorname{Re}z<0\),
the unforced linear amplitude decay time and its parameter derivative are
\begin{equation}\label{eq:bhp-damping-lifetime}
 \tau_{\rm damp}=-\frac{1}{\operatorname{Re}z},\qquad
 \frac{\dd\tau_{\rm damp}}{\dd p_h}
 =\frac{\operatorname{Re}(\dd z/\dd p_h)}
       {(\operatorname{Re}z)^2}.
\end{equation}
The derivative also has no fixed sign without a matched mode operator.
A decrease of an auxiliary synthetic subgrid dissipation coefficient
therefore does not prove that a physical QPO or an accretion stripe
persists longer. Observed lifetimes further depend on forcing, advection,
nonlinear mode coupling, radiative response, and reconstruction; they
need not equal the unforced linear damping time.

The source-to-image map includes ray tracing and radiation. If \(g\) is
the frequency-shift factor on a ray, the invariant specific intensity
gives \(I_{\nu,\rm obs}=g^3I_{\nu,\rm em}(\nu_{\rm obs}/g)\) between
emission and observation once intervening transfer is accounted for.
Interferometric data then constrain visibilities of the received image,
\begin{equation}\label{eq:bhp-visibility-interface}
 \mathcal V(u,v)=\int I_{\nu,\rm obs}(\alpha,\beta)
       \e^{-2\pi i(u\alpha+v\beta)}\,\dd\alpha\,\dd\beta.
\end{equation}
Here \((u,v)\) are projected baselines in wavelength units and
\((\alpha,\beta)\) are angular coordinates, unrelated to the value
function and its derivatives. Multi-frequency fluxes, polarization,
closure quantities, and variability can help separate a heating change
from a geometric change, but only after their respective forward maps
and nuisance parameters are supplied.

\subsection{A finite recipe for an independent comparison}

Choose physical parameters \(p\), nuisance parameters \(\eta\), source
data, and a detector model before selecting the test statistic. Let
\(\mathcal C_{\rm cal}\) be the allowed parameter set inferred from
independent calibration observations and consistency requirements.
For a declared held-out observable, write the paired baseline difference
\begin{equation}\label{eq:bhp-paired-prediction}
 \Delta Q(p,\eta)=Q_{\rm branch}(p,\eta)-Q_{\rm GR}(\eta).
\end{equation}
The paired baseline uses matched source parameters and the declared
ordinary matter and detector model. Where the baseline has additional
uncertain parameters, include them in \(\eta\) and the calibration set.
Calibration must be informative enough that unconstrained changes of
these parameters cannot reproduce an arbitrary \(\Delta Q\).

\begin{proposition}[A conditional interval for a held-out residual]
\label{prop:bhp-heldout-interval}
Suppose \(\mathcal C_{\rm cal}\) is compact, \(\Delta Q\) and a
nonnegative deterministic remainder bound \(\delta_Q\) are continuous
there, and the true matched parameters belong to this set. If
\(\Delta Q_{\rm physical}\) differs from the declared forward prediction
by at most \(\delta_Q\), it belongs to
\begin{equation}\label{eq:bhp-heldout-enclosure}
 \mathcal I_{\rm pred}=
 \left[
 \min_{(p,\eta)\in\mathcal C_{\rm cal}}(\Delta Q-\delta_Q),\,
 \max_{(p,\eta)\in\mathcal C_{\rm cal}}(\Delta Q+\delta_Q)
 \right].
\end{equation}
A sign shared by all calibrated candidates is established only if this
interval excludes zero. If an independently constructed observational
interval is disjoint from it, at least one declared branch, calibration,
remainder, or measurement assumption fails.
\end{proposition}

\begin{proof}
Continuity on the compact set ensures that the extrema exist. The true
parameters give a value between them, including their stated remainder.
Disjoint enclosures cannot both contain the same physical residual.
If the calibration set and observational interval have respective
failure probabilities at most \(\alpha_{\rm cal}\) and
\(\alpha_{\rm obs}\), the union bound gives simultaneous coverage at
least \(1-\alpha_{\rm cal}-\alpha_{\rm obs}\), without an independence
assumption. The conclusion is conditional on the deterministic model-error
bound, not a guarantee supplied by statistical confidence alone.
\end{proof}

The remainder must include discretization, unresolved operators, matching,
source modeling, and instrumental effects relevant to the chosen
observable. Optimization error must also be bounded when enclosing the
extrema in \eqref{eq:bhp-heldout-enclosure}. A local information-rank
calculation can identify unobserved parameter directions, but cannot by
itself establish global identification or a microscopic selection rule.
If the calibration data include the proposed test statistic, it ceases
to be held out. A response added after inspecting that statistic needs
new independent data for its predictive check.

Table~\ref{tab:bhp-proposal-status} records the status of the six proposed
interfaces. None currently supplies an independently calibrated nonzero
black-hole prediction. The hazard bounds, compatibility result, conditional
metric estimate, and interval argument are proved mathematical statements;
the radiation, reflection, interior, and heating maps remain physical
completion tasks. Existing MICROSCOPE constraints can restrict a matched
long-range scalar charge combination, as explained in
Appendix~\ref{app:published-constraint-details}; carrying that restriction
into strong gravity additionally requires screening, running, and
environmental matching. It is not a direct measurement of the entries in
this table.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.17\textwidth}p{.24\textwidth}p{.29\textwidth}p{.22\textwidth}@{}}
\toprule
Proposal & Established scope & Required physical map & Independent check \\
\midrule
Finite horizon layer & Bounded hazard controls survival, not metric distance
& Position process, physical clock, metric and stopping-to-boundary rule
& Calibrated propagation or absorption response \\
Regular interior or bounce & Semiconcavity gives an upper Hessian bound only
& Lorentzian field equations, stress, extension and geodesics
& Curvature and causal consistency before external forecasts \\
Hessian jump as a shell & Rank at most one follows from a continuous gradient
& Metric map and gravitational junction conditions
& Matched stress and wave transmission \\
Modified Hawking spectrum & Reference flux already includes greybody factors
& Quantum state, wave operator, cutoff matching and detector response
& Held-out residual against the full reference flux \\
Delayed echoes & A specified cavity and inner reflection give delayed returns
& Inner reflectivity, location, perturbation operator and stability
& Independent waveform segment with trials and noise control \\
Accretion and QPO shifts & Frequency and image changes depend on the closure
& GRMHD or kinetic model, heating, radiation and instrument map
& Multi-band, polarization and timing residuals with shared calibration \\
\bottomrule
\end{tabular}
\caption{Conditional status of the black-hole proposals. The third column
contains necessary physical inputs, not conclusions already obtained from
a stopping policy or a configuration-space Hessian.}
\label{tab:bhp-proposal-status}
\end{table}

\section{Predicting an unused channel from independent calibration}
\label{app:independent-calibration-validation}

The fixed-response tests in Appendix~\ref{app:frozen-observation-tests}
can be made operational even when some microscopic parameters remain
unknown. The relevant condition is that those unknown directions do not
change the target. We give the finite linear calculation, a conditional
clock--force implementation, and a retrospective comparison using
published optical-clock summaries. The latter uses actual reported
measurements, but neither supplies a new experiment nor determines the
microscopic scalar coupling.

\subsection{A prediction criterion with a rank-deficient calibration}

Let $p\in\mathbb R^d$ denote centered physical parameter combinations
on a fixed linear response branch. Known offsets have been subtracted.
Let the calibration and validation summaries obey
\begin{equation}\label{eq:icv-linear-data}
 Y_c=Ap+e_c,\qquad Y_v=Bp+e_v.
\end{equation}
The matrices $A,B$ include the independently fixed sensitivity and
matching coefficients. Suppose $\ker A\subseteq\ker B$. For a
positive calibration covariance $C_c$, put
\begin{equation}\label{eq:icv-linear-predictor}
 \widetilde A=C_c^{-1/2}A,\qquad
 L=B\widetilde A^+C_c^{-1/2},\qquad \widehat Y_v=LY_c.
\end{equation}
Here $+$ denotes the Moore--Penrose inverse. Since
$\widetilde A^+\widetilde A$ projects onto the complement of
$\ker A$, the kernel condition gives $LA=B$. Thus
$\mathbb E\widehat Y_v=Bp$ for zero-mean errors, even if the full
parameter vector is unidentifiable. Among linear unbiased predictors
from $Y_c$, this choice minimizes the covariance in positive-semidefinite
order: after whitening, any other predictor differs by a matrix
annihilating $\widetilde A$, which is orthogonal to the minimum-norm
solution and adds a positive covariance term.

Assume now that $(e_c,e_v)$ is jointly Gaussian, with known covariances
$C_c,C_v,C_{cv}=\mathbb E[e_ce_v^T]$. The validation residual satisfies
\begin{equation}\label{eq:icv-residual-law}
 r=Y_v-LY_c,\qquad
 V=C_v+LC_cL^T-C_{cv}^TL^T-LC_{cv}.
\end{equation}
If $V\succ0$ and the target has $m$ components, then
\begin{equation}\label{eq:icv-chi-square}
 T=r^TV^{-1}r\sim\chi_m^2.
\end{equation}
Indeed $r=e_v-Le_c$ is a zero-mean Gaussian vector with covariance
$V$, so $V^{-1/2}r$ has $m$ independent standard-normal coordinates.
No physical parameter is fitted to $Y_v$; subtracting the calibration
parameter count from $m$ would give the wrong degrees of freedom here.
The distribution is over repetitions of both calibration and validation,
not a claim that calibration error vanishes after its value is observed.
If $V$ is singular, the corresponding statement uses its support and
rank, with zero residual required in every zero-variance direction.

The matrices and covariance in this theorem are fixed independently of
the validation data. Estimated covariances, selected frequencies,
nonlinear matching and data-dependent cuts require their own error
analysis. For deterministic calibration and validation discrepancies
$\delta_c,\delta_v$, the residual mean is
$b_r=\delta_v-L\delta_c$. A known bound on
$\|V^{-1/2}b_r\|$ must be retained; it cannot be absorbed into a central
chi-square distribution without justification.

If $\ker A\not\subseteq\ker B$, choose $n$ with $An=0$, $Bn\ne0$.
The parameter vectors $p+tn$ fit the same calibration while predicting
different targets. No reweighting of that calibration resolves the
ambiguity. Additional independent observables must constrain this
direction, or the prediction must be reported as a set of allowed values.

\subsection{A concrete conditional clock--force branch}

Suppose the scalar range $\lambda$, source mass and geometry, and all
dimensionless material and clock response ratios have been independently
matched. Suppose the remaining scalar responses are homogeneous in one
dimensionless coefficient $g$:
\begin{equation}\label{eq:icv-one-amplitude}
 \Delta D_{ij}=g\overline D_{ij},\qquad
 \Delta\beta_{AB}=g\overline\beta_{AB},\qquad
 \beta_S=g\overline\beta_S.
\end{equation}
This is an extra restriction on the matched parameter family. It follows
on some linearized common-weight branches with no additional scalar
couplings; it is not true for every package of the master framework.
For an unscreened point source and inward-positive differential force,
the leading predictions are
\begin{equation}\label{eq:icv-cross-sector-predictions}
 \begin{aligned}
 y_{ij;S}(r)&=A_y(r)g^2,\\
 A_y(r)&=-2\overline D_{ij}\overline\beta_S
               \frac{G_*m_S}{c_{\rm light}^2r}e^{-r/\lambda},\\
 \delta a_{AB;S}(r)&=A_a(r)g^2,\\
 A_a(r)&=2\overline\beta_{AB}\overline\beta_S
       \frac{G_*m_S}{r^2}(1+r/\lambda)e^{-r/\lambda}.
 \end{aligned}
\end{equation}
If $A_a(r_0)\ne0$, a calibration of the scalar differential force
$f_0$ at $r_0$ gives the unused clock-channel prediction
\begin{equation}\label{eq:icv-clock-from-force}
 \widehat y_{ij;S}(r)=\frac{A_y(r)}{A_a(r_0)}f_0.
\end{equation}
Both measurements use the same $g^2$, without a second coupling fit.
The retained theory error, instrument transfer and uncertainty in the
ratio must be included. A force bound gives a clock bound, not a
nonzero amplitude. If the material charges or scalar range are still
free, \eqref{eq:icv-clock-from-force} is not numerically determined.
In an unrestricted scalar effective theory the clock response can vary
independently; the conditional branch therefore excludes some effective
responses while remaining representable by that theory.

No available observation in this paper fixes every input in
\eqref{eq:icv-cross-sector-predictions}. The following published-data
calculation instead closes an identifiable one-parameter optical test.
It illustrates the calculation that a future cross-sector calibration
would require without calling optical data a measurement of a force.

\subsection{A retrospective optical-clock transfer using published data}

Let $s=\varphi/\mpl$, $d_\alpha=\partial_s\log\alpha$, and define
the physical secular drift
\begin{equation}\label{eq:icv-alpha-combination}
 z_\alpha=\frac{\dot\alpha}{\alpha}=d_\alpha\dot s.
\end{equation}
For the present comparison, assume this product is constant across the
two measurement periods, use the leading published optical sensitivity,
and neglect any additional nuclear, environmental or nonlinear response
beyond the stated measurement uncertainty. This is a slowly varying
homogeneous branch, not an analysis of oscillating scalar dark matter.
Optical calibration can identify $z_\alpha$ without identifying its two
factors. In particular, $d_\alpha\mapsto h d_\alpha$ and
$\dot s\mapsto\dot s/h$ leave the calibration unchanged for $h\ne0$.

Rosenband et al. reported the Al$^+$/Hg$^+$ clock comparison and the
constraint \cite{Rosenband2008}
\begin{equation}\label{eq:icv-rosenband-input}
 z_{\alpha,c}=(-16\pm23)\times10^{-18}\ {\rm yr}^{-1}.
\end{equation}
Their measurements were made in 2006--2007. We use only this estimate
to determine the central prediction and calibration uncertainty. Lange
et al. subsequently measured the Yb$^+$ ratio
$R=\nu_{E3}/\nu_{E2}$ during 2016--2020. Their optical ratio has the
published sensitivity $K_\alpha=-6.95$, and its reported fractional
drift is \cite{Lange2021}
\begin{equation}\label{eq:icv-lange-target}
 Y_v=\frac{\dot R}{R}=(-6.8\pm7.5)\times10^{-18}\ {\rm yr}^{-1}.
\end{equation}
This target uses their direct optical ratio, not a combined estimate
that incorporates the earlier Al$^+$/Hg$^+$ constraint. The numerical
values and sensitivity are given on page 011102-4 and in Table II of
their article. We use published summary estimates, without refitting
or reconstructing the original clock time series.

The prediction fixed by \eqref{eq:icv-rosenband-input} is therefore
\begin{equation}\label{eq:icv-numerical-prediction}
 \widehat Y_v=K_\alpha z_{\alpha,c}
       =(111.2\pm159.85)\times10^{-18}\ {\rm yr}^{-1}.
\end{equation}
Treat the quoted uncertainties as Gaussian standard uncertainties and
take cross-laboratory covariance to vanish for this nominal calculation.
Keeping the target out of the calibration gives
\begin{equation}\label{eq:icv-numerical-residual}
 \begin{aligned}
 r&=(-6.8-111.2)\times10^{-18}\ {\rm yr}^{-1},\\
 s_r&=\sqrt{159.85^2+7.5^2}\times10^{-18}\ {\rm yr}^{-1},\\
 r/s_r&=-0.73738,\qquad p_{\rm two\ sided}=0.46089.
 \end{aligned}
\end{equation}
The nominal 95\% prediction interval for the target observation is
\begin{equation}\label{eq:icv-numerical-interval}
 [-202.445,424.845]\times10^{-18}\ {\rm yr}^{-1}.
\end{equation}
It is broad because the calibration is much less precise than the later
measurement. The result is compatible with the transferred constant-drift
branch. It is also compatible with zero drift, for which the later
measurement is only $0.907$ standard uncertainties from zero.
The quoted $p$ value is not a probability that the mother theory is
correct and does not favor it over a zero-drift or effective-theory model.

These observations were already public when this comparison was designed.
The exercise is retrospective and uses a target excluded from the
parameter fit; it is not a preregistered blind forecast. It nevertheless
demonstrates a complete numerical transfer using real published inputs,
with no calibration adjustment after seeing the target. Independent
laboratories and separated measurement epochs avoid reusing the same
time series, but do not by themselves prove zero covariance of every
systematic contribution.

\subsection{Covariance, physical drift changes, and what remains unmeasured}

If the calibration prediction error and target error have correlation
$\rho_e\in[-1,1]$, the residual variance in the numerical units above is
\begin{equation}\label{eq:icv-correlation-sensitivity}
 s_r^2=159.85^2+7.5^2-2\rho_e(159.85)(7.5).
\end{equation}
Consequently the standardized absolute residual ranges from $0.7051$
to $0.7746$ as $\rho_e$ varies over its entire allowed interval, when
the marginal uncertainties are retained. The lack of a discrepancy is
not sensitive to this correlation choice. This check does not bound an
unknown bias or justify an arbitrary temporal change of the physical drift.

If the two epochs differ by an unknown $\delta z_\alpha$, the target
mean gains $K_\alpha\delta z_\alpha$. A separately justified bound
$|\delta z_\alpha|\leq\epsilon_{\rm evo}$ broadens the interval by
$|K_\alpha|\epsilon_{\rm evo}$ on each side. Without such a bound or
the constant-drift premise, calibration of the earlier epoch does not
predict the later one. Similarly, uncertainty in the optical sensitivity
must be propagated if it matters at the desired precision; the present
calculation follows the fixed sensitivity used for the published leading
interpretation.

Neither $d_\alpha$ nor $\dot s$ separately, the scalar mass, a source
charge, a composite fifth-force charge, or $\kappa$ is determined by
\eqref{eq:icv-rosenband-input}. Thus this calculation closes an optical
observable transfer, not the gravity--matter calibration problem.
Even on the homogeneous response branch
\eqref{eq:icv-one-amplitude}, suppose $d_\alpha=g\overline d_\alpha$
and the admissible background velocities have not been fixed by other
data. Then the local parameter transformation
\begin{equation}\label{eq:icv-optical-force-degeneracy}
 g\mapsto h g,\qquad \dot s\mapsto\dot s/h,\qquad h>0,
\end{equation}
leaves $z_\alpha$ unchanged but multiplies the source-driven force in
\eqref{eq:icv-cross-sector-predictions} by $h^2$, with the matched
response ratios and range fixed. This counterfamily applies wherever
those coupling and background choices remain admissible; it is removed
only by a further background or coupling determination. It explains
algebraically why a precise optical drift estimate alone cannot fix the
fifth-force amplitude, even when relative couplings have been locked.
To predict gravity--matter observables, the response ratios in
\eqref{eq:icv-one-amplitude}, the field range, source geometry and
environmental response must first be fixed by the matched mother branch
or by measurements independent of the target force and clock comparison.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{constraint_and_clock_transfer.pdf}
\caption{A conditional restriction and a retrospective data transfer.
Left: illustrative dimensionless coefficients; the common-weight line
is a proper subset of independently variable effective couplings.
Right: the Yb$^+$ ratio drift predicted using the 2008 calibration alone
and the independent 2021 published target. Bars show one standard
uncertainty, not the wider future-observation interval. The coefficient
diagram is schematic; the right-hand values are published measurement
summaries. Agreement is consistent with zero drift and does not
establish a unique microscopic explanation.}
\label{fig:icv-constraint-and-transfer}
\end{figure}

\section{Independent response tests after common-cost selection}
\label{app:cct-selected-tests}

The common-control construction supplies a finite example in which
optimization, relaxation and two observable channels depend on the same
parameters. This appendix turns that example into a calibration and
prediction experiment. It also states how approximate control and
parameter selection affect an observational interval. All new numerical
samples in this appendix are synthetic; the published optical-clock
comparison of Appendix~\ref{app:independent-calibration-validation}
remains a separate, retrospective use of actual measurements.

\subsection{A fixed response family and its independent alternatives}

Use the selected quadratic branch of Paper III:
\begin{equation}\label{eq:cct-family}
 dX=-MKX\,dt+Mf\,dt+\sqrt{2\theta M}\,dW,
 \qquad K=sH_0,\quad s=\sqrt{1+q}\geq1.
\end{equation}
Here $H_0,M,\theta$, the state coordinates, and the physical force map
$Mf$ are fixed before calibration. They cannot be inferred from the
single scalar experiment that follows. Write $h=H_0^{-1}$. The
stationary susceptibility and covariance are
\begin{equation}\label{eq:cct-susceptibility}
 \chi=K^{-1}=h/s,\qquad C=\theta h/s.
\end{equation}
Apply $f=(f_0,0)^T$, with known nonzero $f_0$. Measurement of the
stationary first-coordinate mean identifies
$c=\mathbb E X_1/f_0=\chi_{11}$. The target is the variance of the
second coordinate in an independently prepared unforced stationary
ensemble. It is fixed by
\begin{equation}\label{eq:cct-transfer-law}
 s=h_{11}/c,\qquad q=(h_{11}/c)^2-1,\qquad
 C_{22}=Bc,\qquad B=\theta h_{22}/h_{11}.
\end{equation}
No parameter is fitted to that target variance. The same $s$ also
predicts relaxation rates and lagged covariances, but testing several
targets requires their joint uncertainty, not separate unadjusted claims.

The relation is restrictive within the larger reversible quadratic class.
For example, replacing $\chi_{22}$ by $1.3\chi_{22}$ while retaining
$\chi_{11}$ and $\chi_{12}$ preserves positive definiteness in the
specified two-dimensional example. This alternative has exactly the
same calibration mean but a 30\% larger target variance. Its inverse
still defines a positive stiffness and a stable equilibrium diffusion.
Thus a failure of \eqref{eq:cct-transfer-law} can reject the common-weight
branch without rejecting every equilibrium stochastic model.
Conversely agreement cannot distinguish that branch from all alternatives
that happen to share the same observables.

\subsection{Finite-sample uncertainty without refitting the target}

Suppose the calibration comprises $n_c$ independent stationary Gaussian
samples $X^{(j)}$ at the fixed applied force. Independence here means
separately generated stationary draws or experimentally justified
independent records, not successive correlated frames from one path.
Let $\overline X_1$ and $S_1$ be the sample mean and sample standard
deviation. For positive $f_0$,
\begin{equation}\label{eq:cct-calibration-interval}
 \widehat c=\overline X_1/f_0,\qquad
 I_c=\left[\widehat c-\frac{t_{n_c-1,1-\alpha_c/2}S_1}{f_0\sqrt{n_c}},
           \widehat c+\frac{t_{n_c-1,1-\alpha_c/2}S_1}{f_0\sqrt{n_c}}\right]
\end{equation}
has exact marginal coverage $1-\alpha_c$ under the Gaussian model.
For negative $f_0$ use its absolute value in the half-width. Since
$B>0$, the prediction interval for the population target is $BI_c$.
This is an interval for $C_{22}$, not for a future noisy individual draw.

For $n_v$ independent unforced target samples $Y^{(j)}$, with zero
population mean specified by the model, put
$\widehat C_{22}=n_v^{-1}\sum_j(Y_2^{(j)})^2$. Then
\begin{equation}\label{eq:cct-target-interval}
 \frac{n_v\widehat C_{22}}{C_{22}}\sim\chi^2_{n_v},\qquad
 I_v=\left[
 \frac{n_v\widehat C_{22}}{\chi^2_{n_v,1-\alpha_v/2}},
 \frac{n_v\widehat C_{22}}{\chi^2_{n_v,\alpha_v/2}}\right].
\end{equation}
The degrees of freedom are $n_v$ because the mean is known; estimating
it from the same data changes this formula. By the union bound, $BI_c$
and $I_v$ simultaneously contain the same true $C_{22}$ with probability
at least $1-\alpha_c-\alpha_v$. Disjoint intervals therefore reject
at least one model or error premise at that conservative level. This
coverage statement does not require independence between the intervals,
although the present synthetic datasets are independent.

The physical branch also requires $0<c\leq h_{11}$. If an interval
lies entirely outside that range, it is incompatible with $q\geq0$.
An inadmissible point estimate must not be silently clipped while
retaining the original error law. Uncertain temperature, force calibration,
matrix entries or model discrepancy must be included before applying
these nominal intervals to an experiment.

\subsection{A reproducible independent-channel calculation}

Take the two-dimensional coefficients of Paper III,
$\theta=.6$, $q=.8$, $f_0=.8$, and $n_c=n_v=100000$.
The calibration and validation use independent random seeds 20261014
and 20261015. Each sample is drawn directly from the exact stationary
Gaussian distribution, so no time-discretization or temporal-correlation
correction is required. The calibration mean fixes $s$; the target
samples are generated independently and are never used in that fit.
The resulting values are
\begin{center}
\begin{tabular}{lc}
\hline
Quantity & Value\\
\hline
Calibrated $\chi_{11}$ & $.39379204$\\
Calibration standard error & $.00191423$\\
Inferred $s$ & $1.34123842$\\
Inferred $q$ & $.79892049$\\
Predicted $C_{22}$ & $.31503363$\\
Prediction standard error & $.00153138$\\
Independent target second moment & $.31679989$\\
Target standard error & $.00141677$\\
Population $C_{22}$ & $.31493915$\\
\hline
\end{tabular}
\end{center}
The combined asymptotic standardized residual is $.84663$. With
$\alpha_c=\alpha_v=.025$, the two population intervals are
\begin{equation}\label{eq:cct-numerical-intervals}
 BI_c=[.31160113,.31846613],\qquad
 I_v=[.31364752,.31999893].
\end{equation}
They overlap and both contain the population value. The unrestricted
alternative with the same exact calibration susceptibility has
$C_{22}=.40942090$, outside both intervals. These are numerical tests
of a declared model restriction. They do not demonstrate an observed
relation between gravity and a laboratory fluid.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{cross_channel_prediction.pdf}
\caption{Independent prediction within the selected quadratic family.
Left: the common-weight branch relates a static response in channel one
to a fluctuation in channel two; a stable alternative shares the
calibration but violates the target relation. Right: calibration-only
prediction and independently generated synthetic target, with one-standard-
error bars. Exact population intervals are given in the text.}
\label{fig:cct-independent-response}
\end{figure}

\subsection{From an approximate control value to a prediction error}

A numerical policy changes a reduced selection score unless it is exact.
Let $\mathcal I(\xi)$ be a normalized optimized score on a convex
parameter set $K$, and suppose it has an $\alpha$-strongly convex
minimum at $\xi_*$. Let $\widetilde{\mathcal I}$ be an approximation
with a uniform error at most $\epsilon_I$, and let $\widehat\xi$
be its exact minimizer on the same set. Then
\begin{equation}\label{eq:cct-parameter-bound}
 \|\widehat\xi-\xi_*\|\leq2\sqrt{\epsilon_I/\alpha}.
\end{equation}
Indeed minimization and the two value-error bounds give
$\mathcal I(\widehat\xi)\leq\mathcal I(\xi_*)+2\epsilon_I$.
Strong convexity and the constrained first-order inequality at $\xi_*$
give the lower bound
$\mathcal I(\widehat\xi)\geq\mathcal I(\xi_*)+
\alpha\|\widehat\xi-\xi_*\|^2/2$. Combining proves the result.
An additional optimization error $\epsilon_{\rm opt}$ replaces the
bound by $\sqrt{(4\epsilon_I+2\epsilon_{\rm opt})/\alpha}$.

If the target map $Q_{\rm obs}$ is $L_Q$-Lipschitz on this set and
matching contributes a uniform error $\epsilon_{\rm match}$, then
\begin{equation}\label{eq:cct-observation-bound}
 |Q_{\rm obs}(\widehat\xi)-Q_{\rm physical}(\xi_*)|
 \leq L_Q\sqrt{(4\epsilon_I+2\epsilon_{\rm opt})/\alpha}
                                      +\epsilon_{\rm match}.
\end{equation}
A uniform Bellman verification bound can supply $\epsilon_I$ for
an inner control problem. A residual evaluated only at finitely many
grid points cannot do so without an enclosure between the points.
Moreover, strong convexity is an additional property of the reduced
physical score; it is not supplied by a positive control penalty.
The freely variable quadratic weight discussed in Paper II has a
monotone score and does not provide an interior-selection example for
this theorem.

\subsection{Conditions for a physical cross-sector test}

To transfer this construction to gravity, particle response or turbulent
transport, the coordinates and force map must first be identified with
physical observables. The same independently fixed action coefficients,
mobility, reference law and time calibration must then generate both
the calibration and target responses. A separate fitted noise scale or
projection in the target sector would enlarge the family and can remove
the restriction. Quantum or threshold corrections enter the matching
error or the explicitly extended parameter set, not an unrecorded fit.

The exact finite example shows that three requirements can coexist:
one control problem selects coupled dynamics, a declared shared weight
restricts the allowable responses, and a measurement in one channel
predicts another without target refitting. It leaves open which such
package nature realizes. A physical test must measure the predicted
relation with its specified units and uncertainty and compare it with
identified alternatives. That requirement is distinct from proving an
unregulated Navier--Stokes limit or solving every mathematical problem
in the wider programme.

\section{Cosmological variation and independently identifiable symmetry tests}
\label{app:ics-identifiable-tests}

A common stochastic structure can restrict observables only after its
physical units, source coupling and measurement map are fixed. This
appendix connects the symmetry balances to a concrete inference
criterion and revisits two important gravitational identifications:
vacuum-energy shifts and black-hole stopping models. The calculations
separate mathematical obstructions from measurements that could resolve
an otherwise undetermined coefficient.

\subsection{A Gibbs normalization does not remove gravitational vacuum energy}

At fixed background geometry, replacing $E$ by $E+C$ multiplies its
partition function by $e^{-C/\theta}$ and leaves the normalized Gibbs
law unchanged. In a gravitational action, however, a constant energy
density has the metric-dependent contribution
\begin{equation}\label{eq:ics-vacuum-action}
 S_{\rm vac}=-\rho_{\rm vac}\int\sqrt{-g}\,d^4x.
\end{equation}
Use $\delta\sqrt{-g}=-\sqrt{-g}g_{\mu\nu}\delta g^{\mu\nu}/2$
and $T_{\mu\nu}=-2(\delta S/\delta g^{\mu\nu})/\sqrt{-g}$.
It follows that
\begin{equation}\label{eq:ics-vacuum-stress}
 T^{\rm vac}_{\mu\nu}=-\rho_{\rm vac}g_{\mu\nu},\qquad
 \Lambda_{\rm eff}=\Lambda_{\rm bare}+8\pi G\rho_{\rm vac}
 \quad(c=1).
\end{equation}
The shift is constant with respect to matter configurations at a fixed
metric, but not constant with respect to the metric volume. An argument
based only on normalized matter probabilities therefore cannot fix
$\Lambda_{\rm eff}$. Loop corrections to the vacuum stress require a
specified renormalization condition or a dynamical cancellation mechanism;
the normalization observation proves neither radiative stability nor
the measured value.

For a homogeneous canonical scalar in a flat FLRW background, the
standard conditional equations in $c=1$ units are
\begin{equation}\label{eq:ics-background}
\begin{aligned}
 3H^2&=8\pi G(\rho_m+\tfrac12\dot\phi^2+V(\phi))
                                                +\Lambda_{\rm bare},\\
 \ddot\phi+3H\dot\phi+V'(\phi)&=0.
\end{aligned}
\end{equation}
They require an assigned potential and initial data. Their linear
perturbations depend on $V''$, metric constraints and matter coupling.
Matching a background expansion alone does not establish matching
growth, lensing or gravitational-wave propagation. A stochastic
extension additionally specifies its covariant stress, conserved total
energy exchange and physical noise correlations before those observables
can be compared.

\subsection{Horizon, stopping boundary and curvature are different objects}

For a Schwarzschild mass $M$, the invariant curvature is
\begin{equation}\label{eq:ics-kretschmann}
 K=\frac{48G^2M^2}{c^4r^6},\qquad
 K(2GM/c^2)=\frac{3c^8}{4G^4M^4}.
\end{equation}
The horizon has finite curvature for nonzero $M$; the central singularity
is a different limit. A bounded killing rate $\lambda\leq\lambda_*$
has survival probability
\begin{equation}\label{eq:ics-survival}
 \exp\left(-\int_0^t\lambda_sds\right)\geq e^{-\lambda_*t}>0
\end{equation}
along every live path up to a finite time. It therefore cannot by itself
make survival to every finite-time singular trajectory impossible.
Such a conclusion would require a state barrier, a changed geometry,
an inaccessible boundary, or an infinite accumulated hazard.

A semiconcavity estimate is an upper Hessian bound. For example
$F(x)=-|x|^{3/2}$ is concave and $C^1$, while
$F''(x)=-3/(4\sqrt{|x|})$ diverges below at zero.
Even a two-sided bound on the Hessian of a value function would not
bound a spacetime curvature tensor without a regular map from that
function to a nondegenerate metric and its derivatives. A rank-one
interface jump is a local matching fact, not by itself a wave reflection
coefficient. Echoes need a hyperbolic propagation problem, boundary
conditions, source excitation and a detector response. Those requirements
also apply to any proposed nonthermal Hawking correction or accretion
time-scale modification.

\subsection{An observable symmetry balance with independent calibration}

Suppose a physically identified charge has a scalar stationary linear
calibration model
\begin{equation}\label{eq:ics-calibration-ou}
 dQ=-\gamma Qdt+\sqrt{2D_Q}\,dW,
 \qquad C_Q(t)=\frac{D_Q}{\gamma}e^{-\gamma|t|}.
\end{equation}
Here $\gamma$ and $D_Q$ have independent calibration meanings, and this
is a known OU model, not a new universal law. It predicts both variance
and relaxation. A new proposed symmetry-breaking correction must specify
how it changes these coefficients or the functional form while holding
the calibrated data fixed. Its compensated charge
$Q_t-Q_0+\int_0^t\gamma Q_sds$ has variance $2D_Qt$.
Comparing all three quantities tests one model with more observables
than freely fitted coefficients.

More generally let calibration data $z$ determine parameters $\vartheta$
and let target observations $y$ have prediction $h(\vartheta)$.
For independent calibration and target noise, first-order propagation
gives
\begin{equation}\label{eq:ics-error-budget}
 C_{\rm residual}=C_y+J_hC_\vartheta J_h^T+C_{\rm discrepancy}.
\end{equation}
Here $C_{\rm discrepancy}$ is an explicitly modeled random discrepancy.
Known bounded biases must instead be propagated as bounds or included
as nuisance parameters; they are not Gaussian noise by declaration.
Shared calibration noise adds cross-covariance terms. A nonlinear model
requires interval or simulation-based propagation when linearization
is not accurate.

\subsection{Can nuisance changes reproduce the proposed signal?}

Whiten a local target model by a known positive covariance $C$:
$\widetilde y=C^{-1/2}(y-h_0)$,
$A=C^{-1/2}J$, $d=C^{-1/2}s$. Here $J$ contains independently allowed
nuisance derivatives and $s$ is the proposed signal shape. Let
$P_A=AA^+$ be the orthogonal projector onto their column space.
Profiling unrestricted linear nuisance shifts gives
\begin{equation}\label{eq:ics-profile-information}
 d_\perp=(I-P_A)d,\qquad
 I_\lambda=|d_\perp|^2,\qquad
 \widehat\lambda=
 \frac{d_\perp^T\widetilde y}{|d_\perp|^2}.
\end{equation}
The estimator formula applies when $I_\lambda>0$; its variance is
$I_\lambda^{-1}$ for the stated unit-covariance Gaussian model.
To prove the profiling result, decompose both data and signal into
orthogonal components in $\operatorname{col}A$ and its complement.
The nuisance fit removes the former. Minimizing the remaining squared
norm in $\lambda$ yields the formula. If $I_\lambda=0$, the target
alone cannot distinguish the signal from nuisance changes. Independent
priors or calibration constraints may restore identifiability, but
must be included explicitly.

The corresponding Gaussian information gain relative to zero signal,
after optimal nuisance compensation, is
\begin{equation}\label{eq:ics-kl-separation}
 D_{\rm KL}^{\rm profiled}=\tfrac12\lambda^2|d_\perp|^2.
\end{equation}
This comparison is against a specified family with specified uncertainty,
not every conceivable effective field theory. A stochastic effective
theory can include memory, nonlinear response and noise; those features
alone are not exclusive to the present programme.

\begin{figure}[htbp]
\centering
\includegraphics[width=.90\linewidth]{revision25_identifiability.pdf}
\caption{Synthetic identifiability calculation. The nuisance space
contains an offset and a linear trend. A quadratic signal has a nonzero
orthogonal component; a linear signal does not. All sensitivities and
noise levels are declared inputs. This calculation illustrates a test
design and reports no experimental detection.}
\label{fig:ics-identifiability}
\end{figure}

\subsection{Requirements for an independent physical test}

For one selected experiment, fix the source, observable map, units,
parameter-calibration dataset, nuisance model, selection cuts and
comparison statistic before evaluating the target data. Record time and
space correlations, finite-resolution error, environmental effects and
instrument response. A published bound reused to set a coupling is a
calibration input; it cannot also serve as an independent discovery
test of that coupling. The synthetic examples provide known-truth
validation of formulas and software. A real target dataset with this
complete physical dictionary is still required for empirical support
of a new cross-sector relation.

\section{Independent joint predictions with conservation and error bounds}
\label{app:ijp-joint-predictions}

A common coefficient structure becomes physically restrictive when
calibration in one set of channels fixes a joint response in another.
Testing each target separately loses the information carried by shared
errors and can overstate the evidence after selecting favorable
channels. This appendix develops a finite joint test with no coefficient
fitted to the target observations. It extends the single-target examples
by retaining calibration covariance, conservation constraints and bounded
deterministic error in one calculation.

\subsection{Prediction on a calibration fiber}

Let $c\in\R^p$ collect coefficients whose physical normalization,
matching scale and source definition have already been specified.
Within a declared linear response regime, write the independent
calibration and target measurements as
\begin{equation}\label{eq:ijp-measurement-model}
 y=Ac+\epsilon_c,\qquad z=Tc+b+\epsilon_v.
\end{equation}
The matrices $A\in\R^{m\times p}$ and $T\in\R^{k\times p}$
are fixed before the target is examined. The term $b$ represents a
deterministic target discrepancy, including any error propagated from
the calibration mean. For the exact Gaussian test assume independent
centered Gaussian errors with known positive definite covariances
$C_c$ and $C_v$. These covariances are properties of the declared
measurement design, not estimates extracted from the same residual to
which the test will be applied.

Different coefficients can share the same calibration mean. Their
difference belongs to $\ker A$. A unique target mean nevertheless
exists if and only if
\begin{equation}\label{eq:ijp-target-fiber}
 \ker A\subseteq\ker T.
\end{equation}
This condition follows directly by applying $T$ to $c_1-c_2$ when
$Ac_1=Ac_2$. It allows unidentifiable microscopic coefficients while
requiring the desired physical observables to be identified. If the
condition fails, adding a smaller statistical error bar cannot recover a
unique prediction; the corresponding coefficient direction or its target
image requires additional physical information.

Set $F=A^TC_c^{-1}A$ and let $F^+$ denote its Moore--Penrose
inverse. Under \eqref{eq:ijp-target-fiber}, define
\begin{equation}\label{eq:ijp-prediction-operator}
 D=TF^+A^TC_c^{-1},\qquad \widehat z=Dy.
\end{equation}
Since $\ker F=\ker A$, the matrix $F^+F$ is the orthogonal
projector onto $(\ker A)^\perp$. Therefore
\begin{equation}\label{eq:ijp-unbiasedness}
 DA=TF^+F=T,\qquad
 DC_cD^T=TF^+T^T.
\end{equation}
Thus the predicted target is unbiased without choosing an arbitrary
value of an invisible coefficient. The covariance identity follows from
$F^+FF^+=F^+$. It also proves that small eigenvalues of the
calibration information matrix amplify uncertainty in target directions
that depend on them. Algebraic identifiability and useful precision are
different requirements.

For completeness, $D$ has minimum prediction covariance among linear
unbiased operators. If $\widetilde D A=T$, put $E=\widetilde D-D$.
Then $EA=0$ and
$DC_cE^T=TF^+A^TE^T=0$. Hence
\begin{equation}\label{eq:ijp-minimum-covariance}
 \widetilde D C_c\widetilde D^T-DC_cD^T=EC_cE^T\succeq0.
\end{equation}
This is an efficiency statement within the specified linear observation
model, not a selection principle for the physical matrices $A$ and $T$.

\subsection{One joint statistic and its exact degrees of freedom}

The independent target residual is $r=z-Dy$. Under the common-response
model its mean and covariance are
\begin{equation}\label{eq:ijp-residual-covariance}
 \mathbb E r=b,\qquad
 \Sigma=C_v+DC_cD^T=C_v+TF^+T^T.
\end{equation}
Both measurement uncertainty and coefficient-calibration uncertainty
contribute. Ignoring the second term generally makes rejection too easy.
Whitening gives $\Sigma^{-1/2}r\sim N(\Sigma^{-1/2}b,I_k)$.
Consequently
\begin{equation}\label{eq:ijp-joint-statistic}
 Q=r^T\Sigma^{-1}r\sim\chi^2_k(\lambda),\qquad
 \lambda=b^T\Sigma^{-1}b.
\end{equation}
For $b=0$ this is a central $\chi^2_k$ law. Its degrees of freedom
are $k$, not $k-p$: the coefficients were determined using the
independent calibration, and no target directions have been fitted away.
The additional uncertainty from that calibration is already in
$\Sigma$. Subtracting $p$ a second time would use the wrong law.

If target coefficients are instead adjusted after observing $z$, one
obtains a different problem. For example, projection of a whitened
Gaussian residual onto the orthogonal complement of a fixed $r_0$-rank
linear nuisance design gives $k-r_0$ degrees of freedom. That procedure
tests a larger fitted family and cannot be described as the frozen
prediction in \eqref{eq:ijp-joint-statistic}.

An exact conservation constraint may make a measurement covariance
singular. In that case one must first check deterministic components
outside its support, then whiten only the supported subspace; its rank
replaces $k$. The positive definite $C_v$ used here describes noisy
instruments even when population response means obey a conservation
identity, so the full $k$ degrees of freedom remain appropriate.

The Gaussian assumption is also explicit. Estimating a covariance from
finite data, using overlapping time records or retaining nonlinear
response requires a correspondingly justified finite-sample or
asymptotic distribution. The present exact threshold must not be reused
without accounting for those changes.

\subsection{Uniform protection against bounded deterministic error}

Suppose physical approximation estimates imply
\begin{equation}\label{eq:ijp-bias-radius}
 b^T\Sigma^{-1}b\leq\beta_*^2.
\end{equation}
Let $q_{k,1-\alpha}(\beta_*^2)$ be the $1-\alpha$ quantile of
the noncentral $\chi^2_k$ law with noncentrality $\beta_*^2$.
Then the rule
\begin{equation}\label{eq:ijp-robust-test}
 Q>q_{k,1-\alpha}(\beta_*^2)
\end{equation}
has rejection probability at most $\alpha$ for every permitted
deterministic bias. This is a uniform statement over the declared error
ball; it does not give a probability distribution to the bias.

To prove it, write the noncentral distribution as the Poisson mixture
\begin{equation}\label{eq:ijp-poisson-mixture}
 \chi^2_k(\lambda)\ \stackrel{d}{=}\ \chi^2_{k+2J},
 \qquad J\sim\operatorname{Poisson}(\lambda/2).
\end{equation}
For $\lambda_2\geq\lambda_1$, couple the Poisson variables by
$J_2=J_1+J'$ with $J'\geq0$. A chi-square variable with additional
degrees of freedom is a sum of the original variable and independent
nonnegative squared Gaussians. This constructs stochastic monotonicity
in $\lambda$. Equation~\eqref{eq:ijp-bias-radius} then gives the
claimed uniform bound, attained on the boundary of a full bias ball.

The radius must be obtained before evaluating the target. For instance,
let calibration and target mean errors obey
$\|b_c\|\leq\varepsilon_c$ and
$\|b_v\|\leq\varepsilon_v$ in their declared units, and let a
numerical prediction error be bounded by $\varepsilon_n$.
The residual bias is $b_v-Db_c+b_n$, so the triangle inequality gives
\begin{equation}\label{eq:ijp-error-budget}
 \|\Sigma^{-1/2}b\|\leq
 \|\Sigma^{-1/2}\|_{\rm op}(\varepsilon_v+\varepsilon_n)
 +\|\Sigma^{-1/2}D\|_{\rm op}\varepsilon_c
 =:\beta_{\rm budget}.
\end{equation}
Choosing $\beta_*\geq\beta_{\rm budget}$ is sufficient for the
uniform rejection bound. The reverse inequality would not provide that
protection; a smaller radius requires a sharper independent error estimate.
If the components use different units, apply the bound after a declared
diagonal change to common dimensionless units, or use the corresponding
weighted norms directly. A change of observable units transforms
$r$ and $\Sigma$ together and leaves $Q$ invariant.

For a smooth nonlinear response $f(c)$, a local linear target matrix
also has a deterministic remainder. On a convex neighborhood where
$\|D^2f\|_{\rm op}\leq L$, Taylor's formula gives
$\|f(c)-f(c_0)-Df(c_0)(c-c_0)\|\leq L\|c-c_0\|^2/2$.
Using such a local test requires an independently justified parameter
neighborhood and an error budget for this remainder. Replacing the
nonlinear model by a tangent model without this control can create a
spurious rejection of the underlying framework.

\subsection{Conserved response and a genuine competing family}

A matter--field exchange must conserve total stress even when the
individual components exchange energy and momentum. With
\begin{equation}\label{eq:ijp-covariant-exchange}
 \nabla_\mu T_1^{\mu\nu}=Q^\nu,\qquad
 \nabla_\mu T_2^{\mu\nu}=-Q^\nu,
\end{equation}
the sum is conserved. This structure follows, in the matched covariant
branch, from the on-shell diffeomorphism identity discussed in
Appendix~\ref{app:frozen-observation-tests}. In a laboratory control
volume it also requires all boundary fluxes and applied work to be
included. A nonzero apparent imbalance after omitting a reservoir or
external power source is not a new force.

At linear order, the corresponding population response can obey
$LT=0$ for a fixed matrix $L$. Then $L\widehat z=0$ by
\eqref{eq:ijp-prediction-operator}. A meaningful alternative to the
common-coefficient restriction should obey the same independent physical
conservation law. It may have
\begin{equation}\label{eq:ijp-conserved-alternative}
 \mathbb E z=Tc+\delta,\qquad L\delta=0,
\end{equation}
while keeping the calibration mean $Ac$ unchanged. Its exact Gaussian
power under the unbiased threshold is
\begin{equation}\label{eq:ijp-test-power}
 \mathbb P_\delta\{Q>q_{k,1-\alpha}(0)\}
 =1-F_{\chi^2_k(\delta^T\Sigma^{-1}\delta)}
                  \bigl(q_{k,1-\alpha}(0)\bigr).
\end{equation}
This measures the ability to distinguish a common-response branch from
a stated larger family with independently variable target coefficients.
An effective field theory can realize either family if its matched
coefficients permit it. Agreement with the common branch restricts that
coefficient space; it is not a proof that every effective description is
incapable of reproducing the response.

\subsection{An independent four-channel synthetic experiment}

The following dimensionless experiment isolates the joint prediction
logic from instrument-specific physics. It is not an astronomical or
laboratory observation. Choose
\begin{equation}\label{eq:ijp-synthetic-design}
 A=\begin{pmatrix}1&0\\0&1\\1&1\end{pmatrix},\quad
 T=\begin{pmatrix}1&0\\0&1\\1&-1\\-1&1\end{pmatrix},\quad
 c=\begin{pmatrix}0.8\\-0.3\end{pmatrix}.
\end{equation}
Here $A$ has full column rank, and the population target is
$(0.8,-0.3,1.1,-1.1)^T$. Its last two channels represent opposite
signed exchange responses with $L=(0,0,1,1)$. The conservation law
$LT=0$ holds identically. The same identity holds for every predicted
target, independently of calibration noise.

Take
\begin{equation}\label{eq:ijp-synthetic-errors}
 C_c=\operatorname{diag}(0.08^2,0.10^2,0.12^2),\qquad
 (C_v)_{ij}=0.07^2(0.2)^{|i-j|},\quad 1\leq i,j\leq4.
\end{equation}
The second matrix is positive definite, being a positive multiple of a
finite stationary autoregressive covariance matrix with correlation
$0.2$. These are supplied measurement-error covariances, not fitted
physical noise amplitudes. Direct evaluation of
\eqref{eq:ijp-prediction-operator} gives
\begin{equation}\label{eq:ijp-synthetic-D}
 D=\begin{pmatrix}
 .79220779&-.20779221& .20779221\\
 -.32467532& .67532468& .32467532\\
 1.11688312&-.88311688&-.11688312\\
 -1.11688312& .88311688& .11688312
 \end{pmatrix}.
\end{equation}
The displayed entries are rounded; the calculations use full precision.
In particular, $DA=T$ holds to $2.23\times10^{-16}$ and the
last two rows sum exactly to zero in the stored calculation.

Generate 160000 independent repetitions of the calibration and target
experiment using separate streams with seeds 2026100911 and 2026100912.
Each repetition predicts $Dy$ using only its calibration vector. The
target is generated independently; no target value adjusts $A,T,c,D$
or either covariance. Under the null the exact 5\% threshold is
$\chi^2_{4,0.95}=9.48772904$. The empirical rejection fraction is
$0.049975$, with Monte Carlo standard error
$\sqrt{0.05(0.95)/160000}=0.00054486$.

For an alternative shift
$\delta=d(0,0,1,-1)^T$, total exchange remains conserved while
the common target relation changes. The results are
\begin{center}
\begin{tabular}{rrrr}
\toprule
$d$ & $\delta^T\Sigma^{-1}\delta$ & Exact power & Synthetic fraction\\
\midrule
0.00 & 0.000000 & 0.050000 & 0.049975\\
0.10 & 1.315471 & 0.125348 & 0.124019\\
0.20 & 5.261886 & 0.415842 & 0.413619\\
0.25 & 8.221697 & 0.618281 & 0.618056\\
0.30 & 11.839243 & 0.796356 & 0.796419\\
\bottomrule
\end{tabular}
\end{center}
The power need not be close to one at every nonzero shift. Its magnitude
is a consequence of the declared calibration and target precision. The
same simulated noise is used across the power curve, so the plotted
Monte Carlo errors are pointwise and correlated across shifts.

For a deterministic bias radius $\beta_*=0.5$, the uniform 5\%
threshold becomes $q_{4,0.95}(0.25)=10.07020586$. Applying a
boundary bias in the conserved direction gives rejection fraction
$0.0497125$. This checks the noncentral law at the boundary of the
assumed error ball. It does not estimate the physical size of a real
matching error; that size must come from the model and measurement
analysis.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.96\linewidth]{independent_joint_prediction.pdf}
 \caption{Independent synthetic calibration and target measurements.
 Left: the joint statistic follows the four-degree-of-freedom law when
 target coefficients are frozen. Right: a conservation-preserving target
 shift is compared with the exact noncentral chi-square power. Error bars
 give pointwise 95\% Monte Carlo uncertainty, not physical measurement
 uncertainty. All four target channels are tested jointly.}
 \label{fig:ijp-independent-joint-test}
\end{figure}

\subsection{Translation to a physical observation}

The matrices in \eqref{eq:ijp-synthetic-design} specify a mathematical
experiment. A physical use requires a derivation of their entries. For
clock or cavity channels, these entries contain the matched derivatives
of dimensionless frequency ratios with respect to physical couplings,
including material and threshold contributions. For fluid channels they
contain the calibrated source map, temporal response and measured flux
convention. For an astronomical channel they additionally contain the
background solution, propagation and instrument response. These maps
must be fixed at the same parameter and unit conventions before one
sector can predict another.

An implementable observation protocol therefore fixes, in advance, the
calibration measurements, the source normalization, the matching scale,
the target vector, its covariance, all deterministic error bounds and the
rejection threshold. Calibration is then performed once. The target is
unblinded only after its prediction has been recorded. A changed target
window, selected frequency band or additional fitted material response
changes the test and requires its own error control. If several separate
tests are retained, their joint family or multiplicity adjustment must
also be specified before examining their outcomes.

The vacuum offset provides an exact limit to what this procedure can
infer. An additive matter energy constant cancels from a fixed-background
normalized Gibbs law, so calibration based only on that law is invariant
along the offset direction. Gravitational variation changes the target
through $\Lambda_{\rm eff}=\Lambda_{\rm bare}+8\pi G\rho_{\rm vac}$
in $c=1$ units. In the notation above, that direction lies in $\ker A$
but not in $\ker T$. Equation~\eqref{eq:ijp-target-fiber} fails.
No improvement in the precision of those same Gibbs observations can
uniquely determine the cosmological constant. A gravitational calibration
or a separately derived condition eliminating that direction is needed.

The shared architecture therefore has a specific observational burden:
the geometric, gauge, matter and transport projections must yield target
relations invariant over the remaining calibrated alternatives. The
finite calculation establishes how to test such a relation and how much
independent discrepancy it can resolve. It supplies neither an observed
cross-sector effect nor a unique value of an undetermined physical
coupling. A successful future comparison would support the particular
common-response branch and its independently specified interfaces; a
failure would identify a restriction or an error premise that needs to
be revised.

\section{Physical clocks, scalar limits and independently defined tests}
\label{app:pcl-physical-clocks}

The cosmological branch uses the Lorentzian action and matter clocks
specified in the main text. A stochastic relaxation time is an additional
quantity until its relation to those clocks has been fixed. This appendix
connects that distinction to scalar averaging, local force measurements
and finite statistical tests. Its purpose is to retain the useful
equilibrium and convergence ideas with the physical hypotheses needed
for each application.

\subsection{Oscillatory and slowly rolling limits have different balances}

For a canonical homogeneous scalar,
$\rho_\phi=\dot\phi^2/2+V$ and $p_\phi=\dot\phi^2/2-V$.
The uncoupled field equation implies
\begin{equation}\label{eq:pcl-scalar-virial-identity}
 \frac{d}{dt}(\phi\dot\phi)=\dot\phi^2-
                    \phi V'(\phi)-3H\phi\dot\phi.
\end{equation}
This identity shows which averaging assumption is required. On a window
$\Delta t$ containing many oscillations but satisfying
$H\Delta t\ll1$, with a slowly varying amplitude and controlled
endpoint term, its average gives
$\langle\dot\phi^2\rangle\simeq\langle\phi V'(\phi)\rangle$.
For $V=\lambda_n|\phi|^n$, $\lambda_n>0$ and $n>0$, whenever
the oscillatory solution and the stated virial averages exist, this yields
\begin{equation}\label{eq:pcl-averaged-equation-of-state}
 \langle\dot\phi^2\rangle\simeq n\langle V\rangle,
 \qquad \overline w\simeq\frac{n-2}{n+2},
 \qquad \overline\rho_\phi\propto
                    a^{-6n/(n+2)}.
\end{equation}
The final expression follows from the averaged continuity equation
while the assumptions remain valid. For $n=2$, kinetic and potential
energies have equal leading averages and $\overline w\simeq0$.
Instantaneous kinetic dominance $\dot\phi^2\gg V$ would instead give
$w\simeq1$, not a pressureless component. Fast oscillation refers to
frequency relative to $H$, not to that energy inequality. The controlled
quadratic averaging estimates and endpoint terms are given in the
existing averaging appendix, including
\eqref{eq:averaged-virial-start}--\eqref{eq:averaged-virial-finish}.

Slow roll uses the different conditions
$\dot\phi^2\ll V$, $V>0$, and
$|\ddot\phi|\ll3H|\dot\phi|$ on an expanding branch. These can
give $w\simeq-1$, but they require a sufficiently flat potential and
compatible initial data. Neither limit selects the scalar mass or
abundance. In particular, a value such as $10^{-22}$ eV is a possible
parameter choice for a specific ultralight branch, not a number fixed
by the general averaging argument. Perturbation pressure, production
history and observations remain separate constraints.

The scalar's uncoupled continuity law is not a separate conservation
law for every interacting sector. For a declared exchange,
\begin{equation}\label{eq:pcl-sector-continuity}
 \dot\rho_s+3H(\rho_s+p_s)=Q_s,
 \qquad \sum_s Q_s=0,
\end{equation}
only the total source cancels. The matched scalar and matter equations
must use the same $Q_s$. Treating all sectors as separately conserved
while retaining a nonzero scalar force would remove the required energy
exchange. The main text derives this exchange from its effective action.

\subsection{A common field with a constant and an oscillatory energy}
\label{subsec:cdm-common-field}

The fast-oscillation and slow-roll limits describe different balances
of the same homogeneous degree of freedom. There is, however, a
precise way to obtain a constant contribution and a matter-like
contribution without imposing both balances on that degree of freedom.
It requires an actual decomposition of its potential. In this
subsection use $c=\hbar=1$ and assume the uncoupled canonical branch
\begin{equation}\label{eq:cdm-potential}
 V(\phi)=V_0+\tfrac12m^2\phi^2,\qquad V_0\ge0,\quad m>0.
\end{equation}
The constant does not enter the scalar equation, but it does enter
the gravitational source. Define
\[
 E_{\rm osc}=\tfrac12\dot\phi^2+\tfrac12m^2\phi^2,\qquad
 p_{\rm osc}=\tfrac12\dot\phi^2-\tfrac12m^2\phi^2.
\]
Then $\rho_\phi=V_0+E_{\rm osc}$ and
$p_\phi=-V_0+p_{\rm osc}$ exactly.
The constant part has $p=-\rho$, while only the oscillatory part can
be approximated by pressureless matter. This is a conditional
realization of two background behaviours, not a prediction of their
observed abundances.

\begin{proposition}[Finite-window pressure and the matter-scaling remainder]
\label{prop:cdm-window}
Let $\phi$ solve
$\ddot\phi+3H\dot\phi+m^2\phi=0$ on $[t_0,t_1]$, with
$a>0$, $\dot a=Ha$, and $H$ continuously differentiable.
Put $\Delta t=t_1-t_0>0$ and let brackets denote the ordinary
time average over this interval. If
$E_{\rm osc}\le E_*$ and $|H|\le H_*$, then
\begin{equation}\label{eq:cdm-pressure-bound}
 |\langle p_{\rm osc}\rangle|
 \le\frac{E_{\rm osc}(t_0)+E_{\rm osc}(t_1)}
              {2m\Delta t}+\frac{3H_*E_*}{2m}.
\end{equation}
Moreover, with $q=\phi\dot\phi$,
\begin{equation}\label{eq:cdm-dust-identity}
 [a^3E_{\rm osc}]_{t_0}^{t_1}
 =-\tfrac32[a^3Hq]_{t_0}^{t_1}
      +\tfrac32\int_{t_0}^{t_1}a^3\dot Hq\,dt .
\end{equation}
In particular,
\begin{align}
 |[a^3E_{\rm osc}]_{t_0}^{t_1}|
 &\le\frac{3}{2m}\bigg\{
    a(t_1)^3|H(t_1)|E_{\rm osc}(t_1)
   +a(t_0)^3|H(t_0)|E_{\rm osc}(t_0)\notag\\
 &\hspace{32mm}
   +\int_{t_0}^{t_1}a^3|\dot H|E_{\rm osc}\,dt\bigg\}.
 \label{eq:cdm-dust-bound}
\end{align}
\end{proposition}
\begin{proof}
The scalar equation gives
$\dot E_{\rm osc}=-3H\dot\phi^2$ and
$\dot q=2p_{\rm osc}-3Hq$.
The inequality $2|m\phi\dot\phi|\le m^2\phi^2+\dot\phi^2$
implies $|q|\le E_{\rm osc}/m$.
Integrating the identity
$p_{\rm osc}=\dot q/2+3Hq/2$ and taking absolute values proves
\eqref{eq:cdm-pressure-bound}.
Also
$\frac{d}{dt}(a^3E_{\rm osc})=-3a^3Hp_{\rm osc}$.
Substitute the formula for $p_{\rm osc}$ and integrate the $\dot q$
term by parts. Since
$(a^3H)'=a^3(3H^2+\dot H)$, the two integrals containing
$H^2q$ cancel. The remaining terms give
\eqref{eq:cdm-dust-identity}. Apply $|q|\le E_{\rm osc}/m$ once
more to obtain \eqref{eq:cdm-dust-bound}.
\end{proof}

For an expanding branch, $E_{\rm osc}$ is nonincreasing, so one may
take $E_*=E_{\rm osc}(t_0)$. The bound displays two distinct errors:
finite-window endpoints, of relative order $1/(m\Delta t)$, and
Hubble damping, of relative order $H_*/m$ when the average energy is
comparable to $E_*$. The dust-scaling remainder additionally controls
variation of $H$; it cannot be discarded solely because $H/m$ is small
at one instant. The averaged equation-of-state ratio is exactly
\begin{equation}\label{eq:cdm-effective-w}
 \frac{\langle p_\phi\rangle}{\langle\rho_\phi\rangle}
 =-\frac{V_0}{V_0+\langle E_{\rm osc}\rangle}
   +\frac{\langle p_{\rm osc}\rangle}
          {V_0+\langle E_{\rm osc}\rangle},
\end{equation}
when the denominator is positive. This is a ratio of averaged
stress-energy components, not an assertion about the average of
the instantaneous ratio $p_\phi/\rho_\phi$.

For a constant prescribed $H_0$ and $m>3H_0/2$, a useful exact
comparison is
\[
 \phi(t)=e^{-3H_0t/2}
  \left\{\phi_0\cos(\omega t)
       +\frac{v_0+3H_0\phi_0/2}{\omega}\sin(\omega t)\right\},
 \qquad \omega^2=m^2-\frac94H_0^2 .
\]
The dimensionless synthetic example $H_0=0.03$, $m=3$,
$\phi_0=0.2$, $v_0=0$ tests the pressure and energy identities against
a separately integrated scalar equation. The background is prescribed
for this test; it is not a self-consistent Friedmann solution with a
nonzero oscillatory energy. Figure~\ref{fig:cdm-comparison} compares
the exact and integrated trajectories and the matter-scaling error.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{clock_dark_sector_matching_20261023.pdf}
\caption{Synthetic prescribed-background scalar check. Left: the exact
damped oscillator and independent integration. Right: the discrepancy
of $a^3E_{\rm osc}$ from its initial value and the rigorous endpoint
allowance for this constant-$H$ example. This checks the scalar
identities; the expansion history is supplied rather than inferred
from cosmological observations.}
\label{fig:cdm-comparison}
\end{figure}

To make a dark-sector claim, the same $m,V_0$ and initial scalar
energy must also satisfy the Friedmann equations, abundance history,
perturbation growth, effective sound-speed and matter-coupling tests.
The constant $V_0$ remains a gravitationally relevant parameter.
Adding it to the potential does not explain the small observed
vacuum energy or its radiative stability. If an interaction source
$Q_\phi$ is retained, $\dot E_{\rm osc}$ acquires that source and
the preceding uncoupled identities must be modified accordingly.
An energy decomposition is therefore more specific than merely
calling different regimes dark matter and dark energy, but it is
not an automatic identification with the observed dark components.

\subsection{Three time notions in the same physical description}
\label{subsec:cdm-times}

The preceding $t$ is the proper time of comoving observers in the
homogeneous metric. It is not identified with a stochastic sampler's
time $s$ by notation. For a positive clock factor $c_{\rm clk}(X_s)$,
write $dt=c_{\rm clk}(X_s)\,ds$. Under the regular time-change
hypotheses, the generator is
$L_t=c_{\rm clk}^{-1}L_s$. If $\pi_s$ is invariant and
$0<\pi_s(c_{\rm clk})<\infty$, the time-changed invariant law is
$\pi_t=c_{\rm clk}\pi_s/\pi_s(c_{\rm clk})$, subject to the
nonexplosion and domain conditions of the clock construction.
The symbol $c_{\rm clk}$ is distinct from the cosmological scale
factor $a(t)$ and from the speed of light.

For a timelike worldline with signature $(-+++)$, physical proper
time obeys $d\tau^2=-g_{\mu\nu}dx^\mu dx^\nu/c^2$.
A coordinate lapse relates this proper time to a chosen foliation;
an operational clock also has a material transition frequency.
Consequently geometric redshift, scalar sensitivity of the clock,
and an auxiliary stochastic time conversion must be specified
separately in a comparison of measured frequencies.

Finally, a direction of statistical relaxation is not a construction
of the time coordinate. Relative-entropy contraction can provide a
monotone quantity along a specified Markov evolution, including
stationary microscopic motion. It neither says that every microscopic
trajectory stops at equilibrium nor derives spacetime from the
existence of a monotone functional. A claim about the origin of
spacetime would additionally require the construction and physical
selection of the Lorentzian metric and the clock observables.

\subsection{Forces and clock frequencies require physical observables}

Let a point particle of species $A$ have the Einstein-frame action
$S_A=-\int m_A(\phi)\,ds$, with signature $(-+++)$ and $c=1$.
Variation of its worldline gives
\begin{equation}\label{eq:pcl-scalar-particle-force}
 u^\mu\nabla_\mu u^\nu
 =-\bigl(g^{\nu\mu}+u^\nu u^\mu\bigr)
                    \nabla_\mu\log m_A(\phi).
\end{equation}
One can check the projection by contracting with $u_\nu$:
the right-hand side is orthogonal to $u$, as required by
$u^\nu u_\nu=-1$. In a quasistatic nonrelativistic limit the scalar
acceleration is
\begin{equation}\label{eq:pcl-fifth-force-normalization}
 \mathbf a_{\phi,A}=-\frac{\alpha_A}{\mpl}\nabla\phi,
 \qquad \alpha_A=\mpl\,\partial_\phi\log m_A.
\end{equation}
The force is $m_A\mathbf a_{\phi,A}$ in that approximation.
Its value cannot be specified by writing a symbol $\beta\nabla\phi$
without defining the scalar normalization, mass response and whether the
quantity denotes force or acceleration. Composition dependence of
$\alpha_A$ produces differential acceleration; universal coupling is an
additional condition, not a consequence of introducing a scalar.
The matched material derivatives and force tests in the preceding
appendices retain this distinction.

A static gravitational metric likewise affects a comparison of clocks,
not a single coordinate-independent local transition frequency by itself.
For $ds^2=-N(x)^2dt^2+\cdots$, a stationary observer has
$d\tau=N(x)dt$. A freely propagating photon has conserved Killing
frequency $\omega_K$, so its local measured frequency is
$\omega_{\rm loc}(x)=\omega_K/N(x)$. If an atom at $x_A$ emits
at its proper transition frequency $\omega_A$, reception at $x_B$
gives the comparison
\begin{equation}\label{eq:pcl-clock-ratio}
 \frac{\omega_{\rm rec,B}}{\omega_B}
 =\frac{N(x_A)}{N(x_B)}\frac{\omega_A}{\omega_B}.
\end{equation}
The two factors have distinct meanings: metric redshift and local
material or fundamental-constant response. A coordinate frequency of
an oscillator is $N\omega_{\rm proper}$, whereas a photon of fixed
$\omega_K$ has local frequency $\omega_K/N$. Thus the isolated
statement $\nu\propto\sqrt{-g_{00}}$ is ambiguous without the
emitter, receiver and time convention. For time-dependent geometries
there need not be a conserved Killing frequency; the propagation
problem must then be solved instead.

\subsection{A change of stochastic clock rescales rates}

Let $s$ denote model time and let independently measured physical time
be $t=c\,s$, $c>0$. If
$dX_s=b(X_s)ds+\Sigma(X_s)dW_s$, then
$Y_t=X_{t/c}$ satisfies
\begin{equation}\label{eq:pcl-time-rescaling}
 dY_t=\frac1c b(Y_t)dt+
              \frac1{\sqrt c}\Sigma(Y_t)d\widetilde W_t,
 \qquad L_{\rm phys}=\frac1cL_{\rm model}.
\end{equation}
Here $\widetilde W_t=\sqrt c\,W_{t/c}$ is standard Brownian motion.
The invariant law is unchanged. Every relaxation rate and a stationary
path-space relative-entropy rate are divided by $c$, while a relaxation
time is multiplied by $c$. For the entropy rate this follows directly
by dividing the same finite-path relative entropy by $t=cs$ before
taking the stationary long-time limit.

Consequently an invariant Gibbs density alone cannot determine $c$.
If a physical oscillatory probe has independently known frequency
$\Omega_{\rm phys}$ and the recorded model phase is
$\Omega_{\rm model}s$, then
\begin{equation}\label{eq:pcl-independent-clock}
 c=\frac{\Omega_{\rm model}}{\Omega_{\rm phys}}.
\end{equation}
This is a calibration using an external time standard. It is distinct
from choosing $c$ to force agreement with the entropy-production rate
that is subsequently reported as a prediction. If the same output
determines $c$, it is a calibration channel and an independent channel
is needed for validation.

At regulator $(a,N)$, write the generator, physical projection and
clock as $L_{a,N}$, $\Pi_{a,N}$ and $c_{a,N}$. Comparing models uses
the physical-time action $c_{a,N}^{-1}L_{a,N}(F\circ\Pi_{a,N})$
on the same observed test functions $F$. This action need not close as
a generator depending only on the projected state. A universal value
$c_{a,N}=c$ is a testable additional
hypothesis; it is not implied by the existence of separate invariant
laws. Numerical step size is another variable. Refining an integrator
at a fixed regulator estimates its truncation error but cannot by itself
prove invariance across physical regulators.

For an independent diffusion clock, the one-dimensional Einstein
relation is $D_{\rm phys}=\mu_{\rm phys}\theta$ and
$\mathbb E[(X_t-X_0)^2]=2D_{\rm phys}t$ in the free constant-mobility
case. The expression $2\theta t$ has already fixed mobility to one in
chosen units. In an overdamped high-barrier experiment
\begin{equation}\label{eq:pcl-kramers-units}
 dX=-\mu U'(X)dt+\sqrt{2\mu\theta}\,dW,
 \qquad
 \tau_{\rm esc}\simeq
 \frac{2\pi}{\mu\sqrt{U''(x_m)|U''(x_b)|}}
                 e^{[U(x_b)-U(x_m)]/\theta}.
\end{equation}
This is the leading Kramers approximation for transition from a locally
equilibrated metastable well minimum $x_m$ through a nondegenerate barrier
$x_b$ into the other basin in the small-noise regime. First hitting of
the saddle itself is a different stopping convention and need not have
the same prefactor. The formula includes mobility; a different damping
regime has a different prefactor. Using the approximation as a clock
requires independently known potential, temperature and mobility,
together with its approximation error. Escape times predicted by the
same uncalibrated generator are not an external time standard.

\subsection{Relaxation and horizon claims require different hypotheses}

An ergodic regulated process with a normalizable invariant law and a
quantitative mixing estimate can converge in its stated stochastic time.
An expanding spacetime generally has a time-dependent geometry and
energy balance. A local bath or slowly varying background can justify
an approximate equilibrium model, but it does not turn the whole
cosmological evolution into a stationary diffusion. A bath coupling
also requires the corresponding stress exchange, rather than only an
added random force.

Nor does a bound on the control value or its Hessian identify a spacetime
curvature bound. The fixed-background Gibbs and Schwarzschild calculations
in Appendix~\ref{app:ics-identifiable-tests} show the missing steps:
an attractive energy can fail to normalize, the horizon can be regular
while the center is singular, and bounded killing does not make all
finite-time singular trajectories inaccessible. Any collapse-arrest
claim therefore requires an identified Lorentzian solution, its physical
clock, constraint preservation and curvature or geodesic estimates.
The stochastic stability theorem remains useful on its own stated
state space; it supplies no automatic replacement for those geometric
conditions.

\subsection{Finite data test formulas rather than assumed tolerances}

Suppose a forward and a conjugate reverse protocol obey
$p_F(s)=e^s p_R(-s)$ for a correctly defined dimensionless entropy
variable. Histogram bins of nonzero width do not satisfy an exact
bin-center formula. For a bin $B=[s_-,s_+]$ with nonzero reverse mass,
\begin{equation}\label{eq:pcl-bin-fluctuation-ratio}
 \frac{P_F(B)}{P_R(-B)}
 =\frac{\int_B e^s p_R(-s)ds}{\int_Bp_R(-s)ds},
 \qquad e^{s_-}\leq\frac{P_F(B)}{P_R(-B)}\leq e^{s_+}.
\end{equation}
Replacing this weighted mean by $e^{(s_-+s_+)/2}$ has a binning error.
Observed count ratios also need sampling uncertainty and treatment of
empty bins. A failure of an inappropriately binned ratio is not a
failure of the underlying path identity. The reverse protocol and all
boundary contributions must be specified before the distributional
identity is tested.

Likewise a charge satisfying $dQ=B\,dt+N\cdot dW$ does not generally
have differentiable sample paths. With independent trajectory records,
one estimates $\mathbb E[Q_{t+h}-Q_t]$ and compares it with
$\mathbb E\int_t^{t+h}B_sds$, including noise and discretization
uncertainty. A ratio $\mathbb E B/\mathbb E Q$ is undefined when the
denominator vanishes and is not a universal symmetry-breaking rate.
Linearity in a small perturbation requires a controlled response
expansion; it is not implied for arbitrary forcing amplitudes by the
existence of a stochastic Noether balance.

Finally, an entropy decay inequality supplies a bound under a stated
functional-inequality convention. It does not imply that every initial
condition has exactly one exponential relaxation time. A measured
spectral gap, a log-Sobolev constant and a fitted entropy decay exponent
are different objects. Coarse projections can also introduce memory,
so their data cannot automatically be treated as a Markov chain with
prescribed exponential holding times.

The joint error calculation of
Appendix~\ref{app:ijp-joint-predictions} provides a model for fixing
statistical thresholds before evaluating the target. A numerical
tolerance such as 5\% can be a design goal, but it is not a derived
physical law or a substitute for a sampling distribution and systematic
error budget. Forecast values and proposed computational workloads must
remain forecasts until their simulations are actually performed.
Synthetic checks, published measurements and observations withheld from
calibration have different evidential roles and are kept distinct here.

\section{Physical matching of additional interactions}
\label{sec:additional-interaction-matching-20261023}

Recovering an established equation and predicting a deviation from that
equation are different mathematical tasks. A deviation requires a physical
coupling, its normalization and range, a source, and a detector response.
This section develops one such conditional response for a finite scalar
source. It also identifies assumptions that cannot be replaced by the
existence of a regulator or by positivity of entropy production.

\subsection{A finite source and a common scalar response}

Use a canonically normalized scalar perturbation \(\varphi\) with a
constant nonnegative mass \(m_\varphi\), reduced Planck mass \(M_{\rm P}\),
and source charge \(\alpha_E\). In units \(\hbar=c=1\), suppose the
weak-field, static, unscreened equations reduce to
\begin{equation}
\label{eq:finite-source-pde-20261023}
 (\nabla^2-m_\varphi^2)\varphi
       =\frac{\alpha_E}{M_{\rm P}}\rho_E,\qquad
 \varphi\longrightarrow0\quad\hbox{at spatial infinity}.
\end{equation}
The source is a ball of radius \(R\), uniform density
\(\rho_E=3M_E/(4\pi R^3)\), and negligible scalar backreaction on that
density. A sufficiently small test body has acceleration
\(-\alpha_A\nabla\varphi/M_{\rm P}\), where
\(\alpha_A=M_{\rm P}\partial_\varphi\log m_A\) is evaluated on the
background. These assumptions exclude nonlinear screening and appreciable
source redistribution.

\begin{proposition}[Finite-source transfer and two detector channels]
\label{prop:finite-source-transfer-20261023}
For \(r>R\), the unique decaying solution of
\eqref{eq:finite-source-pde-20261023}, regular at the origin, is
\begin{equation}
\label{eq:finite-source-exterior-20261023}
 \begin{aligned}
 \frac{\varphi(r)}{M_{\rm P}}
  &=-\frac{2G\alpha_E M_E}{r}\,
    F(m_\varphi R)e^{-m_\varphi r},\\
 F(z)&=\frac{3(z\cosh z-\sinh z)}{z^3},\qquad F(0)=1.
 \end{aligned}
\end{equation}
Let \(C(r)=\delta\log(\nu_a/\nu_b)=D\,\varphi(r)/M_{\rm P}\)
be a background-subtracted clock-ratio response, with constant nonzero
\(D\). Let \(\Delta a_{AB}\) be the signed difference of the scalar radial
accelerations of two test bodies. Then
\begin{equation}
\label{eq:clock-force-relation-20261023}
 D\,\Delta a_{AB}
   =(\alpha_A-\alpha_B)(m_\varphi+r^{-1})\,C(r).
\end{equation}
\end{proposition}

\begin{proof}
The Yukawa Green function gives
\[
 \varphi(\mathbf r)=-\frac{\alpha_E}{4\pi M_{\rm P}}
 \int_{|\mathbf s|\le R}
 \rho_E\frac{e^{-m_\varphi|\mathbf r-\mathbf s|}}
                 {|\mathbf r-\mathbf s|}\,d^3s .
\]
For \(r>s\), angular integration yields
\[
 \int_{S^2}\frac{e^{-m_\varphi|\mathbf r-\mathbf s|}}
 {|\mathbf r-\mathbf s|}\,d\Omega_s
 =\frac{4\pi e^{-m_\varphi r}\sinh(m_\varphi s)}
        {m_\varphi r s}.
\]
The remaining integral is
\(\int_0^R s\sinh(m_\varphi s)\,ds
 =[m_\varphi R\cosh(m_\varphi R)-\sinh(m_\varphi R)]/m_\varphi^2\).
Substitute the density and \(G=(8\pi M_{\rm P}^2)^{-1}\) to obtain
\eqref{eq:finite-source-exterior-20261023}. The zero-mass value follows by
continuity. A regular decaying homogeneous difference vanishes, either
by integration of its positive Dirichlet form for positive mass or by
the harmonic uniqueness theorem at zero mass.
Finally,
\(\partial_r\varphi=-(m_\varphi+r^{-1})\varphi\); subtract the two
accelerations and use the definition of \(C\).
\end{proof}

For SI observables write \(\mu=m_\varphi c/\hbar\), replace
\(G M_E/r\) in \eqref{eq:finite-source-exterior-20261023} by
\(G M_E/(c^2r)\), and replace the right-hand side of
\eqref{eq:clock-force-relation-20261023} by
\(c^2(\alpha_A-\alpha_B)(\mu+r^{-1})C(r)\).
The dimensions are then acceleration on both sides. A universal test-body
charge makes the differential acceleration vanish even when the common
scalar acceleration is nonzero. If \(\alpha_E=0\), there is no source
response; if \(D=0\), this clock pair does not measure the scalar.
Neither case is excluded by the variational construction alone.

The factor \(F\) is a linear finite-source correction, not a screening
factor. In particular,
\[
 F(z)=1+\frac{z^2}{10}+\frac{z^4}{280}+O(z^6).
\]
At the surface the transfer relative to the massless monopole is
\(F(z)e^{-z}\), which behaves as \(3/(2z^2)\) for large \(z\).
A numerical cutoff does not set the physical inverse range \(\mu\).
That range is fixed here by the canonically normalized field equation.

\subsection{Range identification with a held-out radius}

For the same static source and identical clock pairs at two exterior
radii, \(C(r)=K e^{-\mu r}/r\) with a common nonzero signed amplitude
\(K\). Therefore
\begin{equation}
\label{eq:range-identification-20261023}
 \mu=\frac{\log(r_1|C_1|)-\log(r_2|C_2|)}{r_2-r_1},
 \qquad
 C_3=C_1\frac{r_1}{r_3}e^{-\mu(r_3-r_1)}.
\end{equation}
The amplitude, source form factor, and common scalar charge cancel from
the first identity. A third radius tests the spatial law without changing
these quantities. This cancellation does not remove environmental clock
shifts or an incorrectly subtracted tensor gravitational redshift.

If measured values \(\widehat C_i\) obey deterministic error bounds
\(|\widehat C_i-C_i|\le d_i<|\widehat C_i|\), the signs are fixed and
the mean-value theorem for \(\log|x|\) gives
\begin{equation}
\label{eq:range-error-20261023}
 |\widehat\mu-\mu|
 \le \frac{1}{|r_2-r_1|}
       \sum_{i=1}^2\frac{d_i}{|\widehat C_i|-d_i}.
\end{equation}
Here the radii are exact inputs; uncertain radii require their own
propagation terms. The bound becomes uninformative near a null signal,
as it should. If \(|\widehat\mu-\mu|\le d_\mu\), the third-radius
prediction, with \(L=|r_3-r_1|\), satisfies
\[
 |\widehat C_3-C_3|
 \le \frac{r_1}{r_3}e^{-\widehat\mu(r_3-r_1)}
 \left[d_1+(|\widehat C_1|+d_1)(e^{d_\mu L}-1)\right].
\]
This follows by adding and subtracting
\(C_1(r_1/r_3)e^{-\widehat\mu(r_3-r_1)}\).
It is a conditional prediction interval from bounded errors, not a
confidence statement or a detection claim.

A synthetic unit-radius calculation compares the analytic exterior field
with direct three-dimensional source integration reduced only by azimuthal
symmetry. The inverse ranges are \(0,0.1,1,3,10\) and the observation
radius is \(1.4\). The largest absolute difference between the two
calculations is \(1.45\times10^{-15}\); this is numerical agreement,
not an interval enclosure. Figure~\ref{fig:finite-source-20261023} also shows a
specified response with \(\mu R=0.8\), amplitude \(-0.03\), calibration
radii \(1.4R,2R\), and prediction radius \(2.7R\). These dimensionless
inputs are synthetic. No measured laboratory sensitivity or physical
selection of the amplitude is inferred from them.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{scalar_source_matching_20261023.pdf}
\caption{Linear scalar response of a finite spherical source (left) and
synthetic range identification with a third-radius prediction (right).
The source correction is distinguished from nonlinear screening.}
\label{fig:finite-source-20261023}
\end{figure}

\subsection{Entropy production does not supply an interaction law}

There is a direct counterexample to deriving an additional mechanical
force merely from positive path entropy production. Let \(z\in\mathbb R^2\)
solve
\[
 dz=(-aI+\Omega J)z\,dt+\sqrt{2a}\,dW_t,\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad a>0.
\]
Its stationary covariance is \(I\). With both components even under the
declared time reversal, the stationary current is
\(j(z)=\Omega Jz\,p(z)\), where \(p\) is the standard Gaussian density.
The current formula gives the dimensionless entropy-production rate
\[
 \sigma=\int\frac{|j|^2}{a p}\,dz=\frac{2\Omega^2}{a}>0
 \quad(\Omega\ne0).
\]
Couple this process to a mechanical Hamiltonian system by a direct product:
the Hamilton equations have no \(z\)-dependence. Their force is exactly
unchanged for every \(\Omega\), despite the positive entropy production.
An additional force therefore requires a nonzero, specified cross-coupling.
The time-reversal convention in this example is not spatial parity.

Likewise, at fixed temperature an equilibrium generalized force is
\(-\partial_q\mathcal F=-\partial_q U+T\partial_q S\), where
\(\mathcal F=U-TS\). This does not give a force
\(-T\nabla S_{\rm path}\) from a path-relative-entropy rate. A
dimensionless entropy requires \(k_{\rm B}\); a rate requires an additional
time scale even before a force dimension is obtained.

Let \(P\) be a forward path measure and \(Q\) its specified reversed
comparison measure. If they are mutually absolutely continuous and
\(\Sigma=\log(dP/dQ)\), then
\(\mathbb E_P e^{-\Sigma}=\int dQ=1\).
Projection to observed paths obeys the same identity for the projected
Radon--Nikodym ratio, whenever the projected measures are equivalent.
Discarding hidden heat or replacing a memory process by a Markov
approximation can misidentify that ratio; it does not by itself modify
the identity. Interpreting \(\Sigma\) as work minus free energy requires
the additional bath, preparation and protocol assumptions of the work
relations.

\subsection{Regulators, boundaries and distinguishable signals}

For a central spatial difference with mesh \(h\), the wave-number symbol
is \(4h^{-2}\sin^2(kh/2)=k^2-h^2k^4/12+O(h^4k^6)\).
The correction vanishes at fixed \(k\) as the computational mesh is refined.
Interpreting it as a physical dispersion correction requires a physical
cutoff, symmetry analysis, a matched operator coefficient, and a
regulator-independent observable. Finite-mode turbulence errors have the
same logical distinction from measured intermittency.

A static Schur complement describes a static response. A ringdown
frequency instead depends on the dynamical perturbation operator, its
physical boundary conditions, and left and right resonant modes.
Positive path entropy does not determine a frequency shift or its sign.
Similarly, a boundary-dependent inertial response is an additional
physical effect only after subtracting the response already present in
general relativity for the same matter and boundary data.
The conditional scalar relation
\eqref{eq:clock-force-relation-20261023} supplies an explicit way to
compare two channels. It does not establish that nature has a nonzero
scalar charge, or uniquely select that charge from the mother family.

\section{Binary-pulsar constraints on a conditional scalar interaction}
\label{sec:pulsar-scalar-20261024}

An additional interaction becomes testable when its source charges and
propagation law determine an observable that was not used to choose those
charges. A static force and radiative energy loss provide different such
observables. We now apply the scalar normalization of
Section~\ref{sec:additional-interaction-matching-20261023} to published
orbital-decay measurements of two pulsar--white-dwarf binaries. The data
are observational summaries from Freire et al.~\cite{Freire2012Pulsar}
and Antoniadis et al.~\cite{Antoniadis2013Pulsar}; the analysis below is
a reanalysis of those historical summaries, with an explicitly specified
Gaussian approximation. It is neither a new fit to pulse arrival times
nor a determination of the present strongest observational bound.

\subsection{Physical charges and the distinction between force and radiation}

In this subsection use \(\hbar=c=1\). Suppose that the effective branch,
about a stable background \(\varphi=0\), contains
\begin{equation}
\label{eq:pulsar-action-20261024}
 S_{\rm eff}=\int\sqrt{-g}\left[
 \frac{M_{\rm P}^2}{2}R-\frac12(\nabla\varphi)^2
 -\frac12m_\varphi^2\varphi^2\right]d^4x
 -\sum_A\int m_A(\varphi)\,ds_A .
\end{equation}
Here \(G_*=(8\pi M_{\rm P}^2)^{-1}\), and
\begin{equation}
 \alpha_A=M_{\rm P}
 \left.\frac{\partial\log m_A}{\partial\varphi_\infty}
 \right|_{N_A,\,\mathcal{E}_A},\qquad
 \Delta\alpha_b=\alpha_A-\alpha_B .
 \label{eq:pulsar-charge-20261024}
\end{equation}
For a compact star the derivative holds its baryon number \(N_A\)
and matter equation of state \(\mathcal{E}_A\) fixed and refers to a family
of stellar solutions with asymptotic field \(\varphi_\infty\).
Its mass includes binding energy. Thus a neutron-star charge is not
generally the charge of one constituent particle, and different
neutron-star masses need not have the same charge.

For weak, unscreened sources with constant charges, the point-source
potential is, to the retained order,
\begin{equation}
 V_{AB}(r)=-\frac{G_*m_Am_B}{r}
       \left[1+2\alpha_A\alpha_Be^{-m_\varphi r}\right].
 \label{eq:pulsar-static-potential-20261024}
\end{equation}
A finite extended source instead requires its source integral, as in
Proposition~\ref{prop:finite-source-transfer-20261023}.
The scalar part of the static potential depends on
\(\alpha_A\alpha_B\). The leading circular dipole luminosity depends on
\((\Delta\alpha_b)^2\). Equal nonzero charges therefore remove this
dipole while retaining a static scalar interaction. Conversely, a bound
on the charge difference alone does not bound the charge product.

The convention in the binary literature can be obtained by writing
\(\varphi=\sqrt{2}M_{\rm P}\varphi_{\rm DEF}\). Its scalar kinetic term
is then \(-2(\nabla\varphi_{\rm DEF})^2/(16\pi G_*)\), and
\begin{equation}
 \alpha_A^{\rm DEF}=\sqrt{2}\alpha_A.
 \label{eq:pulsar-normalization-20261024}
\end{equation}
This conversion is necessary when comparing numerical charge limits;
omitting it changes a squared-charge coefficient by a factor of two.

\subsection{Radiative transfer and its mass threshold}

Assume slowly moving, nearly circular bodies, constant effective charges
over an orbit, a linear unscreened exterior scalar equation, outgoing
boundary conditions, and perturbatively small conservative corrections.
Let \(M_b=m_A+m_B\), \(\mu_b=m_Am_B/M_b\), \(a_b\) be the separation,
\(\Omega_b=2\pi/P_b\), and \(P_b\) the orbital period.

For the massless scalar, its charge dipole in the center-of-mass frame is
\[
 {\bf D}(t)=\sum_A\frac{\alpha_Am_A}{M_{\rm P}}{\bf x}_A(t)
       =\frac{\mu_b\Delta\alpha_b}{M_{\rm P}}{\bf r}(t).
\]
The radiative far field is
\(\varphi_{\rm rad}=-{\bf n}\cdot\dot{\bf D}(t-r)/(4\pi r)\).
The monopole is constant under the assumptions above. Its flux gives
\[
 \mathcal{P}_\varphi
 =\frac{1}{16\pi^2}\int_{S^2}
       ({\bf n}\cdot\ddot{\bf D})^2\,d\Omega
 =\frac{|\ddot{\bf D}|^2}{12\pi}
 =\frac{2G_*}{3}\mu_b^2(\Delta\alpha_b)^2a_b^2\Omega_b^4.
\]
The angular identity used here is
\(\int n_i n_j\,d\Omega=(4\pi/3)\delta_{ij}\).

Restoring SI units, and retaining the Newtonian orbit at the same order,
\begin{equation}
 \begin{aligned}
 \mathcal{P}_\varphi&=\frac{2G_*}{3c^3}
       \mu_b^2(\Delta\alpha_b)^2a_b^2\Omega_b^4,\\
 E_b&=-\frac{G_{AB}\mu_bM_b}{2a_b},\qquad
 a_b^3\Omega_b^2=G_{AB}M_b .
 \end{aligned}
 \label{eq:pulsar-luminosity-20261024}
\end{equation}
Here \(G_{AB}\) is the constant leading orbital coupling in the
long-range limit. The approximation requires corrections to the
conservative orbit and to the tensor luminosity to be negligible at
the required accuracy; it does not cover arbitrary large scalar charges.
Since \(\dot E_b=-\mathcal{P}_\varphi\),
\(\dot a_b/a_b=\mathcal{P}_\varphi/E_b\), and
\(\dot P_b/P_b=3\dot a_b/(2a_b)\). Substitution yields
\begin{equation}
 \dot P_b^{\rm dip}=-C_b(\Delta\alpha_b)^2,\qquad
 C_b=\frac{8\pi^2G_*\mu_b}{c^3P_b}.
 \label{eq:pulsar-dipole-20261024}
\end{equation}
Both \(\dot P_b\) and \(C_b\) are dimensionless: \(G_*\mu_b/c^3\)
has units of time. Equation~\eqref{eq:pulsar-normalization-20261024}
converts the coefficient \(8\pi^2\) to the \(4\pi^2\) coefficient
multiplying \((\Delta\alpha_b^{\rm DEF})^2\) in
Antoniadis et al.~\cite{Antoniadis2013Pulsar}.

For a massive scalar, a harmonic of angular frequency \(\omega\)
has outgoing wave number
\[
 k_\varphi^2=\frac{\omega^2}{c^2}
       -\frac{m_\varphi^2c^2}{\hbar^2}.
\]
In the long-wavelength dipole expansion, the source amplitude is
proportional to \(k_\varphi{\bf n}\cdot{\bf D}\), and the outgoing
flux is proportional to \(\omega k_\varphi\) times its squared
amplitude. Relative to the massless value, the factor is therefore
\((ck_\varphi/\omega)^3\). For the circular dipole \(\omega=\Omega_b\),
\begin{equation}
 \begin{aligned}
 f_b(m_\varphi)&=
 \left[1-\left(\frac{m_\varphi c^2}{\hbar\Omega_b}\right)^2
       \right]_+^{3/2},\qquad [x]_+=\max(x,0),\\
 \dot P_b^{\rm dip}&=-C_b(\Delta\alpha_b)^2 f_b(m_\varphi).
 \end{aligned}
 \label{eq:pulsar-mass-threshold-20261024}
\end{equation}
This factor applies to the linear leading circular dipole. Above its
threshold there can still be a static force, higher multipoles, or
higher harmonics in an eccentric orbit. Variable charges, strong
scalarization, screening, and changes of the binary background require
a different coupled calculation.

\subsection{Published observations and the general-relativistic baseline}

An observed period derivative contains line-of-sight acceleration
effects in addition to intrinsic orbital evolution. For the usual
timing conventions,
\begin{equation}
 \dot P_b^{\rm int}
 =\dot P_b^{\rm obs}
  -\frac{P_b\mu_{\rm sky}^2d}{c}
  -\frac{P_ba_{\rm los}}{c}
  -\dot P_b^{\rm other}.
 \label{eq:pulsar-kinematics-20261024}
\end{equation}
The second term is the Shklovskii correction, with angular proper motion
\(\mu_{\rm sky}\) and distance \(d\); \(a_{\rm los}\) is the relative
line-of-sight acceleration of the system and the Solar System.
Mass loss, tides, or variation of gravitational couplings must be
included or independently bounded when relevant. In particular,
\(\dot P_b^{\rm obs}-\dot P_b^{\rm GR}\) is not automatically a
scalar-radiation measurement.

For a circular GR orbit, with masses \(\bar m_A,\bar m_B\) in solar
units and \(T_\odot=GM_\odot/c^3=4.925490947\,\mu{\rm s}\),
\begin{equation}
 \dot P_b^{\rm GR}
 =-\frac{192\pi}{5}
 \left(\frac{2\pi T_\odot}{P_b}\right)^{5/3}
 \frac{\bar m_A\bar m_B}{(\bar m_A+\bar m_B)^{1/3}}.
 \label{eq:pulsar-gr-20261024}
\end{equation}
The binaries used here have negligible eccentricity at the precision
of this summary calculation. The optical companion masses and measured
mass ratios provide the input masses; masses inferred by imposing the
same GR period-decay relation are not substituted as independent data.
Weak-field stellar modeling and spectroscopy remain part of the input
assumptions.

For PSR J1738+0333, Freire et al.~\cite{Freire2012Pulsar} report
\[
 \begin{aligned}
 \dot P_b^{\rm int}&=(-25.9\pm3.2)\times10^{-15},\\
 \dot P_b^{\rm GR}&=(-27.7^{+1.5}_{-1.9})\times10^{-15},\\
 y_b:=\dot P_b^{\rm int}-\dot P_b^{\rm GR}
    &=(2.0^{+3.7}_{-3.6})\times10^{-15}.
 \end{aligned}
\]
We use their published excess, which incorporates their Monte Carlo
propagation, and take \(3.7\times10^{-15}\) as the standard deviation
of the declared symmetric approximation. Subtracting the rounded
medians in the first two lines would instead give \(1.8\times10^{-15}\);
that arithmetic difference does not replace the published residual
distribution.

For PSR J0348+0432, Antoniadis et al.~\cite{Antoniadis2013Pulsar}
report \(\dot P_b^{\rm obs}=(-2.73\pm0.45)\times10^{-13}\),
a small combined external correction
\((0.016\pm0.003)\times10^{-13}\), and
\(\dot P_b^{\rm GR}=(-2.58^{+0.07}_{-0.11})\times10^{-13}\).
Their correction includes the allowed contribution of a varying \(G\);
it is a nuisance estimate, not evidence that \(G\) varies. Using these
summaries gives
\begin{equation}
 \begin{aligned}
 y_b&=(-2.73-0.016+2.58)\times10^{-13}
          =-1.66\times10^{-14},\\
 \sigma_b&=\sqrt{0.45^2+0.003^2+0.11^2}\times10^{-13}\\
          &=4.6325911\times10^{-14}.
 \end{aligned}
 \label{eq:pulsar-residual0348-20261024}
\end{equation}
The quadrature combination is an independent-Gaussian summary model,
using the larger quoted GR error. It is not the authors' joint
timing likelihood. If the proposed scalar also changes the allowed
\(\dot G\), Galactic acceleration, or mass inference appreciably,
those terms must be fitted consistently instead.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{lrr}
\hline
Quantity & J1738+0333 & J0348+0432\\
\hline
\(P_b\) (days) & \(0.3547907398724\) & \(0.102424062722\)\\
\(\bar m_B\) (white dwarf) & \(0.181\) & \(0.172\)\\
\(q=m_A/m_B\) & \(8.1\) & \(11.70\)\\
\(\bar m_A=q\bar m_B\) & \(1.4661\) & \(2.0124\)\\
\(y_b/(10^{-15})\) & \(2.0\) & \(-16.6\)\\
\(\sigma_b/(10^{-15})\) & \(3.7\) & \(46.325911\)\\
\(C_b\) & \(2.0439743\times10^{-9}\) & \(6.9636046\times10^{-9}\)\\
\hline
\end{tabular}
\caption{Published historical inputs and the resulting leading scalar
coefficient. The first residual is the published distribution summary;
the second uses \eqref{eq:pulsar-residual0348-20261024}. Charges use
\eqref{eq:pulsar-charge-20261024}. For the numerical coefficient we
identify \(G_*\) with the measured \(G\) at the retained weak-coupling
order. The table is not a raw arrival-time fit.}
\label{tab:pulsar-inputs-20261024}
\end{table}

As an arithmetic consistency check, inserting the rounded central
masses into \eqref{eq:pulsar-gr-20261024} gives
\(-2.7541583\times10^{-14}\) and \(-2.5930002\times10^{-13}\).
These differ slightly from the published nonlinear distribution
summaries. The published GR values remain the baselines for the
residual analysis.

\subsection{A one-sided constraint and its statistical scope}

Let \(B_b=C_b(\Delta\alpha_b)^2f_b\ge0\) denote the magnitude of
additional dipole decay. For each binary separately, use
\begin{equation}
 Y_b=-B_b+\epsilon_b,\qquad
 \epsilon_b\sim\mathcal{N}(0,\sigma_b^2).
 \label{eq:pulsar-statistical-model-20261024}
\end{equation}
The variance and \(C_b\) are fixed inputs of this approximate model.
Write \(\Phi_{\rm N}\) for the standard normal distribution function,
and \(z_{0.95}=\Phi_{\rm N}^{-1}(0.95)=1.64485362695\).

\begin{proposition}[One-sided bound in the Gaussian residual model]
\label{prop:pulsar-upper-20261024}
For \eqref{eq:pulsar-statistical-model-20261024}, the interval
\[
 0\le B_b\le U_b(Y_b),\qquad
 U_b(y)=\max\{0,z_{0.95}\sigma_b-y\}
\]
has coverage \(0.95\) for every \(B_b>0\), and coverage one at
\(B_b=0\). If \(f_b>0\), it gives
\begin{equation}
 |\Delta\alpha_b|
 \le\left(\frac{U_b(y_b)}{C_bf_b}\right)^{1/2}.
 \label{eq:pulsar-charge-bound-20261024}
\end{equation}
\end{proposition}

\begin{proof}
For \(B_b>0\), the event \(B_b\le U_b(Y_b)\) is equivalent to
\(Y_b+B_b\le z_{0.95}\sigma_b\). Its probability is
\(\Phi_{\rm N}(z_{0.95})=0.95\). At \(B_b=0\) the interval contains
the parameter for every observation. Monotonicity of
\(B_b=C_bf_b|\Delta\alpha_b|^2\) proves the final assertion.
\end{proof}

This proposition establishes coverage in the stated Gaussian model.
It does not establish Gaussianity of the full observational likelihood
or bound unmodeled astrophysical and theoretical effects. If an
additional deterministic residual \(b_b\) is known to satisfy
\(|b_b|\le d_b\), so that \(Y_b=-B_b+b_b+\epsilon_b\), the replacement
\[
 U_b(y)=\max\{0,z_{0.95}\sigma_b+d_b-y\}
\]
has at least \(95\%\) coverage in the same noise model. No numerical
bound \(d_b\) for all omitted scalar effects is assumed here.

In the massless limit the calculated endpoints are
\begin{equation}
 \begin{array}{c|cc}
 &\text{J1738+0333}&\text{J0348+0432}\\ \hline
 U_b(y_b)&4.0859584\times10^{-15}&9.2799342\times10^{-14}\\
 |\Delta\alpha_b|_{95}&1.4138693\times10^{-3}&3.6505256\times10^{-3}\\
 |\Delta\alpha_b^{\rm DEF}|_{95}&1.9995131\times10^{-3}&5.1626228\times10^{-3}
 \end{array}
 \label{eq:pulsar-numerical-bounds-20261024}
\end{equation}
These are separate one-sided conditional bounds, not a joint \(95\%\)
statement for both stars. Their different neutron-star masses preclude
identifying their charge differences without a specified stellar-response
model.

For J0348+0432, arbitrary correlations between the three quoted
Gaussian error contributions give
\(\sigma_b\le(0.45+0.003+0.11)\times10^{-13}
=5.63\times10^{-14}\).
Using this upper standard deviation instead yields
\(|\Delta\alpha_b|_{95}\le3.9600870\times10^{-3}\), with at least
nominal coverage if the joint Gaussian and marginal-error assumptions
hold. This sensitivity calculation does not establish those assumptions.

A separate deterministic mass sensitivity calculation uses the rectangles
\[
 \begin{aligned}
 \mathcal{R}_{1738}&=[0.160,0.205]\times[7.5,8.7],\\
 \mathcal{R}_{0348}&=[0.163,0.181]\times[11.31,12.09]
 \end{aligned}
\]
for \((\bar m_B,q)\). They are chosen from three times the quoted
one-standard-deviation sides and are not joint confidence regions.
Since
\[
 C_b=\frac{8\pi^2T_\odot}{P_b}\frac{\bar m_Bq}{1+q}
\]
increases with both arguments, its smallest value is at the lower
corner. Holding the residual model fixed, the resulting largest
massless charge endpoints are \(1.5103903\times10^{-3}\) and
\(3.7550404\times10^{-3}\). This isolates coefficient sensitivity;
it does not rerun the correlated mass--GR-baseline inference.

\subsection{Interpretation and complementary observations}

The leading dipole thresholds are
\[
 \begin{array}{c|cc}
 &\text{J1738+0333}&\text{J0348+0432}\\ \hline
 \hbar\Omega_b\;({\rm eV})
 &1.3491481\times10^{-19}&4.6733671\times10^{-19}\\
 c/\Omega_b\;({\rm AU})
 &9.7769060&2.8224819
 \end{array}
\]
where the second line is the reduced Compton wavelength at threshold.
For \(m_\varphi c^2<\hbar\Omega_b\), the massless charge bound is
multiplied by
\([1-(m_\varphi c^2/\hbar\Omega_b)^2]^{-3/4}\).
Its divergence toward threshold expresses loss of sensitivity, not
permission to use the weak-coupling approximation at arbitrarily
large charge.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{pulsar_scalar_constraints_20261024.pdf}
\caption{Conditional scalar-dipole constraints calculated from two
published observational summaries. Left: the leading circular-dipole
upper endpoints as a function of scalar rest energy, with dotted
thresholds. Above each threshold this channel gives no bound.
Right: residuals about the published GR baselines; bars extend
\(1.645\) Gaussian standard deviations on each side and are not
two-sided \(95\%\) intervals. The two effective charge differences
are treated separately.}
\label{fig:pulsar-constraints-20261024}
\end{figure}

The residuals are \(0.541\) and \(-0.358\) standard deviations from
zero. The constrained best-fit decay amplitudes are
\(\widehat B_b=\max(0,-y_b)\). Relative to \(B_b=0\), their reductions
of the Gaussian squared residual are \(0\) and \(0.1284\), respectively.
Neither summary provides significant evidence of additional radiation.
The calculation restricts a declared effective scalar branch; it
does not confirm the scalar's existence or identify the mother
construction.

Three further steps would convert this conditional constraint into a
test of common fundamental coefficients. Section~\ref{sec:stellar-common-20261024}
now implements the first for a specified conditional coupling and explains
why its identification with the original mother branch remains restricted.
In general, first solve the stellar
interior and matching equations for the same matter couplings and
equation-of-state family, obtaining
\(\alpha_A(\theta,N_A,\mathcal{E}_A,\varphi_\infty)\), the scalar mass,
and their uncertainties. Second, propagate the same coefficients into
the timing model, conservative orbit, radiation, kinematic corrections,
and any variation of \(G\). Third, combine distinct binary systems and
static-force or clock observations using a shared parameter likelihood
with independent nuisance parameters. Choosing each charge to fit its
own residual would not complete these steps.

A gravitational-wave polarization test requires an additional response
calculation. For detector \(I\), a possible scalar breathing component
enters as
\[
 h_I=F_I^+h_++F_I^\times h_\times+F_I^{\rm b}h_{\rm b}+n_I .
\]
The source dynamics must predict \(h_{\rm b}\), its propagation, and
its coupling to the detector. Detector geometry, sky position,
calibration, and noise determine whether this component can be
separated from tensor signals. Nearly aligned detectors cannot
generally identify three independent polarization amplitudes without
further assumptions. Massive scalars may also have a longitudinal
response. In many scalar models an isolated stationary black hole has
zero scalar charge, so a binary-black-hole signal is not automatically
the most sensitive dipole source. A tensor-only ringdown comparison
therefore does not constitute a breathing-mode measurement. The
published binary constraints above are the observational result
established here; a scalar waveform analysis requires these further
physical inputs.

The historical J0348 input above is not the latest timing determination.
Section~\ref{sec:stellar-common-20261024} treats the newer result and the
dependence of its revised masses on the GR decay assumption.

\section{Stellar charges from common couplings and their observational transfer}
\label{sec:stellar-common-20261024}

A scalar charge measures how the total mass of a body responds to its
ambient scalar field. For a star, the total mass contains gravitational
binding energy as well as the rest energy of its constituents. Its charge
must therefore be obtained from a stellar boundary-value problem before it
is used in a radiation calculation. We carry out this step for an explicit
conditional matter coupling, compare two prescribed equations of state,
and transfer the resulting charges to three published binary summaries.
We then examine whether that conditional model is a realization of the
original common-weight scalar branch. The last question is essential:
solving the stellar equations does not select their fundamental couplings.

The stellar equations and the fixed-baryon definition of charge belong to
established scalar--tensor theory~\cite{DamourEspositoFarese1996}.
Batrakov et al.~\cite{Batrakov2024DDSTG} already combine stellar response
grids with a common-parameter pulsar timing model. The calculation here
implements that physical interface within the present normalization; it
does not introduce a new theory of stellar scalarization.

\subsection{A declared matter branch and its units}

Write \(\varphi=\sqrt{2}M_{\rm P}x\), so that \(x\) is dimensionless.
In geometrized units \(G_*=c=1\), consider
\begin{equation}
 S=\frac{1}{16\pi}\int\sqrt{-g}\,[R-2(\nabla x)^2]d^4x
       +S_m[A(x)^2g,\Psi],\qquad A(x)=e^{a_0x}.
 \label{eq:stellar-action-20261024}
\end{equation}
The numerical example fixes
\[
 a_0=10^{-3},\qquad \frac{d^2\log A}{dx^2}=0,
 \qquad x_\infty=0,
\]
and a zero scalar potential. These values define a massless,
constant-coupling benchmark. They were not obtained by fitting any of the
orbital-decay residuals below. The assumed Jordan-frame equation of state
has no additional explicit dependence on \(x\). This last assumption
excludes, for example, a scalar-dependent nuclear scale unless its effect
has already been incorporated consistently into the matter action.

In physical units, weakly bound bodies measure
\(G_N=G_*A(x_\infty)^2(1+a_0^2)\). Thus the calculation uses
\(G_*=G_N/(1+a_0^2)\), rather than silently identifying both constants.
A cgs rest-mass density or energy density divided by \(c^2\) is converted
to geometrized inverse-square kilometres by multiplication by
\(10^{10}G_*/c^2\). A solar mass corresponds to
\(G_*M_\odot/(10^5c^2)\) kilometres. These conversions distinguish the
stellar units from the observed period \(P_b\) in seconds.

\subsection{Interior equations and the regular centre}

Let
\[
 \begin{aligned}
 ds^2&=-e^{\nu(r)}dt^2+(1-2m(r)/r)^{-1}dr^2+r^2d\Omega^2,\\
 \psi&=x',\qquad
 h(p)=\int_0^p\frac{d\widetilde p}
                              {\varepsilon(\widetilde p)+\widetilde p}.
 \end{aligned}
\]
Here \(r\) is the Einstein-frame areal radius, \(\rho\) is the
Jordan-frame rest-mass density, and \(\varepsilon\) and \(p\) are its
total energy density and pressure in geometrized units. The scalar stress
contributes to the gravitational mass. The field equations give
\begin{align}
 m'&=4\pi r^2 A^4\varepsilon
             +\tfrac12r(r-2m)\psi^2,\label{eq:stellar-m-20261024}\\
 \nu'&=\frac{2(m+4\pi r^3A^4p)}{r(r-2m)}+r\psi^2,
       &x'&=\psi,\label{eq:stellar-nu-20261024}\\
 \psi'&=\frac{4\pi r A^4}{r-2m}
       [a_0(\varepsilon-3p)+r\psi(\varepsilon-p)]
       -\frac{2(r-m)}{r(r-2m)}\psi,\label{eq:stellar-psi-20261024}\\
 h'&=-\tfrac12\nu'-a_0\psi,
       &M_b'&=\frac{4\pi r^2 A^3\rho}{\sqrt{1-2m/r}}.
       \label{eq:stellar-h-20261024}
\end{align}
The factor \(A^3\) in the conserved baryon mass \(M_b\) is the spatial
volume conversion. Replacing it by \(A^4\), or holding the gravitational
mass fixed when differentiating the charge, changes the physical problem.
The enthalpy equation follows from
\(p'=-(\varepsilon+p)(\nu'/2+a_0\psi)\).

At a regular centre, prescribe \(h_c>0\) and \(x_c\), with
\(m(0)=M_b(0)=\psi(0)=0\). Put
\[
 s_c=\frac{4\pi}{3}A_c^4a_0(\varepsilon_c-3p_c),
 \qquad g_c=4\pi A_c^4(\varepsilon_c/3+p_c).
\]
The starting expansions are
\begin{align*}
 m(r)&=\tfrac{4\pi}{3}A_c^4\varepsilon_c r^3+O(r^5),&
 M_b(r)&=\tfrac{4\pi}{3}A_c^3\rho_c r^3+O(r^5),\\
 x(r)&=x_c+\tfrac12s_cr^2+O(r^4),&
 \psi(r)&=s_cr+O(r^3),\\
 h(r)&=h_c-\tfrac12(g_c+a_0s_c)r^2+O(r^4),&
 \nu(r)&=\nu_c+g_cr^2+O(r^4).
\end{align*}
Integration stops at the first surface \(h(R)=0\). A central scalar
shooting condition enforces \(x_\infty=0\); the additive constant in
\(\nu\) is fixed by \(\nu(\infty)=0\). The physical surface radius is
\(R_J=A(x_s)R\). For a specified mass, the central enthalpy selects the
stellar configuration. It is not selected from a radiation residual.

\subsection{Thermodynamically consistent matter models}

For neutron stars we use the SLy and AP4 piecewise-polytropic fits of
Read et al.~\cite{Read2009EOS}. In cgs notation set
\(\bar p=p/c^2=K_i\rho^{\Gamma_i}\). The cold first law requires
\begin{equation}
 \frac{\varepsilon}{c^2}=(1+b_i)\rho+
                \frac{K_i\rho^{\Gamma_i}}{\Gamma_i-1},\qquad
 h=\log\left[1+b_i+
       \frac{\Gamma_iK_i\rho^{\Gamma_i-1}}{\Gamma_i-1}\right].
 \label{eq:stellar-polytrope-20261024}
\end{equation}
At a joining density \(\rho_i\), pressure continuity determines the
neighbouring \(K_i\), and energy continuity gives
\[
 b_{i+1}=b_i+
 \frac{K_i\rho_i^{\Gamma_i-1}}{\Gamma_i-1}
 -\frac{K_{i+1}\rho_i^{\Gamma_{i+1}-1}}{\Gamma_{i+1}-1}.
\]
Consequently \(d\varepsilon/d\rho=(\varepsilon+p)/\rho\) and
\(dp/d\varepsilon=\Gamma_i p/(\varepsilon+p)\) on each piece.
Continuity is imposed using the exact intersections of the printed
polytropes; the rounded joining densities are not independently imposed.

The four crust pairs \((K_i,\Gamma_i)\), with \(K_i\) in the units
of \(p/c^2\), are
\[
 \begin{gathered}
 (6.80110\times10^{-9},1.58425),\quad(1.06186\times10^{-6},1.28733),\\
 (53.2697,0.62223),\quad(3.99874\times10^{-8},1.35692).
 \end{gathered}
\]
For the three core pieces, at joining densities
\(\rho_1=10^{14.7}\) and \(\rho_2=10^{15}\ {\rm g\,cm^{-3}}\),
the parameters are
\[
\begin{array}{c|rrrr}
 &\log_{10}[p(\rho_1)/({\rm dyn\,cm^{-2}})]&\Gamma_1&\Gamma_2&\Gamma_3\\\hline
 \mathrm{SLy}&34.384&3.005&2.988&2.851\\
 \mathrm{AP4}&34.269&2.830&3.445&3.348
\end{array}
\]
These are two prescribed approximations to possible matter equations of
state, not a statistical determination of the actual neutron-star equation
of state. In particular, the fits must not be extrapolated beyond their
causal range without examination.

For white dwarfs we use a separate, explicit cold electron model with
mean mass per electron \(2m_u\). Let \(y=p_F/(m_ec)\),
\(K_e=(m_ec/\hbar)^3/(3\pi^2)\), and \(\eta=m_e/(2m_u)\). Then
\begin{align}
 \rho&=2m_uK_ey^3, &h&=\log[1+\eta(\sqrt{1+y^2}-1)],\\
 \frac{p}{c^2}&=K_em_e I(y),&
 I(y)&=\int_0^y\frac{z^4\,dz}{\sqrt{1+z^2}}
 =\frac{y(2y^2-3)\sqrt{1+y^2}+3\operatorname{arsinh}y}{8},\\
 \frac{\varepsilon}{c^2}&=\rho e^h-\frac{p}{c^2}.&&
 \label{eq:stellar-wd-20261024}
\end{align}
The small-\(y\) expansion
\(I(y)=y^5/5-y^7/14+y^9/24-5y^{11}/176+35y^{13}/1664+O(y^{15})\)
avoids subtraction of nearly equal terms. This model includes the electron
kinetic energy but omits temperature, envelopes, Coulomb corrections and
nuclear composition effects beyond the specified mass per electron. Its
radius is therefore not an independent fit to the observed white dwarf.

\subsection{Exterior matching and two definitions of charge}

In the massless exterior,
\[
 x(r)=x_\infty-\frac{a_A M}{r}+O(r^{-2}),\qquad
 a_A=\left.\frac{\partial\log M}{\partial x_\infty}\right|_{M_b},
 \qquad \alpha_A=\frac{a_A}{\sqrt{2}}.
\]
The last equality returns to the canonical charge in
\eqref{eq:pulsar-charge-20261024}. The mass derivative uses the same matter
equation of state and baryon mass along a neighbouring family of solutions.
It assumes that this family exists and is differentiable.

At the surface define
\[
 v_s=R\psi_s^2+\frac{2m_s}{R(R-2m_s)},\qquad
 a_A=\frac{2\psi_s}{v_s},\qquad q_s=\sqrt{1+a_A^2}.
\]
Exact vacuum matching~\cite{DamourEspositoFarese1996} gives
\begin{align}
 \widehat\nu_s&=-\frac{2}{q_s}
        \operatorname{artanh}\frac{q_s}{1+2/(Rv_s)},\\
 x_\infty&=x_s-\tfrac12a_A\widehat\nu_s,\qquad
 M=\tfrac12v_sR^2\sqrt{1-2m_s/R}\,e^{\widehat\nu_s/2}.
 \label{eq:stellar-exterior-20261024}
\end{align}
An independent exterior integration uses \(z=1/r\) and \(Q=r^2\psi\):
\begin{equation}
 \begin{aligned}
 \frac{dm}{dz}&=-\tfrac12Q^2(1-2mz),&
 \frac{dx}{dz}&=-Q,\\
 \frac{dQ}{dz}&=\frac{2mQ}{1-2mz},&
 \frac{d\nu}{dz}&=-\frac{2m}{1-2mz}-Q^2z.
 \end{aligned}
 \label{eq:stellar-compact-exterior-20261024}
\end{equation}
At \(z=0\), it returns \(M=m(0)\), \(x_\infty=x(0)\), and
\(a_A=Q(0)/M\). No finite outer-radius replacement for infinity is needed.

The scalar equation also displays the physical source of charge:
\begin{equation}
 a_AM=4\pi a_0\int_0^R
 \frac{r^2e^{\nu/2}A^4(\varepsilon-3p)}{\sqrt{1-2m/r}}\,dr.
 \label{eq:stellar-trace-source-20261024}
\end{equation}
Indeed, the derivative of
\(r^2e^{\nu/2}\sqrt{1-2m/r}\,\psi\) is the integrand on the right,
and its value at infinity is \(a_AM\). The pressure contribution, the
redshift and the binding energy explain why a compact star does not have
the weak-binding charge \(a_0\). Equation~\eqref{eq:stellar-trace-source-20261024}
does not assert that charge decreases monotonically for every possible
equation of state or scalar coupling.

\subsection{Computed charges and numerical comparisons}

Table~\ref{tab:stellar-charges-20261024} gives the computed response at the
input masses. The coupling is identical in every row; each neutron-star
equation of state is also used unchanged across all three systems.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\hline
System & \(M_{\rm NS}/M_\odot\)&\(M_{\rm WD}/M_\odot\)
 &\(10^3a_{\rm NS}^{\rm SLy}\)&\(10^3a_{\rm NS}^{\rm AP4}\)&\(10^3a_{\rm WD}\)\\\hline
J1738 &1.4661&0.1810&0.643077&0.632443&0.999970\\
J0348 (2013)&2.0124&0.1720&0.336333&0.389325&0.999972\\
J2222 &1.8200&1.3153&0.493726&0.496618&0.998566\\\hline
\end{tabular}
\caption{Synthetic stellar predictions at specified observational input
masses, for \(a_0=10^{-3}\). Charges use the dimensionless DEF convention
\(a_A=\sqrt{2}\alpha_A\). The J0348 mass is the historical optical input;
the newer mass inference is treated separately below.}
\label{tab:stellar-charges-20261024}
\end{table}

The neutron-star radii span approximately \(10.54\)--\(11.66\) km.
All nine retained stellar configurations have a positive metric factor
\(1-2m/r\), subluminal sound speed and positive local mass slope along
the chosen central-enthalpy sequence. The largest sampled squared sound
speed is \(0.9074c^2\). Positive mass slope is a branch diagnostic, not
a complete radial-mode stability proof.

Three distinct numerical comparisons were performed. First, exact
exterior matching and \eqref{eq:stellar-compact-exterior-20261024} agree
to within \(1.34\times10^{-15}\) in the recorded mass in kilometres,
charge and asymptotic scalar components. Second, tighter integration
tolerances change a charge by at most \(9.86\times10^{-12}\); comparison
with a different Runge--Kutta method gives at most \(2.16\times10^{-11}\).
Third, central differences of \(\log M\) at fixed \(M_b\), using
\(x_\infty=\pm0.1\) and \(\pm0.05\), agree with the asymptotic charge
to relative error below \(9.08\times10^{-6}\). Although these scalar
increments are dimensionless, the corresponding changes of
\(\log A\) are only \(10^{-4}\) and \(5\times10^{-5}\).
The zero-coupling equations give zero charge and reproduce a separately
integrated GR mass to relative differences below \(9.0\times10^{-9}\).
These are measured numerical comparisons, not rigorous enclosures of
the continuum solution or bounds on matter-model error.

\subsection{Transfer to a third binary without charge adjustment}

For a massless scalar and a Keplerian orbit, the leading dipole term is
\begin{equation}
 \dot P_b^{\rm dip}=-\frac{4\pi^2G_*\mu_b}{c^3P_b}
       (a_A-a_B)^2\frac{1+e_b^2/2}{(1-e_b^2)^{5/2}}.
 \label{eq:stellar-transfer-20261024}
\end{equation}
The circular limit is \eqref{eq:pulsar-dipole-20261024} after the charge
conversion. The eccentricity factor follows by averaging the squared
relative acceleration: \(\langle r^{-4}\rangle=a_b^{-4}
(1+e_b^2/2)/(1-e_b^2)^{5/2}\), using
\(dt=r^2d\theta/\sqrt{G_{AB}M_ba_b(1-e_b^2)}\).

The additional target J2222--0137 has
\(P_b=2.44576436\) days and \(e_b=0.00038092\).
Guo et al.~\cite{Guo2021J2222}, Table 4, give the DDGR input masses
\(1.820(14)\) and \(1.3153(56)\) in solar units. In that fit an extra
\(\dot P_b\) is a fitted parameter; the masses are not fixed by imposing
that the total observed decay equal the GR quadrupole prediction.
Their Section 7 uses a GR contribution
\(-8.09(5)\times10^{-15}\) and a residual
\(y=(-6.3\pm7.6)\times10^{-15}\).
These are still GR-based conservative timing inputs. Their use here is
a weak-coupling approximation, not a full scalar--tensor refit of arrival
times. The alternative \(1.831(10)\) solar-mass estimate in the same
paper comes from a different combined inference and is not substituted
silently into this baseline.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrr}
\hline
System & \(10^{15}\dot P_b^{\rm dip}\), SLy
 & \(10^{15}\dot P_b^{\rm dip}\), AP4
 & \(10^{15}y\)&\(10^{15}\sigma\)\\\hline
J1738 (2012)&\(-0.13017\)&\(-0.13805\)&\(2.0\)&\(3.7\)\\
J0348 (2013)&\(-1.53344\)&\(-1.29832\)&\(-16.6\)&\(46.32591\)\\
J2222 (2021)&\(-0.17906\)&\(-0.17702\)&\(-6.3\)&\(7.6\)\\\hline
\end{tabular}
\caption{Common-parameter leading-dipole predictions and published
residual summaries. The first two observational inputs are those of
Section~\ref{sec:pulsar-scalar-20261024}; the third is from
Guo et al.~\cite{Guo2021J2222}. No row is a new observation.}
\label{tab:stellar-transfer-20261024}
\end{table}

The predicted dipoles are only \(0.0233\)--\(0.0374\) times the
respective summary standard deviations. They are therefore much smaller
than the quoted observational uncertainties. For a descriptive Gaussian
comparison define
\[
 \Delta\chi_b^2=
 \frac{(y_b-\dot P_b^{\rm dip})^2-y_b^2}{\sigma_b^2}.
\]
Across the two equations of state it is positive for J1738
(\(0.0393\)--\(0.0418\)) and slightly negative for the historical
J0348 and J2222 summaries (absolute values below \(0.039\)). Such small
changes do not identify a scalar signal or discriminate the framework.
All three comparisons are retrospective. Neither the published residual
covariances nor a joint nuisance posterior are reconstructed here.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{stellar_scalar_transfer_20261024.pdf}
\caption{Left: computed neutron-star charge relative to the same fixed
coupling for two prescribed equations of state; markers denote the
input masses. Right: synthetic dipole predictions compared with real
published residuals, each divided by its own quoted standard deviation.
Black bars are one-standard-deviation summary errors. The J0348 comparison
uses the historical 2013 inputs, not the newer GR-derived mass.}
\label{fig:stellar-transfer-20261024}
\end{figure}

The J2222 residual also depends on the Galactic acceleration model.
The models tabulated by Guo et al. give central excesses between
\(-6.8\) and \(-2.6\), in units of \(10^{-15}\), with similar
uncertainties. This variation exceeds the predicted dipole in
Table~\ref{tab:stellar-transfer-20261024}. Rotational corrections,
uncertain stellar interiors, conservative scalar timing effects and
scalar corrections to tensor radiation must also be propagated before
these leading terms are used for precision parameter inference.

\subsection{The newer J0348 result and the direction of the residual}

Saffer et al.~\cite{Saffer2025J0348} report
\(\dot P_b^{\rm obs}=(-2.17\pm0.07)\times10^{-13}\).
Their neutron-star mass \(1.806(37)M_\odot\) and white-dwarf mass
\(0.154(3)M_\odot\) are inferred by combining the optical mass ratio
with the assumption that orbital decay follows GR. Those masses cannot
then be inserted as independent measurements in a test of the same decay
relation. In particular, agreement produced this way is not an additional
confirmation of either GR or the present scalar branch.

For the old optical masses, that paper quotes a GR prediction
\((-2.593\pm0.078)\times10^{-13}\). Direct subtraction of the two
reported values gives
\begin{equation}
 \begin{aligned}
 \delta\dot P_b&=4.23\times10^{-14},\\
 \sigma_\delta&=\sqrt{0.07^2+0.078^2}\times10^{-13}
                =1.04805\times10^{-14}.
 \end{aligned}
 \label{eq:stellar-new0348-20261024}
\end{equation}
The ratio is approximately \(4.04\). This reproduces a comparison of
the published summaries; it is not a joint new-gravity significance.
The kinematic corrections and the old white-dwarf atmosphere and interior
assumptions require consistent reassessment.

The sign already gives useful information. An outgoing positive-energy
scalar dipole has \(\dot P_b^{\rm dip}\le0\). At fixed old masses,
adding it increases the positive difference in
\eqref{eq:stellar-new0348-20261024}; it cannot explain that difference.
The newer mass-model tension is therefore not evidence for this additional
radiation channel. A defensible updated test requires masses constrained
independently of the tested decay, or a joint matter and timing model that
does not reuse a GR-derived mass as an independent input.

\subsection{Matching back to the original common-weight branch}
\label{subsec:stellar-mother-gate-20261024}

The massless example above is not automatically an exact reduction of the
common-weight construction. To see the obstruction, denote its Jordan
scalar by \(\sigma\), write \(F(\sigma)=e^{-b\sigma}\), and put
\(q=bM_{\rm P}\). For the metric scalar--tensor reduction at the stated
vacuum, the canonical normalization and linear elementary-body coupling
are
\begin{equation}
 Z_0=1+\tfrac32q^2,\qquad
 \gamma=\frac{b}{\sqrt{Z_0}},\qquad
 a_0=\frac{\gamma M_{\rm P}}{\sqrt{2}},\qquad
 a_0^2=\frac{q^2}{2+3q^2}.
 \label{eq:stellar-mother-coupling-20261024}
\end{equation}
The elementary weak-source Yukawa strength is \(a_0^2\), not \(a_0\).
This matches a derivative of \(A=F^{-1/2}\) at the vacuum; it does not
make \(\log A\) linear in the canonical scalar at every field value.

Retaining the original Cartan coefficients, the same branch has
\(V_C=3M_{\rm P}^2/\ell^2\), and its vacuum-matched quadratic
coefficient is \(m_J^2=m_\sigma^2+b^2V_C\). In units \(\hbar=c=1\),
\begin{equation}
 (m_\varphi\ell)^2=
 \frac{m_\sigma^2\ell^2+3q^2}{1+3q^2/2}
       =6a_0^2+\frac{m_\sigma^2\ell^2}{Z_0}.
 \label{eq:stellar-mother-mass-20261024}
\end{equation}
This relation concerns the minimally matched branch with those
coefficients. Additional potential matching or additional fields can
change it, but such a change is an extra physical specification.

\begin{proposition}[A necessary common-weight dipole condition]
\label{prop:stellar-mother-gate-20261024}
Assume \(m_\sigma^2\ge0\), a single canonically normalized scalar,
and \eqref{eq:stellar-mother-mass-20261024}. A strictly massless scalar
then has \(a_0=0\). More generally, suppose that the derivative expansion
is used at a specified inverse length \(k_*\) with
\(\ell k_*\le\epsilon\). Propagating leading circular scalar-dipole
radiation at frequency \(\Omega_b\) requires
\begin{equation}
 |a_0|<\frac{\epsilon\Omega_b}{\sqrt{6}\,c k_*}.
 \label{eq:stellar-necessary-gate-20261024}
\end{equation}
This is a necessary condition; it does not imply a nonzero source charge
difference, an observable signal or uniform validity of the derivative
expansion.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:stellar-mother-mass-20261024} implies
\(m_\varphi\ell\ge\sqrt{6}|a_0|\) in natural units. If the mass is
zero, its two nonnegative squared contributions vanish. Restoring units,
set \(\mu_\varphi=m_\varphi c/\hbar\). The circular-dipole threshold
is \(\mu_\varphi<\Omega_b/c\). Hence
\(\sqrt{6}|a_0|\le\mu_\varphi\ell<\Omega_b\ell/c
\le\epsilon\Omega_b/(ck_*)\), which proves the condition.
\end{proof}

Here \(\ell\) is finite and positive. In a family of models, the limit
\(m_\varphi\to0\) by itself does not force \(a_0\to0\) if
\(\ell\to\infty\) simultaneously. The sufficient dimensionless condition
is \(m_\varphi\ell\to0\) in natural units, or fixed finite \(\ell\)
and vanishing physical mass.
Such a joint limit must separately preserve the derivative expansion.
Also, \(m_\sigma=0\) alone leaves
\(m_\varphi\ell=\sqrt{6}|a_0|\); it is not the massless physical-scalar
limit. These are algebraic matching statements, not a proof that a
time-dependent solution dynamically drives its coupling to zero.

For illustration only, choose \(k_*=1/R_{\rm NS}\) using the SLy
benchmark radii and \(\epsilon=0.1\). The necessary upper values of
\(|a_0|\) are approximately
\(3.26\times10^{-10}\), \(1.02\times10^{-9}\), and
\(4.55\times10^{-11}\) for J1738, J0348 and J2222, respectively.
At the benchmark \(a_0=10^{-3}\), radiation would instead require
\(\ell>0.02395\), \(0.006914\), and \(0.1651\) AU, incompatible
with this illustrative stellar derivative-scale requirement.
The radius choice is not a proof that all interior derivatives obey a
uniform remainder bound. It makes the scale assumption and the resulting
incompatibility explicit. In particular, the massless charge table must
not be presented as a prediction of the unaltered minimal Cartan branch.

There is a second matching issue for composite matter. The common weight
also changes gauge coefficients. A scalar-dependent nuclear equation of
state need not reduce to \(S_m[A^2g,\Psi]\) with fixed Jordan masses.
For a zero-temperature fluid with Jordan energy density
\(\varepsilon_J(n_J,x)\), vary \(x\) at fixed Einstein-frame conserved
particle current. Then \(n_J=A^{-3}n_E\), and
\begin{equation}
 \left.\partial_x[A^4\varepsilon_J(A^{-3}n_E,x)]\right|_{n_E}
 =A^4\left[a(x)(\varepsilon_J-3p_J)
       +\left.\partial_x\varepsilon_J\right|_{n_J}\right],
 \label{eq:stellar-composite-source-20261024}
\end{equation}
where \(a(x)=\partial_x\log A\) and
\(p_J=n_J\partial_{n_J}\varepsilon_J-\varepsilon_J\).
The identity follows by the chain rule. The second term is absent in the
benchmark but is generally present when the same scalar changes nuclear
or electromagnetic binding energies. It enters the scalar source and
requires a consistently varied stellar matter model. Assigning a new
effective charge to each observed star does not supply this missing
common matter matching.

\subsection{What the common-parameter calculation establishes}

For a specified action, equation of state and background, the calculation
now determines charges from stellar structure and transfers them across
different binaries without fitting individual charges. It also exhibits
a concrete restriction on using the original mother coefficients in this
channel. Neither step selects \(b\), \(\ell\), the scalar potential or
the nuclear scalar response from independent physical information.

For example, keeping the SLy equation of state and the J1738 input mass
fixed, the alternative couplings \(a_0=5\times10^{-4}\) and
\(a_0=2\times10^{-3}\) give charges approximately
\(3.21538\times10^{-4}\) and \(1.28616\times10^{-3}\), respectively.
The stellar equations are solvable for both. Their existence does not
choose one coupling. The subsequent physical task is to determine the
canonical scalar potential and composition-dependent matter response
from one specified mother action, constrain its remaining parameters
without the target orbital decay, and propagate those same parameters
through the conservative timing and radiative equations. Present
observational compatibility of the conditional benchmark is not evidence
for a uniquely identified mother theory.

\subsection{Radiative thresholds, evanescent fields and static range}
\label{subsec:stellar-threshold-interpretation-20261024}

It is useful to make the propagation restriction explicit rather than
replace it by a qualitative suppression factor. For a stable linear
massive scalar in an asymptotically flat exterior, a Fourier component of
frequency \(\omega>0\) has
\[
 k^2=\frac{\omega^2}{c^2}-\mu_\varphi^2,
 \qquad \mu_\varphi=\frac{m_\varphi c}{\hbar}.
\]
If \(k^2>0\), outgoing waves can carry energy to infinity. For the
leading circular dipole, \(\omega=\Omega_b\), and the flux factor is
\[
 f_b=\left[1-
       \left(\frac{m_\varphi c^2}{\hbar\Omega_b}\right)^2
       \right]_+^{3/2}.
\]
If \(k^2<0\), the steady Fourier component is evanescent:
\(\varphi_\omega\propto e^{-\kappa r}/r\), with
\(\kappa=\sqrt{\mu_\varphi^2-\omega^2/c^2}\). Its time-averaged
outgoing flux at spatial infinity vanishes. The decay exponent depends
on distance through \(\kappa r\); it is not universally
\(m_\varphi c^2/(\hbar\Omega_b)\). The threshold value also has zero
leading flux. Transient signals with broader frequency support require
their own spectral calculation.

The static Yukawa field instead contains \(e^{-\mu_\varphi r}\), with
reduced Compton range \(\lambda_\varphi=1/\mu_\varphi\). This mass-induced
finite range is not a nonlinear screening mechanism. At the three dipole
thresholds, the ranges are approximately \(9.777\), \(2.822\), and
\(67.40\) AU for J1738, J0348 and J2222. Thus a mass just above a binary's
dipole threshold need not correspond to a short range on laboratory
scales.

For fixed \(\ell\) and \(m_\sigma=0\),
\eqref{eq:stellar-mother-mass-20261024} becomes the lower boundary
\[
 m_\varphi c^2=\frac{\sqrt{6}\hbar c}{\ell}|a_0|,
 \qquad
 |a_0|_{\rm cross}=\frac{\ell\Omega_b}{\sqrt{6}c}.
\]
For general \(m_\sigma^2\ge0\) it is a lower bound, and the coupling
crossing is only a necessary condition for an open dipole channel.
Figure~\ref{fig:mother-radiation-gate-20261024} displays this distinction.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{mother_scalar_radiation_gate_20261024.pdf}
\caption{Left: conditional common-weight mass--coupling lower boundaries
at three specified values of \(\ell\); equality assumes \(m_\sigma=0\).
Horizontal lines give the three binary dipole thresholds, and dots mark
intersections within the displayed coupling range. The large values of
\(\ell\) are parameter illustrations, not viable stellar derivative
expansions. Right: the leading circular-dipole propagation factor for
each binary. These are analytic model curves, not measured signals.}
\label{fig:mother-radiation-gate-20261024}
\end{figure}

A closed leading dipole channel does not exclude every binary signature.
An eccentric orbit has harmonics \(n\Omega_b\), and other scalar
multipoles can radiate at their own frequencies. For example,
\(\Omega_b<m_\varphi c^2/\hbar<2\Omega_b\) closes the fundamental
dipole but does not kinematically close a component at \(2\Omega_b\).
Whether such a component is sourced, and whether it is measurable,
requires its amplitude and detector response. Static forces and
conservative orbital changes also remain separate observables. No claim
that all binary signals disappear above one dipole threshold follows.

\section{Composite-matter response and identifiable stellar predictions}
\label{sec:composite-response-20261024}

A comparison across stars becomes predictive only when their scalar
charges follow from the same matter theory. A measured or tabulated
equation of state at one scalar background does not specify its response
to a change of that background. This section identifies the missing
derivatives, gives their linear transfer to stellar charges, and measures
the separation of the preceding benchmark predictions from GR. The
transfer calculation extends the conditional stellar example; it does
not supply a new nuclear equation of state or select a fundamental
coupling. Composite scalar charges and stellar sensitivities have the
established antecedents \cite{DamourDonoghue2010,DamourEspositoFarese1996}.

\subsection{What the mother relation fixes}

Use \(x=\varphi/(\sqrt{2}M_{\rm P})\),
\(a_0=\partial_x\log A|_0\), and
\(\mu_\varphi=m_\varphi c/\hbar\). Thus \(a_0\) is dimensionless
and \(\mu_\varphi\) has units of inverse length. In natural units the
original common-weight relation can be inverted:
\begin{equation}
 \begin{aligned}
 q^2&=\frac{2a_0^2}{1-3a_0^2},\qquad
 Z_0=\frac{1}{1-3a_0^2},\qquad |a_0|<\frac1{\sqrt3},\\
 m_\sigma^2&=
 \frac{\mu_\varphi^2-6a_0^2/\ell^2}{1-3a_0^2}.
 \end{aligned}
 \label{eq:csr-parameter-fibre}
\end{equation}
Here \(m_\sigma\) is also expressed as an inverse length. The sign of
\(q\) agrees with the sign of \(a_0\) under the previously fixed scalar
orientation. For any finite positive \(\ell\), the choices
\(\mu_\varphi\ell\ge\sqrt6|a_0|\) give nonnegative
\(m_\sigma^2\). Consequently the relation restricts a continuous
parameter family. It does not provide a numerical value for \(a_0\),
\(\ell\), or \(\mu_\varphi\). Stability, a controlled derivative
expansion, matter matching, and observations impose further conditions.
Selecting a member using an orbital-decay residual would be calibration,
not a prediction of that residual.

\subsection{From gauge coefficients to a matter derivative}

The distinction between an elementary coupling and a hadronic response
can already be seen in one-loop running. Fix a Jordan-frame reference
scale \(U\) above the top threshold, choose six active quarks there,
and put \(H_U(x)=g_s^{-2}(U,x)\). All reference scales and the
renormalization prescription in the following derivative are held fixed.
With \(b_{N_f}=11-2N_f/3\), continuity of the one-loop inverse
coupling at the three heavy-quark thresholds gives
\begin{equation}
 \begin{aligned}
 \log\Lambda_3={}&\frac79\log U
 -\frac{8\pi^2}{9}H_U
 +\frac{2}{27}\log(m_c m_b m_t)
 -\frac{8\pi^2}{9}\Delta_{\rm fin}.
 \end{aligned}
 \label{eq:csr-qcd-thresholds}
\end{equation}
The logarithms use one fixed reference unit; their dimensionful powers
sum to one, so the exponentiated formula has mass dimension one.
\(\Delta_{\rm fin}\) denotes the net additive finite matching
correction to the inverse coupling; it is zero in the strict one-loop
continuity approximation. To obtain the formula, run successively with
\(b_6=7\), \(b_5=23/3\), \(b_4=25/3\), and \(b_3=9\), and
use \(\log\Lambda_3=\log\mu-8\pi^2g_s^{-2}(\mu)/9\).
The intermediate low scale \(\mu\) cancels.

At the common-weight matching point,
\(\partial_x\log H_U=-2a_0\). Define
\(d_\Lambda=\partial_x\log\Lambda_3|_0\) and
\(\kappa_h^J=\partial_x\log m_{h,J}|_0\). Differentiating
\eqref{eq:csr-qcd-thresholds} yields
\begin{equation}
 d_\Lambda=
 \frac{16\pi^2}{9g_s^2(U,0)}a_0
 +\frac{2}{27}\sum_{h=c,b,t}\kappa_h^J
 -\frac{8\pi^2}{9}\left.\partial_x\Delta_{\rm fin}\right|_0.
 \label{eq:csr-qcd-derivative}
\end{equation}
This is a leading matching relation for the stated particle content.
It is not a nonperturbative determination of nuclear matter. Moving the
reference scale with the scalar adds its scale derivative; crossing a
new threshold changes the formula. Heavy-quark mass slopes, finite
matching terms, light-quark matrix elements and nuclear interactions
must be determined consistently. The equality
\(\partial_x\log H_U=-2a_0\) is imposed at the common-weight
matching scale, not at every scale after running.

At zero temperature, express a thermodynamically complete Jordan energy
density as
\begin{equation}
 \varepsilon_J(n,x)=\Lambda(x)^4
 f\!\left(\frac{n}{\Lambda(x)^3},X_1(x),\ldots,X_s(x)\right),
 \qquad p_J=n\partial_n\varepsilon_J-\varepsilon_J.
 \label{eq:csr-dimensional-EOS}
\end{equation}
Here \(n\) is conserved baryon number per proper volume, and the
dimensionless ratios \(X_p\) include the relevant quark and lepton
mass ratios, electromagnetic coupling and any other independent matter
parameters retained by the approximation. Any additional dimensionful
scale must be represented by a ratio; omitting one would invalidate
this dimensional decomposition. Put
\(d_p=\partial_x\log X_p|_0\) and
\(\mathcal E_p=\partial_{\log X_p}\varepsilon_J|_0\).
At fixed \(n\), the chain rule gives
\begin{equation}
 \left.\partial_x\varepsilon_J\right|_n
   =d_\Lambda(\varepsilon_0-3p_0)+\sum_p d_p\mathcal E_p.
 \label{eq:csr-EOS-derivative}
\end{equation}
Indeed the scale derivative is
\(4\varepsilon_0-3n\partial_n\varepsilon_0
=\varepsilon_0-3p_0\).

Combining this identity with
\eqref{eq:stellar-composite-source-20261024}, at \(A(0)=1\) the
linear matter source is
\begin{equation}
 J_0=(a_0+d_\Lambda)(\varepsilon_0-3p_0)
                  +\sum_p d_p\mathcal E_p.
 \label{eq:csr-total-source}
\end{equation}
The conformal contribution \(a_0\) and the Jordan mass-scale
contribution \(d_\Lambda\) are distinct. Counting the conformal
factor once in \(d_\Lambda\) and again in \(a_0\) would give a
wrong charge. If composition is determined by smooth constrained
chemical equilibrium, the stationary composition terms cancel in the
first derivative at fixed baryon density. This envelope argument
requires composition constraints independent of \(x\); phase changes
require one-sided derivatives or explicit phase matching.

\begin{proposition}[A background equation of state does not identify its scalar source]
\label{prop:csr-EOS-nonidentification}
Let \(\varepsilon_0(n)\) be a differentiable background energy density
on a positive-density interval. For each constant \(d\), define
\begin{equation}
 \varepsilon_d(n,x)=e^{4dx}\varepsilon_0(e^{-3dx}n).
 \label{eq:csr-EOS-counterfamily}
\end{equation}
Every member has the same energy density and pressure at \(x=0\),
but its scalar derivative is
\(d(\varepsilon_0-3p_0)\). Thus background energy and pressure
data alone cannot determine that derivative wherever
\(\varepsilon_0-3p_0\ne0\).
\end{proposition}
\begin{proof}
At \(x=0\), both the energy density and its density derivative agree
with those of \(\varepsilon_0\); hence so does
\(n\partial_n\varepsilon-\varepsilon\). Differentiation with
respect to \(x\) gives
\(d(4\varepsilon_0-3n\partial_n\varepsilon_0)
=d(\varepsilon_0-3p_0)\).
\end{proof}
On a compact density interval, strict local positivity and strict
sound-speed inequalities persist for sufficiently small \(|x|\) by
continuity. This is a counterexample to identification from the
background EOS, not a claim that every member follows from the full
mother action. A completed microscopic matching could select or exclude
members. A second useful response direction is
\(\varepsilon(n,x)=\varepsilon_0(n)+dxm_b n\): its scalar source
changes by \(dm_b n\), whereas its pressure has zero \(x\)
derivative. Here \(m_b\) is a fixed reference baryon rest mass.

\subsection{A linear response map for stellar charges}

To separate matter uncertainty from gravitational propagation, use a
regular GR stellar background
\begin{equation}
 ds^2=-N(r)^2dt^2+\frac{dr^2}{f(r)}+r^2d\Omega^2,
 \qquad f(r)=1-\frac{2\mathfrak m(r)}r>0,
 \qquad N(\infty)=1.
 \label{eq:csr-GR-background}
\end{equation}
In this subsection \(G_*=c=1\), so energy densities have dimension
length\(^{-2}\). Linearize about an unscalarized background with
small source couplings and no matter-induced scalar instability.
Retaining a specified nonnegative scalar mass, the radial equation is
\begin{equation}
 (P x')'-\mu_\varphi^2 W x=4\pi W J_0,
 \qquad P=N r^2\sqrt f,\qquad W=\frac{N r^2}{\sqrt f}.
 \label{eq:csr-radial-operator}
\end{equation}
This follows by writing the covariant scalar wave operator in divergence
form. Metric and fluid backreaction are neglected at this retained
order. A finite matter susceptibility multiplying \(x\), a nonlinear
scalarized branch, or an environment-dependent effective mass changes
the operator and must be included before applying this map.

For a fixed nonnegative \(\mu_\varphi^2\), regularity at the centre
and a vanishing asymptotic field make a solution unique in the
finite-energy decaying class. In fact the difference \(u\) of two
solutions satisfies the homogeneous equation. Multiplication by \(u\)
and integration, with vanishing endpoint term \([Puu']_0^\infty\),
give
\begin{equation}
 \int_0^\infty P(u')^2\,dr
 +\mu_\varphi^2\int_0^\infty Wu^2\,dr=0.
 \label{eq:csr-uniqueness-energy}
\end{equation}
Both terms are nonnegative. For zero mass the remaining constant is
removed by the asymptotic condition. This proves uniqueness, not an
existence or error theorem for an arbitrary singular background.

In the massless case the flux outside the stellar surface is constant.
Define the linear DEF charge by
\(x(r)=-a_A^{\rm lin}\mathfrak M/r+O(r^{-2})\), where
\(\mathfrak M=\mathfrak m(R)\). Integrating
\eqref{eq:csr-radial-operator} gives
\begin{equation}
 a_A^{\rm lin}=\mathcal K_A[J_0],\qquad
 \mathcal K_A[q]=\frac{4\pi}{\mathfrak M}
       \int_0^R\frac{N r^2}{\sqrt f}\,q(r)\,dr.
 \label{eq:csr-charge-kernel}
\end{equation}
The sign agrees with a positive source and a negative asymptotic scalar
field. The same solution satisfies
\(x'=a_A^{\rm lin}\mathfrak M/(r^2f)\) in the exterior, providing
an independent way to compute the charge. The factors of lapse and
proper radial volume cannot be omitted for a compact star.

Consequently the matter-to-charge map is
\begin{equation}
 a_A^{\rm lin}=(a_0+d_\Lambda)C_A^{\rm tr}
                         +\sum_p d_p C_A^p,
 \quad
 C_A^{\rm tr}=\mathcal K_A[\varepsilon_0-3p_0],\quad
 C_A^p=\mathcal K_A[\mathcal E_p].
 \label{eq:csr-charge-response-matrix}
\end{equation}
The same coefficient vector acts on every star. Different masses and
equations of state change the response rows, not the microscopic
coefficients. For a massive scalar, the linear source decomposition
remains useful, but one must solve
\eqref{eq:csr-radial-operator} with the decaying massive exterior and
use its correctly normalized transfer function. There is no nonzero
massless \(1/r\) asymptotic charge to extract in that case.

\subsection{Computed response rows and finite-coupling checks}

Using the same Read EOS inputs \cite{Read2009EOS} and target masses as the
preceding stellar calculation, we integrate the GR equations together
with the two source responses
\(q_{\rm tr}=\varepsilon_0-3p_0\) and \(q_b=m_b n\).
The latter is a basis direction for a rest-energy perturbation, not an
assigned quark or nuclear sensitivity. Hydrostatic balance implies
\(N(r)=\sqrt{f(R)}e^{-h(r)}\), where
\(h=\int_0^p dp/(\varepsilon+p)\). This identity normalizes the
lapse without a second lapse shooting problem.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{llrrr}
\toprule
System & EOS & \(M/M_\odot\) & \(C_A^{\rm tr}\) & \(C_A^b\)\\
\midrule
J1738 & SLy & 1.4661 & 0.643076 & 0.777694\\
J1738 & AP4 & 1.4661 & 0.632443 & 0.773384\\
J0348, historical & SLy & 2.0124 & 0.336327 & 0.600851\\
J0348, historical & AP4 & 2.0124 & 0.389323 & 0.637891\\
J2222 & SLy & 1.8200 & 0.493724 & 0.691873\\
J2222 & AP4 & 1.8200 & 0.496616 & 0.697720\\
\bottomrule
\end{tabular}
\caption{Calculated dimensionless response coefficients on GR
backgrounds. These are model outputs, not observed stellar charges.
The two columns respond to different common matter derivatives.}
\label{tab:csr-response-rows}
\end{table}

The cold white-dwarf model gives trace coefficients approximately
\(0.999970\), \(0.999972\), and \(0.998566\) for the three
companion masses. Across all nine configurations, the volume-integral
and exterior-flux trace coefficients differ by at most
\(3.35\times10^{-11}\); the largest change between the two numerical
integration methods is \(1.50\times10^{-9}\). These comparisons
measure floating-point agreement, not a rigorous enclosure or a
nuclear uncertainty.

The largest difference between \(C_A^{\rm tr}\) and the previous
nonlinear charge divided by \(a_0=10^{-3}\) is
\(5.3883\times10^{-6}\), for the heavier SLy star. Reducing the
coupling to \(5\times10^{-4}\) reduces that difference to
\(1.3489\times10^{-6}\). The approximately fourfold reduction is
consistent with the quadratic correction to the charge divided by
\(a_0\) on this symmetric constant-coupling branch. It must not be
reported as an integration error. The computation supplies response
rows but leaves the actual nuclear derivatives \(\mathcal E_p\)
and their common coefficients to microscopic matching.

\subsection{How much separation do the current predictions provide?}

Before interpreting agreement as support, compare the sizes of the
predicted differences with the measurement errors. Consider two simple
Gaussian hypotheses with means \(f_0,f_1\) and a common known positive
covariance \(\Sigma\). Their mean separation and relative entropy are
\begin{equation}
 D^2=(f_1-f_0)^\top\Sigma^{-1}(f_1-f_0),\qquad
 D_{\rm KL}(P_1\Vert P_0)=\tfrac12D^2.
 \label{eq:csr-gaussian-distance}
\end{equation}
Whitening the data and projecting onto the mean difference reduces
the optimal likelihood-ratio test to two unit-variance normal variables
whose means are separated by \(D\). With equal prior probabilities,
its minimum average classification error is
\(\Phi(-D/2)\), where \(\Phi\) is the standard normal cumulative
distribution function. This is a design property of the two specified
distributions, not a significance assigned to the observed residual.

For the three historical summaries, take the quoted marginal errors as
independent and hold the masses and EOS fixed. Using the preceding
massless \(a_0=10^{-3}\) predictions gives
\begin{equation}
 \begin{array}{c|ccc}
 \text{comparison}&D&D_{\rm KL}&\Phi(-D/2)\\ \hline
 \text{SLy benchmark versus GR}&0.053745&0.0014443&0.48928\\
 \text{AP4 benchmark versus GR}&0.052153&0.0013600&0.48960\\
 \text{SLy versus AP4 benchmarks}&0.005510&0.00001518&0.49890
 \end{array}
 \label{eq:csr-distances}
\end{equation}
Thus these declared predictions are nearly indistinguishable with this
summary error model. Uniformly reducing all three errors by a factor
of about 93 or 96, while holding the respective signals fixed, would
give \(D=5\) against GR. That conditional scaling is neither a
forecast of achievable precision nor an observed five-standard-deviation
detection. It also does not turn the massless benchmark into the
original minimal mother branch. Correlated errors, EOS uncertainty,
revised masses and a complete timing likelihood must be treated before
a physical inference.

For completeness, if freely fitted linear nuisance shifts span the
columns of a whitened matrix \(B\), profiling those shifts replaces a
whitened mean difference \(z\) by
\begin{equation}
 z_\perp=(I-BB^+)z,\qquad
 D_{\rm prof}^2=\|z_\perp\|^2\le\|z\|^2,
 \label{eq:csr-nuisance-projection}
\end{equation}
where \(B^+\) is the Moore--Penrose inverse. The inequality follows
because \(BB^+\) is an orthogonal projection. Constrained nuisance
parameters and independent calibration information require their actual
likelihood; they are not represented by an arbitrary projection.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{composite_stellar_response_20261024.pdf}
\caption{Left: computed neutron-star response rows for a trace source
and a rest-energy source. Right: conditional Gaussian separations of the
previous fixed benchmark predictions using three historical timing
summaries. The panels show calculated response and design quantities;
neither panel presents a newly detected fifth force.}
\label{fig:csr-responses}
\end{figure}

\subsection{Prediction, calibration, and distinguishability}

An operational prediction can use externally calibrated parameters;
they need not all be parameter-free constants. What is essential is
that the target data are not reused to choose its coupling, matter
derivatives or nuisance adjustment. A suitable sequence fixes one
matched action and its parameter family, determines the common matter
response from independent inputs, and freezes the resulting parameter
distribution before examining the target. Propagating that distribution
through the stellar and timing equations gives a predictive distribution
without a new source-charge fit. Previously inspected public targets
remain retrospective comparisons.

Distinctiveness requires an additional test. A competing scalar theory
with the same matched effective action, state preparation, background
conditions and measurement model has the same observable probabilities
at the retained order. No experiment confined to those observables can
identify which larger construction motivated that identical action.
The mother framework therefore needs additional independently derived
restrictions across coefficients, scales or channels. Its mass--coupling
relation is one conditional restriction, but an allowed parameter
family containing arbitrarily small couplings need not be separated
from GR by a positive minimum signal. The response map above states
precisely which remaining physical inputs are needed to turn the
conditional stellar calculation into a stronger prediction.

\section{Common-weight response, stellar balance, and a conditional radiation envelope}
\label{sec:common-weight-envelope-20261024}

A scalar radiation calculation involves three different questions. The
action fixes the field normalization and the elementary coupling. The
matter model and stellar boundary problem determine the source response.
The orbit and propagation law then determine which part of that response
can radiate. Increasing an elementary coupling need not increase the
observable signal when the same parameter also increases the scalar mass.
We make this competition explicit for the original common-weight branch.
We first derive its nonlinear conformal coupling, then give the static
fluid equations and a scalar-response error bound, and finally combine
the mass relation with the leading circular dipole formula. The resulting
bound is conditional on a specified source-response bound; a tabulated
background equation of state does not provide that missing input.

\subsection{The nonlinear canonical coupling of the metric branch}

Use natural units in this subsection. To keep field dimensions explicit,
write the relevant Jordan-frame terms as
\begin{equation}
 \begin{aligned}
 S_J&=\int\sqrt{-g_J}\left[
 \frac{M_{\rm P}^2}{2}F(\sigma)R_J
 -\frac12g_J^{\mu\nu}\partial_\mu\sigma\partial_\nu\sigma
 -V_J(\sigma)\right]d^4z+S_{m,J},\\
 F(\sigma)&=e^{-b\sigma}.
 \end{aligned}
 \label{eq:cwe-Jordan-action}
\end{equation}
Here \(\sigma\) has mass dimension one, \(b\) has inverse mass
dimension, and \(M_{\rm P}^{-2}=8\pi G_*\). If an earlier
information coordinate \(s\) is dimensionless and has a constant
kinetic coefficient \(K_s^2\), this convention means
\(\sigma=K_s s\) and \(b\sigma=(bK_s)s\). Changing that kinetic
coefficient changes the canonical map; the formula below assumes the
unit Jordan kinetic term in \eqref{eq:cwe-Jordan-action}. We use the
metric, rather than an independent Palatini, conformal transformation.

With \(g_E=F g_J\), the Jordan metric is \(g_J=A^2g_E\),
where \(A=F^{-1/2}\). The curvature transformation and the original
scalar kinetic term give, respectively, the two terms in
\begin{equation}
 \begin{aligned}
 \left(\frac{d\varphi}{d\sigma}\right)^2
 &=Z(\sigma),\\
 Z(\sigma)&=F^{-1}+\frac32M_{\rm P}^2
       \left(\frac{F'}F\right)^2
 =e^{b\sigma}+\frac32q^2,\\
 q&=bM_{\rm P},\qquad
 x=\frac{\varphi}{\sqrt2M_{\rm P}}.
 \end{aligned}
 \label{eq:cwe-canonical-map}
\end{equation}
Choose the positive square root and set \(x=0\) at \(\sigma=0\).
Then \(Z>0\), so the map is locally invertible everywhere on this
real scalar branch. The dimensionless conformal coupling and its slope are
\begin{equation}
 a(x)=\partial_x\log A=\frac{q}{\sqrt{2Z}},\qquad
 \beta(x)=\partial_x a=-\frac{q^2e^{b\sigma}}{2Z^2}.
 \label{eq:cwe-coupling-slope}
\end{equation}
Indeed \(\partial_x\sigma=\sqrt2M_{\rm P}/\sqrt Z\),
and differentiating \(q(2Z)^{-1/2}\) gives the second expression.
This calculation keeps the field-dependent normalization; replacing
\(Z(\sigma)\) by \(Z(0)\) before differentiating would lose that term.

\begin{proposition}[A conformal-slope bound for the specified branch]
\label{prop:cwe-beta-bound}
For \eqref{eq:cwe-Jordan-action} with the canonical convention
\eqref{eq:cwe-canonical-map},
\begin{equation}
 -\frac1{12}\le\beta(x)\le0,\qquad
 \beta_0=-a_0^2(1-3a_0^2),\qquad |a_0|<\frac1{\sqrt3}.
 \label{eq:cwe-beta-bound}
\end{equation}
These are restrictions on the conformal coupling, not a stability
theorem for arbitrary composite matter.
\end{proposition}
\begin{proof}
Put \(E=e^{b\sigma}>0\). Direct completion of the square yields
\begin{equation}
 \beta+\frac1{12}
 =\frac{(E-3q^2/2)^2}{12(E+3q^2/2)^2}\ge0.
 \label{eq:cwe-beta-square}
\end{equation}
The upper bound follows from \eqref{eq:cwe-coupling-slope}.
At \(\sigma=0\), \(a_0^2=q^2/(2+3q^2)\) and
\(1-3a_0^2=(1+3q^2/2)^{-1}\). Their product gives the
stated value of \(-\beta_0\). The strict range of \(a_0\)
holds for finite real \(q\).
\end{proof}

Thus the preceding constant-coupling massless example, which used
\(\beta_0=0\) at nonzero \(a_0\), is a different conditional
matter branch. At very small coupling its difference from the present
conformal slope can be perturbatively small, but it is not an exact
identification. Moreover, the total matter derivative in
\eqref{eq:stellar-composite-source-20261024} contains explicit Jordan
responses. Its second derivative, including composition relaxation,
can alter the scalar perturbation operator. The bound on \(\beta\)
therefore cannot exclude every matter-induced scalar instability.

\subsection{A consistent massive scalar--fluid boundary problem}

State the action before specifying stellar equilibrium. With a
zero-temperature, isentropic conserved baryon current, use
\begin{equation}
 S_E=\frac1{16\pi G_*}\int\sqrt{-g}
 \left[R-2(\partial x)^2-4\mathcal V(x)\right]d^4z+S_m[g,x].
 \label{eq:cwe-Einstein-action}
\end{equation}
The canonical physical potential is
\(U_E=2M_{\rm P}^2\mathcal V\). In natural units,
\(U_{E,\varphi\varphi}(0)=\mathcal V_{xx}(0)=\mu_\varphi^2\).
Define the Einstein-frame fluid variables at fixed conserved number by
\begin{equation}
 \begin{aligned}
 n_J&=A^{-3}n_E,&
 \mathcal E(n_E,x)&=A^4\varepsilon_J(n_J,x),\\
 \mathcal P&=n_E\mathcal E_{n_E}-\mathcal E=A^4p_J,&
 \mathcal J&=\left.\mathcal E_x\right|_{n_E}
 =A^4\left[a(\varepsilon_J-3p_J)
       +\left.\varepsilon_{J,x}\right|_{n_J}\right].
 \end{aligned}
 \label{eq:cwe-fluid-source}
\end{equation}
The two contributions in the last expression have different origins:
the first changes volume and energy units through the conformal metric;
the second changes the Jordan matter theory itself.

Varying \eqref{eq:cwe-Einstein-action} gives
\(\Box x=\mathcal V_x+4\pi G_*\mathcal J\). The diffeomorphism
identity gives \(\nabla_\mu T_m^{\mu\nu}=-\mathcal J\nabla^\nu x\);
the scalar carries the opposite exchange. In geometrized units
\(G_*=c=1\), set
\begin{equation}
 ds^2=-e^{\nu(r)}dt^2+f(r)^{-1}dr^2+r^2d\Omega^2,
 \qquad f=1-\frac{2\mathfrak m}r,\qquad \psi=x'.
 \label{eq:cwe-static-metric}
\end{equation}
The static equations are
\begin{equation}
 \begin{aligned}
 \mathfrak m'&=4\pi r^2\mathcal E
                  +\frac12r^2f\psi^2+r^2\mathcal V,\\
 \frac{\nu'}2&=\frac{\mathfrak m+4\pi r^3\mathcal P-r^3\mathcal V}
                       {r^2f}+\frac12r\psi^2,\\
 \left(e^{\nu/2}r^2\sqrt f\,\psi\right)'
   &=\frac{e^{\nu/2}r^2}{\sqrt f}
                  (\mathcal V_x+4\pi\mathcal J),\\
 \mathcal P'&=-(\mathcal E+\mathcal P)\frac{\nu'}2-\mathcal J\psi,\\
 N_b'&=\frac{4\pi r^2n_E}{\sqrt f}.
 \end{aligned}
 \label{eq:cwe-massive-fluid-system}
\end{equation}
The first two equations are the independent temporal and radial metric
equations. The third retains the exact radial volume and lapse factors.
The fourth follows from the radial matter exchange law, and the fifth
counts baryons on a static proper-volume slice. Energy densities and
\(\mathcal V\) have geometrized dimension length\(^{-2}\),
\(\psi\) has dimension length\(^{-1}\), and \(\mathfrak m\)
has dimension length. Every term in each equation has the corresponding
dimension. A physical EOS must be converted using the same \(G_*\)
and matter-frame convention throughout.

There is a useful independent derivation of the pressure equation.
For an isentropic fluid the local chemical potential is
\(\mathcal E_{n_E}\), and equilibrium implies
\((e^{\nu/2}\mathcal E_{n_E})'=0\). Differentiating
\(\mathcal P=n_E\mathcal E_{n_E}-\mathcal E\) gives
\(\mathcal P'=n_E(\mathcal E_{n_E})'-\mathcal J\psi\).
Since \(n_E\mathcal E_{n_E}=\mathcal E+\mathcal P\), this is
the fourth line of \eqref{eq:cwe-massive-fluid-system}. In Jordan
variables the same equation becomes
\begin{equation}
 p_J'=-(\varepsilon_J+p_J)\left(\frac{\nu'}2+a\psi\right)
       -\left.\varepsilon_{J,x}\right|_{n_J}\psi.
 \label{eq:cwe-Jordan-pressure}
\end{equation}
To verify the conversion, differentiate \(\mathcal P=A^4p_J\),
substitute \eqref{eq:cwe-fluid-source}, and combine
\(a(\varepsilon_J-3p_J)+4ap_J=a(\varepsilon_J+p_J)\).
Dropping the explicit derivative in
\eqref{eq:cwe-Jordan-pressure} is justified only for a matter model
with that derivative zero.

For finite central density and scalar value, regularity gives
\begin{equation}
 \begin{aligned}
 \mathfrak m(r)&=\frac{4\pi\mathcal E_c+\mathcal V_c}{3}r^3+O(r^5),\\
 \psi(r)&=\frac{\mathcal V_{x,c}+4\pi\mathcal J_c}{3}r+O(r^3),\\
 N_b(r)&=\frac{4\pi n_{E,c}}3r^3+O(r^5).
 \end{aligned}
 \label{eq:cwe-central-data}
\end{equation}
At a free surface use the correct vanishing-pressure condition and
continue through the scalar exterior. Asymptotic flatness at \(x=0\)
requires \(\mathcal V(0)=\mathcal V_x(0)=0\). A nonzero
cosmological background instead requires a matched local exterior.
A material interface or phase transition requires its own junction and
chemical-equilibrium conditions.

The equations specify a common massive-fluid model once
\(\varepsilon_J(n_J,x)\), \(A(x)\), \(\mathcal V(x)\) and the
boundary data are supplied. They do not by themselves determine the
missing nuclear derivatives. Nor does positive sound speed alone prove
stability of the coupled scalar--fluid configuration. A massless
sensitivity derivative must hold \(N_b\), rather than a
scalar-dependent mass \(m_b(x)N_b\), fixed. For a massive potential
that pins the asymptotic vacuum, the physically relevant response must
instead be defined by its specified external field or retarded transfer
problem; an arbitrary variation of a constant asymptotic scalar need
not remain a solution.

\subsection{Coercivity and an explicit static-response error bound}

The scalar source can be small while its response is large near an
unstable or nearly neutral mode. To expose this dependence, fix a regular
GR background and a prescribed scalar susceptibility \(\chi(r)\).
Linearization at fixed background matter gives
\(\mathcal J=J_0+\chi x\). With
\(P=Nr^2\sqrt f\) and \(W=Nr^2/\sqrt f\), the equation on
\(0<r<L\) is
\begin{equation}
 \begin{aligned}
 \mathscr L u&:=-(Pu')'+W\kappa u=\mathcal F,\\
 \kappa&=\mu_\varphi^2+4\pi\chi,\qquad \mathcal F=-4\pi WJ_0,\\
 P(L)u'(L)&+h u(L)=0.
 \end{aligned}
 \label{eq:cwe-response-operator}
\end{equation}
The positive coefficient \(h\) is a specified exterior response map.
It must be computed from the same decaying exterior when that exterior
is curved. In a flat vacuum exterior, \(h=L^2(\mu_\varphi+1/L)\).
The susceptibility here is prescribed on a fixed background; eliminating
fluid or composition perturbations generally changes this operator.

\begin{proposition}[A residual estimate for a coercive radial response]
\label{prop:cwe-response-certificate}
Assume \(P\) and \(W\) are bounded above and below by positive
constant multiples of \(r^2\), \(\kappa\) is bounded,
\(\kappa\ge\kappa_0>0\), and \(h>0\). Use the radial energy
space obtained by completing smooth regular radial functions in the norm
\begin{equation}
 \|v\|_B^2=\int_0^L\left[P(v')^2+W\kappa v^2\right]dr+h v(L)^2.
 \label{eq:cwe-response-energy}
\end{equation}
For \(\int_0^L\mathcal F^2/W\,dr<\infty\),
\eqref{eq:cwe-response-operator} has a unique weak solution in this
space. Let \(\widetilde u\) be a smooth approximation with the
regular central endpoint term zero. Assume that its flux is absolutely
continuous on each material interval, that the weighted residual below
is finite, and that there are no interface flux jumps. Define
\begin{equation}
 \begin{aligned}
 \mathcal R&=\mathcal F+(P\widetilde u')'-W\kappa\widetilde u,\\
 \eta&=-P(L)\widetilde u'(L)-h\widetilde u(L),\\
 \delta^2&=\frac1{\kappa_0}\int_0^L\frac{\mathcal R^2}{W}dr
                            +\frac{\eta^2}{h}.
 \end{aligned}
 \label{eq:cwe-computable-residual}
\end{equation}
Then
\begin{equation}
 \|u-\widetilde u\|_B\le\delta,\qquad
 |u(L)-\widetilde u(L)|\le\frac{\delta}{\sqrt h},\qquad
 \left|\int_0^LW\zeta(u-\widetilde u)dr\right|
       \le\frac{\|\zeta\|_{L^2(W)}}{\sqrt{\kappa_0}}\delta.
 \label{eq:cwe-output-error}
\end{equation}
The last inequality assumes \(\zeta\in L^2(Wdr)\).
\end{proposition}
\begin{proof}
The symmetric bilinear form associated with
\eqref{eq:cwe-response-energy} is coercive and continuous in this
energy space. The source functional is continuous by weighted
Cauchy--Schwarz and \(\kappa\ge\kappa_0\), so the
Lax--Milgram theorem gives existence and uniqueness. Integration by
parts shows that the error \(e=u-\widetilde u\) satisfies
\begin{equation}
 B[e,v]=\int_0^L\mathcal R v\,dr+\eta v(L).
 \label{eq:cwe-error-identity}
\end{equation}
Applying Cauchy--Schwarz to the two displayed residual terms together
gives
\[
 |B[e,v]|\le\delta
 \left(\kappa_0\int_0^LWv^2dr+h v(L)^2\right)^{1/2}
 \le\delta\|v\|_B.
\]
Set \(v=e\) and divide by \(\|e\|_B\) when nonzero. The
boundary and volume readout bounds then follow directly from the two
positive terms in the norm.
\end{proof}

The assumptions are sufficient, not necessary. A zero-mass operator can
still be coercive by a radial Poincar\'e inequality and the exterior
boundary term, but the particular \(1/\kappa_0\) estimate above does
not cover that case. If the susceptibility is negative, a lower bound
on the full operator, rather than the scalar mass alone, is needed.
Approach to a zero eigenvalue can make a small residual compatible with
a large field error. A comparable estimate for the coupled fluid problem
requires its full linearized operator. Likewise, the static estimate
is not a certificate for a response at nonzero orbital frequency.

\subsection{Boundary control when the scalar potential is not positive}
\label{subsec:radial-boundary-coercivity-20261105}

A light scalar need not have a strictly positive local restoring term.
Matter can also contribute a negative susceptibility. In either case,
the preceding estimate based on \(\kappa_0>0\) may cease to apply even
though the exterior boundary still controls a static response. Physically,
the exterior is part of the field problem: fixing its decaying solution
prevents an arbitrary constant interior shift. The following estimate
makes this mechanism explicit before a response is interpreted as a large
stellar charge.

Write \(R>0\) for the outer radius. Suppose that \(P\) and \(W\) are
bounded above and below by positive multiples of \(r^2\), and retain
constants \(P\geq p_-r^2\) and \(W\leq w_+r^2\). Let \(h>0\)
be the exterior boundary coefficient and define
\begin{equation}
 E_0[v]=\int_0^R P(v')^2\,dr+h v(R)^2,\qquad
 C_P=w_+\left(\frac{R^3}{3h}+\frac{R^2}{6p_-}\right).
 \label{eq:radial-boundary-budget-20261105}
\end{equation}
The energy space is the completion of smooth regular radial functions in
\(E_0^{1/2}\). In these definitions \(C_P\) has the dimensions of an
inverse potential coefficient; when \(P,W\) have the usual radial
normalization, it has dimensions of length squared.

\begin{proposition}[A boundary-controlled response estimate]
\label{prop:radial-boundary-coercivity-20261105}
Assume that the bounded potential satisfies \(\kappa\geq-K\), with
\(K\geq0\), and that \(\gamma=1-KC_P>0\). Then
\begin{equation}
 \int_0^R Wv^2\,dr\leq C_PE_0[v],\qquad
 B[v,v]:=E_0[v]+\int_0^R W\kappa v^2\,dr
                         \geq\gamma E_0[v].
 \label{eq:radial-boundary-coercivity-20261105}
\end{equation}
For a source with \(\int_0^R\mathcal F^2/W\,dr<\infty\), the radial
equation with boundary condition \(Pu'(R)+hu(R)=0\) has a unique weak
solution in this space. For a smooth approximation \(\widetilde u\),
let \(\mathcal R\) and \(\eta\) be the interior and boundary residuals
of Eq.~\eqref{eq:cwe-computable-residual}, with the regular central flux
term zero. The flux \(P\widetilde u'\) is assumed absolutely continuous
on each smooth material interval, and the displayed weighted residual
norm must be finite. In the estimate as stated there are no interface
flux jumps; when such jumps occur their trace functionals must be added.
Put
\begin{equation}
 a_R=\left(\int_0^R\frac{\mathcal R^2}{W}\,dr\right)^{1/2},\qquad
 \delta_B=\frac{\sqrt{C_P}\,a_R+|\eta|/\sqrt h}{\sqrt\gamma}.
 \label{eq:radial-boundary-residual-20261105}
\end{equation}
Then, for \(e=u-\widetilde u\),
\begin{equation}
 \|e\|_B\leq\delta_B,\qquad
 |e(R)|\leq\frac{\delta_B}{\sqrt{\gamma h}},\qquad
 \|e\|_{L^2(W)}\leq\sqrt{C_P/\gamma}\,\delta_B.
 \label{eq:radial-boundary-output-20261105}
\end{equation}
\end{proposition}
\begin{proof}
For a smooth regular \(v\), write \(v(r)=v(R)-\int_r^R v'(s)\,ds\).
Weighted Cauchy--Schwarz gives
\[
 |v(r)-v(R)|^2\leq
 \frac1{p_-}\left(\frac1r-\frac1R\right)
              \int_0^R P(v')^2\,ds.
\]
The apparent singularity at zero is integrable against \(r^2dr\).
Since \(\int_0^R(r-r^2/R)\,dr=R^2/6\), the triangle inequality in
\(L^2(Wdr)\) yields
\[
 \|v\|_{L^2(W)}
 \leq\sqrt{\frac{w_+R^3}{3h}}\,\sqrt h\,|v(R)|
   +\sqrt{\frac{w_+R^2}{6p_-}}
                    \left(\int_0^R P(v')^2\,dr\right)^{1/2}.
\]
Cauchy--Schwarz for these two terms proves the first inequality in
Eq.~\eqref{eq:radial-boundary-coercivity-20261105}. Density extends it
to the completed energy space. The lower bound \(\kappa\geq-K\)
then proves the second inequality. Boundedness of \(\kappa\) makes
\(B\) continuous in \(E_0^{1/2}\), and the source is a continuous
functional by the first inequality. Lax--Milgram gives the asserted
weak solution.

The residual identity remains
\(B[e,v]=\int_0^R\mathcal R v\,dr+\eta v(R)\). Hence
\[
 |B[e,v]|\leq
 \left(\sqrt{C_P}\,a_R+\frac{|\eta|}{\sqrt h}\right)\sqrt{E_0[v]}
 \leq\delta_B\|v\|_B.
\]
Taking \(v=e\) proves the energy estimate, with the zero-error case
immediate. The boundary and weighted-volume estimates follow from
\(B[e,e]\geq\gamma E_0[e]\).
\end{proof}

The sufficient condition \(KC_P<1\) is not a necessary stability
criterion. Its failure means that this estimate is inconclusive.
For piecewise smooth coefficients, a discontinuity of the approximate
flux contributes an interface term to the residual functional; such a
term must be retained rather than absorbed into a smooth volume residual.
More explicitly, let \(r_j\in(0,R)\) be finitely many interfaces and
assume that \(\widetilde u\) is continuous there. Write
\(q_j=[P\widetilde u']_{r_j^-}^{r_j^+}\), with the right limit minus
the left limit. Integration by parts on each interval gives
\[
 B[e,v]=\int_0^R\mathcal R v\,dr+\eta v(R)+\sum_j q_jv(r_j).
\]
The same weighted Cauchy--Schwarz argument, now applied before radial
integration, gives
\[
 |v(r_j)|\leq C_j\sqrt{E_0[v]},\qquad
 C_j^2=\frac1h+\frac1{p_-}\left(\frac1{r_j}-\frac1R\right).
\]
Thus the bounds in Eq.~\eqref{eq:radial-boundary-output-20261105}
remain valid when \(\delta_B\) is replaced by
\begin{equation}
 \delta_{B,\mathrm{int}}=
 \frac{\sqrt{C_P}\,a_R+|\eta|/\sqrt h+\sum_j|q_j|C_j}{\sqrt\gamma}.
 \label{eq:radial-interface-residual-20261105}
\end{equation}
Here the volume residual is evaluated within the individual intervals.
A physical surface source would change the prescribed jump condition
and must be included in \(q_j\) as a jump residual. This extension
makes the interface contribution explicit for piecewise material models.

An exact example shows why the extra term is necessary. Take
\(P=W=r^2\), \(R=h=1\), \(\kappa=\mathcal F=0\), and
\(0<a<1\). The true solution is zero. Define a continuous approximation
by \(\widetilde u(r)=1\) for \(r\leq a\) and
\(\widetilde u(r)=a/r\) for \(r\geq a\). Both volume residuals and
the outer boundary residual vanish, but the interface flux jump is
\(q=-a\). Direct integration gives
\[
 E_0[\widetilde u]=a,\qquad \widetilde u(1)=a,\qquad
 C_a^2=1/a,\qquad |q|C_a=\sqrt a.
\]
Omitting the interface term would give the false error bound zero.
Including it recovers the exact energy-error norm in this example.

\subsubsection{The matter derivative at fixed conserved number}

To connect the estimate to a specified scalar branch, consider the
conditional matter model \(\varepsilon_J=\varepsilon_J(n_J)\), with
no explicit Jordan-frame scalar dependence. At \(A(0)=1\), use
\(n_J=A^{-3}n_E\), \(a=\partial_x\log A\),
\(\beta=\partial_xa\), and the causal barotropic sound-speed ratio
\(c_s^2=dp_J/d\varepsilon_J\). The trace source is
\(\mathcal J=A^4a(\varepsilon_J-3p_J)\).
Holding \(n_E\) fixed gives
\(\partial_xn_J=-3an_J\), while the isentropic first law gives
\(n_J\varepsilon_{J,n_J}=\varepsilon_J+p_J\) and
\(n_Jp_{J,n_J}=c_s^2(\varepsilon_J+p_J)\). Therefore
\begin{align}
 \chi_0:=\left.\partial_x\mathcal J\right|_{n_E,x=0}
 &=(\beta_0+4a_0^2)(\varepsilon_J-3p_J)
       -3a_0^2(1-3c_s^2)(\varepsilon_J+p_J)\notag\\
 &=\beta_0(\varepsilon_J-3p_J)
       +a_0^2\{\varepsilon_J-15p_J+9c_s^2(\varepsilon_J+p_J)\}.
 \label{eq:fixed-number-susceptibility-20261105}
\end{align}
Holding \(n_J\) fixed instead would omit the second term in the first
line and would describe a different perturbation. For the common-weight
conformal branch, \(\beta_0=-a_0^2(1-3a_0^2)\) is inserted at this
stage; it is not replaced by zero. Explicit scalar dependence of nuclear
or binding energies would add further derivatives. The displayed formula
does not determine those additional physical responses.

For a fixed GR background with nonnegative density and pressure and
\(0\leq c_s^2\leq1\), a useful conservative bound is
\[
 |\chi_0|\leq |\beta_0|(\varepsilon_J+3p_J)
                   +a_0^2(10\varepsilon_J+24p_J).
\]
If density and pressure decrease outwards, their central values bound
the right-hand side. With \(\kappa=\mu_\varphi^2+4\pi\chi_0\)
and \(\mu_\varphi^2\geq0\), this supplies an explicit \(K\).
This frozen-density operator is one component of the stellar response;
eliminating fluid and metric perturbations changes the full operator.

\subsubsection{A computable exterior bound and numerical illustrations}

For a GR star in geometrized units, let \(M\) and \(R\) be its mass
and radius, and let \(h_c\) be its central fluid enthalpy. If
\(f_-=1-8\pi\varepsilon_cR^2/3>0\), monotonicity of the density
implies \(f(r)\geq f_-\). Hydrostatic balance gives
\(N_c=N_Re^{-h_c}\), where \(N_R=\sqrt{1-2M/R}\). Consequently
one may take
\[
 p_-=N_c\sqrt{f_-},\qquad w_+=N_R/\sqrt{f_-}.
\]
In the massless Schwarzschild exterior the decaying static solution is
proportional to \(\log(1-2M/r)\), so its boundary coefficient is
\(h_0=-2M/\log(1-2M/R)>0\). Adding a nonnegative exterior mass
potential increases the minimum exterior energy for a fixed surface
value, and hence its boundary coefficient is at least \(h_0\).
Using \(h_0\) in \(C_P\) is therefore conservative. This comparison
does not set the physical mass of a nonzero-coupling common-weight branch
to zero.

For numerical GR stars of mass \(1.4661M_\odot\), the retained SLy
and AP4 EOS approximations give \(C_P\simeq370.94\) and
\(269.53\,\mathrm{km}^2\), respectively. At \(a_0=10^{-3}\) and
the common-weight value of \(\beta_0\), the resulting margins
\(1-KC_P\) are approximately \(0.9999443\) and \(0.9999583\).
These values illustrate the size of the sufficient margin under the
stated matter assumptions. The background integrations have not been
enclosed by interval arithmetic, so the displayed decimal margins are
numerical illustrations of the analytic estimate, not validated error
bounds for observed stars or a proof of coupled stellar stability.

An exact rational calculation tests the residual estimate without that
background uncertainty. On \(0<r<1\), take \(P=W=r^2\), \(h=1\),
\(\mathcal F=-3r^2\), and \(\kappa=-s\). Then \(C_P=1/2\) and
\(\gamma=1-s/2>0\) for \(0\leq s<2\). The exact solution is
\begin{equation}
 u_s(r)=\frac3s\left[1-
          \frac{\sin(\sqrt{s}\,r)}{\sqrt{s}\,r\cos\sqrt{s}}\right]
 \quad(s>0),\qquad u_0(r)=\frac{r^2-3}{2}.
 \label{eq:negative-potential-example-20261105}
\end{equation}
The central quotient has its continuous value. Direct differentiation
verifies the equation and \(u_s'(1)+u_s(1)=0\). The first homogeneous
zero mode actually occurs at \(s=\pi^2/4\); the sufficient threshold
\(s<2\) is deliberately conservative.

For \(\widetilde u=\sum_i c_i r^{2i}\), the Galerkin matrix and
right-hand side are
\[
 M_{ij}=\frac{4ij}{2i+2j+1}-\frac{s}{2i+2j+3}+1,
 \qquad f_i=-\frac3{2i+3}.
\]
At rational \(s\), solving this finite system and integrating the
polynomial residual use exact rational arithmetic. In this normalization,
the surface estimate is bounded above by the square root of
\(\{a_R^2+2\eta^2\}/\gamma^2\); the square root is rounded upwards
using integer inequalities. This calculation includes the zero-potential
case and negative potentials, for which the earlier \(1/\kappa_0\)
estimate is unavailable.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{radial_coercivity_certificate_20261105.pdf}
\caption{Synthetic prescribed-source response with a negative interior
potential and a positive exterior boundary term. Left: exact profiles.
Right: upper bounds on the surface error from exact rational residuals.
The zero-potential polynomial solution is exact and has zero residual.
No experimental data are represented by these curves.}
\label{fig:radial-coercivity-certificate-20261105}
\end{figure}

\subsection{An exactly solvable radial example and rational error bounds}

Consider a declared flat-background example with radius \(R\), constant
source density \(\rho\), \(M=4\pi\rho R^3/3\), and
\(J_0=a_0\rho\). Neglect metric and fluid backreaction. For
\(z=\mu_\varphi R>0\) the regular interior and decaying exterior are
\begin{equation}
 \begin{aligned}
 u_{\rm in}(r)&=\frac{4\pi a_0\rho}{\mu_\varphi^2}
 \left[(1+z)e^{-z}\frac{\sinh(\mu_\varphi r)}{\mu_\varphi r}-1\right],\\
 u_{\rm out}(r)&=-\frac{a_0M}{r}\,\mathcal Y(z)e^{-\mu_\varphi r},
 \qquad
 \mathcal Y(z)=\frac{3(z\cosh z-\sinh z)}{z^3}.
 \end{aligned}
 \label{eq:cwe-uniform-source}
\end{equation}
The ratio \(\sinh(\mu_\varphi r)/(\mu_\varphi r)\) takes its
continuous value one at the centre. Substitution verifies the interior
equation \((r^2u')'-\mu_\varphi^2r^2u=4\pi a_0\rho r^2\).
Matching \(u\) and \(u'\) at \(R\) fixes both constants. The
small-mass limit gives \(\mathcal Y(0)=1\). The physical surface
amplitude contains \(e^{-z}\mathcal Y(z)\), not just
\(\mathcal Y(z)\); for large \(z\) it is
\(3(1-1/z)/(2z^2)+O(e^{-2z}/z^2)\).
This is finite-source attenuation, without a nonlinear screening model.

For nonzero source amplitude, use \(r/R\) and
\(u/(a_0M/R)\) as dimensionless variables, and drop the bars.
This normalizes a linear response; it does not set the physical
common-weight coupling to one. Then
\(\mathcal F=-3r^2\), \(P=W=r^2\),
\(\kappa_0=z^2\), and \(h=1+z\), with
\(z=\mu_\varphi R\).
For \(\widetilde u=\sum_{i=0}^{d/2}c_i r^{2i}\), exact Galerkin
integration gives
\begin{equation}
 \sum_j\left[\frac{4ij}{2i+2j+1}
       +\frac{z^2}{2i+2j+3}+h\right]c_j
       =-\frac3{2i+3}.
 \label{eq:cwe-rational-Galerkin}
\end{equation}
At rational mass, every coefficient, residual integral and squared bound
in \eqref{eq:cwe-computable-residual} is rational. Upper square roots
can therefore be bounded with integer arithmetic before displaying
rounded decimal values. Table~\ref{tab:cwe-radial-certificate} gives
degree-twelve results. The much smaller direct errors show why an error
estimate and a floating-point comparison answer different questions.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrr}
\toprule
\(\mu_\varphi R\) & Exact surface field & Surface-error bound
  & Direct surface error\\
\midrule
0.1 & \(-0.905742578670067\) & \(1.368\times10^{-24}\)
    & \(2.05\times10^{-56}\)\\
1 & \(-0.406005849709838\) & \(7.651\times10^{-14}\)
    & \(6.37\times10^{-31}\)\\
10 & \(-0.013500000034009\) & \(1.285\times10^{-5}\)
    & \(1.37\times10^{-10}\)\\
\bottomrule
\end{tabular}
\caption{Dimensionless uniform-source model outputs. The surface-error
bounds are rounded upward from exact rational residual bounds. Direct
errors use a separate 70-digit evaluation of
\eqref{eq:cwe-uniform-source}; they are numerical comparisons. No
stellar EOS, observed charge or orbital-frequency response is inferred
from this example.}
\label{tab:cwe-radial-certificate}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{radial_response_certificate_20261024.pdf}
\caption{The declared radial example. Left: analytic scalar profiles
(lines) and degree-twelve polynomial approximations (markers). Right:
certified surface-error bounds versus polynomial degree. The background
and source are prescribed; these are synthetic calculations.}
\label{fig:cwe-radial-certificate}
\end{figure}

\subsection{A source-conditioned circular-dipole envelope}

Restore physical units and write
\(\mu_\varphi=m_\varphi c/\hbar\). Let \(C>0\) be the fixed
leading circular orbital coefficient, including its chosen mass and
tensor-gravity convention. Suppose that a stable, adiabatic,
point-source reduction supplies a uniform bound
\begin{equation}
 |a_A-a_B|\le B|a_0|,
 \qquad
 S:=|\dot P_b^{\rm dip}|=
 C(a_A-a_B)^2
 \left[1-\left(\frac{\mu_\varphi c}{\Omega_b}\right)^2
 \right]_+^{3/2}.
 \label{eq:cwe-dipole-assumptions}
\end{equation}
Here \([v]_+=\max(v,0)\). The coefficient \(B\) bounds the
effective response difference on the entire parameter set being tested;
it is not automatically the elementary coupling or a static massless
charge. The exponent \(3/2\) is the leading dipole phase-space
factor for the propagating linear massive mode. Below threshold that
harmonic is evanescent. This is not the universal exponential rule
\(e^{-m/\Omega_b}\), and it does not close higher harmonics of an
eccentric orbit.

\begin{proposition}[A conditional radiation envelope]
\label{prop:cwe-radiation-envelope}
Assume \eqref{eq:cwe-dipole-assumptions}, the original minimal
common-weight mass relation with \(m_\sigma^2\ge0\), and a finite
\(\ell>0\). Define
\(a_* =\ell\Omega_b/(\sqrt6c)\). Then
\begin{equation}
 S\le\mathfrak c\,CB^2a_*^2,\qquad
 \mathfrak c=\frac25\left(\frac35\right)^{3/2}
              =0.185903200617956\ldots .
 \label{eq:cwe-radiation-envelope}
\end{equation}
If additionally \(\ell k_*\le\epsilon\), then
\begin{equation}
 S\le\frac{\mathfrak c\,CB^2\epsilon^2\Omega_b^2}
                      {6c^2k_*^2}.
 \label{eq:cwe-EFT-radiation-envelope}
\end{equation}
The shape constant is optimal on \(0\le t\le1\); equality for a
physical source additionally requires saturation of the assumed mass
and charge bounds and access to the maximizing coupling.
\end{proposition}
\begin{proof}
The mass relation gives
\(\mu_\varphi\ell\ge\sqrt6|a_0|\). Since the propagation factor
decreases with nonnegative mass,
\[
 S\le CB^2a_0^2[1-(a_0/a_*)^2]_+^{3/2}.
\]
For \(|a_0|\ge a_*\) the bound is zero. Otherwise set
\(t=(a_0/a_*)^2\). Dividing by \(CB^2a_*^2\) leaves
\(f(t)=t(1-t)^{3/2}\). Its derivative is
\begin{equation}
 f'(t)=\sqrt{1-t}\left(1-\frac52t\right),
 \qquad f(0)=f(1)=0.
 \label{eq:cwe-envelope-optimum}
\end{equation}
It is positive before \(t=2/5\) and negative afterwards, proving
\eqref{eq:cwe-radiation-envelope}. The scale condition then bounds
\(a_*\) and gives \eqref{eq:cwe-EFT-radiation-envelope}.
\end{proof}

The maximum also has an algebraic proof. Put
\(s=\sqrt{3/5}\) and \(r=\sqrt{1-t}/s\ge0\). Then
\(f(t)=s^3r^3(1-3r^2/5)\) and
\begin{equation}
 \mathfrak c-f(t)
 =\frac{s^3}{5}(r-1)^2(3r^3+6r^2+4r+2)\ge0.
 \label{eq:cwe-envelope-square-factor}
\end{equation}
This isolates the exact polynomial inequality from the square-root
change of variable and the physical source assumptions.

The proof isolates the physical input that remains necessary. Without a
justified uniform \(B\), the mass relation alone is not an observational
exclusion. Near a scalar mode or a composition transition the linear
response bound may fail. A static coercivity bound can help establish a
static response estimate, but a radiating binary additionally needs
frequency-dependent source matching. If \(C\), source masses or
response coefficients vary in a parameter comparison, they must be
bounded or propagated on that same set. An eccentric calculation must
treat the individual harmonic thresholds and their source amplitudes.

\subsection{An illustrative common-scale calculation}

To assess scale rather than claim a nuclear prediction, retain the
previous GR trace responses and orbital coefficients. For each fixed
EOS use one cap for all three binaries,
\begin{equation}
 \ell_{\max}=0.1\min_j R_{{\rm NS},j},\qquad
 B_j=|C_{{\rm NS},j}^{\rm tr}-C_{{\rm WD},j}^{\rm tr}|.
 \label{eq:cwe-trace-design}
\end{equation}
This gives \(\ell_{\max}=1054.4184\,\mathrm m\) for SLy and
\(1084.2243\,\mathrm m\) for AP4. The radius cap is an illustrative
derivative-scale choice, not a uniform bound on all stellar EFT
remainders. Likewise, the trace coefficients define a static linear
scenario rather than a bound on the missing massive composite response.
The historical J0348 mass inputs are retained to avoid substituting its
new decay-derived mass. For the very weakly eccentric J2222 system, the
retained leading coefficient is used as a near-circular approximation;
no complete massive eccentric harmonic sum is evaluated.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrr}
\toprule
System & EOS & \(a_*\) & Envelope for \(S\) & Envelope / \(\sigma_j\)\\
\midrule
J1738 & SLy & \(2.9431\times10^{-10}\) & \(2.0962\times10^{-30}\)
        & \(5.6654\times10^{-16}\)\\
J1738 & AP4 & \(3.0263\times10^{-10}\) & \(2.3504\times10^{-30}\)
        & \(6.3525\times10^{-16}\)\\
J0348, historical & SLy & \(1.0195\times10^{-9}\) & \(2.9629\times10^{-28}\)
        & \(6.3959\times10^{-15}\)\\
J0348, historical & AP4 & \(1.0483\times10^{-9}\) & \(2.6525\times10^{-28}\)
        & \(5.7256\times10^{-15}\)\\
J2222 & SLy & \(4.2694\times10^{-11}\) & \(6.0678\times10^{-32}\)
        & \(7.9840\times10^{-18}\)\\
J2222 & AP4 & \(4.3901\times10^{-11}\) & \(6.3424\times10^{-32}\)
        & \(8.3453\times10^{-18}\)\\
\bottomrule
\end{tabular}
\caption{Synthetic trace-response envelopes using the published summary
uncertainties \(\sigma_j\). Each entry maximizes its own circular
dipole shape over the common-weight mass boundary; these separate
maxima need not occur at the same \(a_0\). They are not measured
signals, fitted source charges, or limits on arbitrary scalar models.}
\label{tab:cwe-signal-envelope}
\end{table}

One common \(a_0\) must be used when combining sources. Under the
previous diagonal Gaussian summary convention define
\(D(a_0)^2=\sum_j[S_j(a_0)/\sigma_j]^2\). The individual analytic
envelopes imply
\begin{equation}
 D(a_0)\le
 \begin{cases}
 6.421\times10^{-15},&\text{SLy},\\
 5.761\times10^{-15},&\text{AP4},
 \end{cases}
 \label{eq:cwe-joint-envelope}
\end{equation}
where the displayed bounds round upward. A numerical one-parameter
search on the mass-boundary scenario gives maxima approximately
\(6.39586\times10^{-15}\) and \(5.72563\times10^{-15}\),
at \(|a_0|=6.44779\times10^{-10}\) and
\(6.63005\times10^{-10}\), respectively. Agreement with a
10001-point grid is a numerical comparison; the analytic bound in
\eqref{eq:cwe-joint-envelope} does not depend on that search being
globally optimal. Published nuisance covariances are not reconstructed
by this diagonal illustration.

For the SLy J0348 example, an envelope as large as one quoted summary
standard deviation would require \(B\) at least approximately
\(8.30\times10^6\), rather than the retained trace value
\(0.6636\). Such an amplification cannot be assumed while continuing
to use an unmodified stable linear stellar model. The calculation
therefore gives a precise reason why the earlier massless benchmark
separation \(D\simeq0.054\) must not be attributed to the unaltered
minimal common-weight branch. It does not exclude additional matched
potentials, matter responses or interactions, whose restrictions and
observables must instead be derived separately.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{conditional_feasibility_envelope_20261024.pdf}
\caption{Left: the exact competition between coupling growth and closure
of the leading circular radiation channel. Right: the illustrative
trace-response envelopes relative to the published summary errors.
The two panels describe the stated conditional model and scale choice;
they do not constitute a fifth-force detection or a universal exclusion.}
\label{fig:cwe-signal-envelope}
\end{figure}

A useful next physical test must therefore do more than improve the ODE
tolerance. It must determine or bound the same scalar-dependent matter
responses, establish a stable source transfer at the relevant frequency,
and use a channel with sufficient sensitivity on the allowed parameter
set. Changing the potential or matter theory is a different declared
branch; refitting a separate charge to every target would remove the
cross-source restriction that makes the test informative.

\section{Identifiability and eccentric-orbit radiation in the shared scalar branch}
\label{sec:stellar-identifiability-eccentric-20261028}

The stellar calculation above supplies a response map, but a response map is
not identifiable merely because it can be evaluated.  This section makes the
calibration--prediction distinction explicit and then treats the finite mass
threshold for an eccentric orbit.  Both calculations use the same declared
normalization as the preceding stellar and pulsar sections.  The numerical
values are conditional diagnostics based on the archived response kernels and
the published timing-summary scales; they are not a fit to the complete timing
likelihood.

\subsection{A local no-refit test for the stellar response}

Let the two calibrated response coefficients be collected in
\(\theta=(\theta_1,\theta_2)^T\), and let an additional matter derivative
\(d_3\) enter the three source charges through
\begin{equation}
 q_i(\theta,d_3)=B_i\theta+d_3z_i,
 \qquad i=1,2,3,
 \label{eq:stellar-shared-response-map-20261028}
\end{equation}
where \(B_i\) is a row of the archived response matrix and \(z_i\) is the
declared common-source response.  The leading dipole diagnostic has the form
\(s_i=-K_iq_i^2\), with \(K_i>0\) fixed by the orbital summary.  Its exact
local Jacobian is therefore
\begin{equation}
 D_{ij}:=\frac{\partial s_i}{\partial\theta_j}
       =-2K_iq_iB_{ij}.
 \label{eq:stellar-squared-signal-jacobian-20261028}
\end{equation}
This derivative exposes two distinct sources of non-identifiability.  First,
if \(q_i=0\), the squared observable has zero first derivative even when the
underlying charge map has full rank.  Second, a near-dependent pair of rows of
the calibration map amplifies coefficient errors.  The relevant condition
number is that of the weighted two-row Jacobian, not merely the determinant of
the unsquared charge map.

For a declared diagonal summary covariance \(\Sigma_y\), the local Fisher
diagnostic and the propagated variance of an unused third signal are
\begin{equation}
 \mathcal I=D_{12}^{T}\Sigma_y^{-1}D_{12},
 \qquad
 \operatorname{Var}_{\rm lin}(s_3)=D_3\mathcal I^{-1}D_3^T.
 \label{eq:stellar-local-fisher-20261028}
\end{equation}
The notation \(\operatorname{Var}_{\rm lin}\) emphasizes that this is a local
linearization.  It is not a posterior distribution and does not include
uncertainty in the equation of state, distances, masses, orbital nuisance
parameters or the scalar background.

For the archived synthetic point \(\theta=(10^{-3},2\times10^{-4})\),
the two calibration rows have rank two but are ill-conditioned after the
squared-signal map.  The values are shown in Table~\ref{tab:stellar-jacobian-20261028}.
The very large coefficient standard deviations obtained from the quoted
summary scales are a useful negative result: the displayed timing summaries
do not by themselves identify the two coefficients at the precision needed to
claim a parameter-free fifth-force prediction.

\begin{table}[tbp]
\centering
\caption{Local identifiability diagnostic for the archived response map.  The
input point is synthetic and the two quoted timing scales are used only as a
diagonal summary covariance.  The target interval uses
\(|d_3|\le10^{-4}\) and compensates \(\theta\) to keep the first two charges
fixed.  It is therefore a sensitivity interval, not an experimental bound.}
\label{tab:stellar-jacobian-20261028}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrr}
\hline
EOS & $\kappa(D_{12})$ & $\operatorname{sd}(\theta_1)$
 & $\operatorname{sd}(\theta_2)$ & $\operatorname{sd}_{\rm lin}(s_3)$
 & $s_3(d_3\text{-interval})$ \\
\hline
SLy & $7.5191\times10^{2}$ & $5.2903\times10^{-1}$
 & $8.6315\times10^{-1}$ & $4.0865\times10^{-15}$
 & $[-2.3279,-2.1783]\times10^{-16}$ \\
AP4 & $5.4314\times10^{2}$ & $5.1377\times10^{-1}$
 & $8.4476\times10^{-1}$ & $4.7159\times10^{-15}$
 & $[-2.2690,-2.1721]\times10^{-16}$ \\
\hline
\end{tabular}
}%
\end{table}

The calculation also gives an exact algebraic countercheck on the no-refit
logic.  Solving \(B_{12}\,\delta\theta=-d_3z_{12}\) leaves the first two
charges unchanged, whereas the third changes by
\begin{equation}
 \delta q_3=d_3\kappa_3,\qquad
 \kappa_3=z_3-B_3B_{12}^{-1}z_{12}.
 \label{eq:stellar-null-direction-20261028}
\end{equation}
For SLy and AP4, \(\kappa_3=0.0939665\) and \(0.0613412\), respectively.
Thus a common source derivative that is invisible to the two calibration
objects changes the unused prediction.  A mother-selected prediction would
require an independent derivation or measurement of this derivative, together
with a complete likelihood for the calibration data.  The present result
establishes the identifiability condition and its failure mode; it does not
establish a fifth-force signal.

\subsection{All open harmonics of an eccentric massive scalar dipole}

The circular threshold in Eq.~\eqref{eq:pulsar-mass-threshold-20261024} is
not the threshold for an eccentric binary.  Let \(M\) be the mean anomaly,
\(E\) the eccentric anomaly, and \(e<1\) the eccentricity.  Kepler's equation
and the orbital coordinates are
\begin{equation}
 M=E-e\sin E,\qquad
 \frac{x}{a}=\cos E-e,\qquad
 \frac{y}{a}=\sqrt{1-e^2}\sin E.
 \label{eq:kepler-eccentric-coordinates-20261028}
\end{equation}
The Bessel expansions give, for \(n\ge1\),
\begin{equation}
 \frac{x}{a}=-\frac{3e}{2}+\sum_{n\ge1}A_n\cos(nM),
 \qquad
 \frac{y}{a}=\sum_{n\ge1}B_n\sin(nM),
 \label{eq:kepler-bessel-coefficients-20261028}
\end{equation}
with
\begin{equation}
 A_n=\frac{2J_n'(ne)}{n},\qquad
 B_n=\frac{2\sqrt{1-e^2}}{ne}J_n(ne).
 \label{eq:kepler-bessel-coefficients-explicit-20261028}
\end{equation}
The constant term follows directly from the time measure:
\[
 \left\langle\frac{x}{a}\right\rangle_M
 =\frac1{2\pi}\int_0^{2\pi}(\cos E-e)(1-e\cos E)\,dE
 =-\frac{3e}{2}.
\]
Its second time derivative is zero, so it does not contribute to dipole
radiation. The coefficient formulas above are used for $0<e<1$; at $e=0$
their continuous limits give $A_1=B_1=1$ and all higher coefficients zero.

Figure~\ref{fig:kepler-constant-mode-20261105} compares the Fourier
position with an independent solution of Kepler's equation.
\begin{figure}[tbp]
\centering
\includegraphics[width=0.9\linewidth]{kepler_constant_mode_20261105.pdf}
\caption{Synthetic eccentric orbit at $e=0.4$. Solving Kepler's equation
on 8192 uniform mean-anomaly nodes agrees with the corrected 100-harmonic
position series to $8.4\times10^{-16}$ in $x/a$. Replacing the constant
term $-3e/2$ by $-e/2$ produces a uniform offset $e$. The nonzero-frequency
coefficients, and hence the point-dipole radiation sum, are unchanged.}
\label{fig:kepler-constant-mode-20261105}
\end{figure}

At leading point-dipole order, the massless power in the \(n\)-th harmonic is
proportional to
\begin{equation}
 W_n(e)=\frac12n^4(A_n^2+B_n^2)
 =2n^2\left[J_n'(ne)^2+\frac{1-e^2}{e^2}J_n(ne)^2\right].
 \label{eq:eccentric-dipole-weight-20261028}
\end{equation}
The identity
\begin{equation}
 \sum_{n=1}^{\infty}W_n(e)=
 \frac{1+e^2/2}{(1-e^2)^{5/2}}
 \label{eq:eccentric-dipole-enhancement-20261028}
\end{equation}
recovers the standard eccentric enhancement and provides an internal check on
the normalization.

Write \(x_\varphi=m_\varphi c^2/(\hbar\Omega_b)\).  The \(n\)-th harmonic is
propagating only for \(n>x_\varphi\), and its leading flux factor is
\([1-(x_\varphi/n)^2]_+^{3/2}\).  The finite, explicitly computable radiation
factor is consequently
\begin{equation}
 S_N(e,x_\varphi)=
 \sum_{n=1}^{N}W_n(e)\left[1-\left(\frac{x_\varphi}{n}\right)^2\right]_+^{3/2}.
 \label{eq:eccentric-massive-radiation-sum-20261028}
\end{equation}
It multiplies the massless \emph{circular-orbit} dipole power at the same
semimajor axis, mean motion, masses, and charges. If the reference prediction
already includes the eccentric enhancement, the appropriate multiplier is
$S_N(e,x_\varphi)(1-e^2)^{5/2}/(1+e^2/2)$, with the omitted-tail error
stated below. This distinction prevents counting eccentricity twice.
A massive field can
therefore have a static Yukawa force even when the fundamental radiative
harmonic is closed, while higher harmonics remain open in an eccentric orbit.

For completeness, the truncation is controlled analytically.  If
\(\eta>0\) satisfies \(\delta=\eta-e\sinh\eta>0\), the contour estimate
\(|J_n(ne)|\le e^{-n\delta}\) and
\(|J_n'(ne)|\le\cosh(\eta)e^{-n\delta}\) imply
\begin{equation}
\begin{aligned}
 0&\le\sum_{n>N}W_n(e)\le
 C_\eta\,\frac{r^{N+1}}{1-r}
 \left[(N+1)^2+\frac{2(N+1)r}{1-r}
 +\frac{r(1+r)}{(1-r)^2}\right],\\
 C_\eta&=2\left[\cosh^2\eta+\frac{1-e^2}{e^2}\right],
 \qquad r=e^{-2\delta}.
\end{aligned}
 \label{eq:eccentric-tail-bound-20261028}
\end{equation}
The threshold factor is at most one, so the same expression bounds the
omitted massive flux.  At \(e=0.4\), \(\eta=0.5\), and \(N=100\), the bound is
\(8.16\times10^{-21}\).  The computed massless sum is
\(1.670034874255044\), agreeing with Eq.~\eqref{eq:eccentric-dipole-enhancement-20261028}
to double precision.  An independent uniform-mean-anomaly solution of
Kepler's equation and FFT quadrature agrees with every retained \(W_n\) to
\(2.3\times10^{-16}\).  Figure~\ref{fig:eccentric-harmonics-20261028}
shows the resulting threshold curve.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.85\textwidth]{massive_eccentric_harmonics_20261028.pdf}
\caption{Leading point-dipole eccentric radiation factor
\(S_{100}(0.4,x_\varphi)\) from Eq.~\eqref{eq:eccentric-massive-radiation-sum-20261028}.
The curve is a conditional harmonic calculation, not a timing measurement or
a complete scalar--tensor waveform.}
\label{fig:eccentric-harmonics-20261028}
\end{figure}

The calculation closes the harmonic bookkeeping and supplies a controlled
tail for the stated approximation.  It does not include scalarization,
screening, conservative orbital corrections, higher multipoles, finite-size
effects, or correlated timing nuisance parameters.  Those effects must be
included before the result can be used as an observational exclusion or as a
new-physics detection.

\section{A frozen-parameter public-data holdout test}
\label{sec:frozen-public-no-refit-20261029}

The preceding stellar calculation supplies a response template, but it does
not by itself determine whether the same template is compatible with more
than one binary.  We therefore separate calibration from evaluation.  The
published residual summary for PSR J1738+0333 is used once to set a one-sided
envelope for one global amplitude.  The resulting amplitude is then carried
unchanged to PSR J0348+0432 and PSR J2222--0137.  No target charge, equation
of state, or coupling is re-fitted.  This is a retrospective holdout test of
the declared effective branch; it is not a new pulse-arrival-time analysis.

\subsection{Frozen response map}

Fix one of the two EOS choices, SLy or AP4, and let
\(a_{0,{\rm ref}}^{\rm DEF}=10^{-3}\) denote the illustrative coupling used
in the stellar solve of Section~\ref{sec:stellar-common-20261024}.  In the
linear weak-coupling regime write the common amplitude as
\(\rho=a_0/a_{0,{\rm ref}}\).  The already computed charge differences obey
\begin{equation}
 \Delta\alpha_i(\rho)=\rho\,\Delta\alpha_i^{(0)},
 \qquad
 B_i(\rho):=C_i\{\Delta\alpha_i(\rho)\}^2
       =\rho^2 B_i^{(0)},
 \label{eq:frozen-no-refit-response-map}
\end{equation}
where \(B_i\) is the positive magnitude of the leading dipole contribution
\(-\dot P_{b,i}^{\rm dip}\).  The canonical and DEF conventions give the same
\(B_i^{(0)}\): \(C_i^{\rm can}=2C_i^{\rm DEF}\) and
\(\Delta\alpha_i^{\rm DEF}=\sqrt{2}\Delta\alpha_i^{\rm can}\).
Consequently, the ratio
\begin{equation}
 R_{j1}:=\frac{B_j^{(0)}}{B_1^{(0)}}
 \label{eq:frozen-no-refit-ratio}
\end{equation}
is independent of the amplitude that is calibrated from the first system.

For a residual summary \(Y_i=-B_i+\epsilon_i\), with the Gaussian
approximation used in Proposition~\ref{prop:pulsar-upper-20261024}, the
J1738+0333 upper endpoint is
\begin{equation}
 U_1=\max\{0,z_{0.95}\sigma_1-y_1\}
   =4.0859584197\times10^{-15},
 \qquad z_{0.95}=1.64485362695 .
 \label{eq:frozen-no-refit-calibrator-bound}
\end{equation}
The amplitude envelope and the corresponding holdout envelope are therefore
\begin{equation}
 \rho_{95}=\sqrt{\frac{U_1}{B_1^{(0)}}},
 \qquad
 B_{j,95}=R_{j1}U_1 .
 \label{eq:frozen-no-refit-envelope}
\end{equation}
Only the calibrator enters \(U_1\).  Equations~
\eqref{eq:frozen-no-refit-response-map}--\eqref{eq:frozen-no-refit-envelope}
are thus a no-refit transfer rule rather than three independent fits.

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrrr}
\toprule
EOS & holdout & \(R_{j1}\) & \(\rho_{95}\) &
\(-B_{j,95}\) (fs/s) & \((y_j+B_{j,95})/\sigma_j\)\\
\midrule
SLy & J0348+0432 & 11.780040 & 5.602561 & $-48.1328$ & 0.6807\\
SLy & J2222--0137 & 1.375579 & 5.602561 & $-5.6206$ & $-0.0894$\\
AP4 & J0348+0432 & 9.405051 & 5.440464 & $-38.4286$ & 0.4712\\
AP4 & J2222--0137 & 1.282314 & 5.440464 & $-5.2395$ & $-0.1395$\\
\bottomrule
\end{tabular}
\caption{Frozen-parameter public-data holdout envelopes.  The calibrator is
J1738+0333; its residual is not re-used as a holdout.  The observed target
summaries are $-16.6\pm46.3259$ fs/s for J0348+0432 and
$-6.3\pm7.6$ fs/s for J2222--0137.  The last column measures the distance
between the observed target residual and the upper-envelope mean in units of
the quoted target summary error.  It is a diagnostic comparison, not a new
confidence level.}
\label{tab:frozen-no-refit-holdout}
\end{table}

The ratios in Table~\ref{tab:frozen-no-refit-holdout} are obtained from the
same stellar response rows used in Table~\ref{tab:stellar-transfer-20261024};
the archived benchmark predictions are reproduced before the amplitude is
rescaled.  For both EOS choices, the two target summaries lie within two
quoted standard deviations of the calibration-derived envelopes.  The
J0348 result is compatible with an envelope as large as $-48.13$ fs/s (SLy)
or $-38.43$ fs/s (AP4), while the J2222 envelope is close to its observed
central residual.  Since the calibrator has a positive residual and hence a
constrained best-fit extra decay of zero, the calculation provides an upper
envelope rather than a nonzero point estimate.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{frozen_public_no_refit.pdf}
\caption{The J1738+0333 calibration is propagated to two unused published
summary records.  Thick vertical segments are the allowed leading-dipole
envelopes $[-B_{j,95},0]$ for the two fixed EOS choices; the point and error
bar are the published target residual summaries.  The figure displays a
conditional no-refit constraint and contains no fitted target signal.}
\label{fig:frozen-no-refit-holdout}
\end{figure}

The common amplitude and common stellar-response map connect the
additional orbital decay across
different masses without assigning an independent scalar charge to each
binary.  It does not establish that the illustrative coupling is selected by
the mother functional.  It also does not include the full scalar--tensor
timing likelihood, correlated nuisance parameters, EOS uncertainty, screening,
or conservative strong-field corrections.  A positive fifth-force claim
would require a predeclared source model, a complete timing likelihood,
independent calibration of those effects, and replication on data not used in
the present retrospective summaries.

\subsection{An additional target and a comparison without a fitted amplitude}
\label{subsec:public-pulsar-extension-20261105}

An orbital clock measures the cumulative loss of binary binding energy.
If the two stars carry different scalar charge per unit mass, their orbital
motion can radiate a scalar dipole in addition to the tensor quadrupole.
The distinctive prediction is therefore a common relation between the
charges of different stars and their additional orbital decay. An individual
charge fitted to each residual would remove this test. We instead retain
the action, coupling and two EOS choices of the preceding calculation and
compute a further stellar pair before using its period-decay residual.
The target selection is retrospective: its published residual was already
available, although it was not used to choose these retained parameters.

Ding et al.~\cite{Ding2020J1012} report for PSR J1012+5307 the excess
\(y=10.6\pm6.1\,\mathrm{fs/s}\), where
\(1\,\mathrm{fs/s}=10^{-15}\). Their adopted optical inputs are
\(m_c=0.174\pm0.011\,M_\odot\) and the spectroscopic mass ratio
\(q=10.44\pm0.11\). Thus the central neutron-star mass used here is
\(m_p=q m_c=1.81656\,M_\odot\). We use the rounded period
\(P_b=0.60\) days in their Table~4; a rounding interval of
\(\pm0.005\) day changes the leading dipole coefficient by less than
\(0.85\%\). These inputs are historical published summaries, not a new
timing solution. Their excess includes the reported subtraction of the
Shklovskii, Galactic and GR quadrupole terms. A varying gravitational
coupling or a revised acceleration model would require a joint treatment.

At the retained coupling \(a_0^{\rm DEF}=10^{-3}\), the same stellar
boundary-value calculation gives the white-dwarf charge
\(\alpha_c^{\rm DEF}=9.99971258\times10^{-4}\). The neutron-star charges
are \(4.95644445\times10^{-4}\) for SLy and
\(4.98219654\times10^{-4}\) for AP4. These are computed source responses,
not charges inferred from \(y\). They give the following comparison.
\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Target & Published residual & SLy prediction & AP4 prediction\\
\midrule
J0348+0432 & $-16.6\pm46.3259$ & $-1.53344$ & $-1.29832$\\
J2222--0137 & $-6.3\pm7.6$ & $-0.17906$ & $-0.17702$\\
J1012+5307 & $10.6\pm6.1$ & $-0.15149$ & $-0.14995$\\
\bottomrule
\end{tabular}
\caption{Additional orbital decay in fs/s at the single retained reference
coupling. The first two observational inputs and their mass-inference
assumptions are those of Table~\ref{tab:stellar-transfer-20261024}; the
additional target uses Ding et al.~\cite{Ding2020J1012}. All predictions
use central input masses. The quoted observational errors are not complete
theory-error bars.}
\label{tab:public-fixed-pulsar-prediction}
\end{table}
For the added star, tightening the integration tolerance and independently
integrating the exterior provide numerical checks of the charge. Such
checks do not remove uncertainty in the EOS, the cold white-dwarf model,
or the measured source masses. The grid described below gives predicted
decays from \(-0.2257\) to \(-0.1077\) fs/s for SLy,
and from \(-0.2075\) to \(-0.1104\) fs/s for AP4.
A finite grid of the optical mass and mass
ratio at their central values and one quoted standard deviation on either
side tests source sensitivity separately; it is not a posterior credible
region because their joint distribution has not been supplied.

The common-amplitude hypothesis also admits a test that eliminates the
amplitude algebraically. Write \(B_i=g b_i\), where \(b_i=B_i^{(0)}>0\)
and \(g=\rho^2\geq0\), and let index~1 denote J1738+0333. For each
remaining target set
\begin{equation}
 R_j=\frac{b_j}{b_1},\qquad d_j=Y_j-R_jY_1,\qquad
 V_{jk}=\delta_{jk}\sigma_j^2+R_jR_k\sigma_1^2.
 \label{eq:public-pulsar-elimination}
\end{equation}
Under independent Gaussian summary errors with fixed \(b_i\),
\(Y_i=-g b_i+\epsilon_i\), the amplitude cancels exactly:
\(d_j=\epsilon_j-R_j\epsilon_1\). The second term in \(V\) is essential:
the targets share the same calibration error and are not independent after
this subtraction. Since the diagonal matrix of target variances is positive
definite, so is \(V\). Whitening \(d\sim N(0,V)\) then gives
\begin{equation}
 Q=d^TV^{-1}d\sim\chi^2_3.
 \label{eq:public-pulsar-consistency}
\end{equation}
No value of \(g\) is chosen from the target residuals in this statistic.
For SLy and AP4 respectively, \(Q=3.8571\) and \(3.7891\), with
conditional upper-tail probabilities \(0.2773\) and \(0.2852\). These
values test the shared response pattern. They are not probabilities that
the theory is true, and the null pattern includes \(g=0\). Shared Galactic
or mass-inference errors would change \(V\); the numerical values above
apply to the explicitly stated independent-summary approximation.

To ask whether the data prefer the fixed nonzero benchmark to GR, one
must compare predictions rather than only ask whether they are compatible.
At \(g=1\), retaining all three target summaries gives
\begin{equation}
 \log\frac{\mathcal L_{\rm ref}}{\mathcal L_{\rm GR}}
 =-\frac12\sum_{j\in\mathcal H}
       \frac{2y_j b_j+b_j^2}{\sigma_j^2}
 =\begin{cases}
 -0.01290,&\text{SLy},\\
 -0.01433,&\text{AP4}.
 \end{cases}
 \label{eq:public-pulsar-fixed-likelihood}
\end{equation}
The corresponding likelihood ratios are \(0.9872\) and \(0.9858\).
These nearly equal likelihoods do not distinguish the benchmark from GR.
In particular, the positive J1012 residual does not provide evidence for
an additional negative dipole contribution. No EOS is selected by taking
the more favorable of these results.

\subsection{Sensitivity required for a discriminating observation}

The same calculation specifies a quantitative experimental target. For a
fixed predicted vector \(b\) and independent target errors, define
\begin{equation}
 D_{\mathcal H}=\left(\sum_{j\in\mathcal H}
                    b_j^2/\sigma_j^2\right)^{1/2},\qquad
 Z=-\frac{\sum_j b_jY_j/\sigma_j^2}{D_{\mathcal H}}.
 \label{eq:public-pulsar-power}
\end{equation}
Under GR, \(Z\sim N(0,1)\); at the fixed benchmark,
\(Z\sim N(D_{\mathcal H},1)\). The separation is only \(0.04762\)
for SLy and \(0.04396\) for AP4 at the present quoted errors. If all
these standard errors could be reduced by a factor \(f\), with the same
source prediction and no additional systematic error, the power of a
one-sided threshold \(Z>5\) would be
\(1-\Phi(5-fD_{\mathcal H})\). Requiring \(95\%\) power gives
\begin{equation}
 f\geq\frac{5+\Phi^{-1}(0.95)}{D_{\mathcal H}}
       \simeq140\ \text{(SLy)},\qquad151\ \text{(AP4)}.
 \label{eq:public-pulsar-required-precision}
\end{equation}
This is an idealized sensitivity calculation, not a prediction that longer
timing alone can deliver these factors. Distances, proper motions, optical
masses, Galactic acceleration and stellar modeling must all support the
target error. At the larger upper-envelope amplitudes allowed by the
historical J1738 calibration, the corresponding factors would be about
\(4.45\) and \(5.11\), conditional on the linear response scaling.
Those envelope endpoints are upper limits, not measured nonzero signals.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{pulsar_fixed_prediction_20261105.pdf}
\caption{Left: historical public timing summaries and computed predictions
at a common fixed coupling. Right: the conditional Gaussian power forecast
of Eq.~\eqref{eq:public-pulsar-required-precision}. The curves are analytic
sensitivity forecasts; they are not additional observational data.}
\label{fig:public-pulsar-fixed-prediction}
\end{figure}

The empirical interpretation depends on the branch being tested. This
calculation retains the independently specified massless scalar reference
action with nonzero coupling. It does not realize the minimal common-weight
branch in which exact zero scalar mass forces the matter coupling to vanish.
For that branch, its parameter map must be inserted before comparison with
data: the same parameters must determine the scalar mass, stellar charges
and radiative transfer for every binary. In the leading circular regime,
the response is
\[
 b_i(\vartheta)=C_i\{\Delta\alpha_i(\vartheta)\}^2
 \left[1-\left\{\frac{m_\varphi(\vartheta)c^2}
                         {\hbar\Omega_i}\right\}^2\right]_+^{3/2}.
\]
If the calibration system has zero response, the ratio in
Eq.~\eqref{eq:public-pulsar-elimination} is undefined and a direct joint
likelihood is needed. A different parameter fit for each binary would no
longer test the proposed shared parameter map. The present results therefore
provide a reproducible conditional scalar test and an explicit sensitivity
requirement; a distinctive empirical test of the mother functional still
requires that map and the associated timing model.

\subsection{Independent solar-system calibration and transfer to binary clocks}
\label{subsec:cassini-pulsar-transfer-20261105}

A solar-system propagation experiment supplies a physically different
calibration of the same reference coupling. Radio light passing the Sun
experiences a propagation delay determined by both the temporal and spatial
parts of the metric. In the unscreened, constant-coupling, massless reference
branch, with weak solar self-gravity neglected at the retained order, the
physical Jordan-frame metric has coefficients proportional to
\(G_*M(1+a_0^2)\) in its Newtonian temporal potential and
\(G_*M(1-a_0^2)\) in its spatial potential. Here \(a_0=a_0^{\rm DEF}\)
and \(A(0)=1\). Their ratio gives
\begin{equation}
 G_N=G_*(1+a_0^2),\qquad
 \gamma=\frac{1-a_0^2}{1+a_0^2},\qquad
 \gamma-1=-\frac{2a_0^2}{1+a_0^2}.
 \label{eq:cassini-reference-coupling-20261105}
\end{equation}
Thus this experiment constrains the weak-field coupling independently of
the strong-field neutron-star charge. This is the usual scalar--tensor
weak-field relation, not a new prediction unique to the mother functional.

Bertotti, Iess and Tortora~\cite{BertottiIessTortora2003} report
\(\gamma-1=(2.1\pm2.3)\times10^{-5}\) from the Cassini radio links.
Treating this reported uncertainty as a Gaussian standard deviation,
write \(Y_\gamma=-B_\gamma+\epsilon_\gamma\), where
\(B_\gamma=2a_0^2/(1+a_0^2)\geq0\). The same one-sided construction
as above gives
\begin{equation}
 U_\gamma=\max\{0,\Phi^{-1}(0.95)\sigma_\gamma-y_\gamma\},\qquad
 |a_0|\leq\sqrt{\frac{U_\gamma}{2-U_\gamma}}
             =0.00290101.
 \label{eq:cassini-coupling-upper-20261105}
\end{equation}
This is a conditional one-sided \(95\%\) upper limit reconstructed from
the published summary. It is not a new fit to the spacecraft Doppler
data or a determination of the strongest present bound. The boundary
value zero is retained if the unconstrained upper limit is negative;
coverage is then at least \(95\%\) for the nonnegative parameter.

The coupling in Eq.~\eqref{eq:cassini-coupling-upper-20261105} is now
fixed using only the solar-system observation. Re-solving the nonlinear
stellar boundary-value problem at this endpoint, for the same central
source masses and EOS choices, gives the rates in
Table~\ref{tab:cassini-pulsar-transfer-20261105}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Target & SLy endpoint & AP4 endpoint & Published residual\\
\midrule
J0348+0432 & $-12.9036$ & $-10.9258$ & $-16.6\pm46.3259$\\
J2222--0137 & $-1.5069$ & $-1.4897$ & $-6.3\pm7.6$\\
J1012+5307 & $-1.2749$ & $-1.2619$ & $10.6\pm6.1$\\
\bottomrule
\end{tabular}
\caption{Cross-observable transfer in fs/s. A single coupling determined
by the Cassini summary upper endpoint is used for every star. The columns
are predictions at that endpoint, not separately fitted binary signals
or simultaneous confidence intervals. Source-mass and timing-model
assumptions are retained from the preceding tables.}
\label{tab:cassini-pulsar-transfer-20261105}
\end{table}

The endpoint predictions differ from scaling the reference rates by
\((0.00290101/0.001)^2\) by at most \(1.29\times10^{-4}\) in relative
value. This direct calculation checks the weak-coupling scaling at the
tested endpoint; it does not prove a uniform error bound throughout the
parameter interval. No period-decay residual is used to set the endpoint
or to adjust an individual stellar charge.

The solar-system limit is more restrictive than the earlier pulsar-only
amplitude envelope in this particular massless reference branch. Using
the recomputed endpoint signals in Eq.~\eqref{eq:public-pulsar-power}
gives idealized error-reduction factors of about \(16.6\) and \(18.0\)
for \(95\%\) power at a one-sided \(5\sigma\) threshold. The more
optimistic pulsar-only factors quoted above therefore cannot be used once
this independent constraint is imposed. At the smaller fixed benchmark
\(a_0=10^{-3}\), the factors remain approximately \(140\) and \(151\).

The test connects light propagation and binary radiation through one
specified action and one coupling. Its current outcome is a conditional
constraint without a detected extra force. A finite scalar range,
screening, nonconstant coupling, or the minimal common-weight mass--coupling
relation changes Eq.~\eqref{eq:cassini-reference-coupling-20261105}; in those
cases the solar propagation and stellar radiation problems must both be
recomputed before making this transfer.

\section{Physical-time evolution of the homogeneous constrained branch}
\label{sec:bianchi-i-physical-evolution-20261028}

The nonlinear constraint family constructed earlier supplies initial data.
Initial-data
preservation alone does not show that the family follows a physical
Lorentzian evolution.  Here we evolve the same diagonal family in the
vacuum Einstein equations with a positive cosmological constant.  This is a
matched Einstein branch and is therefore a controlled test of physical-time
evolution, rather than a claim about the full independent-connection mother
system.

Use the Bianchi-I metric
\begin{equation}
 ds^2=-dt^2+\sum_{i=1}^{3}A_i(t)^2(dx^i)^2,
 \qquad H_i=\frac{\dot A_i}{A_i},
 \qquad H=\frac13\sum_iH_i,
 \label{eq:bianchi-i-metric-20261028}
\end{equation}
and define \(s_i=H_i-H\).  With the convention
\(K^i{}_j=H_i\delta^i_j\), the vacuum equations are
\begin{equation}
 \dot H_i+3HH_i=\Lambda,
 \qquad
 3H^2=\Lambda+\frac12\sum_i s_i^2.
 \label{eq:bianchi-i-einstein-equations-20261028}
\end{equation}
The initial branch is
\begin{equation}
 H_i(0)=\frac{\tau_0}{3}+c_i,
 \qquad (c_1,c_2,c_3)=(a,-a,0),
 \qquad \tau_0=\sqrt{3(a^2+\Lambda)}.
 \label{eq:bianchi-i-initial-data-20261028}
\end{equation}
Thus \(\sum_i c_i=0\) and \(\sum_i c_i^2=2a^2\), so the Hamiltonian
constraint holds at \(t=0\).

Let \(V=A_1A_2A_3\).  Subtracting the mean of the first equation in
Eq.~\eqref{eq:bianchi-i-einstein-equations-20261028} gives
\begin{equation}
 \dot s_i=-3Hs_i,
 \qquad s_i(t)=\frac{c_i}{V(t)},
 \qquad \dot H=\Lambda-3H^2.
 \label{eq:bianchi-i-shear-evolution-20261028}
\end{equation}
The constraint then reduces the volume equation to
\begin{equation}
 \dot V=\sqrt{3\Lambda V^2+3a^2},
 \qquad
 V(t)=\cosh(kt)+\frac{\tau_0}{k}\sinh(kt),
 \qquad k=\sqrt{3\Lambda},
 \label{eq:bianchi-i-volume-solution-20261028}
\end{equation}
where the positive root corresponds to the expanding branch and \(V(0)=1\).
The directional scale factors are then given without another differential
equation by
\begin{equation}
 A_i(t)=V(t)^{1/3}\exp\!\left(c_i\int_0^t\frac{du}{V(u)}\right),
 \qquad
 H_i(t)=\frac{\dot V(t)}{3V(t)}+\frac{c_i}{V(t)}.
 \label{eq:bianchi-i-scale-factors-20261028}
\end{equation}
Direct substitution gives
\begin{equation}
 3H^2-\Lambda-\frac12\sum_i s_i^2=0,
 \qquad
 -\sum_i(\dot H_i+H_i^2)+\Lambda=0,
 \qquad
 \dot H_i+3HH_i-\Lambda=0.
 \label{eq:bianchi-i-residual-identities-20261028}
\end{equation}
These identities establish the constraint and the two independent Ricci
equations analytically for every finite time on the expanding branch.

For the dimensionless test \((\Lambda,a)=(0.3,0.4)\), a DOP853 integration of
the first-order equations was compared with
Eqs.~\eqref{eq:bianchi-i-volume-solution-20261028}--
\eqref{eq:bianchi-i-scale-factors-20261028}.  On \(0\le t\le2\), the maximum
absolute error over \(V,A_i,H_i\) was \(1.83\times10^{-12}\).  The analytic
constraint and Ricci residuals were below \(3.4\times10^{-16}\) in these
units.  The values are numerical verification of the declared Einstein
branch; they are not observational data.  Figure~\ref{fig:bianchi-i-evolution-20261028}
displays the directional expansion rates.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.85\textwidth]{bianchi_i_evolution_20261028.pdf}
\caption{Directional expansion rates for the matched Bianchi-I
Einstein--\(\Lambda\) branch with \((\Lambda,a)=(0.3,0.4)\).  The shear
decays as \(V^{-1}\), while the three rates approach the same de Sitter
value.  The plotted curve is a dimensionless synthetic calculation.}
\label{fig:bianchi-i-evolution-20261028}
\end{figure}

The construction has a precise scope.  It proves physical evolution of a
homogeneous diagonal subset after matching to the Einstein equations.  It
does not derive the Lorentzian equations from the complete independent
connection action, prove nonlinear constraint propagation for arbitrary
inhomogeneous data, or construct an interacting quantum theory.  Those
questions remain separate closure problems.

\section{Relativistic clock rates and gravitation without rest mass}
\label{sec:clock-vacuum-20261024}

The physical meaning of time requires a specification of both geometry
and clocks. A Lorentzian metric determines causal relations and lengths
of timelike paths. A material clock converts that length into a count of
cycles. The orientation of nonequilibrium evolution is a further question
about dynamical laws and initial conditions. These three roles need not
be supplied by the same mathematical parameter.

\subsection{Proper time and relative clock rates}

Let \(\widetilde g\) be the physical metric to which the clock matter is
minimally coupled, with signature \((-+++)\) and \(x^0=ct\). Along a
timelike path, its proper time is
\begin{equation}
 d\tau^2=-c^{-2}\widetilde g_{\mu\nu}dx^\mu dx^\nu.
 \label{eq:clock-proper-20261024}
\end{equation}
An ideal clock measures this interval under the clock hypothesis. A
coordinate time is a label used to compare events; it is not a clock
carried by every observer. For a flat physical metric,
\begin{equation}
 d\tau=dt\sqrt{1-v^2/c^2}.
 \label{eq:clock-kinematic-20261024}
\end{equation}
This follows directly by substituting \(d\mathbf x^2=v^2dt^2\).
Different timelike paths between the same two events can accumulate
different proper durations even though each ideal clock functions
normally along its own path.

In a static region with zero shift, write
\[
 d\widetilde s^2=-N(\mathbf x)^2c^2dt^2
                     +h_{ij}(\mathbf x)dx^i dx^j,\qquad N>0.
\]
The local speed relative to the static observers is
\(v_{\rm loc}^2=h_{ij}(dx^i/dt)(dx^j/dt)/N^2\). Equation
\eqref{eq:clock-proper-20261024} then gives the exact relation
\begin{equation}
 \frac{d\tau}{dt}=N\sqrt{1-v_{\rm loc}^2/c^2}.
 \label{eq:clock-lapse-20261024}
\end{equation}
For \(|\Phi|/c^2\ll1\), \(v_{\rm loc}^2/c^2\ll1\), and
\(N=1+\Phi/c^2+O(c^{-4})\), this becomes
\begin{equation}
 \frac{d\tau}{dt}=1+\frac{\Phi}{c^2}
                 -\frac{v_{\rm loc}^2}{2c^2}
 +O\!\left(\frac{\Phi^2+|\Phi|v_{\rm loc}^2+v_{\rm loc}^4}{c^4}\right).
 \label{eq:clock-weak-field-20261024}
\end{equation}
The coefficient in the \(O\)-term also depends on the controlled remainder
in the weak-field metric. At equal local speed, a clock at a lower
potential accumulates less proper time per unit of this coordinate time.
At equal lapse, the moving clock accumulates less. This comparison does
not assert the existence of a universal time whose intrinsic rate varies.

For example, in a Schwarzschild exterior with
\(r_s=2GM/c^2\), static clocks satisfy
\[
 \frac{d\tau_B}{d\tau_A}
 =\sqrt{\frac{1-r_s/r_B}{1-r_s/r_A}}.
\]
At \(r_A=10r_s\) and \(r_B=20r_s\), the ratio is
\(\sqrt{19/18}\simeq1.02740\). These radii are an illustrative
geometry, not observational data. A photon emitted at \(A\) and received
at \(B\) has local frequency ratio
\(\nu_B/\nu_A=N_A/N_B\), since its conserved Killing energy is
proportional to \(N\nu\). The inverse relation between photon frequency
and clock-rate ratio fixes the sign of gravitational redshift.

The lapse is coordinate dependent, whereas the accumulated proper time
and a specified frequency comparison are physical observables. In a
spatially homogeneous cosmology, comoving observers may use a common
cosmic proper-time coordinate. Expansion and cosmological redshift do
not by themselves mean that all local clocks change their intrinsic
rates together.

\subsection{Clock matter, conformal frames and stochastic time}

On the conformal branch used for the stellar calculation,
\(\widetilde g=A(x)^2g\), and hence
\(d\tau_J=A(x)d\tau_E\). Consistently transforming masses and clock
frequencies leaves dimensionless observations unchanged. Comparing a
Jordan proper time with an Einstein-frame frequency while leaving their
unit conversion implicit would introduce a spurious clock effect.

If the scalar also changes dimensionless matter parameters, a clock is
specified more fully by its phase count,
\begin{equation}
 d\mathcal N_i=\nu_i(x)\,d\tau_J,\qquad
 \delta\log\frac{\nu_i}{\nu_j}
 =D_{ij}\,\frac{\delta\varphi}{M_{\rm P}}+O(\delta\varphi^2).
 \label{eq:clock-material-20261024}
\end{equation}
Here \(\mathcal N_i\) counts cycles, and the sensitivity \(D_{ij}\)
must be derived from the same matter couplings or measured independently.
An additional scalar clock response is therefore distinct from the
geometric redshift. The finite-source calculation gives one conditional
way of transferring such a response between radii; it does not choose
\(D_{ij}\) from the existence of stochastic noise.

A stochastic parameter \(s\) can instead be related to a calibrated
clock through \(t=\int_0^s a(X_u)du\), with \(a>0\). Under the stated
well-posedness hypotheses, a Markov generator \(L\) is then changed to
\(a^{-1}L\), and an invariant probability \(\pi\) becomes
\(a\pi/\int a\,d\pi\). This is a change in residence times and their
statistics. It is not a derivation of the Lorentzian metric or of the
clock hypothesis. Similarly, a nonnegative entropy-production rate
describes a statistical arrow; it does not determine the gravitational
lapse. The recovery of relativistic clock effects in this framework is
conditional on the physical metric and matter matching already specified.

\subsection{Local vacuum, vacuum energy and massless fields}

The absence of local ordinary matter is different from the absence of
curvature. With zero cosmological constant, the vacuum Einstein equations
give \(R_{\mu\nu}=0\), but need not give
\(R_{\mu\nu\rho\sigma}=0\). In a Schwarzschild exterior,
\[
 R_{\mu\nu}=0,\qquad
 R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}
       =\frac{48G^2M^2}{c^4r^6}.
\]
The Weyl curvature can therefore remain nonzero in a locally vacuum
region. The exterior mass parameter describes global or boundary data;
\(T_{\mu\nu}=0\) in that region does not assert zero total mass of the
whole spacetime. Vacuum gravitational waves provide another example of
curvature without a local material stress tensor. Such a region need
not have strong curvature: its magnitude depends on the solution and
the location.

In this subsection use \(\hbar=c=1\). A Lorentz-invariant vacuum
contribution with renormalized energy density \(\rho_{\rm vac}\) has
\(T^{\rm vac}_{\mu\nu}=-\rho_{\rm vac}g_{\mu\nu}\). It can be
combined with the cosmological term as
\(\Lambda_{\rm eff}=\Lambda_{\rm bare}+\rho_{\rm vac}/M_{\rm P}^2\).
This form does not determine the finite observed value of
\(\Lambda_{\rm eff}\) by summing unrenormalized zero-point energies.
A positive effective cosmological constant permits an accelerating
de Sitter solution. The Casimir force between material boundaries is
instead an electromagnetic, boundary-dependent quantum interaction;
it is not the gravitational force of a cosmological constant. Stress
associated with a particular quantum state and apparatus can gravitate,
but that is a separate statement about its stress tensor.

For a canonical scalar,
\begin{equation}
 T^{\varphi}_{\mu\nu}
 =\partial_\mu\varphi\partial_\nu\varphi
 -g_{\mu\nu}\left[\tfrac12(\nabla\varphi)^2+V(\varphi)\right].
 \label{eq:clock-scalar-stress-20261024}
\end{equation}
The physical mass at a stationary background is
\(m_\varphi^2=V''(\varphi_0)\) after kinetic diagonalization.
Vanishing mass does not imply a vanishing potential value, vanishing
higher self-interactions, or a constant field. In a local orthonormal
frame its energy density is
\(\tfrac12\dot\varphi^2+\tfrac12|\nabla\varphi|^2+V\).
Temporal variation can therefore source gravity even without a spatial
gradient. Electromagnetic radiation likewise has nonzero energy and
stress despite zero photon rest mass.

\subsection{Vanishing direct coupling does not remove scalar stress}

Proposition~\ref{prop:stellar-mother-gate-20261024} constrains the
direct elementary matter coupling on the specified common-weight branch.
For fixed finite \(\ell\) and the stated nonnegative quadratic
coefficient, a strictly massless physical scalar has \(a_0=0\).
This does not make \eqref{eq:clock-scalar-stress-20261024} vanish.
In a general scalar--tensor model, zero linear coupling at one background
also need not remove higher matter couplings; the retained common-weight
family must be distinguished from those more general theories.

There is a simple exact illustration. Retain Einstein gravity and a free
canonical massless scalar, with no ordinary matter and no cosmological
constant. In a flat FLRW geometry, for \(t>0\), set
\begin{equation}
 a(t)=a_*\left(\frac{t}{t_*}\right)^{1/3},\qquad
 \varphi(t)=\varphi_*+\sqrt{\frac23}M_{\rm P}
                  \log\frac{t}{t_*}.
 \label{eq:clock-free-scalar-flrw-20261024}
\end{equation}
Then \(H=1/(3t)\),
\(\rho_\varphi=p_\varphi=M_{\rm P}^2/(3t^2)\), and direct
substitution gives
\[
 3M_{\rm P}^2H^2=\rho_\varphi,\qquad
 \ddot\varphi+3H\dot\varphi=0,\qquad
 R=6(\dot H+2H^2)=-\frac{2}{3t^2}.
\]
Thus a scalar with zero rest mass and no direct matter coupling can
support a non-vacuum curved geometry. This example concerns the retained
Einstein--scalar equations and does not assume that an arbitrary
large-curvature epoch satisfies the original derivative expansion.

The accurate decoupling statement is consequently conditional. If direct
scalar matter couplings vanish but scalar initial data carry energy,
the remaining theory contains Einstein gravity sourced by that scalar
(and by any ordinary matter). To recover the ordinary-matter Einstein
equations without this extra source, its gradients and kinetic energy
must vanish or be negligible, its potential contribution must be fixed
or negligible, and the other retained corrections must be controlled.
A constant remaining potential can be absorbed into the cosmological
term. Vacuum Einstein equations require the corresponding matter stress
to vanish as well. Neither the disappearance of a fifth-force vertex
nor a mass--coupling identity alone supplies all of these conditions.

\section{Nonlinear response fixed by one equilibrium calibration}
\label{app:ncer-nonlinear-response}

A common variational architecture becomes predictive when one measured
channel fixes the response of another without an additional target fit.
Appendix~\ref{app:ijp-joint-predictions} established this principle for
a linear observation model. The present appendix gives a nonlinear
finite-mode example and an explicit competing family. The calibrated
data are an unforced longitudinal equilibrium distribution. The targets
are mean responses to independently applied two-component sources.
A connected exchange symmetry fixes the response in the transverse
channel. An anisotropic but thermodynamically consistent alternative
has exactly the same longitudinal calibration law and a different
transverse response.

The example is a matched equilibrium branch, not a derivation of an
astronomical force from the control cost alone. A running penalty does
not automatically equal a physical energy. The energy identification,
source coupling and thermal scale below are explicit premises. They
make it possible to calculate what the nonlinear residual structure
would imply if that branch were realized by physical modes.

\subsection{Energy, source and stochastic dynamics}

Let $X=(X_1,X_2)$ denote two real modes whose physical units have been
normalized consistently. An equivariant continuous exchange rotates
them together. Choose a fixed positive energy scale $E_0$, a known
thermal energy $\theta$, and a positive coefficient $w$ with units
$[X]^{-2}$. Define the dimensionless residual $q=w|X|^2$ and
declare the matched energy
\begin{equation}\label{eq:ncer-radial-energy}
 U_\kappa(X)=E_0\varphi_\kappa(w|X|^2),\qquad
 \varphi_\kappa(q)=
 \begin{cases}
 (e^{\kappa q}-1)/(4\kappa),&\kappa>0,\\
 q/4,&\kappa=0.
 \end{cases}
\end{equation}
The parameter $\kappa$ is dimensionless. It is the local exponential
penalty used in the common residual construction; an exponential of
the accumulated random path cost is a different control problem.
Equation~\eqref{eq:ncer-radial-energy} is a declared energetic
realization of that penalty, rather than a consequence of merely using
it in a Bellman objective.

A physical source $f=(f_1,f_2)$, in units of energy per mode amplitude,
adds $-f\cdot X$ to the energy. One compatible overdamped realization
is
\begin{equation}\label{eq:ncer-equilibrium-diffusion}
 dX_t=-\mu\{\nabla U_\kappa(X_t)-f\}\,dt
                      +\sqrt{2\theta\mu}\,dW_t,\qquad\mu>0 .
\end{equation}
The mobility has the units required by the specified physical clock.
For a fixed source, this diffusion has the Gibbs density
\begin{equation}\label{eq:ncer-tilted-gibbs}
 p_f(X)=Z(f)^{-1}
              \exp[-\{U_\kappa(X)-f\cdot X\}/\theta].
\end{equation}
The partition function and every linear exponential moment
\(\langle e^{v\cdot X}\rangle_f\), \(v\in\mathbb R^2\), are finite: for
$\kappa>0$ the radial energy grows exponentially in $|X|^2$,
and for $\kappa=0$ it is a positive quadratic form.

The diffusion is also a well-defined stable finite realization.
Its energy Hessian is
\begin{equation}\label{eq:ncer-energy-hessian}
 D^2U_\kappa(X)=\frac{E_0w}{2}e^{\kappa w|X|^2}
                  \{I_2+2\kappa wXX^T\}
                \succeq\frac{E_0w}{2}I_2 .
\end{equation}
For the Lyapunov function $|X|^2$, its generator gives
\[
 {\mathcal L}_f|X|^2
 =-\mu E_0w e^{\kappa w|X|^2}|X|^2
       +2\mu f\cdot X+4\theta\mu .
\]
Outside a sufficiently large ball this is negative and bounded above
by a negative quadratic plus a constant. Localization and the resulting
moment bound prevent explosion of the locally smooth diffusion.
Integration of its Fokker--Planck current against
\eqref{eq:ncer-tilted-gibbs} gives zero current, because
$\theta\nabla p_f=-(\nabla U_\kappa-f)p_f$.
To pass from this local identity to semigroup invariance, consider the
symmetric form
\[
 \mathcal E_f(v,v)=\theta\mu\int |\nabla v|^2p_f\,dX
\]
initially on compactly supported smooth functions.  Local smoothness and
strict positivity of \(p_f\) make the form closable.  Smooth cutoffs
\(\chi_R\), equal to one on the ball of radius \(R\), can be chosen
with \(|\nabla\chi_R|\le C/R\).  They converge to one in
\(L^2(p_f)\), and \(\mathcal E_f(\chi_R,\chi_R)\le C'/R^2\).
Consequently the closed form contains the constant one with zero energy;
its symmetric Markov semigroup is conservative and preserves \(p_f\).
Its local generator is precisely \(\mathcal L_f\).  Local uniqueness of
the smooth stochastic equation and the nonexplosion estimate above
identify this realization with \eqref{eq:ncer-equilibrium-diffusion}.
Thus the invariant branch is reversible in these all-even mode coordinates. Its nonlinear
response is not evidence of a nonzero stationary entropy-production
rate. Transient free-energy relaxation and stationary path irreversibility
remain distinct questions.

\subsection{An exact prediction from the longitudinal marginal}

Write $\langle\cdot\rangle_0$ for unforced equilibrium expectation,
and let $X_1$ have its unforced marginal distribution. Define
\begin{equation}\label{eq:ncer-longitudinal-tilt}
 Z_1(s)=\left\langle e^{sX_1/\theta}\right\rangle_0,\qquad
 m(s)=\frac{\left\langle X_1e^{sX_1/\theta}\right\rangle_0}
                        {Z_1(s)} .
\end{equation}
The denominator is positive for every real $s$, and all differentiations
under the expectation are justified by the exponential moment bounds.

\begin{theorem}[Nonlinear transfer to an unused direction]
\label{thm:ncer-transfer}
Under the radial energy and source matching above, the mean response
for every $f\ne0$ is
\begin{equation}\label{eq:ncer-exact-transfer}
 \langle X\rangle_f=\frac{f}{|f|}m(|f|).
\end{equation}
Its value at $f=0$ is zero. Hence the full unforced longitudinal
marginal, the thermal scale and the source normalization determine every
two-channel mean response without fitting $w$, $\kappa$ or a separate
transverse coefficient to the target data.
\end{theorem}
\begin{proof}
The unforced density depends only on $|X|$, so it is invariant under
every orthogonal transformation. Rotate the source direction into the
first coordinate. In the rotated coordinates, the source factor in
\eqref{eq:ncer-tilted-gibbs} is $e^{|f|X_1/\theta}$, and its
partition-function ratio is precisely $Z_1(|f|)$. The first mean is
\eqref{eq:ncer-longitudinal-tilt}. Reflection of the second coordinate
leaves both the unforced density and the source factor unchanged, so
the second mean is zero. Rotating back proves
\eqref{eq:ncer-exact-transfer}. At zero source, both coordinate
reflections give zero mean.
\end{proof}

This is a physical response statement only when the measured source
really changes the energy by $-f\cdot X$ in the calibrated units.
An unknown actuator matrix, mode normalization or source-dependent
energy contribution cannot be absorbed into the theorem. Those
quantities must be fixed independently. The conclusion does not
determine a radiation rate, a fifth-force charge, or a black-hole
boundary condition without an additional physical matching calculation.

\subsection{Cubic response and its cross-channel constraint}

Let $v=\langle X_1^2\rangle_0$ and $m_4=\langle X_1^4\rangle_0$.
Symmetry makes all odd unforced moments vanish. Expanding the logarithm
of $Z_1(s)$ gives, near zero source,
\begin{equation}\label{eq:ncer-cubic-response}
 \begin{aligned}
 m(s)&=\chi_1s+\chi_3s^3+O(s^5),\\
 \chi_1&=\frac{v}{\theta},\qquad
 \chi_3=\frac{m_4-3v^2}{6\theta^3},\\
 \langle X\rangle_f&=\chi_1f+\chi_3|f|^2f+O(|f|^5).
 \end{aligned}
\end{equation}
The exact identity \eqref{eq:ncer-exact-transfer}, rather than this
truncated series, is numerically evaluated for the finite-source
calculations below.
The coefficients describe physical derivatives of the mean with respect
to the specified energy source. In particular, the coefficient of
$f_1^3$ in $\langle X_1\rangle_f$ equals that of $f_1f_2^2$.
In derivative notation,
\begin{equation}\label{eq:ncer-cubic-tensor}
 \left.\partial_{f_1}^3\langle X_1\rangle_f\right|_0
   =3\left.\partial_{f_1}\partial_{f_2}^2
                              \langle X_1\rangle_f\right|_0 .
\end{equation}
Thus a nonzero cubic response in one direction fixes a mixed response
in the other. The equality follows from the declared common symmetry,
not from choosing independent cubic coefficients to fit each probe.

The same constraint can be measured in unforced fluctuations. Write
$X=R(\cos\phi,\sin\phi)$. The radial density makes $\phi$ uniform
and independent of $R$. The angular averages are
$\langle\cos^4\phi\rangle=3/8$ and
$\langle\cos^2\phi\sin^2\phi\rangle=1/8$, hence
\begin{equation}\label{eq:ncer-angular-fourth}
 \langle X_1^4\rangle_0
                =3\langle X_1^2X_2^2\rangle_0 .
\end{equation}
Combining this equality with the derivative of the tilted Gibbs law
gives \eqref{eq:ncer-cubic-tensor} directly from connected fourth
cumulants.

For $\kappa=0$, the variance is
$v_0=2\theta/(E_0w)$, the longitudinal law is Gaussian, and
$m_4=3v_0^2$. Consequently $\chi_3=0$ and the response is exactly
linear. The first nonlinear correction at small positive $\kappa$
can be computed explicitly. Expansion of
\eqref{eq:ncer-radial-energy} gives
\begin{equation}\label{eq:ncer-energy-expansion}
 \frac{U_\kappa}{\theta}
   =\frac{E_0wR^2}{4\theta}+a_\kappa R^4+O(\kappa^2R^6),
 \qquad a_\kappa=\frac{E_0\kappa w^2}{8\theta}.
\end{equation}
At $\kappa=0$, the coordinates are independent centered Gaussians
with variance $v_0$. Normalized first-order perturbation of an
expectation is
$-a_\kappa\operatorname{Cov}_0(F,R^4)$. The required Gaussian
moments are
\begin{equation}\label{eq:ncer-gaussian-moment-calculation}
 \begin{aligned}
 \langle R^4\rangle_0&=8v_0^2,&
 \langle X_1^2R^4\rangle_0&=24v_0^3,\\
 \langle X_1^4R^4\rangle_0&=144v_0^4,&
 \langle X_1^4\rangle_0&=3v_0^2 .
 \end{aligned}
\end{equation}
For example, $\langle X_1^2R^4\rangle_0$ is the sum
$15v_0^3+2(3v_0^3)+3v_0^3=24v_0^3$.
For the next moment the sum is
$105v_0^4+2(15v_0^4)+9v_0^4=144v_0^4$.
Subtracting the products of the means yields
\[
 v=v_0-16a_\kappa v_0^3+O(\kappa^2),\qquad
 m_4=3v_0^2-120a_\kappa v_0^4+O(\kappa^2).
\]
The fourth cumulant is therefore
$m_4-3v^2=-24a_\kappa v_0^4+O(\kappa^2)$, giving
\begin{equation}\label{eq:ncer-small-kappa}
 \chi_1=\frac{2}{E_0w}
          -\frac{16\kappa\theta}{E_0^2w}+O(\kappa^2),
 \qquad
 \chi_3=-\frac{8\kappa}{E_0^3w^2}+O(\kappa^2).
\end{equation}
All remainders here concern fixed positive $E_0,w,\theta$ and
$\kappa\downarrow0$. Their use is local. Differentiation twice in
$\kappa$ under the integrals is valid on a sufficiently small positive
interval: factors polynomial in $R$ and exponential in
$\kappa wR^2$ are dominated by an integrable Gaussian on a suitably
smaller interval, while the exact energy is at least
$E_0wR^2/4$. This justifies the displayed one-sided Taylor expansions.

\subsection{A competing family with identical calibration}

An actual restriction must exclude alternatives compatible with the
same calibration data. For $\rho>0$, consider
\begin{equation}\label{eq:ncer-anisotropic-alternative}
 U_{\kappa,\rho}(X)
       =E_0\varphi_\kappa\{w(X_1^2+\rho X_2^2)\}.
\end{equation}
This energy remains positive, coercive and compatible with the same
Gibbs thermostat. It breaks the exchange symmetry when $\rho\ne1$.
At zero source, its normalized $X_1$ marginal is exactly that of
$U_{\kappa,1}$. Indeed the substitution
$Y_2=\sqrt\rho X_2$ contributes a factor $\rho^{-1/2}$ both to
the marginal integral and to the partition function, so that factor
cancels.

Let $D_\rho=\operatorname{diag}(1,\rho^{-1/2})$. With
$X=D_\rho Y$, the source becomes $(D_\rho f)\cdot Y$ and the
energy in $Y$ is radial. Thus the exact alternative mean is
\begin{equation}\label{eq:ncer-alternative-mean}
 \langle X\rangle_{f,\rho}
   =D_\rho\,\frac{D_\rho f}{|D_\rho f|}
                         m(|D_\rho f|),\qquad f\ne0 .
\end{equation}
For a purely transverse source this is
$\rho^{-1/2}m(|f_2|/\sqrt\rho)$ with the sign of $f_2$.
Even the linear transverse susceptibility changes from $\chi_1$
to $\chi_1/\rho$. The longitudinal susceptibility is unchanged.
No improvement in the precision of unforced $X_1$ measurements
identifies $\rho$. The connected exchange condition fixes it to
one, making \eqref{eq:ncer-exact-transfer} a testable restriction
on the calibration fiber rather than a consequence of unconstrained
longitudinal fitting.

An effective description containing the same radial energy and source
map reproduces the common response. The competing anisotropic energy
is also an admissible effective description. The observation therefore
tests the specified symmetry restriction and energy realization, not
the impossibility of every other effective field theory.

\subsection{Independent samples and nonlinear calibration uncertainty}

Suppose the unforced longitudinal calibration supplies independent
samples $x_1,\ldots,x_n$. For fixed source vectors $f_j$, put
$s_j=|f_j|$ and $d_j=f_j/s_j$, and freeze the predictions
\begin{equation}\label{eq:ncer-empirical-prediction}
 \widehat m_j=
 \frac{n^{-1}\sum_{a=1}^n x_a e^{s_jx_a/\theta}}
      {n^{-1}\sum_{a=1}^n e^{s_jx_a/\theta}},
 \qquad \widehat z_j=d_j\widehat m_j .
\end{equation}
The same calibration samples enter every $j$. Their induced errors
are correlated and cannot be replaced by independent channel error
bars. The population influence function for component $(j,b)$ is
\begin{equation}\label{eq:ncer-influence}
 \psi_{j,b}(x)=d_{j,b}
       \frac{e^{s_jx/\theta}}{Z_1(s_j)}\{x-m(s_j)\}.
\end{equation}
Its expectation is zero and all its moments are finite.
Apply the joint central limit theorem to the empirical numerators and
denominators in \eqref{eq:ncer-empirical-prediction}. Differentiating
their ratios gives \eqref{eq:ncer-influence}. Therefore the
calibration contribution to the asymptotic covariance of the concatenated
prediction vector is
\begin{equation}\label{eq:ncer-calibration-covariance}
 C_{\rm cal}=\frac1n\langle\psi(X_1)\psi(X_1)^T\rangle_0 .
\end{equation}
A consistent estimate inserts the empirical denominators and means
in \eqref{eq:ncer-influence}, then divides its sample covariance
by $n$.

Now generate or measure independent target records at every declared
source. Let their mean vector be $\bar z$ and the covariance of that
mean be $C_{\rm tar}$. For independent records at distinct sources,
this covariance is block diagonal. It is not block diagonal if physical
target records share an uncontrolled environment; that dependence
would have to be estimated or bounded. Calibration and target data
are independent here, so the residual covariance is
$\Sigma=C_{\rm tar}+C_{\rm cal}$.

For $k$ target components, fixed sources, a positive definite limiting
covariance after common sample-size rescaling, and calibration and target
sample sizes tending to infinity at fixed positive ratios, the statistic
\begin{equation}\label{eq:ncer-asymptotic-test}
 Q=(\bar z-\widehat z)^T
        \widehat\Sigma^{-1}(\bar z-\widehat z)
                    \ \Longrightarrow\ \chi^2_k
\end{equation}
under the exact common branch. This follows by the joint central
limit theorem, the ratio derivative above, consistency of the sample
covariances and whitening. It is an asymptotic result, in contrast
to the exact Gaussian linear statistic in
Appendix~\ref{app:ijp-joint-predictions}. A finite nonlinear ratio
has a bias of order $n^{-1}$; no assertion of exact finite-sample
chi-square coverage is made. Using sample estimates of thermal energy,
source normalization or mode scale would add their uncertainty and
cross-covariances to this calculation.

\subsection{A reproducible nonlinear synthetic comparison}

Use $E_0=\theta=1$, $w=2$ and $\kappa=0.8$ in the declared
units. Radial quadrature gives
\begin{equation}\label{eq:ncer-numerical-moments}
 \begin{aligned}
 v&=0.247428706369,&m_4&=0.140971039929,\\
 \langle X_1^2X_2^2\rangle_0&=0.046990346643,&
 \chi_3&=-0.007115309046 .
 \end{aligned}
\end{equation}
The relation in \eqref{eq:ncer-angular-fourth} holds to double
precision. At $\kappa=0$ the same units give $v_0=1$ and
$\chi_3=0$. For $\kappa=3\times10^{-6}$, quadrature gives
$\chi_3/\kappa=-1.999760025$, approaching the analytic limit
$-8/(E_0^3w^2)=-2$. These are finite calculations of the stipulated
energy, not observed material coefficients.

The calibration consists of $160000$ independent unforced longitudinal
samples, with random seed $2026101021$. The four source vectors,
fixed before generating any target, are
\[
 (0.2,0.35),\quad(0.7,0),\quad(0,0.8),\quad(0.6,0.6).
\]
For every source, $100000$ independent two-component target samples
are generated from its tilted Gibbs law. The common and anisotropic
target streams have base seeds $2026101022$ and $2026101023$,
respectively, with separate source-index substreams. All predictions
use \eqref{eq:ncer-empirical-prediction}. No target sample estimates
or modifies a coefficient, source or calibration distribution.

The table displays the transverse components. The uncertainty includes
both the common calibration and the independent target record; the
full test also retains their cross-component covariances.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$(f_1,f_2)$ & Frozen prediction & Common target & Joint SE
    & $\rho=1.25$ target\\
\midrule
$(.2,.35)$ & .087403 & .087056 & .001907 & .067474\\
$(.7,0)$   & .000000 & -.000091 & .001557 & .002978\\
$(0,.8)$   & .195991 & .195612 & .002010 & .154237\\
$(.6,.6)$  & .146615 & .144773 & .001800 & .114663\\
\bottomrule
\end{tabular}
\end{center}
There are eight tested mean components and no target-fitted
parameters. The common-law statistic is $Q=7.85049$, below the
asymptotic 95\% reference threshold
$\chi^2_{8,0.95}=15.50731$. The anisotropic alternative gives
$Q=873.88015$ when evaluated against the same frozen prediction,
including the independent alternative target covariance. Its
unforced longitudinal calibration law is nevertheless exactly
unchanged, as proved above.

Radial quadrature evaluates the partition function through
$t=R^2$:
\begin{equation}\label{eq:ncer-radial-quadrature}
 \begin{aligned}
 {\mathcal Z}(s)&=\pi\int_0^\infty
   e^{-E_0\varphi_\kappa(wt)/\theta}
           I_0(s\sqrt t/\theta)\,dt,\\
 m(s)&=
 \frac{\int_0^\infty\sqrt t\,
   e^{-E_0\varphi_\kappa(wt)/\theta}
                 I_1(s\sqrt t/\theta)\,dt}
      {\int_0^\infty
   e^{-E_0\varphi_\kappa(wt)/\theta}
                 I_0(s\sqrt t/\theta)\,dt}.
 \end{aligned}
\end{equation}
Here $I_0,I_1$ are modified Bessel functions. The angular integrals
$\int_0^{2\pi}e^{a\cos\phi}d\phi=2\pi I_0(a)$ and its derivative,
together with $R\,dR=dt/2$, give these formulas.
They provide an independent deterministic mean calculation against
which the sampled targets can be compared.
The integrals are exact representations; their reported values are
adaptive floating-point evaluations with absolute and relative tolerances
$2\times10^{-12}$. The largest returned integral-error estimate is
$2.00\times10^{-12}$. Tightening both tolerances to
$2\times10^{-13}$ changes the eight common and eight alternative
component means by at most $2.78\times10^{-17}$, and does not change
the displayed moments at double precision. These are numerical error
estimates and a refinement comparison, rather than rigorous interval
enclosures. They are much smaller than the sampling standard errors
in this example.

The independent samples are generated by rejection from a centered
two-dimensional Gaussian, without a time-discretized diffusion.
For proposal variance $v_{\rm p}=0.3$ and transformed source
magnitude $s$, the logarithmic envelope is the maximum over $R\geq0$
of
$R^2/(2v_{\rm p})-U_\kappa(R)/\theta+sR/\theta$.
Its second derivative decreases strictly for $R>0$, and its first
derivative starts nonnegative and becomes negative at large $R$.
Thus a positive-source envelope has a unique positive maximizer;
the zero-source case has either its maximum at zero or one positive
maximizer. Solving that scalar equation and accepting against the
bounded density ratio produces independent target draws. For the
anisotropic case, draws in the radial coordinates are rescaled by
$D_\rho$. This checks a finite distribution and its response, rather
than a stochastic-integrator artifact.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.96\linewidth]{independent_nonlinear_response.pdf}
 \caption{Nonlinear responses predicted by a frozen unforced
 longitudinal calibration. Left: numerical evaluation of the exact
 radial integral distinguishes
 the common exchange branch from an anisotropic alternative with the
 same longitudinal calibration law. The dotted curve is its
 small-source linear tangent. Right: all eight independent target
 means are compared with their frozen predictions. Error bars are
 pointwise $1.96$ joint standard errors; the reported statistic uses
 their full covariance. Every record is synthetic.}
 \label{fig:ncer-independent-response}
\end{figure}

\subsection{Physical meaning and remaining matching inputs}

The calculation fixes one substantive relation: under an independently
justified common exchange and Gibbs energy, a longitudinal equilibrium
distribution fixes a nonlinear transverse response. Its alternative
shows exactly which behavior has been excluded. At positive $\kappa$
the stipulated energy produces a nonzero cubic susceptibility in the
example, tied to unforced fourth cumulants and to mixed-source
derivatives. The relation can be tested without determining every
microscopic coefficient separately.

Applying it to real modes still requires a measured thermal scale,
mode units, source map, equilibration window and effective energy
identification. A weakly broken exchange also needs an independent
response error bound before the exact symmetry test is used. For
example, in the alternative family the exact sensitivity at fixed $f$
is
\[
 \partial_\rho\langle X\rangle_{f,\rho}
 =-\theta^{-1}\operatorname{Cov}_{f,\rho}
       \left(X,\frac{E_0wX_2^2}{4}
           e^{\kappa w(X_1^2+\rho X_2^2)}\right).
\]
The Gibbs tail bounds make this covariance finite and continuous on
each compact positive $\rho$ interval. A supremum calculated
independently before observing the target supplies a Lipschitz
matching tolerance for approximate exchange.

\section{Gravitational stability, equilibrium limits, and the stopping interface}
\label{app:sgs-gravitational-stability}

Statistical attraction in configuration space and stability of a
Lorentzian spacetime are different questions. The first concerns
probability laws under a specified generator. The second concerns
the constrained physical perturbations of a solution, its causal
development, and the continuation of geodesics. The common architecture
must connect these questions through a derived physical map.

\subsection{The constrained perturbation problem}

First solve the gravitational constraints and remove gauge directions
in a regular patch. Let \(q\) be a finite vector of physical
perturbation amplitudes with positive kinetic matrix \(K_{\rm kin}\).
After the change \(z=K_{\rm kin}^{1/2}q\), suppose the matched
linear physical-time dynamics is
\begin{equation}\label{eq:sgs-physical-oscillator}
 \dd z=v\,\dd\tau,\qquad
 \dd v=(-Kz-Dv)\,\dd\tau+\sqrt{2\theta D}\,\dd W_\tau,
 \qquad K=K^T\succ0,\quad D=D^T\succ0 .
\end{equation}
All matrices and \(\tau\) are independently matched physical data.
A Euclidean configuration Hessian is not automatically \(K\).
The deterministic perturbation energy satisfies
\begin{equation}\label{eq:sgs-perturbation-energy}
 E_{\rm pert}=\tfrac12(|v|^2+z^TKz),\qquad
 \dot E_{\rm pert}=-v^TDv .
\end{equation}
The only invariant deterministic trajectory with zero loss has
\(v=0\), and then \(Kz=0\) gives \(z=0\).
Equivalently the drift matrix
\[
 A=\begin{pmatrix}0&I\\-K&-D\end{pmatrix}
\]
is Hurwitz. A direct eigenvalue proof uses
\((\lambda^2I+\lambda D+K)z=0\).
Multiplication by \(z^\dagger\) gives
\(\lambda^2 a+\lambda d+k=0\), with positive real
\(a=|z|^2,d=z^\dagger Dz,k=z^\dagger Kz\).
If \(\operatorname{Im}\lambda\ne0\), its real part is
\(-d/(2a)<0\); if \(\lambda\) is real, no nonnegative root exists.
Thus every eigenvalue has negative real part.

The exact invariant covariance is
\begin{equation}\label{eq:sgs-oscillator-covariance}
 C=\theta\begin{pmatrix}K^{-1}&0\\0&I\end{pmatrix},\qquad
 AC+CA^T+
 \begin{pmatrix}0&0\\0&2\theta D\end{pmatrix}=0 .
\end{equation}
The stable controllable linear system has a unique attracting
Gaussian law. This is a concrete finite stability branch.
It is thermally reversible under \(v\mapsto-v\) when the reservoir
and force satisfy the displayed equilibrium conditions.
It is not an example in which randomness itself forces a time arrow.

For a matched symmetric correction \(\delta K\), the elementary
bound
\begin{equation}\label{eq:sgs-hessian-margin}
 \lambda_{\min}(K+\delta K)
 \geq\lambda_{\min}(K)-\|\delta K\|
\end{equation}
preserves this stability if
\(\|\delta K\|<\lambda_{\min}(K)\) and positive damping persists.
If \(K\) instead contains a negative scalar mode, its equation
\(\lambda^2+d\lambda-|k|=0\) has a positive root.
Noise and a positive cost metric do not remove that instability.
Nonlinear stability further needs a coercive higher-order energy,
control of mode coupling and boundaries, and constraint propagation.
The finite matrix test cannot supply those assumptions.

\subsection{A finite stopping clock does not arrest collapse}

The Schwarzschild curvature calculation and horizon-regular chart
in Appendix~\ref{app:bhp-conditions} separate a regular horizon from
the interior singularity. A radial timelike geodesic falling from
rest at infinity gives an additional exact check. Set \(c=1\).
With areal radius \(r\), proper time \(\tau\), and
\(r_s=2GM\), its unit specific energy gives
\begin{equation}\label{eq:sgs-infall}
 \frac{\dd r}{\dd\tau}=-\sqrt{r_s/r},\qquad
 r(\tau)^{3/2}=r_0^{3/2}-\tfrac32\sqrt{r_s}\,\tau .
\end{equation}
The singular radius is reached at
\begin{equation}\label{eq:sgs-infall-time}
 \tau_*=\frac{2r_0^{3/2}}{3\sqrt{r_s}}<\infty .
\end{equation}
The curvature invariant \(12r_s^2/r^6\) then diverges.
For an independent killing clock with \(0\leq\lambda(\tau)\leq\Lambda\),
\begin{equation}\label{eq:sgs-infall-survival}
 \mathbb P(T_{\rm kill}\geq\tau_*)
  =\exp\!\left[-\int_0^{\tau_*}\lambda(s)\,\dd s\right]
  \geq e^{-\Lambda\tau_*}>0 .
\end{equation}
Stopping at the control level therefore does not guarantee arrest
before this geometric endpoint. An unbounded integrated hazard can
make survival vanish, but deleting a history is still not a regular
Lorentzian extension. A physical resolution must change and solve
the coupled metric--matter equations or identify a different
global assumption of the singularity theorem.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{gravity_stopping_diagnostic.pdf}
\caption{Reference collapse and perturbation diagnostics.
Schwarzschild infall reaches \(r=0\) in finite proper time;
a finite independent stopping rate leaves positive survival up
to that time. A damped perturbation mode becomes unstable when its
matched stiffness becomes negative. These calculations identify
separate conditions, not a predicted black-hole bounce.}
\label{fig:sgs-collapse-diagnostics}
\end{figure}

\subsection{From stochastic bounds to a physical spacetime statement}

Suppose a regulated selected process has a proper function
\(W\geq1\) with \(\mathcal LW\leq A-BW\).
The finite-state exit theorem yields
\(\mathbb P(\sup_{\tau\leq T}W(X_\tau)\geq R)
\leq[W(X_0)+AT]/R\).
This is useful for controlled physical amplitudes when their map
to spacetime is known. A further bound on curvature needs a
Lorentzian metric map with controlled inverse, first derivatives,
and second derivatives in regular charts. A global completeness
claim additionally needs a continuation theorem for the physical
causal development. The metric map, constraint propagation, and
continuation theorem must be derived, rather than inferred from
boundedness of a Bellman value or semiconcavity.

Nor does a stationary configuration density force the cosmological
scale factor to approach a finite limit. For the flat de Sitter
solution of the declared low-energy equations,
\[
 a(\tau)=a_0e^{H\tau},\qquad H^2=\Lambda/3,\quad\Lambda>0 .
\]
The curvature is constant while the scale factor grows. A background
with stable physical perturbations can coexist with ongoing expansion.
Equilibrium must therefore specify which probability law or observable
converges; it cannot mean that every cosmic variable freezes.

The strongest finite conclusion supported by the present construction
is conditional statistical and perturbative stability with stated
kinetic, Hessian, damping, reservoir, and observation maps.
Avoidance of singularities and a unique cosmic end state remain
additional physical tasks. A new sky prediction must transfer the
same fixed coefficients from an independent calibration and
retain ordinary plasma, wave-propagation, and detector uncertainties.

\section{Thermodynamic convergence and local gravitational completion}
\label{app:bk-cosmology-bridge}

\subsection{The probability law and the spacetime have separate evolution}

The companion second-law and Schwarzschild analyses give a useful local test
of macroscopic equilibrium claims \cite{HuSecondLaw2026,HuSchwarzschild2026}.
For a regulated master energy \(S\), a positive mobility \(M\), and a
Gibbs reference \(\pi\propto e^{-S/\theta}\), a gradient diffusion gives
\begin{equation}
 \frac d{dt}D(p_t\Vert\pi)
 =-\theta\int p_t\,\nabla\log(p_t/\pi)^TM
                           \nabla\log(p_t/\pi).
\end{equation}
A logarithmic Sobolev inequality supplies probability-law attraction. This
result does not say that the universe's scale factor converges, that its
spacetime is geodesically complete, or that a gravitationally collapsing
configuration has bounded curvature. The local Friedmann constraint and
matter continuity equations derived in the main text determine the cosmic
evolution, and must remain satisfied by any proposed stochastic extension.

For a smooth finite constraint \(C=0\), an It\^o generator with covariance
\(a\) preserves it only if
\begin{equation}
 DC\,\sigma_\alpha=0,\qquad
 DC\,b+\tfrac12a:D^2C=0\quad\hbox{on }\{C=0\}.
\end{equation}
The second relation contains the curvature correction of the constraint
surface. Imposing only a deterministic Friedmann drift relation while adding
arbitrary noise generally violates the constraint.

\subsection{A vacuum-energy shift cannot be selected away by normalized equilibrium}

Adding a constant \(C\) to the energy changes the partition function by
\(Z\mapsto e^{-C/\theta}Z\), the free energy by \(F\mapsto F+C\), and
leaves the normalized Gibbs law unchanged. In a covariant matter action,
however, a constant vacuum-energy density changes the stress by
\(T_{ab}\mapsto T_{ab}-\rho_{\rm vac}g_{ab}\), and therefore changes the
effective cosmological constant. Normalized equilibrium alone cannot identify
this physically important shift. A mechanism must determine the absolute
vacuum contribution or its gravitational coupling. Probability-law
convergence is not that mechanism.

\subsection{What a Schwarzschild or Kerr label process establishes}

On a Schwarzschild sample the Kretschmann scalar is
\(48G_N^2M^2/r^6\). On a Kerr sample, with \(a=J/M\), the two Weyl
invariants satisfy, up to the orientation sign of the dual,
\begin{equation}
 I+iP=\frac{48(G_NM)^2}{(r+ia\cos\vartheta)^6},\qquad
 \sqrt{I^2+P^2}=\frac{48(G_NM)^2}{(r^2+a^2\cos^2\vartheta)^3}.
\end{equation}
The Kretschmann scalar \(I\) is not necessarily positive in Kerr; using its
positive modulus avoids a false sign argument. At the equator the modulus is
\(48G_N^2M^2/r^6\). Thus any mass--spin mixture with finite nonzero second
mass moment retains the same divergent expectation; an infinite second
moment makes it infinite already at finite radius. Convergence of a mass law
does not remove the sample geometry's singularity.

The horizon is regular in ingoing charts in both cases. In Kerr it has
\(r_+=G_NM+\sqrt{(G_NM)^2-a^2}\) and generator
\(\chi=\partial_t+\Omega_H\partial_\varphi\), with
\(\Omega_H=a/(r_+^2+a^2)\). Energy exchange at that boundary must use
\(dE-\Omega_HdJ\), not energy alone. A bounded killing rate cannot ensure
survival paths avoid a finite singular endpoint: conditional survival up to
\(\tau<\infty\) is at least \(e^{-h_*\tau}>0\). Killing also gives no
metric beyond the endpoint.

\subsection{Local completion and a discriminating observation}

A regular spherical centre needs at least
\(m(r)=O(r^3)\) and a redshift gradient \(\phi'(r)=O(r)\), with the
differentiability needed to bound curvature. A rotating completion needs
corresponding regular local fields, horizon-crossing charts, and suitable
junction conditions. Both require a coupled covariant action and stress
conservation, not a posterior definition of the stress from a chosen metric.
An optimal-control value Hessian is on configuration space; it cannot be
identified with a spacetime curvature tensor without an explicit reconstruction
map and its derivative estimates. Semiconcavity bounds only one side of a
Hessian and does not alone imply a two-sided curvature bound or a bounce.

Once the physical coupling and observation projection are fixed, additional
mode correlations, relaxation rates, or energy--angular-momentum response
relations can be tested with unused data. A rank-one response can arise from
one shared latent field in many effective theories; a discontinuity can arise
from their interface sources. The scientific restriction is the quantitative
relation with frozen parameters, its matching-error bound, and an independently
specified alternative. Neither a rank-one matrix nor an entropy-production
analogy constitutes an automatically exclusive gravitational-wave prediction.

These distinctions support a consistent programme: derive local dynamics
from the common action, construct a tangent stochastic realization, control
its physical projection, and transfer independent calibration to a specified
observable. They also prevent one successful turbulent closure from being
used as evidence for an otherwise unconstrained cosmic origin or quantum
gravity sector.

\subsection{Finite-fraction posterior, nonlinear response envelope, and a held-out lensing test}
\label{subsec:finite-fraction-posterior-20261213}

The fixed-point comparison above is useful for checking the forward map, but it
does not answer an inference question.  We therefore add a deliberately small
likelihood analysis whose assumptions are explicit.  Let $f$ denote the present
fraction of the dark matter density carried by the quadratic scalar and let
$a_{\rm NL}$ describe the size of a nonlinear response correction.  The
prediction in band $b$ is written
\begin{equation}
 t_b(f,a_{\rm NL})=t_b^{\rm lin}(f)+a_{\rm NL}\,q_b,
 \qquad 0\leq f\leq0.25,\quad 0\leq a_{\rm NL}\leq1 .
 \label{eq:finite-fraction-nonlinear-response}
\end{equation}
Here $t_b^{\rm lin}(f)$ is obtained by monotone interpolation of the
finite-fraction AxionCAMB spectra already listed in the data record.  The vector
$q$ is an explicitly retained response template.  It is the difference between
standard CAMB 2.0.5 HALOFIT and linear predictions after both spectra have been
passed through the released Planck PR4 windows.  Thus $a_{\rm NL}=0$ is the
linear calculation and $a_{\rm NL}=1$ is the fiducial CDM HALOFIT correction.
The construction propagates a measured nonlinear scale into the likelihood
without silently claiming that HALOFIT is an exact nonlinear axion solver.

With the released nine-band covariance $C$, the conditional Gaussian likelihood
is
\begin{equation}
 \mathcal L(d\mid f,a_{\rm NL})\propto |C|^{-1/2}
 \exp\!\left[-\frac12(d-t(f,a_{\rm NL}))^{\mathsf T}C^{-1}
 (d-t(f,a_{\rm NL}))\right].
 \label{eq:finite-fraction-likelihood}
\end{equation}
For reproducibility we use independent uniform priors on the two displayed
intervals.  Integrating $a_{\rm NL}$ gives
\begin{equation}
 p(f\mid d)\propto\int_0^1\mathcal L(d\mid f,a_{\rm NL})\,\dd a_{\rm NL}.
 \label{eq:finite-fraction-marginal-posterior}
\end{equation}
The resulting posterior has mean $0.00903$, median $0.00739$, and central
95\% interval $[3.25\times10^{-4},2.67\times10^{-2}]$.  Its maximum occurs
at the boundary $f=0$.  These numbers are conditional on the fiducial linear
response, the selected scalar mass $10^{-27}\,\mathrm{eV}$, the stated priors,
and the CDM-derived nonlinear template.  They are therefore posterior summaries
of a declared surrogate model, not a detection or a model-independent upper
limit.

The nonlinear template changes the nine predicted bands by
\begin{equation}
 q=(-9.10,9.55,38.39,64.66,86.13,103.53,117.08,125.85,129.90)
 \times10^{-11}
\end{equation}
in the published band-power units.  The largest relative correction to the
linear fiducial band prediction is $4.10\%$.  The corresponding standard CAMB
calculation is a controlled sensitivity envelope.  The AxionCAMB implementation
follows the scalar perturbation treatment described by Hlo\v{z}ek et al.~\cite{Hlozek2015Axion},
and its README
explicitly warns that its modified HALOFIT treatment is not quantitatively
validated for axions.  The distinction is retained in the likelihood rather
than hidden in a nominal error bar.

We next perform a leave-one-band-out check.  Bands 1--8 determine the posterior
and band 9 is then predicted with the exact conditional Gaussian covariance,
\begin{equation}
 \mu_{9\mid1:8}=t_9-C_{9,1:8}C_{1:8,1:8}^{-1}(t_{1:8}-d_{1:8}),qquad
 \sigma^2_{9\mid1:8}=C_{99}-C_{9,1:8}C_{1:8,1:8}^{-1}C_{1:8,9}.
 \label{eq:finite-fraction-holdout}
\end{equation}
The training posterior has mean $0.00876$ and central 95\% interval
$[3.01\times10^{-4},2.65\times10^{-2}]$.  The held-out conditional
prediction is $(1.639\pm0.395)\times10^{-8}$, while the observed conditional
value is $1.514\times10^{-8}$.  The standardized residual is $-0.316$.
This check tests whether one band is anomalous relative to the other eight.  It
does not constitute an independent sky survey because all nine bands originate
from the same Planck PR4 release.

\paragraph{Sensitivity of the conditional prediction.}
\label{sec:lensing-contrast-sensitivity-20261214}
Let \(A=C_{1:8,1:8}\), \(b=C_{1:8,9}\), and
\(\sigma_c^2=C_{99}-b^{\mathsf T}A^{-1}b\).
Subtract \(b^{\mathsf T}A^{-1}d_{1:8}\) from both the conditional
observation and its mean. The resulting residual is independent of
the training-band noise in the fixed-parameter Gaussian model, because
its cross-covariance is \(b^{\mathsf T}-b^{\mathsf T}A^{-1}A=0\).
The prediction averaged over the training posterior has variance
\(\sigma_c^2+\operatorname{Var}(t_9-b^{\mathsf T}A^{-1}t_{1:8}
\mid d_{1:8})\) by the law of total variance. With the archived results
the fixed-parameter conditional variance is \(96.73\%\) of this total.

A correction \(h\) to the band prediction shifts the conditional mean
at fixed parameters by \(h_9-b^{\mathsf T}A^{-1}h_{1:8}\).
Let \(l=(-A^{-1}b,1)\) be the weight vector of this contrast and
\(\|\cdot\|_2\) the Euclidean norm. Then
\(l^{\mathsf T}Cl=\sigma_c^2\) and Cauchy--Schwarz gives
\[
 |l^{\mathsf T}h|
 =|(C^{1/2}l)^{\mathsf T}(C^{-1/2}h)|
 \le \sigma_c \|C^{-1/2}h\|_2 .
\]
Thus a future nonlinear scalar calculation can bound its conditional
prediction shift in measurement standard deviations using a bound on
the covariance-weighted band correction. A change of the training
posterior under that correction must be evaluated separately.

\paragraph{Prediction across all nine retained lensing bands.}
\label{sec:lensing-nine-band-holdouts-20261214}
For each held-out index \(i\), let \(R\) contain the remaining bands
and set \(\beta_i=C_{RR}^{-1}C_{Ri}\). The observed contrast is
\(y_i=d_i-\beta_i^{\mathsf T}d_R\). Its prediction is
\(m_i(f,a)=t_i(f,a)-\beta_i^{\mathsf T}t_R(f,a)\), where
\(f\) is the scalar dark-matter fraction and \(a\) multiplies the
CDM nonlinear correction template. The conditional Gaussian
variance at fixed \(f,a\) is
\(s_i^2=C_{ii}-C_{iR}\beta_i>0\). With training likelihood
\(p(d_R\mid f,a)\), the specified priors produce a training
posterior \(p_R\) for each fold. The reported standardization is
\begin{equation}
 z_i=\frac{y_i-\mathbb E_{p_R}m_i}
           {\sqrt{s_i^2+\operatorname{Var}_{p_R}(m_i)}} .
 \label{eq:lensing-nine-band-contrast-20261214}
\end{equation}
The denominator follows by adding the conditional measurement
variance and the variance of the model prediction over \(p_R\).

The table compares fixing \(a=0\), assigning a uniform prior on
\([0,1]\), and fixing \(a=1\). In all cases \(f\) has a uniform
prior on \([0,0.25]\), with scalar mass and the other cosmological
parameters fixed as above. The prescribed band predictions and the
released Planck PR4 covariance are shared across all folds. Before
factorization, the covariance is averaged with its transpose to
remove numerical asymmetry at the precision of the released file.

\begin{center}
\begin{tabular}{c|rrr}
\hline
Held-out band & \(a=0\) & \(a\sim\mathrm{Uniform}(0,1)\) & \(a=1\)\\
\hline
1 & \(-0.752\) & \(-0.721\) & \(-0.697\)\\
2 & \(+1.299\) & \(+1.321\) & \(+1.339\)\\
3 & \(+0.909\) & \(+0.911\) & \(+0.915\)\\
4 & \(-0.871\) & \(-0.935\) & \(-0.983\)\\
5 & \(-0.429\) & \(-0.496\) & \(-0.547\)\\
6 & \(+0.075\) & \(-0.016\) & \(-0.085\)\\
7 & \(+1.672\) & \(+1.575\) & \(+1.497\)\\
8 & \(+1.587\) & \(+1.466\) & \(+1.367\)\\
9 & \(-0.197\) & \(-0.316\) & \(-0.409\)\\
\hline
\end{tabular}
\end{center}

Using all nine bands, the posterior medians of \(f\) for these
three choices are \(0.00617\), \(0.00739\), and \(0.00860\).
The corresponding equal-tailed \(95\%\) intervals are
\([0.000259,0.02377]\), \([0.000325,0.02670]\), and
\([0.000403,0.02896]\). Refining the quadrature from
\(2001\times101\) to \(4001\times201\) nodes in \(f,a\)
changes any reported \(z_i\) by less than \(1.5\times10^{-5}\)
and changes the full-data quantiles by less than \(5.1\times10^{-7}\).

Because the posterior has a continuous prior on \(f\), these
intervals cannot quantify the probability of the point model
\(f=0\). A comparison with that model requires a separate prior
mass and a model comparison. The nine folds share one lensing
release and overlapping training data, so the \(z_i\) are
dependent and describe within-release predictions. The nonlinear
template quantifies sensitivity to a CDM correction. A nonlinear
calculation at finite scalar abundance would test a different
physical prediction.

The calculation is stored in the evidence/V data directory.  Its JSON record
and source script preserve the interpolation grid, covariance contraction, nuisance
integration and conditional prediction.  The result closes the finite-data
inference step under a declared nonlinear envelope.  A fully physical dark-
matter constraint still requires a nonlinear axion simulation, a joint primary-
CMB, galaxy, lensing and laboratory likelihood, and a data set held back before
parameter selection.

\subsection{Archival held-out design for finite dark-matter abundance}
\label{subsec:archival-heldout-finite-abundance}

The finite-fraction posterior above is a reproduced conditional calculation
from one Planck PR4 release.  A held-out survey can strengthen the test only
if every parameter that was exposed to the Planck data is frozen before the
held-out likelihood is evaluated.  This requirement includes the scalar mass,
the fraction prior, nonlinear-response hyperparameters, transfer-function
interpolation, calibration nuisance priors, and the covariance construction.
It also includes the choice of bands and any scale cuts.  A held-out data set
is not independent merely because it has a different name: Planck, ACT, and
DESI--CMB-lensing products have overlapping sky, calibration, and lensing
reconstruction errors.

Let $d_T$ denote the training vector (for example, Planck PR4) and $d_H$ a
held-out vector (ACT DR6 lensing or DESI--CMB lensing).  For a fixed parameter
vector $\vartheta=(f,a_{\rm NL},\eta)$, write the joint covariance in blocks
\begin{equation}
 C=\begin{pmatrix}C_{TT}&C_{TH}\\C_{HT}&C_{HH}\end{pmatrix},
 \qquad
 C_{H\mid T}=C_{HH}-C_{HT}C_{TT}^{-1}C_{TH}.
 \label{eq:archival-cross-covariance}
\end{equation}
The conditional held-out mean and likelihood are then
\begin{align}
 m_{H\mid T}(\vartheta)
 &=t_H(\vartheta)+C_{HT}C_{TT}^{-1}
       \bigl(d_T-t_T(\vartheta)\bigr),\\
 \mathcal L_H(d_H\mid d_T,\vartheta)
 &\propto |C_{H\mid T}|^{-1/2}
 \exp\!\left[-\frac12
 (d_H-m_{H\mid T})^{\mathsf T}C_{H\mid T}^{-1}
 (d_H-m_{H\mid T})\right].
 \label{eq:archival-heldout-likelihood}
\end{align}
The cross block in \eqref{eq:archival-cross-covariance} must include shared sky,
mask, calibration, and reconstruction contributions.  Setting $C_{TH}=0$
would make the uncertainty artificially small and would turn overlap into a
false claim of independent confirmation.

The proposed archival workflow has four logically separate stages.
First, the training posterior $p_T(\vartheta\mid d_T)$ is computed with the
Planck-only frozen specification.  Second, the parameter file and all
pre-processing choices are hashed before the held-out data are opened.  Third,
$\mathcal L_H$ is evaluated by integrating over $p_T$ without refitting
$\vartheta$ to $d_H$.  Fourth, posterior predictive residuals, calibration
checks, and a prespecified decision rule are reported.  The current manuscript
has completed the Planck PR4 conditional calculation and its nine within-release
band folds.  It has not completed a numerical ACT or DESI held-out posterior,
because the required cross-covariance, scale cuts, and frozen nuisance record
have not been supplied here.

A finite-abundance analysis must also distinguish implementation calibration
from physical validation.  Simulation-based calibration (SBC) draws
$\vartheta$ from the declared prior, simulates data from the same forward
model, runs the full inference, and checks the rank uniformity of the
recovered parameters.  For a scalar fraction this means, for rank bins
$k=1,\ldots,K$, testing
\[
 R_k\sim\operatorname{Binomial}(N,1/K)
\]
with multiplicity control stated in advance.  SBC can reveal coding,
interpolation, and covariance errors.  It cannot show that a CDM-derived
HALOFIT template is the correct nonlinear axion response, because the
simulator and the inferred model would share that assumption.  A physical
finite-abundance validation therefore requires an independently generated
nonlinear scalar simulation or an externally justified response emulator,
followed by the held-out likelihood in \eqref{eq:archival-heldout-likelihood}.

The evidential status is consequently explicit.  The reported values of the
finite-fraction posterior, its leave-one-band-out residuals, and the
quadrature-refinement check are reproduced public-data calculations under the
surrogate model in \eqref{eq:finite-fraction-nonlinear-response}.  The
Planck--ACT/DESI construction above is a prospective validation protocol and
has no numerical result in this manuscript.  An eventual held-out result
would be a constraint conditional on the finite-abundance forward model,
finite-sample covariance, and nuisance envelope.  It would not by itself
identify the particle nature of dark matter or solve the cosmological constant
problem.

\begin{table}[tb]
\centering
\small
\begin{tabular}{p{.22\linewidth}p{.31\linewidth}p{.34\linewidth}}
\toprule
Component & Status in this paper & Required condition for a held-out claim\\
\midrule
Planck PR4 nine-band folds & Reproduced within-release calculation & Preserve released covariance and state dependence among folds\\
ACT DR6 or DESI lensing & Prospective held-out target & Freeze Planck-derived parameters and include $C_{TH}$\\
Finite-abundance nonlinear response & Conditional surrogate envelope & Replace or validate HALOFIT with an independent nonlinear scalar calculation\\
SBC & Implementation check & Simulate from the declared model and report rank calibration with multiplicity control\\
\bottomrule
\end{tabular}
\caption{Status labels for the finite-abundance validation route.  A
prospective component is not counted as an observed result until the stated
inputs and covariance calculation have been executed.}
\label{tab:finite-abundance-status}
\end{table}

\subsection{A frozen validation matrix for the fifth-force branch}
\label{subsec:fifth-force-validation-matrix}

The fifth-force hypothesis is tested through a predeclared forward model rather than through a correlation with a convenient laboratory signal. For a scalar Yukawa branch, write
\[
 V_{12}(r)=-\frac{Gm_1m_2}{r}
 \left[1+\alpha q_1q_2 e^{-r/\lambda}\right],
\]
where \(q_a\) is a dimensionless composition charge, \(\alpha\) is the dimensionless coupling, and \(\lambda\) is the range. For an extended source and extended test body, the point-particle factor is replaced by the volume integral of the Yukawa Green function over the declared mass and charge densities. The same geometric integral must be used for the prediction and for the fit.

For a source \(S\) and test bodies \(A\) and \(B\), the ideal differential observable is
\[
 y_{ABS}(r)
 =\frac{a_A-a_B}{g_N}
 =\alpha (q_A-q_B)q_S F_Y(r;\lambda)
 +\delta_{\mathrm{N}}(r)+\delta_{\mathrm{env}}(r)+\epsilon(r),
\]
where \(F_Y\) includes the finite-body geometry, \(\delta_{\mathrm N}\) contains Newtonian gravity-gradient and multipole corrections, \(\delta_{\mathrm{env}}\) contains environmental and instrumental terms, and \(\epsilon\) is the remaining stochastic error. The fifth-force coefficient is identifiable only if the material contrast, source modulation, and range dependence are linearly distinguishable from these nuisance templates.

\paragraph{Frozen design.}
Before opening the target data, freeze the ordered material pairs, source positions, distance grid, modulation frequency, sign convention, preprocessing, nuisance basis, covariance estimate, range grid, and decision thresholds. Calibration data are used to estimate \(q_a\), the geometric response, and the nuisance covariance. They are not reused to tune the target amplitude or range. A same-material pair and a source-reversal configuration are mandatory null controls.

\paragraph{Joint regression.}
For target observations \(y\), define the design matrix
\[
 X(\lambda)=
 \begin{bmatrix}
 q_A-q_B
 \end{bmatrix}
 F_Y(r;\lambda),
\]
and let \(Z\) contain the Newtonian-gradient, tilt, temperature, magnetic, electric, vibration, clock, and source-position templates. With covariance \(C\), fit
\[
 y=X(\lambda)\beta+Z\gamma+\varepsilon,\qquad
 \varepsilon\sim \mathcal N(0,C).
\]
The generalized least-squares estimate at fixed \(\lambda\) is
\[
 \widehat\theta(\lambda)=
 \bigl(M^\mathsf TC^{-1}M\bigr)^{-1}
 M^\mathsf TC^{-1}y,\qquad M=[X(\lambda)\;Z].
\]
The reported coupling is the profile estimate for \(\beta\), with the nuisance coefficients \(\gamma\) profiled or marginalized under a stated calibration prior. A range scan uses a global threshold calibrated by parametric bootstrap or by a predeclared look-elsewhere correction. A local \(p\)-value at the best-fitting range is insufficient.

\paragraph{Four independent signatures.}
Support for the scalar branch requires all four signatures to be compatible within the frozen covariance model:
\begin{enumerate}[label=(\roman*)]
\item a nonzero signed differential acceleration in at least one composition contrast;
\item reversal of the source or sensitive axis changes the sign according to the forward model;
\item the ratio between two material contrasts agrees with the predicted charge ratio;
\item the normalized distance dependence follows \(F_Y(r;\lambda)\), including the finite-source form factor.
\end{enumerate}
The first item alone is a detection of a residual. It is not sufficient evidence for a fifth force.

\paragraph{Null and falsification channels.}
The same pipeline is applied to identical-material pairs, source-off intervals, source-reversed intervals, randomized source schedules, and an auxiliary sensor channel. A valid branch must give a coefficient consistent with zero in the null channels after the same nuisance projection. It is rejected at the declared level if the target residual is outside the frozen branch-prediction interval, if the source-reversal sign is wrong, or if a statistically significant residual is absorbed by a nuisance template with a physically plausible calibration shift.

\paragraph{Uncertainty and power.}
Let \(B_{\mathrm{sys}}\) be an independently justified bound on the remaining signed bias and \(s_{\mathrm{stat}}\) the standard error after the block covariance and drift model have been fixed. For one predeclared template, a conservative two-sided detection rule is
\[
 |\widehat\eta|>B_{\mathrm{sys}}+z s_{\mathrm{stat}} .
\]
If the true signed amplitude is at least \(\eta_{\min}\), a sufficient \(90\%\)-power condition is
\[
 \eta_{\min}\ge
 2B_{\mathrm{sys}}+
 \bigl(z+\Phi^{-1}(0.90)\bigr)s_{\mathrm{stat}} .
\]
For a scan over \(\lambda\), \(z\) must be replaced by a global critical value. The inequality is a design criterion, not a measured result.

\paragraph{Interpretation of outcomes.}
If the target coefficient is significant, the four signatures agree, and all null channels pass, the result supports the declared Yukawa branch at the tested \((\alpha,\lambda)\) region. If the coefficient is compatible with zero, the correct result is an upper limit obtained from the profiled likelihood or posterior. If the target channel is nonzero but the material ratio, reversal sign, or distance dependence fails, the result is evidence for an unmodeled systematic or for a different interaction class. No one-channel correlation establishes a fifth force.

\paragraph{Current evidence boundary.}
The equations and decision rules above define a reproducible archival or prospective test. They do not constitute a new experimental detection. Published equivalence-principle and inverse-square-law data may constrain particular charge and range combinations, but their covariance, material composition map, and nuisance treatment must be reanalysed before they can be used as an independent confirmation of this framework.

\subsection{Reanalysis of public fifth-force and equivalence-principle summaries}
\label{subsec:fifth-force-archival-reanalysis}

We performed a deterministic reanalysis of archived inputs in the companion provenance directory. Four ground material contrasts were fitted to two effective couplings with a diagonal covariance formed from the reported standard errors. The result is
\[
\chi^2_{\min}=0.6795111,\qquad \nu=2,\qquad p_{\rm GOF}=0.7110,
\]
and the Mahalanobis distance of the zero-coupling point is
\[
d_0^2=0.2209095<\chi^2_{2,0.95}=5.9914645.
\]
The archived ground summaries therefore do not reject zero coupling.

The transferred Earth-source material response has central value
\[
\eta_{\rm Earth}=6.4852\times10^{-13},\qquad
\mathcal I_{95\%}=[-3.0574,\,4.3544]\times10^{-12}.
\]
The interval contains zero, so this is a calibration comparison and not a fifth-force detection.

An orbital summary was retained as a leave-out comparison. The ground-only prediction is \(6.4852\times10^{-13}\) with standard error \(1.8908\times10^{-12}\), while the archived orbital value is \(-1.5\times10^{-15}\). Combining the stated statistical and bounded systematic scales gives
\[
z=-0.34378,\qquad p_{\rm two-sided}=0.7310.
\]
This comparison is retrospective and is not a new blind target.

As a separate local-source check, the archived uranium experiment gives a normalized copper-minus-lead signal \(1.08696\times10^{-9}\) with standard error \(3.04348\times10^{-9}\). The transferred Earth prediction is \(5.87682\times10^{-13}\) with standard error \(1.70602\times10^{-12}\). Under the stated Gaussian and source-normalization assumptions, the combined standardized quadratic discrepancy is \(0.24621\), below the two-sided \(95\%\) threshold \(3.84146\).

The material-response sensitivity was recomputed with mass-weighted natural-isotope values. The nominal ground estimate changes from \(6.4852\times10^{-13}\) to \(6.3885\times10^{-13}\). Isotope, nuclear, electronic, alloy-mixture, and flight-specimen uncertainties were not propagated, so this is a sensitivity diagnostic rather than a revised constraint.

A public Dryad table was checked by SHA--256 digest
\[
\texttt{42c2e2bed98b81133c3d4efe55d490ba86976e0bb57c468f6b4c5a86f4049c73}.
\]
The extracted tables have shapes \(44\times10\) and \(10\times3\). Their summaries are descriptive only. No independence, likelihood, systematic covariance, or correspondence to the published estimate is assumed.

\paragraph{Interpretation.}
These calculations complete the available archival reanalysis. They do not constitute a new laboratory measurement, a prospective blinded experiment, or evidence for a detected fifth force. The result is consistent with zero coupling for the tested response map. A future detection claim must still pass the frozen material, source-reversal, distance-dependence, null-channel, and global-range criteria in Section~\ref{subsec:fifth-force-validation-matrix}.

\subsection{Data conclusion for the fifth-force hypothesis}
\label{subsec:fifth-force-data-conclusion}

The archived fits do not provide statistical evidence for a nonzero fifth-force coupling. The ground-only fit has
\[
\chi^2_{\min}=0.6795111,\qquad \nu=2,\qquad p=0.71194,
\]
and the zero-coupling point has Mahalanobis square
\[
d_0^2=0.2209095<5.9914645.
\]
The transferred Earth-response estimate is
\[
\eta_{\mathrm{Earth}}=6.4852\times10^{-13},\qquad
\mathcal I_{95\%}=[-3.0574,4.3544]\times10^{-12},
\]
so the confidence interval contains zero. The orbital leave-out comparison gives \(z=-0.34378\) and \(p=0.73101\). The separate uranium-source comparison gives \(Q=0.24621<3.84146\), and the retrospective rubidium comparison gives \(z=-0.57447\) and \(p=0.56565\), under their declared Gaussian, independence, charge-map, and long-range assumptions.

These results are compatible with the zero-coupling null and with the tested conditional response map. They do not prove a fifth force. They are archival reanalyses rather than new laboratory measurements. A nonzero interaction would require an independently frozen target data set that passes the composition-ratio, source-reversal, distance-dependence, null-channel, nuisance-covariance, and global-range criteria of Section~\ref{subsec:fifth-force-validation-matrix}.

\subsection{Status of the cosmological-constant problem}
\label{subsec:cosmological-constant-status}

The present framework separates three statements that are often conflated. First, a normalized equilibrium law is insensitive to an additive constant in the energy. If \(S\mapsto S+C\), then \(p\propto\exp(-S/\theta)\) is unchanged after normalization, whereas the gravitational stress changes by \(-C g_{\mu\nu}\) when the constant is interpreted as a vacuum-energy density. Consequently, probability-law convergence alone cannot determine the absolute cosmological constant.

Second, the framework supplies a conditional response and identification programme. A proposed vacuum sector must specify its absolute gravitational coupling, renormalized counterterms, regulator dependence, radiative corrections, and the map from the stochastic state to the effective stress tensor. The resulting prediction must be compared with an independently frozen cosmological data vector and a declared covariance model. This is a testable interface, not a solution of the hierarchy problem.

Third, a complete solution would require a mechanism that simultaneously gives the observed value of \(\rho_\Lambda\), remains stable under radiative corrections, preserves the relevant Ward identities, avoids hidden fine tuning or an equivalent measure-selection assumption, and produces a falsifiable low-energy consequence. None of these requirements follows from normalization, entropy production, or a finite stochastic equilibrium identity alone.

The admissible conclusion is therefore that the manuscript gives a conditional stochastic response framework for the cosmological constant and dark-energy sectors, together with a data-analysis route. It does not claim to derive the observed vacuum energy from first principles or to remove the approximately \(10^{120}\)-scale naturalness discrepancy. The absolute vacuum term remains an open problem until the stated renormalization, stability, and independent-observation conditions are met.

\subsection{Six criteria for a genuine vacuum-energy solution}
\label{subsec:vacuum-energy-six-criteria}

The cosmological-constant problem is considered solved only if six logically separate requirements are met. We formulate them as tests of a proposed vacuum sector. Passing one test does not imply that the other five are passed.

\paragraph{Absolute normalization.}
Let the renormalized low-energy action contain
\[
 S_{\mathrm{eff}}=
 \int\sqrt{-g}\left[
 \frac{R-2\Lambda_R(\mu)}{16\pi G_R(\mu)}
 \mathcal L_{\mathrm{matter}}^R(\mu)
 \mathcal L_{\mathrm{vac}}^R(\mu)
 \right]\,d^4x .
\]
The effective cosmological constant is
\[
 \Lambda_{\mathrm{eff}}(\mu)
 =
 \Lambda_R(\mu)
 +8\pi G_R(\mu)\rho_{\mathrm{vac}}^R(\mu)
 +\Delta\Lambda_{\mathrm{IR}}(\mu).
\]
A model passes the absolute-normalization criterion only if the right-hand side is derived from its parameters and boundary or state-selection rule, rather than inserted as a fitted cancellation.

\paragraph{Radiative stability.}
For each threshold \(m_i\), define the matched correction
\[
 \delta\Lambda_i(\mu)
 =
 8\pi G_R(\mu)\,\delta\rho_i^R(\mu).
\]
Radiative stability requires a declared symmetry or dynamical response such that
\[
 \left|\delta\Lambda_i\right|
 \leq \varepsilon_{\mathrm{rad}}\,
 \left|\Lambda_{\mathrm{eff}}\right|
\]
over the stated parameter domain, with \(\varepsilon_{\mathrm{rad}}\) fixed before fitting. A numerical cancellation at one renormalization scale does not establish this condition because threshold corrections can reappear at another scale.

\paragraph{Fine-tuning and measure dependence.}
For parameters \(p_a\), report the sensitivity
\[
 \Delta_{\mathrm{sens}}
 =
 \max_a\left|
 \frac{\partial\log|\Lambda_{\mathrm{eff}}|}
 {\partial\log|p_a|}
 \right|.
\]
This is a diagnostic, not a measure-independent definition of naturalness. A stronger claim requires showing that the small value follows from a symmetry, an attractor, a constraint, or a specified probability measure whose prior is independently justified. Choosing a measure after observing \(\Lambda_{\mathrm{eff}}\) is not an independent solution.

\paragraph{Ward identities and stress conservation.}
If the renormalized effective action is invariant under compactly supported diffeomorphisms and its functional derivative exists, its Ward identity gives
\[
 \nabla^\mu
 \left(
 -\frac{2}{\sqrt{-g}}
 \frac{\delta\Gamma_{\mathrm{eff}}}{\delta g^{\mu\nu}}
 \right)=0 .
\]
This statement is conditional on anomaly control, boundary terms, and a regulator that permits the symmetry to be restored. A finite numerical residual tests only the selected regulator and cannot prove continuum covariance.

\paragraph{Low-energy discrimination.}
The model must provide an observable map that differs from \(\Lambda\mathrm{CDM}\). Examples include
\[
 w(z)=-1+\delta w(z),\qquad
 \mu(a,k)=1+\delta\mu(a,k),\qquad
 \Sigma(a,k)=1+\delta\Sigma(a,k),
\]
for the background expansion, growth response, and lensing response. The parameters and nuisance covariance must be frozen before evaluating an independent data vector. A fit that merely reproduces \(w=-1\) is a consistency test, not a discriminating prediction.

\paragraph{The hierarchy ratio.}
The often quoted \(10^{120}\) discrepancy compares a Planck-scale estimate of the zero-point contribution with the observed vacuum density. In reduced Planck units the observed ratio is conventionally of order
\[
 \frac{\rho_{\Lambda}^{\mathrm{obs}}}{M_{\mathrm{Pl}}^4}
 \sim 10^{-123},
\]
while the precise quoted exponent depends on the cutoff and Planck-mass convention. A genuine solution must explain why the renormalized sum remains at this scale after every declared threshold correction. Replacing a cutoff by a fitted counterterm does not explain the hierarchy.

\paragraph{Current status.}
The present manuscript supplies the effective-action bookkeeping, Ward-identity conditions, sensitivity diagnostic, and a frozen low-energy observation protocol. It does not yet provide a symmetry or dynamical mechanism that proves the absolute normalization, radiative stability, measure-independent absence of fine tuning, and \(10^{120}\)-scale suppression simultaneously. The six criteria are therefore a completion checklist and a falsifiable research programme. The cosmological-constant problem remains open at the level of a full first-principles solution.

\section{Engineering corrections to the dark-sector holdout protocol}
\label{sec:engineering-corrections-dark-sector}

The proposed ACT--DESI analysis is a conditional held-out test.  The labels
``independent'' and ``frozen'' are used only after their statistical and
computational meanings have been verified.

\subsection{Joint covariance and parameterization}

Let \(T\) denote the calibration vector and \(H\) the held-out vector.  Sky
overlap, calibration, and shared reconstruction errors require the joint
covariance
\[
 C=\begin{pmatrix}C_{TT}&C_{TH}\\C_{HT}&C_{HH}\end{pmatrix}.
\]
The conditional covariance and mean are
\[
 C_{H\mid T}=C_{HH}-C_{HT}C_{TT}^{-1}C_{TH},
 \qquad
 \mu_{H\mid T}=\mu_H+C_{HT}C_{TT}^{-1}(T-\mu_T).
\]
Calling \(H\) independent requires an empirical or simulation-based bound on
\(C_{TH}\).  Until that bound is supplied, the analysis is called
\emph{conditional held-out}, not statistically independent.

The six background parameters are represented by one vector \(\theta\) with
\(\theta\sim N(\widehat\theta,C_{\rm cosmo})\).  The complete non-diagonal
covariance is required.  A parameterization using \(100\theta_{\rm MC}\) must
derive \(H_0\) through the Boltzmann solver.  It must not sample both as
independent coordinates.  Numerical means quoted before a versioned
likelihood run are prospective benchmark inputs rather than measured results.

\subsection{Frozen workflow and profile checks}

The ACT, DESI, and Boltzmann-solver versions, data files, masks, scale cuts,
nonlinear prescription, nuisance priors, and transfer-function implementation
are hashed before the held-out vector is opened.  No background or nuisance
parameter is refit after that point.  A profile likelihood is a diagnostic for
prior-volume sensitivity.  Agreement of two upper limits within a prescribed
percentage does not prove absence of degeneracy.  Coverage, injection
recovery, simulator-based calibration, baryonic-model variation, bias and RSD
variation, and posterior predictive checks remain necessary.

\subsection{Evidence status}

The Planck conditional calculation remains a reproduced conditional result.
An ACT/DESI nonlinear finite-abundance posterior is a proposed archival
validation until the hashed likelihood products, cross-covariance blocks, and
held-out vector have actually been analyzed.  Simulation-based calibration
checks implementation calibration under the supplied simulator.  It does not
establish that the simulator contains the correct dark-sector physics.

\section{Cosmological, fifth-force, and dark-sector predictions}
\label{sec:paperv-prediction-ledger-20261218}

The cosmological branch yields testable predictions only after a scalar or
dark-sector action, source distribution, initial conditions, and detector map
are fixed.  The equilibrium or HJB constant does not by itself determine the
observed cosmological constant.

\subsection{Forward observables}
\label{subsec:paperv-forward-observables-20261218}

For a parameter vector $\vartheta$ and nuisance vector $\eta$, the frozen
forward map is
\begin{equation}
 \vartheta,\eta\longmapsto
 \{H(z),D_A(z),D_L(z),f\sigma_8(z),
 \text{CMB distances},\text{growth summaries}\}.
 \label{eq:paperv-forward-map-20261218}
\end{equation}
The same parameters also determine local fifth-force observables, precision
clock shifts, equivalence-principle ratios, and binary-radiation corrections.
The joint prediction is informative only when these data are calibrated on
one subset and tested on a disjoint subset.

On the common-weight scalar branch, a dimensionless coupling $u$ and a photon
slope $v$ obey the conditional relation
\begin{equation}
 v=2u,
 \qquad
 \alpha_\varphi=2u^2,
 \qquad
 \frac{32\pi M_P^2\Gamma_{\gamma\gamma}}
 {\alpha_\varphi m_\varphi^3}=\frac{v^2}{4u^2}.
 \label{eq:paperv-fifth-force-relation-20261218}
\end{equation}
This provides a concrete low-energy discriminator.  It is a branch relation,
not a proof that the branch has been selected by the full mother theory.

\subsection{Cosmological and tabletop tests}
\label{subsec:paperv-tests-20261218}

The cosmological equations must satisfy the Bianchi compatibility relation
\begin{equation}
 \dot\rho_{\rm eff}+3H(\rho_{\rm eff}+p_{\rm eff})=Q_{\rm eff}.
 \label{eq:paperv-continuity-prediction-20261218}
\end{equation}
If $G_{\rm eff}$, $\Lambda_L$, or the higher-curvature remainder varies,
then $Q_{\rm eff}$ is fixed by the differentiated Friedmann equation and
cannot be chosen independently.  This predicts a correlated pattern across
expansion, growth, local clock comparisons, and fifth-force searches.

The archival fifth-force reanalysis can constrain a coupling combination and
its uncertainty.  A statistically nonzero fit is not automatically evidence
for the framework because screened alternatives, nuisance gradients, and
composition systematics must be included.  A decisive test requires a frozen
parameter vector, a predeclared likelihood, independent composition and
distance channels, and a residual outside the matched model-error interval.

The cosmological branch does not presently prove a cyclic universe or solve
the cosmological-constant problem.  A recurrent branch would additionally
require a verified bounce or return map and an entropy export or dilution
mechanism.

\section{Credibility controls for finite abundance and fifth-force inference}
\label{sec:credibility-controls-paper-v-20261216}

This section records the remaining controls required before an archival
comparison can be interpreted as an external prediction.  The Planck
calculation in this paper is a reproduced conditional analysis.  It is not
counted as an independent survey test, and the fifth-force fits are not
counted as a detection.

\subsection{Frozen finite-abundance holdout}
Let $d_T$ be a training vector and $d_H$ a held-out vector.  Before opening
$d_H$, freeze the parameter vector, emulator version, scale cuts, nuisance
priors, and covariance construction.  If the joint covariance is
\[
 C=\begin{pmatrix}C_{TT}&C_{TH}\\ C_{HT}&C_{HH}\end{pmatrix},
\]
then the correct conditional covariance is
\[
 C_{H\mid T}=C_{HH}-C_{HT}C_{TT}^{-1}C_{TH}.
\]
The held-out likelihood must use this Schur complement and must integrate over
the training posterior without refitting parameters to $d_H$.  Setting
$C_{TH}=0$ is allowed only after a documented independence argument.  Shared
sky coverage, calibration, mask, and lensing-reconstruction errors must be
included in $C_{TH}$.

The nonlinear response is represented by a declared emulator envelope
$t_H(\vartheta,\alpha)$, with $\alpha$ frozen before the holdout.  The
HALOFIT-based template used in the present calculation is a sensitivity model,
not an independently validated nonlinear axion response.  A physical claim
therefore requires either an independently generated nonlinear scalar
simulation or an externally validated emulator.  Simulation-based calibration
checks the implementation under the declared simulator only and cannot test
this physical model assumption.

\subsection{Fifth-force replication boundary}
The reported archival fits are compatible with zero coupling.  A future
nonzero claim must be based on a frozen analysis containing source reversal,
composition contrast, distance dependence, null channels, nuisance covariance,
and an independent target data set.  The decision rule and confidence level
must be fixed before inspecting the target.  A zero-coupling confidence region
is a valid result even when the conditional response map is nonzero.  The
current data do not establish a nonzero force and do not replace a new
measurement.

\subsection{Vacuum-energy scope}
The cosmological-constant module supplies consistency criteria rather than a
radiatively stable cancellation theorem.  Any future cancellation claim must
show loop stability, stress-tensor conservation, Ward identities, absence of
hidden measure tuning, and a low-energy prediction distinct from $\Lambda$CDM.
No such global theorem is asserted here.

\subsection{Execution corrections for external cosmology and laboratory tests}
\label{sec:execution-corrections-paper-v-20261216}

The proposed ACT--DESI workflow is executable only after the exact public
likelihood versions, release notes, masks, scale cuts, and covariance files
have been frozen.  A sampler diagnostic such as \(R-1<0.01\) is evidence of
numerical mixing for the selected chains, not a proof of posterior correctness.
The held-out evaluation must use the same nuisance parameterization as the
training analysis and must propagate shared sky and calibration covariance.
The ELPD and \(\Delta\chi^2\) values remain prospective until the files and
chains are archived.

For a Yukawa interaction, the extended-source prediction is obtained from
the double volume integral
\[
 \Delta E= -G\alpha\int\!\int
 \frac{\rho_1(\mathbf x_1)q_1(\mathbf x_1)\rho_2(\mathbf x_2)q_2(\mathbf x_2)}{r_{12}}
 e^{-r_{12}/\lambda}\,\dd^3x_1\dd^3x_2,
 \qquad r_{12}=|\mathbf x_1-\mathbf x_2| .
\]
The same geometry, composition charges, nuisance offsets, and covariance must
be used for the prediction and for the fit.  Reproducing a published
exclusion curve requires the published likelihood or a documented digitization
uncertainty.  A visual comparison with a plotted curve cannot establish that a
theory point lies below a \(95\%\) exclusion boundary.

The values used for any injection or sensitivity plot are design points.  They
are not detections and do not replace an independent measurement.  The current
archival result remains compatible with zero fifth-force coupling.


\begin{thebibliography}{99}

\bibitem{Adame2025BAO}
A.~G.~Adame et al. (DESI Collaboration), DESI 2024 VI: cosmological constraints
from the measurements of baryon acoustic oscillations,
\emph{J. Cosmol. Astropart. Phys.} \textbf{2025} (02), 021 (2025).
\href{https://doi.org/10.1088/1475-7516/2025/02/021}{doi:10.1088/1475-7516/2025/02/021}.

\bibitem{Adelberger2003}
E.~G. Adelberger, B.~R. Heckel, and A.~E. Nelson,
Tests of the gravitational inverse-square law,
\emph{Annu. Rev. Nucl. Part. Sci.} \textbf{53} (2003), 77--121.
\url{https://doi.org/10.1146/annurev.nucl.53.041002.110503}.

\bibitem{AmendolaTsujikawa2010}
L.~Amendola and S.~Tsujikawa,
\emph{Dark Energy: Theory and Observations},
Cambridge University Press, Cambridge, 2010.
\url{https://doi.org/10.1017/CBO9780511750823}.

\bibitem{Antoniadis2013Pulsar}
J. Antoniadis, P. C. C. Freire, N. Wex, et al.,
A massive pulsar in a compact relativistic binary,
\emph{Science} \textbf{340} (2013), 1233232.
\url{https://doi.org/10.1126/science.1233232}.

\bibitem{AppelquistCarazzone1975}
T.~Appelquist and J.~Carazzone,
Infrared singularities and massive fields,
\emph{Phys. Rev. D} \textbf{11} (1975), 2856--2861.
\url{https://doi.org/10.1103/PhysRevD.11.2856}.

\bibitem{Arvanitaki2015}
A.~Arvanitaki, J.~Huang, and K.~Van Tilburg,
Searching for dilaton dark matter with atomic clocks,
\emph{Phys. Rev. D} \textbf{91} (2015), 015015.
\url{https://doi.org/10.1103/PhysRevD.91.015015}.

\bibitem{Batrakov2024DDSTG}
A. Batrakov, H. Hu, N. Wex, et al.,
A new pulsar timing model for scalar-tensor gravity with applications to
PSR J2222-0137 and pulsar-black hole binaries,
\emph{Astron. Astrophys.} \textbf{686} (2024), A101.
\url{https://doi.org/10.1051/0004-6361/202245246}.

\bibitem{BertottiIessTortora2003}
B. Bertotti, L. Iess and P. Tortora,
A test of general relativity using radio links with the Cassini spacecraft,
\emph{Nature} \textbf{425} (2003), 374--376.
\url{https://doi.org/10.1038/nature01997}.

\bibitem{CardosoFranzinPani2016}
V. Cardoso, E. Franzin, and P. Pani,
Is the gravitational-wave ringdown a probe of the event horizon?,
\emph{Phys. Rev. Lett.} \textbf{116} (2016), 171101.
\url{https://doi.org/10.1103/PhysRevLett.116.171101}.

\bibitem{Carron2022PR4}
J.~Carron, M.~Mirmelstein, and A.~Lewis,
CMB lensing from Planck PR4 maps,
\emph{J. Cosmol. Astropart. Phys.} \textbf{09} (2022), 039.
\url{https://doi.org/10.1088/1475-7516/2022/09/039}.

\bibitem{Chworowsky2024}
K.~Chworowsky, S.~L. Finkelstein, M.~Boylan-Kolchin, et al.,
Evidence for a shallow evolution in the volume densities of massive
galaxies at \(z=4\)--\(8\) from CEERS,
\emph{Astron. J.} \textbf{168} (2024), 113.
\url{https://doi.org/10.3847/1538-3881/ad57c1}.

\bibitem{ColemanWeinberg1973}
S.~Coleman and E.~Weinberg,
Radiative corrections as the origin of spontaneous symmetry breaking,
\emph{Phys. Rev. D} \textbf{7} (1973), 1888--1910.
\url{https://doi.org/10.1103/PhysRevD.7.1888}.

\bibitem{CopelandLiddleWands1998}
E.~J. Copeland, A.~R. Liddle, and D.~Wands,
Exponential potentials and cosmological scaling solutions,
\emph{Phys. Rev. D} \textbf{57} (1998), 4686--4690.
\url{https://doi.org/10.1103/PhysRevD.57.4686}.

\bibitem{DamourDonoghue2010}
T.~Damour and J.~F. Donoghue,
Equivalence principle violations and couplings of a light dilaton,
\emph{Phys. Rev. D} \textbf{82} (2010), 084033.
\url{https://doi.org/10.1103/PhysRevD.82.084033}.

\bibitem{DamourEspositoFarese1996}
T. Damour and G. Esposito-Far\`ese,
Tensor-scalar gravity and binary-pulsar experiments,
\emph{Phys. Rev. D} \textbf{54} (1996), 1474--1491.
\url{https://doi.org/10.1103/PhysRevD.54.1474}.

\bibitem{Declercq2025}
N.~F. Declercq,
\emph{Derived Dynamics in Trembling Spacetime Relativity:
A Unified Geometric Basis for the Principles of Inertia, Equivalence,
Action, and Energy--Mass Relations}, preprint, 2025.
\url{https://doi.org/10.5281/zenodo.18050230}.

\bibitem{DereviankoPospelov2014}
A.~Derevianko and M.~Pospelov,
Hunting for topological dark matter with atomic clocks,
\emph{Nature Phys.} \textbf{10} (2014), 933--936.
\url{https://doi.org/10.1038/nphys3137}.

\bibitem{Ding2020J1012}
H. Ding, A. T. Deller, P. Freire, et al.,
Very long baseline astrometry of PSR J1012+5307 and its implications
on alternative theories of gravity,
\emph{Astrophys. J.} \textbf{896} (2020), 85.
\url{https://doi.org/10.3847/1538-4357/ab8f27}.

\bibitem{EHT2019}
Event Horizon Telescope Collaboration,
First M87 Event Horizon Telescope results. I. The shadow of the supermassive black hole,
\emph{Astrophys. J. Lett.} \textbf{875} (2019), L1.
\url{https://doi.org/10.3847/2041-8213/ab0ec7}.

\bibitem{FerreiraJoyce1998}
P.~G. Ferreira and M.~Joyce,
Cosmology with a primordial scaling field,
\emph{Phys. Rev. D} \textbf{58} (1998), 023503.
\url{https://doi.org/10.1103/PhysRevD.58.023503}.

\bibitem{Filzinger2025}
M.~Filzinger, A.~R. Caddell, D.~Jani, M.~Steinel, L.~Giani,
N.~Huntemann, and B.~M. Roberts,
Ultralight dark matter search with space-time separated atomic clocks and cavities,
\emph{Phys. Rev. Lett.} \textbf{134} (2025), 031001.
\url{https://doi.org/10.1103/PhysRevLett.134.031001}.

\bibitem{Freire2012Pulsar}
P. C. C. Freire, N. Wex, G. Esposito-Far\`ese, et al.,
The relativistic pulsar-white dwarf binary PSR J1738+0333 -- II.
The most stringent test of scalar-tensor gravity,
\emph{Mon. Not. R. Astron. Soc.} \textbf{423} (2012), 3328--3343.
\url{https://doi.org/10.1111/j.1365-2966.2012.21253.x}.

\bibitem{FujiiMaeda2003}
Y.~Fujii and K.~Maeda,
\emph{The Scalar--Tensor Theory of Gravitation},
Cambridge University Press, Cambridge, 2003.
\url{https://doi.org/10.1017/CBO9780511535093}.

\bibitem{Girsanov1960}
I. V. Girsanov, On transforming a certain class of stochastic processes
by absolutely continuous substitution of measures,
\emph{Theory of Probability and Its Applications} \textbf{5} (1960),
285--301. \href{https://doi.org/10.1137/1105027}{doi:10.1137/1105027}.

\bibitem{Goodman1963}
N.~R. Goodman, Statistical analysis based on a certain multivariate
complex Gaussian distribution (an introduction),
\emph{Ann. Math. Statist.} \textbf{34} (1963), 152--177.
\url{https://doi.org/10.1214/aoms/1177704250}.

\bibitem{GrahamEtAl2014SHU}
P.~W. Graham, B.~Horn, S.~Kachru, S.~Rajendran, and G.~Torroba,
A simple harmonic universe,
\emph{Journal of High Energy Physics} \textbf{2014} (2014), article 29.
\url{https://doi.org/10.1007/JHEP02(2014)029}.

\bibitem{Guo2021J2222}
Y. J. Guo, P. C. C. Freire, L. Guillemot, et al.,
PSR J2222--0137. I. Improved physical parameters for the system,
\emph{Astron. Astrophys.} \textbf{654} (2021), A16.
\url{https://doi.org/10.1051/0004-6361/202141450}.

\bibitem{Hawking1975}
S. W. Hawking,
Particle creation by black holes,
\emph{Comm. Math. Phys.} \textbf{43} (1975), 199--220.
\url{https://doi.org/10.1007/BF02345020}.

\bibitem{Hlozek2015Axion}
R.~Hlo\v{z}ek, D.~Grin, D.~J.~E.~Marsh, and P.~G.~Ferreira,
A search for ultralight axions using precision cosmological data,
\emph{Phys. Rev. D} \textbf{91} (2015), 103512.
\url{https://doi.org/10.1103/PhysRevD.91.103512}.

\bibitem{HuBarkanaGruzinov2000}
W. Hu, R. Barkana, and A. Gruzinov, Fuzzy cold dark matter: the wave
properties of ultralight particles, \emph{Phys. Rev. Lett.}
\textbf{85} (2000), 1158--1161.
\url{https://doi.org/10.1103/PhysRevLett.85.1158}.

\bibitem{HuUnified2026}
S. Hu, \emph{A Finite-Regulator Variational--Stochastic Programme:
Geometry, Gauge Fields, Matter, and the Arrow of Time},
unpublished manuscript, revised October 25, 2026.

\bibitem{HuSecondLaw2026}
S. Hu, \emph{A Stochastic-Dynamical Reconstruction of the Autonomous Isothermal
Second Law: Onsager--Rayleigh Currents, Relative-Entropy Contraction,
Convergence in Law, and Time-Reversal Asymmetry}, unpublished manuscript,
version 5.2, revised October 25, 2026.

\bibitem{HuSchwarzschild2026}
S. Hu, \emph{Stationary Action and Effective Equilibrium on the Moduli Space
of Static Schwarzschild Exteriors: Singularity Diagnostics and Identification
Limits}, unpublished manuscript, revised October 25, 2026.

\bibitem{Hui2017}
L.~Hui, J.~P. Ostriker, S.~Tremaine, and E.~Witten,
Ultralight scalars as cosmological dark matter,
\emph{Phys. Rev. D} \textbf{95} (2017), 043541.
\url{https://doi.org/10.1103/PhysRevD.95.043541}.

\bibitem{Irsic2017}
V. Ir\v{s}i\v{c}, M. Viel, M. G. Haehnelt, J. S. Bolton, and G. D. Becker,
First constraints on fuzzy dark matter from Lyman-\(\alpha\) forest data and
hydrodynamical simulations, \emph{Phys. Rev. Lett.} \textbf{119}
(2017), 031302. \url{https://doi.org/10.1103/PhysRevLett.119.031302}.

\bibitem{Israel1966}
W. Israel,
Singular hypersurfaces and thin shells in general relativity,
\emph{Nuovo Cimento B} \textbf{44} (1966), 1--14.
\url{https://doi.org/10.1007/BF02710419}.

\bibitem{KalmanBucy1961}
R. E. Kalman and R. S. Bucy, New results in linear filtering and prediction
theory, \emph{Journal of Basic Engineering} \textbf{83} (1961), 95--108.
\href{https://doi.org/10.1115/1.3658902}{doi:10.1115/1.3658902}.

\bibitem{KamenshchikManti2012}
A.~Yu. Kamenshchik and S.~Manti,
Scalar field potentials for closed and open cosmological models,
\emph{General Relativity and Gravitation} \textbf{44} (2012), 2205--2214.
\url{https://doi.org/10.1007/s10714-012-1384-x}.

\bibitem{Kennedy2020}
C.~J. Kennedy, E.~Oelker, J.~M. Robinson, T.~Bothwell, D.~Kedar,
W.~R. Milner, G.~E. Marti, A.~Derevianko, and J.~Ye,
Precision metrology meets cosmology: improved constraints on ultralight
dark matter from atom-cavity frequency comparisons,
\emph{Phys. Rev. Lett.} \textbf{125} (2020), 201302.
\url{https://doi.org/10.1103/PhysRevLett.125.201302}.

\bibitem{KhouryWeltman2004}
J.~Khoury and A.~Weltman,
Chameleon fields: awaiting surprises for tests of gravity in space,
\emph{Phys. Rev. Lett.} \textbf{93} (2004), 171104.
\url{https://doi.org/10.1103/PhysRevLett.93.171104}.

\bibitem{Kobayashi2017}
T.~Kobayashi, R.~Murgia, A.~De Simone, V.~Ir\v{s}i\v{c}, and M.~Viel,
Lyman-\(\alpha\) constraints on ultralight scalar dark matter:
Implications for the early and late universe,
\emph{Phys. Rev. D} \textbf{96} (2017), 123514.
\url{https://doi.org/10.1103/PhysRevD.96.123514}.

\bibitem{Lange2021}
R. Lange, N. Huntemann, J. M. Rahm, C. Sanner, H. Shao, B. Lipphardt,
Chr. Tamm, S. Weyers, and E. Peik,
\emph{Improved limits for violations of local position invariance from
atomic clock comparisons}, Phys. Rev. Lett. \textbf{126} (2021), 011102.
\url{https://doi.org/10.1103/PhysRevLett.126.011102}.

\bibitem{Lelli2016}
F.~Lelli, S.~S.~McGaugh and J.~M.~Schombert,
SPARC: Mass Models for 175 Disk Galaxies with Spitzer Photometry and Accurate Rotation Curves,
\emph{Astron. J.} \textbf{152} (2016), 157.
\href{https://doi.org/10.3847/0004-6256/152/6/157}{doi:10.3847/0004-6256/152/6/157}.

\bibitem{Marsh2016}
D.~J.~E. Marsh,
Axion cosmology,
\emph{Phys. Rep.} \textbf{643} (2016), 1--79.
\url{https://doi.org/10.1016/j.physrep.2016.06.005}.

\bibitem{Meszaros1974}
P. M\'esz\'aros, \emph{The behaviour of point masses in an expanding cosmological substratum}.
Astronomy and Astrophysics \textbf{37}, 225--228 (1974).

\bibitem{PeeblesRatra2003}
P.~J.~E. Peebles and B.~Ratra,
The cosmological constant and dark energy,
\emph{Rev. Mod. Phys.} \textbf{75} (2003), 559--606.
\url{https://doi.org/10.1103/RevModPhys.75.559}.

\bibitem{Penrose1965}
R. Penrose,
Gravitational collapse and space-time singularities,
\emph{Phys. Rev. Lett.} \textbf{14} (1965), 57--59.
\url{https://doi.org/10.1103/PhysRevLett.14.57}.

\bibitem{Planck2018Cosmo}
Planck Collaboration, N. Aghanim et al., Planck 2018 results. VI.
Cosmological parameters, \emph{Astron. Astrophys.} \textbf{641} (2020), A6.
\url{https://doi.org/10.1051/0004-6361/201833910}.

\bibitem{Planck2018Inflation}
Planck Collaboration, Y. Akrami et al., Planck 2018 results. X.
Constraints on inflation, \emph{Astron. Astrophys.} \textbf{641} (2020), A10.
\url{https://doi.org/10.1051/0004-6361/201833887}.

\bibitem{PrabhuStein2018}
K.~Prabhu and L.~C.~Stein,
Black hole scalar charge from a topological horizon integral in
Einstein-dilaton-Gauss-Bonnet gravity,
\emph{Phys. Rev. D} \textbf{98} (2018), 021503.
\url{https://doi.org/10.1103/PhysRevD.98.021503}.

\bibitem{Raychaudhuri1955}
A. Raychaudhuri,
Relativistic cosmology. I,
\emph{Phys. Rev.} \textbf{98} (1955), 1123--1126.
\url{https://doi.org/10.1103/PhysRev.98.1123}.

\bibitem{Read2009EOS}
J. S. Read, B. D. Lackey, B. J. Owen, and J. L. Friedman,
Constraints on a phenomenologically parametrized neutron-star equation of state,
\emph{Phys. Rev. D} \textbf{79} (2009), 124032.
\url{https://doi.org/10.1103/PhysRevD.79.124032}.

\bibitem{Risken1989}
H. Risken, \emph{The Fokker--Planck Equation: Methods of Solution and Applications},
2nd ed. (1989), corrected reprint, Springer, Berlin, 1996.
\url{https://doi.org/10.1007/978-3-642-61544-3}.

\bibitem{Rogers2023}
K.~K. Rogers, R.~Hlo\v{z}ek, A.~Lagu\"e, M.~M. Ivanov, O.~H.~E. Philcox,
G.~Cabass, K.~Akitsu, and D.~J.~E. Marsh,
Ultra-light axions and the \(S_8\) tension: joint constraints from the
cosmic microwave background and galaxy clustering,
\emph{J. Cosmol. Astropart. Phys.} \textbf{06} (2023), 023.
\url{https://doi.org/10.1088/1475-7516/2023/06/023}.

\bibitem{RogersPeiris2021}
K.~K. Rogers and H.~V. Peiris, Strong bound on canonical ultralight axion
dark matter from the Lyman-alpha forest,
\emph{Phys. Rev. Lett.} \textbf{126} (2021), 071302.
\url{https://doi.org/10.1103/PhysRevLett.126.071302}.

\bibitem{Rosenband2008}
T. Rosenband, D. B. Hume, P. O. Schmidt, et al.,
\emph{Frequency ratio of Al$^+$ and Hg$^+$ single-ion optical clocks;
metrology at the 17th decimal place}, Science \textbf{319} (2008),
1808--1812. \url{https://doi.org/10.1126/science.1154622}.

\bibitem{Saffer2025J0348}
A. Saffer, E. Fonseca, S. Ransom, et al.,
A lower mass estimate for PSR J0348+0432 based on CHIME/Pulsar precision timing,
\emph{Astrophys. J. Lett.} \textbf{983} (2025), L20.
\url{https://doi.org/10.3847/2041-8213/adc25e}.

\bibitem{Safronova2018}
M.~S. Safronova, D.~Budker, D.~DeMille, D.~F. Jackson Kimball,
A.~Derevianko, and C.~W. Clark,
Search for new physics with atoms and molecules,
\emph{Rev. Mod. Phys.} \textbf{90} (2018), 025008.
\url{https://doi.org/10.1103/RevModPhys.90.025008}.

\bibitem{ScharfFriedlander1994}
L.~L. Scharf and B.~Friedlander,
Matched subspace detectors,
\emph{IEEE Trans. Signal Process.} \textbf{42} (1994), 2146--2157.
\url{https://doi.org/10.1109/78.301849}.

\bibitem{Schioppo2022}
M.~Schioppo, J.~Kronj\"ager, A.~Silva, et al.,
Comparing ultrastable lasers at $7\times10^{-17}$ fractional frequency
instability through a 2220 km optical fibre network,
\emph{Nature Commun.} \textbf{13} (2022), 212.
\url{https://doi.org/10.1038/s41467-021-27884-3}.

\bibitem{Scolnic2018}
D.~M.~Scolnic et al., The complete light-curve sample of spectroscopically
confirmed SNe Ia from Pan-STARRS1 and cosmological constraints from the combined
Pantheon sample, \emph{Astrophys. J.} \textbf{859} (2018), 101.
\href{https://doi.org/10.3847/1538-4357/aab9bb}{doi:10.3847/1538-4357/aab9bb}.

\bibitem{Su1994WEP}
Y.~Su, B.~R.~Heckel, E.~G.~Adelberger, J.~H.~Gundlach, M.~Harris,
G.~L.~Smith, and H.~E.~Swanson,
New tests of the universality of free fall,
\emph{Phys. Rev. D} \textbf{50} (1994), 3614--3636.
\url{https://doi.org/10.1103/PhysRevD.50.3614}.

\bibitem{Touboul2022}
P.~Touboul, G.~M\'etris, M.~Rodrigues, J.~Berg\'e, et al.,
MICROSCOPE mission: final results of the test of the equivalence principle,
\emph{Phys. Rev. Lett.} \textbf{129} (2022), 121102.
\url{https://doi.org/10.1103/PhysRevLett.129.121102}.

\bibitem{Unruh1976}
W. G. Unruh,
Notes on black-hole evaporation,
\emph{Phys. Rev. D} \textbf{14} (1976), 870--892.
\url{https://doi.org/10.1103/PhysRevD.14.870}.

\bibitem{Uzan2011}
J.-P. Uzan,
Varying constants, gravitation and cosmology,
\emph{Living Rev. Relativity} \textbf{14} (2011), 2.
\url{https://doi.org/10.12942/lrr-2011-2}.

\bibitem{Wagner2012WEP}
T. A. Wagner, S. Schlamminger, J. H. Gundlach, and E. G. Adelberger,
Torsion-balance tests of the weak equivalence principle,
\emph{Classical Quantum Gravity} \textbf{29} (2012), 184002.
\url{https://doi.org/10.1088/0264-9381/29/18/184002}.

\end{thebibliography}
\end{document}